\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=.85in,vmargin=1.1in]{geometry}
\usepackage{enumitem}
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{headline}{Theorem}
\newtheorem{quantitative}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\divisorcount}{\tau_{\mathrm{div}}}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\ol}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Ld}{L(1,F,\Ad)}
\newcommand{\RS}{L(s,F\times\widetilde F)}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Mel}{Mel}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Kl}{Kl}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title[Simple critical zeros for higher-rank Hecke--Maa{\ss} forms: $n=2,3$]{Simple critical zeros for families of $L$-functions of $\mathrm{SL}_n(\mathbb Z)$ Hecke--Maa{\ss} cusp forms: $n=2,3$}
\author[Axiom Math]{Axiom Math\\Lead Investigator:  Jesse Thorner}
\hypersetup{pdftitle={Simple critical zeros for families of $L$-functions of $\mathrm{SL}_n(\mathbb Z)$ Hecke--Maa{\ss} cusp forms: $n=2,3$},
  pdfauthor={Axiom Math},
  pdfkeywords={Automorphic L-functions, simple zeros, distinct zeros, pair correlation, trace formulas}}

\begin{document}
\begin{abstract}
We prove that in the family of $L$-functions of level-one Hecke--Maa\ss{} cusp forms for $\mathrm{SL}_2(\mathbb{Z})$ (resp. $\mathrm{SL}_3(\mathbb{Z})$), the proportion of simple zeros on the critical line has lower limit greater than $86.688\%$ (resp. $81.530\%$).  We also prove a similar result for the family of holomorphic cusp forms on $\mathrm{SL}_2(\mathbb{Z})$.  Finally, we produce large proportions of distinct nontrivial zeros in these families.  The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section*{Introduction}

The zeros of the Riemann zeta function can be studied by counting pairs
at a prescribed distance, measured in units of the mean zero spacing.
Assuming the Riemann hypothesis, Montgomery~\cite[p.~181, equations (1)--(2)]{Mon73}
showed that the normalized Fourier statistic for the weighted pair correlation
tends to $|u|$ at fixed frequencies $0<|u|<1$. He conjectured that it tends
to $1$ for $|u|>1$ \cite{Mon73,Mon75}. The conjectured profile is
$\min(|u|,1)$ away from the origin. Access to a wider range of frequencies
gives finer information about pairs at small separation, including pairs
of occurrences at a multiple zero.

For an automorphic $L$-function there are two counts to distinguish:
simple zeros on the critical line and distinct zero locations anywhere
in the strip. Multiplicity gives extra pairs at zero separation. The
functional equation gives a different kind of pair by reflecting an
off-line zero across the critical line. To distinguish those contributions
without assuming a Riemann hypothesis for the functions under study,
we retain the complex zeros rather than replacing them by their ordinates.

Spectral averaging offers a different way to compute the resulting
pair statistic. The explicit formula expresses a sum over zeros in terms
of prime powers. Averaging its square over a spectral family makes the
Hecke coefficients accessible to trace formulas. The choice of average
then matters. Trace formulas give each form an arithmetic weight, whereas
the proportions below count every form once. Our aim is to bound the
natural proportions in windows that grow along with the spectral scale.

\subsection*{Full-height proportions}

We work at level one and count zeros of the completed standard
$L$-function in unitary normalization. In the Maa\ss{} family of degree
two, take a cuspidal Hecke--Laplace basis of both reflection parities on
$\SL_2(\Z)\backslash\mathbb H$, where $\mathbb H$ is the upper half-plane.
Retain the forms with $T\le t_F\le 2T$, where the Laplace eigenvalue is
$1/4+t_F^2$ and the real parameter is chosen nonnegative. For the second
family, take all holomorphic Hecke cusp eigenforms for $\SL_2(\Z)$ in
even weights $T\le k\le 2T$, each normalized to have first Fourier
coefficient one.

In degree three, take a spherical cuspidal Hecke basis on
$\SL_3(\Z)\backslash\SL_3(\R)/\mathrm{SO}(3)$. Retain the forms whose
scaled Langlands parameters $\mu_F/T$ lie in a fixed compact set
$\Omega$ in the imaginary trace-zero plane. The set is permutation
invariant, disjoint from the walls $\mu_j=\mu_k$ for $j\ne k$, has
nonempty relative interior, and has boundary of planar measure zero.
It need not be invariant under negation. We count each basis element once
and count a distinct contragredient separately if it belongs to the same
region.

For a window $|\Im\rho|\le S$, the denominator is the sum over the
selected forms of the number of zeros counted with multiplicity. The
simple critical-line numerator counts only simple zeros on $\Re s=1/2$.
The distinct-location numerator counts each complex zero location once
\emph{within each form}. In degree $d$, write $\kappa_{d,\tau}$ and
$\kappa^{\rm d}_{d,\tau}$ for the respective lower limits of the ratios as
$T\to\infty$ at $S=T^\tau$, with the spectral family understood. At $S=T$
write $\kappa_d$ and $\kappa_d^{\rm d}$.

The arithmetic input concerns every Dirichlet character $\chi$, including
imprimitive characters and the character modulo one. Every zero of
$L(s,\chi)$ in $0<\Re s<1$ lies on $\Re s=1/2$. We also use nonvanishing
in $\Re s>1/2$, with the point $s=1$ excluded for the principal character.
We use the proof in \cite{Ser} for the two assertions in
Theorem~\ref{thm:dirichlet}. An independent check is documented in
\cite{Suth}. Subsection~\ref{sec:inputs} identifies the functions in
\cite{Ser} with the classical Dirichlet $L$-functions. We do not assume a
Riemann hypothesis for the standard $L$-functions in our spectral families.

Table~\ref{tab:full-height} summarizes Theorems~\ref{thm:main}
and~\ref{thm:holo} for the three families at $S=T$, without an additional
conductor cutoff. The two degree-two families have the same lower bounds,
although they use different trace formulas.

\begin{table}[htbp]
\centering\small
\caption{Strict lower bounds for the natural proportions at full height.}
\label{tab:full-height}
\begin{tabular}{@{}llrr@{}}
\hline
Theorem & Level-one family & Simple on the line & Distinct locations \\
\hline
\ref{thm:main} & Maa\ss{}, degree two, both parities & $>0.86688392$ & $>0.93375172$ \\
\ref{thm:main} & Spherical Maa\ss{}, degree three & $>0.81530203155$ & $>0.91315489908$ \\
\ref{thm:holo} & Holomorphic, all even weights & $>0.86688392$ & $>0.93375172$ \\
\hline
\end{tabular}
\end{table}

\subsection*{Shorter windows and analytic conductor}

In degree two the window may have height $T^\tau$ for any fixed
$0<\tau\le 1$. The lower bounds depend on the window through the single
parameter $B=1+\tau/2$. In degree three the same functions apply at
full height with $B=7/6$. These are the bounds that persist under the
conductor restriction.

For a bounded even probability density $f$ supported on $[-1/2,1/2]$,
the energy at bandwidth $b>0$ is
\begin{equation}\label{eq:intro-energy}
 C_b(f)=\frac1b\int f(v)^2\dd v
 +\iint\min(b|v-w|,1)f(v)f(w)\dd v\dd w.
\end{equation}
We use two densities, $f_{\mathrm{sc}}$ for the simple critical-line count
and $f_{\mathrm D}$ for the distinct count. Each is given by
$1+\sum_j\alpha_{\mathrm{cos},j}\cos(2\pi j v)$ on $[-1/2,1/2]$ and is zero
elsewhere. The coefficients are $\alpha_{\mathrm{cos},j}=10^{-6}\mathsf c_j$.
For $f_{\mathrm{sc}}$ the integers $\mathsf c_j$, in order, are
\[
 (122290,-45012,16241,1887,2711,3731,-5307,2982,-5153,5358),
\]
and for $f_{\mathrm D}$ they are
\[
 (193305,-23105,29166,13952,-21009,41052).
\]
Let $\beta_{j,F}$ denote the shifts in the standard archimedean gamma
factor written as a product of $\Gamma_{\R}(s+\beta_{j,F})$, with
$\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$. We use the zero-height analytic
conductor $\mathfrak C_F=\prod_j(1+|\beta_{j,F}|)$.

For the values of $B$ just specified, Theorem~\ref{thm:precise} gives
\begin{align*}
 \kappa_{d,\tau} &\ge \frac{2-0.004389B-C_B(f_{\mathrm{sc}})}{0.991278},\\
 \kappa^{\rm d}_{d,\tau} &\ge
 \frac{3.015083-0.037314B-C_B(f_{\mathrm D})}{1.960733}.
\end{align*}
The same bounds hold after imposing $\mathfrak C_F\le cT^d$ for a fixed
$c>0$ if the following sublevel set has positive natural spectral mass:
\[
\begin{array}{ll}
 \{u\in[1,2]:u^2\le c\} & \text{in the Maa\ss{} family of degree two},\\
 \{u\in[1,2]:u^2/4\le c\} & \text{in the holomorphic family},\\
 \{iu\in\Omega:|u_1u_2u_3|\le c\} & \text{in the spherical family of degree three}.
\end{array}
\]
Here $u$ is the scaled coordinate $t_F/T$ or $(k-1)/T$ in degree two, and
$iu$ is the scaled spectral parameter in degree three. The natural
spectral measure is proportional to $u\dd u$ in degree two and to
$\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2$, with $u_3=-u_1-u_2$, in degree three.
The proof of Theorem~\ref{thm:precise} identifies these sublevel sets
from the limit of $\mathfrak C_F/T^d$ and the measures of
Lemmas~\ref{lem:adj-two} and~\ref{lem:adj-three}. In particular, the
cutoff in degree three restricts the original region $\Omega$; it does
not replace the regularity condition on that region.

\subsection*{Method of proof}

The finite-dimensional argument uses the reflection symmetry within each
standard $L$-function. Under $z=(\rho-1/2)/i$, reflection across the
critical line becomes conjugation. Weighting exponential vectors attached
to $z$ and pairing them with the vectors at $\bar z$ gives a self-adjoint
finite-rank operator. Its first trace measures the number of occurrences.
Its quadratic trace controls how these occurrences can be distributed
among simple real sites, repeated real sites, and nonreal conjugate pairs.
An inertia inequality gives bounds for both zero counts. Clipped Gram
inequalities for small groups of real sites use their spacing to
strengthen the conversion from energy to proportions.

The second trace can be estimated before removing the harmonic weights.
In the explicit formula, the Kronecker diagonal of the spectral trace
produces the density $|u|$ in the frequency variable. The signed
prime-pair contribution subtracts the excess $(|u|-1)_+$ in the
transition range. The density that remains is $\min(|u|,1)$, which gives
the second integral in \eqref{eq:intro-energy}. Thus an estimate for the
absolute size of the entire off-diagonal would not give the same bounds:
the sign of the main term matters. In degree three the long Weyl element
and the means of primes in residue classes are central to this
calculation. The local full-height spherical estimate reaches each fixed
bandwidth $b<4/3$ on compact regular smooth spectral supports, provided the scaled height interval stays a fixed positive distance from
the imaginary parts of the scaled spectral parameters and from their
negatives. This separation must hold uniformly on a fixed enlargement of
the support that stays away from the Weyl walls
(Theorem~\ref{thm:full-height-spherical-energy}). It is a hypothesis of the
local smooth estimate, not of the sharp-family bounds.

To recover natural counting, we approximate the adjoint value that
inverts the harmonic weight by polynomials in finitely many Hecke
coefficients. These polynomials can be inserted in the trace estimates.
The approximation is applied after the energy estimate has been
converted to a bounded zero proportion. Uniform zero counts then pass
from these smooth natural averages to ratios of sharp sums. For the spherical family, one can omit short neighborhoods of the
spectral shift ordinates on each spectral cell. Their total contribution
to the zero count tends to zero as a proportion when the cells are
refined. Thus the sharp count uses the full height window.

\subsection*{Relation to previous work}

Rudnick and Sarnak~\cite[Theorem~1.1]{RS} obtained the sine-kernel
determinantal limit for smoothed $n$-level correlations of the nontrivial
zeros of a fixed cuspidal $L$-function on $\GL_m/\mathbb Q$. Their tests
are symmetric, invariant under common translation and rapidly decreasing
on the sum-zero hyperplane (conditions TF~1--3). They also require
Fourier support in $\sum_j|\xi_j|<2/m$ and take the height smoothing to
be the Fourier transform of a smooth compactly supported function.
The theorem assumes their prime-power Hypothesis~H~\cite[(1.7)]{RS}
when $m>3$. The sharp ordinate limit requires in addition the Riemann
hypothesis for the $L$-function in question~\cite[Theorem~1.2]{RS}.
We instead use a spectral average to study frequencies beyond the
slope change at $|u|=1$.

Test functions turn correlation information into lower bounds for zero
proportions. Chirre, Gon\c{c}alves and de Laat~\cite{CGdL} used
positive Fourier tests and semidefinite bounds to convert information
about zeta zeros into quantitative pair-correlation estimates.

For the Riemann zeta function, Youness Lamzouri~\cite[Theorem~1.1]{Lam}
gave a new proof of the bounds obtained in~\cite{Claude} and verified by
Alp\"oge and Furman~\cite{AF}. Without assuming the Riemann hypothesis,
he showed that the lower limiting proportions of simple zeros on the
critical line and of distinct zeros exceed $67.25\%$ and $83.62\%$,
respectively. Lamzouri replaced the finite-dimensional matrix argument
by a Hilbert space inequality~\cite[Proposition~2.1]{Lam} and applied
the unconditional pair-correlation theorem of Baluyot, Goldston,
Suriajaya and Turnage-Butterbaugh~\cite{BGSTB}.

In the spectral families considered here we use a finite-rank operator
for the weighted zeros. The local Gram inequalities for
Theorem~\ref{thm:precise} use the coefficient choices of
Knausg{\aa}rd~\cite[Propositions~3.3 and~5.3 and Appendix~A]{Kna}.

The fixed-form and twist-aspect results address different averages.
Hafner \cite{Haf83,Haf87} studied critical-line zeros for individual
holomorphic and Maa\ss{} cusp forms. Conrey and Ghosh \cite{CG88} proved a
power lower bound for simple zeros of the Ramanujan $\tau$-Dirichlet
series. De Faveri \cite[Theorems~1.1 and~1.2]{dF} gave power lower bounds for
simple zeros of fixed holomorphic newforms, including an improved
exponent at level one. For a closer comparison in the weight aspect,
Cantillo~\cite[Theorem~2.3.1]{Can} counts critical-line zeros with
multiplicity using harmonic weights. At weight scale $K$, his theorem
applies to height windows $|\Im\rho|\le H_{\mathrm{Can}}$ with
$(\log\log K)^A\le H_{\mathrm{Can}}=o(K)$ for $A$ sufficiently large.
In degree three, Conrey, Kwan, Lin and Turnage-Butterbaugh
\cite[Corollary~1.1]{CKLT} fix a self-dual cuspidal automorphic
representation $\Pi$ of $\mathrm{PGL}_3(\mathbb A_{\mathbb Q})$ with
arithmetic conductor $\mathfrak q_\Pi$. They state a critical-line
proportion of at least $1/9-O(\varepsilon)$ up to height
$Q_{\mathrm{tw}}^\varepsilon$ for its twists by primitive Dirichlet
characters whose moduli are at most $Q_{\mathrm{tw}}$ and coprime to
$\mathfrak q_\Pi$. For the same fixed $\Pi$, the dyadic average in
\cite[Corollary~1.13, equation~(1.40)]{CKLT} assigns weight
$2/\varphi^*(q)$ to each even primitive character modulo $q$ with
$Q_{\mathrm{tw}}<q<2Q_{\mathrm{tw}}$ and $(q,\mathfrak q_\Pi)=1$.
Here $\varphi^*(q)$ counts all primitive characters modulo $q$, and the
common factor $2$ cancels in the ratio, leaving weight $1/\varphi^*(q)$
for each included character. The numerator counts critical-line zeros
with multiplicity. In contrast, we vary the forms themselves, give them
equal weight, and impose sharp cutoffs in spectral parameter and height.

The analytic inputs also have precedents in the study of spectral
families. The Kuznetsov and Petersson formulas \cite{Kuz,Pet} provide the
degree-two spectral averages. Iwaniec, Luo and Sarnak \cite{ILS} use
trace formulas for low-lying zeros of holomorphic families, with a
Dirichlet prime estimate entering their analysis of longer sums. In
degree three, Buttcane's trace and kernel formulas \cite{But,ButPS}
give the signed Weyl terms. We use Blomer and Buttcane's decomposition
of long Weyl Kloosterman sums and their spectral large sieve \cite{BB},
as well as their support estimates for the transforms \cite{BBSub}.
Buttcane and Zhou remove adjoint weights to prove the unweighted
Plancherel limit at a fixed prime \cite[arXiv:1611.01253v1, Theorem~1.1
and Section~3]{BZ}. For their cuspidal trace estimate we use the journal edition
\cite[Theorem~3.3, journal edition]{BZ}. The Mellin identities for our
signed prime-pair calculation come from the preprint's long Weyl kernel
\cite[arXiv:1611.01253v1, Section~4.1]{BZ}. In our removal of the adjoint
weight the observable is a bounded zero-counting ratio on a growing
height window, rather than a fixed-prime statistic.

\subsection*{Conventions and organization}

All $L$-functions are unitary, and all Hecke eigenvalues are in arithmetic
normalization. Sections~\ref{sec:maass} and~\ref{sec:holomorphic} state
Theorems~\ref{thm:main} and~\ref{thm:holo} for the sharp spectral sets.
Section~\ref{sec:quantitative} proves Theorem~\ref{thm:precise}, including
the conductor cutoff. Section~\ref{sec:improvements} proves
Theorems~\ref{thm:main} and~\ref{thm:holo}, first for both degree-two
families and then for the two degree-three counts.
The appendices supply the trace formulas, moment estimates, finite
inequalities and numerical certificates used in these proofs.

\section{Maa\ss{} cusp forms}\label{sec:maass}

We bound the proportions of simple critical-line zeros and distinct zero
locations in two level-one Maa\ss{} families. Throughout, we use unitary
$L$-functions and arithmetically normalized Hecke eigenvalues, independently
of the norm of the form.

For degree two, fix an orthonormal basis of cuspidal Hecke--Laplace
eigenfunctions on $\SL_2(\Z)\backslash\mathbb H$ containing both reflection
parities. Write the Laplace eigenvalue of $F$ as $1/4+t_F^2$, with $t_F\ge0$
when $t_F$ is real. For $T>2$, the family consists of the basis elements with
$t_F/T\in[1,2]$.

For degree three, fix a Hecke basis of spherical cusp forms on
$\SL_3(\Z)\backslash\SL_3(\R)/\mathrm{SO}(3)$. The spectral parameters
$\mu_F=(\mu_{1,F},\mu_{2,F},\mu_{3,F})$ satisfy $\sum_j\mu_{j,F}=0$, with
archimedean factor $\prod_j\Gamma_{\R}(s-\mu_{j,F})$, where
$\Gamma_{\R}(s)\coloneqq\pi^{-s/2}\Gamma(s/2)$. Fix a permutation-invariant
compact subset $\Omega$ of the imaginary trace-zero plane, disjoint from
the walls $\mu_j=\mu_k$ for $j\ne k$. Assume that $\Omega$ has nonempty
relative interior and that its boundary has planar measure zero. For $T>2$
we retain the basis elements with $\mu_F/T\in\Omega$. Each basis element is
counted once, regardless of the ordering of its parameters. A contragredient
distinct from $F$ is counted separately if it satisfies the same spectral
condition. The set $\Omega$ need not satisfy $-\Omega=\Omega$.

For either family of degree $d$, write $\mathcal F(T)$ for the selected
basis elements. Let $N(S,F)$ be the number of zeros of the completed standard
$L$-function with $|\Im\rho|\le S$, counted with multiplicity. In the same
window, let $N_0(S,F)$ count the simple zeros on the critical line and let
$N_{\rm d}(S,F)$ count distinct complex zero locations. The latter count is
taken separately for each form. At height $S=T^\tau$ we use the natural
proportions
\[
\begin{aligned}
\kappa_{d,\tau}
  &\coloneqq \liminf_{T\to\infty}
    \frac{\sum_{F\in\mathcal F(T)}N_0(S,F)}
         {\sum_{F\in\mathcal F(T)}N(S,F)},\\[3pt]
\kappa^{\rm d}_{d,\tau}
  &\coloneqq \liminf_{T\to\infty}
    \frac{\sum_{F\in\mathcal F(T)}N_{\rm d}(S,F)}
         {\sum_{F\in\mathcal F(T)}N(S,F)}.
\end{aligned}
\]
At full height, $\tau=1$, we abbreviate these to $\kappa_d$ and
$\kappa_d^{\rm d}$.

\begin{headline}\label{thm:main}
For the two level-one Maa\ss{} families just defined, at height $S=T$
and without an additional conductor cutoff, the natural proportions satisfy
\[
\begin{aligned}
\kappa_2 &> 0.86688392, & \kappa_2^{\rm d} &> 0.93375172,\\
\kappa_3 &> 0.81530203155, & \kappa_3^{\rm d} &> 0.91315489908.
\end{aligned}
\]
\end{headline}

The degree-two proof in Subsection~\ref{sec:gram} treats both reflection
parities together. The two degree-three bounds use different tests.
Subsection~\ref{sec:simple-improvement} proves the simple-zero assertion,
and Subsection~\ref{sec:distinct-improvement} proves the distinct-location
assertion for every allowed $\Omega$. The separation from the spectral
shifts needed in the local estimates imposes no further condition on
$\Omega$: the proof omits intervals only when bounding the numerator
from below and keeps the full occurrence count in the denominator.

\section{Holomorphic cusp forms}\label{sec:holomorphic}

The second main theorem gives the same degree-two bounds when the
weight varies instead of the Laplace eigenvalue.

\begin{headline}\label{thm:holo}
Let $\mathcal F(T)$ consist of the holomorphic Hecke cusp eigenforms for
$\SL_2(\Z)$, normalized to have first Fourier coefficient one, in all even
weights $k$ with $k/T\in[1,2]$. At height $S=T$, without an additional
conductor cutoff, the natural proportions of Section~\ref{sec:maass} satisfy
\[
\kappa_2>0.86688392,\qquad \kappa_2^{\rm d}>0.93375172.
\]
\end{headline}

Subsection~\ref{sec:gram} proves Theorem~\ref{thm:holo} together with
the degree-two part of Theorem~\ref{thm:main}. In place of the Maa\ss{}
trace, the proof uses the Petersson trace over all even weights from
Subsubsection~\ref{sec:signed-holo}. The Petersson estimate holds for
every fixed $0<b<3/2$ without a signed height-separation condition.

The smooth tests use $(k-1)/T$, whereas membership is prescribed by $k/T$.
The two coordinates differ by $1/T$. For sufficiently large $T$, an inner
cutoff supported a fixed positive distance inside $[1,2]$ in the smooth
coordinate is supported on family members. An outer cutoff equal to one
on a fixed neighborhood of $[1,2]$ covers all members. These are the
membership brackets in Lemma~\ref{lem:transfer}. The proof passes to
the stated weight interval before letting $b\uparrow 3/2$.

\section{Quantitative bounds for height windows and conductor cutoffs}\label{sec:quantitative}

We prove the height-dependent bounds by estimating a quadratic statistic of the zeros. A finite inequality gives bounds for the local proportions, which we then pass from harmonic to natural averages and from smooth cutoffs to sharp families.

Put $S=T^\tau$, $L=d\log T$, $M=SL/(2\pi)$, $z_\rho=(\rho-1/2)/i$, and $N_F=N(S,F)$. In each degree-two family we fix $0<\tau\le1$ and take $B=1+\tau/2$. In degree three we take $\tau=1$ and $B=7/6$. For an even bounded probability density $f$ supported on $[-1/2,1/2]$, let

\[
C_b(f)=\frac1b\int_{\mathbb R} f(v)^2\dd v
 +\iint_{\mathbb R^2}\min(b|v-w|,1)f(v)f(w)\dd v\dd w,\qquad b>0.
\]

Let $f_{\mathrm{sc}},f_{\mathrm D}$ denote the two fixed densities specified by their coefficient lists in Subsection~\ref{sec:conversion}. The resulting lower-bound functions are

\[
c_{\mathrm{sc}}(b)=\frac{2-.004389b-C_b(f_{\mathrm{sc}})}{.991278},\qquad
c_{\mathrm D}(b)=\frac{3.015083-.037314b-C_b(f_{\mathrm D})}{1.960733}.
\]

\begin{quantitative}\label{thm:precise}
For each of the two families of Theorem~\ref{thm:main} and the family of Theorem~\ref{thm:holo}, in the height ranges just stated,

\[
\kappa_{d,\tau}\ge c_{\mathrm{sc}}(B),\qquad \kappa^{\rm d}_{d,\tau}\ge c_{\mathrm D}(B).
\]

These bounds also hold when the original spectral condition is intersected with $\mathfrak C_F\le cT^d$, where $\mathfrak C_F=\prod_j(1+|\beta_{j,F}|)$ for the standard gamma shifts $G_F(s)=\prod_j\Gamma_{\mathbb R}(s+\beta_{j,F})$, for fixed $c>0$ whenever the limiting sublevel region has positive mass (Subsection~\ref{sec:sharp}). In degree three the restriction to $\Omega$ remains in force.
\end{quantitative}

Write $D_F\coloneqq L(1,F,\mathrm{Ad})>0$ and fix a nonzero,
nonnegative smooth spectral cutoff $h$ of compact support. In degree
two set $h_F\coloneqq h(t_F/T)$ on the real Maa\ss{} spectrum, with
$h_F=0$ otherwise, and $h_F\coloneqq h((k-1)/T)$ in the holomorphic
family. In degree three set $h_F\coloneqq h(\mu_F/T)$ on the tempered
spherical spectrum and $h_F=0$ at nontempered parameters. The degree-three
cutoffs and their enlargements are Weyl invariant and compactly supported
in the regular imaginary plane. Let $\mathbb E_h$ denote expectation for
the probabilities proportional to $h_F/D_F$ over the full basis of the
given type, before imposing sharp spectral membership. In the holomorphic
family we recover the condition $k\in[T,2T]$ by bracketing in $(k-1)/T$.

An allowed polynomial $P$ is a fixed real polynomial at finitely many primes, nonnegative on the cuspidal and relevant continuous spectra, even in each local eigenvalue in degree two, and of positive limiting harmonic mean. We write $\mathbb E_{h,P}U=\mathbb E_h(PU)/\mathbb E_hP$. For the full traces we normalize by the identity coefficient rather than by the realized cuspidal mass.

\subsection{Analytic and counting inputs}\label{sec:inputs}

The zero counts use the archimedean factors of the standard $L$-functions, while the prime estimates depend on a separate Dirichlet input.

Let $L(s,F)$ be the level-one standard $L$-function in unitary
normalization. Write $\Lambda_F(s)\coloneqq G_F(s)L(s,F)$ for the
completed standard $L$-function and $\varepsilon_F$ for its root number.
The cuspidal theorem of Godement--Jacquet \cite[Theorem~13.8]{GodJac}
gives entire continuation of the completion, boundedness in fixed
vertical strips, and the dual functional equation. Absolute convergence
of the Euler logarithm on $\Re s>1$ follows from Jacquet--Shalika
\cite[Theorem~5.3, proof, equation~(5), and Remark~5.4]{JacSha} with the
trivial degree-one tensor factor. The finite Euler factors are unramified,
and the central character is trivial. Unitarity identifies the inverse
Satake multiset with the conjugate multiset. Thus conjugation of the
coefficients and gamma parameters identifies the completion of
$\widetilde F$ with $\overline{\Lambda_F(\bar s)}$. The dual functional
equation takes the form
\[
\Lambda_F(s)=\varepsilon_F\overline{\Lambda_F(1-\bar s)}.
\]
It gives the symmetry $\rho\mapsto1-\bar\rho$ within each form, without
requiring self-duality in degree three.

The order bound and zero strip in Lemma~\ref{lem:count} follow from these facts. For each fixed form, absolute convergence bounds the series on $\Re s\ge2$, where Stirling's formula gives the completion bound $\exp(O_F((1+|s|)\log(2+|s|)))$. Boundedness in $-1\le\Re s\le2$ and the functional equation for $\Re s\le-1$ extend the bound globally, so the order is at most one. On $\Re s>1$ the Euler logarithm converges absolutely and the gamma factors are finite and nonzero. There are no completed zeros there, and reflection excludes zeros on $\Re s<0$. Hence the completed zeros lie in $0\le\Re s\le1$.

The Satake bounds in the three families are $p^{7/64}$, $1$, and $p^{5/14}$, respectively. The first is due to Kim and Sarnak \cite[Appendix~2]{Kim}; see also \cite[Theorem~1]{BlBr}. The second is Deligne's bound for primitive holomorphic eigenforms \cite[Theorem~(8.2)]{Del} in the unitary normalization of Iwaniec--Luo--Sarnak \cite[Section~2]{ILS}. For the third we use Blomer--Brumley \cite[Theorem~1]{BlBr} for unitary cuspidal $\mathrm{GL}_n$ over a number field, at finite unramified places with $n=3$ and $K=\mathbb Q$. No zero-location statement inside the strip is used for these standard $L$-functions.

\begin{lemma}\label{lem:count}
On each fixed compact spectral support of Sections~\ref{sec:maass}--\ref{sec:quantitative} (also the fixed outer collars in the same scaled coordinates), for $s_{\mathrm{re}}=1/2,2$ put $\mathcal D_F(t;s_{\mathrm{re}})=2\Re(G'_F/G_F)(s_{\mathrm{re}}+it)$, with $G_F$ the standard gamma factor. Then

\[
|\mathcal D_F(t;s_{\mathrm{re}})|\ll\log(2+T+|t|),\qquad
\int_{-S}^{S}|\mathcal D_F(t;s_{\mathrm{re}})-L|^2\dd t\ll S .
\]

For an interval $I\subset[-1,1]$, let $N_I(F)$ count completed standard zeros $\rho$ with $\Im\rho/S\in I$, with multiplicity. Uniformly in the location of each fixed interval, $N_I(F)=|I|M+O(S+\log^2 T)$, and the global unit-band count at height $t$ is $O(\log(2+T+|t|))$. In particular $N_F=2M+O(S)$. For $H\in C_c^\infty(I^\circ)$ real, $0\le H\le1$, equal to one on $I_{\varepsilon_{\mathrm{trim}}}=[a_0+\varepsilon_{\mathrm{trim}} |I|,a_1-\varepsilon_{\mathrm{trim}}|I|]$ for $I=[a_0,a_1]$, $0<\varepsilon_{\mathrm{trim}}<1/4$, the weights constructed in Subsection~\ref{subsec:height-zero-weights} have $w_{\bar z}=\overline{w_z}$ and $\sum_{\Re z/S\in I} w_z=M\int H+o(M)$, with multiplicity.
\end{lemma}

\begin{proof}
The Maa\ss{} counting argument is also given in Subsection~\ref{subsec:uniform-zero-count}. In degree two the Maa\ss{} gamma factors are $\Gamma_{\mathbb R}(s+a\pm it_F)$ with $a=0,1$. In degree three they give $\prod_j\Gamma_{\mathbb R}(s-\mu_{j,F})$ on the tempered plane. For $\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$, Stirling's formula on the lines $s_{\mathrm{re}}=1/2,2$ gives a contribution $\log(2+|t-t_0|)+O(1)$ to $\mathcal D_F$ for each shift ordinate $t_0$. In the holomorphic case $G_F(s)=2(2\pi)^{-s-(k-1)/2}\Gamma(s+(k-1)/2)$ gives $2\log(k+|t|)+O(1)$. These formulas prove the global bound. They also give a pointwise $O(1)$ difference from $L$ when $k\asymp T$ and $|t|\le S$, or for degree-two Maa\ss{} forms with $\tau<1$, $t_F\asymp T$, and $|t|\le S$.

In the remaining cases $S=T$. Put $t=Tv$ and consider each squared logarithmic error in the form $\log^2(2/T+|v-a_*|)$, where $a_*$ is in a fixed bounded interval. On $|v-a_*|\le1$ the integrand is bounded by $C(1+\log^2|v-a_*|)$, whose integral is uniformly bounded. On the complement it is bounded pointwise. Rescaling the integral gives the claimed $L^2$ bound, even when the height interval meets a shift.

To count the zeros, center the Hadamard product of genus at most one at $1/2$ and factor out any central zero. The exponential's logarithmic derivative has zero real part at the center by the functional equation. The real parts of the compensators $1/(\rho-1/2)$ cancel in reflected pairs; outside any fixed neighborhood of the center their real parts converge absolutely by bounded real parts of the zeros and the order bound. At $2+it$ this gives

\[
\sum_{\rho=\beta+i\gamma}\frac{2-\beta}{(2-\beta)^2+(t-\gamma)^2}
=\tfrac12\mathcal D_F(t;2)+O(1),
\]

where the $O(1)$ is from the absolutely convergent logarithmic derivative of the Euler product (the stated Satake exponents are $<1$). Each zero within a unit of $t$ gives a positive term bounded below, proving the global band estimate.

Integrate the identity over $[A,C]=SI$. For $\gamma\in[A,C]$ the difference of the integral of its Poisson kernel from $\pi$ is bounded by $O((1+|\gamma-A|)^{-1}+(1+|\gamma-C|)^{-1})$. For $\gamma$ outside, up to distance $3S$ from the endpoints, bound its integral by $O((1+\operatorname{dist}(\gamma,[A,C]))^{-1})$. The unit-band estimate gives $O(\log^2 T)$ for the sum of these errors, including zeros at the endpoints. For more remote ordinates use $O(S/(1+|\gamma|)^2)$; the unit-band sum is $O(\log(2+T))$ since $S\ge1$ and $|\gamma|\gg S$. On the gamma side Cauchy--Schwarz gives $\int_A^C\mathcal D_F(t;2)\dd t=L(C-A)+O(S)$. Hence $\pi N_I=\tfrac12 L(C-A)+O(S+\log^2 T)$. For fixed $\tau>0$ the logarithmic error is absorbed in $O(S)$.

Partial summation gives $\sum H(\Re z/S)=M\int H+O_H(S+\log^2 T)$.
We use the Fourier convention
\[
\widehat g(r)\coloneqq\int_{\mathbb R}g(v)e^{-2\pi irv}\dd v.
\]
For the height test, multiply $\widehat H(r)$ by
$\chi_{\mathrm{ht}}(r/S^\varepsilon)$, where $\chi_{\mathrm{ht}}$ is
smooth, even, real, supported in $[-2,2]$, and equal to one near zero.
The inverse transform of this product defines an entire function
$H^\sharp$. Since $\widehat H$ is Schwartz, $H^\sharp$ differs from $H$
on the real axis by a Schwartz error of arbitrarily high power of
$S^{-1}$. For $|\Im(z/S)|\le 1/(2S)$, differentiation of the inverse
integral gives $H^\sharp(z/S)-H^\sharp(\Re z/S)=O_H(S^{-1})$:
on $|r|\le 2S^\varepsilon$ the inverse exponential has absolute value at
most $e^{4\pi S^{\varepsilon-1}/2}\ll1$.

The actual weights retain $H^\sharp(z/S)$ at nonreal $z$, take the value one at real points with $z/S\in I_{\varepsilon_{\mathrm{trim}}}$, and clip to $[0,1]$ at all other real points. Clipping cannot increase the distance to $H$, and the assigned value in the core agrees exactly with $H$. The total change from the real sum is therefore $O_H(S^{-1}N_I)$. Reality of the test and zero symmetry give $w_{\bar z}=\overline{w_z}$. This proves the trace assertion.
\end{proof}

The prime calculation uses Weil's explicit formula for strip-holomorphic tests of rapid horizontal decay (\cite[Chapter~5]{IK}; see also \eqref{eq:weil}). The test $H^\sharp(t/S)e^{iLut}$ has that decay on fixed strips and a compactly supported Fourier transform. At $p^a$ the logarithmic derivative coefficient is $\log p\sum_j\alpha_j^a$, with its conjugate on the reflected side. The Fourier term carries the coefficient $1/(2\pi)$, and the transform is evaluated at $\log(p^a)/(2\pi)$. We use the classical prime number theorem $\sum_{p\le x}\log p\sim x$ for the Kronecker term.

Lemma~\ref{lem:support-18} uses the strip and unit counts of Lemma~\ref{lem:count} to replace the clipped local sum by the entire-test sum, with rapid error uniform for $u$ in fixed bounded sets. This replacement is distinct from the trace asymptotic in Lemma~\ref{lem:count}. Lemma~\ref{lem:support-19} then gives the shifted height inner product. The spectral estimates for that inner product are established separately.

The Dirichlet premise consists of the following open-strip and half-plane statements. We take them from \cite{Ser} in the form specified below.

\begin{theorem}[\cite{Ser}]\label{thm:dirichlet}
Let $k\ge1$ be an integer, let $\chi$ be any complex Dirichlet character modulo $k$, and let $s\in\mathbb C$. For the classical continued Dirichlet $L$-function,
\begin{align}
0<\Re s<1,\quad L(s,\chi)=0 &\quad\Longrightarrow\quad \Re s=\tfrac12,\label{eq:dirichlet-strip}\\
\Re s>\tfrac12,\quad (\chi\text{ nonprincipal or }s\ne1) &\quad\Longrightarrow\quad L(s,\chi)\ne0.\label{eq:dirichlet-half-plane}
\end{align}
The assertions allow nonprimitive characters and the character modulo one. Both statements hold at every height.
\end{theorem}

\begin{proof}
Both assertions are proved in \cite{Ser} and independently checked in
\cite{Suth}. The open-strip statement covers all characters, and
\cite{Ser} also gives its specialization to primitive characters. The
exception at $s=1$ for the principal character occurs only in the
half-plane statement. Both statements and the primitive specialization
are reproduced in \cite[``The statements'']{Suth}.

To identify the $L$-function in those statements, we start with its
Hurwitz-zeta expression
$k^{-s}\sum_{a=1}^k\chi(a)\zeta(s,a/k)$, where $\zeta(s,x)$ is the Hurwitz
zeta function~\cite{DirichletContinuation}. For $\Re s>1$, expansion of
the absolutely convergent Hurwitz series and grouping by residue classes gives
\begin{equation}\label{eq:dirichlet-continuation}
k^{-s}\sum_{a=1}^k\chi(a)\zeta(s,a/k)=\sum_{n\ge1}\frac{\chi(n)}{n^s},
\qquad \Re s>1.
\end{equation}
The Hurwitz zeta function has a simple pole at $1$ with residue one.
For nonprincipal $\chi$, the sum of the residues in the Hurwitz expression
vanishes because $\sum_{a=1}^k\chi(a)=0$. Thus the classical continuation
has a removable singularity there. The function used in \cite{Ser} is
itself holomorphic on $\mathbb C\setminus\{1\}$, and it is entire for
nonprincipal $\chi$ \cite{DirichletContinuation}. By
\eqref{eq:dirichlet-continuation} and the identity theorem the two functions
agree off $1$. For nonprincipal $\chi$ they also agree at $1$ by continuity.
This identifies them on both domains in \eqref{eq:dirichlet-strip} and
\eqref{eq:dirichlet-half-plane}. At $k=1$ the formula gives $\zeta(s)$.
\end{proof}

Every character modulo $c$ used in the discrepancy estimate is induced
by a primitive character of conductor $f\mid c$. Taking $k=f$ in
\eqref{eq:dirichlet-strip} locates the open-strip zeros of that primitive
$L$-function, including at conductor one and at all translated ordinates.
In reducing to the primitive character, we omit the extra Euler factors
at primes dividing $c$ but not $f$ and account separately for their
finite prime contributions.

The strip boundaries are treated through nonvanishing and the functional
equation. The half-plane assertion \eqref{eq:dirichlet-half-plane} gives
nonvanishing on $\Re s=1$ apart from the principal pole. The primitive
functional equation then gives nonvanishing of the completed function
on $\Re s=0$ away from the reflected pole. A pole of the parity gamma
factor forces a trivial zero of the uncompleted function wherever the
completed function is regular and nonzero. The conductor-one poles enter
the explicit formula separately.

Helfgott gives the explicit formula in \cite[Lemma~9.1.1 and
equation~(9.4)]{Helfgott} and the absolute-height counts in
\cite[equations~(9.25)--(9.26)]{Helfgott}. Differences of those counts
bound translated unit bands without assuming symmetry of the ordinates
for complex characters. Lemma~\ref{lem:support-9} uses these inputs to
give normalized character discrepancy $O(\log^2(2T+|t|))$ and additive
squared norm $O(c\log^4(2T+|t|))$ for polynomially bounded modulus $c$
and prime scale $X$, a fixed smooth test of compact support in $(0,\infty)$,
and an arbitrary real twist $t$. The signed product estimates in
Appendices~\ref{app:maass-pairs}, \ref{app:petersson-pairs},
and~\ref{app:spherical-pairs} and in the extended
spherical analyses, combine this individual character bound with
additional trace and averaging arguments. No zero-location hypothesis
on the standard automorphic $L$-functions is used.

\subsection{Signed trace estimates and local energy}\label{sec:signed}

We separate the full trace estimate for the signed prime blocks from the
cuspidal moment bounds used in the energy calculation. We write
\[
 \Kl_2(m,n;c)\coloneqq\sum_{a\bmod c}^{*}
 \exp\bigl(2\pi\ii(ma+n\bar a)/c\bigr)
\]
for the classical Kloosterman sum, where the star restricts $a$ to units and
$\bar a$ is its inverse modulo $c$. We write $\Kl_3$ for the long Weyl
Kloosterman sum, in the convention of Lemma~\ref{lem:support-13}.

At each unramified prime, $\lambda(p^j)=h_j(\alpha)$, where $h_j$ is the complete symmetric polynomial of degree $j$ in the Satake parameters. The constant and the monic even-degree $h_{2j}$ span the even polynomials in the degree-two eigenvalue. In degree three the elementary symmetric functions are $\lambda(p),\overline{\lambda(p)},1$; $A(1,n)=\lambda(n)$ and $A(n,1)=\overline{\lambda(n)}$. The Pieri identity gives the span by products of ordinary and dual complete symmetric functions: at a prime with highest-weight indices $(a,b)$, $h_a(\bar\alpha)h_b(\alpha)-h_{a-1}(\bar\alpha)h_{b-1}(\alpha)$ is the corresponding irreducible character, with $h_{-1}=0$. Multiplying over primes gives the $\lambda(r^2)$ or $\overline{\lambda(l_1)}\lambda(l_2)$ expansion, respectively, and also the character basis for fixed-prime limits below. These polynomial identities also hold at the local parameters of the unitary Eisenstein spectrum. In Maa\ss{} degree two the continuous coefficient is $\eta_s(n)=\sum_{ab=n}(a/b)^{is}$; $\eta_s(p)=p^{is}+p^{-is}$.

The signed estimate needed for the transition range is the following formula for the \emph{full} prime block. In degree two take $0<\Delta<\tau$ and in degree three take $0<\Delta<1/2$. The fixed transition margin $\varepsilon_{\mathrm{tr}}>0$ and the positive exponent $\varepsilon$ for the height shift are taken sufficiently small in these strict ranges. The full trace entry minus its Kronecker term is $\mathcal R_{\mathrm{off}}(p,q)$, including on $p=q$. For $T^{d-\varepsilon_{\mathrm{tr}}}\le X\ll T^{d+\Delta}$, compact smooth comparable-prime cutoff $\mathcal A(p/X,q/X)$ from Subsection~\ref{subsec:pair-first-powers}, $H_\vartheta(v)=H(v)H(v+\vartheta/(SL))$, $|\vartheta|\le T^\varepsilon$, and either sign $\sigma$,

\begin{equation}\label{eq:main-1}
\begin{aligned}
&\sum_{p,q\notin\mathcal P}\frac{\log p\log q}{\sqrt{pq}}\mathcal A(p/X,q/X)\mathcal R_{\mathrm{off}}(p,q)
      \int H_\vartheta(v)(p/q)^{-i\sigma Sv}\dd v \\
&\qquad=-\iota \log^+(X/T^d)\int H_\vartheta(v)\dd v\int \mathcal A(x,x)\frac{\dd x}{x}
        +O((1+|\vartheta|)^C).
\end{aligned}
\end{equation}

Here $\mathcal P$ is the support in primes of the local indices, and $\iota=\mathbf1_{r=1}$ or $\mathbf1_{l_1=l_2}$. In addition to \eqref{eq:main-1}, the energy calculation uses the following inputs, in the normalizations stated below.
\begin{enumerate}[label=(\roman*)]
\item All full first-prime trace entries of polynomial length are polynomially bounded, before restricting to comparable primes. These bounds control the tails of the height localization.
\item The non-Kronecker full entries below the transition are rapidly decreasing in degree two. In degree three the bound for comparable primes in a common interval $[X,2X]$ is $O(T^{-2+\upsilon})$, for any fixed positive margin below $T^3$ and sufficiently small packet losses. This bound is used with the height localization, not in place of \eqref{eq:main-1} across the transition.
\item The cuspidal equal-index moments are uniformly bounded through $n\le T^{d+\Delta}$, and the fixed-index entries tend to the Kronecker value. These are cuspidal estimates and are not used to bound the full trace before subtraction.
\item In the Maa\ss{} families the positive analytic tests can be compared to the fixed smooth spectral cutoffs for nonnegative statistics with polynomial growth and controlled means. The comparison includes the trivial-index mass and uses a majorizing test on a fixed enlargement on which the signed height gaps still hold. For the holomorphic trace the smooth weight is already exact.
\end{enumerate}
We justify the inputs for each family separately.

\subsubsection{The degree-two Maa\ss{} trace}\label{sec:signed-maass}

The degree-two Maa\ss{} calculation uses both parities in the same Kuznetsov normalization.

Lemma~\ref{lem:support-11} (Buttcane--Khan \cite[Lemma~3.2, equation~(3.16)]{ButKhan}) has cusp weight $2\pi^2 H_T/(\Delta_TD_F)$, continuous coefficient $\pi/\Delta_T$, $\Delta_T/T^2\to2\int u h(u)\dd u$, and the same-sign Kloosterman $\Kl_2(m,n;c)$ with argument $4\pi\sqrt{mn}/c$. This normalization includes both parities. Let $\divisorcount(n)$ denote the number of positive divisors of $n$. The bound $|\eta_s(n)|\le\divisorcount(n)$
and the estimate $|1/\zeta(1+2it)|\ll\log(2+|t|)$ give
$O(T^{-1}\log^2 T)$ for the fixed-index continuous terms. For $|2t|\ge13$,
the reciprocal estimate follows from \cite[Corollary~5]{Leong} and complex
conjugation. For $|2t|\le13$, the reciprocal is bounded by compactness and
nonvanishing on $\Re s=1$ away from the pole at $1$; it extends holomorphically
across the pole with value zero there.

Lemma~\ref{lem:support-23} gives $O(T^{-1})$ uniformly, rapid decay for $1\le z\le T^{2-\delta}$ for any fixed $\delta>0$, and $O_A(T^{-A}z^{3/2})$ below one. With $|\Kl_2(m,n;c)|/c\le1$, sum over $c\le4\pi\sqrt{mn}$ and the convergent tail. If $\sqrt{mn}\le T^{2-\delta}$ the bound is rapid (reduce $\delta$ to absorb constants). In general the error is $O(T^{-1}\sqrt{mn})$, sufficient for polynomial growth but \emph{not} for a bounded long moment. For $\sqrt{mn}\le T^{2+\Delta}$ split instead at $c\asymp\sqrt{mn}/T^{2-\delta}$: the large-argument contribution is $O(T^{-1+\Delta+\delta})$, the rest rapid. Choose $\delta<1-\Delta$. In particular the error is $O(T^{-1/2})$ for $\sqrt{mn}\le T^{12/5}$ with $0<\delta<1/10$. The long equal-index bound follows for every $\Delta<\tau\le1$.

The signed estimate for the prime block comes from Appendix~\ref{app:maass-pairs}, which gives \eqref{eq:main-1} at $(r^2p,q)$ for every fixed $0<\Delta<\tau\le1$, with both signs, $p=q$ included, and negative coefficient relative to the identity coefficient of Lemma~\ref{lem:support-11}. The same-sign archimedean phase is the $-2u^2$ phase of Subsection~\ref{subsec:maass-two-means}, not the holomorphic phase. Its ingredients Lemma~\ref{lem:support-10} (the even mean-zero profile gives $-\tfrac12\mathbf1_{r=1}I(0)\log^+R_{\mathrm{tr}}$) and Subsection~\ref{subsec:maass-single-means} (stationary main term and differentiated bound) are applied in that block's coordinates. For outer collars the Gaussian estimates use fixed compact positive support, uniformly bounded away from zero, and the same separation from both signed height ranges on an enlargement; replacing the interval $(1,2)$ by such a support does not change these bounds. In particular every Gaussian-near-zero estimate remains rapid and all the integration-by-parts nonstationarity constants may depend on the fixed separation. At $\tau<1$ the separation is automatic for these supports. The $X=\sqrt2$ partition piece, which can contain $2$, belongs to the bounded-index rapid case after subtracting its exact diagonal, not to \eqref{eq:main-1}.

The Gaussian test can be compared with the given smooth cutoff. For $H_{h,T}$ in Lemma~\ref{lem:support-11}, convolution of the even extension of $h$ at rescaled width $T^{-1/2}$ (and its factor $t^2/T^2$ normalized as in Lemma~\ref{lem:support-11}) gives $H_{h,T}=h_F+o(1)$ uniformly on a fixed compact positive neighborhood $\mathcal U_{h}$ of the support. Take a fixed $g\ge0$ equal to one on $\mathcal U_{h}$, supported in a slightly larger separated compact set. Then $H_{g,T}\ge1/2$ on $\mathcal U_{h}$ for large $T$. The error for a nonnegative statistic on $\mathcal U_{h}$ is therefore bounded by $o(1)$ times its Gaussian-$g$ sum. Outside $\mathcal U_{h}$ the $h$ Gaussian has rapid decay at scaled distance bounded below, also for exceptional imaginary $t_F$ (with bounded imaginary part). These errors are negligible against polynomial statistics using the polynomial spectral counting and reciprocal $D_F^{-1}$ bounds in Appendix~\ref{sec:reduce}. Use the separately normalized $g$ trace for domination; its diagonal is $\asymp T^2$. For fixed indices the full Kronecker term and the fixed-index Eisenstein estimate give the cusp limits, including the constant one. Comparison therefore gives smooth harmonic mass $T^2\int u h(u)\dd u/\pi^2$ asymptotically.

\subsubsection{The all-even-weight Petersson trace}\label{sec:signed-holo}

The Petersson average uses the original smooth cutoff and includes both even congruence classes of the weight modulo four.

Lemma~\ref{lem:support-12}, with Iwaniec--Luo--Sarnak, journal Prop. 2.1, (2.7)--(2.9), (2.31), and Prop. 8.1, uses fixed-weight Petersson coefficient $2\pi^2/((k-1)D_F)$ for the level-one weight-$k$ Hecke basis. Multiplying by $((k-1)/T)h((k-1)/T)$ and dividing by $B_T=\sum_{\ell>0\,\mathrm{odd}}(\ell/T)h(\ell/T)$ gives exactly $2\pi^2 h_F/(TB_TD_F)$; $B_T/T\to\tfrac12\int u h(u)\dd u$ by the odd lattice Riemann sum. In the signed transform keep $i^{-k}$ and both congruence classes mod four. Lemma~\ref{lem:support-12} gives $O_j(T^{-1}\min(1,(z/T^2)^j))$. Below transition summing with $|S|/c\le1$ gives rapid errors for every fixed margin. For $\sqrt{mn}\ge T^2$, splitting at $c\asymp\sqrt{mn}/T^2$ gives $O(T^{-3}\sqrt{mn})$, by using $j>1$ in the tail. This gives both the polynomial bound and bounded long equal-index moments; up to $T^{12/5}$ the error is $O(T^{-3/5})$ (the same tail estimate works when the split is below $1$). There is no continuous term, and no packet-to-smooth comparison is needed. At trivial indices the identity yields harmonic mass $T^2\int u h(u)\dd u/(4\pi^2)$ asymptotically. These uses extend to any fixed compact support in $(0,\infty)$, as in the Poisson proof of Lemma~\ref{lem:support-12}: derivative estimates for the weight and the vanishing near zero are unchanged.

The signed Petersson calculation of Appendix~\ref{app:petersson-pairs} gives \eqref{eq:main-1} at $(r^2p,q)$ in this signed all-even normalization, including $p=q$ and both signs, for every fixed $0<\Delta<\tau\le1$. The $+u^2/2$ phase in that proof replaces the Maa\ss{} phase; there is \emph{no} height-separation requirement in the holomorphic block. The piece $X=\sqrt2$ is again covered by the rapid estimate at bounded indices. The continuous term is absent in the square as well.

\subsubsection{The spherical trace}\label{sec:signed-three}

The degree-three calculation uses a regular spectral packet and four signed long Weyl terms. We first match the arithmetic signs and the argument scale in the kernel formulas.

\begin{lemma}\label{lem:matched}
Consider the regular packets of Lemma~\ref{lem:support-25} centered at $T\omega$ with width $T^{1-\eta}$, and $m,n\asymp X$ at polynomial scale, in particular $m=l_1p,n=l_2q$ at fixed twists and comparable primes. The indices $m,n$ and all local twists are positive integers. Fix the polynomial index range and a requested power saving first. With sufficiently many fixed packet root zeros and suitable polynomial modulus truncation, the full trace at $\mathbf{m}=(m,1),\mathbf{n}=(n,1)$, with spectral product $A(\mathbf{n})\overline{A(\mathbf{m})}$, is $\mathbf1_{m=n}$ plus the sum of the four signed long terms in \eqref{eq:main-2}, up to an error with the prescribed saving (Lemma~\ref{lem:support-54}). For each long Weyl sign pair $\boldsymbol{\mathfrak s}=(\mathfrak s_1,\mathfrak s_2)\in\{\pm1\}^2$, the term is

\begin{equation}\label{eq:main-2}
\sum_{D_1,D_2\ll XT^{-2+O(\eta)}}
\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2n,m,1;D_1,D_2)}{D_1D_2}
\int \frac{K^0_{w_l}(-\mathfrak s_1y_1,-\mathfrak s_2y_2;\mu)}{|y_1y_2|}\dd\nu_{\omega,T}(\mu),
\end{equation}
Here $y_1=mD_2/D_1^2$, $y_2=nD_1/D_2^2$, and $\mathfrak s_i=\pm1$.

The probability measure $\nu_{\omega,T}$ is given by the identity term with packet and density $(256\pi^5)^{-1}\prod_{j<k}(u_j-u_k)\tanh(\pi(u_j-u_k)/2)\dd u_1\dd u_2$, $\mu=\ii u$, $u_3=-u_1-u_2$, divided by $\Delta_{\omega,T}\asymp T^{5-2\eta}$. In \eqref{eq:main-2} it may be smoothly restricted to a regular enlargement after polynomial truncation, with rapid error. The restriction need not be renormalized. The root coordinates on the spectral plane are
\[
 \nu_j\coloneqq(\mu_j-\mu_{j+1})/3\quad (j=1,2,3;\ \mu_4=\mu_1),
 \qquad \nu_1+\nu_2=-\nu_3.
\]
The signed Bessel representation and the four-sign Barnes sum below pertain to this same kernel and arithmetic indexing.
\end{lemma}

\begin{proof}
We apply Buttcane's trace formula \cite[Theorem~10(0) and equations (5)--(7), (19), (21), (26)]{But}, as in Lemma~\ref{lem:support-25} and Subsection~\ref{subsec:spherical-trace-formulas}. The test must be Weyl invariant, Schwartz and holomorphic in a fixed tube, and vanish at $\mu_i-\mu_j=\pm1$. The Weyl-summed Gaussian squared and the root product squared in Lemma~\ref{lem:support-25} satisfy these; the $k=0$ factors supply the required zeros. On the unitary spectrum $\mu\sim-\bar\mu$, so both unsquared factors are real, and the spectral measures weighted by the packet are nonnegative. All index coordinates are positive integers. With indices $(m,1),(n,1)$, the two sign arguments of the arithmetic version are $(-\varepsilon_2,-\varepsilon_1)=(\mathfrak s_1,\mathfrak s_2)$ while the signed arguments of $K^0_{w_l}$ are $(\varepsilon_2y_1,\varepsilon_1y_2)$. The $3/(2\pi)$ conversion from the spectral cusp term multiplies identity and long terms alike; the $1/(384\pi^4)$ density becomes $1/(256\pi^5)$ on the full plane, with no extra Weyl divisor. We divide by the identity mass in this normalization to obtain
\eqref{eq:main-2}. The identity coefficient $\Delta$ in Buttcane--Zhou
\cite[arXiv:1611.01253v1, Theorem~3.3]{BZ} has a different density
constant. Their $1/(64\pi^5)$ in the root coordinates $\nu$ becomes
$1/(192\pi^5)$ in the $u$-coordinates, since the absolute Jacobian of
$\Im\nu$ with respect to $u$ is $1/3$.

The comparison of the long kernels starts from the alternating Weyl sum. Put $P_\mu=\prod_{i<j}\sin(\pi(\mu_i-\mu_j)/2)$. Buttcane's kernel \cite[equation~(26)]{But} is $-1/(16\pi)$ times the alternating $J_{w_l}$ Weyl sum divided by $P_\mu$. Its Barnes expressions \cite[Section~4.6]{ButPS} have scale $4\pi^2|y_i|$ after division by $|y_1y_2|$. The $++$ coefficient is $8\prod_{i<j}\cos(\pi(\mu_i-\mu_j)/2)$. For $+-, -+, --$, pair the even permutations with their images under $(23),(12),(13)$, respectively. Reflection of the gamma ratios gives $192\pi^2$ times the Weyl average of the corresponding signed multiplier of Blomer and Buttcane \cite[equation~(5.8)]{BB}. The comparison holds for each sign separately, including $++$, and matches the kernels and argument scales before the spectral densities are independently normalized. We can thus use the Weyl-averaged real representation of Buttcane and Zhou without identifying their version-one normalized diagonal with ours.
In the matched argument-scale convention the pointwise comparison of the signed multipliers is

\[
\frac{K^0_{w_l}(-\mathfrak s_1y_1,-\mathfrak s_2y_2;\mu)}{|y_1y_2|}=192\pi^2\operatorname{Av}_{w\in S_3}\mathcal M^{(-\mathfrak s_1,-\mathfrak s_2)}_{\mathrm{BZ},v1}(y_1,y_2;w\mu),
\]

Here $\mathcal M^{(-\mathfrak s_1,-\mathfrak s_2)}_{\mathrm{BZ},v1}$ is the Bessel multiplier of Buttcane--Zhou \cite[arXiv:1611.01253v1, Lemma~4.2, (19)--(20)]{BZ}, with the spectral powers derived in Subsection~\ref{subsec:long-direction} in the coordinates of Lemma~\ref{lem:support-54}. Apply the identity-probability integration on the left just once; the comparison does not identify the spectral densities or the exact diagonals.

For the support estimates we apply Blomer and Buttcane \cite[Sections~5.2--5.3 and~8]{BB} with a regular Gaussian packet, sufficiently many fixed root zeros, and polynomial index length. We truncate the moduli at a fixed power of $T$ on the analytic test before restricting to the regular imaginary plane. The short-kernel comparison in the proof of Lemma~\ref{lem:support-54} uses the matched $J_{w_4}$ series \cite[Section~4.5]{ButPS} and the corrected formula \cite[equations~(22) and~(25)]{But}. Only the support, not a signed constant, is needed for the two short terms.

In Buttcane and Zhou \cite[equation~(13), arXiv:1611.01253v1]{BZ} the short absolute arguments are $m/(D_1D_2)$ for $D_2\mid D_1$, $D_1=nD_2^2$, and $mn/(D_1D_2)$ for $D_1\mid D_2$, $mD_2=D_1^2$. The first raw sign is $\varepsilon_1=+1$ in the first cell and the second raw sign is $\varepsilon_2=+1$ in the second cell, with the other sign free. Writing $D_2=aD_1$ in the latter gives $(D_1,D_2)=(ma,ma^2)$. Hence the two arguments are $m/(nD_2^3)$ and $n/(ma^3)$, both $O(1)$, far below $T^{3-O(\eta)}$. In particular the second relation is \emph{not} $D_2=mD_1^2$. The squares of $y_1^{1/3}y_2^{1/6}$ and $y_2^{1/3}y_1^{1/6}$ are $m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$. The support condition that the minimum of the unsquared quantities be $\gg T^{1-O(\eta)}$ gives the common rectangle in \eqref{eq:main-2}. The rectangle can be taken for the whole fixed-multiple box, independently of the particular $(p,q)$ in it. Polynomially many retained arithmetic terms, each with polynomial trivial bound, preserve the rapid truncation errors.
\end{proof}

Let $\Phi_{\omega,T}^{\mathrm{an}}$ denote the long Weyl transform of the
unrestricted analytic packet, before division by $\Delta_{\omega,T}$.
Thus the integral in \eqref{eq:main-2} before any regular cutoff is
$\Phi_{\omega,T}^{\mathrm{an}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2)/\Delta_{\omega,T}$.
For the discrepancy estimate in \eqref{eq:main-1}, let
$\mathcal K_{\omega,T}^{\mathrm{reg}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2)$ denote
the integral in \eqref{eq:main-2} with the regular cutoff inserted in
$\dd\nu_{\omega,T}$. The transform retains its identity normalization
by $\Delta_{\omega,T}$: we do not divide by the mass of the restricted
measure. The restriction is made only after polynomial modulus truncation
on the analytic test. Its error remains rapidly decreasing after summation
against the retained arithmetic coefficients.

Extend the indices by setting $m=l_1Xx$ and $n=l_2Xy$ on the fixed compact
positive box. Put $R_{\mathrm{Bes}}\coloneqq(m/n)^{1/3}D_2/D_1$ and $\rho_T=T^{-1+2\eta}$.
Write $\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$ and $\kappa=3\boldsymbol{\nu}_{\mathrm{im}}$. If
$\widetilde a_{\omega,T}(\boldsymbol{\nu}_{\mathrm{im}})\dd\boldsymbol{\nu}_{\mathrm{im}}$ is the restricted measure in the
$\boldsymbol{\nu}_{\mathrm{im}}$ coordinates, its pushforward to the $\kappa$ coordinates has density
$a_{\omega,T}(\kappa)=3^{-2}\widetilde a_{\omega,T}(\kappa/3)$.
On the regular support all three
differences $\mu_j-\mu_{j+1}$ have modulus comparable to $T$. Hence
$|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$, with the last
comparison following from $\nu_1+\nu_2=-\nu_3$.
Fix a smooth cutoff $\vartheta_{\mathrm{ker}}$ equal to one on $[-1,1]^2$ and supported
in $[-2,2]^2$.
The restricted transform $\mathcal K_{\omega,T}^{\mathrm{reg}}$ is a fixed
finite linear combination of the following integrals, up to a separate
Fourier truncation error $O_{A_{\mathrm{err}}}(T^{-A_{\mathrm{err}}})$
in value for every fixed $A_{\mathrm{err}}>0$:
\begin{equation}\label{eq:main-signed-bessel}
\int a_{\omega,T}(\kappa)\int \vartheta_{\mathrm{ker}}(t/\rho_T)e^{-\ii\kappa\cdot t}
 c(t,R_{\mathrm{Bes}})\,\mathcal J_{\mathrm{Bes}}(4\pi Z)\dd t\dd\kappa,
 \qquad Z^2=y_2R_{\mathrm{Bes}} e^{-t_2}\prod_{j=1}^3|1+\varepsilon_j e^{L_j}|.
\end{equation}
Here $\mathcal J_{\mathrm{Bes}}$ is $K_0$ or $Y_0$, each $\varepsilon_j$ is
$\pm1$, and $(L_1,L_2,L_3)=(\log R_{\mathrm{Bes}}+t_1,-\log R_{\mathrm{Bes}}+t_2,\log R_{\mathrm{Bes}}+t_2-t_1)$.
The multiplier $c(t,R_{\mathrm{Bes}})$ is bounded and constant on each region where the
signs of the $L_j$ with $\varepsilon_j=-1$ are fixed.

For the parity coefficients we use
\cite[(19)--(20), arXiv:1611.01253v1]{BZ}.
For the phase we use the spectral powers derived in
Subsection~\ref{subsec:long-direction}. In those variables, set
$\sqrt{z_1}=R_{\mathrm{Bes}}e^{t_1}$, $\sqrt{z_2}=R_{\mathrm{Bes}}^{-1}e^{t_2}$ and
$\sqrt{z_3}=R_{\mathrm{Bes}}e^{t_2-t_1}$. The multiplicative Jacobian is constant.
Since $R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}$, the powers
$(y_2 z_1^{3/2}/y_1)^{-\nu_1}(y_1 z_2^{3/2}/y_2)^{-\nu_2}$ give the
phase $\e^{-\ii\kappa\cdot t}$ in \eqref{eq:main-signed-bessel}.
At external signs $\alpha=(-\mathfrak s_1,-\mathfrak s_2)$, the parity coefficients include
$(\varepsilon_1\varepsilon_3\alpha_1)^{d_1}(\varepsilon_2\alpha_2)^{d_2}$,
where $d_1,d_2\in\{0,1\}$. The Bessel combination is
$(2/\pi)K_0-(-1)^{d_1+d_2-2d_1d_2}Y_0$, multiplied by sign powers.
For $z_j>0$ the factors $1+\varepsilon_jz_j$ and
$1+\varepsilon_j\sqrt{z_j}$ have the same sign, so those powers are
constant on the stated regions.

The error from inserting $\vartheta_{\mathrm{ker}}(t/\rho_T)$ into the restricted transform
is controlled by Fourier decay in the spectral variables. The normalized
amplitude $a_{\omega,T}$ is independent of
$(x,y,t)$ and its derivatives of order $j$ have $L^1$ norm
$O_j(T^{-j(1-\eta)})$. The Gaussian has width $T^{1-\eta}$, while the
root factors, regular cutoff and density vary at scale $T$. Integration
by parts in $\kappa$ therefore bounds the Fourier transform by
$O_J((1+T^{1-\eta}|t|)^{-J})$ for every fixed $J$. On the retained
polynomial range the Bessels are bounded by a constant times
$1+\log T+|t|+\sum_{\varepsilon_j=-1}\log^+(1/|L_j|)$. Each logarithm
has uniformly bounded integral on translated unit boxes by integration
normal to its sign line. Thus the integral over the part removed by
$\vartheta_{\mathrm{ker}}(t/\rho_T)$ is rapidly small, since $T^{1-\eta}\rho_T=T^\eta$.
Appendix~\ref{app:spherical-pairs} uses this as a value estimate, distinct
from the error of passing from the full analytic trace to the regularly
restricted transform. Its derivative estimates are obtained from the
integral with smooth cutoffs, not by differentiating either error or the
pointwise bound of Lemma~\ref{lem:support-22}.

For the remainder in \eqref{eq:main-1}, Appendix~\ref{app:spherical-pairs} uses the signed representation on the fixed polynomial box, the separated spectral Fourier amplitude, and the discrepancy bound in Lemma~\ref{lem:support-9}. The contribution with one or two prime discrepancies is $O((1+|\vartheta|)^C T^{-1+2\Delta+O(\varepsilon)})$. Before estimating the Fourier norms against the prime atoms, use the smooth replacement, whose error is rapid in value. The resulting radius factor $1+T^{\Delta/2}/\sqrt{D_+}$, with $D_+=\max(D_1,D_2)$, is included inside the sum over modulus bands. Lemma~\ref{lem:support-14} supplies the band estimate with $1+\Xi\max U_i$, including the $1$ for exact alignment. The product of the two prime means is treated separately. The unit averages in Lemma~\ref{lem:support-13} are actually sign-independent; only \emph{after} averaging may one sum the signs as in \eqref{mult}. At scale $(\pi^2 y_1)^{-z_1}(\pi^2 y_2)^{-z_2}$ that sum has multiplier

\[
\pi^{5/2}\frac{\Gamma((1-z)/2)}{\Gamma(z/2)}
\prod_{j=1}^3
\frac{\Gamma((z_1-\mu_j)/2)\Gamma((z_2+\mu_j)/2)}
     {\Gamma((1-z_1+\mu_j)/2)\Gamma((1-z_2-\mu_j)/2)},\quad z=z_1+z_2.
\]

Appendix~\ref{app:spherical-means} evaluates this multiplier using the local means and translated Mellin rectangles. Away from aligned rays the estimate uses oscillation in the translated height and Mellin variables rather than a bound obtained by differentiating the directional estimate. For $(l_1,l_2)=(2,1)$ there is \emph{no aligned ray}: $2b^3=a^3$ would give $1+3v_2(b)=3v_2(a)$ for positive integers $a,b$. This makes no assertion of vanishing on an unaligned ray. On an aligned ray with $(a,b)=1$ and $l_1=l_0a^3$, $l_2=l_0b^3$, the modulus series of Lemma~\ref{lem:support-13} has the factorization $\zeta(1-s)\zeta(2-s)E_{a,b}(s)$. For unequal twists \emph{on such a ray}, the series vanishes identically if $ab$ is not squarefree; otherwise $E_{a,b}$ has a compensating zero of order at least two at $s=1$ (e.g. the $(8,1)$ twist has the local factor $-\tfrac12(1-2^{s-1})^2(1-2^{s-2})$). Thus unequal twists yield no exceptional simple residue. For equal twists the double-pole coefficient is $-E_{1,1}(1)/l_0=-1$ in the identity-normalized convention; the logarithmic derivative of the remaining gamma product gives $3\log T+O(1)$ and the Mellin scale gives $-\log X+O(1)$. The rightward shift subtracts the residue. The resulting term of \eqref{eq:main-1} is $-\mathbf1_{l_1=l_2}\log^+(X/T^3)$, up to an error bounded polynomially in the shift. Appendix~\ref{app:spherical-means} gives the residue calculation in detail. Together with the rapid short/tail estimates and Appendix~\ref{app:spherical-pairs}, \eqref{eq:main-1} holds uniformly in the centers for every fixed $\Delta<1/2$ and sufficiently small losses.

Below the transition we estimate the full entries individually.
Appendix~\ref{app:small-entries} gives the Kronecker term with error
$O(T^{-2+\upsilon})$ for comparable primes, at each fixed positive margin
below $T^3$ and with sufficiently small losses. The key input there is
Lemma~\ref{lem:support-22} of Appendix~\ref{app:three-trace}: on the retained
polynomial range of arguments its directional bound is $T^{-2+\delta}$, with
an additional factor $(Tq_{\mathrm{dir}})^{-1}$ when $q_{\mathrm{dir}}=\min(1,|R_{\mathrm{Bes}}-1|)>T^{-1+\delta}$.
The application also uses the squarefull improvement in
Lemma~\ref{lem:support-24} for admissible nonzero unit inputs; the pair
$(D_1,D_2)=(1,1)$ gives the Kloosterman sum $1$ directly. The band estimate
is the separate bound of Lemma~\ref{lem:support-14}, under its stated
hypotheses. In a below-transition box $X\le T^{3-\varepsilon_{\mathrm{tr}}}$, integrating by parts in height gives a factor $O_A((1+S|\log(p/q)|)^{-A})$. At fixed $p$ the sum of this bound over comparable integral $q$ is $O(1+X/S)$ for $A>1$, since $|\log(p/q)|\gg|p-q|/X$. With $S=T$, the factor $L^{-2}$ and the prime weights, the normalized box error is therefore $O(T^{-2+\upsilon}(1+X/T))$ up to fixed powers of the shift, summable over $O(\log T)$ boxes by taking $\upsilon<\varepsilon_{\mathrm{tr}}$. The degree-two rapid estimates give the analogous conclusion directly.

The cuspidal moments require a different estimate. For double indices
$\mathbf m=(m_1,m_2)$ and $\mathbf n=(n_1,n_2)$,
Lemma~\ref{lem:support-25} gives the cuspidal entry with error
$O(T^{2\eta}(T\mathfrak I)^\varepsilon(T^{-4}\mathfrak I^{1/2}+T^{-2}\mathfrak I^{1/6}))$, where
$\mathfrak I\coloneqq m_1m_2n_1n_2$. For fixed double indices this gives the cuspidal
limits. In the single-index specialization $\mathbf m=\mathbf n=(1,n)$
or $\mathbf m=\mathbf n=(n,1)$, we have $\mathfrak I=n^2$. For $n\le T^{3+\Delta}$, the two terms
$T^{-4}\mathfrak I^{1/2}$ and $T^{-2}\mathfrak I^{1/6}$ are bounded by $T^{-1+\Delta}$
and $T^{-1+\Delta/3}$, respectively. The equal-index entries are therefore
bounded after the small losses. A fixed allowed tilt is bounded
on the fixed-prime cusp locus by the Satake bounds and has positive limiting
mean, so it preserves bounded cusp moments. The rough full-entry estimate,
including for noncomparable primes, follows from Cauchy--Schwarz for the
positive full measure. On equal indices \eqref{eq:main-2} with polynomial
lengths, trivial counts of arithmetic terms and the value bound (or the
integrable real representation above) give polynomial full diagonal bounds.
No cuspidal moment estimate is used to assert this full bound.

The passage from packets to smooth cutoffs uses Lemma~\ref{lem:support-28}
with the packets of Lemma~\ref{lem:support-25}. On the unitary spectrum the
shifts satisfy $\mu\sim-\bar\mu$ and have bounded real parts. The residues
satisfy $D_F>0$, and the polynomial counting and reciprocal-residue bounds
needed for the comparison follow from the proof of Lemma~\ref{lem:support-44}
(see also Section~\ref{sec:reduce}). At trivial indices Lemma~\ref{lem:support-25} gives $1+o(1)$ uniformly in the centers. Use fixed nested regular neighborhoods that preserve the two signed height separations, a comparison $g$ equal to one on the intermediate neighborhood, and positive center integration proportional to $h(iv)\Delta_{iv,T}\dd v/\mathcal P_{\infty}(v)$, $\mathcal P_{\infty}(v)=\lim_T P_T(Tiv)^2>0$ there. The positive approximate identity and its analogue for $g$ dominate comparison errors; Lemma~\ref{lem:support-28} carries the packet inequalities with polynomially growing nonnegative majorants. For the prime-square statistic the majorant is the full nonnegative square controlled by \eqref{eq:main-1} and the below-transition entries; for the moments it is the bounded cuspidal single-index square from Lemma~\ref{lem:support-25}. None of these conclusions uses a degree-three prime interval $L^2$ variance. Nontempered unitary parameters have two equal imaginary coordinates by $\mu\sim-\bar\mu$ and are at distance $\gg T$ from these regular centers, so the Gaussian tails are negligible with those polynomial bounds. The harmonic smooth mass tends, after division by $T^5$, to $(256\pi^5)^{-1}\int h(iu)\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2$. The numerator and the identity term use the same center coefficients. The resulting mass is harmonic.

\subsubsection{The strict-bandwidth energy bound}\label{sec:energy}

We now assemble the signed trace estimates into a quadratic bound at strict bandwidth.

Fix $0<b<b'<B$. Choose $\Delta>\max(0,d(b'-1))$ subject to $\Delta<\tau$ in degree two and $\Delta<1/2$ in degree three. The support margins, small losses, packet width exponent, and number of root zeros are chosen after these bandwidth and length parameters have been fixed. Take a height test $H$ as in Lemma~\ref{lem:count}. In the Maa\ss{} families, assume that $\pm SI$ is separated by $\gg T$ from every shift ordinate on the enlarged spectral support. Under these hypotheses, the preceding estimates give

\begin{equation}\label{eq:main-3}
\limsup_T\frac1M\mathbb E_{h,P}\int W(u)\left|\sum_{\Re z/S\in I} w_z e^{iLuz}\right|^2\dd u
\le \|H\|_2^2 C_b(f).
\end{equation}
This holds for every allowed fixed $P$ and every even bounded probability density $f$ on $[-1/2,1/2]$. Here $W=f_b*f_b$ with $f_b(u)=b^{-1}f(u/b)$, and $C_b(f)$ is as defined at the start of Section~\ref{sec:quantitative}.

The signed terms must be matched before summing them in \eqref{eq:main-3}. Lemma~\ref{lem:support-19} with these $S,L$ gives the $M^{-1}$-normalized Fourier-height inner product $L^{-2}q^{i\sigma\vartheta/L}\int H_\vartheta(v)(p/q)^{-i\sigma Sv}\dd v$. The $q$ factor comes from the conjugate height variable $v+\vartheta/(SL)$ (and has the indicated sign even for $p\ne q$). For degree two the trace term is $\lambda(r^2p)\lambda(q)$ for both signs. In degree three a polynomial term $\overline{\lambda(l_1)}\lambda(l_2)$ gives $\lambda(l_2p)\overline{\lambda(l_1q)}$ for $+$ and $\lambda(l_2q)\overline{\lambda(l_1p)}$ for $-$. Use \eqref{eq:main-2} with $m$ belonging to the ordinary $\lambda$ index and $n$ to the conjugated one, since $A(\mathbf n)\overline{A(\mathbf m)}=\overline{\lambda(n)}\lambda(m)$. Thus in the first orientation $(m,n)=(l_2p,l_1q)$. The arithmetic block applies with the names of the twists interchanged because it holds for every ordered pair. To return the second sign to the first arithmetic orientation interchange $p,q$ in the whole cutoff and twist, replacing the $q$-factor by the corresponding $p$-factor and reversing the ratio twist. The diagonal cutoff is unchanged. Coprimality outside $\mathcal P$ forces precisely $p=q$ and equal local twists for a Kronecker term. The comparable-prime cutoff and below-transition errors use the separate entry estimates; the smooth tails before that cutoff use the rough bounds. The limiting frequency measure can be read off with a smooth majorant supported in $[-b',b']$. The gamma term supplies the atom at zero. On each of the two signed half-axes, expressed in the positive coordinate $u$, the Kronecker term contributes $u\dd u$. The signed term in \eqref{eq:main-1} contributes $-(u-1)_+\dd u$ with the same identity coefficient and the same diagonal test. Their sum is $\min(u,1)\dd u$. One may drop the continuous part only on the assembled nonnegative $P$-tilted prime square, not on any of the signed terms. Proposition~\ref{prop:pair} then gives \eqref{eq:main-3} by smooth majorant approximation. No endpoint at $b=B$ is asserted.

The cutoff in \eqref{eq:main-1} satisfies the strict support condition. The actual $\mathcal A$ is the product of a smooth multiplicative partition bump in $x=p/X$, a smooth comparable-$q$ bump in $y=q/X$ equal to one in a neighborhood of the first support, the two smooth prime-length cutoffs, and $(Xy)^{i\sigma\vartheta/L}$ (or the transpose of all factors). The box factors have support strictly inside a fixed positive box, giving $\mathcal A\in C_c^\infty((0,\infty)^2)$ with polynomial fixed-order seminorms in $1+|\vartheta|$. The strict containment ensures smoothness of the extension by zero. The length cutoffs can be taken equal to one through $T^{d+\Delta}/2$ and zero from $T^{d+\Delta}$; the Fourier length before their insertion is $\le T^{db'}\exp(O(S^{-1+\varepsilon_H}))$. In the transposed minus square the diagonal phase is \emph{still} $p^{-i\vartheta/L}$, not its conjugate. The density calculation adds the already signed non-Kronecker contribution to the Kronecker one (including the non-Kronecker term for $p=q$). The square assembly with these cutoffs is detailed in Section~\ref{sec:completion}. For holomorphic weights we use the actual smooth test $h((k-1)/T)$, not a claim of agreement with the smooth test $h(k/T)$. On the Maa\ss{} degree-two interior supports of Lemma~\ref{lem:support-23} the coefficient $-2u^2+2(t/T)^2$ is bounded away from zero for $|t|\le T$; the counting and mass estimates for general outer collars do not imply such a bound there.

\subsection{Adjoint weight approximation and spectral mass}\label{sec:adjoint}

We approximate the adjoint weight by allowed polynomials. The approximation is in harmonic absolute mean and also gives the limiting natural spectral masses when combined with the harmonic masses.

\begin{lemma}\label{lem:adj-two}
For each fixed positive-axis cutoff of Sections~\ref{sec:maass}--\ref{sec:quantitative}, including fixed outer collars, there are allowed $P_j$ with

\[
\lim_{j\to\infty}\limsup_{T\to\infty}\mathbb E_h|D_F-P_j(F)|=0,\qquad \mathbb E_hD_F\to\zeta(2).
\]

For $I_h=\int u h(u)\dd u$, the limits of $T^{-2}\sum_F h_F$ are $I_h/6$ (Maa\ss{}) and $I_h/24$ (holomorphic).
\end{lemma}

\begin{proof}
The degree-two approximation is given in Appendix~\ref{app:adjoint}, using Lemmas~\ref{lem:support-41} and~\ref{lem:support-43}. The symmetric-square theorem of Gelbart and Jacquet \cite[Theorem~(9.3), parts (2) and (3)]{GJ} applies with no nontrivial self-twist: such a self-twist would be quadratic by the central character and unramified at every finite place by level one; no such nontrivial character of $\mathbb Q$ exists. The unitary symmetric-square Dirichlet identity is $L(s,\mathrm{Sym}^2F)=\zeta(2s)\sum_n\lambda_F(n^2)n^{-s}$ on the initial convergence line. The Mellin truncation through $T^{7/6}$ and the \emph{whole square} estimate of the tail yield

\[
\limsup_T\mathbb E_h\left|D_F-\zeta(2)\sum_{n\le j}\lambda_F(n^2)/n\right|^2\ll_h j^{-1}.
\]

The trace at $(m^2,n^2)$ uses $mn\le T^{7/3}$, not an equal-index estimate; for Maa\ss{} use positivity of the whole square and the Gaussian comparison. Fixed-index means of the finite sum tend to $\zeta(2)$. Taking its positive part reduces the approximation error to $D_F>0$. Approximate that positive part by a real polynomial uniformly on the compact local box (include $[-2,2]$ for the Maa\ss{} Eisenstein values), symmetrize under each sign flip and add the uniform error. The limits of the harmonic means of these nonnegative polynomials exist by the fixed-index trace and approach $\zeta(2)$, so omit any finite initial segment needed to ensure positive means. The harmonic masses have limits $T^{-2}M_h\to I_h/\pi^2$ and $I_h/(4\pi^2)$ by Appendix~\ref{app:adjoint}. The identity $\sum h_F=M_h\mathbb E_hD_F$ gives the natural limits. No height separation is used.
\end{proof}

\begin{lemma}\label{lem:adj-three}
For every fixed, nonzero, nonnegative Weyl-invariant smooth $h$ compactly supported in the regular tempered plane, there are allowed $P_y$ with

\[
\lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_h|D_F-P_y(F)|=0,\qquad \mathbb E_hD_F\to\zeta(2)\zeta(3).
\]

Writing $C_h=(256\pi^5)^{-1}\int h(iu)\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2$ in the full-plane convention of Subsubsection~\ref{sec:signed-three}, $T^{-5}\sum_F h_F\to\zeta(2)\zeta(3)C_h$. Neither assertion requires a height gap.
\end{lemma}

\begin{proof}
Use the unitary normalization $A_F(1,1)=1$, $A_F(1,n)=\lambda_F(n)$ and
$A_F(n,1)=\overline{\lambda_F(n)}$, with
$D_F=\operatorname{Res}_{w=1}L(w,F\times\widetilde F)$. The harmonic
probability on the full spherical basis in
Sections~\ref{sec:maass}--\ref{sec:quantitative} is the one used in
Appendix~\ref{app:adjoint} and in Proposition~\ref{prop:res}. The polynomial bounds for the form count and $D_F^{-1}$, together with the
nested regular supports in Subsubsection~\ref{sec:signed-three}, verify the
corresponding hypotheses of the packet comparison for every such $h$. The
trivial-index estimate of Lemma~\ref{lem:support-25} supplies the required
uniform packet mass. We therefore apply Lemma~\ref{lem:support-28} separately
to each numerator cutoff and each outer mass cutoff. These comparisons
use separation of the \emph{differences} of archimedean shifts, not
separation of an individual shift from the height interval.

Let $a=7/4$, $b_*=13/4$, $u_n=\log n/\log T$, and

\[
\Pi_y(F)=\prod_{p\le y}(1-p^{-1})\prod_{i,j}(1-\alpha_{F,p,i}\bar\alpha_{F,p,j}/p)^{-1}.
\]

Appendix~\ref{app:adjoint} supplies the smooth comparison for the Rankin--Selberg measure with masses $a_F(n)/(n\log T)$ at $u_n$, restricted to $P^+(n)\le T^a$, where $a_F(n)$ are its self-convolution coefficients. The comparison below $b_*$ is with $\Pi_y(F)[1-\log(\max(a,t)/a)]\dd t$ for sup-norm compact families of continuous tests of common compact support in $[0,b_*)$, with the \emph{supremum inside the probability} and the limit $\lim_{y\to\infty}\limsup_T$. Tightness from the zero Laplace parameter precedes the finite net.

Lemma~\ref{lem:support-46} in Appendix~\ref{app:adjoint} evaluates the first moment separately, using a nonnegative test of integral one with compact support strictly in $(3,b_*)$. For the residue calculation put $L_F(w)=L(w,F\times\widetilde F)$. The continuation and functional equation for this cuspidal self-pair are given by Brumley \cite[Section~2, equations~(5)--(7) and the ensuing discussion]{Br}. For fixed $0<\delta<1/4$, Li's bound \cite[Theorem~2]{LiEdge} applies at the real point $1+\delta$ and gives $L_F(1+\delta)\ll_{\delta,\varepsilon'}T^{\varepsilon'}$ for every $\varepsilon'>0$. The finite conductor is one and the nine gamma differences are imaginary. Three are zero and six have size $\asymp T$ on the compact regular support, so the edge conductor is $\asymp T^6$.

The Euler-product hypothesis on $\Re w>1$ follows from absolute convergence there. Indeed, Schur Cauchy gives nonnegative Dirichlet coefficients, so analyticity on $\Re w>1$ gives absolute series convergence by Landau's argument. The local linear terms remain absolutely summable if ungrouped, since $r_p^2\ll 1+a_F(p)$ by $r_p\le |\lambda(p)|+2$ and $a_F(p)=|\lambda(p)|^2$. For the higher degrees the geometric ratio is bounded by $r_p^2p^{-\Re w}\le 2^{-2/7}$.

These same nonnegative coefficients give $|L_F(1+\delta+iv)|\le L_F(1+\delta)$. The functional equation and Stirling bound the opposite edge $-\delta+iv$ by $O_{\delta,\varepsilon'}(T^{3+6\delta+\varepsilon'}(1+|v|)^{9(1/2+\delta)})$. Interpolation for the pole-removed function, as in Lemma~\ref{lem:support-46}, then gives $L_F(1/2+iv)\ll_{\varepsilon}T^{3/2+\varepsilon}(1+|v|)^{10}$, choosing $\delta,\varepsilon'$ small. It is this bound, not Li's real-line estimate alone, that is used on the shifted Mellin contour $\Re s=-1/2$ for $L_F(1+s)$. The transform there supplies $T^{-d_*/2}$ with a fixed lower support endpoint $d_*>3$ and arbitrary vertical decay. The shift picks up the simple pole residue at $s=0$ with uniform $o(1)$ error. In evaluating the residue test the coefficient identity only needs the cusp trace at $jk\le T^{b_*}$, since $j^2 k\le T^{b_*}$ implies that condition. The resulting mean is $\zeta(2)\zeta(3)$ by Appendix~\ref{app:adjoint}; it is not inferred from convergence in law. In the convention of Zhou~\cite[Proposition~5.1]{Zhou},
the coefficient $A_F(p^{j'},p^{k'})=s_{(j'+k',j',0)}(\alpha)$ corresponds
to the fundamental-weight pair $(k',j')$.

The approximation in absolute mean needed here is

\begin{equation}\label{eq:main-4}
\lim_{y\to\infty}\limsup_T\mathbb E_h|D_F-\Pi_y(F)|=0.
\end{equation}

The cutoffs and measures are the ones specified above. The fixed-index character moments of Lemmas~\ref{lem:support-25} and~\ref{lem:support-28} give joint convergence at any fixed finite set of primes to independent Haar $\mathrm{SU}(3)$ classes. This argument invokes independence only for the limiting classes at fixed primes. Its longer diagonal trace uses $\mathfrak I=(jk)^2\le T^{13/2}$, and the cuspidal trace estimates in its mixed/two-variable arguments go at worst to $\mathfrak I\le T^7$ before the small losses; these are not full pair entries at the transition. For the functional equation and the completed convolution with its poles removed, see Boisseau \cite[Theorem~4.1]{Boisseau}. In the large-prime limit the mixed first moments give no atoms at fixed endpoints, notably $3$; Lemma~\ref{lem:support-49} and Lemma~\ref{lem:support-51} match the positive Haar weight of mean one and the mixed first moment used in the zero-variance argument. Evaluation of the interval measure, including at $3$, uses that no-atom result, and the deterministic prime mass bound upgrades convergence to harmonic $L^2$. For \eqref{eq:main-4} it is the \emph{joint} identification of the residue with the product of the same Haar coordinates and the equality of first moments (Appendix~\ref{app:adjoint} and the Haar mean) that matter. In fact for fixed $U_{\mathrm{cut}}$ subtracting the bounded truncated means from the full means gives convergence of $\mathbb E_h(D_F-U_{\mathrm{cut}})_+$ to the corresponding limiting tail on each extracted subsequence. This gives uniform integrability and allows passage to the absolute-mean distance to the bounded fixed-$y$ factor. The Haar product converges in $L^1$ as $y\to\infty$. These are the two distinct limit upgrades in the proof of Proposition~\ref{prop:res}, not a deduction of \eqref{eq:main-4} from a square upper bound or from matching marginals.

For Lemma~\ref{lem:support-20}, the determinant-one and inverse-conjugate conditions and $r_p\le p^{5/14}$ give compact fixed-prime unitary class ranges also covering the relevant continuous spectrum. The factors of $\Pi_y$ are positive and continuous there: all $|\alpha_{F,p,i}\bar\alpha_{F,p,j}/p|\le p^{-2/7}<1$, and conjugate factors pair. The coordinates $\lambda(p),\overline{\lambda(p)},1$ determine the cubic. Uniform positive polynomial approximations with error at most $1/y$ at each fixed $y$ in the real/imaginary coordinates and the joint fixed-prime law therefore supply allowed $P_y$ with positive finite limiting means. By \eqref{eq:main-4} their harmonic absolute-mean errors tend to zero in the prescribed order. Applying Lemma~\ref{lem:support-28} to the constant statistic gives $T^{-5}M_h\to C_h$. Multiplying this limit by the separate limit of $\mathbb E_h D_F$ from Appendix~\ref{app:adjoint} gives the natural mass. These are the two degree-three natural-weight inputs in Appendices~\ref{app:adjoint} and~\ref{sec:variance}.
\end{proof}

\subsection{Local conversion}\label{sec:conversion}

The local proportions follow from lower bounds for the quadratic statistic in terms of zero counts. The first inequalities require no spacing information. For the corresponding bounds on simple real points and distinct locations in an unweighted finite multiset invariant under conjugation, see Lamzouri~\cite[Proposition~2.1, equations~(2.4)--(2.5)]{Lam}. We apply the averaged form of our weighted inequalities to the extended spherical energy estimate. We then use the two fixed densities to obtain the stronger bounds of Lemma~\ref{lem:local}.

\begin{lemma}\label{lem:zero-reward-finite}
In the construction of Lemma~\ref{lem:support-16}, let a conjugation-invariant core be specified, with membership constant at repetitions and $w_z=1$ at real core points. Write $N_I$ for the number of occurrences in the multiset, $N_{0,I}$ for the number of real simple locations, $N_{{\rm d},I}$ for the number of distinct complex locations, and $N_{\mathrm{out}}$ for the number of occurrences outside the core. Then
\begin{align}
\operatorname{tr}A^2&\ge 4\operatorname{tr}A-2N_I-N_{0,I}-N_{\mathrm{out}},\label{eq:zero-reward-simple}\\
\operatorname{tr}A^2&\ge 4\operatorname{tr}A-N_I-2N_{{\rm d},I}-N_{\mathrm{out}}.\label{eq:zero-reward-distinct}
\end{align}
\end{lemma}

\begin{proof}
Select distinct real core sites with full multiplicities $m_i\in\{1,2\}$. With $A_1$ and $G$ as in Lemma~\ref{lem:support-16}, the Gram matrix $G$ is positive semidefinite with diagonal $m_i$ because $\int f_b=1$. The function $\phi_2(t)=t^2-(t-2)_+^2$ is convex on $[0,\infty)$: its derivative increases as $2t$ up to $2$, and is constant $4$ thereafter. Each diagonal entry of $G$ is a convex combination of its eigenvalues with weights the squared coordinates of the eigenvectors. Jensen's inequality and the fact that the weights for each eigenvalue sum to one over the diagonal positions give
\[
\operatorname{tr}\phi_2(G)\ge \sum_i\phi_2(m_i)=\sum_i m_i^2.
\]
This also holds for an empty selection. Apply Lemma~\ref{lem:support-16}
with $c=2$ and use $\tr A_1=\sum_i m_i$. The resulting upper bound for
$4\tr A-\tr A^2$ is the sum of $4m_i-m_i^2$ over selected sites, plus four
for each unselected real site and each nonreal conjugate pair of distinct
locations, regardless of multiplicity.

For \eqref{eq:zero-reward-simple}, select only the simple real core sites.
At each selected site, $4m_i-m_i^2=3$, its contribution to $2N_I+N_{0,I}$.
Every real site of multiplicity at least two contributes at least four,
as does each nonreal conjugate pair, which has at least two occurrences.

For \eqref{eq:zero-reward-distinct}, select all real core sites of multiplicity
one or two. At each selected site, $4m_i-m_i^2=m_i+2$, its contribution to
$N_I+2N_{{\rm d},I}$. An unselected real site of multiplicity at least two
contributes at least four, and a nonreal pair contributes at least six
because its two members are distinct complex locations, even at a common
ordinate.

In either comparison, only unselected simple real sites contribute one
less than the upper bound requires. These sites lie in the collar outside
the core, so their number is at most $N_{\mathrm{out}}$. Adding $N_{\mathrm{out}}$ to each zero count
combination gives the two inequalities.
\end{proof}

\begin{lemma}\label{lem:zero-reward-trim}
Fix a closed interval $I\subset[-1,1]$ of positive length, and let $M=M(T)\to\infty$. In probability averages $\mathbb E_T$ over finite zero configurations in $I$, suppose the occurrence count is $|I|M+o(M)$ and the analogous count holds on each fixed subinterval, uniformly over the configurations. For each fixed $0<\varepsilon_{\mathrm{trim}}<1/4$ choose $0\le H\le1$ real and smooth, supported in $I^\circ$ and equal to one on the core obtained by deleting intervals of length $\varepsilon_{\mathrm{trim}}|I|$ at either end. Assume the operators from Lemma~\ref{lem:zero-reward-finite} have $\tr A=M\int H+o(M)$ uniformly. If a common finite constant $C$ satisfies
\begin{equation}\label{eq:zero-reward-premise}
\limsup_{T\to\infty} M^{-1}\mathbb E_T\tr A^2\le C\|H\|_2^2
\end{equation}
for each such fixed trim and test, then
\begin{equation}\label{eq:zero-reward-local}
\liminf_{T\to\infty}\mathbb E_T\frac{N_{0,I}}{N_I}\ge 2-C,
\qquad
\liminf_{T\to\infty}\mathbb E_T\frac{N_{{\rm d},I}}{N_I}\ge \frac{3-C}{2}.
\end{equation}
\end{lemma}

\begin{proof}
The subinterval counts on the two closed ends give $N_{\mathrm{out}}\le2\varepsilon_{\mathrm{trim}}|I|M+o(M)$ uniformly. Rearrange \eqref{eq:zero-reward-simple} and \eqref{eq:zero-reward-distinct}, divide by $|I|M$, average, and take lower limits using \eqref{eq:zero-reward-premise}. For either numerator $U$, the two ratios $U/(|I|M)$ and $U/N_I$ differ by at most $|N_I/(|I|M)-1|=o(1)$ uniformly, since $0\le U\le N_I$. The respective lower bounds for the average of $N_{0,I}/N_I$ and twice the average of $N_{{\rm d},I}/N_I$ are
\[
\frac{4\int H-C\|H\|_2^2}{|I|}-2-2\varepsilon_{\mathrm{trim}}
\qquad\text{and}\qquad
\frac{4\int H-C\|H\|_2^2}{|I|}-1-2\varepsilon_{\mathrm{trim}}.
\]
Both $\int H/|I|$ and $\|H\|_2^2/|I|$ lie between $1-2\varepsilon_{\mathrm{trim}}$ and $1$. Letting $\varepsilon_{\mathrm{trim}}\downarrow0$ after the limits at fixed trim gives \eqref{eq:zero-reward-local}.
\end{proof}

The rows $\mathrm{sc}$ and $\mathrm D$ correspond to simple critical-line zeros and distinct complex locations, respectively. In each row the density vanishes outside $[-1/2,1/2]$ and equals $1+\sum_j\alpha_{\mathrm{cos},j}\cos(2\pi j v)$ there. The normalized coefficients are $\alpha_{\mathrm{cos},j}=10^{-6}\mathsf c_j$, with the integer lists $(\mathsf c_j)$ given by

\[
\begin{aligned}
\mathrm{sc} &: (122290,-45012,16241,1887,2711,3731,-5307,2982,-5153,5358),\\
\mathrm D &: (193305,-23105,29166,13952,-21009,41052).
\end{aligned}
\]

The cosine terms have integral zero, and in each row $\sum_j|\mathsf c_j|<10^6/2$. Thus both functions are even probability densities. Knausg{\aa}rd \cite[Propositions~5.3 and~3.3 and Appendix~A, Tables~7--11]{Kna} gives a finite inequality for these densities. Take $y_0<\cdots<y_{k_0}$ with all gaps $g_r\ge17/20$. In row $\mathrm{sc}$, take $k_0=7$ and give each site label $1$. In row $\mathrm D$, take $k_0=6$ and allow labels $1$ and $2$. The tabulated coefficients satisfy

\[
\alpha\sum_r g_r+\sum_{i<j}W_{ij}^{m_im_j}\widehat f(y_j-y_i)^2
+\sum_r B_r^{m_rm_{r+1}}(g_r)\ge\sum_i x_{i,m_i}.
\]

The coefficients in the cited tables have lag sums at most $2mm'$, bounded corrections that sum to zero at each common gap argument for fixed labels, and reward sums $x_1=0.008722$ in row $\mathrm{sc}$ and $(x_1,x_2)=(0.054350,0.069433)$ in row $\mathrm D$. The respective values of $k_0\alpha$ are $0.004389$ and $0.037314$. The majorants in Appendix~\ref{app:baseline-cert} have Fourier support of radius $17/20$, with transform zero at the endpoints. Their masses are $<1.790$ and $<1.672$, respectively. For lags through $17/20$, the squared kernels are at least $0.05$ and $0.06$, in the same order.

\begin{lemma}\label{lem:local}
For each nonzero cutoff $h$ and closed interval $I$ of positive length with the fixed support hypotheses of \eqref{eq:main-3} of Subsubsection~\ref{sec:energy} (the pair bound), and $0<b<B$, the natural $h$-averages of $N_{0,I}/N_I$ and $N_{{\rm d},I}/N_I$ have lower limits at least

\[
c_{\mathrm{sc}}(b)=\frac{2-0.004389b-C_b(f_{\mathrm{sc}})}{0.991278},\qquad
c_{\mathrm D}(b)=\frac{3.015083-0.037314b-C_b(f_{\mathrm D})}{1.960733},
\]

respectively.
\end{lemma}

\begin{proof} Use Lemma~\ref{lem:support-16} with $v_z(u)=\sqrt{f_b(u)}e^{iLuz}$ and $A=\sum_z w_z v_zv_{\bar z}^*$ over the local zeros with repetitions. By Lemma~\ref{lem:count} the hypotheses of Lemma~\ref{lem:support-16} hold for the actual weights, and $\operatorname{tr}A=M\int H+o(M)$; $\operatorname{tr}A^2$ is the integrand energy in the pair bound after integration. In row $\mathrm{sc}$ select all simple real core locations. In row $\mathrm D$ select all real core locations of multiplicity one or two. For the selected locations put $A_1=\sum_i m_i v_{z_i}v_{z_i}^*$. These have weight one and full multiplicities $m_i$. On $y_i=bLz_i/(2\pi)$, the selected Gram matrix $G$ has entries $\sqrt{m_i m_j}\widehat f(y_i-y_j)$ by evenness, with spread at most $b|I|M$.

The hypotheses of Lemma~\ref{lem:support-17} include two comparisons for a close pair of labels $(m,m')$. Let $t_0$ be the lower bound for the squared overlap. The larger eigenvalue of the comparison block at $t_0$ is $\lambda_+(t_0)=(m+m'+\sqrt{(m-m')^2+4mm't_0})/2$. We need $\lambda_+(t_0)\le c$ and $2mm't_0\ge x_m+x_{m'}$.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{p{0.08\linewidth}p{0.17\linewidth}p{0.1\linewidth}p{0.25\linewidth}p{0.2\linewidth}}
Row & Labels $(m,m')$ & $t_0$ & Comparison eigenvalue and clipping level & Reward coverage \\
$\mathrm{sc}$ & $(1,1)$ & $0.05$ & $1+\sqrt{0.05}<2$ & $0.10>0.017444$ \\
$\mathrm D$ & $(1,1)$ & $0.06$ & $1+\sqrt{0.06}<67/20$ & $0.12>0.108700$ \\
$\mathrm D$ & $(1,2)$ or $(2,1)$ & $0.06$ & $(3+\sqrt{1.48})/2<67/20$ & $0.24>0.123783$ \\
$\mathrm D$ & $(2,2)$ & $0.06$ & $2+2\sqrt{0.06}<67/20$ & $0.48>0.138866$ \\
\end{tabular}
\end{center}

These eigenvalue comparisons follow by checking $2c-m-m'>0$ and $(2c-m-m')^2>(m-m')^2+4mm't_0$. Both eigenvalues are unclipped at the comparison overlap $t_0$. For the actual overlap, their difference can only increase, while their sum remains $m+m'$. By convexity of $\phi_c(t)=t^2-(t-c)_+^2$, the sum of its two values cannot decrease under this change. The gain at the comparison overlap therefore covers both rewards in the actual block.

On a nonempty separated residual set, the labelled Gram matrix is obtained by multiplying the unlabelled matrix on both sides by $\operatorname{diag}(\sqrt{m_i})$. Its upper bound is therefore the unlabelled bound times the maximum label. The majorant masses give $1.790<2$ in row $\mathrm{sc}$ and $2\cdot1.672<67/20$ in row $\mathrm D$. For an empty residual set the trace and spread are both zero. With $c=2$ in row $\mathrm{sc}$ and $c=67/20$ in row $\mathrm D$, Lemma~\ref{lem:support-17} now applies using the continuum weights, lag caps and zero-sum corrections. It gives

\[
\operatorname{tr}\phi_c(G)\ge\sum_i (m_i^2+x_{m_i})-k_0\alpha b|I|M-O(1).
\]

Let $N_{\mathrm{out}}$ count occurrences outside the core. To pass from the selected Gram matrix to $A$, apply Lemma~\ref{lem:support-16}. It adds the clipped Gram lower bound and subtracts $2c\operatorname{tr}A_1$ together with $c^2$ per residual positive direction. There is at most one such direction for each unselected real point or each nonreal conjugate pair. In row $\mathrm{sc}$, let $s$ be the number of selected points. Each unselected core point or pair represents at least two unselected occurrences, and a direction outside the core accounts for at most one of the $N_{\mathrm{out}}$ additional directions. Thus the total number of directions is at most $(N_I-s)/2+N_{\mathrm{out}}$. The charges from the selected points and the residual directions therefore sum to at most
\[
(4-1-x_1)s+4\bigl((N_I-s)/2+N_{\mathrm{out}}\bigr)=2N_I+(1-x_1)s+4N_{\mathrm{out}}.
\]
Since $s\le N_{0,I}$ and $1-x_1=0.991278>0$, we obtain

\[
\operatorname{tr}A^2\ge4\operatorname{tr}A-2N_I-0.991278N_{0,I}-0.004389b|I|M-O(N_{\mathrm{out}}+1).
\]

In row $\mathrm D$ the selected charge $2cm-m^2-x_m$ equals $\gamma_{\mathrm{D},0} m+\eta_0$ at $m=1,2$, where $\gamma_{\mathrm{D},0}=3.684917$, $\eta_0=1.960733$. A remaining real core point has $m\ge3$, so its charge satisfies $\gamma_{\mathrm{D},0} m+\eta_0\ge3\gamma_{\mathrm{D},0}+\eta_0>c^2$. A remaining conjugate pair has equal multiplicities $m\ge1$ and total charge $2(\gamma_{\mathrm{D},0} m+\eta_0)>c^2$. The pair contributes two to the count of distinct complex locations. There are at most $N_{\mathrm{out}}$ extra directions from the end pieces, contributing at most $c^2N_{\mathrm{out}}$ to the charge. Thus

\[
\operatorname{tr}A^2\ge2c\operatorname{tr}A-\gamma_{\mathrm{D},0} N_I-\eta_0N_{{\rm d},I}-0.037314b|I|M-O(N_{\mathrm{out}}+1).
\]

Take normalized expectations of both inequalities, dividing by $|I|M$ and using $\mathbb E_{h,P}$. The left sides have the upper limit in \eqref{eq:main-3}. On the right, Lemma~\ref{lem:count} gives the trace asymptotic and $N_{\mathrm{out}}/(|I|M)=2\varepsilon_{\mathrm{trim}}+o(1)$. If $V_I$ denotes either numerator, $|V_I/(|I|M)-V_I/N_I|\le |N_I/(|I|M)-1|=o(1)$ uniformly. Both $\int H/|I|$ and $\|H\|_2^2/|I|$ are between $1-2\varepsilon_{\mathrm{trim}}$ and $1$. Take the $T$-liminf at fixed $P,H,\varepsilon_{\mathrm{trim}},h,I,b$ and then send $\varepsilon_{\mathrm{trim}}\downarrow0$. The constant terms are $4-2=2$ and $2c-\gamma_{\mathrm{D},0}=3.015083$, giving the stated constants for tilted means.

For $U=V_I/N_I\in[0,1]$, the natural $h$-mean is $\mathbb E_h(D_FU)/\mathbb E_hD_F$. Inserting $\mathbb E_h(PU)/\mathbb E_hD_F$ and using $0\le\mathbb E_h(PU)\le\mathbb E_hP$ shows

\[
\left|\frac{\mathbb E_h(D_FU)}{\mathbb E_hD_F}-\frac{\mathbb E_h(PU)}{\mathbb E_hP}\right|\le\frac{2\mathbb E_h|D_F-P|}{\mathbb E_hD_F}.
\]

Lemmas~\ref{lem:adj-two} and~\ref{lem:adj-three} give a positive limit for the denominator on the right and make the numerator small in harmonic absolute mean. Take the lower limit in $T$ for each fixed polynomial before letting its approximation index tend to infinity. This transfers the bounded ratio $U$, rather than the unbounded energy, and proves the local natural bound.
\end{proof}

\subsection{Sharp transfer, the conductor cutoff, and the bandwidth limit}\label{sec:sharp}

The sharp transfer uses the zero count on the entire spectral region and the pair estimate only on separated interior cells.

\begin{lemma}\label{lem:transfer}
Suppose that, for either the simple critical-line count or the distinct-location count, a constant $c$ is a lower bound for the lower limit of the smooth natural averages of the local ratio on each fixed spectral cell and height interval retained in the construction below. Then $c$ is also a lower bound for the lower limit of the corresponding sharp natural ratio of zero counts. In particular this applies to $c=c_\bullet(b)$ in either row of Lemma~\ref{lem:local}, with $0<b<B$.
\end{lemma}

\begin{proof}
Write $p_d=2$ or $5$ and $\dd\mathfrak m$ for the corresponding natural smooth limiting density of Lemmas~\ref{lem:adj-two} and~\ref{lem:adj-three}. This density is absolutely continuous and positive on the regular interiors. Let $E=[1,2]$ or $\Omega$ in the scaled spectral coordinates. For holomorphic forms the smooth coordinate is $(k-1)/T$, whereas sharp membership uses $k/T$. The boundary has zero $\mathfrak m$-mass and the interior has positive mass. Fixed nonnegative smooth inner and outer approximations therefore bracket $T^{-p_d}\#\mathcal F_E(T)$ with limiting masses tending to $\mathfrak m(E)>0$. They can all be supported in a fixed positive-axis or regular compact enlargement. For holomorphic membership inner functions supported a positive distance inside $[1,2]$ qualify for large $T$ in the shifted coordinate; an outer test equal to one on a fixed neighborhood of $[1,2]$ covers the shifted set. These inequalities bracket membership without changing the smooth weights. In degree three the region and the density both descend to the finite Weyl quotient, so we choose cell cutoffs there and then symmetrize them. Only counting and natural mass are needed on the outer cutoffs.

To bound the numerator from below, fix a mesh of size $1/n$ in spectral space (in a chamber modulo Weyl in degree three) and in $[-1,1]$. For fixed $n$ there are finitely many spectral cells with diameter at most a constant times $1/n$, disjoint interiors and null boundaries. Intersect with $E^\circ$ and choose smooth nonnegative $h_i\le1$ supported inside these interiors so that $\sum_i\mathfrak m(h_i)\ge\mathfrak m(E)-1/n$. Such tests exist by inner regularity followed by smooth cutoff of a compact subset of each interior; the union of cell boundaries and $\partial E$ is null. Their sum on each shifted family is at most its membership indicator for large $T$. For the pair calculation allow fixed small enlargements of their supports inside regular compacts. In degree two Maa\ss{} with $\tau<1$, the distance from both signed height ranges is $\gg T$ uniformly on every fixed positive-axis compact; at $\tau=1$ the required separation holds on the fixed interior supports of $[1,2]$ and small enlargements, since $|t|/T\le1$. Holomorphic forms need no gap. In degree three at full height, for each cell discard the height intervals whose closures are within $2/n$ of the range of any of the finitely many signed functions $\pm\Im\mu_j/T$ on its closure. Each shift varies by $O(1/n)$ on a cell (the Weyl-invariant collection suffices on its translates), so at most $O_d(1)$ height intervals of a mesh with lengths $1/n$ are removed. For each retained interval $I$ the gap stays positive on a small fixed support enlargement, with separation from both signs; by taking the intersection of the finitely many such enlarged neighborhoods one can use the same enlargement for all retained $I$ of that cutoff. Total retained length is at least $2-O_d(1/n)$. We use only nonnegativity of the numerators on the discarded intervals.

To sum the counts, take the mesh intervals disjoint and half-open, closing the outside endpoint if needed. Replacing the closed intervals of the local argument by these intervals changes each numerator or denominator by at most $O(\log(2T))$ from the unit-band bound, negligible on the fixed mesh after division by $M$. Let $V$ denote the numerator in the entire window of height $S=T^\tau$ and $V_I$ its restriction. Uniformly on the fixed supports $N_I/(2M)=|I|/2+o(1)$ and $V_I\le N_I$. For every fixed retained $(i,I)$, multiplication of the assumed local bound by the natural smooth mass therefore gives

\[
\liminf_T\frac{1}{2M T^{p_d}}\sum_F (h_i)_F V_I(F)
\ge \mathfrak m(h_i)\frac{|I|}{2}c.
\]

A nonpositive $c$ gives the conclusion immediately. For $c>0$, sum over the retained cells and use nonnegativity of all omitted counts. The lower limit of the sharp numerator over the whole window, divided by $2MT^{p_d}$, is at least $(1-O_d(1/n))(\mathfrak m(E)-1/n)c$. Then send $n\to\infty$. Uniform $N_F/(2M)=1+O(1/\log T)$ by Lemma~\ref{lem:count}, together with the mass bracket, gives $\sum_F N_F/(2MT^{p_d})\to\mathfrak m(E)$ in the sharp family. Dividing yields the ratio of natural sums. The uniform count is what permits this passage from local proportions to sums, and the argument is made at the chosen height $S$ throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:precise}]
Lemmas~\ref{lem:local} and~\ref{lem:transfer} give both inequalities with $B$ replaced by every fixed $0<b<B$. We show that the same proof applies to the conductor restriction before taking the bandwidth limit.

For the analytic conductor in Theorem~\ref{thm:precise}, $\mathfrak C_F/T^d$ differs uniformly by $O(T^{-1})$ on the relevant compacts from $u^2$, $u^2/4$ or $|u_1u_2u_3|$, in the Maa\ss{} degree-two, holomorphic and spherical degree-three families. This follows by multiplying the scaled factors $T^{-1}+|\beta_{j,F}|/T$; in the holomorphic case the duplication shifts are $(k-1)/2,(k+1)/2$. For a positive level the first two limiting functions have finite level sets, and in degree three the level set is planar null: for each fixed $u_1\ne0$ only finitely many $u_2$ solve $|u_1u_2(-u_1-u_2)|=c$, and $u_1=0$ gives none for $c>0$. These sets are also mass-null. Bracket the additional membership condition at $cT^d$ between fixed spectral sublevel regions at $c-\delta,c+\delta$ for $0<\delta<c$. Apply the numerator proof to the smaller and the mass/count upper bound to the larger, which are compact with null boundaries. The limiting masses coalesce as $\delta\downarrow0$ after the $T$ limits. If this mass is positive, the lower bracket has positive mass for sufficiently small $\delta$, by the same null-level-set property. Thus Lemma~\ref{lem:transfer} transfers without loss. This is an analytic-conductor condition on the automorphic form, not a restriction on the conductor of any Dirichlet character.

The function $C_b(f)$ is continuous for $b>0$. Its first term is a constant divided by $b$, and the double integral is Lipschitz in $b$ because $|v-w|\le1$ on the support. We can therefore let $b\uparrow B$ in the fixed-$b$ bounds to obtain

\[
\kappa_{d,\tau}\ge c_{\mathrm{sc}}(B),\qquad \kappa^{\rm d}_{d,\tau}\ge c_{\mathrm D}(B).
\]

This last step concerns the numerical bounds; the trace and pair estimates are used only at strict bandwidth.
\end{proof}

\subsection{Numerical consequences for restricted families}\label{sec:decimals}

For the conductor-restricted families of Theorem~\ref{thm:precise},
Appendix~\ref{app:baseline-cert} gives numerical bounds at $\tau=1$.
The last column of \eqref{eq:baseline-energy-intervals} lists the thresholds
$r$ for these bounds. The following table gives the corresponding margins
$a-Bq-C^+-d_0r$, where $a,q,d_0$ are the intercept, spread coefficient and
denominator in Lemma~\ref{lem:local}, and $C^+$ is the upper endpoint
of the enclosure for $C_B(f)$.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{p{0.22\linewidth}p{0.34\linewidth}p{0.33\linewidth}}
$(B,\text{row})$ & $C_B(f)$ enclosure & exact numerator margin \\
$(3/2,\mathrm{sc})$ & $(1.13699439916,1.13699439917)$ & $8.40666\cdot10^{-9}$ \\
$(3/2,D)$ & $(1.13572875378,1.13572875379)$ & $4.61393\cdot10^{-9}$ \\
$(7/6,\mathrm{sc})$ & $(1.23626908166,1.23626908167)$ & $6.10606\cdot10^{-9}$ \\
$(7/6,D)$ & $(1.23821841419,1.23821841420)$ & $7.09808\cdot10^{-9}$ \\
\end{tabular}
\end{center}

Both denominators are positive. Thus, under the conductor restriction
of Theorem~\ref{thm:precise}, the two proportions at $\tau=1$ strictly
exceed their respective thresholds in \eqref{eq:baseline-energy-intervals}.
The bounds in Table~\ref{tab:full-height} concern the families without
this additional cutoff and are proved separately in Section~\ref{sec:improvements}.

\begin{corollary}\label{cor:intro-short-window}
There is a $0<\tau_0<1$ such that for every fixed $\tau_0<\tau\le1$ the
simple critical-line and distinct-location proportions in either degree-two
family strictly exceed the respective thresholds in the first two rows of
\eqref{eq:baseline-energy-intervals}. The same $\tau_0$ works for every
conductor restriction of positive limiting mass in Theorem~\ref{thm:precise}.
\end{corollary}

\begin{proof}
Both right-hand sides in Theorem~\ref{thm:precise} are continuous in
$B>0$ by \eqref{eq:intro-energy}. The positive margins at $B=3/2$
therefore persist on a left neighborhood of $3/2$. The bounds are the
same for every conductor sublevel set of positive limiting mass, so the
choice of $\tau_0$ is independent of that set.
\end{proof}

The support hypotheses for the signed estimates in Theorem~\ref{thm:precise}
differ from those for counting and removing the harmonic weight. The
following table records the distinction.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{p{0.20\linewidth}p{0.36\linewidth}p{0.34\linewidth}}
Family & Signed estimates & Counting and natural weights \\
\hline
Degree-two Maa\ss{} forms, both parities
& For fixed $0<\tau\le1$ the signed estimate holds at $b<1+\tau/2$ by
Lemmas~\ref{lem:support-11} and~\ref{lem:support-23} and
Appendix~\ref{app:maass-pairs}. Both signed gaps
hold on the fixed interior supports and their enlargements, automatically
at short height. At full height $B=3/2$.
& Lemma~\ref{lem:count} counts zeros and Appendix~\ref{app:adjoint} gives
natural weights and mass on fixed positive-axis collars. The lower outer
collars require no pair estimate at full height. \\
\noalign{\vskip4pt}
All even holomorphic weights
& Lemma~\ref{lem:support-12} and Appendix~\ref{app:petersson-pairs}
give the same range of $\tau,b$ for the
smooth weight in $(k-1)/T$, without a gap condition. At full height
$B=3/2$.
& Lemma~\ref{lem:count} and Appendix~\ref{app:adjoint} apply on
positive-axis collars. Bracketing absorbs the $1/T$ displacement in sharp
membership without identifying the two smooth weights. \\
\noalign{\vskip4pt}
Spherical degree three
& The argument here has $\tau=1$ and $b<7/6$. The fixed Weyl-invariant
regular supports and their regular enlargements satisfy both signed gaps
on the retained height intervals. See Lemma~\ref{lem:support-54} and
Appendices~\ref{app:small-entries}, \ref{app:spherical-pairs}
and~\ref{app:spherical-means}. Here $B=7/6$.
& Lemma~\ref{lem:count} and Appendix~\ref{app:adjoint} apply on regular
collars without a height gap. Proposition~\ref{prop:res} proves
\eqref{eq:main-4} without a full pair estimate at length $T^3$.
Subsection~\ref{subsec:local-polynomials} constructs the admissible tilts
of Lemma~\ref{lem:support-20}. These inputs start from the full spherical
basis before smooth restriction. \\
\end{tabular}
\end{center}

The order of limits is common to the three families. Fix the density and a strict bandwidth, then fix the majorant bandwidth, the length margin, and the small losses. The root zeros and modulus truncation are chosen for the fixed packet length and prescribed saving. Height and spectral cells, smooth cutoffs, the height trim, and the polynomial tilt all stay fixed as $T\to\infty$. The smooth frequency majorants tend to the convolution after their fixed-test limits. The height trim and then the tilt approximation are removed after the corresponding $T$ limits. In particular the $T$-limsup in \eqref{eq:main-4} is inside the limit in $y$. Only after the local bounds do we exhaust the meshes and spectral collars. The conductor bracket shrinks after the fixed-bracket limits, and $b\uparrow B$ is last.

\section{Proofs of Theorems~\ref{thm:main} and~\ref{thm:holo}}\label{sec:improvements}

We now take $S=T$ and impose no additional conductor restriction. The
proportions are ratios of natural sums as in Section~\ref{sec:maass}, with
every zero occurrence included in the denominator. We first prove both
degree-two results. The two degree-three assertions follow in
Subsections~\ref{sec:simple-improvement} and~\ref{sec:distinct-improvement}.

\subsection{A five-site Gram inequality and the degree-two bounds}\label{sec:gram}

The degree-two bounds use the contribution of nearby real sites to the
quadratic energy. The five-site inequality gives a positive contribution
per selected site minus a term proportional to the diameter of the
configuration.

\begin{lemma}\label{lem:five}
Define
\[
\begin{split}
f(v)={}&\bigl(1+.220\cos(2\pi v)-.035\cos(4\pi v)\\
       &\hspace{1.6em}+.015\cos(6\pi v)-.008\cos(8\pi v)\bigr)\mathbf1_{[-1/2,1/2]}(v),
\qquad \mathcal G_f(t)=\int f(v)e^{-2\pi ivt}\dd v.
\end{split}
\]
Let $Y=\{y_i\}$ be a finite set of distinct real sites with labels $m_i$, and put $G_{ij}=\sqrt{m_i m_j}\mathcal G_f(y_i-y_j)$. Set $x=.009265$ and $q=.004520$. Allow either $c=2$ and $m_i=1$ for every $i$, or $c=3.35$ and $m_i\in\{1,2\}$ for every $i$. Then
\begin{equation}\label{eq:main-5}
\operatorname{tr}\phi_c(G)\ge \sum_i(m_i^2+x)-q\operatorname{diam}Y-4x,
\qquad \phi_c(t)=t^2-(t-c)_+^2.
\end{equation}
For $Y=\varnothing$, the trace and the diameter are both zero.
\end{lemma}

\begin{proof}
The absolute values of the four nonconstant coefficients sum to $.278$, so $f$ is nonnegative. The cosine terms integrate to zero on $[-1/2,1/2]$, giving $\int f=1$. The quadratic form of $G$ is the integral of a squared absolute value against $f$, so $G$ is positive semidefinite. The Fourier transform itself need not be nonnegative: $\mathcal G_f(2)=-.0175$.

First suppose the sites are separated by at least $17/20$. In an ordered window of five sites let $d_i=y_{i+1}-y_i$ and $D_{ij}=y_j-y_i$. Lemma~\ref{lem:support-220} gives
\[
\sum_i\gamma_i d_i+\sum_{i<j}w_{ij}m_i m_j \mathcal G_f(D_{ij})^2\ge x=.009265,
\]
where $\gamma=(.001,.00126,.00126,.001)$ has sum $q=.004520$. In order of starting position, the weights at lags $1,2,3,4$ are $(.366,.634,.634,.366)$, $(.486,1.028,.486)$, $(1,1)$ and $(2)$, respectively. Each list sums to two. For fixed gaps, taking all labels to be one minimizes the left side because every pair weight is nonnegative.

The Fourier majorant in Lemma~\ref{lem:support-62} has mass less than $1.675$ and transform zero for $|t|\ge17/20$. Comparing the quadratic forms for $f$ and its majorant therefore bounds $G$ above by the diagonal matrix with entries $m_i$ times the majorant mass. This is bounded above by $cI$ for either choice of labels, so the clipping term vanishes on a separated block. In the sum over consecutive five-site windows, a gap is charged at most $q$ times its length and each pair has total coefficient at most two. These are, respectively, the diameter charge and the off-diagonal part of $\operatorname{tr}G^2$. On a block of $n\ge5$ sites the $n-4$ windows give $(n-4)x$; if $n<5$, the loss $4x$ already covers the entire site contribution. This is the separated-block estimate of Lemma~\ref{lem:support-221}.

For general $Y$, remove disjoint pairs at distance less than $17/20$ until the remaining sites are separated. Lemma~\ref{lem:support-62} gives $\mathcal G_f(t)^2\ge .07$ for each removed pair. At squared overlap $.07$ the larger eigenvalues of the pair matrices for labels $(1,1)$, $(1,2)$ or $(2,1)$, and $(2,2)$ are, respectively,
\[
1+\sqrt{.07}<2,\qquad
\frac{3+\sqrt{1+8(.07)}}2<3.35,\qquad
2+2\sqrt{.07}<3.35.
\]
The increases in the trace of the square over $m_i^2+m_j^2$ are $.14$, $.28$, $.28$ and $.56$ for the four ordered label pairs. Each exceeds $2x$. Convexity of $\phi_c$ makes the pair trace nondecreasing in the eigenvalue spread at fixed sum, so the same lower bound holds at the actual overlap even if an eigenvalue is clipped. Convex pinching then bounds the full trace from below by the sum of the pair traces and the separated-block trace, as in Lemma~\ref{lem:support-221}. The diameter of the separated block is at most $\operatorname{diam}Y$. Thus the five-site estimate alone gives \eqref{eq:main-5}, as stated in Lemma~\ref{lem:support-236}. Appendix~\ref{app:five-cert} gives the continuum inequality and the extension to arbitrary lists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in degree two and of Theorem~\ref{thm:holo}]
The energy bound uses signed prime blocks. The Maa\ss{} and Petersson estimates of Appendices~\ref{app:maass-pairs} and~\ref{app:petersson-pairs} use Lemma~\ref{lem:support-9}, whose zero-location condition for all primitive inducers, including conductor one, is supplied in Subsection~\ref{sec:inputs}. Together with the equal-index estimate in Lemma~\ref{lem:support-38}, the two signed estimates give the averaged energy bound of Appendix~\ref{app:analytic} at fixed cutoff and fixed tilt. Fix
\[
0<b<b'<3/2,\qquad \max(0,2b'-2)<\Delta<1
\]
before choosing the small fixed losses. The convolution of $b^{-1}f(\cdot/b)$ with its reflection is supported in $[-b,b]$.

In the Maa\ss{} case, take the inner cutoff in $t_F/T$ supported in $[1+\delta_{\mathrm{end}},2-\delta_{\mathrm{end}}]$ and the comparison support in $[1+\delta_{\mathrm{end}}/2,2-\delta_{\mathrm{end}}/2]$, with $0<\delta_{\mathrm{end}}<1/4$. The entire height window $[-T,T]$ then stays at distance at least $\delta_{\mathrm{end}}T/2$ from both $t_F$ and $-t_F$. The full trace includes both parities and the Eisenstein spectrum, which we discard only after assembling the nonnegative tilted square. In the holomorphic case, the signed Petersson estimate uses all even weights and requires no such gap. The fixed interior cutoff is in $(k-1)/T$, and the comparison cutoffs bracket the displacements of the sharp endpoints by $1/T$ in that coordinate.

For the zero count, fix $0<\varepsilon_{\mathrm{trim}}<1/4$ and a smooth $H$ supported in $(-1,1)$, with $0\le H\le1$ and $H=1$ on $[-1+2\varepsilon_{\mathrm{trim}},1-2\varepsilon_{\mathrm{trim}}]$. Use $L=2\log T$ and $M=TL/(2\pi)$. Write $N=N(T,F)$, $N_0=N_0(T,F)$ and $N_{\mathrm d}=N_{\mathrm d}(T,F)$ for the full-window counts. If $N_{\mathrm{out}}$ counts occurrences in the two collars outside the core, then Lemma~\ref{lem:count} gives, uniformly,
\[
N_{\mathrm{out}}\le4\varepsilon_{\mathrm{trim}} M+o(M),\qquad N=2M+o(M),\qquad \operatorname{tr}A=M\int H+o(M).
\]
In the operator of Lemma~\ref{lem:support-16}, select the simple real core sites for the simple count (row $\mathrm{sc}$) and the real core sites of multiplicity one or two for the distinct count (row $\mathrm D$). Each selected site has weight one, and the Gram coordinates $y_i=bLz_i/(2\pi)$ have diameter at most $2bM$. With $p_+$ the positive index of the operator remaining after the selection, the inertia bound of Lemma~\ref{lem:support-16} and Lemma~\ref{lem:five} give
\begin{equation}\label{eq:degree-two-debit}
\operatorname{tr}A^2\ge 2c\operatorname{tr}A-2bqM-4x-
\biggl[c^2p_++\sum_{i\,\mathrm{selected}}(2cm_i-m_i^2-x)\biggr].
\end{equation}

For the simple count, let $s$ be the number of selected sites. Every unselected real core site and every nonreal core pair uses at least two occurrences for at most one positive index. Bounding the collar index by $N_{\mathrm{out}}$ gives $p_+\le (N-s)/2+N_{\mathrm{out}}$. Each selected site contributes $3-x$ to the bracket in \eqref{eq:degree-two-debit}, which is at most $2N+(1-x)s+4N_{\mathrm{out}}\le 2N+(1-x)N_0+4N_{\mathrm{out}}$.

For the distinct count put $\gamma_{\mathrm{D},5}=3.7$ and $\mathfrak{d}=2-x$. A selected site of multiplicity $m=1,2$ contributes $2cm-m^2-x=\gamma_{\mathrm{D},5} m+\mathfrak{d}$. An unselected real core site has at least three occurrences and one location, so $c^2\le3\gamma_{\mathrm{D},5}+\mathfrak{d}$ covers its positive index. Each nonreal core pair consists of two distinct complex locations and has at least two occurrences, so $c^2\le2\gamma_{\mathrm{D},5}+2\mathfrak{d}$ covers its index. Thus the bracket is at most $\gamma_{\mathrm{D},5} N+\mathfrak{d} N_{\mathrm d}+c^2R$.

Divide \eqref{eq:degree-two-debit} by $2M$, average at fixed tilt and apply \eqref{eq:main-3} to the left side. In each row, use $N/(2M)=1+o(1)$ to replace the count divided by $2M$ by the count divided by $N$, with uniform error $o(1)$. For the simple count the result is
\[
(1-x)\liminf_{T\to\infty}\mathbb E_{h,P}(N_0/N)
\ge 2\int H-2-bq-8\varepsilon_{\mathrm{trim}}-\tfrac12 C_b(f)\int H^2.
\]
For the distinct count the corresponding inequality is
\[
\mathfrak{d}\liminf_{T\to\infty}\mathbb E_{h,P}(N_{\mathrm d}/N)
\ge c\int H-\gamma_{\mathrm{D},5}-bq-2c^2\varepsilon_{\mathrm{trim}}-\tfrac12 C_b(f)\int H^2,
\qquad c=3.35.
\]
Taking $\varepsilon_{\mathrm{trim}}\downarrow0$ after the $T$ limits makes $\int H$ and $\int H^2$ tend to two and removes the collar charges. Since $2c-\gamma_{\mathrm{D},5}=3$ in the distinct count, the respective lower bounds are
\[
\frac{2-C_b(f)-bq}{1-x},\qquad \frac{3-C_b(f)-bq}{2-x}.
\]

The passage to natural sums uses only the bounded ratios $N_X/N\in[0,1]$ for $X\in\{0,\mathrm d\}$. For each fixed $b$, apply the bounded-observable inequality in the proof of Lemma~\ref{lem:local} with the admissible adjoint approximants and the positive smooth natural mass of Lemma~\ref{lem:adj-two}. Take the $T$ limits at fixed spectral cutoff, height trim and tilt before removing these approximations. The inner cutoffs exhaust the original sharp interval, and the outer cutoffs enter only in the mass comparison. By Lemma~\ref{lem:count}, $N/(2M)=1+o(1)$ uniformly on the whole sharp family. The ratio of natural sums is the natural mean of $(N_X/N)(N/(2M))$ divided by the natural mean of $N/(2M)$. The uniform count thus restores the full sharp denominator.

Only the transferred constants are evaluated at the limiting bandwidth $b\uparrow3/2$. For
\[
C_b(f)=b^{-1}\int f(u)^2\dd u+\iint\min(b|u-v|,1)f(u)f(v)\dd u\dd v,
\]
Lemma~\ref{lem:support-63} gives continuity in $b$ and $1.13436775603<C_{3/2}(f)<1.13436775605$ for this density. The bounds of Appendix~\ref{app:five-cert} are therefore
\[
\frac{2-C_{3/2}(f)-(3/2)q}{1-x},\qquad
\frac{3-C_{3/2}(f)-(3/2)q}{2-x}
\]
in each family. With $C^+=1.13436775605$, the exact numerator margins are
\[
\begin{aligned}
2-\tfrac32 q-C^+-(1-x)(.86688392)&=\frac{271}{78125000000},\\
3-\tfrac32 q-C^+-(2-x)(.93375172)&=\frac{68179}{5000000000000}.
\end{aligned}
\]
Both denominators and both margins are positive, giving the two strict inequalities.
\end{proof}

\subsection{Simple critical-line zeros in degree three}\label{sec:simple-improvement}

For the simple critical-line zeros in Theorem~\ref{thm:main} we use a wider frequency window than in Theorem~\ref{thm:precise}. The density is chosen for that window, and the zero count itself uses the simple-zero inequality without a Gram contribution.

\begin{lemma}\label{lem:extended-simple}
Put $S=T$, $L=3\log T$, $M=TL/(2\pi)$, $b=1.3054$ and $b'=1.307$. Let $f_*$ be the even probability density of Appendix~\ref{app:additional-cert}, Lemma~\ref{lem:support-71}, given by
\[
f_*(v)=\left(\frac{9512517}{8000000}-\frac{2767839}{1000000}v^2
 +\frac{428673}{100000}v^4-\frac{167937}{31250}v^6\right)\mathbf1_{[-1/2,1/2]}(v).
\]
Use $W=f_{*,b}*f_{*,b}$, where $f_{*,b}(u)=b^{-1}f_*(u/b)$.

Fix a nonzero, smooth, nonnegative Weyl-invariant cutoff $h$ compactly supported in the regular tempered plane and extended by zero at nontempered parameters. Take fixed nested regular comparison supports and a regular enlargement. Let $I\subset[-1,1]$ be a closed interval of positive length such that
\[
|\sigma v-\Im\omega_j|\ge c>0 \qquad(v\in I,\ \sigma=\pm1,\ j=1,2,3)
\]
for every scaled center $\omega$ on the enlargement. Fix $0<\varepsilon_{\mathrm{trim}}<1/4$ and a real $H\in C_c^\infty(I^\circ)$ with $0\le H\le1$, equal to one on the closed interval $I_{\varepsilon_{\mathrm{trim}}}$ obtained by trimming length $\varepsilon_{\mathrm{trim}}|I|$ at each end. Extend $H$ smoothly by zero.

Let $P$ be an admissible polynomial in finitely many real and imaginary local Hecke coordinates, nonnegative on the cuspidal and both Eisenstein spectra, with positive limiting harmonic mean $a(P)$. Form the self-adjoint operator $A$ of Lemma~\ref{lem:support-16} with window $W$, using the conjugation-stable multiset of all completed zero occurrences with $\Re z_\rho/T\in I$ and the weights of Lemma~\ref{lem:count}. Then
\begin{equation}\label{eq:main-8}
\limsup_{T\to\infty}\mathbb E_{h,P}\frac{\operatorname{tr}A^2}{M}
\le \|H\|_2^2 C_{1.3054}(f_*).
\end{equation}
\end{lemma}

\begin{proof}
The frequency support allows a length cutoff at $N_{\rm pad}=T^{3.94}$. To see this, fix an even, smooth, nonnegative majorant $V\ge W$ supported in $[-b',b']$. For fixed $0<\varepsilon_H<1$, the exact height Fourier cutoff in Appendix~\ref{app:extended-cap} confines all the prime and prime-power frequencies sampled by $V$ to length at most
\[
T^{3b'}\exp(4\pi T^{-1+\varepsilon_H})=T^{3.921}\exp(4\pi T^{-1+\varepsilon_H})
 <N_{\rm pad}/2
\]
for all sufficiently large $T$, since $3.94-3b'=19/1000$. This bound includes the height collar. Fix a smooth function $0\le\zeta_0\le1$ on the nonnegative axis that equals one on $[0,1/2]$ and vanishes on $[1,\infty)$. The common length cutoff $\zeta_0(n/N)$ with $N=N_{\rm pad}$ therefore preserves every term for the sharp height transforms.

The uncut height pairing determines the test on each prime box. Use the Fourier conventions
\[
\widehat V(\zeta)\coloneqq\int_{\R} V(u)e^{-2\pi i u\zeta}\dd u,\qquad
\check V(\theta)\coloneqq (2\pi)^{-1}\widehat V(\theta/(2\pi)),\qquad
V(u)=\int_{\R}\check V(\theta)e^{iu\theta}\dd\theta.
\]
Thus the inverse shift weight is $(2\pi)^{-1}\int_{\R}V(u)e^{-iu\theta}\dd u$. For either height sign $\sigma\in\{+1,-1\}$ and any positive real $p,q$, put
\[
\Theta_{\sigma,p}(u)\coloneqq\frac{T}{2\pi}\widehat H\left(\frac{T}{2\pi}(\sigma\log p-Lu)\right),
\]
where $\widehat H$ uses the same Fourier convention as $\widehat V$. The shifted pairing is
\begin{equation}\label{eq:extended-cap-4}
\begin{aligned}
M^{-1}\int_{\R} e^{i\theta u}\Theta_{\sigma,p}(u)\overline{\Theta_{\sigma,q}(u)}\dd u
 &= L^{-2}q^{i\sigma\theta/L} B_{\theta,\sigma}(T\log(p/q)),\\
B_{\theta,\sigma}(w)&\coloneqq\int_{\R} H(v)H(v+\theta/(TL))e^{-i\sigma vw}\dd v.
\end{aligned}
\end{equation}
This is Lemma~\ref{lem:support-19} with $S=T$. Indeed, set $r=T(\sigma\log q-Lu)/(2\pi)$, $a=\sigma T\log(p/q)/(2\pi)$ and $\delta_H=\theta/(TL)$. The normalized pairing is $L^{-2}q^{i\sigma\theta/L}$ times $\int \widehat H(r+a)\overline{\widehat H(r)}e^{-2\pi i\delta_H r}\dd r$. The Fourier transform of $v\mapsto H(v-\delta_H)e^{-2\pi ia(v-\delta_H)}$ is $\widehat H(r+a)e^{-2\pi i\delta_H r}$. Plancherel followed by translation gives \eqref{eq:extended-cap-4}.

With the length cutoff in place, use the Fourier-truncated test $H^\sharp$ of Appendix~\ref{app:extended-cap} and replace $\widehat{H^\sharp}$ by $\widehat H$ on the whole cutoff range, separately for each height sign and with primes of the fixed tilt omitted as in Appendix~\ref{app:extended-cap}. Define $\Theta^\sharp_{\sigma,p}$ by replacing $\widehat H$ with $\widehat{H^\sharp}$ in $\Theta_{\sigma,p}$. Each scaled height factor is $O(T)$, and Schwartz decay bounds the difference by $O_J(T^{1-J\varepsilon_H})$. Cauchy--Schwarz and the bounded diagonal moments at fixed multiples bound the full trace entries, also with the fixed local polynomial inserted. Telescoping the product of the two height factors and summing the logarithmically weighted primes in the cutoff range gives the error of Lemma~\ref{lem:support-88},
\[
O_J\bigl(M^{-1}T^{2-J\varepsilon_H}N_{\rm pad}\log^2(2N_{\rm pad})\bigr)=o(1)
\]
for sufficiently large fixed $J$. Thus this is a comparison of the sharp and uncut transforms throughout the length range, not an identity between those transforms. After the signed estimates, use the same comparison to restore the sharp factors before separating the two first-prime signs and the gamma main term. The error estimates use the global gamma and zero-count bounds of Lemma~\ref{lem:count}; the frequency separation is for the sharp transforms.

The decay in the log ratio puts the two variables in a common box. Before ordering the trace indices, partition the first variable into $O(\log T)$ smooth pieces of fixed shape, with finitely many pieces per multiplicative scale and each supported strictly inside an interval $(X,2X)$. Such pieces are obtained by subdividing each rescaled dyadic annulus into finitely many multiplicative intervals of ratio strictly less than two and surrounding each with an interval of ratio two. In the second variable take a smooth bump supported in the same $(X,2X)$ and equal to one on a fixed neighborhood of the first cutoff's support. Write $\mathsf{B}_X$ and $\widetilde{\mathsf{B}}_X$ for these cutoffs in the scaled variables. The omitted ratios have $|\log(p/q)|\gg1$. By \eqref{eq:extended-cap-4} and the full entry bound of Lemma~\ref{lem:support-88}, they contribute a rapidly decreasing error over the whole length range, also after transposition. The bump equals one on the diagonal wherever the first cutoff is nonzero, so the cutoffs still sum to one there.

For a common length parameter $N$ and a box of scale $X\ll N$, set $p=Xx$, $q=Xy$ and $w=T\log(x/y)$ on the whole box, both at the prime atoms and on the continuous parts of the discrepancy measures. Use the product cutoff
\[
 C_{X,N}(x,y)\coloneqq\mathsf{B}_X(x)\widetilde{\mathsf{B}}_X(y)\zeta_0(Xx/N)\zeta_0(Xy/N).
\]
Keep $L^{-2}$ outside the box test. The tests in the ordered trace variables are
\begin{align}
\mathcal T_{X,+,\theta}(x,y;N)
 &\coloneqq\frac{C_{X,N}(x,y)}{\sqrt{xy}}\,q^{i\theta/L}B_{\theta,+}(w),\label{eq:long-test-plus}\\
\mathcal T_{X,-,\theta}(x,y;N)
 &\coloneqq\frac{C_{X,N}(y,x)}{\sqrt{xy}}\,p^{-i\theta/L}B_{\theta,-}(-w).\label{eq:long-test-minus}
\end{align}
For the negative square we exchange the two variables in the entire test when ordering the trace indices. The cutoff is therefore transposed, and \eqref{eq:extended-cap-4} gives $B_{\theta,-}(-w)=B_{\theta,+}(w)$. The phase remains $p^{-i\theta/L}$, also on the diagonal, with no further conjugation. The twists and modulus ratios in each orientation are those of the resulting ordered trace indices.

Both tests are supported in $(1,2)^2$. On each box the derivatives of the length cutoff are $\partial_x^k\zeta_0(Xx/N)=(X/N)^k\zeta_0^{(k)}(Xx/N)=O_k(1)$, including in the transition, with the same bound in $y$. The smooth factors outside $B_{\theta,\sigma}$ have fixed-order seminorms $O_k((1+|\theta|)^k)$. Integration by parts in $v$ gives arbitrary decay of $B_{\theta,\sigma}(w)$ in $1+|w|$ uniformly in the translate. The shift inversion is absolutely integrable: $\check V$ is Schwartz, and Cauchy--Schwarz bounds the normalized pairing on the left of \eqref{eq:extended-cap-4} uniformly in $\theta$ by the height $L^2(\dd u)$ norms with the normalization $M^{-1}$.

The spectral calculation uses the full spherical packet of Lemmas~\ref{lem:support-54} and~\ref{lem:support-25}, of width $T^{1-\eta}$, divided by its identity coefficient. The analytic modulus truncation precedes the restriction to the regular spectral region, and both short terms are rapidly decreasing. Fix the polynomial index range and the desired rapid decay before selecting the fixed packet root zeros and the truncation. For the application of Appendix~\ref{app:small-entries} below the transition, first fix $0<\varepsilon_{\mathrm{tr}}<1/10$, then a fixed margin, for instance $\varepsilon_{\mathrm{tr}}/2$ after allowing the fixed twist multiples. Choose the entry-error exponent $0<\upsilon<\varepsilon_{\mathrm{tr}}/4$, and then make the packet width loss $\eta$ small enough for these bounds and the strict savings below. On the common intervals $[X,2X]$ just constructed, these choices allow us to apply Appendix~\ref{app:small-entries} strictly below the transition. The remaining boxes have $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll N_{\rm pad}$ and the original common modulus rectangle $D_i\le U_*\ll XT^{-2+C_s\eta}$.

The order of the twists is fixed by the arithmetic orientation in \eqref{eq:main-2}. Write $m=l_1p$, $n=l_2q$ for each ordered pair. For the term $\overline{\lambda(l_1)}\lambda(l_2)$ of the polynomial, the ordinary index for the positive height sign is instead $l_2p$, so interchange the names of the two twists. For the negative sign use the transposition in \eqref{eq:long-test-minus}, as dictated by the trace convention of Subsubsection~\ref{sec:energy}. Retain every geometric sign $\boldsymbol{\mathfrak s}=(\mathfrak s_1,\mathfrak s_2)\in\{\pm1\}^2$ and each fixed polynomial coefficient, which need not be positive. In this orientation the normalized residue-class factor is
\[
F_{\boldsymbol{\mathfrak s}}(a,b_0)=\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2 b_0,l_1a,1;D_1,D_2)}{D_1D_2}.
\]
The identity-normalized long kernel $K_{\boldsymbol{\mathfrak s}}(x,y)$ is evaluated at $(-\mathfrak s_1mD_2/D_1^2,-\mathfrak s_2nD_1/D_2^2)$ with $m=l_1Xx$ and $n=l_2Xy$ throughout the box. For a unit class $a$ define
\[
\dd E_{D,a}(x)=X^{-1/2}\left(\sum_{p\equiv a\ (D)}(\log p)\,\delta_{p/X}-\frac{X}{\varphi(D)}\dd x\right).
\]
Let $\sigma$ be the sign of the original height square. The test against $\dd E_{D_1,a}(x)\dd E_{D_2,b_0}(y)$ is
\[
F_{\boldsymbol{\mathfrak s}}(a,b_0)K_{\boldsymbol{\mathfrak s}}(x,y)\,
\mathcal T_{X,\sigma,\theta}(x,y;T^{3.94}),
\]
using \eqref{eq:long-test-plus} and \eqref{eq:long-test-minus} with $N=N_{\rm pad}$. The two factors of $\sqrt X$ from the discrepancy measures cancel the factor $X^{-1}$ in $1/\sqrt{pq}$, so no further power of $X$ appears outside the test.

Sum over both height signs, all geometric signs, twists and boxes, and integrate against $L^{-2}\check V(\theta)\dd\theta$. In the high boxes the moduli are smaller than the primes. The discrepancy includes equal-prime atoms, which are separate from the trace Kronecker term.

The product of the two unit means contributes the negative logarithmic term in the signed first-prime estimate of Appendix~\ref{app:extended-cap}. Adding the Kronecker term gives the density $\min(|u|,1)\dd u$. Let $Q_\sigma$ denote the first-prime sum with its smooth length cutoff and $\mathcal T_\omega$ the full identity-normalized packet trace. Then
\begin{equation}\label{eq:main-9}
\begin{split}
\mathcal T_\omega\left(P\sum_{\sigma=\pm1}\|Q_\sigma\|_V^2\right)
={}&a(P)\|H\|_2^2\int\min(|u|,1)V(u)\dd u\\
 &+\mathcal R_{\omega,T}(P,V)+o(1).
\end{split}
\end{equation}
The squared frequency norm $\|Q_\sigma\|_V^2$ is the integral against $V$ normalized by $M^{-1}$ as in Appendix~\ref{app:extended-cap}, and $\mathcal R$ is the sum of the one- and two-discrepancy terms in that normalization. Appendix~\ref{app:extended-cap} separately provides the cuspidal prime-power reduction and exact signed frequency separation. The errors are uniform on the fixed comparison centers. By Appendix~\ref{app:extended-sum}, the sum of the one-discrepancy terms and the sum of the two-discrepancy terms outside the following sector of the high boxes are uniformly $o(1)$:
\begin{equation}\label{eq:main-A}
D_+=\max(D_1,D_2)>T^{29/20},\qquad 0<|r_0-1|\le T^{-1+10\varepsilon},
\qquad r_0=(l_1/l_2)^{1/3}D_2/D_1.
\end{equation}
Choose the small fixed loss $\varepsilon$ and then $\eta<\varepsilon/10$ so that the margins below the transition and the strict savings below hold. Neither the evaluation of the means in Appendix~\ref{app:extended-cap} nor positivity of the assembled spectral square gives a sign for the remaining geometric term, which we estimate in absolute value.

The arithmetic estimates use the fixed tests of Appendices~\ref{app:narrow} and~\ref{app:partner} for the single discrepancies and the complementary moduli. The Dirichlet zero-location theorem and its classical identification in Subsection~\ref{sec:inputs} supply the hypothesis of Lemma~\ref{lem:support-9} for every primitive inducer of the characters used here, including conductor one. Each conductor divides its modulus, and the theorem covers complex characters at all translated ordinates. Boundary nonvanishing and the principal pole are handled separately. Lemma~\ref{lem:support-9} bounds the individual smoothed character tests. The estimate for their products uses the additional pairing over moduli.

For Lemma~\ref{lem:support-118} choose fixed smooth positive-axis cutoffs $\phi_1,\phi_2$ equal to one on the projections of the spatial box. In the Chinese remainder decomposition write $D_i=h_i d_i$, with $h_i$ containing the full powers of the primes common to $D_1$ and $D_2$. Then $(h_1h_2,d_1d_2)=1$ and $(d_1,d_2)=1$. At shared primes use the pairing of Lemma~\ref{lem:support-24}. For arguments $(A_0,B_0,C_0,D_0)$ and moduli $(E_1,E_2)$, the two argument gcds in Blomer--Buttcane--Maga \cite[Lemma~5, equation~(4.1)]{BBM} are $\gcd(A_0C_0,[E_1,E_2])$ and $\gcd(B_0D_0,[E_1,E_2])$, both with the least common multiple. The varying arguments are unit representatives and the Chinese remainder dilations are units. Hence the argument valuations are bounded by those of the fixed twists, even when the shared exponents differ. The modulus-one group is included.

For the second exclusive classical factor, unit rescaling and inversion give
\[
\Kl_2(kB_0,D_0;q_{\mathrm{ex}})=\Kl_2(B_0,kD_0;q_{\mathrm{ex}})=\Kl_2(kD_0,B_0;q_{\mathrm{ex}})
\]
for $k$ a unit modulo $q_{\mathrm{ex}}$, whether or not $B_0$ is a unit. The complementary periods and their residue multiplicities thus agree with those of Lemma~\ref{lem:support-118}, including for a nonunit fixed twist. For any subset of the band $D_+\asymp Y$, $|r_0-1|\le\Delta_0<1/2$, apply that lemma with the product of $\phi_1(x)x^{iv_1}$ and $\phi_2(y)y^{iv_2}$. The sum of the absolute paired discrepancy tests against $F_{\boldsymbol{\mathfrak s}}$ is bounded by
\[
\ll B_1B_2Y^{1+\delta}(1+\sqrt{\Delta_0}Y^{1/4}),\qquad
B_i=\log^2(2T+|v_i|),
\]
with arbitrarily small fixed $\delta>0$.

The sector in \eqref{eq:main-A} requires a pointwise Fourier majorant common to every modulus pair in the band. Lemma~\ref{lem:support-121} provides such a majorant in the variables $(\log y,T\log(x/y))$ after rapid uniform value replacements on the box. Its integral with weight $\log^4(2T+|\alpha|+T|\beta|)$ is $\ll (1+|\theta|)^C T^{-2+O(\varepsilon)}$, uniformly on the modulus bands and the comparison centers. The value errors are negligible even before Fourier inversion. On the fixed box the sum of the unit-class total variations for one modulus is $O(\sqrt X\log(2X))$, and the modulus counts and arithmetic factors are all polynomially bounded. Smooth inversion holds at the atoms as well as on the continuous parts. In the original variables the Fourier characters have $v_1=T\beta$ and $v_2=\alpha-T\beta$, so the weight in the integral controls $B_1B_2$ up to an absolute constant. The common majorant can be integrated against the coupled modulus bound of Lemma~\ref{lem:support-118}. An upper bound for separate Fourier $L^1$ norms would not justify this operation.

Taking $\Delta_0=T^{-1+10\varepsilon}$ gives, before shift integration, a band bound of
\[
\ll (1+|\theta|)^C T^{-2+O(\varepsilon)}
\bigl(Y^{1+\delta}+T^{-1/2+5\varepsilon}Y^{5/4+\delta}\bigr).
\]
Since $Y\ll XT^{-2+C_s\eta}\ll T^{1.94+C_s\eta}$, the exponents before the small losses are $-2+1.94=-.06$ and $-2-1/2+5(1.94)/4=-.075$. Both remain negative for sufficiently small fixed losses. The logarithmically many bands and boxes, finitely many signs and twists, and integration against the Schwartz function $\check V$ preserve a uniform $o(1)$ bound for the complex sum, with the equal-prime atoms retained. Together with Appendix~\ref{app:extended-sum}, this yields $\sup_\omega|\mathcal R_{\omega,T}(P,V)|=o(1)$. The narrow-sector estimate supplies the saving at this length rather than an application of Appendix~\ref{app:spherical-pairs} at $\Delta=.94$.

The transition from \eqref{eq:main-9} to \eqref{eq:main-8} uses positivity only on the spectral side. Discard the two Eisenstein parts on the assembled nonnegative $P$-tilted first-prime square. Apply Lemma~\ref{lem:support-28} to the resulting nonnegative cuspidal statistic, taking that statistic as its own polynomially bounded majorant on the test and comparison supports. The packet cusp mass is $1+o(1)$ by Lemma~\ref{lem:support-25}, and the counting and reciprocal bounds are those of Lemma~\ref{lem:support-44}. The uniform estimate survives this comparison, and the physical tilted probability has normalizing factor $a(P)+o(1)>0$. By the exact cutoff, the cuspidal prime-power norm reduction, and the separation of gamma and both signed prime frequencies in Appendix~\ref{app:extended-cap}, the energy for the fixed $V$ and trim is bounded in the limit by
\[
\|H\|_2^2\left(V(0)+\int\min(|u|,1)V(u)\dd u\right).
\]
The atom $V(0)$ comes from gamma. The discarded terms have negligible cuspidal norm and the main terms have bounded normalized norm, so Cauchy--Schwarz makes the discarded terms negligible in the square. By the energy identity of Lemma~\ref{lem:support-16}, the energy for $W$ is $\operatorname{tr}A^2/M$ and is bounded by the energy for $V$.

The continuous convolution $W$ has even smooth majorants supported in $[-b',b']$ and converging uniformly to it. Convolve $W$ with even nonnegative approximate identities of shrinking support, and add the uniform error times a fixed even nonnegative smooth bump equal to one on $[-b,b]$ and supported in $[-b',b']$. On $[-b,b]$ the added term covers the uniform error, and outside that interval the convolution is nonnegative. Take the $T$ upper limit for each fixed majorant before passing to $W$. Evenness and the convolution formula give
\[
W(0)=b^{-1}\int f_*(v)^2\dd v,\qquad
\int\min(|u|,1)W(u)\dd u=\iint\min(b|v-w|,1)f_*(v)f_*(w)\dd v\dd w.
\]
This is \eqref{eq:main-8}.
\end{proof}

\begin{lemma}\label{lem:simple-three}
For the entire sharp spherical family on $\Omega$ in Section~\ref{sec:maass},
\begin{equation}\label{eq:main-10}
\kappa_3\ge 2-C_{1.3054}(f_*)>0.81530203155.
\end{equation}
\end{lemma}

\begin{proof}
Fix $h,I$ as in Lemma~\ref{lem:extended-simple}. The weights of Lemma~\ref{lem:support-37} are constant at repetitions and equal to one at real core points, so the operator of Lemma~\ref{lem:support-16} satisfies \eqref{eq:zero-reward-simple}. Here $N_{0,I}$ counts simple real $z$ locations, which correspond to simple critical-line zeros in the original variable. Both the occurrence count and the weighted trace include the nonreal sites. Lemmas~\ref{lem:count} and~\ref{lem:support-37} give $N_I=|I|M+O(T+\log^2 T)$, the corresponding count on each fixed subinterval, and $\operatorname{tr}A=M\int H+o(M)$, uniformly. Apply Lemma~\ref{lem:zero-reward-trim} at fixed admissible tilt $P$ with energy bound \eqref{eq:main-8} and $C=C_b(f_*)$. This yields
\[
 \liminf_{T\to\infty}\mathbb E_{h,P}\!\left(\frac{N_{0,I}}{N_I}\right)\ge 2-C_b(f_*).
\] This uses the simple-zero inequality and the single interior bandwidth $b=1.3054$.

The local bound transfers to natural weights by approximation of the adjoint value. For fixed $h$, Proposition~\ref{prop:res} gives the iterated harmonic $L^1$ approximation by finite Euler products. Subsection~\ref{subsec:local-polynomials} replaces those products by the admissible polynomial tilts of Lemma~\ref{lem:support-20}, preserving the vanishing iterated error. Appendix~\ref{app:adjoint} and Lemma~\ref{lem:support-46} supply the positive adjoint mean and natural smooth mass, with the uniform reciprocal and counting bounds of Lemma~\ref{lem:support-44}. Apply the approximation to the bounded observable $N_{0,I}/N_I\in[0,1]$. The absolute error in its harmonic numerator is at most the harmonic $L^1$ error in the approximation to $D_F$. The same bound with observable one gives convergence of the normalizers to the same positive mean. Sending the tilt index to infinity after the $T$ limits gives the local bound in the natural $h$-average. The energy itself is never unweighted by this approximation.

The sharp summation of Lemma~\ref{lem:transfer} now applies with constant $2-C_b(f_*)$. In each small regular spectral cell omit height intervals about the shift ordinates for both signs on the enlargement. The uniform subinterval counts make the proportion of occurrences in these strips tend to zero as the mesh shrinks. The omitted spectral collars likewise have vanishing mass by the natural smooth mass estimate and the planar-null boundary of $\Omega$, whose interior has positive limiting mass. On each retained fixed cell and interval, $N_I/(2M)=|I|/2+o(1)$ converts the bounded local ratio into a contribution to the sharp numerator. Uniformly on the whole family, $N_F/(2M)=1+O(1/\log T)$ normalizes the sharp denominator, including the omitted strips. Summing first at fixed mesh and then exhausting the cells yields $\kappa_3\ge 2-C_b(f_*)$. The signed gaps are needed only on the local comparison cells, not on all of $\Omega$.

The strict rational enclosure in Lemma~\ref{lem:support-71} is $1.18469796844<C_{1.3054}(f_*)<1.18469796845$. Subtracting its upper endpoint from two gives the strict lower bound $0.81530203155$. The polynomial integrals in Lemma~\ref{lem:support-71} give $C_{1.3054}(f_*)=1.1846979684459139627785\ldots$; the proof uses only the exact enclosure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in degree three: simple zeros]
Lemma~\ref{lem:simple-three}, specifically \eqref{eq:main-10}, gives the strict bound for $\kappa_3$ in the sharp spherical family. The distinct-location assertion is proved in Subsection~\ref{sec:distinct-improvement}.
\end{proof}

\subsection{Distinct zero locations in degree three}\label{sec:distinct-improvement}

The distinct-location bound combines the five-site Gram inequality with the spherical energy estimate at a fixed bandwidth just below $4/3$. The numerical comparison is made at $4/3$, while the trace estimate is used only at the smaller bandwidth.

\begin{lemma}\label{lem:extended-num}
Use $f,\mathcal G_f,x,q$ from Lemma~\ref{lem:five} and put $c=3.35$, $\gamma_{\mathrm{D},5}=2c-3=3.7$ and $\mathfrak{d}=2-x=1.990735$. Write $B_{\rm ext}=4/3$ in this subsection and fix the bandwidth
\[
b=B_{\rm ext}-\frac1{3\cdot10^{12}}=1.333333333333.
\]
Then $Q_b\coloneqq (3-bq-C_b(f))/\mathfrak{d}>0.91315489908$. The number $B_{\rm ext}$ is used only in the numerical comparison and does not change $B$ in Theorem~\ref{thm:precise}.
\end{lemma}

\begin{proof}
The energy integral can be evaluated at $B_{\rm ext}$ through the autocorrelation
\[
R_f(t)=\int_{-1/2}^{1/2-t} f(v)f(v+t)\dd v,\qquad 0\le t\le1.
\]
Write $\beta_{\mathrm{exp},0}=1$ and $\beta_{\mathrm{exp},j}=\beta_{\mathrm{exp},-j}=\beta_{\mathrm{cos},j}/2$ for $1\le j\le4$, where $\beta_{\mathrm{cos},j}$ is the $j$th cosine coefficient in \eqref{eq:fivecert-density}. In the exponential expansion of the integrand the terms with indices $j+k=0$ give the factor $1-t$. For $j+k\ne0$, the integral of the two exponentials over the overlap is
\[
\frac{(-1)^{j+k}}{2\pi i(j+k)}\bigl(e^{-2\pi ijt}-e^{2\pi ikt}\bigr).
\]
Pairing opposite indices gives
\[
\begin{aligned}
R_f(t)&=(1-t)\biggl(1+2\sum_{j=1}^4\beta_{\mathrm{exp},j}^2\cos(2\pi jt)\biggr)
       +\frac1\pi\sum_{j=1}^4b_{\mathrm{ac},j}\sin(2\pi jt),\\
b_{\mathrm{ac},j}&=\sum_{\substack{-4\le k\le4\\ k\ne-j}}\frac{2(-1)^{j+k+1}\beta_{\mathrm{exp},j}\beta_{\mathrm{exp},k}}{j+k}.
\end{aligned}
\]
Here $R_f(0)=1024957/1000000$ and
\[
(b_{\mathrm{ac},1},b_{\mathrm{ac},2},b_{\mathrm{ac},3},b_{\mathrm{ac},4})=\left(\frac{421993}{2000000},\frac{59857}{4800000},
                              \frac{19489}{5600000},\frac{1433}{1050000}\right).
\]
Because $f$ has mass one, $2\int_0^1R_f(t)\dd t=1$. Set $\ell_{\mathrm{sat}}=1/B_{\rm ext}=3/4$. The factor $\min(B_{\rm ext}t,1)$ differs from one only for $0\le t<\ell_{\mathrm{sat}}$, so
\[
C_{B_{\rm ext}}(f)=R_f(0)/B_{\rm ext}+1+2\int_0^{\ell_{\mathrm{sat}}}(B_{\rm ext}t-1)R_f(t)\dd t.
\]
The integral of $(B_{\rm ext}t-1)(1-t)$ over $[0,\ell_{\mathrm{sat}}]$ is $-\ell_{\mathrm{sat}}+(B_{\rm ext}+1)\ell_{\mathrm{sat}}^2/2-B_{\rm ext}\ell_{\mathrm{sat}}^3/3$. Integration by parts, using $B_{\rm ext}\ell_{\mathrm{sat}}=1$, gives for $k=2\pi j$
\[
\begin{aligned}
\int_0^{\ell_{\mathrm{sat}}}(B_{\rm ext}t-1)(1-t)\cos(kt)\dd t
 &=\frac{(B_{\rm ext}-1)\cos(k\ell_{\mathrm{sat}})-(B_{\rm ext}+1)}{k^2}
   +\frac{2B_{\rm ext}\sin(k\ell_{\mathrm{sat}})}{k^3},\\
\int_0^{\ell_{\mathrm{sat}}}(B_{\rm ext}t-1)\sin(kt)\dd t
 &=-\frac1k+\frac{B_{\rm ext}\sin(k\ell_{\mathrm{sat}})}{k^2}.
\end{aligned}
\]
Evaluating the trigonometric terms at $k\ell_{\mathrm{sat}}=3\pi j/2$ yields
\[
C_{B_{\rm ext}}(f)=\frac{4824871}{4000000}-\frac{3954991}{16000000\pi^2}
                         -\frac{59171023}{378000000\pi^3}.
\]

A rational enclosure for $\pi$ suffices for the strict comparison. For $\theta=\arctan(1/5)$, the double-angle formula gives $\tan(2\theta)=5/12$ and $\tan(4\theta)=120/119$, with $0<4\theta<\pi/2$. Subtracting $\arctan(1/239)$ gives an angle in $(0,\pi/2)$ with tangent one. Thus, with $S_n(t)=\sum_{j=0}^{n-1}(-1)^jt^{2j+1}/(2j+1)$, the alternating arctangent series gives
\[
16S_{24}(1/5)-4S_{25}(1/239)<\pi<16S_{25}(1/5)-4S_{24}(1/239).
\]
The expression for $C_{B_{\rm ext}}(f)$ is increasing in positive $\pi$. Substituting the two rational endpoints gives
\[
1.17612391530910945490944<C_{B_{\rm ext}}(f)<U,\qquad U=1.17612391530910945490945.
\]
The exact numerator margin is
\[
3-B_{\rm ext}q-U-\mathfrak{d}(0.91315489908)=\frac{252004705433}{60000000000000000000000}.
\]

On $[5/4,B_{\rm ext}]$, the map $a\mapsto C_a(f)+aq$ is $2$-Lipschitz. The reciprocal term has Lipschitz constant at most $R_f(0)/(5/4)^2$. The integral term has constant at most one because $|v-w|\le1$ on the support and $f$ has mass one. The linear term has constant $q$, and the three constants sum to less than two. Hence decreasing the bandwidth from $B_{\rm ext}$ to $b$ changes $C_a(f)+aq$ by at most $2/(3\cdot10^{12})=40000000000/60000000000000000000000$, strictly less than the numerator margin. This proves the strict inequality for $Q_b$ without using the energy estimate of Appendix~\ref{app:extended-cap} at $B_{\rm ext}$.
\end{proof}

\begin{lemma}\label{lem:extended-local}
Let $h$ be a fixed nonzero, nonnegative, smooth Weyl-invariant function compactly supported in the regular imaginary trace-zero plane, extended by zero on nontempered parameters. Take regular compacts $K_{\rm centers}$ and $K_{\rm comp}$ with $\operatorname{supp}h\subset\operatorname{int}K_{\rm centers}$ and $K_{\rm centers}\subset\operatorname{int}K_{\rm comp}$. Let $I\subset[-1,1]$ be a fixed closed interval of positive length with $|\sigma v-\Im\omega_j|\ge c_I>0$ for $v\in I$, $\omega\in K_{\rm comp}$, $1\le j\le3$ and $\sigma=\pm1$.

Let $P$ be a fixed real polynomial in the real and imaginary parts of finitely many fixed-prime unitary coefficients $\lambda_F(p)=A_F(1,p)$, nonnegative on the cuspidal and both Eisenstein spectra, with positive limiting harmonic mean for $h$. Write $h_F=h(\mu_F/T)$, $D_F=L(1,F,\mathrm{Ad})>0$, and let $\mathbb E_{h,P}$ be the probability proportional to $h_FP(F)/D_F$ on cusp forms. Let $N_I(F)$ and $N_{{\rm d},I}(F)$ be the occurrence and distinct-location counts of completed standard zeros with $\Im\rho/T\in I$. Put $U_I(F)=N_{{\rm d},I}(F)/N_I(F)$, with value zero if $N_I(F)=0$. Then
\begin{equation}\label{eq:main-11}
\liminf_{T\to\infty}\mathbb E_{h,P}U_I\ge Q_b.
\end{equation}
\end{lemma}

\begin{proof}
Use $S=T$, $L=3\log T$ and $M=TL/(2\pi)$. For fixed $0<\varepsilon_{\mathrm{trim}}<1/4$, trim length $\varepsilon_{\mathrm{trim}}|I|$ at each end to obtain a closed interval $I_0$. Fix a real $H\in C_c^\infty(I^\circ)$ with $0\le H\le1$ and $H=1$ on $I_0$. With the $2\pi$ Fourier convention take $\widehat{H^\sharp}(r)=\widehat H(r)\chi_{\mathrm{ht}}(r/T^{\varepsilon_H})$, where $0<\varepsilon_H<1$ is fixed and $\chi_{\mathrm{ht}}$ is real, smooth, even, supported in $[-2,2]$ and equal to one on $[-1,1]$.

In the coordinate $z=(\rho-1/2)/i$, the completed zeros satisfy $|\Im z|\le1/2$. Reflection for the same form sends $z$ to $\bar z$ and preserves multiplicity and $\Re z=\Im\rho$. Lemma~\ref{lem:count} applies to the regular compact spectral support and the spherical gamma factors. It gives the unit-band occurrence bound $O(\log(2+T+|t|))$ at height $t$ and the interval count $(a_1-a_0)L/(2\pi)+O(T+\log^2(2T))$ on every $[a_0,a_1]\subset[-T,T]$, uniformly on the support. The gamma estimates in Lemma~\ref{lem:count} give global logarithmic growth and an $O(T)$ integrated squared deviation from $L$ on $[-T,T]$. These bounds hold across the shift ordinates. The signed gaps are needed for the arithmetic estimates instead.

Use every occurrence with $\Re z/T\in I$. At nonreal sites take weight $H^\sharp(z/T)$, at real sites in $I_0$ take weight one, and at other real sites clip $H^\sharp(z/T)$ to $[0,1]$. By Lemma~\ref{lem:support-37} the weights are constant at repetitions and satisfy $w_{\bar z}=\bar w_z$. With $f_b(u)=b^{-1}f(u/b)$ and $v_z(u)=\sqrt{f_b(u)}e^{iLuz}$, form $A=\sum_z w_zv_zv_{\bar z}^*$ over occurrences. Lemmas~\ref{lem:support-16} and~\ref{lem:support-37} give $A=A^*$ and
\begin{equation}\label{eq:main-12}
\begin{aligned}
\operatorname{tr}A&=M\int H+O(T+\log^2(2T)),\\
\operatorname{tr}(A^2)&=\int(f_b*f_b)(u)\left|\sum_z w_z e^{iLuz}\right|^2\dd u.
\end{aligned}
\end{equation}

Appendix~\ref{app:extended-cap} applies to this operator with the stated scales, test and tilted probability. Subsection~\ref{sec:inputs} supplies the Dirichlet premise, and the gap condition holds for both signs throughout the comparison enlargement. For the length parameters in the appendix one may take $\lambda=(4+\max(3b,7/2))/2$ and $b'=(b+\lambda/3)/2$, so $b<b'<\lambda/3$ and $7/2<\lambda<4$. The convolution $W=f_b*f_b$ is even, nonnegative, and continuous by continuity of translation in $L^2$, with support in $[-b,b]$. Convolution with smooth even nonnegative approximate identities, followed by adding the uniform approximation error times a fixed smooth nonnegative even bump equal to one on $[-b,b]$, gives smooth majorants $V\ge W$ supported in $[-b',b']$ and converging uniformly to $W$.

For each fixed $V$ insert the smooth length cutoff of Appendix~\ref{app:extended-cap} at $N_{\rm pad}=T^\lambda$, equal to one up to $N_{\rm pad}/2$. The cutoff is eventually exact on the sharp Fourier support, where $\log n\le3b'\log T+4\pi T^{-1+\varepsilon_H}$. Fix the tests, the strict length margins and the polynomial range before choosing the small arithmetic losses and then the packet width loss. The subsequent replacement by uncut transforms is a comparison rather than an identity. On the full length range, Appendix~\ref{app:extended-cap} and Lemma~\ref{lem:support-88} give error $O_J(M^{-1}T^{2-J\varepsilon_H}N_{\rm pad}\log^2(2N_{\rm pad}))=o(1)$ for sufficiently large fixed $J$.

The argument of Appendix~\ref{app:extended-cap} uses both signed common-box tests and restores the sharp transforms before separating the signs and the gamma main term. It drops the Eisenstein terms only after assembling the nonnegative square. The completed-zero bound includes the product of the two means in the first-prime term and the gamma main term. The proper-prime-power and fixed-prime omission errors are negligible in the joint norm. Taking the $T$ upper limit with $V$ fixed before approximating $W$ gives the completed-zero energy estimate
\begin{equation}\label{eq:main-13}
\limsup_{T\to\infty}\mathbb E_{h,P}\frac{\operatorname{tr}(A^2)}{M}\le C_b(f)\int H^2.
\end{equation}

The Gram inequality supplies the lower bound for this energy. Select the real core sites $z_i$ whose full multiplicities $m_i$ are one or two and put $A_1=\sum_i m_i v_{z_i}v_{z_i}^*$. Their weights are one. The Gram entries in Lemma~\ref{lem:support-16} agree with those of Lemma~\ref{lem:five} at $y_i=bLz_i/(2\pi)$, and $\operatorname{diam}Y\le b|I|M$. The remaining positive index $p_+$ is bounded by one per unselected real site and one per nonreal reflected pair. Lemma~\ref{lem:support-16} gives
\[
\operatorname{tr}(A^2)\ge 2c\operatorname{tr}A-c^2p_+-2c\operatorname{tr}A_1+\operatorname{tr}\phi_c(G).
\]
By \eqref{eq:main-5} and $\operatorname{tr}A_1=\sum_i m_i$, the contribution to be subtracted for a selected site is $2cm-m^2-x=\gamma_{\mathrm{D},5} m+\mathfrak{d}$ for $m=1,2$. An unselected real core site has at least three occurrences and one location, so its index contribution $c^2$ is covered by $3\gamma_{\mathrm{D},5}+\mathfrak{d}$, with margin $3\gamma_{\mathrm{D},5}+\mathfrak{d}-c^2=373647/200000>0$. A nonreal core pair has at least two occurrences and two distinct complex locations, even though the pair has only one ordinate. Its contribution is covered by $2\gamma_{\mathrm{D},5}+2\mathfrak{d}$, with margin $2\gamma_{\mathrm{D},5}+2\mathfrak{d}-c^2=15897/100000>0$. These groups are disjoint as sets of complex locations even when a real site and a nonreal pair share an ordinate. The remaining positive index is at most $N_{\mathrm{out}}$, the number of occurrences outside the trimmed core $I_0$, in $I\setminus I_0$. Adding the nonnegative occurrence and location contributions over all of $I$ gives
\begin{equation}\label{eq:main-14}
\operatorname{tr}(A^2)\ge 2c\operatorname{tr}A-\gamma_{\mathrm{D},5} N_I-\mathfrak{d} N_{{\rm d},I}-bq|I|M-c^2N_{\mathrm{out}}-4x.
\end{equation}

The uniform counts of Lemma~\ref{lem:count} give $N_{\mathrm{out}}\le2\varepsilon_{\mathrm{trim}}|I|M+o(M)$ and $N_I=|I|M+o(M)$. Since $0\le N_{{\rm d},I}\le N_I$, replacing $N_{{\rm d},I}/(|I|M)$ by $U_I$ incurs a uniform $o(1)$ error. Both ratios are zero when $N_I=0$. Average \eqref{eq:main-14}, divide by $|I|M$, and use \eqref{eq:main-12} and \eqref{eq:main-13} to obtain
\[
\mathfrak{d}\liminf_{T\to\infty}\mathbb E_{h,P}U_I
\ge 2c\frac{\int H}{|I|}-\gamma_{\mathrm{D},5}-bq-2\varepsilon_{\mathrm{trim}} c^2-C_b(f)\frac{\int H^2}{|I|}.
\]
The left side is independent of $H$ and $\varepsilon_{\mathrm{trim}}$, and each integral fraction lies in $[1-2\varepsilon_{\mathrm{trim}},1]$. Send $\varepsilon_{\mathrm{trim}}\downarrow0$ after taking the $T$ limits for each fixed trim and test, with $h,I,P,b$ fixed. The identity $2c-\gamma_{\mathrm{D},5}=3$ gives \eqref{eq:main-11}.
\end{proof}

\begin{lemma}\label{lem:extended-natural}
Under the hypotheses on $h,I$ and the comparison enlargement in Lemma~\ref{lem:extended-local}, the natural probability $\mathbb E_h^{\rm nat}$ proportional to $h_F$ on cusp forms satisfies $\liminf_{T\to\infty}\mathbb E_h^{\rm nat}U_I\ge Q_b$.
\end{lemma}

\begin{proof}
The hypotheses on $h$ are those of Lemma~\ref{lem:adj-three}. Subsection~\ref{subsec:local-polynomials} constructs the admissible polynomials $P^{(y)}$ of Lemma~\ref{lem:support-20}. They are nonnegative on cusp forms and both Eisenstein spectra and have positive limiting harmonic means. The uniform polynomial approximation there and Proposition~\ref{prop:res} give $\lim_{y\to\infty}\limsup_T\mathbb E_h|D_F-P^{(y)}|=0$, while $\mathbb E_hD_F\to\zeta(2)\zeta(3)>0$ by Lemma~\ref{lem:support-46}. Each fixed approximant therefore meets the hypotheses of Lemma~\ref{lem:extended-local}.

Tilting the harmonic probability $\mathbb E_{h,1}$ by $D_F$ cancels the inverse adjoint weight exactly. Apply the ratio bound of Lemma~\ref{lem:support-20} to $U_I\in[0,1]$ to get
\[
\left|\mathbb E_h^{\rm nat}U_I-\mathbb E_{h,P^{(y)}}U_I\right|
\le\frac{2\mathbb E_{h,1}|D_F-P^{(y)}|}{\mathbb E_{h,1}D_F}.
\]
Apply \eqref{eq:main-11} for each fixed $y$. The error vanishes when $y\to\infty$ after the $T$ limits. This transfers the bounded ratio to natural weights without unweighting the trace energy.
\end{proof}

\begin{lemma}\label{lem:extended-sharp}
For every $\Omega$ of Theorem~\ref{thm:main}, the sharp occurrence denominator is asymptotic to $2MT^5\mathcal W(\Omega)$, where $M=3T\log T/(2\pi)$ and $\mathcal W$ is the regular natural Weyl measure. The lower limit of the sharp distinct-location numerator divided by the occurrence denominator is at least $Q_b$.
\end{lemma}

\begin{proof}
The sharp denominator follows from the Weyl law and the uniform occurrence count. For smooth nonnegative Weyl-invariant tests compactly supported in the regular plane, Lemma~\ref{lem:support-46} gives $T^{-5}\sum_F h_F\to\int h\dd\mathcal W$, where
\[
\dd\mathcal W(iu)=\frac{\zeta(2)\zeta(3)}{256\pi^5}\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2,
\qquad u_3=-u_1-u_2.
\]
In the convention of Lemma~\ref{lem:support-46}, the integral is over the full plane and each Hecke basis element is counted once, without a separate count for each parameter ordering. The density is continuous and positive away from the walls, so $0<\mathcal W(\Omega)<\infty$ and $\mathcal W(\partial\Omega)=0$. Choose smooth Weyl-invariant cutoffs with values in $[0,1]$. The outer cutoffs equal one on $\Omega$ and are supported in arbitrarily small neighborhoods within a fixed regular compact enlargement. The inner cutoffs are supported in $\Omega^\circ$ and equal one on compact inner exhaustions. For the outer cutoffs mollify slightly expanded neighborhoods, and for the inner cutoffs mollify slightly enlarged compacts inside the interior. Weyl averaging preserves the pointwise bounds. Compactness and the null boundary give convergence of the integrals to $\mathcal W(\Omega)$. The outer cutoffs are used only for mass. Thus $\#\mathcal F(T)\sim T^5\mathcal W(\Omega)$. Lemma~\ref{lem:count} gives $N(T,F)=2M+O_\Omega(T+\log^2(2T))$ uniformly on the whole compact $\Omega$, with closed endpoints and independently of the signed gap condition. Consequently
\begin{equation}\label{eq:main-15}
\sum_{F\in\mathcal F(T)}N(T,F)=2MT^5\mathcal W(\Omega)(1+o(1)).
\end{equation}

For the numerator, start in one open Weyl chamber. At a fixed small mesh size $\delta$, take the finitely many open cells of diameter at most $\delta$ in $\|u\|_\infty$ whose closures lie in the chamber and in $\Omega^\circ$. In each cell choose a nonzero smooth $0\le h_i\le1$ compactly supported there and extend by permutation to the other chambers. The disjoint cell interiors and chambers give $\sum_i h_i\le\mathbf1_\Omega$. By inner exhaustion in each cell the sum of the integrals can be chosen within $\delta$ of the Weyl mass of the cells and their Weyl images. Along a sequence of meshes tending to zero, each interior point off the walls and the countably many grid boundaries eventually belongs to an eligible cell or its Weyl image. The omitted boundaries are planar-null. Thus $\sum_i\mathcal W(h_i)\to\mathcal W(\Omega)$, where $\mathcal W(h_i)=\int h_i\dd\mathcal W$.

The compact support in each open cell allows the choice of nested regular compact neighborhoods satisfying the strict containments of Lemma~\ref{lem:extended-local}, inside the cell and its Weyl images. Choose a representative $\omega^{(i)}$ in the cell. Remove from $[-1,1]$ the open intervals of radius $2\delta$ about the six signed ordinates $\pm\Im\omega_j^{(i)}$. The deleted length is at most $24\delta$. The retained positive-length components $I_{ij}$ are disjoint closed intervals of total length at least $2-24\delta$. Discarding singleton components does not change this total length. On a retained interval $|\sigma v-\Im\omega_k^{(i)}|\ge2\delta$ for both signs and every $k$. Each coordinate varies by at most $\delta$ on the comparison enlargement within the same chamber. The images in the other chambers merely permute the coordinates. Thus the gaps are at least $\delta$ on the entire comparison enlargement, as required to apply Lemma~\ref{lem:extended-natural} to each fixed $h_i,I_{ij}$.

Lemma~\ref{lem:count} gives $N_{I_{ij}}/(2M)=|I_{ij}|/2+o(1)$ uniformly on the cell. In particular $N_{{\rm d},I_{ij}}/(2M)=U_{I_{ij}}(|I_{ij}|/2+o(1))$ with uniform error. Multiplying the local natural lower bound by the limiting mass in Lemma~\ref{lem:support-46} gives
\[
\liminf_{T\to\infty}\frac{\sum_F h_i(\mu_F/T)N_{{\rm d},I_{ij}}(F)}{2MT^5}
\ge\mathcal W(h_i)\frac{|I_{ij}|}{2}Q_b.
\]
At fixed mesh there are finitely many terms to sum. For each form the interval counts add over the disjoint retained pieces, and the omitted counts are nonnegative. A convention that instead partitions shared endpoints changes counts by at most $O(\log(2T))$ per endpoint and form by Lemma~\ref{lem:count}. Since $\sum_i h_i\le\mathbf1_\Omega$, the weighted sum over cells and intervals is at most the sharp unweighted numerator. As $Q_b>0$, the lower limit of that numerator divided by $2MT^5$ is at least $Q_b(1-12\delta)\sum_i\mathcal W(h_i)$. After taking the $T$ lower limit, let the mesh size tend to zero and exhaust the spectral mass. The resulting lower bound is $Q_b\mathcal W(\Omega)$. Dividing by the limit in \eqref{eq:main-15} proves the lemma with the full occurrence denominator, including every omitted height and spectral collar.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in degree three: distinct locations]
The density and bandwidth remain fixed at the values in Lemma~\ref{lem:extended-num}. With the mesh, cell, interval, trim and polynomial fixed, the energy estimate takes the $T$ upper limit before removing the smooth majorant. The local inequality takes the $T$ limits before shrinking the trim. The transfer to natural weights takes the $T$ lower limit for each fixed polynomial before letting $y\to\infty$. The resulting natural bounds are summed at fixed mesh before exhausting the spectral mass. Thus every limit in $T$ has fixed data, and the trace estimate uses no bandwidth limit. Lemmas~\ref{lem:extended-num} and~\ref{lem:extended-sharp} give $\kappa_3^{\rm d}\ge Q_b>0.91315489908$ for the sharp spherical family.
\end{proof}

\appendix
\renewcommand{\thesection}{A.\arabic{section}}
\renewcommand{\theHsection}{appendix.\arabic{section}}

\section{The operator, height tests, and Dirichlet discrepancy}\label{app:elementary}

We establish the operator inequality, justify the replacement of the clipped height weights by an entire test, and record the Dirichlet prime discrepancy bound. The last lemma gives the uniform diagonal estimate for the degree-two traces used with these tests.

\subsection{The operator inequality}

The Gram matrix of the selected real points controls the second trace even when nonreal points contribute to the operator.

\begin{lemma}\label{lem:support-16}
Let $f$ be an even bounded probability density on $[-1/2,1/2]$, extended by zero, and put $f_b(u)=b^{-1}f(u/b)$ for $b>0$. Fix $L>0$. Let $Z$ be a finite multiset of complex numbers, stable under conjugation, with weights $w_z$ that are constant at repetitions and satisfy $w_{\bar z}=\bar w_z$. On $L^2(\mathbb R)$ define
\[
 v_z(u)\coloneqq \sqrt{f_b(u)}e^{iLuz},\qquad
 A\coloneqq\sum_{z\in Z}w_zv_zv_{\bar z}^*,
\]
where the rank-one operator $vw^*$ maps $g$ to $v\int\bar w g$. Select any distinct real points $z_i$ of weight one with their full multiplicities $m_i$. Set $A_1=\sum_i m_i v_{z_i}v_{z_i}^*$, and let $G$ be the Gram matrix of the vectors $\sqrt{m_i}v_{z_i}$. Its entries are $\sqrt{m_im_j}\widehat f(bL(z_i-z_j)/(2\pi))$, with $\widehat f(t)=\int f(u)e^{-2\pi itu}\dd u$.

For $c>0$, define $\phi_c(t)=t^2-(t-c)_+^2$ on $t\ge0$. The operator $A$ is self-adjoint, with
\[
\operatorname{tr}A=\sum_{z\in Z}w_z,\qquad
\operatorname{tr}A^2=\int (f_b*f_b)(u)\left|\sum_{z\in Z}w_ze^{iLuz}\right|^2\dd u.
\]
If $p_+$ is the number of positive eigenvalues of $A-A_1$, counted with multiplicity, then
\[
\operatorname{tr}A^2\ge2c\operatorname{tr}A-c^2p_+-2c\operatorname{tr}A_1+\operatorname{tr}\phi_c(G).
\]
The index $p_+$ is at most the number of unselected distinct real points plus the number of conjugate pairs of distinct nonreal locations, regardless of their multiplicities.
\end{lemma}

\begin{proof}
Taking adjoints exchanges the summands at $z$ and $\bar z$, so $A$ is self-adjoint. The kernel of $v_zv_{\bar z}^*$ is $\sqrt{f_b(u)f_b(v)}e^{iL(u-v)z}$, and its trace is $\int f_b=1$. The squared Hilbert--Schmidt norm of the self-adjoint operator equals $\operatorname{tr}A^2$. Integrating the squared absolute value of its kernel first at fixed $u-v$ gives $f_b*f_b$ by evenness. Dilation and evenness in the inner products give the stated Gram entries. If the column map sends the $i$th coordinate vector to $\sqrt{m_i}v_{z_i}$, then $G$ and $A_1$ are the two products of the map and its adjoint in opposite orders. Their nonzero eigenvalues agree, with multiplicities.

Work on the finite-dimensional span of the $v_z$. Let $A-A_1=Q_+-Q_-$ be its decomposition into positive and negative parts, so $Q_\pm\succeq0$ and $Q_+Q_-=0$. On expanding $\operatorname{tr}A^2$, the cross term between $Q_+$ and $Q_-$ vanishes and the one between $Q_+$ and $A_1$ is nonnegative. The scalar inequality $t^2\ge2ct-c^2$ for positive eigenvalues of $Q_+$ gives $\operatorname{tr}Q_+^2\ge2c\operatorname{tr}Q_+-c^2p_+$. Using $\operatorname{tr}Q_+=\operatorname{tr}A-\operatorname{tr}A_1+\operatorname{tr}Q_-$, we obtain
\[
\operatorname{tr}A^2\ge 2c\operatorname{tr}A-c^2p_+-2c\operatorname{tr}A_1
 +\operatorname{tr}(A_1-Q_-)^2+2c\operatorname{tr}Q_-.
\]
The last two terms are minimized over nonnegative $Q_-$ by $Q_0=(A_1-c\mathrm{Id})_+$. Indeed, put $P_0=A_1-Q_0$. Diagonalization of $A_1$ gives $\operatorname{tr}(A_1-Q_0)^2+2c\operatorname{tr}Q_0=\operatorname{tr}\phi_c(A_1)$. The excess at $Q_-$ is
\[
\operatorname{tr}(Q_--Q_0)^2
 +2\operatorname{tr}\bigl[(c\mathrm{Id}-P_0)(Q_--Q_0)\bigr]\ge0.
\]
Here $(c\mathrm{Id}-P_0)Q_0=0$, and $c\mathrm{Id}-P_0$ and $Q_-$ are positive semidefinite, so the trace of their product is nonnegative. Since $\phi_c(0)=0$, the Gram spectrum gives $\operatorname{tr}\phi_c(A_1)=\operatorname{tr}\phi_c(G)$.

For the index bound, each unselected real location contributes an operator of rank at most one, with a nonpositive subspace of codimension at most one. A nonreal pair of multiplicity $m$ contributes
\[
 V\begin{pmatrix}0&mw_z\\m\bar w_z&0\end{pmatrix}V^*,
\]
where $V$ has columns $v_z,v_{\bar z}$. The middle matrix has a nonpositive subspace of codimension at most one, and its inverse image under $V^*$ has codimension at most one. On the intersection of these subspaces the quadratic form of $A-A_1$ is nonpositive. The codimension is at most the sum of the individual codimensions, which bounds the dimension of the positive eigenspace.
\end{proof}

\subsection{Height truncation and the shifted pairing}

Fourier truncation supplies an entire height test. The following comparison allows the real weights to be clipped and the core weights to be set to one without changing the exponential sum by more than a rapid error.

\begin{lemma}\label{lem:support-18}
Fix $d,\tau>0$, $0<\varepsilon<1$ and a bounded closed interval $I$ of positive length. Let $H$ be smooth, supported in the interior of $I$, with $0\le H\le1$ and $H=1$ on a prescribed subinterval $I_0$. Write $\widehat H(r)=\int H(x)e^{-2\pi irx}\dd x$. Fix an even real smooth cutoff $\chi_{\mathrm{ht}}$, supported on $[-2,2]$ and equal to one on $[-1,1]$. For $T\ge2$ put $S=T^\tau$, $L=d\log T$, and
\[
H^\sharp(z)\coloneqq\int\widehat H(r)\chi_{\mathrm{ht}}(r/S^\varepsilon)e^{2\pi irz}\dd r.
\]
Let $Z_T$ be any multiset with $|\Im z|\le1/2$ and $O(\log(2+T+|t|))$ points in each unit interval of $\Re z$ at $t$, uniformly in $T,t$. For $\Re z/S\in I$, take $w_z=H^\sharp(z/S)$ at nonreal points. At real points clip this value to $[0,1]$, setting it to one on $z/S\in I_0$. For every $A>0$, uniformly on each fixed bounded real $u$-interval,
\[
\sum_{z\in Z_T:\,\Re z/S\in I} w_ze^{iLuz}
 =\sum_{z\in Z_T} H^\sharp(z/S)e^{iLuz}+O_A(T^{-A}).
\]
\end{lemma}

\begin{proof}
Write $z=x+iy$ and expand $e^{-2\pi ry/S}$ through degree $J-1$. On $|y|\le1/2$, $|r|\le2S^\varepsilon$, the integral form of the Taylor remainder bounds it and any fixed number of its $r$-derivatives by $S^{-J}$ times fixed powers of $1+|r|$. Here the exponential in the remainder is bounded because $\varepsilon<1$. After multiplication by $\widehat H(r)\chi_{\mathrm{ht}}(r/S^\varepsilon)$, each fixed derivative has $L^1$ norm $O(S^{-J})$. In any Taylor term one may then remove $\chi_{\mathrm{ht}}$, with an error $O(S^{-A_1})$ for arbitrary $A_1$ in each fixed derivative $L^1$ norm, by Schwartz decay on $|r|\ge S^\varepsilon$. Fourier inversion of the Taylor terms and integration by parts in the errors give
\[
H^\sharp(z/S)=\sum_{j<J}\frac{(iy/S)^j}{j!}H^{(j)}(x/S)
 +O_{J,N}\bigl(S^{-J}(1+|x|/S)^{-N}\bigr)
\]
uniformly in the strip.

Outside $I$ all Taylor terms vanish. On the real axis $H^\sharp$ is real by the symmetry of its integrand, and clipping or setting a core weight to one changes $H^\sharp(x/S)$ by at most $|H^\sharp(x/S)-H(x/S)|$, since $H$ already satisfies those constraints. The unit-band count gives $\sum_{Z_T}(1+|x|/S)^{-N}=O(S\log T)$ for $N>2$. For $|u|\le u_0$ the exponential contributes at most $T^{du_0/2}$. Hence the total weighted error is $O(S^{-J+1}T^{du_0/2}\log T)$, which is $O_A(T^{-A})$ for sufficiently large $J$.
\end{proof}

The next identity retains the phase of the shifted pairing before any prime sums are interchanged.

\begin{lemma}\label{lem:support-19}
Let $H$ be real, smooth and compactly supported on $\mathbb R$, with $\widehat H(r)=\int H(v)e^{-2\pi irv}\dd v$. Fix $S,L>0$, $M=SL/(2\pi)$, $\sigma\in\{-1,1\}$ and $p,q>0$, and put
\[
\Theta_{\sigma,p}(u)\coloneqq\frac S{2\pi}\widehat H\left(\frac S{2\pi}(\sigma\log p-uL)\right).
\]
For real $\theta$,
\begin{multline*}
M^{-1}\int_{\mathbb R}e^{i\theta u}\Theta_{\sigma,p}(u)\overline{\Theta_{\sigma,q}(u)}\dd u\\
=L^{-2}q^{i\sigma\theta/L}\int_{\mathbb R}H(v)H(v+\theta/(SL))(p/q)^{-i\sigma Sv}\dd v.
\end{multline*}
\end{lemma}

\begin{proof}
Change variables to $r=(S/(2\pi))(\sigma\log q-uL)$. Set $a=(S/(2\pi))\sigma\log(p/q)$ and $b=\theta/(SL)$. The Jacobian, the factor $M^{-1}$ and the two prefactors from the height functions give $L^{-2}$. The left side is therefore
\[
L^{-2}q^{i\sigma\theta/L}\int e^{-2\pi i br}\widehat H(r+a)\overline{\widehat H(r)}\dd r.
\]
The product $e^{-2\pi ibr}\widehat H(r+a)$ is the Fourier transform of $v\mapsto H(v-b)e^{-2\pi ia(v-b)}$. Apply Plancherel and translate by $b$. Since $H$ is real, the remaining height product is $H(v)H(v+b)$, as claimed.
\end{proof}

\subsection{Dirichlet prime discrepancy}

The assumed zero location gives a logarithmic bound for each multiplicative Fourier coefficient of a centered prime measure. Parseval then gives the additive bound at the same scale.

\begin{lemma}\label{lem:support-9}
Assume that every nontrivial zero of every primitive Dirichlet $L$-function, including $\zeta$, has real part $1/2$. Fix $C,C_0,A>0$ and $\phi\in C_c^\infty((0,\infty))$. For $T\ge2$, $1\le X\le AT^{C_0}$, $1\le c\le T^C$, and each unit class $a\bmod c$, set
\[
E_a\coloneqq X^{-1/2}\left(\sum_{p\equiv a\bmod c}(\log p)\delta_{p/X}-\frac{X}{\varphi(c)}\dd x\right),
\]
where $p$ runs over primes and $\varphi$ is Euler's totient. For $g_t(x)=\phi(x)x^{it}$, $t\in\mathbb R$, every character $\chi\bmod c$ satisfies
\[
\left|\sum_a^*\chi(a)E_a(g_t)\right|\ll\log^2(2T+|t|).
\]
Moreover,
\[
\sum_{k\bmod c}\left|\sum_a^*e^{2\pi i ka/c}E_a(g_t)\right|^2\ll c\log^4(2T+|t|).
\]
The constants depend only on the fixed data.
\end{lemma}

\begin{proof}
By character orthogonality, the character sum is $X^{-1/2}$ times the difference between the prime sum twisted by $\chi$ and $\mathbf1_{\chi\text{ principal}}X\int g_t$. Replacing prime weights by von Mangoldt weights in the unnormalized sum changes it by $O_\phi(\sqrt X\log^2(2X))$. Indeed, the support has upper endpoint $C_{\mathrm{supp}}X$ for a fixed $C_{\mathrm{supp}}$, each exponent $j\ge2$ has at most $(C_{\mathrm{supp}}X)^{1/j}$ possible bases, and each term is $O_\phi(\log(2X))$. Replacing $\chi$ by its primitive inducer $\chi^*$ of conductor $f_\chi\mid c$ changes the sum by a further $O_\phi(\log(2c)\log(2X))$. Only powers of primes dividing $c$ can differ, and the total von Mangoldt weight of powers of one prime is $O(\log(2X))$. The principal case is precisely $f_\chi=1$.

Put $\Mel\phi(s)=\int_0^\infty\phi(x)x^{s-1}\dd x$. Write the primitive von Mangoldt sum as the Mellin integral of
\[
-\frac{L'}L(s,\chi^*)X^s\Mel\phi(s+it)
\]
on $\Re s=2$, with measure $\dd s/(2\pi i)$, and move the line to $\Re s=-1/2$. The functional equation and nonvanishing on $\Re s=1$ apart from the conductor-one pole identify the crossed singularities. Their contributions are $\mathbf1_{f_\chi=1}X\Mel\phi(1+it)$, the negative of the sum of $X^\rho\Mel\phi(\rho+it)$ over nontrivial zeros with multiplicities, and a possible trivial-zero term at $s=0$.

For the contour estimates, the primitive zero count at $|\Im\rho|\le U$, $U\ge1$, is
\[
\frac U\pi\log\frac{f_\chi U}{2\pi e}+O(\log(2f_\chi U))
\]
by Helfgott~\cite[(9.25)--(9.26)]{Helfgott}. In particular each band $[u,u+1]$ contains $O(\log(2f_\chi(2+|u|)))$ zeros, including at small $u$. To bound the horizontal integrals, choose heights a distance $\gg1/\log(2f_\chi(2+|u|))$ from the zero ordinates, as in the proof of \cite[Lemma~9.1.1]{Helfgott}. Subtracting the partial fractions at $2+iu$ bounds the logarithmic derivative on each such horizontal segment by $O(\log^2(2f_\chi(2+|u|)))$: the nearby zeros contribute their reciprocal distances, and the distant bands are summable with inverse-square weights. On $\Re s=-1/2$ the functional equation, Stirling's formula and absolute convergence of the logarithmic derivative at $1-s$ give $O(\log(2f_\chi(2+|\Im s|)))$. Integration by parts in $\log x$ gives $|\Mel\phi(s+it)|\ll_{j,\phi}(1+|\Im s+t|)^{-j}$ throughout the strip. The horizontal integrals therefore vanish in the limit, the integral on the new line is $O_\phi(X^{-1/2}\log(2f_\chi(2+|t|)))$, and the possible trivial-zero term is $O_\phi(1)$.

The principal residue cancels the subtracted mean. By the assumed zero location, $|X^\rho|=\sqrt X$. Summing the unit-band bounds with weights $(1+|\Im\rho+t|)^{-3}$ proves that the nontrivial zeros contribute $O_\phi(\sqrt X\log(2f_\chi(2+|t|)))$. Dividing by $\sqrt X$ and including the two elementary replacements proves the character bound, since $f_\chi\le c\le T^C$ and $X\le AT^{C_0}$. Multiplicative Parseval gives
\[
\sum_a^*|E_a(g_t)|^2=\frac1{\varphi(c)}\sum_{\chi\bmod c}\left|\sum_a^*\chi(a)E_a(g_t)\right|^2.
\]
Additive Parseval on the function extended by zero off the units multiplies this by $c$. This also holds for $c=1$.
\end{proof}

\subsection{The first trace and the degree-two diagonal}

The uniform counting formula determines the first trace. For the second trace calculations, a separate uniform diagonal estimate holds for both degree-two families.

\begin{lemma}\label{lem:support-37}
Let $d,\tau>0$, $S=T^\tau$, $L=d\log T$ and $M=SL/(2\pi)$. Fix a closed interval $I\subset[-1,1]$ of positive length and a closed interior subinterval $I_0$. Suppose that $Z_T$ is invariant under conjugation, that $|\Im z|\le1/2$, and that the unit-band count at real part $t$ is $O(\log(2+T+|t|))$. Suppose also that, uniformly for $-S\le a\le c\le S$, the number of occurrences with $a\le\Re z\le c$ is $(c-a)L/(2\pi)+O(S+\log^2(2T))$.

Fix a real smooth $0\le H\le1$, compactly supported in $I^\circ$ and equal to one on $I_0$. Let $H^\sharp=\mathcal F^{-1}[\widehat H(r)\chi_{\mathrm{ht}}(r/S^\varepsilon)]$, where $\widehat H(r)=\int H(u)e^{-2\pi iru}\dd u$, $0<\varepsilon<1$, and $\chi_{\mathrm{ht}}$ is real, even, smooth, supported in $[-2,2]$ and equal to one on $[-1,1]$. For $\Re z/S\in I$, use weights $w_z=H^\sharp(z/S)$ at nonreal points, one at real points with $z/S\in I_0$, and the clipping of $H^\sharp(z/S)$ to $[0,1]$ at other real points. Then $w_{\bar z}=\overline{w_z}$ and, with multiplicity,
\[
\sum_z w_z=M\int H+O(S+\log^2(2T)).
\]
This sum is the trace of the operator of Lemma~\ref{lem:support-16}.
\end{lemma}

\begin{proof}
The inverse Fourier integral defines an entire function with conjugate symmetry, because $\widehat H(-r)=\overline{\widehat H(r)}$ and $\chi_{\mathrm{ht}}$ is real and even. For $z=x+iy$, $|y|\le1/2$, replacing $e^{-2\pi ry/S}$ by one in that integral changes its value by $O(S^{-1}\int |r\widehat H(r)|\dd r)$, since $|r|/S\le2S^{\varepsilon-1}$ on the support of the cutoff. On the real argument, removing the cutoff changes the value by $O_A(S^{-A})$ for every fixed $A$ by Schwartz decay. Clipping does not increase the distance to $H(x/S)\in[0,1]$, and setting the real core weights to one gives the exact value there. The unit-band count now bounds the total error from replacing the weights by $H(x/S)$ by $O(S^{-1}(1+S)\log(2+T+S))=O(\log(2T))$.

Write $I=[a_0,a_1]$ and let $Z_I(v)$ count occurrences with $Sa_0\le\Re z\le Sv$. Uniformly on $I$, $Z_I(v)=M(v-a_0)+O(S+\log^2(2T))$. Summing $H(x/S)=-\int_{x/S}^{a_1}H'(v)\dd v$ yields $-\int_I Z_I(v)H'(v)\dd v$. Integration by parts in the main term gives $M\int H$, and integrating the error against the fixed derivative gives the claimed error. The multiset restricted to $I$ is finite, with conjugate symmetry and weights constant at repetitions. Lemma~\ref{lem:support-16} gives the trace identity. The error is uniformly $o(M)$, so the same estimate holds under any normalized nonnegative average of positive mass.
\end{proof}

\begin{lemma}\label{lem:support-38}
For either full identity-normalized degree-two trace of Lemmas~\ref{lem:support-11} and~\ref{lem:support-12}, take any fixed nonzero nonnegative smooth test supported in $(1,2)$ and fix $0<\Delta<1$. The full entry at $(n,n)$ is $1+o(1)$ uniformly for $1\le n\le T^{2+\Delta}$, without any height separation.
\end{lemma}

\begin{proof}
In both traces the geometric sum runs over $c\ge1$, with summand $\Kl_2(n,n;c)/c$ times the normalized kernel at $z=X/c$, where $X=4\pi n$. Apply $|\Kl_2(n,n;c)|/c\le1$ and choose $0<\delta<1-\Delta$. For $c\le4\pi T^{\Delta+\delta}$, the uniform $O(T^{-1})$ kernel bound applies: use Lemma~\ref{lem:support-23} for the Maa\ss{} trace of Lemma~\ref{lem:support-11}, and Lemma~\ref{lem:support-12} for the holomorphic trace. This bounds the sum by $O(T^{-1+\Delta+\delta})$.

For the remaining moduli $c\le X$, one has $1\le z\le T^{2-\delta}$. The rapid bound in Lemma~\ref{lem:support-23} remains rapid after summing over $O(X)$ moduli. The holomorphic bound $O_j(T^{-1}(z/T^2)^j)$ does as well if $j$ is large enough. For the tail $c>X$, the Maa\ss{} bound is $O_A(T^{-A}(X/c)^{3/2})$ and the holomorphic bound is $O_j(T^{-1-2j}(X/c)^j)$ for $j>1$. Since $\sum_{c>X}(X/c)^r\ll_r X$ for $r>1$ and $X\ge1$, taking $A$ or $j$ large gives a rapid tail. The identity contribution is one.
\end{proof}

\section{The two degree-two trace formulas and their kernels}\label{app:maass-trace}

We normalize the Kuznetsov and Petersson traces to have diagonal coefficient one. Their averaged Bessel kernels admit exact Fourier representations and expansions at large argument. Between the two trace calculations we evaluate the Ramanujan means used on the geometric side.

\subsection{The Kuznetsov trace and its averaged kernel}

A Gaussian smoothing of the spectral cutoff gives an admissible Kuznetsov test. Its zeros at $\pm i/2$ will also allow a contour shift for the kernel at small argument.

\begin{lemma}\label{lem:support-11}
Let $h$ be smooth, nonnegative, nonzero and compactly supported in $(1,2)$, and let $h_e$ be its even extension to $\mathbb R$. For $T\ge2$ define
\begin{align*}
H_T(s)&\coloneqq (s^2+1/4)T^{-2}\sqrt{T/(2\pi)}
 \int_{\mathbb R}e^{-T(s/T-u)^2/2}h_e(u)u^{-2}\dd u,\\
\Delta_T&\coloneqq \int_{\mathbb R}s\tanh(\pi s)H_T(s)\dd s.
\end{align*}
Then $\Delta_T>0$ and $T^{-2}\Delta_T\to2\int_1^2u h(u)\dd u$. For positive integers $m,n$, the normalized level-one Maa\ss{} trace is
\begin{multline*}
\frac{2\pi^2}{\Delta_T}\sum_F
 \frac{H_T(t_F)\lambda_F(m)\lambda_F(n)}{L(1,F,\mathrm{Ad})}
 +\frac{\pi}{\Delta_T}\int_{\mathbb R}
 \frac{H_T(s)\eta_s(m)\eta_s(n)}{|\zeta(1+2is)|^2}\dd s\\
=\delta_{m,n}+\sum_{c\ge1}\frac{\Kl_2(m,n;c)}c\mathcal J_T(4\pi\sqrt{mn}/c).
\end{multline*}
The sum runs over an orthogonal Hecke--Maa\ss{} cusp basis of both reflection parities, with Laplace eigenvalues $1/4+t_F^2$ and real unitary Hecke eigenvalues $\lambda_F$. The coefficients on the continuous side are $\eta_s(n)=\sum_{ab=n}(a/b)^{is}$. With $J_{\alpha_{\mathrm{Bes}}}$ the Bessel function of the first kind, the geometric terms are defined by
\[
\Kl_2(m,n;c)\coloneqq\sum_{a\bmod c}^*e^{2\pi i(ma+n\bar a)/c},
\qquad
\mathcal J_T(z)\coloneqq\frac{2\pi i}{\Delta_T}
 \int_{\mathbb R}J_{2is}(z)\frac{sH_T(s)}{\cosh(\pi s)}\dd s.
\]
\end{lemma}

\begin{proof}
Use the same-sign level-one Kuznetsov formula of Buttcane--Khan~\cite[Lemma~3.2, (3.16)]{ButKhan}. For an even holomorphic test $H$ decaying as $O((1+|s|)^{-2-\varepsilon})$ on $|\Im s|<1/4+\varepsilon$, the cusp sum over both parities with weight $H(t_F)/L(1,\operatorname{Sym}^2F)$ and the continuous integral with weight $H(s)/(2\pi|\zeta(1+2is)|^2)$ have diagonal
\[
\frac{\delta_{m,n}}{2\pi^2}\int s\tanh(\pi s)H(s)\dd s.
\]
The kernel of the same-sign Kloosterman sum is
\[
\frac1{2\pi}\int\frac{2iJ_{2is}(z)}{\sinh(\pi s)}H(s)s\tanh(\pi s)\dd s.
\]
The continuous factors in that formula are $\eta_s(m)\eta_{-s}(n)$. Each factor is even in $s$ by interchange of $a$ and $b$.

The compact support and the Gaussian in the definition of $H_T$ give evenness, holomorphy on the whole plane and rapid horizontal decay on every fixed bounded strip. The polynomial factor gives $H_T(\pm i/2)=0$. On the real axis $s\tanh(\pi s)H_T(s)$ is nonnegative and not identically zero. After setting $s=Tu$, Gaussian approximation to the identity gives $H_T(Tu)\to h_e(u)$, with uniform bounds of arbitrary polynomial decay. Dominated convergence gives the limit for $T^{-2}\Delta_T$, since $u\tanh(\pi Tu)\to|u|$. Divide the Kuznetsov formula by $\Delta_T/(2\pi^2)$ and use $L(1,\operatorname{Sym}^2F)=L(1,F,\operatorname{Ad})$ at level one. In the geometric kernel $\tanh(\pi s)/\sinh(\pi s)=1/\cosh(\pi s)$, giving the stated normalization.
\end{proof}

\begin{lemma}\label{lem:support-23}
Let $h_e$ be even, smooth, nonnegative, nonzero and compactly supported in $\{1<|u|<2\}$. Set
\begin{align*}
H_T(s)&\coloneqq T^{-2}(s^2+1/4)\sqrt{T/(2\pi)}
 \int e^{-T(s/T-u)^2/2}h_e(u)u^{-2}\dd u,\\
a_T(u)&\coloneqq u\tanh(\pi Tu)H_T(Tu),\qquad
\Delta_T\coloneqq T^2\int a_T,
\end{align*}
and write $\widehat a_T(w)=\int a_T(u)e^{-2\pi iuw}\dd u$. Define
\[
\mathcal J_T(z)\coloneqq \frac{2\pi i}{\Delta_T}\int_{\mathbb R}
 J_{2is}(z)\frac{sH_T(s)}{\cosh(\pi s)}\dd s\qquad (z>0).
\]
Then
\[
\mathcal J_T(z)=\frac{2\pi}{T\int a_T}\int\widehat a_T(w)\cos(z\cosh(\pi w/T))\dd w.
\]
The kernel is $O(T^{-1})$ for all $z>0$, $O_{A,\delta}(T^{-A})$ for $z\le T^{2-\delta}$ with fixed $0<\delta<1$, and $O_A(T^{-A}z^{3/2})$ for $0<z<1$.

Fix $0<\varepsilon<1$ and any fixed even compact set $\mathcal U_{\mathrm{Bes}}\subset\{1<|u|<2\}$ containing $\supp h_e$ in its interior. For $z\gg T^{2-\varepsilon}$ one has
\[
\mathcal J_T(z)=2\sqrt{2\pi/z}\Re\left[
 e^{i(z+\pi/4)}\left(\int\rho_{\mathrm{Bes},T}(u)e^{-2iT^2u^2/z}\dd u+b_T(z)\right)
 \right]+O_A(T^{-A}),
\]
where $\rho_{\mathrm{Bes},T}$ is even, smooth, nonnegative, supported in $\mathcal U_{\mathrm{Bes}}$, of mass one and bounded in every fixed smooth seminorm. The error inside the brackets satisfies $(z\partial_z)^j b_T(z)\ll_j T^{-2}(1+T^2/z)^j$. The exterior rapid error is a bound for values only.
\end{lemma}

\begin{proof}
The approximate identity gives $\int a_T\to\int |u|h_e(u)\dd u>0$. The scaled functions $H_T(Tu)$ are bounded in every fixed Schwartz seminorm: in the convolution one can transfer derivatives to $h_e(u)/u^2$. The Gaussian also gives rapid decay in $T$ for the weighted derivatives at any fixed positive distance from $\supp h_e$. Both properties pass to $a_T$. Derivatives of $\tanh(\pi Tu)$ are exponentially small away from zero, while near zero the Gaussian bounds absorb their powers of $T$. In particular, $a_T^{(j)}(0)$ is rapidly small for each fixed $j$.

Subtracting the two Bessel orders using \cite[(10.9.8)]{DLMF} gives, for real $s$,
\[
\frac{J_{2is}(z)-J_{-2is}(z)}{\cosh(\pi s)}
=-\frac{2i}{\pi}\tanh(\pi s)
 \int_{\mathbb R}\cos(z\cosh b)e^{2isb}\dd b.
\]
Integrating by parts against $e^{\pm iz\cosh b}$ bounds the tail $|b|>b_{\max}\ge1$ by $O((1+|s|)/(z\sinh b_{\max}))$. Thus one may first truncate the integral in $b$, insert it in the Bessel integral, and then remove the truncation using Gaussian decay in $s$. The evenness of $H_T$ and oddness of $s$ allow us to use half the difference of the two Bessel orders. Scaling $s=Tu$ and $b=\pi w/T$, and using the evenness of $a_T$ in its Fourier transform, yields
\begin{equation}\label{eq:p23-7}
\mathcal J_T(z)=\frac{2\pi}{T\int a_T}\int\widehat a_T(w)\cos(z\cosh(\pi w/T))\dd w .
\end{equation}
The uniform Schwartz bounds give $O(T^{-1})$ for all $z>0$.

For $z\le T^{2-\delta}$ with $0<\delta<1$, the contribution of $|w|>T^{\delta/4}$ is rapidly small by Schwartz decay. On the remaining interval, $z(\cosh(\pi w/T)-1)=O(T^{-\delta/2})$. Remove each factor $e^{\pm iz}$ and Taylor expand the remaining phase exponential. For each power $z^j(\cosh(\pi w/T)-1)^j$, Taylor expand the hyperbolic factor to an order large enough to absorb $z^j\le T^{2j}$. The order of the exponential expansion and then those of the hyperbolic expansions can be chosen to make all remainders $O_N(T^{-N})$. For every polynomial term, extend the moment integral to the line by Schwartz decay and use
\[
\int w^j\widehat a_T(w)\dd w=(2\pi i)^{-j}a_T^{(j)}(0).
\]
All such moments are rapidly small, proving the bound in this range.

For $0<z<1$ we also move the original Bessel integral to $\Im s=-1$. The only crossed pole, at $-i/2$, is canceled by $H_T$. On the new line the Bessel series, after removing $(z/2)^{2+2i\Re s}/\Gamma(3+2i\Re s)$, is bounded by $\sum_{j\ge0}4^{-j}/j!$. Stirling's formula cancels the exponential factor of the reciprocal gamma against $1/\cosh(\pi s)$, leaving a polynomial bound. The same estimates on the vertical edges, together with the Gaussian, justify the shift as their real parts tend to infinity. The integral is consequently $O(T^Cz^2)$ for some fixed $C$. Taking the product of this bound to the power $3/4$ and the rapid bound to the power $1/4$ gives $O_N(T^{-N}z^{3/2})$, by choosing the rapid bound with a sufficiently large exponent.

For the large-argument expansion, insert an even smooth cutoff in $w/T$ into \eqref{eq:p23-7}, supported on $|w|\le T/4$ and equal to one on $|w|\le T/8$. The complementary integral is rapidly small in value by Schwartz decay. The change of variables $\ell=(2T/\pi)\sinh(\pi w/(2T))$ gives the exact phase $z\cosh(\pi w/T)=z+A\ell^2$ with $A=\pi^2 z/(2T^2)>0$. The transformed amplitude is $\widehat a_T(\ell)+g_T(\ell)$, where $g_T$ is $O(T^{-2})$ in every fixed Schwartz seminorm. Indeed, on the cutoff $w$ and $\ell$ are comparable and $w=\ell+O(\ell^3/T^2)$. Taylor expansion of $w=(2T/\pi)\operatorname{arsinh}(\pi\ell/(2T))$ gives $T^{-2}$ times fixed polynomial weights for the differentiated differences and the Jacobian error. The mean-value theorem and the uniform Schwartz bounds absorb these weights, and the cutoff transition lies where the amplitude and its derivatives are rapidly small.

The Fourier convention $\widehat g(w)=\int g(u)e^{-2\pi iuw}\dd u$ gives the Fresnel identity, by Gaussian regularization,
\[
\int\widehat g(\ell)e^{iA\ell^2}\dd\ell
 =\sqrt{\pi/A}\,e^{i\pi/4}\int g(u)e^{-i\pi^2u^2/A}\dd u.
\]
Apply it to $a_T$ and to the inverse Fourier transform of $g_T$. The prefactor in \eqref{eq:p23-7} times $\sqrt{\pi/A}$ is $2\sqrt{2\pi/z}/\int a_T$. The phase in the amplitude is $e^{-2iT^2u^2/z}$, and the outer phase is $e^{i(z+\pi/4)}$. The term from $g_T$ contributes $O_j(T^{-2}(1+T^2/z)^j)$ after $j$ logarithmic derivatives of the amplitude: only the Fresnel phase is differentiated, and the resulting moments are bounded by the Schwartz seminorms of the inverse transform. Multiply $a_T$ by a nonnegative even cutoff supported in $K$ and equal to one near $\supp h_e$, then normalize its mass to obtain $\rho_{\mathrm{Bes},T}$. The tail and the change of mass alter the amplitude and its derivatives by $O_{N,j}(T^{-N}(1+T^2/z)^j)$, by the rapid bounds away from $\supp h_e$. This proves the stated expansion and derivative bound.
\end{proof}

\subsection{The Ramanujan means}

The prime-power values of the Ramanujan mean determine the logarithmic contribution under Mellin inversion.

\begin{lemma}\label{lem:support-10}
For an integer $r\ge1$, let
\[
\mathcal R_c(k)\coloneqq\varphi(c)^{-1}\sum_{b\bmod c}^*e^{2\pi i bk/c},
\qquad
m_r(c)\coloneqq\sum_{a\bmod c}^*\mathcal R_c(r^2a+r)\mathcal R_c(\bar a+r),
\]
where $\bar a$ is the inverse and the unit group at $c=1$ is a singleton. Replacing both occurrences of $+r$ by $-r$ gives the same $m_r(c)$. The function is multiplicative with $m_r(1)=1$, and at a prime power $\ell^j$ it is
\[
m_r(\ell^j)=
\begin{cases}
1+(\ell-2)/(\ell-1)^2,&\ell\nmid r,\ j=1,\\
\ell/(\ell-1),&\ell\nmid r,\ j\ge2,\\
-\mathbf1_{j=1},&\ell\mid r.
\end{cases}
\]
For any even Schwartz function $I$ on $\mathbb R$ with $\int_0^\infty I(u)\dd u=0$, one has, uniformly for $R_{\mathrm{tr}}>0$,
\[
\sum_{c\ge1}m_r(c)I(c/R_{\mathrm{tr}})
 =-\tfrac12\mathbf1_{r=1}I(0)\max(\log R_{\mathrm{tr}},0)+O_r(1).
\]
The error is bounded by finitely many Schwartz seminorms of $I$ times a constant depending on $r$.
\end{lemma}

\begin{proof}
Negating $a$ and using the evenness of the Ramanujan sum proves the assertion about the two signs. The Chinese remainder theorem gives multiplicativity, since multiplying the argument of a Ramanujan sum by a unit leaves it unchanged. At $\ell^j$, subtract the sum over nonunits from the complete exponential sum. After normalization the result is $1$ when the argument has valuation at least $j$, $-1/(\ell-1)$ when the valuation is $j-1$, and zero otherwise. If $\ell\nmid r$, the two arguments are unit multiples of $ra+1$. One class gives product $1$. Each class of valuation $j-1$ gives product $1/(\ell-1)^2$, and there are $\ell-2$ of them for $j=1$ and $\ell-1$ for $j\ge2$. If $\ell\mid r$, the second argument is a unit and the first is divisible by $\ell$, giving the last line of the formula.

The Dirichlet series for $m_r$ on $\Re s>1$ is $\zeta(s)\zeta(1+s)E_r(s)$. To see this, sum the local series and remove the two zeta factors. With $q=\ell^{-s}$ the local factor of $E_r$ is
\[
\begin{cases}
(1-q/\ell)(1+(\ell-2)q/(\ell-1)^2+q^2/(\ell-1)^2),&\ell\nmid r,\\
(1-q/\ell)(1-q)^2,&\ell\mid r.
\end{cases}
\]
For $\ell\nmid r$, this is $1+O(\ell^{-3-\Re s}+\ell^{-2-2\Re s})$ on $\Re s>-1/2$. The product is therefore absolutely and locally uniformly convergent there, and bounded on closed finite-width vertical strips within that half-plane. At $s=0$ the good factors are $1$, and the exceptional factors vanish, so $E_r(0)=\mathbf1_{r=1}$. The local formulas also give $|m_r(c)|\ll_{\varepsilon,r}c^\varepsilon$ for every $\varepsilon>0$: absorb the bounded factors for the finitely many small primes and use $2\le\ell^\varepsilon$ for the rest.

Let $\Mel I(s)=\int_0^\infty I(u)u^{s-1}\dd u$ for $\Re s>0$.
Integration by parts gives $s\Mel I(s)=-\int_0^\infty I'(u)u^s\dd u$,
continuing the transform to $\Re s>-1$ with residue $I(0)$ at zero.
Iteration in $\log u$ gives rapid vertical decay away from the pole.
For $R_{\mathrm{tr}}\ge1$, apply Mellin inversion on $\Re s=2$ and move the contour
to $\Re s=-1/4$. Since $I$ has integral zero, $\Mel I(1)=0$ and the
zeta pole at $1$ cancels. Polynomial growth of zeta on fixed vertical
strips away from its pole and rapid decay of the transform give
$O_r(R_{\mathrm{tr}}^{-1/4})$ on the new line. The only possible residue is at zero.
Before multiplication by $R_{\mathrm{tr}}^s$, the double-pole coefficient is
$I(0)\zeta(0)E_r(0)=-I(0)\mathbf1_{r=1}/2$, by the unit residue of
$\zeta$ at $1$ and $\zeta(0)=-1/2$. Expanding $R_{\mathrm{tr}}^s$ thus gives the
logarithmic term. The simple-pole coefficient and the shifted integral
are bounded by fixed seminorms of $I$. For $R_{\mathrm{tr}}<1$, use
$I(c/R_{\mathrm{tr}})=O_N((c/R_{\mathrm{tr}})^{-N})$ with the coefficient bound to sum absolutely
and obtain the error term alone.
\end{proof}

\subsection{The Petersson trace and its averaged kernel}

The average over even weights has a trigonometric phase in place of the hyperbolic phase of the Kuznetsov kernel. Its small-argument cancellation follows from the support of the weight cutoff.

\begin{lemma}\label{lem:support-12}
Fix a nonzero nonnegative $h\in C_c^\infty((1,2))$, put $g(u)=uh(u)$, and write
\[
B_T\coloneqq\sum_{\substack{\ell>0\\\ell\,\mathrm{odd}}}g(\ell/T),
\qquad \widehat g(v)=\int_{\mathbb R}g(u)e^{-2\pi iuv}\dd u.
\]
For a level-one form of even weight $k$, set $h_F=h((k-1)/T)$ and $D_F=L(1,F,\mathrm{Ad})$. For large $T$ and positive integers $m,n$, the trace with unitary Hecke eigenvalues and weights $2\pi^2 h_F/(TB_TD_F)$ has diagonal $\delta_{m,n}$ and geometric term $\sum_{c\ge1}\Kl_2(m,n;c)K_T(4\pi\sqrt{mn}/c)/c$, where $\Kl_2(m,n;c)=\sum_a^*e^{2\pi i(ma+n\bar a)/c}$ and
\[
K_T(z)=\frac{2\pi}{B_T}\Re\left(i\int_{\mathbb R}\widehat g(v)e^{iz\cos(2\pi v/T)}\dd v\right),
\qquad
|K_T(z)|\ll_j T^{-1}\min(1,(z/T^2)^j).
\]
The geometric term is $O_A(T^{-A})$ for each $A>0$ if $\sqrt{mn}\le T^{2-\delta}$ for fixed $\delta>0$, and $O(T^{-3/5})$ if $\sqrt{mn}\le T^{12/5}$. The harmonic mass satisfies $\sum_F h_F/D_F\sim T^2\int g/(4\pi^2)$.

For fixed $0<\varepsilon<1$ and $z\gg T^{2-\varepsilon}$, put $\rho_{\mathrm{Pet}}=g/\int g$. There is a smooth $J_T$ satisfying $(z\partial_z)^jJ_T(z)\ll_j T^{-2}(1+T^2/z)^j$ such that
\[
K_T(z)=2\sqrt{2\pi/z}\Re\left[e^{i(z+\pi/4)}
 \left(\int\rho_{\mathrm{Pet}}(u)e^{iT^2u^2/(2z)}\dd u+J_T(z)\right)\right]+O_A(T^{-A}).
\]
The exterior rapid error is a bound for values only.
\end{lemma}

\begin{proof}
At even weight $k>2$ and level one the Petersson formula for forms with first Fourier coefficient one has spectral factor $\Gamma(k-1)/((4\pi)^{k-1}\langle F,F\rangle)$, diagonal $\delta_{m,n}$ and kernel $2\pi i^{-k}J_{k-1}(z)$; see Iwaniec--Luo--Sarnak~\cite[Proposition~2.1]{ILS}. Unfolding the norm in this convention gives
\[
\langle F,F\rangle=(4\pi)^{-k}\Gamma(k)(\pi/3)D_F/\zeta(2),
\]
since the squared-Hecke-coefficient series is $\zeta(s)L(s,F,\operatorname{Ad})/\zeta(2s)$. Hence the spectral factor is $2\pi^2/((k-1)D_F)$. Multiply the fixed-weight formula by $g((k-1)/T)$, sum over the even weights and divide by $B_T$ to obtain the stated weights and diagonal.

The averaged kernel is $(2\pi/B_T)\sum_{\ell\,\mathrm{odd}}g(\ell/T)i^{-\ell-1}J_\ell(z)$. Insert $J_\ell(z)=\int_0^1 e^{2\pi i\ell s-iz\sin(2\pi s)}\dd s$ and $i^{-\ell-1}=-i e^{-2\pi i\ell/4}$. Poisson summation on the odd integers gives
\[
\sum_{\ell\,\mathrm{odd}}g(\ell/T)e^{2\pi i\ell w}
 =\frac T2\sum_{j\in\mathbb Z}(-1)^j\widehat g(T(j/2-w)).
\]
Set $w=s-1/4$ and use $v=T(j/2-w)$ in each term. For either parity of $j$ the intervals in $v$ tile $\mathbb R$, and the phases for even and odd $j$ are $e^{-iz\cos(2\pi v/T)}$ and $e^{iz\cos(2\pi v/T)}$, respectively. The two integrals are conjugate, because $g$ is real and the cosine is even. The signed difference, with the prefactor $i/2$ on the positive-phase integral, gives the stated real-part formula. Taking $w=0$ in the Poisson formula yields $B_T=(T/2)\int g+O_A(T^{-A})$.

Remove $e^{iz}$ and expand in $z(\cos(2\pi v/T)-1)$ through order $j-1$.
For fixed $j$ and sufficiently large $T$, the integrated terms vanish:
each trigonometric polynomial of degree at most $j-1$ samples only $g(a/T)$
at integers $|a|<j$, outside the support. The inequality
$|\cos(2\pi v/T)-1|\ll (v/T)^2$ bounds the Taylor remainder after
integration against $\widehat g$ by $O_j((z/T^2)^j)$. The trivial bound
before normalization is $O(1)$.
This proves the kernel bound.

Set $\xi_{\mathrm{Pet}}=4\pi\sqrt{mn}/T^2$. By $|\Kl_2(m,n;c)|\le c$,
summing $(\xi_{\mathrm{Pet}}/c)^j$ for sufficiently large $j$ gives
arbitrary decay in the small range. In the larger range we use
$\sum_{c\ge1}\min(1,(\xi_{\mathrm{Pet}}/c)^2)\ll 1+\xi_{\mathrm{Pet}}$
to get $O(T^{-1}(1+T^{2/5}))=O(T^{-3/5})$. At $m=n=1$ the eigenvalues
are one, so the trace and the asymptotic for $B_T$ give the harmonic mass.

For the large-argument expansion insert a smooth cutoff in $v/T$, supported on $|v|<T/4$ and equal to one near zero. The complementary integral is rapidly small. The change $w=(T/\pi)\sin(\pi v/T)$ gives the phase $z-2\pi^2zw^2/T^2$. On the cutoff the inverse and Jacobian are $w+O(w^3/T^2)$ and $1+O(w^2/T^2)$, and the differentiated errors are bounded by $T^{-2}$ times fixed powers of $1+|w|$. The cutoff transition is at $|w|\asymp T$, where the amplitude is rapidly small. The mean-value theorem and Schwartz decay therefore give $\widehat g(w)$ plus an error $O(T^{-2})$ in every Schwartz seminorm for the transformed amplitude. Its inverse Fourier transform is $g$ plus an error of the same order in the Schwartz topology.

The Fresnel identity for the negative quadratic phase is
\[
\int\widehat f(w)e^{-iAw^2}\dd w
 =\sqrt{\pi/A}\,e^{-i\pi/4}\int f(u)e^{i\pi^2u^2/A}\dd u\qquad(A>0),
\]
by Gaussian regularization. Apply it with $A=2\pi^2z/T^2$. The factor $i$ in the kernel changes the constant phase from $-\pi/4$ to $+\pi/4$, and the asymptotic for $B_T$ gives the leading factor $2\sqrt{2\pi/z}$. Logarithmic derivatives of the amplitude error are bounded using moments of the $O(T^{-2})$ Schwartz error, with a factor $(1+T^2/z)^j$ for $j$ derivatives of the Fresnel phase. The rapid relative normalization error from $B_T$ satisfies the same bounds. These are the bounds for $J_T$ in the stated expansion.
\end{proof}
\section{Spherical trace identities and localization}\label{app:three-trace}

This section establishes the arithmetic and archimedean estimates for the long Weyl term of the spherical Kuznetsov formula. We compute its complete unit average, localize the transform on regular Gaussian packets, and then compare those packets with fixed smooth spectral cutoffs.

Write $e(u)=e^{2\pi iu}$. For positive integers $D_1,D_2$, let
$\Kl_3(k_1,k_2,k_3,k_4;D_1,D_2)$ be the sum with phase
\[
 e\left(\frac{k_1B_1+k_3B'_1}{D_1}+\frac{k_2B_2+k_4B'_2}{D_2}\right)
\]
over $0\le B_i,C_i<D_i$ with $(B_i,C_i,D_i)=1$ and
\[
 D_1C_2+B_1B_2+D_2C_1\equiv0\pmod{D_1D_2}.
\]
Here $Y_iB_i+Z_iC_i\equiv1\pmod{D_i}$, and
\[
 B'_1=Y_1D_2-Z_1B_2,\qquad B'_2=Y_2D_1-Z_2B_1.
\]
Fix positive integers $l_1,l_2$. For $\mathfrak s_i\in\{\pm1\}$, let $\mathcal M(D_1,D_2)$ be the average of $\Kl_3(\mathfrak s_1,\mathfrak s_2l_2q,l_1p,1;D_1,D_2)$ over independent units $p\bmod D_1$ and $q\bmod D_2$.

\begin{lemma}\label{lem:support-13}
The average $\mathcal M$ is independent of the signs and multiplicative across relatively prime modulus pairs, and $\mathcal M(1,1)=1$. At a prime $\ell$, write
\[
 R_j(u)\coloneqq\frac{1}{\varphi(\ell^j)}\sum_{v\bmod\ell^j}^{*}e(vu/\ell^j),\qquad R_0\coloneqq1.
\]
For $j\ne k$, the value $\mathcal M(\ell^j,\ell^k)$ vanishes unless $|j-k|=1$, in which case it is $-\ell^h\varphi(\ell^h)R_j(l_1)R_k(l_2)$ with $h=\min(j,k)$. For $j=k\ge1$, put $V(u)=R_j(l_1u)R_j(l_2u)$. Then
\[
 \frac{\mathcal M(\ell^j,\ell^j)}{\ell^j}
 =\left(1-\frac1\ell\right)\sum_u V(u)
 +\frac1\ell\sum_{\ell\mid u}V(u)
 -\frac1{\ell(\ell-1)}\sum_{v_\ell(u)=1}V(u),
\]
where all sums run modulo $\ell^j$ and $v_\ell(0)=\infty$.

For $(a,b)=1$, $c\ge1$, and every $\varepsilon>0$,
\[
 |\mathcal M(ac,bc)|\ll_{l_1,l_2,\varepsilon}(abc)^\varepsilon\frac{c}{ab}.
\]
If $l_1b^3=l_2a^3$, or equivalently $l_1=l_0a^3$, $l_2=l_0b^3$ for some $l_0\in\mathbb Z_{>0}$, then
\[
 \sum_{c\ge1}\frac{\mathcal M(ac,bc)}{ab}c^{s-2}
 =\zeta(1-s)\zeta(2-s)E_{a,b}(s)\qquad(\Re s<0),
\]
where $E_{a,b}$ is holomorphic and bounded on closed finite-width vertical strips in $\Re s<4/3$. For $a=b=1$ one has $E_{1,1}(1)=l_0$. For $a\ne b$ the series is identically zero if $ab$ is not squarefree. If $a\ne b$ and $ab$ is squarefree, then $E_{a,b}(s)=O((s-1)^2)$, canceling the two possible simple poles at $s=1$ from $\zeta(2-s)$ and $\Gamma((1-s)/2)$.
\end{lemma}

\begin{proof}
The primitivity condition makes the definition independent of the B\'ezout pairs. For example, two pairs for $i=1$ differ modulo $D_1$ by a multiple of $(C_1,-B_1)$, and the resulting change in $B'_1$ is a multiple of $D_2C_1+B_1B_2\equiv0\pmod{D_1}$. If the representative $B_1$ changes by $kD_1$, the change $C_2\mapsto C_2-kB_2$, $Y_2\mapsto Y_2+kZ_2$ preserves the B\'ezout relation, the phase, and the defining congruence. The corresponding rule for changing $B_2$ follows by exchanging the indices.

Independent units $u_i\bmod D_i$, lifted to units modulo $D_1D_2$, act by multiplying $B_i$ by $u_i$ and both $C_i$ by $u_1u_2$, with representative adjustments as just described. The inverse-scaled B\'ezout pairs send $B'_i$ to $u_i^{-1}B'_i$. In the average, changes to the second and third arguments can be absorbed into $q,p$, respectively. We can therefore average the first and fourth arguments over independent units as well, which proves sign independence. The Chinese remainder factorization \cite[(6.3)]{Bl} for $D_i=d_if_i$ with $(d_1d_2,f_1f_2)=1$ splits the sum into modulus pairs $(d_1,d_2)$ and $(f_1,f_2)$. The first two arguments are multiplied by $f_2\bar f_1^2,f_1\bar f_2^2$ in the first sum and by $d_2\bar d_1^2,d_1\bar d_2^2$ in the second, while the last two arguments are unchanged. The unit twists disappear in the independent averages, which themselves factor by the Chinese remainder theorem. This proves multiplicativity.

At $(\ell^j,\ell^k)$ the averaged summand is
\[
 R_j(B_1)R_k(l_2B_2)R_j(l_1B'_1)R_k(B'_2).
\]
For $j\ge1$, subtracting the sum over nonunits from the complete exponential sum gives $R_j(u)=1,-1/(\ell-1),0$ according as $v_\ell(u)\ge j$, $v_\ell(u)=j-1$, or $v_\ell(u)<j-1$.

Suppose first that $j>k\ge1$. A nonzero weight requires $\ell^{j-1}\mid B_1$, so $C_1$ is a unit. The congruence forces $v_\ell(B_1B_2)=k$, and hence $j=k+1$, $v_\ell(B_1)=k$ and $B_2$ is a unit. The B\'ezout formulas now give $B'_1$ a unit and $B'_2=0\bmod\ell^k$. There are $(\ell-1)\varphi(\ell^k)\ell^k$ choices for $B_1,B_2,C_2$, each determining $C_1$. Multiplying this count by $R_j(B_1)=-1/(\ell-1)$ and the two twist factors gives the formula.

Suppose instead that $k>j\ge1$. If $B_2$ is a nonunit then $C_2$ is a unit, and the congruence forces $v_\ell(B_1B_2)=j$. Then $Z_2$ is a unit and $v_\ell(B'_2)=v_\ell(B_1)<j$, so $R_k(B'_2)=0$. If $B_2$ is a unit, we may take $Z_2=0$, which gives $v_\ell(B'_2)=j$ and requires $k=j+1$. In this case the congruence gives $B_1=0$ and determines $C_2$ from the unit $C_1$. Now $B'_1$ is a unit. The count $\varphi(\ell^{j+1})\varphi(\ell^j)$ multiplied by $R_k(B'_2)=-1/(\ell-1)$ and the twist factors gives the asserted value. If $k=0<j$, setting $B_2=C_2=0$ forces $C_1=0$ and $B_1$ a unit. This yields $\varphi(\ell^j)R_j(1)R_j(l_1)$, and the boundary $j=0<k$ similarly yields $\varphi(\ell^k)R_k(1)R_k(l_2)$. At $(D_1,D_2)=(1,1)$ there is just the trivial term.

For $j=k\ge1$, the choice $B_1=0$ forces $C_1=-C_2\bmod\ell^j$ to be a unit. Here $B'_2=0$ and $B'_1$ is a unit multiple of $B_2$. The contribution is $\varphi(\ell^j)\sum_u V(u)$, since normalized Ramanujan sums are invariant under multiplying their argument by a unit. For the other terms in the support, write $B_1=\ell^{j-1}u_0$ with $u_0$ a unit modulo $\ell$. The congruence requires $\ell\mid B_2$ and gives $C_1=-C_2-u_0B_2/\ell\bmod\ell^j$. Both $C_i$ are units by primitivity when $j>1$ and by $B_2=0$, $C_1=-C_2$ when $j=1$. For each $B_2,u_0$ there are consequently $\varphi(\ell^j)-\ell^{j-1}\mathbf1_{v_\ell(B_2)=1}$ choices of $C_2$. Again $B'_1$ is a unit multiple of $B_2$. Both $B_1$ and $B'_2$ have valuation $j-1$, so their factors contribute $1/(\ell-1)^2$. Summing over the $\ell-1$ choices for $u_0$ and dividing by $\ell^j$ gives the two remaining terms of the formula.

Away from $l_1l_2$, a prime dividing $ab$ has a nonzero local factor only if its exponent in $ab$ is one and it does not divide $c$. Its factor is then $1/(\ell-1)$. A prime dividing $c$ but not $abl_1l_2$ contributes $\ell^{v_\ell(c)}(1+O(1/\ell))$ by the equal-exponent formula. At the finitely many twist primes, the exponents in any nonvanishing unequal case are bounded, and in the equal case at most $\ell^{1+\min(v_\ell(l_1),v_\ell(l_2))}$ residues support $V$. The asserted bound follows by multiplication and $\prod_{\ell\mid n}(1+O(1/\ell))\ll_\varepsilon n^\varepsilon$. Comparing valuations using $(a,b)=1$ gives the two equivalent forms of the alignment condition.

For the Dirichlet series put $z=\ell^{s-1}$. At a prime not dividing $abl_0$, the equal-exponent formula gives a local series $1+\sum_{j\ge1}A_jz^j$ with
\[
 A_1=1+\ell^{-1},\qquad A_2=\frac{\ell}{\ell-1}-\frac{1}{\ell(\ell-1)^2},\qquad
 A_j=\frac{\ell}{\ell-1}\quad(j\ge3).
\]
Multiplication by $(1-z)(1-z/\ell)$ gives the residual factor $1-z^2(1-z)^2/[\ell^2(\ell-1)^2]$. This equals one at $z=1$. Its product converges absolutely and locally uniformly in $\Re s<4/3$ and is bounded on the stated strips: for the highest power $z^4$, the exponent in the prime is $4\Re s-8$, and the lower powers also give summable bounds there.

If $\ell\nmid ab$ divides $l_0$, put $v=v_\ell(l_0)$. For $j\ge v+3$, each Ramanujan factor reduces to $R_{j-v}$ with $\ell^v$ lifts, giving $A_j=\ell^v\ell/(\ell-1)$. The residual factor is a polynomial, whose value at $z=1$ is $(1-1/\ell)\lim_j A_j=\ell^v$. If $\ell\mid ab$, put $e=v_\ell(ab)$ and $v=v_\ell(l_0)$. The exponent pair is $(h+e,h)$ or $(h,h+e)$ with $h=v_\ell(c)$. For $e>1$ the local series vanishes. When $e=1$, the larger twist has valuation $v+3$, so its Ramanujan factor is one throughout the smaller twist's support $h\le v+1$. The latter factor is one up to $h=v$ and $-1/(\ell-1)$ at $h=v+1$. Including the contribution $\ell^{-1}$ from $1/(ab)$, the local series is
\[
 -\ell^{-1}\left(\sum_{h=0}^v\varphi(\ell^h)z^h-\ell^v z^{v+1}\right)
 =-\ell^{-1}(1-z)\sum_{h=0}^v\ell^h z^h.
\]
Its residual factor is $-\ell^{-1}(1-z)^2(1-z/\ell)\sum_{h=0}^v\ell^h z^h$, a polynomial with a double zero at $s=1$. Taking the product proves the factorization and the evaluations at $s=1$.
\end{proof}

The Gaussian packets below resolve the spectrum at scale $T^{1-\eta}$ while keeping their centers a fixed scaled distance from the Weyl walls.

\begin{lemma}\label{lem:support-25}
Let $\mu$ belong to the $\GL(3)$ spectral plane $\mu_1+\mu_2+\mu_3=0$, and put $\nu=(\mu_1-\mu_2,\mu_2-\mu_3,\mu_3-\mu_1)/3$. Let $\omega$ range over a fixed compact subset of the imaginary plane away from the walls $\omega_i=\omega_j$. For fixed sufficiently small $\eta>0$, put $\ell_{\mathrm{pkt}}=T^{1-\eta}$ and take a fixed integer $n_0\ge0$ large enough for the packet trace. Define
\begin{align*}
 P_T(\mu)&\coloneqq\prod_{j=1}^3\prod_{k=0}^{n_0}\frac{\nu_j^2-(1+2k)^2/9}{T^2},\\
 H_{\omega,T}(\mu)&\coloneqq P_T(\mu)^2
 \left(\sum_{w\in S_3}\exp\left(\ell_{\mathrm{pkt}}^{-2}\sum_j((w\mu)_j-T\omega_j)^2\right)\right)^2.
\end{align*}
The weight is nonnegative on the level-one spherical unitary spectrum. With cuspidal weight $H_{\omega,T}(\mu_F)/D_F$, where $D_F=L(1,F,\Ad)$, the identity coefficient of the full Kuznetsov formula at equal indices is
\[
 \Delta_{\omega,T}=\frac1{256\pi^5}\int_{\mathbb R^2}H_{\omega,T}(iu)
 \prod_{j<k}(u_j-u_k)\tanh\left(\frac{\pi(u_j-u_k)}2\right)\dd u_1\dd u_2
 \asymp T^{5-2\eta},\qquad u_3=-u_1-u_2.
\]
For positive integral double indices $\mathbf{m}=(m_1,m_2)$ and $\mathbf{n}=(n_1,n_2)$, put $\mathfrak I\coloneqq m_1m_2n_1n_2$ and normalize the Hecke coefficients by $A_F(1,1)=1$. The cuspidal packet sum of $A_F(\mathbf{n})\overline{A_F(\mathbf{m})}$, divided by $\Delta_{\omega,T}$, is
\[
 \mathbf1_{\mathbf{m}=\mathbf{n}}+O_\varepsilon\bigl(T^{2\eta}(T\mathfrak I)^\varepsilon(T^{-4}\mathfrak I^{1/2}+T^{-2}\mathfrak I^{1/6})\bigr).
\]
In this normalization the full trace bounds the cusp contribution from above for statistics nonnegative on the whole unitary spectrum.
\end{lemma}

\begin{proof}
The spherical identity kernel in Buttcane's formula \cite[Theorem~10(0) and equations~(5), (19), (21)]{But} is one. The cusp weights there are $(2\pi/3)H(\mu_F)/D_F$, and the spectral measure is
\[
 \frac1{384\pi^4}\prod_{i<j}\left[(\mu_i-\mu_j)\tan\left(\frac{\pi(\mu_i-\mu_j)}2\right)\right]\dd\mu_1\dd\mu_2.
\]
The test must be Weyl invariant, holomorphic and Schwartz in the imaginary directions on a tube $|\Re\mu_j|<1/2+c$ for some $c>0$, and must vanish at $\mu_i-\mu_j=\pm1$. The Gaussian and the $k=0$ root factors give these properties. On $\mu=iu$ each of the three factors in brackets becomes the negative of the corresponding real factor, and $\dd\mu_1\dd\mu_2=-\dd u_1\dd u_2$. Rescaling by $3/(2\pi)$ yields the stated real density with no Weyl divisor. Unitarity gives $\mu\sim-\bar\mu$ as multisets. Because the center is imaginary, conjugation preserves the Weyl-summed Gaussian, and it also preserves the polynomial in squared differences. Both factors are therefore real before squaring. Positivity of the continuous spectral measures gives the comparison for nonnegative statistics.

On an imaginary ball of radius $\ell_{\mathrm{pkt}}$ about the center, $P_T$ is bounded above and below in absolute value, the Gaussian at the center is bounded below, and the spectral density has size $T^3$. This gives a lower bound of order $T^3\ell_{\mathrm{pkt}}^2$. For the upper bound, dominate the square of the sum of Gaussians by six times the sum of their squares. After rescaling each Gaussian, polynomial growth of the density and root factors and the inequality $\ell_{\mathrm{pkt}}\le T$ give $O(T^3\ell_{\mathrm{pkt}}^2)$.

In the journal edition of Buttcane--Zhou \cite[Theorem~3.3, journal edition]{BZ}, the cuspidal trace has the identity diagonal and the error
\[
 O_\varepsilon\bigl((T\mathfrak I)^\varepsilon(T\mathfrak I^{1/2}+T^3\mathfrak I^{7/64})\bigr)
\]
for the cuspidal trace on their Weyl-symmetrized squared Gaussian with polynomial root zeros, width of order $T^{1-\eta}$, and regular center comparable to $T$. Their root coordinates are $(\nu_1,\nu_2)$. The identity $\sum_j\mu_j^2=3\sum_j\nu_j^2$ gives the Gaussian width $\ell_{\mathrm{pkt}}/\sqrt3$ in those coordinates, and the determinant $1/3$ of the coordinate map converts their coefficient $3/(256\pi^5)$ to the diagonal above. Divide the error by $T^{5-2\eta}$ and use $\mathfrak I^{7/64}\le \mathfrak I^{1/6}$ for $\mathfrak I\ge1$.
\end{proof}

\begin{lemma}\label{lem:support-54}
Use the corrected full level-one spherical $\GL(3)$ Kuznetsov formula with the analytic packets $H_{\omega,T}$ of Lemma~\ref{lem:support-25}, of width $\ell_{\mathrm{pkt}}=T^{1-\eta}$ with sufficiently many fixed root zeros, regular compact imaginary centers, and a fixed regular enlargement. Let $m,n\asymp X$ be positive integers with $X$ of polynomial size in $T$. At trace indices $(m,1),(n,1)$ the normalized spectral product is
\[
 A_F(n,1)\overline{A_F(m,1)}=\lambda_F(m)\overline{\lambda_F(n)},\qquad \lambda_F(j)=A_F(1,j).
\]
The long terms use $\Kl_3(\mathfrak s_1,\mathfrak s_2n,m,1;D_1,D_2)/(D_1D_2)$ in the convention of Lemma~\ref{lem:support-13}, with $\mathfrak s_i\in\{\pm1\}$ and signed arguments $(-\mathfrak s_1y_1,-\mathfrak s_2y_2)$, where
\[
 y_1=mD_2/D_1^2,\qquad y_2=nD_1/D_2^2.
\]
The long transform is integrated once against the identity probability density of Lemma~\ref{lem:support-25}. Up to any prescribed power error, both short Weyl terms may be omitted and the long terms truncated to the common rectangle $1\le D_1,D_2\ll XT^{-2+C_s\eta}$ for a fixed $C_s$.

After polynomial modulus truncation on the analytic test, a smooth
restriction to the regular enlargement incurs a rapid error. Each
restricted, identity-normalized signed long transform is exactly a finite
linear combination of the separated integrals in Lemma~\ref{lem:support-22},
before any cutoff in $t$. Their phase is $e^{-3i\boldsymbol{\nu}_{\mathrm{im}}\cdot t}$, where
$\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$ in the root coordinates of
Lemma~\ref{lem:support-25}. This is the phase $e^{-i\kappa\cdot t}$ in
\eqref{eq:main-signed-bessel} with $\kappa=3\boldsymbol{\nu}_{\mathrm{im}}$ and the corresponding
pushforward density. The spectral amplitudes are independent of $t,y_1,y_2$
and their derivatives of order $j$ have $L^1$ norm
$O_j(\ell_{\mathrm{pkt}}^{-j})$. These estimates hold for each sign
separately. Formula~\eqref{mult} gives the exact multiplier for
summing the four signs with equal weights.
\end{lemma}

\begin{proof}
The packets are Weyl invariant, entire and Schwartz in the imaginary directions on a fixed tube, with zeros at $\mu_i-\mu_j=\pm1$. They therefore qualify as tests in the corrected spherical formula \cite[Theorem~10(0), (5)--(7), (19), (21), (26)]{But}, and all the index coordinates are nonzero. Dividing by $\Delta_{\omega,T}$ of Lemma~\ref{lem:support-25} gives the Kronecker coefficient one. The rescaling of the spherical density by $3/(2\pi)$ for weights $H_{\omega,T}/D_F$ converts $1/(384\pi^4)$ to $1/(256\pi^5)$ in the real coordinates. In the classical long-sum coordinates \cite[(1.1), (5.1)]{BB}, relabel the raw signs by $\mathfrak s_1=-\varepsilon_2$, $\mathfrak s_2=-\varepsilon_1$. Then $m$ pairs with $\mathfrak s_1$ at $D_1$ and $n$ with $1$ at $D_2$. The corrected kernel $K^0_{w_l}((-\mathfrak s_1y_1,-\mathfrak s_2y_2),\mu)/|y_1y_2|$ is integrated against the packet spectral density already divided by $\Delta_{\omega,T}$.

The comparison with the Buttcane--Zhou version~1 kernel in the proof of Lemma~\ref{lem:matched} is pointwise in the two kernel arguments. In the alternating $J_{w_l}$ sum, the pairings for signs $-+,+-,--$ are the transpositions $(12),(23),(13)$, respectively. Reflection of the paired Mellin ratios gives sign prefactors proportional to
\[
 \frac{-2\cos \alpha_{\nu,1}}{\sin \alpha_{\nu,2}\sin \alpha_{\nu,3}},\qquad
 \frac{-2\cos \alpha_{\nu,2}}{\sin \alpha_{\nu,3}\sin \alpha_{\nu,1}},\qquad
 \frac{2\cos \alpha_{\nu,3}}{\sin \alpha_{\nu,1}\sin \alpha_{\nu,2}},\qquad (\alpha_{\nu,1},\alpha_{\nu,2},\alpha_{\nu,3})=3\pi\nu/2.
\]
For all four signs, including $++$, the comparison factor relative to the version~1 spectral multiplier is $192\pi^2$ before including the densities. The short-kernel comparison uses the one-variable Mellin residues at $s=\mu_j-k$ and the swapped dual kernel. Neither comparison requires equality of the trace indices.

The effective support and polynomial truncation estimates of Blomer--Buttcane \cite[Sections~5.2--5.3, 8]{BB} thus apply to the analytic packets with the prescribed zeros and polynomial-size indices. We first truncate at polynomial-size moduli with the analytic packet, and then smoothly restrict to the regular enlargement by Gaussian decay. The respective short terms impose $D_1=nD_2^2$ and the pair of conditions $D_1\mid D_2$, $mD_2=D_1^2$. In the second case $(D_1,D_2)=(ma,ma^2)$ for an integer $a\ge1$. The respective argument sizes $m/(nD_2^3)$ and $n/(ma^3)$ are bounded, so both terms lie in the rapid-decay range below $T^{3-O(\eta)}$. The long support requires both $y_1^{1/3}y_2^{1/6}$ and $y_2^{1/3}y_1^{1/6}$ to be $\gg T^{1-O(\eta)}$, up to rapid error. Their squares are $m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$. Using the upper ends of the ranges $m,n\asymp X$ gives a common rectangle for all the signs. The polynomial truncation ensures that the remainders still decay by any prescribed power after summation.

In Subsection~\ref{subsec:long-direction} we derive the spectral powers in
the Weyl-symmetrized Bessel representation from the Mellin identities of
Buttcane and Zhou \cite[arXiv:1611.01253v1, Section~4.1]{BZ}. The change
of variables there is $z_1=u_{\mathrm{Mel}}$ and $z_2=w_{\mathrm{Mel}}^{-1}$.
Set $R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}$ and write
\[
 \sqrt{z_1}=R_{\mathrm{Bes}}e^{t_1},\qquad \sqrt{z_2}=R_{\mathrm{Bes}}^{-1}e^{t_2},
\]
The relation $z_3=z_2y_1^2/(z_1y_2^2)$ gives $\sqrt{z_3}=R_{\mathrm{Bes}}e^{t_2-t_1}$. The spectral powers become $(e^{3t_1})^{-\nu_1}(e^{3t_2})^{-\nu_2}=e^{-3i\boldsymbol{\nu}_{\mathrm{im}}\cdot t}$. Writing $b_j=\sqrt{z_j}$ and $\varepsilon_j\in\{\pm1\}$, the square of the Bessel argument divided by $(4\pi)^2$ is $y_2b_2^{-1}\prod_j|1+\varepsilon_j b_j|$. The multiplicative Jacobian is constant. The parity factors are bounded and constant on each sign region because $1+\varepsilon_j z_j$ and $1+\varepsilon_j b_j$ have the same sign.

The spectral amplitudes consist of the smoothly restricted packet with its density. They depend on neither the moduli nor the argument variables. Regularity gives $|\Im\nu_1|,|\Im\nu_2|,|\Im\nu_1+\Im\nu_2|\asymp T$ on the support. Rescaling the normalized Gaussian gives the factor $\ell_{\mathrm{pkt}}^{-j}$ for derivatives of order $j$ in $L^1$, and derivatives of the density, root factors and regular restriction vary on the larger scale $T$. This proves the separated representation independently of the directional estimate below. The exact four-sign identity for the same analytic packet is \eqref{mult}.
\end{proof}

\begin{lemma}\label{lem:support-22}
Fix $A_{\mathrm{range}}>0$, $0<\delta<1/4$, $0<\eta<\delta/20$ and
$\ell_{\mathrm{pkt}}=T^{1-\eta}$. In the variables
$\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$, let
$a_T\in C_c^\infty(\mathbb R^2)$ satisfy
$\|\partial^\alpha a_T\|_1\ll_\alpha\ell_{\mathrm{pkt}}^{-|\alpha|}$
and be supported where
$\min\bigl(|\Im\nu_1|,|\Im\nu_2|,|\Im\nu_1+\Im\nu_2|\bigr)\gg T$.
For $T^{-A_{\mathrm{range}}}\le y_1,y_2\le T^{A_{\mathrm{range}}}$ put
$R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}$ and $q_{\mathrm{dir}}=\min(1,|R_{\mathrm{Bes}}-1|)$. For signs $\sigma_j=\pm1$
and $t=(t_1,t_2)$ define
\[
 (b_1,b_2,b_3)=(R_{\mathrm{Bes}}e^{t_1},R_{\mathrm{Bes}}^{-1}e^{t_2},R_{\mathrm{Bes}}e^{t_2-t_1}),\qquad
 Z(t)^2=\left|y_2b_2^{-1}\prod_j(1+\sigma_j b_j)\right|.
\]
Let $C(t)$ be bounded and constant on each region cut out by the lines $b_j=1$ for which $\sigma_j=-1$. If $\mathcal J_{\mathrm{Bes}}$ is either order-zero Bessel function $K_0$ or $Y_0$, then
\[
 \int_{\mathbb R^2}\left(\int_{\mathbb R^2}a_T(\boldsymbol{\nu}_{\mathrm{im}})e^{-3i\boldsymbol{\nu}_{\mathrm{im}}\cdot t}\dd\boldsymbol{\nu}_{\mathrm{im}}\right)
 C(t)\mathcal J_{\mathrm{Bes}}(4\pi Z(t))\dd t
\]
is absolutely convergent and $O(T^{-2+\delta})$, with an additional factor $(Tq_{\mathrm{dir}})^{-1}$ if $q_{\mathrm{dir}}>T^{-1+\delta}$. The constants are uniform under the stated bounds, including at $R_{\mathrm{Bes}}=1$.
\end{lemma}

\begin{proof}
Integration by parts in the coordinate of largest $|t_i|$ bounds the inner integral by $O_j((1+\ell_{\mathrm{pkt}}|t|)^{-j})$. To control the logarithmic singularities of the Bessel amplitude, put
\[
 (\ell_1(t),\ell_2(t),\ell_3(t))=(\log R_{\mathrm{Bes}}+t_1,-\log R_{\mathrm{Bes}}+t_2,\log R_{\mathrm{Bes}}+t_2-t_1).
\]
The absolute value of the Bessel factor is bounded by a constant times
\[
 1+\log T+|t|+\sum_{j:\sigma_j=-1}\log^+\frac{1}{|\ell_j(t)|}.
\]
Indeed, the Bessel functions are $O(1+|\log Z|)$ for $Z\le1$ and bounded for $Z\ge1$. The possible zeros come from $|1-e^v|\asymp |v|$ for $|v|\le1$. Away from these zeros the absolute logarithms grow at most linearly in
$|v|$. The range of $y_i$ gives $|\log y_i|\le A_{\mathrm{range}}\log T$
and $|\log R_{\mathrm{Bes}}|\le \tfrac23 A_{\mathrm{range}}\log T$. The bounded factor
$C(t)$ does not change the estimate.

The integral of each logarithmic singularity over a square of side $s_{\square}\le1$ is $O(s_{\square}^2(1+|\log s_{\square}|))$, uniformly in the intercept. To see this, slice in a coordinate of coefficient $1$ or $-1$, and use the bound $2\int_0^{s_{\square}}\log^+(1/s)\dd s$ on each slice. For $s_{\square}\ge1$, a unit-square cover gives $O(s_{\square}^2)$. Write $\rho_T=T^{-1+2\eta}$ and insert the smooth cutoff $\vartheta_{\mathrm{ker}}(t/\rho_T)$ from \eqref{eq:main-signed-bessel}, which equals one on $[-1,1]^2$ and is supported in $[-2,2]^2$ in the scaled variables. On the dyadic annuli $|t|\asymp 2^k\rho_T$ outside the cutoff, the square estimates and the Fourier decay bound the sum by
\[
 O_j\bigl((\ell_{\mathrm{pkt}}\rho_T)^{-j}\rho_T^2(1+\log T+|\log\rho_T|)\bigr)\qquad(j>4).
\]
These estimates also prove absolute convergence. Since $\ell_{\mathrm{pkt}}\rho_T=T^\eta$, the discarded integral is $O_A(T^{-A})$ for any prescribed $A$. On the retained square the singularity estimate gives $O(\rho_T^2(1+\log T))$, which proves the unconditional bound, including at exact alignment.

Suppose now $q_{\mathrm{dir}}>T^{-1+\delta}$. Then $\rho_T/q_{\mathrm{dir}}\ll T^{2\eta-\delta}$ and $|\log R_{\mathrm{Bes}}|\gg q_{\mathrm{dir}}$. All parity signs are constant on the retained square and $Z(t)\asymp Z(0)>0$. More precisely, for coordinate derivatives of total order $j\ge1$,
\[
 \partial^j\log Z(t)=O_j(q_{\mathrm{dir}}^{-j}),\qquad
 \partial^j Z(t)=O_j(Z(0)q_{\mathrm{dir}}^{-j}).
\]
Derivatives of $\log|1+\sigma e^v|$ have denominators $(1+\sigma e^v)^j$ and numerators polynomial in $e^v$ of degree at most $j$ with no constant term. They are bounded for $|v|\gg1$ and are $O_j(|v|^{-j})$ near the sole possible zero at $v=0$ for $\sigma=-1$. This proves the first estimate. Integrating the first derivative over distance $O(\rho_T)$ proves comparability with $Z(0)$, and the chain rule gives the second estimate. On the retained square, $|\ell_j(t)|\gg q_{\mathrm{dir}}>T^{-1+\delta}$, so the
possible singular terms $\log^+(1/|\ell_j(t)|)$ are $O(\log T)$. Together
with the bounds on $|\log y_i|$ and $|\log R_{\mathrm{Bes}}|$, this gives
$|\log Z(t)|\ll_{A_{\mathrm{range}}}\log T$.

There is a root direction in which the first derivative of $Z$ vanishes at the center. In fact, for $f(x)=x/(1+x)$, differentiation using $f(x^{-1})=1-f(x)$ gives
\[
 2\nabla\log Z(0)=(f(\sigma_1R_{\mathrm{Bes}})-f(\sigma_3R_{\mathrm{Bes}}),\ f(\sigma_3R_{\mathrm{Bes}})-f(\sigma_2R_{\mathrm{Bes}})).
\]
Choose $\mathbf e=(1,0)$ if $\sigma_1=\sigma_3$, and $\mathbf e=(0,1)$ if $\sigma_3=\sigma_2$ and the first choice does not apply. Otherwise $\sigma_1=\sigma_2$, and we choose $\mathbf e=(1,1)$. In each case $\partial_{\mathbf e}Z(0)=0$. The component
$\boldsymbol{\nu}_{\mathrm{im}}\cdot\mathbf e$ is $\Im\nu_1$, $\Im\nu_2$
or $\Im\nu_1+\Im\nu_2$, respectively. The support hypothesis gives an
absolute lower bound of order $T$ for each of these frequencies.

If $Z(0)\ge T^{2-\delta}q_{\mathrm{dir}}^2$, then this threshold is greater than $T^\delta$. By comparability and the large-argument bound $O(Z^{-1/2})$, the retained integral is $O(\rho_T^2 T^{-1+\delta/2}/q_{\mathrm{dir}})$. If $Z(0)<T^{2-\delta}q_{\mathrm{dir}}^2$, rescale $t=\rho_T s$. Every positive-order derivative of $Z(\rho_T s)$ along $\mathbf e$ is
\[
 O_j\bigl(Z(0)(\rho_T/q_{\mathrm{dir}})^2\bigr)=O_j(T^{-\delta+4\eta}).
\]
For the first derivative this follows from its vanishing at zero and the Hessian bound. For higher derivatives it follows from the displayed derivative bounds and $\rho_T/q_{\mathrm{dir}}<1$. At $Z\ge1$, all fixed ordinary derivatives of $K_0(4\pi Z)$ and $Y_0(4\pi Z)$ are bounded by the large-argument expansions and recurrences. At $Z\le1$ write each function as $a(Z^2)+\log Z\,b(Z^2)$, where $a,b$ are power series with bounded derivatives on $[0,1]$ \cite[10.31.2 and 10.8.2]{DLMF}. The positive-order scaled derivatives of $\log Z$ are bounded as well. Hence each fixed directional derivative of the cutoff times the Bessel amplitude in $s$ is $O_j(1+\log T)$.

In this last case, keep $\boldsymbol{\nu}_{\mathrm{im}}$ fixed and integrate by parts in $s$ along $\mathbf e$ against the linear phase. There is no boundary term by compact support, and each integration gains $O((T\rho_T)^{-1})=O(T^{-2\eta})$. The spectral amplitude has $L^1$ norm $O(1)$. Thus $j$ integrations give $O_j(\rho_T^2(1+\log T)T^{-2j\eta})=O(T^{-3})$ for sufficiently large fixed $j$. The inequalities $4\eta<\delta/5$, $1+\log T\ll_\delta T^{\delta/4}$, and $q_{\mathrm{dir}}\le1$ give the claimed bound in all cases.
\end{proof}

The estimates for individual long sums distinguish between common primes of exponent one and the squarefull parts of the moduli.

\begin{lemma}\label{lem:support-24}
Use the long $\GL(3)$ sum $\Kl_3(k_1,k_2,k_3,k_4;D_1,D_2)$ in the convention of Lemma~\ref{lem:support-13}. Fix positive integers $l_1,l_2$ and let $p,q$ be nonzero integers coprime to $D_1D_2$. For every $\varepsilon>0$,
\[
 \frac{|\Kl_3(\pm1,\pm l_2q,l_1p,1;D_1,D_2)|}{\sqrt{D_1D_2}}
 \ll_{l_1,l_2,\varepsilon}(D_1D_2)^\varepsilon(D_1^\square D_2^\square)^{1/4},
 \qquad D^\square=\prod_{\ell^a\parallel D,\,a\ge2}\ell^a.
\]
\end{lemma}

\begin{proof}
For nonzero integers $k_1,k_2,k_3,k_4$ and positive integers $E_1,E_2$, the level-one Stevens estimate, with the argument pairing of \cite[Lemma~5, (4.1)]{BBM}, is
\[
 \frac{|\Kl_3(k_1,k_2,k_3,k_4;E_1,E_2)|}{\sqrt{E_1E_2}}
 \ll_\varepsilon (E_1E_2)^\varepsilon
 \sqrt{(E_1,E_2)(k_1k_3,[E_1,E_2])(k_2k_4,[E_1,E_2])},
\]
where parentheses and brackets denote the greatest common divisor and least common multiple. At $E_1=E_2=1$ the sum equals one.

The Chinese remainder factorization \cite[(6.3)]{Bl} for $D_i=b_iF_i$, $(b_1b_2,F_1F_2)=1$, splits the sum into a product for those pairs, with unit twists in the first two arguments and no change in the last two. The exact formula \cite[(1.3)]{BB} gives $\Kl_3(k_1,k_2,k_3,k_4;\ell,\ell)=\ell+1$ when all four arguments are units modulo $\ell$. When we split off the common primes of exponents $(1,1)$ not dividing $l_1l_2$, their total factor in normalized absolute value is at most
\[
 \prod_{\ell\mid D_1D_2}(1+1/\ell)\ll_\varepsilon(D_1D_2)^{\varepsilon/2}.
\]
Apply the Stevens estimate with exponent $\varepsilon/2$ to the remaining pair. The two gcds involving argument products are at most $l_1$ and $l_2$, respectively, since $p,q$ and the factors introduced by the Chinese remainder factorization are units at the relevant primes. At a remaining common prime of exponents $a,b\ge2$, the factor from the common modulus is $\ell^{\min(a,b)/2}\le\ell^{(a+b)/4}$. If the exponents are $1,j$ with $j\ge2$, the factor is $\ell^{1/2}\le\ell^{j/4}$. The remaining common primes of exponents $(1,1)$ divide $l_1l_2$ and contribute only a bounded factor. All other primes contribute one to the common-modulus factor. This gives the stated bound.
\end{proof}

\begin{lemma}\label{lem:support-14}
For positive integers $D$, set $D^\square=\prod_{\ell^a\parallel D,\,a\ge2}\ell^a$ and $w(D)=(D^\square)^{1/4}/\sqrt D$. For $U\ge1$ and $\varepsilon>0$,
\[
 \sum_{D\le U}(D^\square)^{1/2}\ll_\varepsilon U^{1+\varepsilon}.
\]
Let $D_i\in[U_i,2U_i)$ with $U_i\ge1$, and let $k,k^{-1}$ be bounded above by a fixed constant. The unrestricted sum of $w(D_1)w(D_2)$ is $O_\varepsilon((U_1U_2)^\varepsilon\sqrt{U_1U_2})$. The restriction to $|kD_2/D_1-1|\le\Xi\le1/2$ is empty unless $U_1\asymp U_2$, and otherwise the restricted sum is $O_\varepsilon((U_1U_2)^\varepsilon(1+\Xi\max_i U_i))$.
\end{lemma}

\begin{proof}
At most $U/A$ integers up to $U$ have squarefull part $A$. The first sum is thus at most
\[
 U\sum_{\substack{A\le U\\ A\ \mathrm{squarefull}}}A^{-1/2}
 \le U^{1+\varepsilon}\prod_\ell\left(1+\sum_{a\ge2}\ell^{-a(1/2+\varepsilon)}\right).
\]
The factors are $1+O_\varepsilon(\ell^{-1-2\varepsilon})$, so the product converges. In particular $\sum_{U_i\le D<2U_i}w(D)^2\ll_\varepsilon U_i^\varepsilon$, which gives the unrestricted estimate by Cauchy--Schwarz.

In the band, $1/2\le kD_2/D_1\le3/2$, so the two scales are comparable. Put $U=\max_i U_i$. With $D_1$ fixed, the endpoints for $D_2$ are $(1\pm\Xi)D_1/k$. With $D_2$ fixed, the endpoints for $D_1$ are $kD_2/(1\pm\Xi)$. Each row or column therefore contains at most $O(1+\Xi U)$ integers. Cauchy--Schwarz over all pairs in the band bounds the sum by the geometric mean of the sums of $w(D_1)^2$ and $w(D_2)^2$ over those pairs. The row and column counts and the preceding square-sum bound give the result.
\end{proof}

The final comparison in this section integrates the Gaussian packets over their centers to recover a fixed smooth harmonic average.

\begin{lemma}\label{lem:support-28}
Let $F$ run over level-one spherical $\GL(3)$ cusp forms with spectral parameters $\mu_F$ of sum zero, with $\mu_F\sim-\bar\mu_F$ as multisets and uniformly bounded real parts. Let $D_F=L(1,F,\Ad)>0$. Assume polynomial bounds for the number of forms with $\|\mu_F\|\le R_{\mathrm{sp}}$ and for $D_F^{-1}$ in $1+\|\mu_F\|$. For $T\ge2$, $0<\eta<1$, fixed integer $n_0\ge0$, and $\omega$ in a fixed regular compact imaginary set, define $\ell_{\mathrm{pkt}}=T^{1-\eta}$ and use $\nu,P_T,H_{\omega,T},\Delta_{\omega,T}$ as defined in Lemma~\ref{lem:support-25}, with these values of $\eta,n_0$. Put
\[
 \mathcal C_{\omega,T}(U)=\Delta_{\omega,T}^{-1}\sum_F\frac{H_{\omega,T}(\mu_F)}{D_F}U_F
\]
and assume $\mathcal C_{\omega,T}(1)=1+o(1)$ uniformly on the set of centers. Let $h$ be nonzero, nonnegative, smooth and Weyl invariant on the imaginary plane, supported on a compact regular subset with a fixed compact regular neighborhood inside the set of centers. Extend $h$ by zero on nontempered parameters and set $h_F=h(\mu_F/T)$, $M_h=\sum_Fh_F/D_F$, and $\mathbb E_h U=M_h^{-1}\sum_Fh_FU_F/D_F$. Then
\[
 T^{-5}M_h\longrightarrow \frac1{256\pi^5}\int h(iu)\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2>0.
\]
Suppose also that $|U_F|\le \mathfrak G_F$, that $\mathfrak G_F/B_T$ is uniformly polynomially bounded in $1+T+\|\mu_F\|$ for a positive scale $B_T$, and that $\mathcal C_{\omega,T}(\mathfrak G)\ll B_T$ uniformly over the centers. Then
\[
 \mathbb E_h U=\int\mathcal C_{iv,T}(U)\dd\beta_{h,T}(v)+o(B_T),
\]
where $\beta_{h,T}$ is the probability proportional to $h(iv)\Delta_{iv,T}\dd v_1\dd v_2/\mathcal P_{\infty}(v)$ and $\mathcal P_{\infty}(v)=\lim_{T\to\infty}P_T(Tiv)^2$.
\end{lemma}

\begin{proof}
The packet is nonnegative on the unitary spectrum: conjugation of the two factors before squaring amounts to permuting the parameter multiset, using the imaginary center for the Gaussian. Also $\Delta_{\omega,T}\asymp T^3\ell_{\mathrm{pkt}}^2$. On a ball of radius $\ell_{\mathrm{pkt}}$ about the center the polynomial is bounded away from zero and the root differences have size comparable to $T$, and for the upper bound the square of the Gaussian sum is bounded by six times the sum of its squares. Choose nested fixed, Weyl-invariant regular neighborhoods of the support, the smaller $V$ in the interior of the larger one, both within the set of centers or its Weyl union, which leaves the packet unchanged. Write the spherical spectral measure in
these coordinates as
\[
 \dd\nu_{\mathrm{sp}}(u)\coloneqq\prod_{j<k}(u_j-u_k)\tanh(\pi(u_j-u_k)/2)\dd u_1\dd u_2.
\]

The limit $\mathcal P_{\infty}(v)$ is a product of even powers of root differences with positive normalization. The convergence is uniform on compact sets and the limit is strictly positive on regular sets. Define
\[
 H_{h,T}(\mu)=\frac{T^{2\eta}}{\sqrt3\pi}\int_{\mathbb R^2}
 \frac{h(iv)}{\mathcal P_{\infty}(v)}H_{iv,T}(\mu)\dd v_1\dd v_2,
\]
with $h/\mathcal P_{\infty}=0$ off the support. At $\mu=Tiu$ with $iu\in V$, the vectors $wu$ are separated by $\gg1$ for distinct $w$. The midpoint identity for the sum of two squared distances gives $O(e^{-cT^{2\eta}})$ for each off-diagonal Gaussian product. In a diagonal product put $z=T^\eta(v-wu)$, with Jacobian $T^{-2\eta}$. The Gaussian integral in $\dd z_1\dd z_2$ equals $\pi/(2\sqrt3)$ by the determinant of the quadratic form $2(z_1^2+z_2^2+(z_1+z_2)^2)$. Uniform continuity of $h/\mathcal P_{\infty}$ and Gaussian domination give $[\pi/(2\sqrt3)]h(iwu)/\mathcal P_{\infty}(wu)$ as the limit of the rescaled integral, uniformly on $V$. The six Weyl terms agree by invariance. Together with the factor $1/(\sqrt3\pi)$ and $P_T(Tiu)^2\to\mathcal P_{\infty}(u)$ this gives $H_{h,T}(Tiu)=h(iu)+o(1)$ uniformly there.

The integrated Gaussian decays by any power of $T$ away from $V$, and by any power of $\|\Im\mu\|$ when that norm is sufficiently large compared to $T$. In fact the bounded real parts contribute only $O(\ell_{\mathrm{pkt}}^{-2})$ to the real part of each exponent, in addition to the negative imaginary Gaussian exponent. For a nontempered unitary parameter the nonzero real part of one coordinate and the symmetry $\mu\sim-\bar\mu$ force two coordinates to have equal imaginary parts. Its imaginary part lies on a wall and thus has fixed scaled separation from every center in the support of $h$. For imaginary parameters outside $V$, separation follows from the choice of the neighborhoods. The polynomial prefactor and integration over the centers do not affect rapid decay. By the counting and reciprocal-weight assumptions, summation over balls of dyadically increasing radii shows that the discarded cusp contribution is $O_A(B_TT^{-A})$ for a statistic bounded by $B_T(1+T+\|\mu_F\|)^C$ in absolute value.

Let $I_{h,T}$ be the integral of the diagonals with the same prefactor and weight as in $H_{h,T}$, namely
\[
 I_{h,T}=\frac{T^{2\eta}}{\sqrt3\pi}\int\frac{h(iv)}{\mathcal P_{\infty}(v)}\Delta_{iv,T}\dd v_1\dd v_2.
\]
Equivalently this is the integral of $H_{h,T}$ against $(256\pi^5)^{-1}\dd\nu_{\mathrm{sp}}$. Rescaling $u$ by $T$ gives the factor $T^2$ from the measure, and the rescaled density divided by $T^3$ converges uniformly on regular compact sets to $\prod_{j<k}|u_j-u_k|$. The Gaussian times the polynomial density is negligible off the enlargement by the same separation estimate. The uniform approximation on $V$ thus gives the asserted limiting integral for $T^{-5}I_{h,T}$.

To compare cusp sums, choose a smooth Weyl-invariant $g\ge0$ equal to one on $V$ and supported in the larger regular center set. The approximation for $g$ gives $H_{g,T}(Tiu)\ge1/2$ on $V$ for large $T$. Integrating the bound on $\mathcal C_{iv,T}(\mathfrak G)$ and using positivity of the packets gives
\[
 \sum_{\mu_F/T\in V}\frac{\mathfrak G_F}{D_F}\le2\sum_F\frac{H_{g,T}(\mu_F)\mathfrak G_F}{D_F}\ll T^5 B_T,
\]
where $\Delta_{iv,T}\asymp T^{5-2\eta}$. Replacing $H_{h,T}$ by $h_F$ in the cusp sum against $U$ therefore changes it by $o(T^5B_T)$ on $V$ and by a negligible tail off $V$. For $U_F=\mathfrak G_F=1$ for all $F$ and $B_T=1$, the uniform packet mass asymptotic makes the integrated cusp mass $(1+o(1))I_{h,T}$. This proves the formula for $M_h$. For general $U$, the integrated cusp sum is $I_{h,T}\int\mathcal C_{iv,T}(U)\dd\beta_{h,T}(v)$ by the packet normalization. The integral is $O(B_T)$ by the majorant hypothesis. Dividing by $M_h=(1+o(1))I_{h,T}$ proves the comparison for harmonic weights at scale $o(B_T)$.
\end{proof}

\section{Adjoint approximation and spectral measures}\label{app:adjoint}

This section develops the approximations to $D_F=L(1,F,\Ad)$ used to pass from harmonic to natural weights. In degree two we use a truncated Dirichlet series. In degree three we relate the residue to a limiting Rankin--Selberg measure and approximate it by positive polynomials in finitely many local Hecke eigenvalues.

\begin{lemma}\label{lem:support-20}
For each $T$ let $\mathbb E_T$ be a probability average on level-one spherical $\GL(3)$ cusp forms. Let $\alpha_{F,p}$ consist of three Satake coordinates with product one and with conjugate multiset equal to the inverse multiset. Suppose $\max_j|\alpha_{F,p,j}|\le p^{5/14}$ and that under $\mathbb E_T$ the coordinates at each fixed finite set of primes converge jointly in law to independent Haar $\SU(3)$ conjugacy classes, for continuous symmetric tests on the bounded coordinate ranges. Put
\[
 \Pi_y(F)=\prod_{p\le y}(1-p^{-1})\prod_{i,j=1}^3(1-\alpha_{F,p,i}\bar\alpha_{F,p,j}/p)^{-1}.
\]
Suppose the positive integrable weights $D_F$ satisfy
\[
 \lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_T|D_F-\Pi_y(F)|=0
\]
and $\mathbb E_TD_F$ tends to a positive finite limit. Then there are real polynomials $P^{(y)}$ in $\Re\lambda_F(p),\Im\lambda_F(p)$ for $p\le y$, with $\lambda_F(p)=\sum_j\alpha_{F,p,j}$, such that
\[
 \lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_T|D_F-P^{(y)}(F)|=0.
\]
Each polynomial is positive on every local unitary determinant-one locus, including the continuous spectrum of the level-one spherical trace, and has positive finite limiting mean. For any such nonnegative polynomial $P$ of positive mean and any $0\le U_F\le1$,
\[
 \left|\frac{\mathbb E_T(D_FU_F)}{\mathbb E_TD_F}
              -\frac{\mathbb E_T(PU_F)}{\mathbb E_TP}\right|
 \le \frac{2\mathbb E_T|D_F-P|}{\mathbb E_TD_F}.
\]
\end{lemma}

\begin{proof}
The Cauchy identity for Schur polynomials gives
\[
 \prod_{i,j}(1-\alpha_i\bar\alpha_j x)^{-1}
 =\sum_{\lambda:\,\ell(\lambda)\le3}|s_\lambda(\alpha)|^2x^{|\lambda|},
\]
where $\lambda$ is a partition and $|\lambda|$ is its degree. There are at most $(n+1)^3$ such partitions of degree $n$. The semistandard tableau formula gives nonnegative coefficients, and the specialization at $(1,1,1)$ is $\prod_{i<j}(\lambda_i-\lambda_j+j-i)/(j-i)$. Thus $|s_\lambda(\alpha)|\le(n+2)^3r^n$ for $r=\max_i|\alpha_i|$. For a fixed prime the series is uniformly convergent on the cusp locus because $r^2/p\le p^{-2/7}<1$.

For each integer $y\ge1$, choose a degree truncation at each prime $p\le y$ so that the finite product differs uniformly from $\Pi_y(F)$ by at most $1/y$. Each truncated factor is at least $1-1/p$ because all terms are squares and the constant term is one. The elementary symmetric functions of a unitary determinant-one tuple are $\lambda_F(p),\overline{\lambda_F(p)},1$. The truncated product is therefore a real polynomial in the indicated variables, and the same square representation gives positivity throughout the asserted locus. Its positive finite limiting mean follows from local convergence, and the iterated $L^1$ estimate follows from the triangle inequality.

For the ratio bound, insert $\mathbb E_T(PU_F)/\mathbb E_TD_F$ between the two ratios. The change in numerator is bounded by $\mathbb E_T|D_F-P|$ since $|U_F|\le1$. The change in denominator contributes at most the same quantity divided by $\mathbb E_TD_F$, since $0\le \mathbb E_T(PU_F)/\mathbb E_TP\le1$ and $|\mathbb E_TP-\mathbb E_TD_F|\le\mathbb E_T|D_F-P|$.
\end{proof}

The degree-two approximation starts with a Dirichlet polynomial that is uniform on the spectral support.

\begin{lemma}\label{lem:support-41}
Let $F$ be a level-one Hecke--Maa\ss{} cusp form of either parity with $t_F/T$ in a fixed compact subset of $(0,\infty)$, or a level-one holomorphic Hecke cusp form of even weight $k$ with $(k-1)/T$ in such a subset. Write $D_F=L(1,F,\Ad)$ and let $\lambda_F(n)$ be its unitary Hecke coefficients. Put $Y=T^{11/10}$ and $N=\lfloor T^{7/6}\rfloor$. Uniformly on the given support,
\[
 D_F=\sum_{n\le N}b_{n,T}\lambda_F(n^2)+o(1),\qquad
 b_{n,T}=\frac1n\sum_{a\ge1}a^{-2}e^{-na^2/Y}.
\]
The coefficients satisfy $0<b_{n,T}\le\zeta(2)/n$ and $b_{n,T}\to\zeta(2)/n$ for each fixed $n$.
\end{lemma}

\begin{proof}
The unramified Satake pair is $\alpha,\alpha^{-1}$, with both absolute values at most $p^\theta$ for $\theta=7/64$, by Kim--Sarnak \cite[Appendix~2]{Kim} for Maa\ss{} forms and Deligne \cite{Del} for holomorphic forms, in which case they have absolute value one. If $x=z^2$, the even part of the local Hecke series in $z$ is $(1+x)/((1-\alpha^2x)(1-\alpha^{-2}x))$. Multiplying by $(1-x^2)^{-1}$ gives the local symmetric-square factor. On the absolutely convergent line $\Re s=3$ this yields
\[
 L(s,F,\Ad)=\zeta(2s)\sum_n\lambda_F(n^2)n^{-s}.
\]
The local bound also gives $|\lambda_F(n^2)|\le \divisorcount(n^2)n^{2\theta}\le2n^2$.

The symmetric-square theorem of Gelbart--Jacquet \cite[Theorem~(9.3), parts (2) and (3)]{GJ} identifies the adjoint function with the standard function of a unitary cuspidal lift to $\GL(3)$ in the absence of a nontrivial character self-twist. Here a self-twist would have to be quadratic by the central character, and unramified at each finite place because a ramified twist of an unramified principal series is not spherical. A quadratic Hecke character of $\mathbb Q$ unramified at all finite places is trivial: the only possible nontrivial archimedean component is the sign, which would not be trivial on the principal idele $-1$. Thus the lift is cuspidal. Its shifts in $\Gamma_{\mathbb R}$ are $0,\pm2it_F$ in the Maa\ss{} case and $1,k-1,k$ in the holomorphic case. For the unitary twist by height $v$, these shifts gain $iv$ and the conductor is $O(T^2(1+|v|)^3)$, since the finite conductor is one.

For a unitary cuspidal representation $\pi$ of fixed degree,
we use the convexity estimate of Soundararajan and Thorner
\cite[Theorem~1.1 at $\delta=0$ and Proposition~2.5]{SoundThorner}:
\[
 |L(1/2,\pi)|\ll C(\pi)^{1/4}|L(3/2,\pi)|^2.
\]
The Euler product bounds the $3/2$ values of these twists uniformly because $3/2-2\theta>1$. Consequently $|L(1/2+iv,F,\Ad)|\ll T^{1/2}(1+|v|)^{3/4}$.

Mellin inversion of $L(1+s,F,\Ad)\Gamma(s)Y^s$ on $\Re s=2$, with measure $\dd s/(2\pi i)$, gives the full sum with coefficients $b_{n,T}$. Move the contour to $\Re s=-1/2$. Only the pole of $\Gamma$ at zero is crossed, with residue $D_F$. Entireness, finite order and Phragm\'en--Lindel\"of between the two boundary lines give polynomial growth in the strip, and $\Gamma$ decays exponentially. The new integral is $O(T^{1/2}Y^{-1/2})=O(T^{-1/20})$.

For $n>N$, extract the factor $e^{-N/(2Y)}$ from $e^{-na^2/Y}$. The coefficient bound and $\sum_a a^{-2}<\infty$ bound the remaining weighted sum by
\[
 O\left(\sum_{n\ge1}ne^{-n/(2Y)}\right)=O(Y^2).
\]
Since $N/Y\asymp T^{1/15}$, the discarded sum is $o(1)$. Comparison and dominated convergence in the defining series for $b_{n,T}$ give the last assertions.
\end{proof}

\begin{lemma}\label{lem:support-43}
Use the level-one degree-two families with $h_F=h(t_F/T)$ on the real Maa\ss{} spectrum of both parities, zero otherwise, or $h_F=h((k-1)/T)$ over all even holomorphic weights. Here $h\in C_c^\infty((0,\infty))$ is fixed, nonzero and nonnegative. Set $M_h=\sum_Fh_F/D_F$, $\mathbb E_hU=M_h^{-1}\sum_Fh_FU_F/D_F$ and $I_h=\int uh(u)\dd u$. Assume the following.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $M_h/T^2\to cI_h$, where $c=\pi^{-2}$ in the Maa\ss{} case and $(4\pi^2)^{-1}$ in the holomorphic case, and $\mathbb E_h\lambda_F(m)\to\mathbf1_{m=1}$ for fixed $m$.
 \item Uniformly on the support, $D_F=\sum_{n\le T^{7/6}}b_{n,T}\lambda_F(n^2)+o(1)$ with $0\le b_{n,T}\le\zeta(2)/n$ and $b_{n,T}\to\zeta(2)/n$ for fixed $n$.
 \item For complex coefficients $u_n$ on this length,
 \[
  \mathbb E_h\left|\sum_n u_n\lambda_F(n^2)\right|^2
  \ll_h\sum_n|u_n|^2+T^{-1/2}\left(\sum_n|u_n|\right)^2.
 \]
\end{enumerate}
For $\ell\ge1$, put $Q_\ell=\zeta(2)\sum_{n\le\ell}\lambda_F(n^2)/n$. Then
\[
 \limsup_{T\to\infty}\mathbb E_h|D_F-Q_\ell|^2\ll_h\ell^{-1},\qquad
 \mathbb E_hD_F\to\zeta(2),\qquad T^{-2}\sum_Fh_F\to c\zeta(2)I_h.
\]
There are fixed real polynomials $P^{(\ell)}$, separately even in the eigenvalues at primes $p\le\ell$, independent of $T,h$ and the family, and at least $1/(2\ell)$ on both cusp spectra and the real Maa\ss{} Eisenstein spectrum. Each has a finite positive limiting harmonic mean and satisfies
\[
 \limsup_{T\to\infty}\mathbb E_h|D_F-P^{(\ell)}|\ll_h\ell^{-1/2}+\ell^{-1}.
\]
\end{lemma}

\begin{proof}
The Satake bounds $\max(|\alpha_p|,|\alpha_p^{-1}|)\le p^{7/64}$ give bounded eigenvalues at each fixed index. Thus the terms through $\ell$ in (ii) differ uniformly from $Q_\ell$ by $o(1)$. By (iii) and the coefficient bounds, the squared mean of the remaining sum is $O_h(\ell^{-1}+T^{-1/2}\log^2(2T))$. This gives the squared-error estimate. By (i), at fixed $\ell$ we have $\mathbb E_hQ_\ell\to\zeta(2)$. Cauchy--Schwarz and then $\ell\to\infty$ give the limiting mean of $D_F$. The natural mass follows from $\sum_Fh_F=M_h\mathbb E_hD_F$.

Define monic polynomials by $\mathsf{U}_0(x)=1$, $\mathsf{U}_1(x)=x$ and $\mathsf{U}_{j+1}(x)=x\mathsf{U}_j(x)-\mathsf{U}_{j-1}(x)$ for $j\ge1$. The Hecke recurrence gives $\mathsf{U}_j(\lambda_F(p))=\lambda_F(p^j)$, and the polynomial recurrence gives $\mathsf{U}_j(-x)=(-1)^j\mathsf{U}_j(x)$. Multiplicativity therefore makes $Q_\ell$ a separately even polynomial in the local variables. The compact box $|x_p|\le2p^{7/64}$ contains the coordinates of both cusp spectra and the continuous coordinates $2\cos(s\log p)$ on the real Maa\ss{} Eisenstein spectrum. The coordinate algebra contains constants and separates points of the box, so Stone--Weierstrass gives a real polynomial approximating $\max(Q_\ell,0)$ there to within $1/(2\ell)$. Average the approximant over all coordinate sign changes and add $1/\ell$. The resulting $P^{(\ell)}$ is separately even, is at least $1/(2\ell)$ on the box, and differs from the positive part by at most $3/(2\ell)$. Taking the positive part does not increase the distance to $D_F>0$, so Cauchy--Schwarz and the squared-error estimate prove the asserted $L^1$ bound.

The monic polynomials $\mathsf{U}_{2j}$ form a basis of the one-variable even polynomials by their degrees. Multiplicativity then expresses $P^{(\ell)}$ as a finite linear combination of $\lambda_F(m^2)$. Its limiting mean exists by (i) and is at least $1/(2\ell)$ by the pointwise bound.
\end{proof}

The degree-three argument uses the harmonic diagonal uniformly in the two Hecke indices, together with joint convergence at fixed primes.

\begin{lemma}\label{lem:support-44}
Let $F$ run over unitary level-one spherical $\GL(3)$ cusp forms with unitary Hecke coefficients $A_F(j,k)$ normalized by $A_F(1,1)=1$ and $A_F(1,n)=\lambda_F(n)$, and put $D_F=L(1,F,\Ad)>0$. Fix a nonzero, nonnegative smooth Weyl-invariant $h$ compactly supported on the imaginary trace-zero plane away from the walls, extended by zero to nontempered parameters. Write $h_F=h(\mu_F/T)$ for the cutoff in the archimedean parameters, and let $\mathbb E_h$ be the probability average proportional to $h_F/D_F$. Put $r_{F,p}=\max_i|\alpha_{F,p,i}|$ for the unramified Satake coordinates.

The harmonic mass has a positive $T^5$ asymptotic, and $\mathbb E_h|A_F(j,k)|^2=1+o(1)$ uniformly for $jk\le T^{13/4}$. The unordered Satake classes at any fixed finite set of primes converge jointly against continuous tests on the compact local ranges to independent Haar $\SU(3)$ classes. For fixed $z\ge0$ and $s_{\mathrm{re}}=1+z/\log T$, uniformly in $y\ge1$ one has
\begin{align*}
 \mathbb E_h\left|\sum_{y<p\le T^{7/4}}p^{-s_{\mathrm{re}}}A_F(p,p)\right|^2
 &\ll \sum_{p>y}p^{-2}+o(1),\\
 \mathbb E_h\sum_{y<p\le T^{13/4}}r_{F,p}^4/p^2
 &\ll \sum_{p>y}p^{-9/7}.
\end{align*}
\end{lemma}

\begin{proof}
Unitarity and the determinant-one relation give $\{\bar\alpha_i\}=\{\alpha_i^{-1}\}$ and $\mu_F\sim-\bar\mu_F$. Blomer--Brumley \cite[Theorem~1]{BlBr} bound $r_{F,p}$ by $p^{5/14}$ and bound the real shifts at infinity for unitary cuspidal representations of degree three. Miller's spherical Weyl law \cite{Mil} bounds the number at spectral radius at most $R_{\mathrm{sp}}$ by $O((1+R_{\mathrm{sp}})^5)$. Brumley's lower bound for the positive Rankin--Selberg residue \cite[Theorem~3, with one cuspidal summand]{Br} bounds $D_F^{-1}$ polynomially in the conductor, hence in $1+\|\mu_F\|$. For fixed sufficiently small $\eta>0$, the regular Gaussian packets on an enlarged compact support have uniform cuspidal mass $1+o(1)$ at the trivial indices by Lemma~\ref{lem:support-25}. These facts give the mass and allow the comparison of Lemma~\ref{lem:support-28} whenever there is a polynomially bounded majorant with bounded normalized packet mean at scale one.

In Lemma~\ref{lem:support-25} the two terms $T^{-4}\mathfrak I^{1/2}$ and $T^{-2}\mathfrak I^{1/6}$ are $O(T^{-1/2})$ and $O(T^{-5/6})$ respectively when $\mathfrak I\le CT^7$ for fixed $C$. Small enough $\eta$ and then $\varepsilon$ give a uniform power saving. The Schur formula $A_F(p^j,p^k)=s_{(j+k,j,0)}(\alpha)$ and multiplicativity give polynomial growth in the indices. Indeed the local character is bounded by its dimension $(j+1)(k+1)(j+k+2)/2$ times $r_{F,p}^{2j+k}$. For $\mathbf{m}=\mathbf{n}=(j,k)$ with $jk\le T^{13/4}$, the product is $\mathfrak I=(jk)^2$. The packet diagonal estimate and Lemma~\ref{lem:support-28}, with $|A_F(j,k)|^2$ as its own majorant, give the claimed harmonic diagonal.

At a fixed finite set of primes a product of irreducible characters is a single fixed $A_F(j,k)$. The packet limit against $A_F(1,1)$, followed by Lemma~\ref{lem:support-28}, gives the product Haar means, since each nontrivial irreducible character integrates to zero. The elementary symmetric functions $\lambda_F(p),\overline{\lambda_F(p)},1$ determine the unordered tuple as the roots of its cubic. Their algebra contains constants, is closed under conjugation, and separates points on the compact local ranges. Its polynomials are spanned by Schur characters. Stone--Weierstrass now gives the joint convergence for continuous tests.

For the first tail bound expand the square in each packet and apply the trace formula with $\mathbf{m}=(p,p)$ and $\mathbf{n}=(q,q)$. Here $\mathfrak I=p^2q^2\le T^7$. The diagonal contribution is at most $\sum_{p>y}p^{-2}$. The total error is the uniform power saving times $O((1+\log T)^2)$, which bounds the squared sum of the absolute weights. It is $o(1)$ uniformly in $y$. Lemma~\ref{lem:support-28} compares the summed statistic to its harmonic mean, taking the nonnegative square itself as a majorant, which has polynomial growth in $T$ and bounded packet mean.

For the second tail bound, if $r_{F,p}>1$, the three moduli are $r_{F,p},1,r_{F,p}^{-1}$. Isolating the largest coordinate in the trace gives $r_{F,p}\le |\lambda_F(p)|+2$, which holds also when $r_{F,p}=1$. The diagonal at $(1,p)$ gives $\mathbb E_h r_{F,p}^2\ll1$ for $p\le T^{13/4}$. Now $r_{F,p}^4/p^2\le p^{-9/7}r_{F,p}^2$, and summation proves the bound.
\end{proof}

The overlap between the range of the harmonic diagonal and the range of residue detection gives the first moment of $D_F$.

\begin{lemma}\label{lem:support-46}
Use the unitary level-one spherical $\GL(3)$ family, coefficients $A_F(j,k)$, archimedean parameters $\mu_F$, cutoff $h_F=h(\mu_F/T)$, and harmonic probability $\mathbb E_h$ of Lemma~\ref{lem:support-44}. Let
\[
 a_F(n)=\sum_{r_{\mathrm{RS}}^3j^2k=n}|A_F(j,k)|^2,
 \qquad \mathsf M_F=\frac{1}{\log T}\sum_n\frac{a_F(n)}{n}\delta_{\log n/\log T},
\]
where $a_F(n)$ are the coefficients of $L(s,F\times\widetilde F)$ and $\delta_v$ denotes the unit mass at $v$. For every $V\in C_c^\infty((3,\infty))$,
\[
 \mathsf M_F(V)=D_F\int V+o(1)
\]
uniformly on $h_F>0$, where $\mathsf M_F(V)$ denotes integration against the measure. Moreover
\[
 \mathbb E_h D_F\longrightarrow\zeta(2)\zeta(3),\qquad
 T^{-5}\sum_Fh_F\longrightarrow\zeta(2)\zeta(3)C_h,
\]
where
\[
 C_h=\frac1{256\pi^5}\int_{\mathbb R^2}h(iu)\prod_{i<j}|u_i-u_j|\dd u_1\dd u_2,
 \qquad u_3=-u_1-u_2.
\]
\end{lemma}

\begin{proof}
The Rankin--Selberg continuation and functional equation for a unitary cuspidal self-pair give a completion of $L_F(s)=L(s,F\times\widetilde F)$ with simple poles at $0,1$, no other poles, and order at most one after removing the poles; see \cite[Section~2, (5)--(7)]{Br}. The finite conductor is one and the gamma factor is
\[
 \prod_{i,j}\Gamma_{\mathbb R}(s-\mu_i+\mu_j),\qquad
 \Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
The three diagonal gamma poles at zero remove the pole there in the finite function. Its sole pole is at one, with residue $D_F$ by $L_F(s)=\zeta(s)L(s,F,\Ad)$. Its Euler product converges absolutely in $\Re s>1$. The reciprocals of the gamma factors have finite order, so the finite function has finite order after pole removal as well.

Li's edge bound \cite[Theorem~2]{LiEdge} gives $(s_{\mathrm{re}}-1)^m L(s_{\mathrm{re}})\ll_\varepsilon C^\varepsilon$ for real $1<s_{\mathrm{re}}\le3$ for a fixed-degree $L$-function with absolutely convergent Euler product in $\Re s>1$, finite-order continuation, a sole pole at $1$ of order at most $m$, and the standard conductor and gamma functional equation. Here $m=1$, the shifts are imaginary, and the conductor at height zero is $O_h(T^6)$ since at most six shifts grow. For fixed $0<\delta<1/4$ and arbitrary $\varepsilon'>0$, nonnegative coefficients extend the real estimate to $|L_F(1+\delta+it)|\ll_{h,\delta,\varepsilon'}T^{\varepsilon'}$ uniformly in $t$. On $-\delta+it$ the functional equation, paired shifts and Stirling's formula bound the gamma ratio by
\[
 C_\delta\prod_{i,j}(1+|t+\Im(\mu_i-\mu_j)|)^{1/2+\delta}
 \ll_{h,\delta}T^{3+6\delta}(1+|t|)^{9(1/2+\delta)}.
\]
At small shifted imaginary arguments the numerator gamma is regular and the inverse denominator bounded. Interpolate $(s-1)L_F(s)/(s+2)^{10}$ by Phragm\'en--Lindel\"of. The midpoint is $1/2$, so taking $3\delta+\varepsilon'<\varepsilon$ gives
\[
 |L_F(1/2+it)|\ll_{h,\varepsilon}T^{3/2+\varepsilon}(1+|t|)^{10}.
\]

Mellin inversion with $x=T^u$ gives
\[
 \mathsf M_F(V)=\frac{1}{2\pi i}\int_{(1)}L_F(1+s)\left(\int V(u)T^{su}\dd u\right)\dd s.
\]
Shift to $\Re s=-1/2$, crossing only the residue $D_F\int V$. If $V$ is nonzero and $c_0=\inf\supp V>3$, integration by parts in the imaginary exponential bounds the inner integral on the new line by $O_{J,V}(T^{-c_0/2}(1+|\Im s|)^{-J})$. The derivatives of the real exponential contribute at most $(\log T)^J$, canceled by the frequency scale. The same decay and the polynomial bounds in the strip justify the contour shift. The shifted integral is $o(1)$ upon taking $J>12$ and $\varepsilon<(c_0-3)/2$.

For the mean, choose $V\ge0$ of integral one with compact support strictly inside $(3,13/4)$. Contributing indices in the coefficient formula satisfy $jk\le j^2k\le T^{13/4}$. In Lemma~\ref{lem:support-25} the diagonal has $\mathfrak I=(jk)^2\le T^{13/2}$, leaving a uniform power saving when the losses are sufficiently small. Lemma~\ref{lem:support-28} gives the corresponding harmonic mean, using $|A_F(j,k)|^2$ as its own majorant. The bound by the Schur dimension and the Satake bound $p^{5/14}$ give polynomial growth, and the packet mean is bounded by the diagonal estimate. The remaining hypotheses are the spectral symmetry and bounded real parts from unitarity and Blomer--Brumley, Miller's polynomial count, Brumley's polynomial reciprocal-residue bound for the self-pair, and unit packet mass from Lemma~\ref{lem:support-25} with $\mathfrak I=1$, as in the proof of Lemma~\ref{lem:support-44}. Consequently
\[
 \mathbb E_h \mathsf M_F(V)=(1+o(1))\sum_{r_{\mathrm{RS}},j}\frac{1}{r_{\mathrm{RS}}^3j^2}
 \frac{1}{\log T}\sum_k\frac1k V\left(\frac{\log(r_{\mathrm{RS}}^3j^2k)}{\log T}\right).
\]
The normalized inner sum is bounded by $\|V\|_\infty(\log T)^{-1}\sum_{k\le T^{13/4}}1/k$, uniformly in $r_{\mathrm{RS}},j$. At fixed $r_{\mathrm{RS}},j$, the formula $\sum_{k\le x}1/k=\log x+O(1)$ and the vanishing translation $\log(r_{\mathrm{RS}}^3j^2)/\log T$ show that the inner sum tends to $\int V=1$. Dominated convergence gives $\mathbb E_h \mathsf M_F(V)\to\zeta(2)\zeta(3)$, and uniform residue detection gives the same limit for $\mathbb E_hD_F$. Finally, $\sum_F h_F=(\sum_F h_F/D_F)\mathbb E_hD_F$, and Lemma~\ref{lem:support-28} gives the limiting natural mass.
\end{proof}

The first limiting-measure lemma adds back the contribution of integers divisible by a prime above $T^{7/4}$. The second uses a quadratic statistic to identify the part of the limiting prime measure that determines the residue.

\begin{lemma}\label{lem:support-49}
Use the unitary level-one spherical $\GL(3)$ family and regular harmonic probability $\mathbb P_h$ of Lemma~\ref{lem:support-44}, with standard coefficients $\lambda_F(n)$, $\lambda_F(1)=1$, Satake coordinates $\alpha_{F,p,i}$ and weight proportional to $h(\mu_F/T)/D_F$. Put $u_n=\log n/\log T$, $a=7/4$, $b=13/4$ and $I=[a,b]$. For $L_F(s)=L(s,F\times\widetilde F)=\sum_n a_F(n)n^{-s}$ define
\[
 R_{F,p}(x)=\prod_{i,j}(1-\alpha_{F,p,i}\bar\alpha_{F,p,j}x)^{-1},\qquad
 \Pi_y(F)=\prod_{p\le y}(1-1/p)R_{F,p}(1/p),\qquad
 \mathsf M_F=\frac1{\log T}\sum_n\frac{a_F(n)}{n}\delta_{u_n}.
\]
Write $\mathsf M_F^\flat$ for the restriction to integers with no prime factor above $T^a$, including one. Write
\[
 \mathcal B_T=\sum_{u_p\in I}\frac{|\lambda_F(p)|^2}{p}\delta_{u_p},
 \qquad m(\dd t)=\mathbf1_I(t)\frac{\dd t}{t}.
\]
Assume the following.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The mass $\mathcal B_T(I)$ is uniformly bounded on the cutoff. Every sequence $T\to\infty$ has a subsequential joint limit of $(D_F,\mathcal B_T,(\alpha_{F,p})_p)$ with independent Haar $\SU(3)$ classes as the local marginal, and $\Pi_y\to\Pi>0$ almost surely on these classes.
 \item With $f_0(t)=1-\log(\max(a,t)/a)$, the error
 \[
 \mathsf M_F^\flat(V)-\Pi_y(F)\int_0^b V(t)f_0(t)\dd t
 \]
 tends to zero in probability in the order $T\to\infty$ then $y\to\infty$, uniformly on every sup-norm compact family of continuous tests supported compactly in $[0,b)$.
 \item For $V\in C_c^\infty((3,b))$, one has $\mathsf M_F(V)-D_F\int V\to0$ uniformly on the cutoff.
\end{enumerate}
Along each joint subsequence with limit $(D_\infty,\mathcal B,(\alpha_p)_p)$, the evaluations of $\mathsf M_F$ on any finite list of continuous tests supported compactly in $[0,b)$ converge jointly with these variables to their integrals against the density $\Pi\Upsilon(t)$, where
\[
 \Upsilon(t)=1+(\mathcal B-m)([0,t])
\]
and the prime measures are extended by zero outside $I$. Moreover $D_\infty=\Pi\Upsilon(3)$ almost surely, and $\mathsf M_F([0,c])$ is asymptotically tight for every fixed $0\le c<b$.
\end{lemma}

\begin{proof}
An integer with nonzero test and a prime factor above $T^a$ has exactly one such prime, to exponent one, since $b<2a$. The complementary factor has no prime factor above $T^a$ and is coprime to that prime. Using $a_F(p)=|\lambda_F(p)|^2$ and multiplicativity, we obtain
\[
 \mathsf M_F(V)=\mathsf M_F^\flat(V)+\int_{(a,b]}\mathsf M_F^\flat(V(\cdot+v))\dd\mathcal B_T(v).
\]
The translated tests have support in $[0,b-a]$, where $f_0=1$. The family is compact in the uniform norm by continuity of translation and compactness of $I$. Thus the uniform comparison in (ii), together with the bound on $\mathcal B_T(I)$, applies to both terms. We may include the possible prime at $u_p=a$ in the main term: its mass is at most $9p^{-2/7}=9T^{-1/2}$ by the Satake bound. At each fixed $y$, $\Pi_y(F)$ is bounded on the compact local ranges. The family is also tight in the iterated limit, by local convergence at fixed $y$ and almost-sure convergence of the Haar product. It follows that
\[
 \mathsf M_F(V)=\Pi_y(F)\left[\int_0^b V(t)f_0(t)\dd t
 +\int_I\left(\int_v^b V(t)\dd t\right)\dd\mathcal B_T(v)\right]+E_{T,y},
\]
where $E_{T,y}$ tends to zero in probability in the stated order.

At fixed $y$ the main term on the right is continuous in the joint variables. In the limit its bracket is $\int V\Upsilon$ by Fubini: on $[0,b)$, $f_0(t)=1-m([0,t])$. The factors $\Pi_y$ converge to $\Pi$ on the same Haar classes. For a bounded Lipschitz test $\Psi_{\mathrm{test}}$, the change in expectation due to a single error coordinate is bounded by
\[
 \operatorname{Lip}(\Psi_{\mathrm{test}})\varepsilon+2\|\Psi_{\mathrm{test}}\|_\infty\mathbb P_h(|E_{T,y}|>\varepsilon).
\]
For finitely many coordinates the analogous bound uses the union of the error events. Take $T$ along the joint subsequence, then $y\to\infty$, then $\varepsilon\to0$. Bounded Lipschitz tests determine the joint laws, proving the stated convergence. A nonnegative continuous majorant of $\mathbf1_{[0,c]}$ supported strictly below $b$ then gives tightness along each extracted subsequence. If tightness failed on the full sequence, a further extraction from a sequence witnessing the failure would contradict this conclusion.

For a countable smooth determining family supported strictly in $(3,b)$, the joint limit and (iii) give $\Pi\Upsilon(t)=D_\infty$ for almost every $t\in(3,b)$ on a single event of probability one. The cumulative function of a finite signed measure is right continuous. Approaching $3$ from above within the set of equality gives $D_\infty=\Pi\Upsilon(3)$.
\end{proof}

\begin{lemma}\label{lem:support-51}
Use the unitary level-one spherical $\GL(3)$ family and the regular harmonic probability $\mathbb P_h$ of Lemma~\ref{lem:support-49}, with $a=7/4$, $b=13/4$, $I=[a,b]$, $u_n=\log n/\log T$, prime measure $\mathcal B_T$, and $m(\dd t)=\mathbf1_I(t)\dd t/t$. On the local variables $\alpha_p=(\alpha_{p,1},\alpha_{p,2},\alpha_{p,3})$ put
\[
 R_p(x)=\prod_{i,j}(1-\alpha_{p,i}\bar\alpha_{p,j}x)^{-1},\qquad
 \Pi_y=\prod_{p\le y}(1-p^{-1})R_p(p^{-1}),
\]
writing $\Pi_y(F)$ for the evaluation on $F$. Suppose $\mathcal B_T(I)$ is uniformly bounded and every sequence $T\to\infty$ admits a joint subsequential limit $(D_\infty,\mathcal B,(\alpha_p)_p)$ of $(D_F,\mathcal B_T,(\alpha_{F,p})_p)$, with product Haar finite-prime marginal. Assume $\mathcal B$ has no atom almost surely at any fixed point of $I$, and $D_\infty=\Pi\Upsilon(3)$, where $\Pi_y\to\Pi>0$ almost surely and in $L^1$ on the Haar classes and $\Upsilon(t)=1+(\mathcal B-m)([0,t])$ with both prime measures extended by zero outside $I$.

Suppose that along each such extracted subsequence and for every fixed $0\le V\in C_c^\infty((0,3))$,
\[
 \frac{1}{(\log T)^2}\sum_{j,k}\frac{|\lambda_F(jk)|^2}{jk}V(u_j)V(u_k)
 \quad\text{converges in distribution to}\quad
 \mathfrak m\left(\int V\Upsilon\right)^2,
\]
where $\mathfrak m>0$ almost surely, $\mathbb E\mathfrak m=1$ and $\mathbb E[\mathfrak m\mathcal B]=m$. Assume also that $\mathbb E_hD_F\to\mathbb E\Pi<\infty$. Then for each fixed $a\le u<v\le3$,
\[
 \sum_{T^u<p\le T^v}\frac{|\lambda_F(p)|^2}{p}\longrightarrow\log(v/u)
 \quad\text{in harmonic }L^2,
 \qquad
 \lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_h|D_F-\Pi_y(F)|=0.
\]
\end{lemma}

\begin{proof}
For this family, these weights, and nonnegative smooth tests supported strictly inside $(0,3)$, Proposition~\ref{double} bounds the limsup of the mean of the nonnegative two-variable statistic by $(\int V)^2$. Test the distributional convergence with the bounded continuous truncation at height $U_{\mathrm{cut}}$, then let $U_{\mathrm{cut}}\to\infty$ by monotone convergence. This gives $\mathbb E[\mathfrak m(\int V\Upsilon)^2]\le(\int V)^2$. The mixed first moment and the mass bound give $\mathbb E[\mathfrak m\int V\Upsilon]=\int V$ by Fubini. Hence
\[
 \mathbb E\left[\mathfrak m\left(\int V\Upsilon-\int V\right)^2\right]=0.
\]
Strict positivity of $\mathfrak m$ gives equality of the test integrals almost surely. Use a countable smooth determining family of nonnegative tests to conclude that $\Upsilon=1$ almost everywhere on $(0,3)$ on a single event of probability one. Right continuity then gives equality everywhere on $(0,3)$. There is no atom at $3$, so $\Upsilon(3)$ equals the left limit. It follows that $\mathcal B|_{[a,3]}=m|_{[a,3]}$ and $D_\infty=\Pi$ almost surely.

Evaluation on $(u,v]$ is continuous for weak convergence at measures with no atoms at $u,v$. The extracted subsequence therefore gives convergence in law of the prime sum to $\log(v/u)$. Every sequence has such a further subsequence, so the full sequence converges in probability to the same constant. The uniform deterministic bound on $\mathcal B_T(I)$ upgrades this to $L^2$ convergence.

For the residue, equality of limiting means and convergence of the bounded continuous test $\min(D_F,U_{\mathrm{cut}})$ give
\[
 \mathbb E_h(D_F-U_{\mathrm{cut}})_+\longrightarrow \mathbb E(\Pi-U_{\mathrm{cut}})_+
\]
along the extracted subsequence. For $x\ge0$, $x\mathbf1_{x>2U_{\mathrm{cut}}}\le2(x-U_{\mathrm{cut}})_+$, so the sequence there is asymptotically uniformly integrable. For fixed $y$, $\Pi_y(F)$ is a bounded continuous function of the fixed local classes, by uniform absolute convergence since $r_{F,p}^2/p\le 2^{-2/7}$. Thus $(D_F,\Pi_y(F))$ converges in distribution to $(\Pi,\Pi_y)$ on the same limiting Haar variables. Truncate $D_F$ in the test $|D_F-\Pi_y(F)|$ and then use uniform integrability to remove the truncation. This proves convergence of the expectation to $\mathbb E|\Pi-\Pi_y|$. The same conclusion holds on the full sequence by further extraction. Letting $y\to\infty$ and using the assumed Haar $L^1$ convergence completes the proof.
\end{proof}
\section{Gram inequalities and energy enclosures for Theorem~\ref{thm:precise}}\label{app:baseline-cert}

This appendix proves the Gram inequality and the energy bounds used in Theorem~\ref{thm:precise}. The Gram inequality passes from fixed-length windows of separated points to arbitrary finite labelled sets. The energy bounds are obtained from exact rational comparisons for two explicit densities.

\subsection{From separated windows to finite labelled sets}

A Fourier majorant bounds the spectrum of the Gram matrix on a separated set. Convexity then allows us to add the contribution of close pairs without imposing a separation condition on the full set.

\begin{lemma}\label{lem:support-17}
Let $f$ be an even, bounded, compactly supported probability density, and write
\[
\mathcal G_f(y)=\int_{\R}f(u)e^{-2\pi iuy}\dd u.
\]
Let $\mathcal L$ be a finite set of positive real labels. Fix $\theta,c>0$, an integer $k\ge1$, and $\alpha\ge0$. Suppose there is an integrable majorant $F\ge f$ such that $\widehat F(y)=0$ for $|y|\ge\theta$ and $(\max\mathcal L)\widehat F(0)\le c$.

For $m,m'\in\mathcal L$, take nonnegative weights $W_{ij}^{mm'}$ for $0\le i<j\le k$, nonnegative rewards $x_{i,m}$ for $0\le i\le k$, and bounded functions $B_r^{mm'}(t)$ on $t\ge\theta$ for $0\le r<k$. Set $x_m\coloneqq\sum_{i=0}^k x_{i,m}$ and assume that
\[
\sum_{i=0}^{k-s}W_{i,i+s}^{mm'}\le 2mm'\quad(1\le s\le k),
\qquad
\sum_{r=0}^{k-1} B_r^{mm'}(t)=0\quad(t\ge\theta).
\]
For every $y_0<\cdots<y_k$ with gaps $g_r\coloneqq y_{r+1}-y_r\ge\theta$ and every choice of labels $m_i\in\mathcal L$, assume that
\begin{equation}\label{eq:baseline-gram-window}
\alpha\sum_r g_r
+\sum_{i<j}W_{ij}^{m_i m_j}\mathcal G_f(y_j-y_i)^2
+\sum_r B_r^{m_r m_{r+1}}(g_r)
\ge \sum_i x_{i,m_i}.
\end{equation}
Suppose also that $|\mathcal G_f(y)|^2\ge t_0$ for $|y|<\theta$, where $0\le t_0\le1$ is fixed and, for every $m,m'\in\mathcal L$,
\[
\frac{m+m'+\sqrt{(m-m')^2+4mm't_0}}{2}\le c,
\qquad 2mm't_0\ge x_m+x_{m'}.
\]
Then for every finite set $Y=\{y_i\}$ of distinct real points with labels $m_i\in\mathcal L$, the positive semidefinite Gram matrix $G_{ij}=\sqrt{m_i m_j}\mathcal G_f(y_i-y_j)$ satisfies
\[
\tr\phi_c(G)\ge \sum_i(m_i^2+x_{m_i})-k\alpha\operatorname{diam}(Y)-O(1),
\qquad \phi_c(t)\coloneqq t^2-(t-c)_+^2.
\]
The implied constant depends only on the fixed data, and the empty set has diameter zero.
\end{lemma}

\begin{proof}
First suppose that $Y$ is nonempty and $\theta$-separated. For a vector $z$ indexed by $Y$, the Gram quadratic form is
\[
z^*Gz=\int_{\R}f(u)\left|\sum_j\sqrt{m_j}z_j e^{2\pi iuy_j}\right|^2\dd u.
\]
In particular, $G$ is positive semidefinite. Replacing $f$ by $F$ bounds this quadratic form from above. The resulting matrix is diagonal because $\widehat F$ vanishes at every nonzero difference of points of $Y$. Its $i$th diagonal entry is $m_i\widehat F(0)\le c$. Hence every eigenvalue of $G$ lies in $[0,c]$, and
\[
\tr\phi_c(G)=\tr G^2
=\sum_i m_i^2+\sum_{i<j}2m_i m_j \mathcal G_f(y_i-y_j)^2.
\]

When $Y$ has at least $k+1$ points, order them and sum \eqref{eq:baseline-gram-window} over all consecutive windows of $k+1$ points. A pair with index difference $s\le k$ occurs at most once at each position $(i,i+s)$ in a window. Its combined weight is therefore at most $2mm'$ when the pair has labels $m,m'$. Pairs with larger index difference do not occur in the windows and make nonnegative contributions to $\tr G^2$. Each gap occurs at most $k$ times, so the total gap term is at most $k\alpha\operatorname{diam}(Y)$. A point at least $k$ indices from each end appears in every window position and contributes its full reward $x_m$. The other points, of which there are at most $2k$, reduce the total reward by at most $O(1)$. Likewise, a gap outside the first and last $k$ gaps occurs in every gap position. Its correction terms have the same labels and argument and sum to zero. The remaining corrections have total absolute value $O(1)$ by boundedness. Combining these estimates proves the claim for separated $Y$. If $Y$ has at most $k$ points, the sum of rewards is $O(1)$ and no window estimate is needed. The empty set satisfies the claim with trace zero.

For arbitrary $Y$, remove pairs at distance less than $\theta$ until the remaining set is $\theta$-separated. The removed pairs and the remainder partition $Y$, and the Gram matrix has a principal block for each part. The sum of $\tr\phi_c$ over these blocks is at most $\tr\phi_c(G)$. To see this, take an orthonormal eigenbasis in each block and combine them into an orthonormal basis of the full space. In that basis the diagonal entries of $G$ are the block eigenvalues. Each such entry is a convex combination of the eigenvalues of $G$, with coefficients given by the squared overlaps with a full eigenbasis. The function $\phi_c$ is convex on $[0,\infty)$ because it is quadratic up to $c$ and linear thereafter, with matching slopes. Applying convexity to each diagonal entry and summing gives the block inequality: the squared overlaps sum to one for each full eigenvector.

A pair block with labels $m,m'$ and signed difference $y$ has eigenvalues
\[
\lambda_\pm(t)=\frac{m+m'\pm\sqrt{(m-m')^2+4mm't}}{2},
\qquad t=|\mathcal G_f(y)|^2\in[t_0,1].
\]
The upper bound on $t$ follows because $f$ is a probability density. At a fixed sum $2a$, the function $v\mapsto\phi_c(a+v)+\phi_c(a-v)$ is nondecreasing for $0\le v\le a$, since its derivative is $\phi_c'(a+v)-\phi_c'(a-v)\ge0$. Thus the sum of the two clipped values at $t$ is at least the sum at $t_0$. At $t_0$ both eigenvalues lie in $[0,c]$, so this sum is $m^2+(m')^2+2mm't_0\ge m^2+(m')^2+x_m+x_{m'}$. Apply the separated estimate to the remaining block, whose diameter is at most $\operatorname{diam}(Y)$. The block inequality now gives the claimed bound.
\end{proof}

\subsection{Fourier majorants and energy bounds}

The following densities furnish the majorants and the close-pair bounds for Lemma~\ref{lem:support-17}. Their energies are computed at the two bandwidths of Theorem~\ref{thm:precise} for $\tau=1$.

\begin{lemma}\label{lem:support-21}
Define $f_{\mathrm D}$ and $f_{\mathrm{sc}}$ on $[-1/2,1/2]$ by $f(u)=1+\sum_j \alpha_{\mathrm{cos},j}\cos(2\pi ju)$, and set them equal to zero elsewhere. Write $\alpha_{\mathrm{cos},j}=10^{-6}\mathsf c_j$. The integers $\mathsf c_j$, in order of increasing $j$ starting at $1$, are
\[
\begin{array}{@{}l@{\quad}l@{}}
\mathrm D & (193305,-23105,29166,13952,-21009,41052),\\
\mathrm{sc} & (122290,-45012,16241,1887,2711,\\[-2pt]
  & \qquad 3731,-5307,2982,-5153,5358).
\end{array}
\]
Both are even probability densities.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=*]
\item For $f\in\{f_{\mathrm D},f_{\mathrm{sc}}\}$, let $\mathcal G_f(y)=\widehat f(y)=\int_{\R}f(u)e^{-2\pi iuy}\dd u$. Set $\theta=17/20$, $\gamma_{f_{\mathrm D}}=607/1000$, $\gamma_{f_{\mathrm{sc}}}=13/20$, and
\[
G_f(u)\coloneqq\gamma_f\bigl[\sinc(\theta(u-1/2))+
                                  \sinc(\theta(u+1/2))\bigr]^2,
\]
where $\sinc(t)=\sin(\pi t)/(\pi t)$ with value $1$ at zero. Then $G_f\ge f$ and $\widehat G_f(y)=0$ for $|y|\ge\theta$. The masses and the lower bounds for the kernels are
\[
\begin{array}{c|cc}
   f & \widehat G_f(0) & \mathcal G_f(y)^2\quad (|y|\le\theta) \\ \hline
   f_{\mathrm D} & <1.672 & \ge0.06 \\
   f_{\mathrm{sc}} & <1.790 & \ge0.05 .
\end{array}
\]
\item Define
\[
C_b(f)\coloneqq b^{-1}\int_{\R} f(u)^2\dd u
    +\iint_{\R^2}\min(b|u-v|,1) f(u)f(v)\dd u\dd v
\]
and the two ratios
\[
Q_{\mathrm{sc}}(b)\coloneqq\frac{2-0.004389b-C_b(f_{\mathrm{sc}})}{0.991278},
\qquad
Q_{\mathrm D}(b)\coloneqq\frac{3.015083-0.037314b-C_b(f_{\mathrm D})}{1.960733}.
\]
For each row, $C_b(f)$ lies in the indicated open interval, and the corresponding ratio is strictly greater than the last entry. These thresholds apply to the conductor cutoffs and shorter windows specified in Subsection~\ref{sec:decimals}. The full-height results without an additional cutoff are in Table~\ref{tab:full-height}.
\begin{equation}\label{eq:baseline-energy-intervals}
\begin{array}{cc|c|c}
b & f & \text{Interval for } C_b(f) & \text{Lower bound for the ratio} \\ \hline
3/2 & f_{\mathrm{sc}} & (1.13699439916,1.13699439917) & 0.86395753 \\
3/2 & f_{\mathrm D} & (1.13572875378,1.13572875379) & 0.92994979 \\
7/6 & f_{\mathrm{sc}} & (1.23626908166,1.23626908167) & 0.76528523 \\
7/6 & f_{\mathrm D} & (1.23821841419,1.23821841420) & 0.88402224
\end{array}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In each row the sum of the absolute coefficients is less than $1/2$, so $f$ is positive on its support. Each cosine has integral zero on $[-1/2,1/2]$. This gives unit mass, and evenness follows from the formula for $f$.

For all numerical comparisons we use $p_\pi\coloneqq3141592653589793/10^{15}$. The exact comparisons at the end of the proof establish $p_\pi<\pi<p_\pi+10^{-15}$ by applying the alternating arctangent series to
\[
\pi=16\arctan(1/5)-4\arctan(1/239).
\]
Indeed, twice and four times $\arctan(1/5)$ have tangents $5/12$ and $120/119$, respectively. Subtracting $\arctan(1/239)$ from the latter angle gives an angle in $(0,\pi/2)$ with tangent $1$. The sum through the first $24$ terms of each alternating series is a lower bound, and including the next term gives an upper bound.

For (i), the inverse Fourier representation of the two sinc functions expresses their sum as the inverse transform of
\[
H_\theta(y)\coloneqq \frac{2}{\theta}\cos(\pi y)\1_{[-\theta/2,\theta/2]}(y).
\]
Thus $\widehat G_f=\gamma_f H_\theta*H_\theta$. The convolution is continuous and vanishes for $|y|\ge\theta$, since even at $|y|=\theta$ the intervals in the convolution overlap only on a set of measure zero. Integrating the squared cosine gives
\[
\widehat G_f(0)=\frac{2\gamma_f}{\theta}\bigl(1+\sinc(\theta)\bigr).
\]
On $[0,\theta]$ the kernel $\mathcal G_f$ is nonincreasing. In fact, differentiating the cosine integral gives
\[
\mathcal G_f'(t)=-4\pi\int_0^{1/2}u f(u)\sin(2\pi tu)\dd u\le0,
\]
because $0\le 2\pi tu\le\pi$ on the range of integration. The product-to-sum identity expresses each cosine contribution at $\theta$ as $\alpha_{\mathrm{cos},j}[\sinc(\theta-j)+\sinc(\theta+j)]/2$. Consequently
\[
\mathcal G_f(\theta)=\sinc(\theta)\left(1+\sum_j
                          \frac{(-1)^j \alpha_{\mathrm{cos},j}\theta^2}{\theta^2-j^2}\right).
\]
The rational comparisons give $\mathcal G_f(\theta)>0.256$ for $f_{\mathrm D}$ and $\mathcal G_f(\theta)>0.226$ for $f_{\mathrm{sc}}$, as well as the asserted upper bounds for $\widehat G_f(0)$. By evenness and monotonicity, the positive bounds at $\theta$ apply throughout $[-\theta,\theta]$. Their squares exceed $0.06$ and $0.05$, respectively.

It remains to prove the pointwise majorization. On the mesh $u=0,1/1000,\dots,1/2$, use the terms through degree $44$ for $\cos(p_\pi t)$ and $\int_0^1\cos(p_\pi tv)\dd v$ to approximate $\cos(\pi t)$ and $\sinc(t)$, respectively. For $|t|\le1$, each approximation has error less than $2\cdot10^{-15}$. Indeed, replacing $\pi$ by $p_\pi$ changes either expression by less than $10^{-15}$ by the mean-value theorem, and the Taylor remainder is bounded by $4^{46}/46!<10^{-29}$. Here one may take the Taylor polynomial through order $45$, whose highest odd coefficient is zero. The same error bound applies to the sinc evaluations at $\theta$ in the preceding comparisons.

To evaluate the higher cosines in $f$, use the recurrence $c_j=2c_1c_{j-1}-c_{j-2}$ for $c_j=\cos(2\pi ju)$, starting with $c_0=1$ and the approximation to $c_1$ just described. The errors $E_j$ satisfy $E_0=0$, $E_1\le2\cdot10^{-15}$, and
\[
E_j\le (2+4\cdot10^{-15})E_{j-1}+E_{j-2}+4\cdot10^{-15}.
\]
Indeed, the approximate $c_1$ has modulus at most $1+2\cdot10^{-15}$, and the error in $c_1$ multiplies a true cosine of modulus at most one. The comparison recurrence gives $E_j<10^{-9}$ for $j\le10$. Hence the error in $f$ is less than $10^{-9}/2$. For $G_f$, the true sum of sinc functions has modulus at most $2$, and its approximation differs by less than $4\cdot10^{-15}$. Squaring and multiplying by $\gamma_f$ gives an error less than $10^{-12}$. The resulting error in the difference $G_f-f$ is less than $10^{-9}$, while its rational approximations exceed $0.0005$ for $f_{\mathrm D}$ and $0.051$ for $f_{\mathrm{sc}}$ at every mesh point.

On the whole interval $[0,1/2]$ one has $|\sinc^{(\ell)}(t)|\le\pi^\ell$ by differentiating the cosine integral for $\sinc$. The product rule then gives $|G_f''|\le16\gamma_f\pi^2\theta^2$. The coefficient bound $\sum_j j^2|\alpha_{\mathrm{cos},j}|<8$ gives $|(G_f-f)''|<500$ when $f$ is given by its smooth formula on this interval. If a twice differentiable function has second derivative bounded in absolute value by $M_2$ on $[u_0,u_1]$, its difference from the linear interpolant is bounded in absolute value by $M_2(u-u_0)(u_1-u)/2$. This follows by comparing second derivatives and using that both the difference and the comparison parabola vanish at the endpoints. The interpolation error on each mesh interval is therefore at most $500/(8\cdot10^6)$, which together with the mesh bounds proves $G_f\ge f$ on $[0,1/2]$. Evenness gives the inequality on the other half of the support, and outside it $G_f\ge0=f$.

For (ii), set
\[
A_f\coloneqq 1+\tfrac12\sum_j \alpha_{\mathrm{cos},j}^2,
\qquad
Z_f\coloneqq\sum_j\frac{(-1)^j \alpha_{\mathrm{cos},j}-\alpha_{\mathrm{cos},j}^2/4}{j^2},
\qquad r_b\coloneqq1-1/b\quad(b\ge1).
\]
The energy identity is
\begin{equation}\label{eq:baseline-energy-identity}
\begin{aligned}
C_b(f)={}&\frac{A_f}{b}+b\left(\frac13+\frac{Z_f}{\pi^2}\right)\\
 &-2b\iint_{\substack{x,y\ge0\\x+y\le r_b}}
       (r_b-x-y) f(1/2-x)f(1/2-y)\dd x\dd y.
\end{aligned}
\end{equation}
To derive this identity, first use cosine orthogonality to obtain $\int f^2=A_f$. The even function $J_f(v)\coloneqq\int_{\R}|v-w|f(w)\dd w$ satisfies $J_f''=2f$ on the interior of the support and $J_f(1/2)=1/2$ by unit mass and evenness. Integrating the second derivative and using these conditions yields
\[
J_f(v)=v^2+\frac14+\sum_j\frac{\alpha_{\mathrm{cos},j}\bigl((-1)^j-\cos(2\pi jv)\bigr)}
                                      {2\pi^2 j^2}
\qquad (|v|\le1/2).
\]
To integrate $J_f f$, use cosine orthogonality again and the identity
\[
\int_{-1/2}^{1/2}v^2\cos(2\pi jv)\dd v=\frac{(-1)^j}{2\pi^2j^2},
\]
which follows by two integrations by parts. The constant contribution is $1/3$. The two linear terms in $\alpha_{\mathrm{cos},j}$ each contribute $(-1)^j \alpha_{\mathrm{cos},j}/(2\pi^2j^2)$, and the quadratic term contributes $-\alpha_{\mathrm{cos},j}^2/(4\pi^2j^2)$. Thus $\int J_f f=1/3+Z_f/\pi^2$. To replace $b|v-w|$ by $\min(b|v-w|,1)$, subtract $(b|v-w|-1)_+$. In the corner $v-w\ge1/b$, the substitution $v=1/2-x$, $w=-1/2+y$ gives $x,y\ge0$, $x+y\le r_b$ and weight $b(r_b-x-y)$. Evenness gives the displayed integrand, and interchanging $v,w$ gives an equal contribution from the other corner. This proves \eqref{eq:baseline-energy-identity}.

To enclose the integral in \eqref{eq:baseline-energy-identity}, approximate $f(1/2-x)$ by
\[
P_f(x)\coloneqq 1+\sum_j(-1)^j \alpha_{\mathrm{cos},j}\sum_{\ell=0}^{48}
                     \frac{(-1)^\ell(2p_\pi j x)^{2\ell}}{(2\ell)!}.
\]
For either bandwidth in \eqref{eq:baseline-energy-intervals}, $0\le x\le r_b\le1/3$, and $j\le10$. Hence $2p_\pi j x<21$ and the change in that argument upon replacing $p_\pi$ by $\pi$ is less than $7\cdot10^{-15}$. The Taylor remainder through order $97$ is bounded by $21^{98}/98!<10^{-15}$. Since $\sum_j|\alpha_{\mathrm{cos},j}|<1/2$, the error of each factor is less than $10^{-14}$, and both the true and the approximate factors have modulus less than $2$. The error in their product is less than $4\cdot10^{-14}$. The triangular weight, including $2b$, integrates to $br_b^3/3\le1$. Replacing $\pi^{-2}$ by $p_\pi^{-2}$ in the second term of \eqref{eq:baseline-energy-identity} introduces an error less than $10^{-14}$, by $|Z_f|<2$, $b\le3/2$, and $|(t^{-2})'|\le2/27$ for $t\ge3$. The total error is less than $10^{-12}$.

The polynomial integral is rational. For nonnegative integers $i,j$, its monomial moments are
\[
\iint_{\substack{x,y\ge0\\x+y\le r_b}}x^iy^j(r_b-x-y)\dd x\dd y
    =\frac{i!j!r_b^{i+j+3}}{(i+j+3)!}.
\]
Indeed, integration in $y$ gives $x^i(r_b-x)^{j+2}/((j+1)(j+2))$,
and repeated integration by parts in $x$ gives the stated moment.

We record the rational comparisons used in the proof. For the enclosure of
$\pi$, put $A_m(v)=\sum_{k=0}^{m-1}(-1)^k/((2k+1)v^{2k+1})$ and
$U_m(v)=A_m(v)+1/((2m+1)v^{2m+1})$ for even $m$. Direct substitution gives
\[
p_\pi<16A_{24}(5)-4U_{24}(239)
 <16U_{24}(5)-4A_{24}(239)<p_\pi+10^{-15}.
\]
The factorial bounds used above are $4^{46}/46!<10^{-29}$ and
$21^{98}/98!<10^{-15}$. For the other comparisons let
\begin{equation}\label{eq:baseline-certificate-taylor}
 P_0(t)=\sum_{k=0}^{22}\frac{(-1)^k(p_\pi t)^{2k}}{(2k)!},
 \qquad P_1(t)=\sum_{k=0}^{22}\frac{(-1)^k(p_\pi t)^{2k}}{(2k+1)!}.
\end{equation}
For each row put $J_f^* = 1+\sum_j(-1)^j \alpha_{\mathrm{cos},j}\theta^2/(\theta^2-j^2)$.
For $u=i/1000$ with $0\le i\le500$, define $c_0^*=1$, $c_1^*=P_0(2u)$ and
$c_j^*=2c_1^*c_{j-1}^*-c_{j-2}^*$ for $2\le j\le10$. Set
\[
\Delta_f^*(u)=\gamma_f\bigl[P_1(\theta(u-1/2))+P_1(\theta(u+1/2))\bigr]^2
                     -1-\sum_j \alpha_{\mathrm{cos},j} c_j^*.
\]
With $e_*=2\cdot10^{-15}$, the following table lists strict upper or lower
bounds on rational expressions. Both rows have $J_f^*>0$.
\begingroup
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|ccccc}
 f & \sum |\alpha_{\mathrm{cos},j}| < &\sum j^2|\alpha_{\mathrm{cos},j}| <
 & \dfrac{2\gamma_f}{\theta}(1+P_1(\theta)+e_*) <
 & (P_1(\theta)-e_*)J_f^* > & \min_{0\le i\le500}\Delta_f^*(i/1000)>\\ \hline
 f_{\mathrm D} &1/2&8&1.672&.256&.0005\\
 f_{\mathrm{sc}} &1/2&8&1.790&.226&.051
\end{array}
\]
\endgroup
For the error comparison, iteration from $E_0^*=0$, $E_1^*=e_*$ by
$E_j^*=(2+2e_*)E_{j-1}^*+E_{j-2}^*+2e_*$ gives
$\max_{0\le j\le10}E_j^*<10^{-9}$.

For the energy comparison, define the following expressions at a positive rational argument $z_\pi$:
\begin{align*}
 d_k(z_\pi)&=\1_{k=0}+\sum_j(-1)^{j+k}\alpha_{\mathrm{cos},j}(2z_\pi j)^{2k},\\
 \mathcal C_b(f;z_\pi)&=\frac{A_f}{b}+b\left(\frac13+\frac{Z_f}{z_\pi^2}\right)
   -2b\sum_{k,l=0}^{48}d_k(z_\pi)d_l(z_\pi)\frac{r_b^{2k+2l+3}}{(2k+2l+3)!}.
\end{align*}
Here $d_k(p_\pi)=(2k)![x^{2k}]P_f(x)$, so the moment calculation and
remainder bounds above give $|C_b(f)-\mathcal C_b(f;p_\pi)|<10^{-12}$.
The comparisons can be checked using the factorial recurrence $n!=n(n-1)!$.
The coefficient sums give $|Z_f|<2$ in both rows. For each line of
\eqref{eq:baseline-energy-intervals}, denote its endpoints and lower ratio
bound by $C^-,C^+,q_*$, respectively. Substitution in the finite sum yields
\[
 C^-<\mathcal C_b(f;p_\pi)-10^{-12}<\mathcal C_b(f;p_\pi)+10^{-12}<C^+.
\]
The margins in order down that table are $8.40666\cdot10^{-9}$,
$4.61393\cdot10^{-9}$, $6.10606\cdot10^{-9}$ and $7.09808\cdot10^{-9}$.
Here the margin is $A-B_0 b-C^+-D_0q_*$ for the numerator constant $A$,
slope $B_0$ and denominator $D_0$ of the corresponding ratio. Each margin
is positive, as required.
\end{proof}
\section{Five-site inequalities and a Fourier majorant}\label{app:five-cert}

We derive bounds for a clipped Gram trace from inequalities on consecutive
sites. A Fourier majorant controls the spectrum on separated sets, and a
lower bound for the kernel at short distances controls the pairs removed to
obtain a separated set. We also evaluate the energy of the same density at
bandwidth $3/2$.

Throughout this section, put
\begin{equation}\label{eq:fivecert-density}
 \begin{gathered}
 J=[-1/2,1/2],\qquad
 f(u)=\Bigl(1+\sum_{j=1}^4\beta_{\mathrm{cos},j}\cos(2\pi ju)\Bigr)\1_J(u),\\
 (\beta_{\mathrm{cos},j})_{j=1}^4=(.220,-.035,.015,-.008).
 \end{gathered}
\end{equation}
All terminating decimals used as inputs are exact. The density is even and
bounded. It is nonnegative because $\sum_{j=1}^4|\beta_{\mathrm{cos},j}|=.278<1$, and it has
integral one because each cosine has integral zero on $J$. Write
$\mathcal G_f(y)=\widehat f(y)=\int_J f(u)\e^{-2\pi\ii uy}\dd u$. For a finite set
$Y=\{y_i\}$ of distinct real sites with positive labels $m_i$, let
\[
 G_{ij}=\sqrt{m_im_j}\,\mathcal G_f(y_i-y_j),\qquad
 \phi_c(t)=t^2-(t-c)_+^2\quad(t\ge0),\qquad t_+=\max(t,0).
\]
The matrix $G$ is positive semidefinite, since for any vector $z$,
\[
 z^*Gz=\int_J f(u)\Bigl|\sum_i z_i\sqrt{m_i}\,\e^{2\pi\ii uy_i}\Bigr|^2\dd u.
\]
We use spectral functional calculus for $\phi_c(G)$. The trace and diameter
of the empty set are taken to be zero.

\subsection{A three-site bound and the majorant}

We first prove a trace estimate by summing an inequality over consecutive
triples. The same majorant and short-distance estimate will apply to the
longer windows below.

\begin{lemma}\label{lem:support-62}
Let $Y$ be a finite set of distinct real sites. Draw its labels and the
parameters $c$, $x_m$, and $q$ from one row of the following table. The
last column gives the gap cutoff $U$ used in the proof.
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\hline
Row & Labels & $c$ & $x_1$ & $x_2$ & $q$ & $U$ \\
\hline
$\mathrm{sc}$ & $\{1\}$ & $2$ & $.00385$ & --- & $.00188$ & $4.100$ \\
$\mathrm D$ & $\{1,2\}$ & $3.35$ & $.00413$ & $.00459$ & $.00207$ & $4.435$ \\
\hline
\end{tabular}
\end{center}
For $x_* = \max_m x_m$, one has
\begin{equation}\label{eq:fivecert-three-trace}
 \tr\phi_c(G)\ge \sum_i(m_i^2+x_{m_i})-q\operatorname{diam}Y-2x_*.
\end{equation}
\end{lemma}

\begin{proof}
Put $\theta=.85$ and $t_0=.07$. Given a triple of labels $(m,n,p)$ in
the selected row, we first establish that for all $v_1,e\ge\theta$,
\begin{equation}\label{eq:p62-1}
 \mathcal G_{\mathrm{gap}}(v_1,e)\coloneqq \frac q2(v_1+e)+mnK(v_1)^2+npK(e)^2
       +2mpK(v_1+e)^2-\frac{x_m+x_n+x_p}{3}\ge0.
\end{equation}
If either gap exceeds $U$, the gap term alone is sufficient, since
$qU/2>\max_m x_m$ in both rows. It remains to consider $[\theta,U]^2$.

The Fourier transform of $\1_J$ is $\sinc(y)$, where
$\sinc(v)=\sin(\pi v)/(\pi v)$ for $v\ne0$ and $\sinc(0)=1$. Expanding
the cosines in \eqref{eq:fivecert-density} gives the formula
\begin{equation}\label{eq:fivecert-kernel}
 \mathcal G_f(y)=\sinc(y)+\sum_{j=1}^4\frac{\beta_{\mathrm{cos},j}}{2}
              \bigl[\sinc(y-j)+\sinc(y+j)\bigr].
\end{equation}
For the grid of mesh $10^{-3}$, let $\ell_{\mathrm{grid},i}$ be the integer
lower bound for $10^{12}\mathcal G_f(i/1000)^2$ defined in
\eqref{eq:fivecert-grid-floor}. Put $q_{\mathrm{grid}}=10^5q$ and
$X_m=10^5x_m$. At $v_1=i/1000$ and $e=j/1000$, the integer
\[
 3\bigl(5000q_{\mathrm{grid}}(i+j)+mn\ell_{\mathrm{grid},i}
       +np\ell_{\mathrm{grid},j}+2mp\ell_{\mathrm{grid},i+j}\bigr)
       -10^7(X_m+X_n+X_p)
\]
is a lower bound for $3\cdot10^{12}\mathcal G_{\mathrm{gap}}(v_1,e)$. The minimum ranges
from $850$ to $1000U$ in each of the two mesh indices, and over all triples
of labels, using table indices through $8870$. The bounds in the numerical
comparison below are $407189568$ for the simple count and $452693265$ for
the distinct count. The kernel weights sum to at most $16$, and
$i+j\le8870$, $q_{\mathrm{grid}}\le207$, and $X_m\le459$, so the absolute values of the
intermediate integers are all below $10^{14}$.

Differentiation under the Fourier integral gives $|\mathcal G_f^{(r)}|\le\pi^r$ for
$r=0,1,2$, by integrating $(2\pi|u|)^rf(u)$. In particular,
$|(\mathcal G_f^2)''|\le4\pi^2<40$. For a twice differentiable function $g$ on an
interval $[a,a+s]$, subtract its linear interpolant and compare the
result with the barriers $\pm\sup|g''|(t-a)(a+s-t)/2$. The resulting
error is at most $s^2\sup|g''|/8$. Bilinear interpolation on a square
is the composition of the two coordinatewise linear interpolations.
Each is a contraction in the supremum norm, so the two errors add.
For $\mathcal R$ and $s=10^{-3}$, this gives
\[
 |\mathcal R-\mathcal R_{\mathrm{interp}}|
 \le \frac{40s^2}{8}(mn+np+4mp)
 \le \begin{cases}.00003 & (\mathrm{sc}),\\ .00012 & (\mathrm D).\end{cases}
\]
The interpolant is a convex combination of the four vertex values. On
multiplication by $3\cdot10^{12}$, the two error bounds are $90000000$
and $360000000$, both strictly below the respective grid minima. This
proves \eqref{eq:p62-1} on the closed square, including the separation and
cutoff boundaries.

The Fourier majorant is the integrable function
\begin{equation}\label{eq:fivecert-majorant}
 F_\star(u)=A_\star\bigl[\sinc(\theta(u-1/2))+\sinc(\theta(u+1/2))\bigr]^2,
 \qquad A_\star=.58.
\end{equation}
The rational comparison below gives $F_\star-f>.001$ at $u=i/1000$ for
$0\le i\le500$. The identity $\sinc(v)=\int_0^1\cos(\pi tv)\dd t$
gives $|\sinc^{(r)}|\le\pi^r$ for $r=0,1,2$. Differentiating the square
and using the trigonometric expression for $f$ on $[0,1/2]$ gives
\[
 \bigl|(F_\star-f)''\bigr|
 \le16A_\star\pi^2\theta^2+4\pi^2\sum_{j=1}^4j^2|\beta_{\mathrm{cos},j}|<100,
\]
where the derivative at $1/2$ is taken from inside $J$. The
one-dimensional interpolation estimate bounds the error by
$100/(8\cdot10^6)<.001$. Thus $F_\star\ge f$ on $[0,1/2]$, and evenness
gives the same inequality on $J$. Outside $J$ it follows from
$F_\star\ge0=f$.

The sum of sincs in \eqref{eq:fivecert-majorant} is $O((1+|u|)^{-1})$.
Direct integration shows that it is the inverse Fourier transform of
\[
 B_\star(y)=\frac{2}{\theta}\cos(\pi y)\1_{[-\theta/2,\theta/2]}(y).
\]
Plancherel applied to the sum and its modulation gives
$\widehat F_\star(y)=A_\star\int_{\R}B_\star(v)B_\star(v-y)\dd v$;
the Fourier integral defining the left-hand side is absolutely convergent.
The two supports intersect in a set of measure zero for $|y|\ge\theta$.
At zero, integration of the cosine squared gives
\begin{equation}\label{eq:fivecert-majorant-ft}
 \widehat F_\star(y)=0\quad(|y|\ge\theta),\qquad
 \widehat F_\star(0)=\frac{2A_\star}{\theta}(1+\sinc\theta)<1.675.
\end{equation}
The numerical comparison in \eqref{eq:fivecert-majorant-ft} is verified
by the rational comparison below.

For short distances we use the cosine representation
\[
 \mathcal G_f(y)=2\int_0^{1/2}f(u)\cos(2\pi uy)\dd u.
\]
The derivative has integrand $-4\pi uf(u)\sin(2\pi uy)$, which is
nonpositive for $0\le y\le\theta$, because $0\le2\pi uy\le\pi$ on this
range. Hence $\mathcal G_f$ is nonincreasing there. The computation gives
$\mathcal G_f(\theta)>0$ and $\mathcal G_f(\theta)^2>.07$. By evenness, we obtain
\begin{equation}\label{eq:fivecert-close}
 \mathcal G_f(y)^2\ge t_0\qquad (|y|<\theta).
\end{equation}

Suppose first that $Y$ is $\theta$-separated, meaning that every two sites
have distance at least $\theta$. Replacing $f$ by $F_\star$ in the Gram
quadratic form gives an upper bound. By \eqref{eq:fivecert-majorant-ft},
the new form is diagonal with entries $m_i\widehat F_\star(0)\le c$:
use $1.675<2$ in row \(\mathrm{sc}\) and $2\cdot1.675=3.35$ in row D. Thus the
spectrum of $G$ lies in $[0,c]$. Since $\mathcal G_f(0)=1$, it follows that
\begin{equation}\label{eq:fivecert-separated-trace}
 \tr\phi_c(G)=\tr G^2=\sum_i m_i^2+\sum_{i<j}2m_im_jK(y_i-y_j)^2.
\end{equation}

Order the sites and sum \eqref{eq:p62-1} over consecutive triples. Each
adjacent gap is charged at most twice with coefficient $q/2$, so the
sum of the gap terms is at most $q\operatorname{diam}Y$. A pair at index
distance one appears at most twice with weight $m_im_j$ each time, and
a pair at index distance two appears at most once with weight $2m_im_j$.
The sum of the kernel terms is therefore bounded by the off-diagonal
sum in \eqref{eq:fivecert-separated-trace}. If there are $N\ge3$ sites,
the triples give $3(N-2)$ site visits. Relative to three visits at every
site, there are six missing visits, each reducing the sum of the rewards
by at most $x_*/3$. If there are at most two sites, the entire reward is
at most $2x_*$. This proves \eqref{eq:fivecert-three-trace} in the separated
case, including the empty set.

For an arbitrary set $Y$, remove pairs of sites at distance less than
$\theta$ until the remaining set is separated. The trace of $\phi_c$ on
$G$ is at least the sum of its traces on the principal blocks given by
the removed pairs and the remainder. To see this, take an orthonormal
basis by joining eigenbases of the blocks. Each diagonal entry of $G$ in
that basis is the corresponding block eigenvalue and is a convex
combination of the full eigenvalues with weights given by the squared
basis overlaps. The function $\phi_c$ is convex because it is quadratic
up to $c$ and linear with matching slope $2c$ thereafter. Scalar Jensen
applies at each diagonal entry, and summation uses the fact that the
weights for each full eigenvalue sum to one.

A pair with labels $m,n$ and gap $y$ has eigenvalues
\begin{equation}\label{eq:fivecert-pair-eigenvalues}
 \frac{m+n\pm\sqrt{(m-n)^2+4mnK(y)^2}}{2}.
\end{equation}
At squared overlap $t_0$, the larger eigenvalues for $(1,1)$, $(1,2)$
(or $(2,1)$), and $(2,2)$ are, respectively, $1+\sqrt{t_0}$,
$(3+\sqrt{1+8t_0})/2$, and $2+2\sqrt{t_0}$. The first is less than $2$
and all three are less than $3.35$. Thus at $t_0$ both eigenvalues are
in the quadratic range of $\phi_c$ for every admissible pair. With the
sum fixed, the sum of the two values of a convex function is nondecreasing
in the spread: each of the closer eigenvalues is a convex combination of
the more widely spaced ones, with complementary weights. By
\eqref{eq:fivecert-close}, the actual spread is at least the spread at
$t_0$. The pair trace is therefore at least
$m^2+n^2+2mnt_0\ge m^2+n^2+x_m+x_n$, since $2mnt_0\ge.14$ and the sum of
the rewards is less than $.01$. This comparison remains valid if an
actual eigenvalue exceeds $c$. Applying the separated estimate to the
remainder, whose diameter is at most $\operatorname{diam}Y$, and adding
the pair contributions proves \eqref{eq:fivecert-three-trace}.

The trigonometric and grid comparisons can all be made with rational
enclosures. Use
\[
p_*=3.1415926535897932384626433832795028841971.
\]
With $A_m$ and $U_m$ as in the proof of Lemma~\ref{lem:support-21},
$ p_*<16A_{36}(5)-4U_{36}(239)$ and
$16U_{36}(5)-4A_{36}(239)<p_*+10^{-40}$. For a rational $y$ in
$\frac1{1000}\mathbb Z$ or $\frac1{4000}\mathbb Z$, evaluate $\sinc(y)$
exactly at integers: it is one at zero and zero at every other integer.
Otherwise write $y=n+u$, with $n$ a nearest integer and $|u|\le1/2$,
and enclose $\sinc(y)$ by approximating it by
\[
 \frac{(-1)^n}{p_*y}\sum_{k=0}^{31}
                   \frac{(-1)^k(p_*u)^{2k+1}}{(2k+1)!}.
\]
The Taylor polynomial through order $64$ has the same terms. The
error in its sine is at most $2^{65}/65!$ before replacing $p_*$ by $\pi$.
The error in the sine from that replacement is at most $10^{-40}/2$.
Since $|y|\ge1/4000$, and both $p_*$ and $\pi$ exceed $3$, the sine and
reciprocal-denominator errors together are less than $10^{-36}$ in the
sinc value. Formula~\eqref{eq:fivecert-kernel} then gives a rational
approximation $\mathcal G_{f,\mathrm{app}}(y)$ to $\mathcal G_f(y)$ with error less than $2\cdot10^{-36}$.
As $|\mathcal G_f(y)|\le1$, the scaled square $10^{12}\mathcal G_f(y)^2$ lies within
$10^{-23}$ of $10^{12}\mathcal G_{f,\mathrm{app}}(y)^2$.

For the grid at denominator $b_0$ (here $1000$, and later $4000$), set
\begin{equation}\label{eq:fivecert-grid-floor}
 \ell_{\mathrm{grid},t}=\begin{cases}
 10^{12} \mathcal G_f(t/b_0)^2,& t/b_0\in\mathbb Z,\\
 \lfloor 10^{12} \mathcal G_{f,\mathrm{app}}(t/b_0)^2-10^{-23}\rfloor,& t/b_0\notin\mathbb Z.
 \end{cases}
\end{equation}
In the first case the value is an integer by \eqref{eq:fivecert-density}
and \eqref{eq:fivecert-kernel}. In the second case the enclosure is
outward, and its width is less than $10^{-18}$. The integer bounds
$-1\le \ell_{\mathrm{grid},t}\le 10^{12}$ follow already from $0\le \mathcal G_f^2\le1$ and the stated
error. The following table gives the minima of the displayed integer
lower bound for $3\cdot10^{12}\mathcal R$, using
\eqref{eq:fivecert-grid-floor}, for $850\le i,j\le1000U$ and all label
triples in the indicated row. The last column is the interpolation loss
on the same scale.
\[
\begin{array}{c|r|r|r|r}
 \text{Count} & q_{\mathrm{grid}} & 1000U & \text{Minimum} & \text{Loss}\\\hline
 \mathrm{sc}&188&4100&407189568&90000000\\
 \mathrm D&207&4435&452693265&360000000
\end{array}
\]
For example, the finite comparison can be performed by taking the minimum
starting at $10^{18}$, successively replacing it by the lesser of its
current value and the displayed expression for each $m,n,p,i,j$. The
cutoff comparisons are $q_{\mathrm{grid}}(1000U)>2000\max_m X_m$ in both rows, with
$X_1=385$ in the first and $(X_1,X_2)=(413,459)$ in the second.

For the Fourier majorant the same calculation as in the proof of
Lemma~\ref{lem:support-21} applies with $\gamma_f=.58$ and the four
coefficients in \eqref{eq:fivecert-density}. The polynomials
\eqref{eq:baseline-certificate-taylor} and the recurrence for $c_j^*$ give
$\min_{0\le i\le500}\Delta_f^*(i/1000)>.00100001$.
The error bound $10^{-9}$ therefore gives $F_\star-f>.001$ on the grid.
The rational enclosure $p_\pi<\pi<p_\pi+10^{-15}$ gives $4\pi^2<40$ and
$16\gamma_f\pi^2\theta^2+4\pi^2\sum_j j^2|\beta_{\mathrm{cos},j}|<100$.
Finally $2\gamma_f(1+P_1(\theta)+e_*)/\theta<1.675$ and
$(P_1(\theta)-e_*)J_f^*>0$, with
$\bigl[(P_1(\theta)-e_*)J_f^*\bigr]^2>.07$, as asserted.
\end{proof}

\subsection{The energy at bandwidth \texorpdfstring{$3/2$}{3/2}}

We evaluate the energy by subtracting the contributions from the two
regions where the function $b|u-v|$ exceeds one.

\begin{lemma}\label{lem:support-63}
For the density in \eqref{eq:fivecert-density}, let
\[
 C_b(f)=\frac1b\int_J f(u)^2\dd u
        +\iint_{J^2}\min(b|u-v|,1)f(u)f(v)\dd u\dd v.
\]
Then $C_b(f)$ is continuous for $b>0$, and
$1.13436775603<C_{3/2}(f)<1.13436775605$.
\end{lemma}

\begin{proof}
Orthogonality gives $\int_J f^2=1+\tfrac12\sum_{j=1}^4 \beta_{\mathrm{cos},j}^2$. To
compute the contribution with the untruncated weight, set
$J_0(u)=\int_J|u-v|f(v)\dd v$. On the interior of $J$ we have
$J_0''=2f$. Evenness gives $J_0'(0)=0$, and the mass and zero first
moment of $f$ give $J_0(1/2)=1/2$. Integrating twice yields
\[
 J_0(u)=u^2+\frac14+\sum_{j=1}^4\frac{\beta_{\mathrm{cos},j}}{2\pi^2j^2}
                      \bigl((-1)^j-\cos(2\pi ju)\bigr).
\]
Integration by parts gives
$\int_J u^2\cos(2\pi ju)\dd u=(-1)^j/(2\pi^2j^2)$. Multiplying the
expression for $J_0$ by $f$ and using orthogonality then gives
\[
 \int_J J_0 f=\frac13+\frac1{\pi^2}\sum_{j=1}^4
                                   \frac{(-1)^j \beta_{\mathrm{cos},j}-\beta_{\mathrm{cos},j}^2/4}{j^2}.
\]

For $b\ge1$, put $r=1-1/b$. The region $|u-v|>1/b$ consists of two
opposite corner triangles of $J^2$, up to boundaries of measure zero.
On one triangle write $u=1/2-s$ and $v=-1/2+t$. There the excess
$b|u-v|-1$ is $b(r-s-t)$, and evenness gives $f(v)=f(1/2-t)$. The other
triangle contributes the same integral by symmetry. Hence
\begin{equation}\label{eq:p63-8}
 C_b(f)=\frac{1+\sum_{j=1}^4\beta_{\mathrm{cos},j}^2/2}{b}+b\int_J J_0 f
  -2b\int_{\substack{s,t\ge0\\s+t\le r}}(r-s-t)
                   f(1/2-s)f(1/2-t)\dd s\dd t.
\end{equation}

At $b=3/2$ we have $r=1/3$. Replace the cosines in the two density
factors, written as $(-1)^j\cos(2\pi js)$ and $(-1)^j\cos(2\pi jt)$,
by their degree-$96$ Taylor polynomials at zero. The coefficient in
degree $97$ vanishes, and the arguments have absolute value less than
$21$. Thus the error for each cosine is bounded by
$21^{98}/98!<4.1\cdot10^{-25}$. Because $\sum_j|\beta_{\mathrm{cos},j}|<1/2$, the error
per density factor is at most $\tfrac12(4.1\cdot10^{-25})$. Each exact
or approximating factor has absolute value less than $2$. The triangle
weight, including the factor $2b$, has mass $br^3/3<1$. Bounding the
product error by changing one factor at a time therefore gives an error
less than $10^{-23}$ in \eqref{eq:p63-8}.

For nonnegative integers $i,j$, the triangle moment of $s^it^j$ with
weight $r-s-t$ is $i!j!r^{i+j+3}/(i+j+3)!$. Indeed, integrating in $t$
first gives $(r-s)^{j+2}/((j+1)(j+2))$, and repeated integration by parts
against $s^i$ gives the stated moment. The unrounded energy enclosure is
obtained from the same moment sum $\mathcal C_b(f;z_\pi)$ as in the proof of
Lemma~\ref{lem:support-21}, now with the four coefficients in
\eqref{eq:fivecert-density} and $z_\pi=p_*$ from the preceding proof. Indeed,
$2\pi\cdot4r<21$, $\sum_j|\beta_{\mathrm{cos},j}|<1/2$, $21^{98}/98!<4.1\cdot10^{-25}$ and
$br^3/3<1$. The product truncation error is less than $8.2\cdot10^{-25}$.
Replacing $\pi$ by $p_*$ in the cosine arguments changes each cosine by
less than $3\cdot10^{-40}$; replacing $\pi^{-2}$ by $p_*^{-2}$ in the
linear-distance term introduces an error less than $10^{-39}$. The entire
error is less than $10^{-23}$. The strict rational comparisons are
\[
 1.13436775603 < \mathcal C_{3/2}(f;p_*)-10^{-23}
 < \mathcal C_{3/2}(f;p_*)+10^{-23} < 1.13436775605.
\]
Finally,
$|\min(b|u-v|,1)-\min(b'|u-v|,1)|\le |b-b'||u-v|$.
Integrating this inequality, and using continuity of the first term in
$C_b(f)$ for $b>0$, proves continuity.
\end{proof}

\subsection{The five-site inequality and its trace consequence}

We next prove a stronger local estimate with coefficients that depend on
the positions of the sites in a window. Summing this estimate yields a
larger reward per site in the trace bound.

\begin{lemma}\label{lem:support-220}
Let $d_i\ge.85$ for $0\le i<4$, and put $D_{ij}=\sum_{i\le k<j}d_k$
for $0\le i<j\le4$. For any labels $m_0,\ldots,m_4\in\{1,2\}$,
\begin{equation}\label{eq:fivecert-five}
 \sum_i\gamma_i d_i+\sum_{i<j}w_{ij}m_im_jK(D_{ij})^2\ge .009265,
\end{equation}
where $\gamma=(.001,.00126,.00126,.001)$. For $k=1,2,3,4$, the vectors
of weights $w_{i,i+k}$ in increasing order of $i$ are, respectively,
\[
 (.366,.634,.634,.366),\qquad (.486,1.028,.486),\qquad (1,1),\qquad (2).
\]
\end{lemma}

\begin{proof}
The weights are nonnegative and $m_im_j\ge1$, so it suffices to take
all labels equal to one. If any gap exceeds $8$, the gap charge alone
is at least
\[
 .85\sum_i\gamma_i+(8-.85)\min_i\gamma_i=.010992>.009265.
\]
It remains to consider the cube $[.85,8]^4$.

Use mesh denominator $b_0=4000$ and scale $V=10^{12}$. The integers $\ell_{\mathrm{grid},t}$
from \eqref{eq:fivecert-grid-floor} are lower bounds for $VK(t/b_0)^2$.
The bound $|(\mathcal G_f^2)''|<40$ and the interpolation estimate in the proof of
Lemma~\ref{lem:support-62} give an error of at most
$E=5V/b_0^2=312500$ for $VK^2$ on one mesh interval.

For a box with lower and upper integer corners $l,h$ in mesh units, the
argument $b_0D_{ij}$ lies between $\sum_{i\le k<j}l_k$ and
$\sum_{i\le k<j}h_k$. Linear interpolation on this range bounds
$VK(D_{ij})^2$ below by the least grid floor on the range minus $E$.
The minimum on an inclusive integer interval is obtained from two
possibly overlapping power-of-two blocks whose union is the interval.
Combining these bounds with the gap charge at $l$ gives the first
lower bound for the box.

If this bound does not give positivity, bisect a longest side, provided
it has more than one mesh step. On a box with at most one mesh step in
each coordinate, use the multilinear interpolant instead. Its value is
at least the least vertex lower bound. The interpolation error is the
sum of the coordinatewise errors, because each linear interpolation
contracts the supremum norm. For a pair term only the $j-i$ coordinates
in $D_{ij}$ contribute, each with coefficient one in its argument.
Thus the error in the scaled pair term is at most $(j-i)E$ times its
scaled weight. The linear gap terms incur no error. Both children in
each bisection are closed and their union is the parent, so the accepted
leaves cover the original cube.

The calculation uses the scale $1000V$ for the difference between the
two sides of \eqref{eq:fivecert-five}. On this scale the pair weights are
the integers $1000w_{ij}$, and the gap charges per mesh step and the
reward are also integers. All comparisons after taking the grid floors
are integer or rational comparisons. The subdivision visits $4420251$
boxes, with $2210126$ accepted leaves. The least lower bound on a leaf
is $2846$ on the specified scale, which proves \eqref{eq:fivecert-five}.
For completeness the subdivision can be specified by finite integer
recurrences. Compute $\ell_{\mathrm{grid},t}$ from \eqref{eq:fivecert-grid-floor} with
$b_0=4000$ for $0\le t\le128000$. Define
\begin{align*}
 M_0(t)&=\ell_{\mathrm{grid},t},& M_{k+1}(t)&=\min\{M_k(t),M_k(t+2^k)\},\\
 M_{\mathrm{grid}}(l,h)&=\min\{M_k(l),M_k(h+1-2^k)\},
   & k&=\lfloor\log_2(h-l+1)\rfloor\quad\text{in }M_{\mathrm{grid}}(l,h).
\end{align*}
The indices of $M_k$ are those for which the entire block lies in the
grid. Thus $M_{\mathrm{grid}}(l,h)$ is the minimum on the inclusive range $[l,h]$.
Let $W_{ij}=1000w_{ij}$, $C_i=1000V\gamma_i/4000$ and
$X=1000V\cdot.009265$, with $V=10^{12}$.
For a vector $v$ write $v_{ij}=\sum_{i\le k<j}v_k$. The two integer box
bounds are
\begin{align*}
 A(l,h)&=\sum_i C_i l_i-X+\sum_{i<j} W_{ij}\bigl(M_{\mathrm{grid}}(l_{ij},h_{ij})-E\bigr),\\
 A_1(l,h)&=\min_{v\in\prod_i\{l_i,h_i\}}
       \left\{\sum_i C_i v_i-X+\sum_{i<j}W_{ij}\ell_{\mathrm{grid},v_{ij}}\right\}
       -E\sum_{i<j}(j-i)W_{ij}.
\end{align*}
The initial corners are $(3400,3400,3400,3400)$ and
$(32000,32000,32000,32000)$. On any box define its triple (number of
boxes, number of leaves, least leaf bound) by $(1,1,A)$ if $A>0$ and by
$(1,1,A_1)$ if $A\le0$ and every side has width at most one. In the remaining
case split at the integer part of the midpoint of the longest side, using
the smallest coordinate index in a tie. For the two triples
$(n_-,r_-,m_-)$ and $(n_+,r_+,m_+)$ the parent triple is
$(1+n_-+n_+,r_-+r_+,\min(m_-,m_+))$. These comparisons give the triple
$(4420251,2210126,2846)$ at the initial corners, with the first entry twice
the second minus one. In particular each leaf bound is positive.
\end{proof}

The next lemma passes from a local window inequality to the trace on an
arbitrary finite set. The two hypotheses differ only in how they distribute
the charges among the positions of a window.

\begin{lemma}\label{lem:support-221}
In row \(\mathrm{sc}\) take the labels $\{1\}$ and $c=2$, and in row D take the labels
$\{1,2\}$ and $c=3.35$. Fix one row. Suppose one of the following
inequalities holds for every ordered $r$-site window
$y_0<\cdots<y_{r-1}$ with the chosen labels and gaps $d_i\ge.85$, where
$D_{ij}=y_j-y_i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item With $q=.003$, assume
\[
 \frac{q}{r-1}\sum_i d_i+\sum_{i<j}\frac{2m_im_j}{r-j+i}\mathcal G_f(D_{ij})^2
 \ge \frac1r\sum_i x_{m_i},
\]
where $(r,x_1)=(6,.006450)$ in row \(\mathrm{sc}\) and
$(r,x_1,x_2)=(5,.006390,.006850)$ in row D.
\item With $r=5$ and $x_m=x=.009265$ for every allowed label, assume
\eqref{eq:fivecert-five}, with the gap and pair weights of
Lemma~\ref{lem:support-220}, and put $q=\sum_i\gamma_i$.
\end{enumerate}
Then every finite set $Y$ of distinct real sites with the chosen labels
satisfies
\begin{equation}\label{eq:fivecert-window-trace}
 \tr\phi_c(G)\ge \sum_i(m_i^2+x_{m_i})-q\operatorname{diam}Y
                                     -(r-1)\max_m x_m.
\end{equation}
The trace and diameter are zero for the empty set.
\end{lemma}

\begin{proof}
Write $x_* = \max_m x_m$ and first suppose $Y$ is $\theta$-separated,
where $\theta=.85$. The majorant \eqref{eq:fivecert-majorant} is for the
same density. Comparing the two Fourier-integral quadratic forms and
using \eqref{eq:fivecert-majorant-ft} gives
\[
 0\preceq G\preceq\operatorname{diag}\bigl(m_i\widehat F_\star(0)\bigr)
            \preceq cI,
\]
since $1.675<2$ and $2(1.675)=3.35$. Therefore
$\tr\phi_c(G)=\tr G^2$ as in \eqref{eq:fivecert-separated-trace}.

Sum the window inequality over the consecutive $r$-site windows of the
ordered set. In case (i), an adjacent gap occurs at most $r-1$ times,
and a pair at index distance $k<r$ occurs at most $r-k$ times with
coefficient $2m_im_j/(r-k)$. The gap terms therefore contribute at most
$q\operatorname{diam}Y$, and the pair terms contribute at most the
off-diagonal sum in \eqref{eq:fivecert-separated-trace}. In case (ii),
an adjacent gap occurs at most once in each window position, so its
total charge is at most $\sum_i\gamma_i=q$ times its length. A pair at
index distance $k$ occurs at most once for each starting position in
that lag, and the coefficients in each lag sum to two. This gives the
same bound for the pair terms.

Both window inequalities have reward $r^{-1}\sum_i x_{m_i}$, which
in case (ii) equals $x$. For $N\ge r$ sites, the $N-r+1$ windows have
$r(N-r+1)$ visits in total. Since each site can occur at most $r$ times,
the number of missing visits is $rN-r(N-r+1)=r(r-1)$. The missed reward
is at most $(r-1)x_*$. For $N<r$, this bound covers the entire reward.
Adding the diagonal terms of $\tr G^2$ proves
\eqref{eq:fivecert-window-trace} for the separated set.

For arbitrary $Y$, remove disjoint pairs at distances less than $\theta$
until the remainder is separated. The Jensen argument in the proof of
Lemma~\ref{lem:support-62} bounds the full trace from below by the sum of
the traces on these principal blocks. For each removed pair, the squared
overlap is at least $t_0=.07$ by \eqref{eq:fivecert-close}. At overlap
squared $t_0$, the larger eigenvalue in \eqref{eq:fivecert-pair-eigenvalues}
is $1+\sqrt{t_0}<2$ for $(1,1)$, $(3+\sqrt{1+8t_0})/2<3.35$ for
$(1,2)$ and $(2,1)$, and $2+2\sqrt{t_0}<3.35$ for $(2,2)$. Thus both
eigenvalues at $t_0$ lie in the quadratic range for every allowed pair.
By convexity at fixed eigenvalue sum, the actual pair trace is at least
$m^2+n^2+2mnt_0$, even if an actual eigenvalue exceeds $c$. The increments
$2mnt_0$ are $.14$, $.28$, and $.56$, respectively, and each exceeds the
pair reward, which is at most $2x_*\le .01853$. Adding the pair bounds to
the estimate for the separated remainder, whose diameter is at most
$\operatorname{diam}Y$, proves \eqref{eq:fivecert-window-trace}.
\end{proof}

\begin{lemma}\label{lem:support-236}
For any finite set $Y$ of distinct real sites, allow either $c=2$ and
$m_i=1$ for all $i$, or $c=3.35$ and $m_i\in\{1,2\}$ for all $i$. Then
\[
 \tr\bigl(G^2-(G-cI)_+^2\bigr)
 \ge \sum_i(m_i^2+.009265)-.004520\operatorname{diam}Y-.037060,
\]
where the positive part is taken spectrally and the trace and diameter
are zero for the empty set.
\end{lemma}

\begin{proof}
The Gram integral with the nonnegative, unit-mass density
\eqref{eq:fivecert-density} gives $G\succeq0$. This does not require
pointwise positivity of $\mathcal G_f$; indeed $\mathcal G_f(2)=-.0175$ by orthogonality.
Lemma~\ref{lem:support-220} verifies case (ii) of
Lemma~\ref{lem:support-221} for either label set. The charge sum is
$q=.004520$, and the endpoint loss is $4(.009265)=.037060$. Substituting
in \eqref{eq:fivecert-window-trace} gives the asserted inequality,
including the empty-set convention.
\end{proof}
\section{Bounds for the spherical discrepancy}\label{app:extended-sum}

We estimate the long Weyl contribution for pairs of primes in the full spherical trace. The product of the two residue-class means is evaluated by a Mellin contour shift. The discrepancy estimates instead use Fourier analysis in the prime variables and cancellation in the modulus sums.

\subsection{Individual entries and the product of the means}

We first establish a bound for individual entries, without restricting the ratio of the two prime indices.

\begin{lemma}\label{lem:support-88}
Fix an integer $l\ge1$ and a compact set of regular imaginary centers. In the full level-one spherical $\GL(3)$ packets of Lemma~\ref{lem:support-25}, including the Eisenstein components, the identity-normalized second moment of the standard unitary Hecke coefficient $\lambda_F(lp)=A_F(1,lp)$ is $1+o(1)$ uniformly for primes $p\le T^{4.54}$ and centers in that set. The packets have width $T^{1-\eta}$ with a sufficiently small fixed $\eta>0$ and sufficiently many root zeros for this polynomial range and the required power saving.

In particular, for fixed positive integers $l_1,l_2$, the full packet entry at $(l_1p,1),(l_2q,1)$ is $O(1)$ uniformly for primes $p,q\le T^{4.54}$, whether or not $p$ and $q$ are comparable.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:support-54} with $m=n=lp$ and index vectors $(m,1),(n,1)$. Both short terms are negligible to any prescribed power of $T^{-1}$. The retained long terms have $D_i\le U_*$, where $U_*\ll lpT^{-2+C_s\eta}<p$ for the fixed constant $C_s$ of Lemma~\ref{lem:support-54}. If the rectangle is empty, there is no long contribution. Otherwise Lemma~\ref{lem:support-24} bounds the arithmetic factor after division by $D_1D_2$ by $T^{O(\varepsilon)}w(D_1)w(D_2)$, where $w(D)=(D^\square)^{1/4}/\sqrt D$ and $D^\square$ is the product of the full prime powers of exponent at least two in $D$.

The signed long kernels satisfy Lemma~\ref{lem:support-22} by
Lemma~\ref{lem:support-54}. Their arguments $y_1=mD_2/D_1^2$ and
$y_2=nD_1/D_2^2$ are positive and polynomially bounded, the spectral
supports are fixed and regular, and $R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}=D_2/D_1$.
Choose a small $0<\delta_{\mathrm{align}}<1/4$ and take
$\eta<\delta_{\mathrm{align}}/20$. In the region
$|R_{\mathrm{Bes}}-1|\le T^{-1+\delta_{\mathrm{align}}}$, the normalized
kernel bound $T^{-2+\delta_{\mathrm{align}}}$ and the weight sum of
Lemma~\ref{lem:support-14} give, after summing dyadic boxes,
\[
 O\bigl(T^{-2+\delta_{\mathrm{align}}+O(\varepsilon)}
   (1+U_*T^{-1+\delta_{\mathrm{align}}})\bigr).
\]
At dyadic distance $s$ between $T^{-1+\delta_{\mathrm{align}}}$ and $1/2$,
the additional kernel gain is $(Ts)^{-1}$ and Lemma~\ref{lem:support-14}
bounds the weight sum by $O(T^{O(\varepsilon)}(1+sU_*))$. At larger
distances the gain is $O(T^{-1})$ and the unrestricted weight sum is
$O(T^{O(\varepsilon)}U_*)$. The logarithms from the dyadic sums are
absorbed in $T^{O(\varepsilon)}$. Since $U_*/T\ll T^{1.54+C_s\eta}$,
the term involving $U_*$ in the first display has exponent
$-.46+2\delta_{\mathrm{align}}+C_s\eta+O(\varepsilon)$. The other regions
give $o(1)$ as well on taking $\delta_{\mathrm{align}},\eta,\varepsilon$
sufficiently small.

The identity contribution is one by normalization. The full measure is nonnegative by Lemma~\ref{lem:support-25}, so Cauchy--Schwarz bounds the cross entry by the geometric mean of the two diagonal moments.
\end{proof}

The product of the two means has a logarithmic term only when the two fixed twists coincide.

\begin{lemma}\label{lem:support-89}
Fix positive integers $l_1,l_2$ and $0<\varepsilon_{\mathrm{tr}}<1/10$. Use the full level-one spherical $\GL(3)$ Gaussian packets of Lemmas~\ref{lem:support-25} and~\ref{lem:support-54}, normalized by the identity coefficient, with centers in a fixed compact regular imaginary set and with a fixed regular enlargement. Take a sufficiently small fixed width loss and enough fixed root zeros for lengths up to $T^{4.54}$.

Let $H$ be real and smooth with compact support in the interior of a positive-length closed interval $I\subset[-1,1]$. Assume $|\sigma v-\Im\omega_j|\gg1$ for every $v\in I$, $\sigma=\pm1$, $j=1,2,3$, and every scaled spectral point $\omega$ in the enlargement. Put $L=3\log T$ and $H_\theta(v)=H(v)H(v+\theta/(TL))$. For $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{4.54}$, test the entry at $(l_1p,1),(l_2q,1)$ by
\[
 \frac{\log p\log q}{\sqrt{pq}}\mathcal A(p/X,q/X)
 \int H_\theta(v)(p/q)^{-\ii\sigma Tv}\dd v,
\]
where $p,q$ are primes and $\mathcal A$ is smooth and compactly supported on a fixed positive box, with fixed-order seminorms bounded by powers of $1+|\theta|$.

On the retained long rectangle of Lemma~\ref{lem:support-54}, with $1\le D_1,D_2\le U_*$ and $X/T^2\ll U_*\ll XT^{-2+C_s\eta}$, replace each prime measure on a unit class by its mean $X\dd x/\varphi(D_1)$ or $X\dd y/\varphi(D_2)$, respectively. The contribution of the product of these means, summed over the four kernel signs, is
\[
 -\1_{l_1=l_2}\log^+(X/T^3)
 \left(\int H_\theta(v)\dd v\right)
 \left(\int_0^\infty\mathcal A(x,x)\frac{\dd x}{x}\right)
 +O((1+|\theta|)^C),
\]
where $\log^+ y=\max(0,\log y)$. The error is uniform in the centers and $X$ for either height sign $\sigma$. The statement is unchanged on removing a fixed finite set of primes.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:support-54} to the analytic packet before restricting the spectral integral to the regular enlargement. Enlarge $U_*$ to satisfy the stated lower bound. Since all lengths are polynomial in $T$, the packet tails, the short terms, and the terms outside the enlarged rectangle are negligible to any prescribed power. Averages over the two unit groups replace the arithmetic factor by the sign-independent $\mathcal M(D_1,D_2)$ of Lemma~\ref{lem:support-13}. The unweighted four-sign sum \eqref{mult} therefore applies after these averages.

Write $t=\sigma Tv$, $Y_1=l_1XD_2/D_1^2$, $Y_2=l_2XD_1/D_2^2$, and $s=s_1+s_2$. At an imaginary spectral parameter $\mu$, put
\begin{align*}
 \mathfrak R(z)&\coloneqq\frac{\Gamma(z/2)}{\Gamma((1-z)/2)}, &
 \mathcal G&\coloneqq\prod_{j=1}^3 \mathfrak R(s_1-\mu_j)\mathfrak R(s_2+\mu_j),\\
 A_t(s_1,s_2)&\coloneqq\iint \mathcal A(x,y)
 x^{-1/2-s_1-\ii t}y^{-1/2-s_2+\ii t}\dd x\dd y .
\end{align*}
The two means contribute $X^2$, and $1/\sqrt{pq}=1/(X\sqrt{xy})$ contributes $X^{-1}$ outside the integral. The outside modulus factor is thus $X\mathcal M(D_1,D_2)/(D_1D_2)$. With Mellin measure $\dd s_1\dd s_2/(2\pi\ii)^2$, the integrand after testing is
\[
 (\pi^2Y_1)^{-s_1}(\pi^2Y_2)^{-s_2}\pi^{5/2}
 \frac{\Gamma((1-s)/2)}{\Gamma(s/2)}\mathcal G A_t(s_1,s_2).
\]
It is integrated against $H_\theta(v)\dd v$ and the identity-normalized spectral measure, whose mass on the enlargement is one up to a rapidly decaying error.

On bounded real strips, integration by parts in $\log x,\log y$ bounds $A_t$ and any fixed number of its $s_i$ derivatives by
\[
 O_J\bigl((1+|\theta|)^C\langle\Im s_1+t\rangle^{-J}
                  \langle\Im s_2-t\rangle^{-J}\bigr),
 \qquad \langle u\rangle=(1+u^2)^{1/2}.
\]
Take initial real parts $1/8$ in the Barnes prescription. The individual numerator poles are on or to the left of the imaginary axes of the $s_i$, and the aggregate gamma poles start at $s=1$. Stirling's formula gives polynomial bounds on the initial straight lines, so the tails can be straightened after testing. Restrict to $|\Im s_1+t|,|\Im s_2-t|\le T^{\varepsilon_{\mathrm M}}$ for a small fixed $\varepsilon_{\mathrm M}>0$. The tails and the horizontal connectors in the subsequent shifts are rapidly decreasing by the test bound, since the lengths, $Y_i^{\pm1}$, and the modulus counts are polynomially bounded. On the translated rectangles the signed gaps keep the individual gamma ordinates of size $T$. Thus no individual gamma pole is crossed and Stirling gives $\mathcal G\ll T^{3\Re s-3}$. The aggregate ratio has polynomial growth away from its poles. These shifts concern the paired integral, not the kernels at individual prime arguments.

Write $D_1=ac$ and $D_2=a_2c$ with $(a,a_2)=1$. If $l_1a_2^3\ne l_2a^3$, shift both real parts to zero and put $s_1=\ii(u_1-t)$ and $s_2=\ii(u_2+t)$. The test $A_t$ is now independent of $v$, and the $Y_i$ factors contribute the height phase $\exp(\ii t\log(Y_1/Y_2))$. To bound derivatives of the remaining $v$-dependent factors, write a gamma pair as $\mathfrak R(z)/\mathfrak R(z+1-s)$, where $z=s_1-\mu_j$, using $\mathfrak R(1-z)=1/\mathfrak R(z)$. Its $j$th logarithmic derivative in $v$, for $j\ge1$, is bounded by $O_j(T^j|1-s|)$ times the supremum of the $(j+1)$st derivative of $\log\mathfrak R$ on the segment from $z$ to $z+1-s$. The signed gaps persist there, so differentiated Stirling bounds this supremum by $O_j(T^{-j})$. Since $s=\ii(u_1+u_2)$, fixed-order derivatives of $\mathcal G$ are bounded by $T^{-3}$ times polynomials in $|u_1+u_2|$. Interchanging the compact height integral and the paired frequency integral and integrating by parts in $v$ gives, for any fixed $A$, the bound
\[
 O_A\bigl((1+|\theta|)^C T^{-3}(1+T|\log(Y_1/Y_2)|)^{-A}\bigr)
\]
for the integrated modulus kernel, up to a rapidly decreasing error. Spectral averaging preserves the bound.

Here $Y_1/Y_2=l_1a_2^3/(l_2a^3)$. For any small fixed $\delta_1>0$, the portion with $|\log(Y_1/Y_2)|>T^{-1+\delta_1}$ is negligible on taking $A$ large, since all ranges are polynomial. The remaining fractions satisfy $|a_2/a-\alpha|\ll T^{-1+\delta_1}$ with $\alpha=(l_2/l_1)^{1/3}$. For rational $\alpha$, a distinct reduced fraction has distance $\gg_\alpha a^{-1}$. For irrational $\alpha$, Roth's theorem~\cite{Roth} gives $|\alpha-a_2/a|\gg_{\alpha,\varepsilon_R}a^{-2-\varepsilon_R}$ for every $\varepsilon_R>0$. Taking $\varepsilon_R=.01$ yields $a\gg T^r$ in both cases, where $r=(1-\delta_1)/2.01$, and $a_2\asymp a$. At a dyadic scale $a\asymp U$, distinct reduced fractions are spaced by $\gg U^{-2}$, since the numerator of their difference is a nonzero integer. There are therefore $O(1+U^2T^{-1+\delta_1})$ such fractions at that scale. Lemma~\ref{lem:support-13} bounds the absolute arithmetic weight by $O_{\varepsilon_{\mathrm M}}((aa_2c)^{\varepsilon_{\mathrm M}}/(a^2a_2^2c))$. Summing $c^{-1}$ and then the dyadic weights bounds the unaligned contribution by
\[
 O\bigl((1+|\theta|)^C XT^{-3+O(\varepsilon_{\mathrm M})}
      (T^{-4r}+T^{-1+\delta_1-2r})\bigr).
\]
Both terms save a power because $XT^{-3}\ll T^{1.54}$ and $\delta_1,\varepsilon_{\mathrm M}$ can be chosen sufficiently small.

There is at most one aligned ray, given by $l_1=l_0a^3$ and $l_2=l_0a_2^3$ with fixed coprime $a,a_2$ and a positive integer $l_0$. On this ray $Y_1=Y_2=l_0aa_2X/c$. Shift both real parts to $-1$. On $\Re s=-2$, Lemma~\ref{lem:support-13} bounds the tail of the series $\sum_c\mathcal M(ac,a_2c)c^{s-2}/(aa_2)$ beyond $U_*/\max(a,a_2)$ by $O(U_*^{-2+\varepsilon_{\mathrm M}})$. Extending the series to infinity therefore gives an error
\[
 O\bigl((1+|\theta|)^C(X/T^3)^3U_*^{-2+\varepsilon_{\mathrm M}}\bigr),
\]
which saves a power since $U_*\gg X/T^2$ and $X\ll T^{4.54}$. For $X<T^3$, the integral on this line is $O((1+|\theta|)^C(X/T^3)^3)$, as required.

For $X\ge T^3$, use the factorization $\zeta(1-s)\zeta(2-s)E_{a,a_2}(s)$ from Lemma~\ref{lem:support-13}. Keep $\Re s_1=-1$, write $s_2=s-s_1$, and move $s$ to $\Re s=9/8$. By the test decay one may use the rectangle $|\Im s_1+t|,|\Im s|\le T^{\varepsilon_{\mathrm M}}$ without changing the rapid errors. The new integral is $O((1+|\theta|)^C(X/T^3)^{-1/8})$. At $s=0$, the zero of $1/\Gamma(s/2)$ cancels the pole of $\zeta(1-s)$. At $s=1$ and $a\ne a_2$, the double arithmetic zero of Lemma~\ref{lem:support-13} cancels the two simple poles of $\Gamma((1-s)/2)$ and $\zeta(2-s)$, unless the series already vanishes.

For $a=a_2=1$, the coefficient of $(s-1)^{-2}$ excluding $\mathcal G A_t$ is $-1$. Indeed, the simple pole coefficients are $-2$ and $-1$, and $\zeta(0)=-1/2$. The remaining outside factor at $s=1$ is $X(\pi^2l_0X)^{-1}\pi^{5/2}/\Gamma(1/2)=1/l_0$, which cancels $E_{1,1}(1)=l_0$. Also $\mathcal G=1$ at $s=1$. Its derivative in $s$ there is $3\log T+O(1)$, because the derivative of each gamma pair is half the sum of two digamma values with opposite ordinates of size $T$. The outside power has logarithmic derivative $-\log X+O(1)$. The logarithmic part of the residue is consequently $\log(X/T^3)A_t(s_1,1-s_1)$. The other terms, including the derivative of $A_t$ in $s$, are bounded after integration against the tests.

The shift to the right subtracts this residue from the integral on the new line. Fourier inversion in $\log(x/y)$ gives
\[
 \int A_t(s_1,1-s_1)\frac{\dd s_1}{2\pi\ii}
   =\int_0^\infty \mathcal A(x,x)\frac{\dd x}{x} .
\]
Indeed, on the diagonal the density before the Jacobian is $x^{-2}$, and the Jacobian contributes $x$. Integrating $H_\theta$ and the spectral mass yields the formula. A fixed finite set of primes is outside the scaled support for all sufficiently large $T$, so deleting it leaves the conclusion unchanged.
\end{proof}

\subsection{Character expansions in the modulus sums}

We separate the prime powers common to the two moduli from those exclusive to a single modulus. This gives both a bound for a single mean and an estimate for two discrepancies averaged over nearby moduli.

\begin{lemma}\label{lem:support-100}
Fix positive integers $l_1,l_2$ and signs $\mathfrak s_i=\pm1$. For positive moduli $D_1,D_2$ and units $a\bmod D_1$, $b\bmod D_2$, put
\[
 F(a,b)\coloneqq\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b,l_1a,1;D_1,D_2)}{D_1D_2},
\]
where $\Kl_3$ is the long Weyl sum of Lemma~\ref{lem:support-13}. Let $\|\cdot\|_{\mathrm{ch},1}$ denote the sum of the absolute values of the multiplicative Fourier coefficients for normalized counting measure on the units. For $Y\ge1$, $C\ge1$, and $\delta>0$, one has
\[
 \sum_{\substack{D_i\le Y\\ C^{-1}\le D_1/D_2\le C}}
 \bigl(\|\E_b F\|_{\mathrm{ch},1}+\|\E_a F\|_{\mathrm{ch},1}\bigr)
 \ll_{l_1,l_2,C,\delta}Y^{1/2+\delta}.
\]
\end{lemma}

\begin{proof}
Use the twisted Chinese remainder factorization of Lemma~\ref{lem:support-13}, whose local twists are units. We average the variable in the second modulus. Interchanging the moduli and simultaneously interchanging the first two and the last two arguments gives the other orientation. Write $j,k$ for the local exponents of the unaveraged and averaged moduli, respectively.

At an exclusive prime the factor is a classical Kloosterman sum
\[
 \Kl_2(\alpha,\beta;q)=\sum_{v\bmod q}^{*}\exp\bigl(2\pi\ii(\alpha v+\beta v^{-1})/q\bigr).
\]
Put $G_\chi(t)=\sum_{v\bmod q}^*\overline{\chi(v)}\exp(2\pi\ii tv/q)$. The substitution $a=vu$ in the character coefficient of $\Kl_2(\alpha,\beta a;q)$ gives $G_\chi(\alpha)G_\chi(\beta)/\varphi(q)$. Inverting $v$ puts a variable in the other position into the same form. Parseval gives $\sum_\chi |G_\chi(t)|^2=\varphi(q)^2$, so Cauchy--Schwarz bounds the character norm by $\varphi(q)$ before division by $q$. The averaged exclusive factor is $c_q(1)c_q(\beta)/(q\varphi(q))$, with $c_q(\beta)=\sum_v^*\exp(2\pi\ii \beta v/q)$ and $\beta$ a unit times the fixed twist. For $q=p^k$ it vanishes when $k\ge2$ because $c_q(1)=0$. When $k=1$ it has magnitude at most $1/[p(p-1)]$, except at primes dividing the fixed twist, where it has magnitude at most $1/p$.

At a common prime with $k>j\ge1$, average over an extra unit scaling of $B_2,C_1,C_2$ in the notation of Lemma~\ref{lem:support-13}. This leaves $B_1,B'_1$ unchanged and scales $B'_2$ inversely. Averaging the given variable absorbs its scaling, so the two factors from $B_2,B'_2$ become Ramanujan sums even if the averaged variable is in the fourth argument. Let $v$ denote the valuation of the averaged twist. If $k\ge2+v$, nonvanishing of both Ramanujan factors requires that the valuations of $B_2,B'_2$ be positive and have sum at least $2k-2-v\ge k$, since one coefficient is a unit. It follows that $C_2$ is a unit. Taking $Y_2=0$ then gives $B'_2\equiv-C_2^{-1}B_1\pmod{p^k}$, hence $p^k\mid B_1B_2$. The defining congruence reduces to $p^jC_2\equiv0\pmod{p^k}$, a contradiction.

When $j=k=1$ and all the arguments are units, the exact local sum is $p+1$. The congruence gives $B_1B_2=0\pmod p$. On $B_1=0$ it gives $C_2=-C_1\ne0$ and one has $B'_1=-B_2/C_1$ and $B'_2=0$. The sum over $B_2$ is $p$ for exactly one $C_1$, and zero for the others. On $B_2=0$ the same calculation with $B'_2=-B_1/C_2$ contributes $p$. Their intersection contributes $p-1$, so the normalized value is the constant $(p+1)/p^2$.

For the remaining common prime powers, use the level-one Stevens bound in Blomer--Buttcane--Maga~\cite[Lemma~5, (4.1)]{BBM}. For nonzero integer arguments $k_1,k_2,k_3',k_4'$ and $\gamma>0$, it gives
\[
 |\Kl_3(k_1,k_2,k_3',k_4';d_1,d_2)|\ll_\gamma (d_1d_2)^{1/2+\gamma}
 \bigl((d_1,d_2)(k_1k'_3,[d_1,d_2])(k_2k'_4,[d_1,d_2])\bigr)^{1/2},
\]
where $[d_1,d_2]$ denotes the least common multiple. The last two gcds are bounded by the fixed twists, since all other factors are local units. Cauchy--Schwarz and character Parseval bound the norm after averaging by $p^{j/2}$ times the supremum of the normalized sum. Apart from fixed twist factors, a constant per prime and $p^{\gamma(j+k)}$, the resulting bound is $p^{(\min(j,k)-k)/2}\le1$. The product of the constants per prime is $O_{\gamma'}(Y^{\gamma'})$ for every $\gamma'>0$, by absorbing them into powers of the large primes and treating the finitely many small primes separately.

Write $D_i=c_id_i$, with $c_i$ supported on common primes and $d_i$ the exclusive parts. Given $c_1,c_2,d_2$, there are at most $Cc_2d_2/c_1$ admissible $d_1$. On its support the exclusive averaged weight is $O(Y^{\gamma'}d_2^{-2})$, since the factors $p/(p-1)$ are bounded by arbitrarily small powers of $Y$. The other exclusive weight is at most one. Summing the exclusive parts thus gives $O(Y^{\gamma'}\log(2Y)c_2/c_1)$. Insert $c_1^{-1/2-\gamma'}$ to sum the common parts by an Euler product. At a prime not dividing the twists the $(1,1)$ term is $(p+1)p^{-2}p^{-1/2-\gamma'}$. For $j\ge2$, only $1\le k\le j$ contributes, and after the small losses have been set aside the sum is bounded by
\[
 \sum_{j\ge2}p^{-j(1/2+\gamma')}\sum_{k\le j}p^{k-j}
 =O(p^{-1-2\gamma'}).
\]
At the finitely many twist primes, only finitely many terms with $k>j$ survive, and the others form a convergent geometric sum. Removing the inserted weight contributes at most $Y^{1/2+\gamma'}$. Taking the auxiliary losses sufficiently small proves the result, including modulus one.
\end{proof}

\begin{lemma}\label{lem:support-118}
Assume the primitive Dirichlet zero-location hypothesis of Lemma~\ref{lem:support-9}. Fix positive integers $l_1,l_2$ and signs $\mathfrak s_1,\mathfrak s_2$. On units $a\bmod D_1$ and $b\bmod D_2$, write
\[
 F_{D_1,D_2}(a,b)\coloneqq\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b,l_1a,1;D_1,D_2)}{D_1D_2},
\]
where $\Kl_3$ is the long Weyl sum of Lemma~\ref{lem:support-13}. For fixed $\phi_i\in C_c^\infty((0,\infty))$ and real $v_i$, put
\[
 U_D(a)\coloneqq E_{D,a}(\phi_1(x)x^{\ii v_1}),\qquad
 Z_D(b)\coloneqq E_{D,b}(\phi_2(y)y^{\ii v_2}),
\]
using the measures, length $X$, and parameter $T$ in the polynomial ranges of Lemma~\ref{lem:support-9}. Let $Y\ge1$, $0<\Delta_0<1/2$, and let $\mathcal S$ be any subset of the pairs with $\max(D_1,D_2)\in[Y,2Y]$ and $|(l_1/l_2)^{1/3}D_2/D_1-1|\le\Delta_0$. For every $\delta>0$,
\[
 \sum_{(D_1,D_2)\in\mathcal S}
 \left|\sum_{a,b}^* F_{D_1,D_2}(a,b)U_{D_1}(a)Z_{D_2}(b)\right|
 \ll B_1B_2Y^{1+\delta}(1+\Delta_0^{1/2}Y^{1/4}),
 \qquad B_i=\log^2(2T+|v_i|).
\]
\end{lemma}

\begin{proof}
Write $D_i=h_id_i$, where $h_i$ contains the full powers in $D_i$ of all primes common to $D_1,D_2$. The $d_i$ are coprime to each other and to $h_1h_2$. At modulus one use the trivial unit group. By the Chinese remainder and unit scaling identities in Lemma~\ref{lem:support-13}, the common normalized factor is $F_{h_1,h_2}(\varkappa_1a,\varkappa_2b)$, where $\varkappa_1=d_2\bar d_1^2$ and $\varkappa_2=d_1\bar d_2^2$ are units in their respective moduli. Here bars on units denote inverses. In the first argument, a multiplier on the first phase can be moved to the third by scaling $B_1$ and both $C_i$ by that unit and scaling $B'_1$ inversely, as in Lemma~\ref{lem:support-13}.

The exclusive cases of the same factorization give two classical factors, with inversion of the summation variable in the second:
\[
 \frac{\Kl_2(\mathfrak s_1h_2\bar h_1^2d_2,l_1a;d_1)}{d_1},\qquad
 \frac{\Kl_2(h_1\bar h_2^2d_1,\mathfrak s_2l_2b;d_2)}{d_2}.
\]
In the multiplicative character expansion of the common factor in $\alpha,\gamma$, the dilations change the coefficients only by unit phases.

For the classical factor $\Kl_2(A_0n,Ca;q_{\mathrm{ex}})/q_{\mathrm{ex}}$, with $A_0,n$ units and $C$ fixed, the coefficient of $\chi(a)$ is obtained by averaging against $\overline{\chi(a)}$ and substituting $a=zu$. It equals $c_{q_{\mathrm{ex}}}(\chi)\chi(n)$, where
\[
 c_{q_{\mathrm{ex}}}(\chi)=\frac{\tau(\bar\chi;A_0)\tau(\bar\chi;C)}{q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})},\qquad
 \tau(\chi;k)=\sum_{z\bmod q_{\mathrm{ex}}}^{*}\chi(z)\exp(2\pi\ii kz/q_{\mathrm{ex}}).
\]
Additive Parseval gives $\sum_{k\bmod q_{\mathrm{ex}}}|\tau(\chi;k)|^2=q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})$. For $g=(C,q_{\mathrm{ex}})$, the unit orbit of $C$ consists of $\varphi(q_{\mathrm{ex}}/g)$ values of equal magnitude, and hence $|\tau(\chi;C)|^2\le q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})/\varphi(q_{\mathrm{ex}}/g)\le q_{\mathrm{ex}}g$. The same bound applies to $A_0$ with $g=1$. Thus $|c_{q_{\mathrm{ex}}}(\chi)|\ll_{l_1,l_2}1/\varphi(q_{\mathrm{ex}})$ for both exclusive factors.

Now fix the common moduli and the characters $\alpha,\gamma$. At fixed $d_1$, the first exclusive factor times $\alpha$, paired with $U_{h_1d_1}$, gives a function of $d_2$ with character expansion
\[
 \sum_{\chi\bmod d_1}c_{d_1}(\chi)\chi(d_2)
       \sum_{a\bmod h_1d_1}^{*}(\alpha\otimes\chi)(a)U_{h_1d_1}(a).
\]
The inner discrepancy is independent of $d_2$ and is $O(B_1)$ by Lemma~\ref{lem:support-9}. Extend the function by zero off the units modulo $d_1$. The coefficient bound and character Parseval give a sum of squares $O(B_1^2)$ over one period. The transposed sum of squares is $O(B_2^2)$ over one period. The ratio condition gives $D_i\asymp_{l_1,l_2}Y$. At fixed $d_1$ the possible $d_2$ lie in an interval of length $O(\Delta_0Y/h_2)$, so each residue modulo $d_1$ occurs $O(1+\Delta_0h_1/h_2)$ times. The reciprocal bound holds at fixed $d_2$. There are at most $2Y/h_i$ choices of $d_i$. Cauchy--Schwarz over pairs therefore gives
\[
 O\bigl(B_1B_2Y[(h_1h_2)^{-1/2}
       +\sqrt{\Delta_0}(h_1^{-1}+h_2^{-1})]\bigr).
\]
The common unit phases may be discarded in absolute value. Restricting to any subset only decreases the squared sums.

Let $\Gamma(h_1,h_2)$ be the character $\ell^1$ norm of the common factor. It factors over primes. At $\ell\nmid l_1l_2$ with exponents $(1,1)$ the normalized value is the constant $(\ell+1)/\ell^2$ by the computation in Lemma~\ref{lem:support-100}. In all other cases the local norm is
\[
 O_\zeta\bigl(\ell^{\zeta(j+k)}\ell^{\min(j,k)/2}
         \ell^{(v_\ell(l_1)+v_\ell(l_2))/2}\bigr)
 \qquad (\zeta>0).
\]
Indeed, in the Stevens bound in the proof of Lemma~\ref{lem:support-100} the gcd factors are bounded by $(\ell^j,\ell^k)$ and the fixed twist gcds. Cauchy--Schwarz and character Parseval multiply the normalized supremum by at most $\sqrt{\varphi(\ell^j)\varphi(\ell^k)}$. Absorb the constants per prime and the arbitrarily small powers into a small power of $Y$, retaining the local weight $\ell^{\min(j,k)/2}$ outside the good $(1,1)$ case.

For the weight $(h_1h_2)^{-1/2}$ insert $(h_1h_2)^{-\varepsilon_{\mathrm{ins}}}$ with $\varepsilon_{\mathrm{ins}}>0$. Away from $(1,1)$ the exponent before insertion is $-\max(j,k)/2\le-1$. Summing by $\max(j,k)$ bounds the resulting local series away from $(1,1)$ by $O_{\varepsilon_{\mathrm{ins}}}(\ell^{-1-2\varepsilon_{\mathrm{ins}}})$. For the weight $h_1^{-1}$ insert $h_2^{-1/4-\varepsilon_{\mathrm{ins}}}$. Off $(1,1)$ the exponent $\min(j,k)/2-j-k/4$ is at most $-1$: it equals $-j/2-k/4$ for $j\le k$ and $-j+k/4$ otherwise. The extra $-k\varepsilon_{\mathrm{ins}}$ makes the local series $O_{\varepsilon_{\mathrm{ins}}}(\ell^{-1-\varepsilon_{\mathrm{ins}}})$, by summing a geometric tail in $j-k$ when $j>k$ and at most $k$ terms per $k$ otherwise. The good $(1,1)$ terms are already summable over primes, and the local series at the finitely many exceptional primes converge. The argument also applies with $h_1,h_2$ reversed. Since $h_i\le2Y$, removing the insertions gives bounds $O(Y^\delta)$ and $O(Y^{1/4+\delta})$ for the two types of weighted sums on taking the auxiliary losses sufficiently small. Summing the preceding bound for fixed common moduli against $\Gamma(h_1,h_2)$ proves the lemma.
\end{proof}

\subsection{Kernel estimates for two discrepancies}

We use the separated Bessel representation to estimate the kernels in logarithmic coordinates. Away from the near-diagonal strip, integration by parts removes all but a sector of small moduli. Inside the strip, the singular factors are treated on dyadic intervals in the logarithm of the prime ratio.

\begin{lemma}\label{lem:support-106}
Assume the primitive Dirichlet zero-location hypothesis of Lemma~\ref{lem:support-9}. Fix positive integers $l_1,l_2$ and a compact set of regular imaginary centers with a fixed regular enlargement. Take the identity-normalized spherical $\GL(3)$ Gaussian packets of Lemma~\ref{lem:support-54}. For fixed $0<\varepsilon_{\mathrm{tr}}<1/10$ and sufficiently small fixed $\varepsilon>0$, suppose
\[
 T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{3.94},\qquad
 D_i\le U_*\ll XT^{-2+C_s\eta},\qquad 0<\eta<\varepsilon/10.
\]
Let $\mathcal A(x,y)$ be smooth on a fixed compact positive box containing its support, with fixed-order seminorms bounded by powers of $1+|\theta|$. Take real $H\in C_c^\infty(I^\circ)$ on a closed positive-length interval $I\subset[-1,1]$. Assume the signed gaps $|\sigma v-\Im\omega_j|\gg1$ for $v\in I$, $\sigma=\pm1$, and all three shifts on the enlargement. Test the long trace at $(l_1p,1),(l_2q,1)$ by
\[
 \frac{\log p\log q}{\sqrt{pq}}\mathcal A(x,y)
 \int H(v)H(v+\theta/(3T\log T))(p/q)^{-\ii\sigma Tv}\dd v,
 \qquad (x,y)=(p/X,q/X).
\]
Expand both unit-class prime measures as the sum of their mean and $\sqrt X E_{D_i,a}$, with mean $X\dd x/\varphi(D_1)$ or $X\dd y/\varphi(D_2)$ and $E_{D_i,a}$ as in Lemma~\ref{lem:support-9}. Put $D_+=\max(D_1,D_2)$ and $r_0=(l_1/l_2)^{1/3}D_2/D_1$. Before multiplication by $L^{-2}$ and integration in the shift, the term with two discrepancies on the original rectangle satisfies the following bounds for each geometric sign and height sign:
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $|r_0-1|>T^{-1+10\varepsilon}$, the contribution is $O((1+|\theta|)^C T^{-.12+O(\varepsilon)})$.
\item On $|r_0-1|\le T^{-1+10\varepsilon}$ with $D_+\le T^{29/20}$ or $r_0=1$, the contribution is $O((1+|\theta|)^C T^{-.06+O(\varepsilon)})$.
\end{enumerate}
Both bounds include pairs with $p=q$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:support-54} and~\ref{lem:support-22}, the kernel is a finite sum of integrals in $t=(t_1,t_2)$ and the spectral variable $\kappa$. The phase is $\exp(-\ii\kappa\cdot t)$, with $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$. The spectral amplitude has bounded $L^1$ norm, with order-$j$ spectral derivatives of $L^1$ norm $O_j(T^{-j(1-\eta)})$. Put
\[
 u=\log y,\qquad w=T\log(x/y),\qquad r=r_0 e^{w/(3T)},\qquad
 y_2=l_2XyD_1/D_2^2,\qquad \rho_T=T^{-1+2\eta}.
\]
For internal signs $\varepsilon_i=\pm1$, the argument of the order-zero Bessel function is $4\pi Z$, where
\begin{equation}\label{eq:extended-bessel-argument}
 \begin{gathered}
 Z^2=y_2r e^{-t_2}\prod_{i=1}^3|1+\varepsilon_i e^{L_i}|,\\
 L_1=\log r+t_1,\qquad L_2=-\log r+t_2,\qquad L_3=\log r+t_2-t_1.
 \end{gathered}
\end{equation}
The bounded sign coefficient is constant on the cells cut out by $L_i=0$ for the negative signs.

The height integral is Schwartz in $w$, uniformly with any fixed number of derivatives, by integration by parts in $v$. Spectral integration by parts likewise gives arbitrary inverse powers of $1+T^{1-\eta}|t|$. We can therefore truncate smoothly to $|w|\le2T^\varepsilon$ and $|t_i|\le2\rho_T$, with a rapid error in value. To justify this at the singular factors, $Y_0$ and $K_0$ are bounded at infinity and have the bound $O(1+|\log Z|)$ at zero. By \eqref{eq:extended-bessel-argument}, a majorant is
\[
 O\left(1+\log T+|t|+\sum_{\varepsilon_i=-1}\log^+(1/|L_i|)\right).
\]
Each logarithmic term has integral $O(s^2(1+|\log s|))$ and squared integral $O(s^2(1+|\log s|)^2)$ on a square of side $s\le1$, by slicing in a $t$ coordinate of slope $\pm1$. The localized prime measures have polynomial total variations, and there are only polynomially many moduli. Thus rapid errors in value remain negligible after pairing. In what follows we use the order-zero Bessel expansions. At $Z\ll1$, each fixed logarithmic derivative is $O_j(1+|\log Z|)$. At $Z\ge1$, $K_0$ decays exponentially, and $Y_0(4\pi Z)$ has phases $e^{\pm4\pi\ii Z}$ with symbols of order $-1/2$ and fixed derivative bounds, or expansions of that form to arbitrary inverse-power accuracy.

We first discard the kernels for $r$ bounded away from one or with every internal sign positive. For $g(z)=z/(1+z)$, the identity $g(z^{-1})=1-g(z)$ gives
\[
 2\nabla_t\log Z\big|_{t=0}
 =\bigl(g(\varepsilon_1r)-g(\varepsilon_3r),
        g(\varepsilon_3r)-g(\varepsilon_2r)\bigr).
\]
Two signs agree, so the derivative vanishes in at least one direction $e\in\{(1,0),(0,1),(1,1)\}$. For bounded $r,r^{-1}$ in this region, all positive-order derivatives of $Z$ are $O_j(\sqrt{X/D_+})$. When $r$ is large, extracting the exponentials from factors 1 and 3 leaves $Z^2=y_2r^3$ times a bounded nonvanishing factor whose positive-order derivatives are $O_j(r^{-1})$. When $r$ is small, extracting the exponential from factor 2 leaves $Z^2=y_2$ times such a factor with derivatives $O_j(r)$. These give the same bounds, since $\sqrt{y_2r}$ for large $r$, and $r\sqrt{y_2}$ for small $r$, are $O(\sqrt{X/D_+})$.

After rescaling by $\rho_T$, the positive-order derivatives in direction $e$ are $O_j(\rho_T^2\sqrt{X/D_+})=O(T^{-.03+4\eta})$, using the vanishing at zero for the first derivative. The logarithmic derivatives are bounded there. The Bessel expansions thus bound each fixed-order derivative in the scaled direction by at most a logarithmic factor. Repeated integration by parts gains $(\rho_T T)^{-1}$ per step, since $|\kappa\cdot e|\asymp T$. It remains to consider a fixed neighborhood of ratio one, where the moduli are comparable and at least one internal sign is negative.

Outside the strip write $q_{\mathrm{cen}}=|r_0-1|$ and let $n_-$ be the number of negative signs. The corrections to the affine forms are $O(T^{-1+\varepsilon}+\rho_T)$. Since $q_{\mathrm{cen}}>T^{-1+10\varepsilon}$, the negative-sign forms satisfy $|L_i|\asymp q_{\mathrm{cen}}$ on the cutoffs. Put $Z_0=\sqrt{X/D_+}\,q_{\mathrm{cen}}^{n_-/2}$. Then $Z\asymp Z_0$, and order-$j$ derivatives in $t$ are $O_j(Z_0q_{\mathrm{cen}}^{-j})$ for $j\ge1$. In the direction with derivative zero at $t=0$, every positive-order derivative in the scaled variables is $O_j(\rho_T^2 Z_0/q_{\mathrm{cen}}^2)$.

If $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}\le T^{1+3\varepsilon}$, the last bound is $O_j(T^{4\eta-7\varepsilon})$, and spectral integration by parts gives rapid decay as before. If $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}>T^{1+3\varepsilon}$, a coordinate of the displayed logarithmic gradient has size $\asymp1/q_{\mathrm{cen}}$ at zero. Its variation on the cutoff is $O(\rho_T/q_{\mathrm{cen}}^2)$, so this lower bound persists. Here $Z_0\gg T^{13\varepsilon}$. In that scaled coordinate the Bessel phase derivative has size $\asymp\rho_T Z_0/q_{\mathrm{cen}}$ and dominates the spectral derivative. The derivatives of order $j$ of the Bessel phase are $O_j((\rho_T Z_0/q_{\mathrm{cen}})(\rho_T/q_{\mathrm{cen}})^{j-1})$, and the symbol derivatives are bounded in the scaled coordinates. Repeated nonstationary integration by parts gains arbitrary inverse powers of $\rho_T Z_0/q_{\mathrm{cen}}\gg T^{3\varepsilon}$. The $K_0$ term and the Bessel asymptotic remainders are rapid as well. If $n_-=3$, the bound in the direction with vanishing gradient is $O_j(\rho_T^2\sqrt{X/(D_+q_{\mathrm{cen}})})$. Integration by parts gives rapid decay unless $D_+q_{\mathrm{cen}}<XT^{-4+10\varepsilon}$. Since $q_{\mathrm{cen}}>T^{-1+10\varepsilon}$, the remaining sector has $D_+\le XT^{-3}$.

We use a rectangular Fourier estimate in this last sector. A compactly supported smooth function with $L^2$ derivative bounds $C_{\mathrm{der}}R_1^iR_2^j$, for $i,j\in\{0,2\}$ and $R_1,R_2\ge1$, has Fourier $L^1$ norm $O(C_{\mathrm{der}}\sqrt{R_1R_2})$. To see this, apply Cauchy--Schwarz and Plancherel on dyadic rectangles above the radii: in a high band of index $k$ a second derivative gives a factor $2^{-2k}$, while Cauchy--Schwarz contributes $2^{k/2}$. For polynomial radii and any fixed polynomial dilation of the Fourier variables, inserting a fixed logarithmic weight multiplies the bound by at most a fixed power of $\log T$, since $\sum_k(1+k)^A2^{-3k/2}<\infty$. Inversion in $(u,w)$ tests the two measures at log frequencies $T\xi_w$ and $\xi_u-T\xi_w$. Lemma~\ref{lem:support-9} thus requires at most the weight $O(\log^4(2T+T|\xi|))$ with $\xi=(\xi_u,\xi_w)$.

At fixed $t$, use the coordinates $(u,z')$ with $z'=w/T^\varepsilon$. Derivatives in $u$ of $Z$ have bounded size relative to $Z$, while derivatives of order $j$ in $z'$ of the factors in \eqref{eq:extended-bessel-argument} are bounded by $O_j((T^\varepsilon/(Tq_{\mathrm{cen}}))^j)$ relative to them. We can take
\[
 R_u=1+Z_0,\qquad R_{z'}=1+\frac{T^\varepsilon Z_0}{Tq_{\mathrm{cen}}},\qquad
 C_{\mathrm{der}}\ll(1+|\theta|)^C T^{O(\varepsilon)}(1+Z_0)^{-1/2}.
\]
Here the bound for $C_{\mathrm{der}}$ uses the fixed smooth tests and the two Bessel regimes. If $Z_0<1$, its polynomial lower bound controls the logarithm. The factor $(1+Z_0)^{-1/2}$ cancels the square root of the first radius. Using the remaining sector condition gives
\[
 \frac{Z_0}{Tq_{\mathrm{cen}}}=\frac{\sqrt{X/D_+}\,q_{\mathrm{cen}}^{1/2}}{T}
 \le (X/D_+)T^{-3+5\varepsilon}.
\]
Integration over $t$ and the spectral amplitude, with $t$ area $O(\rho_T^2)$, therefore gives the log-weighted Fourier norm bound
\[
 \ll (1+|\theta|)^C T^{-2+O(\varepsilon)}(1+\sqrt{XT^{-3}/D_+}).
\]
The Fourier integrability and the cutoffs justify inversion against the localized finite measures, including at atoms.

Inside the strip, \eqref{eq:extended-bessel-argument} gives $Z\ll T^{15\varepsilon}T^{.47}/\sqrt{D_+}$ when $n_-=3$. For $n_-=1,2$, remove $Z\ge T^{30\varepsilon}$ with a smooth transition to twice that radius. On the part being removed, every negative affine factor has magnitude $\gg T^{-4}$: indeed, $Z^2\ll (X/D_+)\prod_{\varepsilon_i=-1}|L_i|$ and $X\ll T^{3.94}$. Partition the negative forms by signed dyadic scales and let $s$ be the shortest scale. Choose a bounded direction $v_0$ in $t$ whose derivative on the shortest form is one and on the other negative form, if present, is zero. Any two distinct affine normals have determinant of magnitude one, so such a direction exists. The derivative of $\log Z$ under $s\partial_{v_0}$ is $s/(2L_i)+O(s)$, bounded away from zero, and the higher derivatives are bounded. Consequently the Bessel phase derivative has size $\asymp Z$ and dominates the spectral derivative $O(Ts)=O(T^{10\varepsilon})$. Higher derivatives of the combined phase are $O_j(Z)$. The order-$j$ derivatives of the $t$ cutoff are bounded by $T^{10j\varepsilon}$, and the derivatives of the cell and $Z$ cutoffs are bounded. Integration by parts repeatedly gains inverse powers of $T^{20\varepsilon}$, so the logarithmic number of cells leaves the error rapid.

Next remove $|L_i|\le T^{-A_0}$ with smooth transitions for each negative sign. The affected area in $t$ is $O(\rho_T T^{-A_0})$. The squared logarithmic slicing bound and Cauchy--Schwarz give an error in value of $O(\rho_T^{3/2}T^{-A_0/2}(1+\log T))$, sufficient on choosing $A_0$ large for the prescribed saving. At fixed $t$, subdivide the remaining $w$ support by signed dyadic scales of the negative forms, giving at most $O_{A_0}((1+\log T)^3)$ cells. Because each form has slope of magnitude $1/(3T)$ in $w$, the shortest scale $s$ confines $w$ to an interval of length $O(\lambda)$ with $\lambda=\min(T^\varepsilon,Ts)$. Translate and dilate to a bounded interval. In the new coordinate, fixed positive-order derivatives of the logarithms of the affine distances and of the cell cutoffs are bounded. Height derivatives of order $j$ contribute a factor at most $T^{j\varepsilon}$. The remaining Bessel argument is bounded below by $T^{-O(A_0)}$ and above by $T^{O(\varepsilon)}(1+T^{.47}/\sqrt{D_+})$. After removing the singularities, the rectangular Fourier estimate applies with both radii $T^{O(\varepsilon)}(1+T^{.47}/\sqrt{D_+})$. Integrating over the $t$ square gives the log-weighted Fourier $L^1$ bound
\[
 \ll (1+|\theta|)^C T^{-2+O(\varepsilon)}(1+T^{.47}/\sqrt{D_+}).
\]
Inserting the logarithmic weights multiplies the unweighted bound by at most a fixed power of $\log T$, since the dilations and their inverses are polynomial in $T$.

It remains to sum the arithmetic factors. The character norm of $S/(D_1D_2)$ is at most $\sup|S|/\sqrt{D_1D_2}$ by unit character Parseval and Cauchy--Schwarz. The unit classes admit lifts prime to both moduli by the Chinese remainder theorem. Lemma~\ref{lem:support-24} therefore gives the norm bound $O(T^{O(\varepsilon)}(D_1^\square D_2^\square)^{1/4})$. Pair the Fourier representation against the two discrepancies by Lemma~\ref{lem:support-9}, taking fixed compact cutoffs equal to one on the projections of the box. The factor $X^{-1}$ from the original prime weight cancels the two factors $\sqrt X$ from the discrepancies.

On an outside band $D_+\asymp Y$ with $Y\ll XT^{-3}$, the total arithmetic weight is $O(Y^{2+O(\varepsilon)})$ by Cauchy--Schwarz and the estimate $\sum_{D\le Y}(D^\square)^{1/2}\ll_\varepsilon Y^{1+\varepsilon}$ of Lemma~\ref{lem:support-14}. Multiplying by the outside Fourier bound and summing the bands gives $O((1+|\theta|)^C T^{-2+O(\varepsilon)}(XT^{-3})^2)$. The range is empty if $XT^{-3}<1$. Otherwise $XT^{-3}\ll T^{.94}$, giving the exponent in part~\textup{(i)}.

Inside the strip, in each band a fixed modulus has $O(1+YT^{-1+10\varepsilon})$ partners, or at most one in exact alignment. Cauchy--Schwarz over the pairs and Lemma~\ref{lem:support-14} bound the total arithmetic weights by $O((1+YT^{-1+10\varepsilon})Y^{1+\varepsilon})$ and $O(Y^{1+\varepsilon})$, respectively. For $Y\ll T^{29/20}$ the resulting bound, apart from the shift factor, is
\[
 T^{-2+O(\varepsilon)}(Y+Y^2/T)(1+T^{.47}/\sqrt Y).
\]
Before the small losses, the four exponents are at most $-.55,-.10,-.805,-.355$, respectively. In exact alignment, $Y\ll T^{1.94+C_s\eta}$ and $T^{-2+O(\varepsilon)}Y(1+T^{.47}/\sqrt Y)$ has largest exponent $-.06+O(\varepsilon)$. Taking the union and absorbing the dyadic counts proves part~\textup{(ii)}.
\end{proof}

For large moduli inside the strip, we need a common pointwise envelope rather than a separate Fourier norm bound for each pair. This lets us sum the arithmetic discrepancies at fixed frequencies.

\begin{lemma}\label{lem:support-121}
Fix positive integers $l_1,l_2$ and a compact set of regular imaginary $\GL(3)$ centers with a fixed regular enlargement. Use the full identity-normalized packets of Lemma~\ref{lem:support-54} with width $T^{1-\eta}$ and sufficiently many root zeros for the polynomial range and the required accuracy. Fix $0<\varepsilon_{\mathrm{tr}}<1/10$ and suppose
\[
 T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{3.94},\qquad
 D_i\ll XT^{-2+C_s\eta},\qquad 0<\eta<\varepsilon/10,
\]
where $\varepsilon>0$ is sufficiently small and fixed, and $C_s$ is the exponent of Lemma~\ref{lem:support-54}. Put $D_+=\max(D_1,D_2)$ and $r_0=(l_1/l_2)^{1/3}D_2/D_1$. Restrict to $D_+>T^{29/20}$ and $|r_0-1|\le T^{-1+10\varepsilon}$.

For each fixed geometric sign, let $K_{D_1,D_2}(x,y)$ be the long kernel at $(l_1Xx,1),(l_2Xy,1)$ specified in Lemma~\ref{lem:support-54}. Let $H$ be real and smooth with compact support in the interior of a fixed positive-length interval $I\subset[-1,1]$. Suppose $|\sigma v-\Im\omega_j|$ is bounded away from zero for $v\in I$, all $j$, both $\sigma=\pm1$, and the centers $\omega$ in the enlargement. For $A(x,y)$ smoothly supported on a fixed compact positive box, with fixed-order seminorms polynomial in $1+|\theta|$, define
\[
 \begin{aligned}
 G_{D_1,D_2}(x,y)={}&K_{D_1,D_2}(x,y)A(x,y)(xy)^{-1/2}\\
 &\times\int H(v)H(v+\theta/(3T\log T))
         e^{-\ii\sigma Tv\log(x/y)}\dd v.
 \end{aligned}
\]
For every prescribed $J>0$, one can replace $G_{D_1,D_2}$ by a function differing from it on the box by $O_J((1+|\theta|)^{C_J}T^{-J})$ in value. In the coordinates $(u,w)=(\log y,T\log(x/y))$, the Fourier transforms of the replacements, with inversion exponent $\ii(\alpha u+\beta w)$, have a common nonnegative pointwise envelope $\mathcal M_T(\alpha,\beta;\theta)$ for all the retained pairs and centers. It satisfies
\[
 \iint \mathcal M_T(\alpha,\beta;\theta)
  \log^4(2T+|\alpha|+T|\beta|)\dd\alpha\dd\beta
  \ll (1+|\theta|)^C T^{-2+O(\varepsilon)},
\]
and inversion holds pointwise, including at the atoms of the prime measures.
\end{lemma}

\begin{proof}
Use the separated representation of Lemmas~\ref{lem:support-54} and~\ref{lem:support-22} in the notation of Lemma~\ref{lem:support-106}. In particular, $r=r_0e^{w/(3T)}$ and the Bessel argument is $4\pi Z$ with \eqref{eq:extended-bessel-argument} and $y_2=l_2Xe^uD_1/D_2^2$. The spectral amplitude has bounded $L^1$ norm and derivative norms $O_j(T^{-j(1-\eta)})$ in $L^1$. Its phase is $e^{-\ii\kappa\cdot t}$, with $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$ by regularity. Smoothly restrict to $|t_i|\le2\rho_T$ with $\rho_T=T^{-1+2\eta}$ and $|w|\le2T^\varepsilon$. Spectral integration by parts gives powers of $(1+T^{1-\eta}|t|)^{-1}$, and integration in $v$ gives Schwartz decay in $w$. These give rapid errors in value: the Bessel factor is bounded at large argument, while at small argument the product formula gives the majorant $O(1+\log T+|t|+\sum_{\varepsilon_i=-1}\log^+(1/|L_i|))$. Each logarithmic term is integrable by slicing in a $t$ coordinate of unit slope.

If all signs are positive, the $t$ gradient of $Z$ vanishes at zero by the identity $e^a/(1+e^a)+e^{-a}/(1+e^{-a})=1$. On the restricted square each positive-order derivative in a fixed scaled root direction is $O_j(\rho_T^2\sqrt{X/D_+})$, by Taylor's formula for the first derivative and the smooth product factors for the higher derivatives. This bound saves a power of $T$. The logarithmic derivatives are bounded as well. The exponential decay of $K_0$ and the order-$(-1/2)$ oscillatory symbols of $Y_0$ at large argument show that each fixed-order Bessel derivative in the scaled direction is at most logarithmic. Repeated integration by parts against the spectral phase gains $(\rho_T T)^{-1}$ per step.

When one or two signs are negative, remove $Z>T^{30\varepsilon}$ with a smooth transition up to $2T^{30\varepsilon}$ as in the strip argument of Lemma~\ref{lem:support-106}. On the removed part, the negative affine lengths are bounded below by a fixed inverse power of $T$ by the product formula and above by $O(T^{-1+10\varepsilon})$. On a cell of signed dyadic lengths, use the direction varying the shortest negative form and leaving the other one fixed if present. Such a direction exists because any two negative-form normals have determinant of magnitude one. Scale the direction by the shortest length $s$. The $Y_0$ phase derivative has size $\asymp Z$ and dominates the spectral derivative $O(Ts)=O(T^{10\varepsilon})$. Higher derivatives of the phase are $O_j(Z)$ and cutoff derivatives are $O_j(T^{10j\varepsilon})$, using the length cutoffs and $s/\rho_T\ll T^{10\varepsilon}$. This gives rapid decay by repeated integration by parts. The $K_0$ term and the Bessel asymptotic remainders are rapidly small by exponential decay or expansion to arbitrary order. With three negative signs the product gives $Z\ll T^{15\varepsilon}T^{.47}/\sqrt{D_+}\ll T^{15\varepsilon}$ on the stated range.

For each negative sign, also remove $|L_i|\le T^{-A_0}$ with a smooth transition. The affected $t$ area is $O(\rho_T T^{-A_0})$, and slicing gives the logarithmic majorant $L^2$ norm $O(\rho_T(1+\log T))$ on the square. The error in value is therefore $O(\rho_T^{3/2}T^{-A_0/2}(1+\log T))$ times a polynomial in $1+|\theta|$. Taking $A_0$ sufficiently large gives the desired accuracy.

At fixed $t$ and spectral variable, subdivide the remaining integrand by signed dyadic lengths of the negative forms. The list of possible scales, from a constant times $T^{-A_0}$ to $O(T^{-1+10\varepsilon})$, is independent of the moduli and yields only a power of $\log T$ many tuples. The shortest length $s$ confines $w$ to an interval of length $O(\lambda_s)$, with $\lambda_s=\min(T^\varepsilon,Ts)$, because the slope in $w$ has magnitude exactly $1/(3T)$. Translate and divide $w$ by $\lambda_s$ to obtain a fixed bounded support rectangle in the two coordinates. The sign coefficient is constant on the cell, and the positive-order derivatives of the logarithms of the affine lengths and of their cutoffs are bounded in the scaled coordinates. There $T^{-O(A_0)}\ll Z\ll T^{O(\varepsilon)}$. The order-zero Bessel bounds and their logarithmic derivatives through order four, combined with the scaled height, angular and box weights, give derivative bounds $O((1+|\theta|)^CT^{O(\varepsilon)})$.

Two integrations by parts in each coordinate give the pointwise Fourier bound for that cell
\[
 O\bigl((1+|\theta|)^C T^{O(\varepsilon)}\lambda_s
     (1+|\alpha|)^{-2}(1+\lambda_s|\beta|)^{-2}\bigr).
\]
Translation of the interval only contributes a unit phase. Summing over the fixed list of tuples, then integrating the bound against the absolute spectral amplitude and over the $t$ square of area $O(\rho_T^2)$, gives a common pointwise envelope. Under $\beta'=\lambda_s\beta$ the factor $\lambda_s$ cancels. Since $\lambda_s$ and its inverse are polynomial scales, the logarithmic weight is bounded by a constant times $(\log(2T)+\log(2+|\alpha|+|\beta'|))^4$. The resulting integral against the product of the two inverse-square factors is finite. Absorbing the logarithms and using $\rho_T^2=T^{-2+4\eta}$ gives the claimed norm. The smooth cell inversions hold pointwise and are absolutely integrable against the same envelope, so they also give pointwise inversion after spectral and $t$ integration.
\end{proof}

\section{Energy integrals at the extended bandwidths}\label{app:additional-cert}

We evaluate the energies of the two densities used for the degree-three bounds in Theorem~\ref{thm:main}. For a density $f$ supported on $J=[-1/2,1/2]$ and $b>0$, write
\[
 C_b(f)\coloneqq\frac1b\int_J f(v)^2\dd v
   +\iint_{J^2}\min(b|v-w|,1)f(v)f(w)\dd v\dd w.
\]
The autocorrelation reduces each energy to an integral in the difference of the two variables.

\subsection{The polynomial density}

\begin{lemma}\label{lem:support-71}
Let $f_*$ be the even probability density given on $J$ by
\[
 f_*(v)=\frac{9512517}{8000000}-\frac{2767839}{1000000}v^2
        +\frac{428673}{100000}v^4-\frac{167937}{31250}v^6
\]
and zero elsewhere. Then
\[
 1.18469796844<C_{1.3054}(f_*)<1.18469796845.
\]
The energy bound in Lemma~\ref{lem:extended-simple} and the count estimate in Lemma~\ref{lem:zero-reward-trim} give a lower limit for the simple critical-line proportion exceeding $.81530203155$.
\end{lemma}

\begin{proof}
Integrating the even polynomial on $J$ gives mass one. Dropping the positive quartic term and using $|v|\le1/2$ gives the positive lower bound
\[
 \frac{9512517}{8000000}-\frac{2767839}{4\cdot1000000}
 -\frac{167937}{64\cdot31250}>0.
\]
Put $A(t)=\int_{-1/2}^{1/2-t} f_*(v)f_*(v+t)\dd v$ for $0\le t\le1$. Write $A(t)=\sum_{j=0}^{13}a_jt^j$, so $a_0=\int_J f_*^2$. By symmetry the double integral in the energy is $2\int_0^1\min(bt,1)A(t)\dd t$. Splitting at $1/b$ gives, for $b\ge1$,
\[
 C_b(f_*)=\frac{a_0}{b}+2\sum_{j=0}^{13}a_j
    \left(\frac1{j+1}-\frac{b^{-j-1}}{(j+1)(j+2)}\right).
\]
For an explicit rational evaluation, write $f_*(v)=\sum_{m=0}^3 c_m v^{2m}$ on $J$. Expanding the factor $(v+t)^{2n}$ and integrating the resulting powers of $v$ gives the polynomial
\[
 A(t)=\sum_{m,n=0}^3 c_mc_n\sum_{k=0}^{2n}\binom{2n}{k}t^{2n-k}
  \frac{(1/2-t)^{2m+k+1}-(-1/2)^{2m+k+1}}{2m+k+1}.
\]
Extracting the coefficients $a_j$ and substituting $b=6527/5000$ in the energy formula gives the displayed interval by rational comparison. Its upper endpoint gives $2-C_{1.3054}(f_*)>.81530203155$.
\end{proof}

\subsection{The four-frequency density}

We evaluate the energy at $4/3$ exactly and use a Lipschitz bound to transfer the estimate to a slightly smaller bandwidth.

The comparisons can be made entirely with rational endpoints. Set $S_n(x)=\sum_{j=0}^{n-1}(-1)^j x^{2j+1}/(2j+1)$. Machin's identity follows from the tangent addition formula with the angles in the principal range. The alternating series bounds then give
\begin{equation}\label{eq:extended-pi-bounds}
 16S_{24}(1/5)-4S_{25}(1/239)<\pi<16S_{25}(1/5)-4S_{24}(1/239).
\end{equation}

\begin{lemma}\label{lem:support-222}
Let
\[
 f(v)=\bigl(1+.220\cos(2\pi v)-.035\cos(4\pi v)
              +.015\cos(6\pi v)-.008\cos(8\pi v)\bigr)\1_J(v)
\]
and $\mathcal G_f(t)=\int f(v)e^{-2\pi\ii vt}\dd v$. Then
\[
 C_{4/3}(f)=\frac{4824871}{4000000}-\frac{3954991}{16000000\pi^2}
                                  -\frac{59171023}{378000000\pi^3},
\]
and $1.17612391530910945490944<C_{4/3}(f)<1.17612391530910945490945$. In particular,
\[
 \frac{3.00046-(4/3)(.00207)-C_{4/3}(f)}{1.99633}>.9124624108693906043.
\]
\end{lemma}

\begin{proof}
For $0\le t\le1$, put $R_f(t)=\int_{-1/2}^{1/2-t} f(v)f(v+t)\dd v$. Use the exponential coefficients $\beta_{\mathrm{exp},0}=1$ and $\beta_{\mathrm{exp},j}=\beta_{\mathrm{exp},-j}=\beta_{\mathrm{cos},j}/2$ for $1\le j\le4$, with $\beta_{\mathrm{cos},j}$ as in \eqref{eq:fivecert-density}. In the product of the two exponential expansions, indices summing to zero contribute the interval length $1-t$ times the corresponding phase. Integrating the other terms and pairing the frequencies $j$ and $-j$ gives
\begin{align*}
 R_f(t)&=(1-t)\left(1+2\sum_{j=1}^4 \beta_{\mathrm{exp},j}^2\cos(2\pi jt)\right)
       +\frac1\pi\sum_{j=1}^4 b_{\mathrm{ac},j}\sin(2\pi jt),\\
 b_{\mathrm{ac},j}&=\sum_{\substack{-4\le k\le4\\k\ne-j}}
       \frac{2(-1)^{j+k+1}\beta_{\mathrm{exp},j} \beta_{\mathrm{exp},k}}{j+k}.
\end{align*}
The four $b_{\mathrm{ac},j}$, in order, are $421993/2000000$, $59857/4800000$, $19489/5600000$, and $1433/1050000$. Since $f$ has mass one, $2\int_0^1R_f(t)\dd t=1$. The energy at $b=4/3$ is therefore $R_f(0)/b+1+2\int_0^{1/b}(bt-1)R_f(t)\dd t$.

For $k=2\pi j$ and $a=1/b$, the integrals of $t^m\cos(kt)$ on $[0,a]$ for $m=0,1,2$ are, in order,
\[
 \frac{\sin(ka)}k,\qquad
 \frac{a\sin(ka)}k+\frac{\cos(ka)-1}{k^2},\qquad
 \frac{a^2\sin(ka)}k+\frac{2a\cos(ka)}{k^2}-\frac{2\sin(ka)}{k^3}.
\]
The integrals of $t^m\sin(kt)$ for $m=0,1$ are $(1-\cos(ka))/k$ and $-a\cos(ka)/k+\sin(ka)/k^2$. Substituting $a=3/4$ gives the exact formula for $C_{4/3}(f)$.

This expression increases as a function of positive $\pi$. Substitution of the two rational endpoints in \eqref{eq:extended-pi-bounds} gives the stated enclosure. Using its upper endpoint gives the exact rational comparison
\begin{multline*}
 3.00046-\tfrac43(.00207)-1.17612391530910945490945\\
       -(1.99633)(.9124624108693906043)=\frac{8331}{10^{24}}>0,
\end{multline*}
which proves the last inequality.
\end{proof}

\begin{lemma}\label{lem:support-249}
Let $f$ be the four-frequency density of Lemma~\ref{lem:support-222}, and let $C_a(f)$ be its energy at $a>0$. Put $B_{\rm ext}=4/3$, $b=B_{\rm ext}-1/(3\cdot10^{12})$, $q=.004520$, and $\mathfrak{d}=1.990735$. Then
\[
 \frac{3-bq-C_b(f)}{\mathfrak{d}}>.91315489908.
\]
\end{lemma}

\begin{proof}
The nonconstant coefficients have total absolute value $.278$, so $f$ is nonnegative. The four cosine terms integrate to zero, giving mass one, and orthogonality gives $\int f^2=1024957/10^6$. On $[5/4,B_{\rm ext}]$ the reciprocal term in $C_a(f)$ is Lipschitz with constant at most $(1024957/10^6)(5/4)^{-2}$. For the double integral, the function $a\mapsto\min(a|v-w|,1)$ is Lipschitz with constant at most $|v-w|\le1$ on the support. Integration against the probability density $f(v)f(w)$ gives constant at most one. Including the linear term $aq$ shows that $a\mapsto C_a(f)+aq$ is $2$-Lipschitz on this interval.

Lemma~\ref{lem:support-222} gives $C_{B_{\rm ext}}(f)<U=1.17612391530910945490945$. At $B_{\rm ext}$ the rational margin is
\[
 3-B_{\rm ext}q-U-\mathfrak{d}(.91315489908)=\frac{252004705433}{6\cdot10^{22}}
 >\frac{40000000000}{6\cdot10^{22}}=2(B_{\rm ext}-b).
\]
The Lipschitz bound keeps the margin positive at $b$, which gives the result.
\end{proof}
\section{The signed Maa\ss{} prime-pair block}\label{app:maass-pairs}
We evaluate the geometric term in the same-sign Kuznetsov formula after
summing over pairs of primes. The logarithmic term comes from the product of
the two prime means. The terms involving prime discrepancies save a power
of the spectral parameter.

Write $e(a)=\e^{2\pi\ii a}$ and $\log^+R_{\mathrm{tr}}=\max(0,\log R_{\mathrm{tr}})$. Fix
$0<\Delta<\tau\le1$, a small $\varepsilon_{\mathrm{tr}}>0$, a finite set of primes
$\mathcal P$, and an integer $r\ge1$ whose prime factors all belong to
$\mathcal P$. In the range $T^{2-\varepsilon_{\mathrm{tr}}}\le X\ll T^{2+\Delta}$ put
\[
 x\coloneqq p/X,\qquad y\coloneqq q/X,\qquad R_{\mathrm{tr}}\coloneqq X/T^2,
 \qquad V\coloneqq T^\tau,\qquad t\coloneqq\sigma Vv,\quad \sigma\in\{\pm1\}.
\]
Let $I\subset[-1,1]$ be the height interval and fix a smooth function
$0\le H\le1$ compactly supported in its interior. For $\vartheta\in\R$ define
\[
 \Theta\coloneqq 1+|\vartheta|,
 \qquad H_\vartheta(v)\coloneqq H(v)H\bigl(v+\vartheta/(2V\log T)\bigr).
\]
The smooth cutoff $\mathcal A(x,y)$ is supported on a fixed compact box in
$(0,\infty)^2$, with each fixed-order seminorm bounded by a power of $\Theta$.
Constants and exponents in such bounds may depend on the fixed data and the
seminorms in question. All estimates are uniform in $\vartheta$.

Let $h\in C_c^\infty((1,2))$ be nonnegative and nonzero, and let $h_e$ be
its even extension. Choose a fixed even compact neighborhood $\mathcal U_{\mathrm{Kuz}}$ of
$\supp h_e$ disjoint from zero. We use the
separation condition
\begin{equation}\label{eq:maass-pairs-1}
 \min_{\pm}|u\pm t/T|\ge\kappa>0
 \qquad(u\in \mathcal U_{\mathrm{Kuz}},\ v\in\supp H).
\end{equation}
For $\tau<1$ this holds for large $T$, since $|t/T|\le T^{\tau-1}$.
For $\tau=1$, choose the positive part of $\mathcal U_{\mathrm{Kuz}}$ compactly contained in
$(1,2)$ and use $|v|\le1$.

\subsection{The Kuznetsov formula with unit diagonal}
We normalize the trace so that the Kronecker term has coefficient one.
For a level-one Maa\ss{} cusp form $F$, write $\lambda_F(n)$ for its unitary
Hecke eigenvalues and set
$D_F\coloneqq L(1,F,\Ad)=L(1,F,\operatorname{Sym}^2F)$.
For the continuous spectrum put
$\eta_s(n)\coloneqq\sum_{ab=n}(a/b)^{\ii s}$.
The test function and diagonal factor are
\[
 \begin{aligned}
 H_T(s)&\coloneqq \frac{s^2+1/4}{T^2}\sqrt{\frac{T}{2\pi}}
   \int_{\R}\e^{-(T/2)(s/T-u)^2}\frac{h_e(u)}{u^2}\dd u,\\
 \Delta_T&\coloneqq\int_{\R}s\tanh(\pi s)H_T(s)\dd s.
 \end{aligned}
\]
For positive integers $m,n$, the exact identity is
\begin{equation}\label{eq:maass-pairs-2}
 \begin{aligned}
 &\frac{2\pi^2}{\Delta_T}
     \sum_F\frac{H_T(t_F)\lambda_F(m)\lambda_F(n)}{D_F}
  +\frac{\pi}{\Delta_T}
     \int_{\R}\frac{H_T(s)\eta_s(m)\eta_s(n)}{|\zeta(1+2\ii s)|^2}\dd s\\
 &\qquad=\delta_{m,n}
      +\sum_{c\ge1}\frac{\Kl_2(m,n;c)}{c}\mathcal J_T(4\pi\sqrt{mn}/c),\\
 &\mathcal J_T(z)\coloneqq\frac{2\pi\ii}{\Delta_T}
      \int_{\R}J_{2\ii s}(z)\frac{sH_T(s)}{\cosh(\pi s)}\dd s,\qquad
   \Kl_2(m,n;c)\coloneqq\sum_{a\bmod c}^{*}e\bigl((ma+n\bar a)/c\bigr).
 \end{aligned}
\end{equation}
The asterisk denotes the units, a singleton when $c=1$, and $\bar a$ denotes
the inverse. The sum over $F$ includes both reflection parities, and the
Eisenstein integral is retained in full.

For the normalization in \eqref{eq:maass-pairs-2}, divide the positive-sign
formula of Buttcane and Khan \cite[Lemma~3.2, \textup{(3.16)}]{ButKhan} by
$\Delta_T/(2\pi^2)$. In that formula the Bessel factor
$2\ii J_{2\ii s}(z)/\sinh(\pi s)$ is integrated against
$s\tanh(\pi s)\dd s$, and the Eisenstein coefficients are
$\eta_s(m)\eta_{-s}(n)=\eta_s(m)\eta_s(n)$. The test must be even and
holomorphic with decay $(1+|s|)^{-2-\varepsilon_{\mathrm{hol}}}$ in $|\Im s|<1/4+\varepsilon_{\mathrm{hol}}$ for
some $\varepsilon_{\mathrm{hol}}>0$. The Gaussian integral makes $H_T$ even, entire, and rapidly
decreasing on each fixed bounded strip. On the real line $H_T$ is
nonnegative and not identically zero, so $\Delta_T>0$. The polynomial factor
also gives $H_T(\pm\ii/2)=0$.

\begin{theorem}\label{thm:maass-signed-prime-block}
Under the hypotheses of Section~\ref{app:maass-pairs}, take $(m,n)=(r^2p,q)$
in the geometric sum in \eqref{eq:maass-pairs-2}. Sum over primes
$p,q\notin\mathcal P$, including $p=q$, with weight
\[
 \frac{\log p\log q}{\sqrt{pq}}\mathcal A(x,y)
 \int H_\vartheta(v)(x/y)^{-\ii t}\dd v.
\]
The result is
\[
 -\1_{r=1}\log^+R_{\mathrm{tr}}
   \left(\int H_\vartheta(v)\dd v\right)
   \left(\int\mathcal A(y,y)\frac{\dd y}{y}\right)+O(\Theta^C).
\]
\end{theorem}

\subsection{Prime discrepancies in residue classes}
We estimate the prime measure after subtracting its mean on the units. The
additive mean-square bound will control the term with two discrepancies.

\begin{lemma}
Fix $A_{\mathrm{range}}>0$ and a smooth function $\phi_0$ compactly supported in $(0,\infty)$.
For $c\le T^{A_{\mathrm{range}}}$ and $a$ a unit modulo $c$, define $E_a$ and $E_{c,\chi}$ by
\[
 \sum_{p\equiv a\bmod c}(\log p)\delta_{p/X}
   =\frac{X}{\varphi(c)}\,\dd x+\sqrt X\,E_a,
 \qquad E_{c,\chi}\coloneqq\sum_{a\bmod c}^{*}\chi(a)E_a.
\]
Uniformly for characters $\chi$ modulo $c$, real $\xi$, and $X$ in the stated
range,
\begin{equation}\label{eq:maass-pairs-3}
 |E_{c,\chi}(\phi_0(x)x^{\ii\xi})|\ll_{\phi_0,A_{\mathrm{range}}}\log^2(2T+|\xi|).
\end{equation}
For $P_c(k,\xi;\phi_0)\coloneqq\sum_{a\bmod c}^{*}
 e(ka/c)E_a(\phi_0(x)x^{\ii\xi})$, one has
\begin{equation}\label{eq:maass-pairs-4}
 \sum_{k\bmod c}|P_c(k,\xi;\phi_0)|^2\ll_{\phi_0,A_{\mathrm{range}}}c\log^4(2T+|\xi|).
\end{equation}
\end{lemma}

\begin{proof}
The zero-location input is \eqref{eq:dirichlet-strip} in
Theorem~\ref{thm:dirichlet}. If $\chi^*$ is the primitive character inducing
$\chi$, its conductor $f$ divides $c$. The theorem places all open-strip
zeros of $L(s,\chi^*)$ on the critical line, including for $f=1$ and with
no restriction on their ordinates. The argument uses no zero-location
hypothesis for the automorphic family.

First replace the prime weights by von Mangoldt weights. For each
$2\le j\ll\log(2X)$ there are $O_{\phi_0}(X^{1/j})$ possible bases of prime
powers on the support, each of weight $O(\log(2X))$. Their total contribution
is $O_{\phi_0}(\sqrt X\log^2(2X))$. Next replace $\chi$ by $\chi^*$. Only
powers of primes dividing $c$ can change, and the sum of weights at the
powers of each such prime is $O_{\phi_0}(\log(2X))$. The resulting error is
$O_{\phi_0}(\log(2c)\log(2X))$. The character sum in the mean is zero unless
$\chi$ is principal, which is equivalent to $f=1$.

Define $\Mel\phi_0(s)\coloneqq\int_0^\infty\phi_0(x)x^{s-1}\dd x$.
Mellin inversion expresses the primitive von Mangoldt sum as the integral of
$-(L'/L)(s,\chi^*)X^s\Mel\phi_0(s+\ii\xi)$ on $\Re s=2$, with measure
$\dd s/(2\pi\ii)$. Integration by parts in $\log x$ bounds the Mellin factor
by $O_{j,\phi_0}((1+|\Im s+\xi|)^{-j})$ on $-1/2\le\Re s\le2$. We shift
to $\Re s=-1/2$ by the primitive explicit-formula contour
\cite[Section~5.5]{IK}\cite[Section~9.1, proof of Lemma~9.1.1]{Helfgott}.
For primitive conductor $f\ge1$ and $U\ge1$, the count of zeros with
$|\Im\rho|\le U$ is $\frac{U}{\pi}\log(fU/(2\pi\e))$ with error at most
$\frac12\log(fU)+17.7$ \cite[\textup{(9.25)--(9.26)}]{Helfgott}. Taking
differences bounds the number in a unit interval about $U$ by
$O(\log(2f(2+|U|)))$, also for negative $U$ and bounded $|U|$.

This local count lets us take the horizontal edges at heights $U$ whose
distance from every zero ordinate is $\gg1/\log(2f(2+|U|))$. In the
partial fractions for the completed function, subtract the value at
$2+\ii U$. For zeros with $|\Im\rho-U|>1$ the difference is
$O((1+|\Im\rho-U|)^{-2})$, which is summable by the local count. Each nearby
term is bounded by the reciprocal of the distance to its ordinate. Thus
$L'/L=O(\log^2(2f(2+|U|)))$ on the horizontal edges, and the Mellin factor
makes their integrals tend to zero. On $\Re s=-1/2$, the functional equation,
Stirling's formula, and the absolutely convergent logarithmic derivative at
$1-s$ give $L'/L=O(\log(2f(2+|\Im s|)))$. The integral on the new line is
therefore $O_{\phi_0}(X^{-1/2}\log(2f(2+|\xi|)))$.

Equation~\eqref{eq:dirichlet-half-plane} excludes zeros on $\Re s=1$ at the
finite points covered by that assertion. The primitive functional equation
then excludes zeros on $\Re s=0$ except for the possible trivial zero at
$s=0$, whose residue contributes $O_{\phi_0}(1)$. When $f=1$ the pole at
$1$ gives exactly the subtracted mean. The nontrivial-zero residues have
total absolute value at most
\[
 C_{\phi_0}\sqrt X\sum_\rho (1+|\Im\rho+\xi|)^{-3}
 \ll_{\phi_0}\sqrt X\log(2f(2+|\xi|)).
\]
Here we used \eqref{eq:dirichlet-strip} for the factor $\sqrt X$ and the
local count for the sum. Dividing by $\sqrt X$ and restoring the original
prime weights proves \eqref{eq:maass-pairs-3}, since $c\le T^{A_{\mathrm{range}}}$ and $X$ is
of polynomial size in $T$.

Character Parseval gives the squared norm over the unit classes as
$\varphi(c)^{-1}\sum_\chi |E_{c,\chi}(\phi_0x^{\ii\xi})|^2$. Extend the
vector of unit-class discrepancies by zero to the other residue classes.
Additive Parseval multiplies its squared norm by $c$, which proves
\eqref{eq:maass-pairs-4}.
\end{proof}

\subsection{The Kuznetsov transform}\label{subsec:maass-bessel}
We truncate the modulus sum and separate the two oscillations of the
Bessel transform. The amplitudes must be controlled under differentiation,
whereas a pointwise bound suffices for the rapidly decreasing remainder.

\begin{lemma}
Fix a sufficiently small $\varepsilon>0$, and write $D\coloneqq X/c$ and
$z\coloneqq4\pi rD\sqrt{xy}$. The geometric sum in
Theorem~\ref{thm:maass-signed-prime-block} may be restricted to
$1\le c\le C_0R_{\mathrm{tr}}T^\varepsilon$ for a fixed $C_0$, with error
$O_N(\Theta^C T^{-N})$ for each fixed $N$. On this range
$D\gg T^{2-\varepsilon}$. There is an even, nonnegative smooth function
$\rho_{\mathrm{Kuz},T}$ supported in $\mathcal U_{\mathrm{Kuz}}$, of mass one and with uniformly bounded
fixed-order seminorms. With $L_D\coloneqq1+T^2/D$, one has
\begin{equation}\label{eq:maass-pairs-5}
 \begin{aligned}
 \mathcal J_T(z)
   &=2\sqrt{2\pi/z}\,\Re\{\e^{\ii(z+\pi/4)}B_T(z)\}+O_N(T^{-N}),\\
 B_T(z)&=\int\rho_{\mathrm{Kuz},T}(u)\e^{-2\ii T^2u^2/z}\dd u+b_T(z),
 \end{aligned}
\end{equation}
and
\begin{equation}\label{eq:maass-pairs-6}
 |(z\partial_z)^j B_T(z)|\ll_j L_D^j,
 \qquad |(z\partial_z)^j b_T(z)|\ll_j T^{-2}L_D^j.
\end{equation}
The error in \eqref{eq:maass-pairs-5} is pointwise.
\end{lemma}

\begin{proof}
Put $a_T(u)\coloneqq u\tanh(\pi Tu)H_T(Tu)$, so that
$\Delta_T=T^2\int a_T(u)\dd u$. The Gaussian approximate identity gives
$\int a_T(u)\dd u\to\int |u|h_e(u)\dd u>0$. Moving derivatives from the
Gaussian onto $h_e(u)/u^2$ in the convolution gives uniform fixed-order
Schwartz seminorms for $H_T(Tu)$. At a fixed positive distance from
$\supp h_e$, all its weighted derivatives decay faster than any power
of $T$. These properties also hold for $a_T$: outside a neighborhood of
zero the positive-order derivatives of $\tanh(\pi Tu)$ decay
exponentially, while near zero Gaussian decay absorbs the powers of $T$
from those derivatives. In particular $a_T^{(j)}(0)=O_{j,N}(T^{-N})$ for
each fixed $j,N$.

Use the Fourier transform $\widehat g(w)=\int g(u)e(-uw)\dd u$. Subtracting
the two orders in \cite[\textup{(10.9.8)}]{DLMF} gives, for real $s$,
\[
 \frac{J_{2\ii s}(z)-J_{-2\ii s}(z)}{\cosh(\pi s)}
 =-\frac{2\ii}{\pi}\tanh(\pi s)
    \int_{\R}\cos(z\cosh b)\e^{2\ii sb}\dd b.
\]
The integral over $|b|>b_{\max}\ge1$ is $O((1+|s|)/(z\sinh b_{\max}))$ by integration
by parts in the phases $\e^{\pm\ii z\cosh b}$. This bound and the Gaussian
decay justify inserting the identity into \eqref{eq:maass-pairs-2}.
Since $H_T$ is even and the factor $s/\cosh(\pi s)$ is odd, we may replace
$J_{2\ii s}$ there by half the difference. Rescaling $s=Tu$ and
$b=\pi w/T$, and using evenness of $a_T$, yields
\begin{equation}\label{eq:maass-pairs-7}
 \mathcal J_T(z)=\frac{2\pi}{T\int a_T(u)\dd u}
   \int\widehat a_T(w)\cos(z\cosh(\pi w/T))\dd w.
\end{equation}
In particular $\mathcal J_T(z)\ll T^{-1}$ for all $z>0$.

For fixed $0<\delta<1$ and $z\le T^{2-\delta}$ the transform is
$O_N(T^{-N})$. Indeed, the part with $|w|>T^{\delta/4}$ is rapidly small
by Schwartz decay, and on the remaining range
$z(\cosh(\pi w/T)-1)=O(T^{-\delta/2})$. Factor out $\e^{\pm\ii z}$ and
Taylor-expand the two exponentials in $z(\cosh(\pi w/T)-1)$. In each of
the finitely many terms, expand $(\cosh(\pi w/T)-1)^j$ into a polynomial
in $w/T$ to an order high enough to absorb $z^j\le T^{2j}$. The two
truncation orders can be chosen in that order to make both remainders
$O_N(T^{-N})$. Extend the polynomial moments to the whole line by
Schwartz decay. Each remaining moment is rapidly small because
$\int w^j\widehat a_T(w)\dd w=(2\pi\ii)^{-j}a_T^{(j)}(0)$.

To sum over the moduli for which $0<z<1$, we also need decay as
$z\to0$. Shift the original Bessel integral to $\Im s=-1$. The only
crossed pole of the integrand can be at $-\ii/2$, where $H_T$ vanishes.
On the new line put $s_0=\Re s$. After extracting
$(z/2)^{2+2\ii s_0}/\Gamma(3+2\ii s_0)$, the Bessel series is bounded by
$\sum_{j\ge0}4^{-j}/j!$. Stirling's formula cancels the exponential growth
of the reciprocal gamma against $1/\cosh(\pi s)$, leaving polynomial
growth in $|s_0|$. The corresponding bounds on the vertical edges and the
Gaussian decay justify the shift and give $O(T^C z^2)$. Taking the
geometric mean of this bound with weight $1/4$ and the rapid bound with
weight $3/4$ gives $O_N(T^{-N}z^{3/2})$.

Choose $C_0\ge4\pi r\max\sqrt{xy}$ on the support. If
$c>C_0R_{\mathrm{tr}}T^\varepsilon$, then $z\le T^{2-\varepsilon}$. For each pair of primes
there are only $O(X)$ moduli with $z\ge1$, and the bounds for $z<1$ are
summable by comparison with $(X/c)^{3/2}$. The inequality $|\Kl_2(m,n;c)|\le c$
and the polynomial bound for the total prime weight prove the truncation,
also when the retained range is empty. For large $T$, each retained modulus
is smaller than every supported prime, since those primes are of order
$X$. Those primes also lie outside the fixed set $\mathcal P$.

We now evaluate \eqref{eq:maass-pairs-7} on the retained range. Insert an
even smooth cutoff in $w/T$, supported on $|w|\le T/4$ and equal to one
for $|w|\le T/8$. The discarded part is rapidly small in value by
Schwartz decay. Set $l=(2T/\pi)\sinh(\pi w/(2T))$, so the phase becomes
$z\cosh(\pi w/T)=z+Al^2$, where $A=\pi^2z/(2T^2)>0$. After the change of
variables the amplitude is $\widehat a_T(l)+g_T(l)$, with
$g_T=O(T^{-2})$ in each fixed Schwartz seminorm. To see this, expand
$w=(2T/\pi)\operatorname{arsinh}(\pi l/(2T))$ on the cutoff. There $w$
and $l$ are comparable, $w-l=O(l^3/T^2)$, and the derivatives of the
difference and of the Jacobian error are $T^{-2}$ times fixed polynomial
weights. The mean-value theorem and the decay of $\widehat a_T$ and its
derivatives give the asserted seminorm bounds, including where the cutoff
varies.

The regularized Gaussian integral gives
\begin{equation}\label{eq:maass-pairs-8}
 \int\widehat g(l)\e^{\ii Al^2}\dd l
 =\sqrt{\pi/A}\,\e^{\ii\pi/4}\int g(u)\e^{-\ii\pi^2u^2/A}\dd u.
\end{equation}
Apply this identity to $a_T$ and to the inverse Fourier transform of
$g_T$. The prefactor in \eqref{eq:maass-pairs-7}, multiplied by
$\sqrt{\pi/A}$, becomes $2\sqrt{2\pi/z}/\int a_T(u)\dd u$. The logarithmic
derivatives of the amplitude act only on $\e^{-2\ii T^2u^2/z}$, so the
contribution of $g_T$ after $j$ such derivatives is
$O_j(T^{-2}(1+T^2/z)^j)$ by the Schwartz bounds. Multiply $a_T$ by a
nonnegative even cutoff supported in the interior of $\mathcal U_{\mathrm{Kuz}}$ and equal to
one near $\supp h_e$, then normalize its mass to obtain $\rho_{\mathrm{Kuz},T}$.
Replacing the normalized $a_T$ by $\rho_{\mathrm{Kuz},T}$ changes the amplitude after
$j$ logarithmic derivatives by $O_{N,j}(T^{-N}(1+T^2/z)^j)$. Since
$z\asymp D$ on the box, this proves \eqref{eq:maass-pairs-5} and
\eqref{eq:maass-pairs-6}, with the negative quadratic phase and the
positive $\pi/4$ phase as stated.
\end{proof}

\subsection{The term with two prime discrepancies}\label{subsec:maass-double}
We bound the term with two discrepancies by combining an oscillatory
operator norm with additive Parseval. The height average localizes the
kernel near $x=y$, which limits the logarithmic frequencies needed in the
Parseval estimate.

\begin{lemma}
In the range of Subsection~\ref{subsec:maass-bessel}, the contribution
with both prime measures replaced by $\sqrt X E_a$ is
$O(\Theta^C T^{\Delta-\tau+C_*\varepsilon})$ for a fixed $C_*$ independent of
small $\varepsilon$.
\end{lemma}

\begin{proof}
The two signed exponentials in \eqref{eq:maass-pairs-5} each have
coefficient $\sqrt{2\pi/z}$. For their amplitudes write $B_+=B_T$ and
$B_-=\overline{B_T}$. The real part in \eqref{eq:maass-pairs-5} applies
only to the Bessel factor, since $\mathcal A$ may be complex. For sign
$\sigma_{\mathrm{M}}=\pm1$ and a unit $a_0\bmod c$ in the Kloosterman sum, put
\[
 \begin{aligned}
 k_1&\coloneqq r^2a_0+\sigma_{\mathrm{M}} r,\qquad k_2\coloneqq\bar a_0+\sigma_{\mathrm{M}} r,\\
 U_{c,\sigma_{\mathrm{M}}}(x,y)&\coloneqq
 \frac{\mathcal A(x,y)}{\sqrt{xy}}
 \sqrt{\frac{2\pi}{4\pi r\sqrt{xy}}}\,
 \e^{\ii\sigma_{\mathrm{M}}\pi/4}B_{\sigma_{\mathrm{M}}}(4\pi rD\sqrt{xy}).
 \end{aligned}
\]
The additive frequencies $k_1,k_2$ result from writing
$2r\sqrt{pq}=r(p+q)-r(\sqrt p-\sqrt q)^2$. As $a_0$ ranges over the units,
a frequency $k_1$ occurs at most $(r^2,c)\le r^2$ times and a frequency
$k_2$ at most once. By \eqref{eq:maass-pairs-6} and the chain rule,
$U_{c,\sigma_{\mathrm{M}}}$ has $C^j$ norms $O_j(\Theta^{C_j}L_D^j)$ in the smooth
coordinates on the fixed box used below. The kernel that remains after
extracting the additive frequencies is
\begin{equation}\label{eq:maass-pairs-9}
 K_c(x,y)=U_{c,\sigma_{\mathrm{M}}}(x,y)\e^{-2\pi\ii\sigma_{\mathrm{M}} rD(\sqrt x-\sqrt y)^2}
    \int H_\vartheta(v)\e^{-\ii t(\log x-\log y)}\dd v.
\end{equation}
We discard the rapid error in \eqref{eq:maass-pairs-5} before expanding
the prime measures, since the number of terms and their weighted
magnitudes in the original prime sum are polynomially bounded. For the
term with two discrepancies, the two factors $\sqrt X$ cancel the factor
$X$ in $\sqrt{pq}=X\sqrt{xy}$. The remaining prefactor is
$1/(c\sqrt D)$.

In Lebesgue measure in the variables $\alpha=\log x$ and $\beta=\log y$,
the operator with kernel \eqref{eq:maass-pairs-9} has norm
$O(\Theta^C T^{C_*\varepsilon}D^{-1/2})$. At fixed $v$ the height factors are
unitary modulations in the two variables. Changing to $s=\sqrt x$ and
$s'=\sqrt y$ adds bounded smooth Jacobian factors on the box. After
removing the pure-square phases by modulation, Plancherel gives the
bound $O_r(D^{-1/2})$ for the kernel $\e^{4\pi\ii\sigma_{\mathrm{M}} rDss'}$. To insert
the amplitude and Jacobian factors, express their product by its
ordinary two-variable Fourier integral. Each Fourier mode acts by a
unitary modulation on each side of the operator. The Fourier $L^1$ norm
is bounded by finitely many compact-support seminorms, by applying
$(1-\partial_s^2-\partial_{s'}^2)^2$. These seminorms are bounded by
$\Theta^C T^{C_*\varepsilon}$ since $L_D\ll T^\varepsilon$. Integration in $v$
preserves the bound because $\|H_\vartheta\|_1\ll1$.

Both logarithmic Fourier frequencies may be restricted to $[-V_{\mathrm{Kuz}},V_{\mathrm{Kuz}}]$,
where $S_*\coloneqq D/V+V$ and $V_{\mathrm{Kuz}}\coloneqq T^{4\varepsilon}S_*$. First insert
a smooth cutoff equal to one for $|\alpha-\beta|\le T^\varepsilon/V$ and
zero for $|\alpha-\beta|\ge2T^\varepsilon/V$. On the omitted part, repeated
integration by parts in $v$ makes the kernel arbitrarily small pointwise,
since all fixed derivatives of $H_\vartheta$ are uniformly bounded. The
cutoff prime measures and their discrepancies have polynomially bounded
total variation directly from their definitions. Thus the omitted part
is also rapidly small after pairing with the measures. On the fixed box
its Hilbert--Schmidt norm is rapidly small, so the cutoff preserves the
operator bound.

On the strip, the first derivatives of the geometric phase are
$O(DT^\varepsilon/V)$, while the higher derivatives are $O_j(D)$. The
inequality $D\le S_*^2$ bounds the latter by $S_*^j$ in orders $j\ge2$.
The derivatives of the strip cutoff and the height factor are
$O_j(V^j)$, and those of the amplitude are $O_j(\Theta^{C_j}L_D^j)$.
The product rule therefore bounds each derivative of total order $j$
of the cut kernel by $O_j(\Theta^{C_j}(T^\varepsilon S_*)^j)$. Integrating
by parts $j>2$ times in the variable of larger Fourier frequency gives
an $L^1$ tail outside the frequency box of size
$O_j(\Theta^{C_j}V_{\mathrm{Kuz}}^2T^{-3j\varepsilon})$. As $V_{\mathrm{Kuz}}$ is polynomial in $T$, we
can take $j$ large enough to absorb the total variations of the measures
and the number of moduli and still obtain any prescribed power saving.
The transformed operator is a composition with unitary Fourier
transforms, up to reflections. Restricting to the frequency box amounts
to applying orthogonal projections on the two sides, so the norm cannot
increase.

Choose fixed smooth cutoffs $\phi_0$ equal to one on the projections of
the kernel support. Fourier inversion paired with the two cutoff
measures gives $P_c(k_i,\xi;\phi_0)$ for each $a_0$, up to the sign of
$\xi$. By the frequency multiplicity bounds and
\eqref{eq:maass-pairs-4}, for either $i$ the sum over $a_0$ of the squared
$L^2([-V_{\mathrm{Kuz}},V_{\mathrm{Kuz}}])$ norms is $O_r(cV_{\mathrm{Kuz}}\log^4(2T+V_{\mathrm{Kuz}}))$. Apply the operator norm to
each pair and Cauchy--Schwarz to the sum over $a_0$. After absorbing the
logarithms into the fixed exponent of $T^\varepsilon$, the bound per
modulus is
\[
 \ll\Theta^C T^{C_*\varepsilon}\frac{1}{c\sqrt D}\,D^{-1/2}cV_{\mathrm{Kuz}}
 \ll\Theta^C T^{C_*'\varepsilon}(V^{-1}+V/D).
\]
Since $V^2\le T^2$ and $D\gg T^{2-\varepsilon}$, we have
$V/D\ll T^\varepsilon/V$. Summing over at most $C_0R_{\mathrm{tr}}T^\varepsilon$ moduli
and using $R_{\mathrm{tr}}\ll T^\Delta$ gives the claimed bound.
\end{proof}

\subsection{Stationary phase and the single-mean terms}\label{subsec:maass-single-means}
We first integrate the kernel against a mean in one variable. The
stationary point is close to $x=y$, but its displacement contributes a
phase that must be retained when evaluating the product of means.

\begin{lemma}
Let $D\gg T^{2-\varepsilon}$, $|t|\le V\le T$, and $\sigma_{\mathrm{M}}=\pm1$. Suppose
$U$ is supported on the fixed positive box and has $C^j$ norms
$O_j(\Theta^{C_j}L_D^j)$. Set
\[
 Y(y)\coloneqq\int U(x,y)\e^{\ii F_{\sigma_{\mathrm{M}}}(w;y,t)}\dd x,
 \qquad w\coloneqq\sqrt{x/y}-1,\qquad
 F_{\sigma_{\mathrm{M}}}(w;y,t)\coloneqq-\sigma_{\mathrm{M}} 2\pi rDyw^2-2t\log(1+w).
\]
Then $Y$ is supported on a fixed compact $y$ interval and satisfies
$\|Y\|_{C^j}\ll_j D^{-1/2}\Theta^{C_j}T^{O_j(\varepsilon)}$. Its leading
value is
\begin{equation}\label{eq:maass-pairs-10}
 \begin{aligned}
 Y(y)&=\sqrt{\frac{2y}{rD}}\,\e^{-\ii\sigma_{\mathrm{M}}\pi/4}
       \e^{\ii\sigma_{\mathrm{M}} t^2/(2\pi rDy)}U(y,y)\\
     &\qquad+O\bigl(D^{-1/2}\Theta^C T^{-1+O(\varepsilon)}\bigr).
 \end{aligned}
\end{equation}
Interchanging $x$ and $y$ gives the same derivative bound, with $t$
replaced by $-t$ in the calculation.
\end{lemma}

\begin{proof}
The stationary equation is $w(1+w)=-\sigma_{\mathrm{M}} t/(2\pi rDy)$. Only the root
near zero can lie on the relevant compact subset of $w>-1$, since the
other root tends to $-1$. Uniformly on the fixed positive $y$ interval,
\[
 \begin{aligned}
 w_0&=-\sigma_{\mathrm{M}} t/(2\pi rDy)+O((t/D)^2),\\
 F_{\sigma_{\mathrm{M}}}''(w_0;y,t)&=-\sigma_{\mathrm{M}} 4\pi rDy+O(|t|),\\
 F_0\coloneqq F_{\sigma_{\mathrm{M}}}(w_0;y,t)&=\sigma_{\mathrm{M}} t^2/(2\pi rDy)+O(|t|^3/D^2).
 \end{aligned}
\]
The last line follows by inserting the expansion of $w_0$ into the
quadratic and logarithmic terms. Expanding
$w_0=(-1+\sqrt{1-4\sigma_{\mathrm{M}} t/(2\pi rDy)})/2$ in $t/(Dy)$ gives the same error
bounds after any fixed number of $y$ derivatives. In particular,
$\partial_y^j F_0=O_j(t^2/D)$.

Choose a fixed cutoff in $w$ near zero, equal to one on a neighborhood
of $w_0$. In the part away from that neighborhood, $|F_{\sigma_{\mathrm{M}}}'|\gg D$.
Integrating by parts $n$ times gives a factor $D^{-n}$ and introduces
amplitude derivatives. After $j$ derivatives in $y$, the phase factors
contribute at most $D^j$ and the amplitude derivatives contribute at
most $O_{n,j}(\Theta^{C_{n,j}}L_D^{n+j})$. Taking $n$ large makes this
part negligible to the required order.

Near $w_0$ use the coordinate
\[
 s=\sgn(w-w_0)\sqrt{\frac{F_0-F_{\sigma_{\mathrm{M}}}(w;y,t)}{\sigma_{\mathrm{M}} 2\pi rDy}}.
\]
Taylor's formula with integral remainder writes $s$ as $w-w_0$ times
a positive smooth factor. The square of this factor differs from one
by $O(|t|/D)$ with all fixed derivatives on the neighborhood, as follows
by dividing the contribution of the logarithm to $F_{\sigma_{\mathrm{M}}}''$ by
$\sigma_{\mathrm{M}} 2\pi rDy$. Thus the change of variable and its inverse have bounded
fixed derivatives, also in $y$. Include the Jacobian $2y(1+w)\dd w/\dd s$
in the smooth compactly supported amplitude $g_y(s)$. Fourier inversion
and the regularized Gaussian integral give
\[
 \int g_y(s)\e^{-\ii\sigma_{\mathrm{M}} 2\pi rDy s^2}\dd s
 =\frac{\e^{-\ii\sigma_{\mathrm{M}}\pi/4}}{\sqrt{2rDy}}
   \int\widehat g_y(\xi)\e^{\ii\sigma_{\mathrm{M}}\pi\xi^2/(2rDy)}\dd\xi.
\]
The last integral equals $g_y(0)$ with error at most a constant times
$D^{-1}\int(1+|\xi|)^2|\widehat g_y(\xi)|\dd\xi$. The weighted Fourier
norm is controlled by finitely many compact-support seminorms of $U$.
Differentiation in $y$ of the exponential on the right requires only
finitely many further Fourier moments, since the derivatives of
$1/(Dy)$ are $O_j(D^{-1})$. Restoring the factor $\e^{\ii F_0}$ increases the bound after $j$
derivatives by a factor $O_j((1+t^2/D)^j)$. These estimates imply the
stated $C^j$ bound because $t^2/D\ll T^\varepsilon$ and $L_D\ll T^\varepsilon$.

At $s=0$ we have
$g_y(0)=2y(1+w_0)(\dd w/\dd s)(0)U(y(1+w_0)^2,y)$, where
$(\dd w/\dd s)(0)=1+O(|t|/D)$. Replacing $g_y(0)$ by $2yU(y,y)$ changes its value by
$O(\Theta^C L_D|t|/D)$ in absolute value. Replacing $F_0$ in the
exponential by its leading term adds an error bounded by
$O(|t|^3/D^2)$ times the zero-order amplitude bound, after extracting
$D^{-1/2}$. Now $|t|/D\ll T^{-1+\varepsilon}$ and
$|t|^3/D^2\ll T^{-1+2\varepsilon}$. The Fourier remainder is smaller, since
$D^{-1}\ll T^{-2+\varepsilon}$ and the required seminorms grow by at most
fixed powers of $L_D$. This proves \eqref{eq:maass-pairs-10} with an
absolute error, so it also holds at zeros of $U(y,y)$. If the cutoff of
the amplitude misses the saddle, then $g_y(0)=0$ and the same bounds
off the saddle apply. Swapping $x,y$ reverses the sign of the logarithmic
phase without changing the quadratic phase.
\end{proof}

\begin{lemma}
In the geometric block of \eqref{eq:maass-pairs-2}, with signed kernel
\eqref{eq:maass-pairs-9}, the two terms with one mean and one discrepancy
are together $O(\Theta^C T^{\Delta-1+C_*\varepsilon})$ for a fixed $C_*$.
\end{lemma}

\begin{proof}
The mean in a variable of additive frequency $k$ contributes the
normalized Ramanujan sum
\[
 \mathcal R_c(k)\coloneqq\frac{1}{\varphi(c)}\sum_{b\bmod c}^{*}e(kb/c)
 =\frac{\mu_{\mathrm{Mob}}(c/(c,k))}{\varphi(c/(c,k))}.
\]
For the equality, factor the sum into prime powers by the Chinese
remainder theorem. At a prime power, subtract the nonunits from the
complete additive sum. The resulting normalized values are
$1,-1/(\ell-1),0$ when the additive character has order $1,\ell,\ell^j$
with $j>1$, respectively. In particular
$|\mathcal R_c(k)|\le(c,k)/\varphi(c)$, since
$\varphi(c)/\varphi(c/(c,k))\le(c,k)$ prime power by prime power.
Using $n=\sum_{j\mid n}\varphi(j)$, we have
\[
 \sum_{k\bmod c}(c,k)=\sum_{j\mid c}\varphi(j)c/j\le c\sum_{j\mid c}1.
\]
It follows from this identity and the multiplicity bounds for $k_i$
that $\sum_{a_0}^{*}|\mathcal R_c(k_i)|\ll_{r,\varepsilon_{\mathrm{mod}}}c^{\varepsilon_{\mathrm{mod}}}$ for every
$\varepsilon_{\mathrm{mod}}>0$. Indeed, $c/\varphi(c)$ is bounded by the divisor count, which
is $O_\delta(c^\delta)$ for any $\delta>0$. In the prime-power product
for the divisor count, use $j+1\le 2^j\le\ell^{\delta j}$ at large primes
and bound $(j+1)\ell^{-\delta j}$ uniformly in $j$ at the finitely many
remaining primes. Taking $\varepsilon_{\mathrm{mod}}$ proportional to $\varepsilon$ gives a
bound $T^{O(\varepsilon)}$ for the sum of absolute Ramanujan coefficients
on the retained range.

The prefactor for one mean is $\sqrt X/(c\sqrt D)$ times the Ramanujan
coefficient in that variable. At fixed $v$, integrate in the mean
variable with amplitude $U=U_{c,\sigma_{\mathrm{M}}}$. The preceding derivative bounds
imply that the Fourier transform in the remaining logarithmic variable
has $L^1$ norm $\ll D^{-1/2}\Theta^C T^{O(\varepsilon)}$, even with weight
$\log^2(2T+|\xi|)$. Indeed, finitely many integrations by parts give
integrable decay on the fixed compact support, and a power of
$\log T$ is absorbed into $T^{O(\varepsilon)}$. By
\eqref{eq:maass-pairs-4}, each additive discrepancy is bounded by
$O(\sqrt c\log^2(2T+|\xi|))$. Fourier inversion with a fixed cutoff,
the absolute Ramanujan sum bound, and integration against $H_\vartheta$
give the bound per modulus
\[
 \ll \Theta^C T^{C_*\varepsilon}
    \frac{\sqrt X}{c\sqrt D}\frac{\sqrt c}{\sqrt D}
  =\Theta^C T^{C_*\varepsilon}\sqrt{c/X}.
\]
Summing over $c\le C_0R_{\mathrm{tr}}T^\varepsilon$ gives
$O(\Theta^C T^{C_*'\varepsilon}R_{\mathrm{tr}}^{3/2}/\sqrt X)
 =O(\Theta^C T^{C_*'\varepsilon}R_{\mathrm{tr}}/T)$. The derivative bound also holds
when the mean is in the other variable, so the same estimate applies
to that term. Use $R_{\mathrm{tr}}\ll T^\Delta$ to conclude.
\end{proof}

\subsection{The product of means}\label{subsec:maass-two-means}
We now evaluate the product of the two prime means. Both Bessel signs
have the same arithmetic coefficient, and their phases combine into a
cosine transform of a density supported away from zero.

\begin{lemma}
With the hypotheses and notation of \eqref{eq:maass-pairs-9}, the product
of means equals
\begin{equation}\label{eq:maass-pairs-11}
 \frac{2}{r}\sum_{c\ge1}m_r(c)\mathcal I_r(c/R_{\mathrm{tr}}),\qquad
 m_r(c)\coloneqq\sum_{a_0\bmod c}^{*}
    \mathcal R_c(r^2a_0+r)\mathcal R_c(\bar a_0+r),
\end{equation}
up to $O(\Theta^C T^{\Delta-1+C_*\varepsilon})$ and a rapidly small error.
Here
\begin{equation}\label{eq:maass-pairs-12}
 \mathcal I_r(z)\coloneqq\iiint\rho_{\mathrm{Kuz},T}(u)H_\vartheta(v)\mathcal A(y,y)
    \cos\left(z\frac{-2u^2+2(t/T)^2}{4\pi r y}\right)
    \frac{\dd y}{y}\dd v\dd u.
\end{equation}
The function $\mathcal I_r$ is even and Schwartz, with each fixed-order
seminorm $O(\Theta^C)$, and $\int_0^\infty\mathcal I_r(z)\dd z=0$.
\end{lemma}

\begin{proof}
The change $a_0\mapsto-a_0$ and the evenness of $\mathcal R_c$ identify
the coefficients for the two signs. The function $m_r$ is multiplicative:
the units factor by the Chinese remainder theorem, and multiplication
of an argument by a local unit preserves the local Ramanujan sum. At
prime powers the coefficients are
\begin{equation}\label{eq:maass-pairs-13}
 m_r(\ell^j)=\begin{cases}
 1+(\ell-2)/(\ell-1)^2 & \ell\nmid r,\ j=1,\\
 1+1/(\ell-1) & \ell\nmid r,\ j\ge2,\\
 -\1_{j=1} & \ell\mid r.
 \end{cases}
\end{equation}
For $\ell\nmid r$, the two arguments are $r(ra_0+1)$ and
$\bar a_0(1+ra_0)$, so they have the same gcd with $\ell^j$. When $j=1$
the class $-1/r$ contributes one and the other $\ell-2$ unit classes each
contribute $1/(\ell-1)^2$. When $j\ge2$ the only nonzero contributions
come from lifts of $-1/r\bmod\ell^{j-1}$. The one lift solving the congruence
modulo $\ell^j$ contributes one, and each of the other $\ell-1$ lifts
contributes $1/(\ell-1)^2$. For $\ell\mid r$, the first argument is
divisible by $\ell$ and the second is a unit. The product is then
$-1/(\ell-1)$ on each unit when $j=1$, and is zero when $j>1$. These local
values and $m_r(1)=1$ give $|m_r(c)|\ll_{r,\varepsilon_{\mathrm{mod}}}c^{\varepsilon_{\mathrm{mod}}}$ for any $\varepsilon_{\mathrm{mod}}>0$:
each local factor has absolute value at most $2$, and $2\le\ell^{\varepsilon_{\mathrm{mod}}}$
except at finitely many primes.

The two means supply a prefactor $X/(c\sqrt D)$ in front of the signed
kernel \eqref{eq:maass-pairs-9} and its Ramanujan coefficient. Apply
\eqref{eq:maass-pairs-10} with $U=U_{c,\sigma_{\mathrm{M}}}$ at fixed $v$, then integrate
in $v$ and $y$. At $x=y$, the stationary factor is
$\sqrt{2y/(rD)}\e^{-\ii\sigma_{\mathrm{M}}\pi/4}$, so $\e^{-\ii\sigma_{\mathrm{M}}\pi/4}$ cancels
$\e^{\ii\sigma_{\mathrm{M}}\pi/4}$ in $U_{c,\sigma_{\mathrm{M}}}$. After dropping $b_T$ by
\eqref{eq:maass-pairs-6}, the phase for sign $\sigma_{\mathrm{M}}$ is
$\sigma_{\mathrm{M}}(-2T^2u^2/(4\pi rDy)+t^2/(2\pi rDy))$. The coefficient per sign,
with the cutoffs, arithmetic coefficient, and spectral density omitted,
is
\[
 \frac{X}{cy}\sqrt{\frac{2\pi}{4\pi rDy}}\sqrt{\frac{2y}{rD}}
 =\frac{1}{ry}.
\]
Since $T^2/D=c/R_{\mathrm{tr}}$, the sum of the two exponentials gives $2/(ry)$ times
the cosine in \eqref{eq:maass-pairs-12} at $z=c/R_{\mathrm{tr}}$. Multiplication by
$X/(c\sqrt D)$ leaves an absolute stationary error
$O(\Theta^C T^{-1+O(\varepsilon)})$, since $X/(cD)=1$. The discarded $b_T$
contributes $O(\Theta^C T^{-2})$ on the same scale. Summing these errors
against $|m_r(c)|\ll T^{O(\varepsilon)}$ on the retained range gives
$O(\Theta^C T^{\Delta-1+C_*\varepsilon})$.

For fixed $y,v$ and separately on the positive and negative branches
of $u$, change variables to $q_{\mathrm{ph}}=(-2u^2+2(t/T)^2)/(4\pi ry)$. The
$u$ derivative is bounded away from zero on $\mathcal U_{\mathrm{Kuz}}$, and the inverse has
bounded fixed derivatives. By \eqref{eq:maass-pairs-1},
$|u^2-(t/T)^2|\ge\kappa^2$. Choose the interval for each branch so that
$\rho_{\mathrm{Kuz},T}$ vanishes near its endpoints. The transformed density thus
extends smoothly by zero, has fixed compact support away from zero,
and has each fixed-order seminorm bounded by a power of $\Theta$.
Integration over the fixed compact $v,y$ ranges preserves these
properties. Integration by parts in $q_{\mathrm{ph}}$ now gives the Schwartz
bounds for the cosine transform, and Fourier inversion at zero gives
$\int_{\R}\mathcal I_r(z)\dd z=0$. Since the transform is even, the
integral over the positive half-line also vanishes.

To extend \eqref{eq:maass-pairs-11} to all moduli, apply
$|\mathcal I_r(c/R_{\mathrm{tr}})|\ll_N\Theta^{C_N}(1+c/R_{\mathrm{tr}})^{-N}$ for
$c>C_0R_{\mathrm{tr}}T^\varepsilon$. For any fixed $N'$ we can extract a factor
$T^{-N'\varepsilon}$ and still leave enough powers of $(1+c/R_{\mathrm{tr}})^{-1}$ to
sum against $c^{\varepsilon_{\mathrm{mod}}}$, with a polynomial bound in $1+R_{\mathrm{tr}}\ll1+T^\Delta$.
This proves the asserted rapidly small error, including when the
retained range is empty.
\end{proof}

\subsection{Mellin evaluation}
We evaluate the modulus sum by shifting a Mellin contour. The vanishing
integral of $\mathcal I_r$ cancels the pole at one, so the logarithm can
come only from the residue at zero.

\begin{lemma}
For $m_r$ and $\mathcal I_r$ as in \eqref{eq:maass-pairs-11}--\eqref{eq:maass-pairs-13},
uniformly in the allowed range $R_{\mathrm{tr}}>0$,
\begin{equation}\label{eq:maass-pairs-14}
 \sum_{c\ge1}m_r(c)\mathcal I_r(c/R_{\mathrm{tr}})
 =-\tfrac12\1_{r=1}\mathcal I_r(0)\log^+R_{\mathrm{tr}}+O(\Theta^C).
\end{equation}
\end{lemma}

\begin{proof}
For $\Re s>1$, the local coefficients in \eqref{eq:maass-pairs-13} give
\[
 \sum_{c\ge1}m_r(c)c^{-s}=\zeta(s)\zeta(1+s)\mathcal E_r(s).
\]
Writing $q_\ell=\ell^{-s}$, the Euler factor of $\mathcal E_r$ at $\ell$
is
\[
 \begin{cases}
 (1-\ell^{-1-s})\left(1+\dfrac{\ell-2}{(\ell-1)^2}q_\ell
                 +\dfrac{q_\ell^2}{(\ell-1)^2}\right) & \ell\nmid r,\\[4pt]
 (1-\ell^{-1-s})(1-q_\ell)^2 & \ell\mid r.
 \end{cases}
\]
For $\ell\nmid r$, multiplication of the local series by $1-q_\ell$
gives the displayed quadratic, since the coefficients in
\eqref{eq:maass-pairs-13} are constant for
$j\ge2$. The coefficient of $q_\ell$ in that quadratic differs from
$1/\ell$ by $-1/(\ell(\ell-1)^2)$. After multiplication by
$1-\ell^{-1-s}$ the factor differs from one by
$O(\ell^{-3-\Re s}+\ell^{-2-2\Re s})$. It follows that the product
converges absolutely and locally uniformly for $\Re s>-1/2$, and is
bounded on each fixed closed vertical strip in that half-plane. At
$s=0$, every factor with $\ell\nmid r$ is
$(1-1/\ell)(1+1/(\ell-1))=1$, whereas every factor with $\ell\mid r$
vanishes. Hence $\mathcal E_r(0)=\1_{r=1}$.

For $\Re s>0$ put $\Mel\mathcal I_r(s)\coloneqq\int_0^\infty\mathcal I_r(z)z^{s-1}\dd z$.
Integration by parts gives
\[
 s\Mel\mathcal I_r(s)=-\int_0^\infty z\mathcal I_r'(z)z^{s-1}\dd z.
\]
The right-hand side converges for $\Re s>-1$ and at zero equals
$\mathcal I_r(0)$. Thus $\Mel\mathcal I_r(s)$ continues to that half-plane with a
possible simple pole at zero of residue $\mathcal I_r(0)$. Further
integrations by parts in $\log z$ show rapid vertical decay on closed
substrips away from the pole, with bounds $O(\Theta^C)$ for each fixed
decay order. By Subsection~\ref{subsec:maass-two-means}, $\Mel\mathcal I_r(1)=0$.

For $R_{\mathrm{tr}}\ge1$, Mellin inversion on $\Re s=2$ expresses the sum as the
integral of $\Mel\mathcal I_r(s)R_{\mathrm{tr}}^s\zeta(s)\zeta(1+s)\mathcal E_r(s)$ against
$\dd s/(2\pi\ii)$. Shift to $\Re s=-1/4$, using the rapid decay of the transform
and the polynomial growth of $\zeta$ on fixed vertical strips from
Euler--Maclaurin. The new line contributes $O(\Theta^C R_{\mathrm{tr}}^{-1/4})$.
The potential pole at $1$ cancels because $\Mel\mathcal I_r(1)=0$. At zero the
coefficient of $s^{-2}$ before multiplication by $R_{\mathrm{tr}}^s$ is
\[
 \mathcal I_r(0)\zeta(0)\mathcal E_r(0)
 =-\tfrac12\1_{r=1}\mathcal I_r(0),
\]
using $\Res_{s=1}\zeta(s)=1$ and $\zeta(0)=-1/2$. Thus $R_{\mathrm{tr}}^s$ contributes
that coefficient times $\log R_{\mathrm{tr}}$ to the residue. The remaining term is
$O(\Theta^C)$, since the coefficient of $s^{-1}$ before multiplication
by $R_{\mathrm{tr}}^s$ is bounded by the fixed seminorms. For $R_{\mathrm{tr}}<1$ the sum is
$O(\Theta^C\sum_c c^{\varepsilon_{\mathrm{mod}}}(c/R_{\mathrm{tr}})^{-N})$ for $N>1+\varepsilon_{\mathrm{mod}}$, by the Schwartz
bounds. This is $O(\Theta^C)$, proving \eqref{eq:maass-pairs-14} also
in that range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maass-signed-prime-block}]
Choose $\varepsilon$ sufficiently small in terms of the positive gaps
$\tau-\Delta$ and $1-\Delta$ and the fixed exponents in
Subsections~\ref{subsec:maass-double}--\ref{subsec:maass-two-means}.
The discrepancy and stationary errors are then power savings in $T$
times fixed powers of $\Theta$. The unit mass of $\rho_{\mathrm{Kuz},T}$ gives
\[
 \mathcal I_r(0)=\left(\int H_\vartheta(v)\dd v\right)
                 \left(\int\mathcal A(y,y)\frac{\dd y}{y}\right).
\]
Combining \eqref{eq:maass-pairs-11} and \eqref{eq:maass-pairs-14} gives
the claimed main term, with coefficient $(2/r)(-1/2)=-1$ when $r=1$.
The only term subtracted from \eqref{eq:maass-pairs-2} was its Kronecker
term, so all geometric pairs with $p=q$ are included. The error is
uniform across $X=T^2$, and the argument includes $\tau=1$ under
\eqref{eq:maass-pairs-1}.
\end{proof}
\section{The signed Petersson prime-pair block}\label{app:petersson-pairs}

We evaluate the non-Kronecker contribution to the Petersson trace summed over two comparable primes. The logarithmic term comes from the product of the two prime means. To control the terms involving prime discrepancies, we use the square-root cancellation in residue classes supplied by the Dirichlet zero-location premise and the oscillation of the Bessel kernel in the ratio of the primes.

Write $e(s)\coloneqq e^{2\pi i s}$ and $\widehat f(v)\coloneqq\int f(u)e(-uv)\dd u$. An error is rapid if it is $O_A(T^{-A})$ for every fixed $A>0$. The block estimates allow a polynomial factor in $1+|\vartheta|$. Their dependence on the smooth cutoff $\mathcal A$ is through finitely many of the stated seminorms.

\subsection{The full holomorphic trace}

We average the level-one Petersson formula over all even weights and normalize its Kronecker coefficient to one.

\begin{lemma}\label{lem:petersson-pairs-1}
Fix a nonzero, nonnegative $h\in C_c^\infty((1,2))$. Set $g(u)\coloneqq uh(u)$ and $B_T\coloneqq\sum_{\ell>0,\ \ell\ \mathrm{odd}}g(\ell/T)$. For a form $F$ of weight $k$, put $h_F\coloneqq h((k-1)/T)$ and $D_F\coloneqq L(1,F,\operatorname{Ad})=L(1,\operatorname{Sym}^2F)$. Let $H_k$ be the entire level-one Hecke basis with first coefficient one. Then for positive integers $m,n$,
\begin{equation}\label{eq:petersson-pairs-1}
\frac{2\pi^2}{TB_T}\sum_{k\ \mathrm{even}}\sum_{F\in H_k}
 \frac{h_F\lambda_F(m)\lambda_F(n)}{D_F}
 =\delta_{m,n}+\sum_{c\ge1}\frac{\Kl_2(m,n;c)}{c}K_T(4\pi\sqrt{mn}/c),
\end{equation}
where $\Kl_2(m,n;c)\coloneqq\sum_{a\bmod c}^{*}e((ma+n\bar a)/c)$, the star restricts the sum to units, and $\bar a$ denotes the inverse of $a$. The kernel satisfies
\begin{equation}\label{eq:petersson-pairs-2}
\begin{aligned}
 K_T(z)&=\frac{2\pi}{B_T}\Re\!\left[i\int_{\mathbb R}\widehat g(v)e^{iz\cos(2\pi v/T)}\dd v\right],\\
 |K_T(z)|&\ll_j T^{-1}\min\bigl(1,(z/T^2)^j\bigr)\qquad (z\ge0).
\end{aligned}
\end{equation}
The non-Kronecker part of \eqref{eq:petersson-pairs-1} is rapid for $\sqrt{mn}\le T^{2-\delta_1}$ with any fixed $\delta_1>0$, and is $O(T^{-1/2})$ for $\sqrt{mn}\le T^{12/5}$. The harmonic mass is asymptotic to $T^2(4\pi^2)^{-1}\int uh(u)\dd u$.
\end{lemma}

\begin{proof}
For even $k>2$, the level-one Petersson formula \cite[Proposition~2.1 and equations~(2.1), (2.3), and (2.8)]{ILS} has spectral sum
\[
 \sum_{F\in H_k}\frac{\Gamma(k-1)\lambda_F(m)\lambda_F(n)}{(4\pi)^{k-1}\langle F,F\rangle}.
\]
Its geometric side is the right-hand side of \eqref{eq:petersson-pairs-1} with $K_T(z)$ replaced by $2\pi i^{-k}J_{k-1}(z)$. In the norm formula \cite[equation~(2.31)]{ILS}, the residue is that of the unfolded Dirichlet series
\[
 \sum_{n\ge1}\frac{\lambda_F(n)^2}{n^s}=\frac{\zeta(s)L(s,\operatorname{Sym}^2F)}{\zeta(2s)},
\]
as follows by comparing the level-one Hecke Euler factors. This residue is $D_F/\zeta(2)$, rather than the residue of the full tensor-product $L$-function. Hence
\[
 \langle F,F\rangle=(4\pi)^{-k}\Gamma(k)\frac{\pi}{3}\frac{D_F}{\zeta(2)},
\]
and the spectral factor is $2\pi^2/((k-1)D_F)$. Multiplying the formula by $g((k-1)/T)$, summing over $k$, and dividing by $B_T$ gives \eqref{eq:petersson-pairs-1} with
\[
 K_T(z)=\frac{2\pi}{B_T}\sum_{\ell\ \mathrm{odd}}g(\ell/T)i^{-\ell-1}J_\ell(z).
\]
The support of $h$ places every contributing weight in $[T,2T]$ for large $T$. Both even congruence classes modulo $4$ enter, and there is no continuous-spectrum term.

To find the integral representation, insert the Fourier Bessel integral $J_\ell(z)=\int_0^1 e(\ell s)e^{-iz\sin(2\pi s)}\dd s$. Since $i^{-\ell-1}=-i e(-\ell/4)$, we apply Poisson summation at $w=s-1/4$ in the form
\[
 \sum_{\ell\ \mathrm{odd}}g(\ell/T)e(\ell w)
   =\frac{T}{2}\sum_{j\in\mathbb Z}(-1)^j\widehat g\bigl(T(j/2-w)\bigr).
\]
On setting $v=T(j/2-w)$, the even and odd $j$ each unfold to the full line, with exponential factors $e^{-iz\cos(2\pi v/T)}$ and $e^{iz\cos(2\pi v/T)}$, respectively. The signed Bessel sum is $i/2$ times the difference of the positive- and negative-phase integrals. These integrals are conjugate because $g$ is real and the cosine is even. This gives the first identity in \eqref{eq:petersson-pairs-2}. At $w=0$ the same Poisson identity gives $B_T=(T/2)\int g+O_A(T^{-A})$.

For the small-$z$ estimate, factor out $e^{iz}$ and expand through degree
$j-1$ in $z(\cos(2\pi v/T)-1)$. The integrated Taylor terms vanish:
Fourier inversion evaluates $g$ at $a/T$ for integers $|a|<j$, all outside
its support for large $T$. The remainder is $\ll_j(z/T^2)^j|v|^{2j}$.
Integrating it against $|\widehat g|$ and using the trivial bound
$\|\widehat g\|_1$ gives the full kernel bound in \eqref{eq:petersson-pairs-2}.

Put $\xi_{\mathrm{Pet}}=4\pi\sqrt{mn}/T^2$. The inequality $|\Kl_2(m,n;c)|\le c$
allows us to sum $T^{-1}(\xi_{\mathrm{Pet}}/c)^j$ for $j>1$. For
$\xi_{\mathrm{Pet}}\ll T^{-\delta_1}$ this gives rapid decay by taking $j$
large. In general, $\sum_{c\ge1}\min(1,(\xi_{\mathrm{Pet}}/c)^2)\ll1+\xi_{\mathrm{Pet}}$,
so the error for $\sqrt{mn}\le T^{12/5}$ is $O(T^{-3/5})$. Taking $m=n=1$
gives the mass asymptotic, since $\lambda_F(1)=1$. Dividing by the actual
mass rather than by the diagonal normalization multiplies the trace by
$1+O_A(T^{-A})$.
\end{proof}

The archimedean estimates are uniform at heights comparable to the weight. In this family,
\[
 G_F(s)=2(2\pi)^{-s-(k-1)/2}\Gamma(s+(k-1)/2).
\]
For $k\asymp T$, $t\in\mathbb R$, and $s_{\mathrm{re}}=1/2,2$, Stirling's formula for the logarithmic derivative in the right half-plane gives $2\Re(G_F'/G_F)(s_{\mathrm{re}}+it)=2\log(k+|t|)+O(1)$. Thus the two log derivatives differ by $O(1)$ pointwise, including when $|t|\asymp k$. The $1/T$ difference between $k/T$ and $(k-1)/T$ is absorbed by fixed smooth inner and outer endpoint collars. Gamma duplication gives $\Gamma_{\mathbb C}(s)=\Gamma_{\mathbb R}(s)\Gamma_{\mathbb R}(s+1)$. With $u=(k-1)/T$ in the fixed weight window, the product of the two archimedean shifts divided by $T^2$ is $u^2/4+O(T^{-1})$, also when fixed bounded offsets are added in the conductor. The local holomorphic input is Deligne's bound $|\alpha_{j,F}(p)|=1$ in the unitary convention, in the form used in \cite[equation~(2.4)]{ILS}.

\subsection{A differentiable Bessel expansion}

We separate the two oscillations of the Bessel kernel from amplitudes that can be differentiated on the retained range.

\begin{lemma}\label{lem:petersson-pairs-2}
For $z\gg T^{2-\varepsilon}$, set $\rho_{\mathrm{Pet}}\coloneqq g/\int g$ and $\mathfrak a_{\mathrm{Pet}}(u)\coloneqq u^2/2$. Then
\begin{equation}\label{eq:petersson-pairs-3}
\begin{aligned}
 K_T(z)&=2\sqrt{2\pi/z}\,\Re\!\left(e^{i(z+\pi/4)}V_T(z)\right)+O_A(T^{-A}),\\
 V_T(z)&=\int\rho_{\mathrm{Pet}}(u)e^{iT^2\mathfrak a_{\mathrm{Pet}}(u)/z}\dd u+\mathcal J_T(z),
\end{aligned}
\end{equation}
where $(z\partial_z)^j\mathcal J_T(z)\ll_j T^{-2+j\varepsilon}$ for every fixed $j\ge0$. The rapid error in the formula for $K_T$ is an estimate in value only.
\end{lemma}

\begin{proof}
In \eqref{eq:petersson-pairs-2}, insert a smooth cutoff supported on $|v|<T/4$ and equal to one on a fixed smaller fraction of this range. The omitted integral is rapid by the Schwartz decay of $\widehat g$. The substitution $w=(T/\pi)\sin(\pi v/T)$ makes the phase exactly $z-2\pi^2zw^2/T^2$. The transformed amplitude is $\widehat g(w)+O(T^{-2})$ in each fixed Schwartz seminorm. Indeed, $v=w+O(w^3/T^2)$ and $\dd v/\dd w=1+O(w^2/T^2)$ on the cutoff support, where $v$ and $w$ are comparable in absolute value. Differentiating the inverse sine bounds each derivative of these differences by $T^{-2}$ times a fixed polynomial in $1+|w|$. The cutoff derivatives lie at $|w|\asymp T$, where Schwartz decay absorbs their contributions. By inverse Fourier transformation the corresponding amplitude in the dual variable is $g+O(T^{-2})$, again in each fixed Schwartz seminorm.

For a Schwartz function $b$ and $\beta>0$, the Gaussian identity
\[
 \int\widehat b(w)e^{-i\beta w^2}\dd w
   =\sqrt{\pi/\beta}\,e^{-i\pi/4}\int b(u)e^{i\pi^2u^2/\beta}\dd u
\]
follows by inserting $e^{-\varepsilon_{\mathrm{G}} w^2}$, evaluating the Gaussian integral, and letting $\varepsilon_{\mathrm{G}}\downarrow0$. With $\beta=2\pi^2z/T^2$, the new phase is $T^2u^2/(2z)$. The factor $i$ in \eqref{eq:petersson-pairs-2} changes the Gaussian phase from $-\pi/4$ to $+\pi/4$. The coefficient is
\[
 \frac{2\pi}{B_T}\left(\int g\right)\frac{T}{\sqrt{2\pi z}}
   =2\sqrt{2\pi/z}\bigl(1+O_A(T^{-A})\bigr).
\]
After removing the oscillation $e^{iz}$, the $u$-moments of the error amplitude bound the factor from $j$ logarithmic derivatives by $O_j((1+T^2/z)^j)$. Thus the error, including the rapid relative normalization error, satisfies the stated bound for $\mathcal J_T$.
\end{proof}

\subsection{Prime discrepancy in residue classes}

We use the Dirichlet zero-location premise of Subsection~\ref{sec:inputs} to estimate the additive Fourier coefficients of the prime discrepancy. The estimate is uniform in the real Mellin twist of the prime test.

\begin{lemma}\label{lem:petersson-pairs-3}
Let $2\le X\ll T^3$ and $c\le T^C$ for fixed $C$. For a unit $a\bmod c$, define the rescaled prime measure and its discrepancy by
\[
 P_{c,a}\coloneqq\sum_{p\equiv a\bmod c}(\log p)\delta_{p/X},\qquad
 \dd P_{c,a}=\frac{X}{\varphi(c)}\dd x+\sqrt X\dd E_{c,a}.
\]
Set $E_{c,k}^{\mathrm{add}}\coloneqq\sum_a^*e(ka/c)E_{c,a}$. For fixed $\phi_0\in C_c^\infty((0,\infty))$, any $s\in\mathbb R$, and $f_s(x)\coloneqq\phi_0(x)x^{is}$, one has
\begin{equation}\label{eq:petersson-pairs-4}
 \left|\sum_a^*\chi(a)E_{c,a}(f_s)\right|\ll\log^2(2T+|s|),\qquad
 \sum_{k\bmod c}|E_{c,k}^{\mathrm{add}}(f_s)|^2\ll c\log^4(2T+|s|),
\end{equation}
where $\chi$ is any character modulo $c$.
\end{lemma}

\begin{proof}
Replacing primes by prime powers adds $O_{\phi_0}(\sqrt X\log^2(2X))$, by counting the possible prime bases for each exponent $j\ge2$. Replacing $\chi$ by its primitive inducer $\chi^*$ changes only the terms at primes dividing $c$, with a total error $O_{\phi_0}(\log(2c)\log(2X))$. Write $\Mel\phi_0(w)\coloneqq\int\phi_0(x)x^{w-1}\dd x$. For the primitive explicit formula \cite[Section~5.5]{IK}\cite[Section~9.1 and equations~(9.25)--(9.26)]{Helfgott}, shift the integral of
\[
 -\frac{L'}{L}(w,\chi^*)X^w\Mel\phi_0(w+is)
\]
from $\Re w=2$ to $\Re w=-1/2$. On the new line the functional equation and absolute convergence at $\Re(1-w)=3/2$ give the logarithmic-derivative bound $O(\log(2c(2+|\Im w|)))$. The partial-fraction bound on horizontal lines away from zero ordinates and the decay of the translated Mellin transform justify passing to the limit in the contour shift. The pole at $1$ for conductor one gives the principal mean, and the contribution at zero is $O_{\phi_0}(1)$. By nonvanishing on $\Re w=1$ and reflection through the primitive functional equation, the remaining residues come from open-strip zeros.

The premise in Subsection~\ref{sec:inputs} places these zeros on the critical line, including those of the conductor-one character. The number with ordinate in any unit interval $[j,j+1]$, counted with multiplicity, is $O(\log(2c(2+|j|)))$ for each primitive character by the zero counts in \cite[Section~9.1]{Helfgott}. The sum of the absolute values of the residues is therefore
\[
 \ll_{\phi_0}\sqrt X\sum_{\rho}(1+|\Im\rho+s|)^{-3}
 \ll_{\phi_0}\sqrt X\log(2c(2+|s|)).
\]
For the last inequality, group the ordinates in unit intervals near $-s+j$ and use $\log(2c(2+|s+j|))\ll\log(2c(2+|s|))+\log(2+|j|)$. The new vertical integral is smaller by the same Mellin decay. Dividing the error after mean subtraction by $\sqrt X$ proves the character bound in \eqref{eq:petersson-pairs-4}.

Character Parseval gives
\[
 \sum_a^*|E_{c,a}(f_s)|^2=\frac{1}{\varphi(c)}
   \sum_{\chi\bmod c}\left|\sum_a^*\chi(a)E_{c,a}(f_s)\right|^2.
\]
After extending $E_{c,a}(f_s)$ by zero on the nonunits, additive Parseval gives the second bound in \eqref{eq:petersson-pairs-4}.
\end{proof}

\subsection{The term with two prime discrepancies}

We truncate the modulus sum before expanding the two prime measures. The term with two discrepancies is then controlled by an $L^2$ estimate for the oscillatory kernel on the logarithmic coordinates of the primes.

\begin{lemma}\label{lem:petersson-pairs-4}
Fix $0<\Delta<\tau\le1$, a finite set of primes $\mathcal P$, an integer $r\ge1$ supported on $\mathcal P$, and a sign $\sigma=\pm1$. Let $H$ be the fixed smooth compactly supported height cutoff and put $H_\vartheta(v)\coloneqq H(v)H(v+\vartheta/(2T^\tau\log T))$. Let $\mathcal A$ be a smooth cutoff supported on a fixed compact box in $(0,\infty)^2$, with seminorms bounded polynomially in $1+|\vartheta|$. For $2\le X\ll T^{2+\Delta}$, sum the non-Kronecker part of \eqref{eq:petersson-pairs-1} at $(m,n)=(r^2p,q)$ over primes $p,q\notin\mathcal P$, with weight
\begin{equation}\label{eq:petersson-pairs-weight}
 \frac{\log p\log q}{\sqrt{pq}}\mathcal A(x,y)\int H_\vartheta(v)e^{-it\log(x/y)}\dd v,
 \qquad x=p/X,\quad y=q/X,\quad t=\sigma T^\tau v.
\end{equation}
The resulting block is rapid if $X<T^{2-\varepsilon_{\mathrm{tr}}}$ for a fixed $0<\varepsilon_{\mathrm{tr}}<1/2$. Otherwise put $R_{\mathrm{tr}}\coloneqq X/T^2$. For sufficiently small fixed $\varepsilon>0$ one may restrict the block to $c\le C_{\mathrm{mod}}\coloneqq C_0R_{\mathrm{tr}}T^\varepsilon$ with a fixed large $C_0$, up to a rapid error. The terms containing two discrepancies from Lemma~\ref{lem:petersson-pairs-3} are $O(T^{O(\varepsilon)}R_{\mathrm{tr}}/T^\tau)$ in total, where the constant in $O(\varepsilon)$ is independent of $\varepsilon$.
\end{lemma}

\begin{proof}
At the small scales $\sqrt{r^2pq}\ll_r X$, so Lemma~\ref{lem:petersson-pairs-1} gives rapid decay even after the trivial sum over the polynomially many prime pairs. To truncate the moduli, use $z/T^2\le C_0R_{\mathrm{tr}}/c$ in \eqref{eq:petersson-pairs-2}. The sum over $c>C_{\mathrm{mod}}$ is $\ll_j T^{-1}(1+C_{\mathrm{mod}})T^{-j\varepsilon}$ for $j>1$. For $C_{\mathrm{mod}}\ge1$ this follows by summing $(C_{\mathrm{mod}}/c)^j$, and for $C_{\mathrm{mod}}<1$ we use $\sum_{c\ge1}c^{-j}\ll_j1$. Since the prime weights have polynomial total absolute mass, the discarded moduli give a rapid error.

On the retained range put $D\coloneqq X/c$, so that $D\gg T^{2-\varepsilon}$ and $z=4\pi rD\sqrt{xy}$. For large $T$ the retained moduli are smaller than every prime on the support. The primes also exceed the fixed primes in $\mathcal P$. The value-only rapid error in \eqref{eq:petersson-pairs-3} remains rapid after summation, so we remove it before expanding the measures. The support and every fixed derivative bound of $H_\vartheta$ are uniform because its first factor is fixed and the second is a translate.

Write the real part in \eqref{eq:petersson-pairs-3} as the sum of the two waves indexed by $\sigma_{\mathrm{Pet}}=\pm1$, with $V_+=V_T$ and $V_-=\overline{V_T}$. This decomposition applies to the Bessel kernel alone, so the possibly complex test is the same for both waves. For each Kloosterman variable $a$, use
\[
 2r\sqrt{pq}=r(p+q)-r(\sqrt p-\sqrt q)^2.
\]
This extracts the two additive frequencies $k_1=r^2a+\sigma_{\mathrm{Pet}} r$ and $k_2=\bar a+\sigma_{\mathrm{Pet}} r$ modulo $c$. As $a$ runs over units, the multiplicities are at most $r^2$ and one, respectively: the first is bounded by $\gcd(r^2,c)$ and the second map is injective. Each discrepancy contributes $\sqrt X$. Thus, after division by $\sqrt{pq}$ and extraction of the smooth factors, the scalar for each modulus and wave is $e^{i\sigma_{\mathrm{Pet}}\pi/4}/(c\sqrt{2rD})$. The kernel to be paired with $E_{c,k_1}^{\mathrm{add}}$ and $E_{c,k_2}^{\mathrm{add}}$ takes the following form in $b_1=\log x$, $b_2=\log y$:
\begin{equation}\label{eq:petersson-pairs-5}
\begin{aligned}
 \mathcal K_{\mathrm{Pet}}(b_1,b_2)&=\mathcal A_{\mathrm{Pet}}(x,y)e^{-i\sigma_{\mathrm{Pet}}2\pi rD(\sqrt x-\sqrt y)^2}
    \int H_\vartheta(v)e^{-it(b_1-b_2)}\dd v,\\
 \mathcal A_{\mathrm{Pet}}(x,y)&\coloneqq\mathcal A(x,y)(xy)^{-3/4}V_{\sigma_{\mathrm{Pet}}}(z).
\end{aligned}
\end{equation}
By \eqref{eq:petersson-pairs-3}, the derivatives of $\mathcal A_{\mathrm{Pet}}$ of order $j$ are $O_j(T^{j\varepsilon})$ on the fixed box. The same bounds hold in the logarithmic and square-root coordinates by the chain rule.

As an operator on $L^2(\dd b)$, the kernel $\mathcal K_{\mathrm{Pet}}$ in \eqref{eq:petersson-pairs-5} has norm $O(T^{O(\varepsilon)}D^{-1/2})$. To see this, fix $v$ so that the height factors act by unitary multiplication in the two logarithmic variables. Change unitarily to the square-root coordinates $\sqrt x,\sqrt y$, absorbing the smooth Jacobian factors into the amplitude. The pure squares in the phase also act by unitary multiplication. The remaining phase, $e(2\sigma_{\mathrm{Pet}} rD\sqrt x\sqrt y)$, gives an operator of norm at most $(2rD)^{-1/2}$ by rescaling the Fourier transform and restricting to the positive coordinate ranges. Fourier inversion of the compactly supported smooth amplitude expresses its effect as a superposition of further unitary multipliers, with total weight bounded by its Fourier $L^1$ norm. This norm is $T^{O(\varepsilon)}$ by finitely many derivative bounds. Finally, integration in $v$ preserves the claimed estimate since $\|H_\vartheta\|_1$ is uniformly bounded.

We now localize to a strip about $b_1=b_2$. Insert a smooth cutoff equal to one on $|b_1-b_2|\le T^\varepsilon/T^\tau$ and supported where $|b_1-b_2|\le2T^\varepsilon/T^\tau$. On the discarded part, integration by parts in $v$ makes the kernel rapid in supremum norm. Its pairings with the measures are therefore rapid by their polynomial total variation on the fixed box. Its operator norm is rapid as well, by compact support.

Put $\Lambda_{\mathrm{Pet}}\coloneqq D/T^\tau+T^\tau$. On the strip the first derivatives of the residual square phase have size $O(DT^\varepsilon/T^\tau)$, while its higher derivatives are $O_j(D)$. As $D\le\Lambda_{\mathrm{Pet}}^2$, the product rule bounds the derivatives of order $j$ of the restricted kernel by $O_j((T^\varepsilon\Lambda_{\mathrm{Pet}})^j)$. This bound includes differentiation of the height factors and of the strip cutoff. Put $V_{\mathrm{Pet}}\coloneqq T^{3\varepsilon}\Lambda_{\mathrm{Pet}}$. Outside $[-V_{\mathrm{Pet}},V_{\mathrm{Pet}}]^2$, integrate by parts $j$ times in the variable with the larger frequency, of size $U=\max(|s_1|,|s_2|)$. The resulting bound $(T^\varepsilon\Lambda_{\mathrm{Pet}}/U)^j$ gives a rapidly small Fourier $L^1$ tail even with the weight $\log^2(2T+|s_1|)\log^2(2T+|s_2|)$. Indeed, the integral for $U>V_{\mathrm{Pet}}$ has the gain $T^{-2j\varepsilon}$, and the volume factors and $V_{\mathrm{Pet}}$ are polynomial in $T$.

For Fourier inversion in the discrepancy pairings, insert a fixed $\phi_0$ equal to one on the two projections of the box. This leaves the pairings unchanged and puts each Fourier test in the form of Lemma~\ref{lem:petersson-pairs-3}. Cauchy--Schwarz over $a$ and \eqref{eq:petersson-pairs-4} bound the contribution of the Fourier tail by its weighted $L^1$ norm times $O_r(c)$, so that contribution is rapid. On the remaining square, the Fourier transform of the restricted $\mathcal K_{\mathrm{Pet}}$ has the same operator norm by Plancherel, up to reflections in the frequency variables. Projection to $[-V_{\mathrm{Pet}},V_{\mathrm{Pet}}]$ in both variables cannot increase this norm. By \eqref{eq:petersson-pairs-4} and the frequency multiplicities, the squared $L^2([-V_{\mathrm{Pet}},V_{\mathrm{Pet}}])$ norms of the discrepancy vectors, summed over $a$, are each $O_r(cV_{\mathrm{Pet}}\log^4(2T+V_{\mathrm{Pet}}))$. Including the scalar and applying Cauchy--Schwarz gives the following bound per modulus, with the fixed logarithmic powers absorbed in $T^{O(\varepsilon)}$:
\[
 \ll T^{O(\varepsilon)}(c\sqrt D)^{-1}D^{-1/2}cV_{\mathrm{Pet}}
 \ll T^{O(\varepsilon)}\bigl(T^{-\tau}+T^\tau/D\bigr).
\]
Since $D\gg T^{2-\varepsilon}$ and $\tau\le1$, the second term is $O(T^\varepsilon T^{-\tau})$. Summation over $c\le C_{\mathrm{mod}}$ gives the asserted bound. If $C_{\mathrm{mod}}<1$, the retained sum is empty.
\end{proof}

\subsection{Stationary phase and the single-discrepancy terms}

Integrating in the variable supplied by the prime mean produces a smooth test for the remaining discrepancy. We also record the leading stationary-phase term, which will evaluate the product of means.

\begin{lemma}\label{lem:petersson-pairs-5}
In the retained range of Lemma~\ref{lem:petersson-pairs-4}, integrate the integrand in \eqref{eq:petersson-pairs-5} for either wave at fixed $v$, without the weight $H_\vartheta(v)$, against $\dd x$. The resulting function of $y$ has every fixed derivative of order $j$ bounded by $D^{-1/2}T^{O_j(\varepsilon)}$. Its value is
\begin{equation}\label{eq:petersson-pairs-6}
 e^{-i\sigma_{\mathrm{Pet}}\pi/4}\sqrt{2y/(rD)}\,\mathcal A_{\mathrm{Pet}}(y,y)e^{i\sigma_{\mathrm{Pet}} t^2/(2\pi rDy)}
   +O\bigl(D^{-1/2}T^{-1+O(\varepsilon)}\bigr).
\end{equation}
The same derivative bound holds on exchanging $x$ and $y$. The sum of the two single-discrepancy terms over all retained moduli is $O(T^{O(\varepsilon)}R_{\mathrm{tr}}/T)$.
\end{lemma}

\begin{proof}
Use $w=\sqrt{x/y}-1$, so $\dd x=2y(1+w)\dd w$. The phase and the critical-point equation are
\[
 \varphi_{\mathrm{Pet}}(w,y)=-\sigma_{\mathrm{Pet}}2\pi rDyw^2-2t\log(1+w),\qquad
 w_0(1+w_0)=-\frac{\sigma_{\mathrm{Pet}} t}{2\pi rDy}.
\]
On the fixed box, $1+w$ is bounded away from zero. As $|t|/D\ll T^{-1+\varepsilon}$, the only possible critical point there is the root near zero,
\[
 w_0=-\frac{\sigma_{\mathrm{Pet}} t}{2\pi rDy}+O((t/D)^2),
\]
since the other root approaches $-1$. Taylor expansion gives
\[
 \varphi_{\mathrm{Pet}}(w_0,y)=\frac{\sigma_{\mathrm{Pet}} t^2}{2\pi rDy}+O(|t|^3/D^2),\qquad
 \partial_w^2\varphi_{\mathrm{Pet}}(w_0,y)=-\sigma_{\mathrm{Pet}}4\pi rDy+O(|t|).
\]
The expansion of the stationary value, including its $O(|t|^2/D)$ bound, holds after every fixed number of $y$ derivatives. Indeed, the root is smooth in $t/(Dy)$ and $y$ ranges over a fixed positive interval.

Insert a smooth cutoff to a fixed neighborhood of zero in $w$, extending the amplitude by zero where needed. Outside this neighborhood, $|\partial_w\varphi_{\mathrm{Pet}}|\gg D$ and the higher derivatives are $O_j(D)$. The phase estimates and the amplitude bounds in \eqref{eq:petersson-pairs-5} show that $N$ integrations by parts and $j$ derivatives in $y$ give a bound $D^{j-N}T^{(N+j+O(1))\varepsilon}$. This part is negligible to arbitrary order. Near $w_0$, let $\zeta_{\mathrm{Pet}}$ be the signed square root of
\[
 \frac{\varphi_{\mathrm{Pet}}(w_0,y)-\varphi_{\mathrm{Pet}}(w,y)}{\sigma_{\mathrm{Pet}}2\pi rDy},
\]
with sign $\operatorname{sgn}(w-w_0)$. Taylor's integral formula writes $\zeta_{\mathrm{Pet}}$ as $w-w_0$ times a smooth factor close to one on a fixed neighborhood. The change and its inverse have uniform derivatives there, and $\dd w/\dd \zeta_{\mathrm{Pet}}=1+O(|t|/D)$ at zero. The transformed phase is exactly $\varphi_{\mathrm{Pet}}(w_0,y)-\sigma_{\mathrm{Pet}}2\pi rDy\zeta_{\mathrm{Pet}}^2$.

Let $b(\zeta_{\mathrm{Pet}},y)$ be the pulled-back amplitude, including the Jacobian $\dd x/\dd \zeta_{\mathrm{Pet}}$. Its derivatives of order $j$ are $O_j(T^{j\varepsilon})$. Apply the Gaussian formula from Lemma~\ref{lem:petersson-pairs-2}, with the sign reversed when $\sigma_{\mathrm{Pet}}=-1$. The leading value is
\[
 e^{-i\sigma_{\mathrm{Pet}}\pi/4}(2rDy)^{-1/2}e^{i\varphi_{\mathrm{Pet}}(w_0,y)}b(0,y).
\]
After factoring out $e^{-i\sigma_{\mathrm{Pet}}\pi/4}(2rDy)^{-1/2}e^{i\varphi_{\mathrm{Pet}}(w_0,y)}$, the error is bounded by $D^{-1}\int |s|^2|\widehat b(s,y)|\dd s\ll D^{-1}T^{O(\varepsilon)}$, where the transform is in $\zeta_{\mathrm{Pet}}$. This follows by subtracting $1$ from the quadratic exponential in the Fourier integral. For the differentiated integral the bound acquires a factor $T^{O_j(\varepsilon)}$: derivatives of the transformed amplitude are controlled by smooth seminorms, derivatives of the quadratic exponential give moments divided by powers of $D$, and derivatives of the stationary exponential contribute powers of $1+|t|^2/D\ll T^\varepsilon$. These estimates give the derivative bound for the original integral.

In the leading value, replacing $w_0$ by zero in the amplitude and Jacobian gives an error $O(T^{O(\varepsilon)}|t|/D)$ after removing $D^{-1/2}$. Replacing the stationary value by its leading phase gives $O(|t|^3/D^2)$ at the same scale. Since $|t|\ll T^\tau\le T$, both errors and the Gaussian remainder are $O(T^{-1+O(\varepsilon)})$ at this scale. At $w=0$, $\dd x/\dd w=2y$, which gives precisely \eqref{eq:petersson-pairs-6}. Exchanging $x,y$ transposes the amplitude and replaces $t$ by $-t$, so the same differentiated estimate applies.

For the mean coefficient define the normalized Ramanujan sum $\mathcal R_c(k)\coloneqq\varphi(c)^{-1}\sum_b^*e(bk/c)$. M\"obius inversion of the unit condition gives
\[
 \varphi(c)\mathcal R_c(k)=\sum_{j\mid(c,k)}j\mu_{\mathrm{Mob}}(c/j).
\]
Summing the absolute value over $k\bmod c$ and counting the $c/j$ multiples
of $j$ gives
\[
 \sum_{k\bmod c}|\mathcal R_c(k)|
 \le \frac{c\,\divisorcount(c)}{\varphi(c)}\le \divisorcount(c)^2.
\]
The second inequality uses $c/\varphi(c)\le2^{\kappa_{\mathrm{pf}}(c)}\le\divisorcount(c)$,
where $\kappa_{\mathrm{pf}}(c)$ is the number of distinct prime divisors. For every
$\varepsilon_{\mathrm{mod}}>0$ one has $\divisorcount(c)^2\ll_{\varepsilon_{\mathrm{mod}}} c^{\varepsilon_{\mathrm{mod}}}$: the prime-power factors
satisfy $(j+1)^2\le p^{j\varepsilon_{\mathrm{mod}}}$ at all sufficiently large primes, and for each
of the finitely many smaller primes the ratios $(j+1)^2p^{-j\varepsilon_{\mathrm{mod}}}$ are
bounded in $j$. Together with the frequency multiplicities, this gives
$\sum_a^*|\mathcal R_c(k_i)|\ll_{r,\varepsilon_{\mathrm{mod}}} c^{\varepsilon_{\mathrm{mod}}}$.

Integrate first in the mean variable. In the other logarithmic variable insert a fixed cutoff $\phi_0$ in the discrepancy measure, equal to one on the support of the remaining test, and Fourier-invert that test. By finitely many of the smooth estimates just proved, its Fourier $L^1$ norm with weight $\log^2(2T+|s|)$ is $D^{-1/2}T^{O(\varepsilon)}$. The individual bound from \eqref{eq:petersson-pairs-4} then bounds the pairing with an additive discrepancy by $D^{-1/2}\sqrt c\,T^{O(\varepsilon)}$. Integrate against $H_\vartheta(v)$ and sum the mean coefficients in absolute value. The scalar for one mean and one discrepancy has modulus $\sqrt X/(c\sqrt{2rD})$, giving the bound per modulus for either type
\[
 T^{O(\varepsilon)}\frac{\sqrt X}{c\sqrt D}\frac{\sqrt c}{\sqrt D}
   =T^{O(\varepsilon)}\sqrt{c/X}.
\]
Here we may absorb $c^{\varepsilon_{\mathrm{mod}}}$ by choosing $\varepsilon_{\mathrm{mod}}$ a fixed multiple of $\varepsilon$, since $c$ is polynomial in $T$. Now $\sqrt{c/X}\ll T^{-1+\varepsilon/2}$ and there are at most $C_{\mathrm{mod}}$ retained moduli, proving the stated total bound.
\end{proof}

\subsection{The product of the prime means}

The two prime means reduce to a sum of normalized Ramanujan coefficients against an even cosine transform. The absence of frequency zero cancels the pole at one in the Mellin integral, leaving a logarithm only for the trivial twist.

\begin{lemma}\label{lem:petersson-pairs-6}
Under the hypotheses of Lemma~\ref{lem:petersson-pairs-4}, for sufficiently small fixed $\varepsilon>0$, the product-of-means contribution from the retained moduli is
\begin{equation}\label{eq:petersson-pairs-7}
 -\mathbf 1_{r=1}\log^+R_{\mathrm{tr}}\left(\int H_\vartheta(v)\dd v\right)
            \left(\int\mathcal A(y,y)\frac{\dd y}{y}\right)+O(1),
\end{equation}
uniformly for $T^{2-\varepsilon_{\mathrm{tr}}}\le X\ll T^{2+\Delta}$, with the stated polynomial dependence. Here $\log^+R_{\mathrm{tr}}=\max(0,\log R_{\mathrm{tr}})$.
\end{lemma}

\begin{proof}
The arithmetic coefficient of the two means is
\[
 m_r(c)\coloneqq\sum_a^*\mathcal R_c(r^2a+r)\mathcal R_c(\bar a+r).
\]
It is common to both waves: the substitution $a\mapsto-a$ switches their signs because $\mathcal R_c(-k)=\mathcal R_c(k)$. The Chinese remainder theorem gives multiplicativity in $c$, since the unit multipliers in its additive characters can be absorbed into the Ramanujan summation variables. By $|\mathcal R_c(k)|\le1$ and the bound in the proof of Lemma~\ref{lem:petersson-pairs-5},
\[
 |m_r(c)|\le\sum_a^*|\mathcal R_c(\bar a+r)|\ll_{\varepsilon_{\mathrm{mod}}} c^{\varepsilon_{\mathrm{mod}}}
 \qquad(\varepsilon_{\mathrm{mod}}>0).
\]

Apply \eqref{eq:petersson-pairs-6} with the scalar $Xe^{i\sigma_{\mathrm{Pet}}\pi/4}/(c\sqrt{2rD})$ for two means, and use \eqref{eq:petersson-pairs-3} in the resulting $\mathcal A_{\mathrm{Pet}}(y,y)$. Since $X/c=D$, the stationary-phase error and the contribution of $\mathcal J_T$ together give $O(|m_r(c)|T^{-1+O(\varepsilon)})$ per modulus. Their sum is $O(R_{\mathrm{tr}}T^{-1+O(\varepsilon)})$ by $c\le C_{\mathrm{mod}}$ and the bound for $m_r(c)$ with $\eta$ a fixed multiple of $\varepsilon$. In the leading term the two factors involving $\pi/4$ cancel, and the remaining factors simplify to
\[
 \frac{X}{c\sqrt{2rD}}\sqrt{\frac{2y}{rD}}\,y^{-3/2}=\frac{1}{ry}.
\]
The phase from $V_{\sigma_{\mathrm{Pet}}}$ adds to the stationary phase, both with sign $\sigma_{\mathrm{Pet}}$. Using $z=4\pi rDy$ on the diagonal and $T^2/D=c/R_{\mathrm{tr}}$, the two waves combine to give $(2/r)\sum_{c\le C_{\mathrm{mod}}}m_r(c)\mathcal I_r(c/R_{\mathrm{tr}})$, where
\begin{equation}\label{eq:petersson-pairs-8}
 \mathcal I_r(s)\coloneqq\iiint \rho_{\mathrm{Pet}}(u)H_\vartheta(v)\mathcal A(y,y)
  \cos\!\left(s\,\frac{u^2/2+2(t/T)^2}{4\pi r y}\right)\frac{\dd y}{y}\,\dd v\,\dd u.
\end{equation}
The two waves use the same test $\mathcal A(y,y)H_\vartheta(v)$, including when it is complex.

On the support of $\rho_{\mathrm{Pet}}$, $u$ stays in a fixed compact subset of $(0,\infty)$. The numerator in \eqref{eq:petersson-pairs-8} is therefore bounded away from zero throughout the height range, including $\tau=1$. The frequency multiplying $s$ has a uniformly positive $u$ derivative and a uniform upper bound. Changing from $u$ to this frequency writes $\mathcal I_r$ as the cosine transform of a smooth density supported in a fixed compact subinterval of $(0,\infty)$. The inverse change of variables has uniformly bounded derivatives on the support, so the density has uniform fixed-order derivative bounds, with the stipulated polynomial dependence. In particular $\mathcal I_r$ is even and uniformly Schwartz. Fourier inversion at zero gives $\int_{\mathbb R}\mathcal I_r(s)\dd s=0$, since the density is supported away from zero. We may extend the sum to all $c\ge1$ with arbitrarily rapid decay in the error: for $c>M$ use $c/R_{\mathrm{tr}}\gg T^\varepsilon$, the Schwartz bounds, and $|m_r(c)|\ll_\eta c^\eta$. When $M<1$, use $R_{\mathrm{tr}}\ll T^{-\varepsilon}$ and sum the same bounds from $c=1$.

The prime-power values of $m_r$ follow from the Ramanujan formula in Lemma~\ref{lem:petersson-pairs-5}. For $j\ge1$, $\mathcal R_{\ell^j}(k)$ equals $1$ if $\ell^j\mid k$, equals $-1/(\ell-1)$ if $\ell^{j-1}\mid k$ but $\ell^j\nmid k$, and is zero otherwise. If $\ell\nmid r$, both arguments, $r(ra+1)$ and $\bar a(1+ra)$, have the same divisibility by powers of $\ell$. Exactly one unit, $a=-r^{-1}\bmod\ell^j$, gives two factors of $1$. For $j=1$ the other $\ell-2$ units give two factors of $-1/(\ell-1)$. For $j\ge2$ there are $\ell-1$ such units, given by the other lifts of $-r^{-1}\bmod\ell^{j-1}$, and all remaining products vanish. If $\ell\mid r$, the first argument is divisible by $\ell$ and the second is a unit. Each unit then gives the product $-1/(\ell-1)$ for $j=1$ and zero for $j\ge2$. Thus
\[
 m_r(\ell^j)=
 \begin{cases}
 1+(\ell-2)/(\ell-1)^2,&\ell\nmid r,\ j=1,\\
 \ell/(\ell-1),&\ell\nmid r,\ j\ge2,\\
 -\mathbf 1_{j=1},&\ell\mid r,\ j\ge1.
 \end{cases}
\]
It follows that for $\Re s>1$,
\[
 \sum_{c\ge1}m_r(c)c^{-s}=\zeta(s)\zeta(1+s)\mathcal E_r(s).
\]
With $q_\ell=\ell^{-s}$ the local factor of $\mathcal E_r(s)$ is
\[
 \begin{cases}
 (1-q_\ell/\ell)\bigl(1+(\ell-2)q_\ell/(\ell-1)^2+q_\ell^2/(\ell-1)^2\bigr),&\ell\nmid r,\\
 (1-q_\ell/\ell)(1-q_\ell)^2,&\ell\mid r.
 \end{cases}
\]
Indeed, multiplication of the local series by $1-q_\ell$ gives the indicated quadratic polynomial, and multiplication by $1-q_\ell/\ell$ removes the factor of $\zeta(1+s)$. For $\ell\nmid r$ the linear and quadratic coefficients of the resulting polynomial are $O(\ell^{-2})$, and the cubic coefficient is $O(\ell^{-3})$. Thus the product converges absolutely on $\Re s>-1/2$ and is uniformly bounded on $-1/4\le\Re s\le2$. At $s=0$ each factor at $\ell\nmid r$ is $1$ and each factor at $\ell\mid r$ vanishes. Hence $\mathcal E_r(0)=\mathbf 1_{r=1}$.

For $R_{\mathrm{tr}}<1$ the series is bounded directly by the uniform Schwartz estimate. For $R_{\mathrm{tr}}\ge1$ let $\widetilde{\mathcal I}_r(s)\coloneqq\int_0^\infty\mathcal I_r(w)w^{s-1}\dd w$, initially for $\Re s>0$. Evenness and the vanishing integral on the real line give $\widetilde{\mathcal I}_r(1)=0$. Integration by parts gives
\[
 s\widetilde{\mathcal I}_r(s)=-\int_0^\infty\mathcal I_r'(w)w^s\dd w.
\]
The right-hand side is holomorphic for $\Re s>-2$ since $\mathcal I_r'(w)=O(w)$ at zero. The only possible pole of $\widetilde{\mathcal I}_r$ in that half-plane is simple, at zero with residue $\mathcal I_r(0)$. Repeated integration by parts with $w\partial_w$ acting on $w\mathcal I_r'(w)$ gives rapid vertical decay on closed substrips away from this pole, uniformly in the Schwartz seminorms.

In the Mellin inversion integral shift
\[
 \zeta(s)\zeta(1+s)\mathcal E_r(s)\widetilde{\mathcal I}_r(s)R_{\mathrm{tr}}^s
\]
from $\Re s=2$ to $\Re s=-1/4$. The polynomial vertical bounds for the zeta factors from Euler--Maclaurin and the rapid Mellin decay give a shifted integral of size $O(R_{\mathrm{tr}}^{-1/4})$. The pole at $s=1$ cancels. At $s=0$, before multiplication by $R_{\mathrm{tr}}^s$, the double-pole coefficient is $-\mathbf 1_{r=1}\mathcal I_r(0)/2$ because $\zeta(0)=-1/2$, and the simple-pole coefficient is uniformly bounded independently of $R_{\mathrm{tr}}$. The residue including $R_{\mathrm{tr}}^s$ is consequently $-\mathbf 1_{r=1}\mathcal I_r(0)\log R_{\mathrm{tr}}/2+O(1)$. Multiplication by $2/r$ gives \eqref{eq:petersson-pairs-7}: the logarithm occurs only at $r=1$, and \eqref{eq:petersson-pairs-8} at zero separates the two test integrals since $\int\rho_{\mathrm{Pet}}=1$. Finally, the earlier error $O(R_{\mathrm{tr}}T^{-1+O(\varepsilon)})$ is $o(1)$ for small enough $\varepsilon$ because $R_{\mathrm{tr}}\ll T^\Delta$ and $\Delta<1$.
\end{proof}

\subsection{The signed block asymptotic}

The preceding bounds combine to give the signed estimate in the all-even-weight family. The formula retains the non-Kronecker contribution at equal primes.

\begin{corollary}\label{cor:petersson-pairs-block}
Under the hypotheses of Lemma~\ref{lem:petersson-pairs-4}, the full non-Kronecker block with weight \eqref{eq:petersson-pairs-weight} satisfies \eqref{eq:petersson-pairs-7} for $T^{2-\varepsilon_{\mathrm{tr}}}\le X\ll T^{2+\Delta}$ and is rapid for $2\le X<T^{2-\varepsilon_{\mathrm{tr}}}$. The estimate holds with either diagonal or actual harmonic mass normalization. The separate Kronecker term occurs precisely at $r=1$ and $p=q$.
\end{corollary}

\begin{proof}
Fix $\Delta$ and $\tau$, then choose $\varepsilon<\tau$ so small that all the finitely many exponents $C\varepsilon$ in the retained error estimates are less than $\tau-\Delta$. Since $R_{\mathrm{tr}}\ll T^\Delta$ and $\tau\le1$, Lemmas~\ref{lem:petersson-pairs-4} and~\ref{lem:petersson-pairs-5} give $o(1)$ for both discrepancy contributions, up to the allowed polynomial factor. Lemma~\ref{lem:petersson-pairs-6} therefore supplies the signed asymptotic. At the smaller scales the block is rapid by Lemma~\ref{lem:petersson-pairs-4} and $\log^+R_{\mathrm{tr}}=0$. No pair with $p=q$ was removed when splitting the trace into its Kronecker and non-Kronecker parts. The condition $r^2p=q$ is equivalent to $r=1$ and $p=q$ because $p,q$ lie outside the prime support of $r$. Finally, the mass comparison in Lemma~\ref{lem:petersson-pairs-1} and the polynomial pointwise bound from \eqref{eq:petersson-pairs-2} show that changing the mass normalization makes a rapid difference after summing the block.
\end{proof}

The shared ingredients with the Maa\ss{} case are degree-two Hecke multiplicativity outside the fixed prime set, the Dirichlet zero-location premise and its smoothed consequence \eqref{eq:petersson-pairs-4}, additive Parseval and scaled Fourier Plancherel at the Kloosterman frequencies, and the stationary-phase and arithmetic Mellin evaluation of the means. The discrepancy implication and the block evaluation have been proved directly here, using the holomorphic trace, harmonic normalization, and signed Bessel kernel. In particular, the positive phase coefficient $\mathfrak a_{\mathrm{Pet}}$ in \eqref{eq:petersson-pairs-3} keeps the cosine density away from frequency zero without any separation condition on the height. This yields the holomorphic harmonic input \eqref{eq:main-1} in the support range $b<1+\tau/2$. Passage from that input to natural-weight proportions uses the weight comparison and transfer in Section~\ref{sec:quantitative}.
\section{Small spherical trace entries}\label{app:small-entries}
This section establishes two estimates for the level-one spherical Kuznetsov trace. The first is a cuspidal second-moment estimate for an individual Hecke coefficient. The second is an entrywise estimate for the full trace at comparable twisted prime indices below $T^3$. The full-trace estimate uses a directional bound for the long transform and a count of modulus pairs near equality of its two arguments.

We use $A_F(1,n)=\lambda_F(n)$, $A_F(n,1)=\overline{\lambda_F(n)}$, and $D_F=L(1,F,\Ad)>0$. Write $S_3$ for the Weyl group, and for $\mu_1+\mu_2+\mu_3=0$ set
\[
\nu=\tfrac13(\mu_1-\mu_2,\mu_2-\mu_3,\mu_3-\mu_1).
\]
The regular compact sets below are subsets of the imaginary plane separated from the three root walls. We take them to be Weyl invariant, adjoining their Weyl images if necessary. Implied constants may depend on these sets, the fixed packet exponents, and the fixed power cutoffs in each statement. In an arithmetic estimate with prescribed error $O_A(T^{-A})$, we choose the number of polynomial root zeros sufficiently large in terms of $A$ before letting $T$ tend to infinity.

\subsection{Packet normalization and arithmetic support}\label{sec:small-packet}
We normalize the packet by the identity term of the full trace. In this normalization the cuspidal trace has asymptotic mass one, and the full trace at comparable single indices reduces to the long terms.

\begin{lemma}\label{lem:small-packet}
Let $\eta>0$ be sufficiently small and fixed, and let $\omega$ range over a fixed regular compact set. Take a sufficiently large nonnegative integer $n_0$ as in Lemma~\ref{lem:support-25}.
For a prescribed power saving $O_A(T^{-A})$, choose $n_0$ in terms of $A$
and the fixed index range, and hold it fixed as $T\to\infty$.
Put $\ell_{\mathrm{pkt}}=T^{1-\eta}$ and define
\begin{align*}
 P_T(\mu)&\coloneqq\prod_{j=1}^3\prod_{k=0}^{n_0}
             \frac{\nu_j^2-(1+2k)^2/9}{T^2},\\
 H_{\omega,T}(\mu)&\coloneqq P_T(\mu)^2
   \left(\sum_{w\in S_3}\exp\left(\ell_{\mathrm{pkt}}^{-2}\sum_j((w\mu)_j-T\omega_j)^2\right)\right)^2.
\end{align*}
Let $\Delta_{\omega,T}$ be the identity coefficient at equal indices in the full trace with cuspidal weight $H_{\omega,T}/D_F$. Write $\mathcal K_{\omega,T}$ for this trace divided by $\Delta_{\omega,T}$, and $\mathcal C_{\omega,T}$ for its cuspidal part. Then
\begin{align*}
 \Delta_{\omega,T}&=\frac1{256\pi^5}\int_{\R^2}H_{\omega,T}(iu)\dd\nu_{\mathrm{sp}}(u)
     \asymp T^{5-2\eta},\\
 \dd\nu_{\mathrm{sp}}(u)&=\prod_{j<k}
      \left((u_j-u_k)\tanh\frac{\pi(u_j-u_k)}2\right)\dd u_1\dd u_2,
       \qquad u_3=-u_1-u_2.
\end{align*}
For positive integral pairs $\mathbf{m}=(m_1,m_2)$ and $\mathbf{n}=(n_1,n_2)$, put $\mathfrak I\coloneqq m_1m_2n_1n_2$. Then
\begin{equation}\label{eq:small-entries-1}
\mathcal C_{\omega,T}(A_F(\mathbf{n})\overline{A_F(\mathbf{m})})=\mathbf1_{\mathbf{n}=\mathbf{m}}
 +O_\varepsilon\!\left(T^{2\eta}(T\mathfrak I)^\varepsilon (T^{-4}\mathfrak I^{1/2}+T^{-2}\mathfrak I^{1/6})\right).
\end{equation}
In particular, $\mathcal C_{\omega,T}(1)=1+o(1)$ uniformly in $\omega$.

For $m,n\asymp Y\ll T^6$, the full entry at $(n,1),(m,1)$ equals $\mathbf1_{m=n}$ plus the four long terms below, with error $O_A(T^{-A})$:
\begin{equation}\label{eq:small-entries-2}
\begin{gathered}
 \sum_{D_1,D_2}\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2 n,m,1;D_1,D_2)}{D_1D_2}
           \mathcal K_{\omega,T}^{\mathrm{reg}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2),\\
 y_1=\frac{mD_2}{D_1^2},\qquad y_2=\frac{nD_1}{D_2^2},\qquad \mathfrak s_i\in\{\pm1\}.
\end{gathered}
\end{equation}
The moduli may be restricted to $D_i\ll YT^{-2+C_s\eta}$ for an absolute
constant $C_s$. The transform $\mathcal K_{\omega,T}^{\mathrm{reg}}$ is
identity-normalized as in Subsubsection~\ref{sec:signed-three}. We insert its smooth
Weyl-invariant cutoff to a fixed regular enlargement at scale $T$ only after
truncating the moduli at a fixed power of $T$.
\end{lemma}

\begin{proof}
The spherical Kuznetsov formula at nonzero integral indices requires a Weyl-invariant Schwartz test that is holomorphic in $|\Re\mu_j|<1/2+c$ and vanishes at $\mu_j-\mu_k=\pm1$ \cite[Theorem~10(0), arXiv v2]{But}. The Gaussian is Schwartz in the imaginary directions on bounded tubes, and the $k=0$ factors of $P_T$ supply the required zeros. In Buttcane's formula the cuspidal coefficient carries a factor $2\pi/3$ in (5). The identity kernel in (21) is one, and the spectral density in (19) has prefactor $1/(384\pi^4)$. On writing $\mu=iu$, each difference times its tangent contributes the negative of the corresponding real factor in $\dd\nu_{\mathrm{sp}}(u)$. The product of three such signs cancels the sign from $\dd \mu_1\dd \mu_2=-\dd u_1\dd u_2$. Multiplication by $3/(2\pi)$ gives the stated constant, with no additional Weyl divisor.

The packet is nonnegative on the unitary spectra. In fact, the multiset relation $\mu\sim-\bar\mu$ and the fact that $\omega$ is imaginary show that conjugation permutes the summands of the unsquared Gaussian sum. The polynomial $P_T$ is also real there, since its factors depend on the squared root differences. The Eisenstein measures in \cite[(6)--(7)]{But} are positive in this normalization. Consequently,
\[
 \mathcal C_{\omega,T}(U)\le\mathcal K_{\omega,T}(U)
\]
when $U$ is nonnegative on both spectra, as is the case for the squared modulus of a Hecke combination. For individual off-diagonal entries we use the signed formula instead of this comparison.

On a ball of radius $\ell_{\mathrm{pkt}}$ about a center in the imaginary plane, the squared polynomial is bounded above and below by positive constants, and the density is of order $T^3$. Integration on such a ball gives the lower bound of order $T^3\ell_{\mathrm{pkt}}^2$. For the upper bound, Cauchy--Schwarz bounds the square of the Gaussian sum by six times the sum of the six squared Gaussians. The latter absorb the growth of the polynomial and the density outside the center neighborhoods, giving the upper bound of the same order. The change from $\mu_1,\mu_2$ to $\nu_1,\nu_2$ has determinant $1/3$, and $\sum_j\mu_j^2=3\sum_j\nu_j^2$. This identifies the packet with the test in \cite[(3)]{BZ}. In the journal edition \cite[Theorem~3.3, journal edition]{BZ}, the unnormalized cuspidal error for this packet is bounded by
\[
 (T\mathfrak I)^\varepsilon(T\mathfrak I^{1/2}+T^3\mathfrak I^{1/6}).
\]
Here the exponent $7/64$ in that theorem can be replaced by $1/6$ since $\mathfrak I\ge1$. Its identity coefficient has prefactor $3/(256\pi^5)$ in the $\nu$ coordinates, which gives the same diagonal as above. We use this published diagonal rather than the one in arXiv v1. Dividing by $\Delta_{\omega,T}$ gives \eqref{eq:small-entries-1}, and setting $\mathfrak I=1$ gives the mass assertion.

For the full trace, take $m_1=m$, $n_1=n$, and $m_2=n_2=1$ in \cite[(13)--(15)]{BZ}. Relabeling $\mathfrak s_1=\alpha_2$ and $\mathfrak s_2=\alpha_1$ gives the signs and arguments in \eqref{eq:small-entries-2}. We use the truncation and support estimates in \cite[Sections~5.2--5.3, (5.3)--(5.6)]{BB}; see also \cite[(14)--(15)]{BZ}. For polynomially bounded indices and a regular Gaussian test of width $T^{1-\eta}$ with sufficiently many root zeros, these estimates first truncate the moduli at a fixed power of $T$ with prescribed power error. One may then insert the smooth regular spectral cutoff. A short transform is negligible for argument $\ll T^{3-O(\eta)}$. A long transform is negligible unless
\[
 \min(y_1^{1/3}y_2^{1/6},y_2^{1/3}y_1^{1/6})\gg T^{1-O(\eta)}.
\]
The polynomial in our test differs from \cite[(5.3)]{BB} only by a bounded center normalization bounded away from zero. The imaginary-plane cutoff lies at a fixed scaled distance from every center. After truncation the moduli and the number of terms are polynomially bounded, as are the coefficients by counting the summands in their finite exponential sums. Thus one may sum the negligible errors while retaining any prescribed power saving.

In the first short term of Buttcane--Zhou \cite[(13)]{BZ}, the modulus conditions give $D_1=nD_2^2$, so the argument has size $m/(nD_2^3)$. In the second short term, $D_1\mid D_2$ and $mD_2=D_1^2$, so $D_1=ma$ and $D_2=ma^2$ for a positive integer $a$. The argument in that term has size $n/(ma^3)$. Both arguments are $O(1)$ by comparability, so both short terms are negligible. The squares of the two long support quantities are $m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$. Their lower bounds give the asserted rectangle. On a dyadic index block one can take $Y$ to be the maximum index on the block and absorb the discarded terms in the same power error.
\end{proof}

\subsection{Directional decay of the long transform}\label{subsec:long-direction}
The long transform is concentrated near a point in two logarithmic coordinates. Away from equality of its two arguments, we use a direction in which the Bessel argument is stationary at that point but the spectral phase is not stationary.

\begin{lemma}\label{lem:small-direction}
Put $R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}$ and $q_{\mathrm{dir}}=\min(1,|R_{\mathrm{Bes}}-1|)$. Fix $A_{\mathrm{range}}>0$, $0<\delta<1/4$, and $0<\eta<\delta/20$. For $T^{-A_{\mathrm{range}}}\le y_i\le T^{A_{\mathrm{range}}}$, all four signs, and all regular packet centers, the transform of Subsection~\ref{sec:small-packet} satisfies
\begin{equation}\label{eq:small-entries-3}
\big|\mathcal K_{\omega,T}^{\mathrm{reg}}(\pm y_1,\pm y_2)\big|
 \ll T^{-2+\delta}\begin{cases}
 1,&q_{\mathrm{dir}}\le T^{-1+\delta},\\
 (Tq_{\mathrm{dir}})^{-1},&q_{\mathrm{dir}}>T^{-1+\delta}.
 \end{cases}
\end{equation}
In particular this bound applies on the retained ranges in \eqref{eq:small-entries-2}, with $A_{\mathrm{range}}$ sufficiently large. The coefficient of the exponent loss $\delta$ is absolute.
\end{lemma}

\begin{proof}
We use the Weyl-symmetrized Mellin kernel of Buttcane and Zhou
\cite[arXiv:1611.01253v1, (14), (17)--(18), and Section~4.1]{BZ}.
All equation and lemma numbers in this derivation refer to that edition.
In the unnumbered double Mellin integral at the start of Section~4.1,
following (18), put $s=s_1+s_2$ and $v=s_2$. These are the variables
called $s_1$ and $s_2$ in the unnumbered display following Lemma~4.3.
Set $r_{\mathrm{Mel}}=(y_2/y_1)^2$. Expand the three pairs of shifted
gamma ratios using (26) in Lemma~4.3, with Mellin integration variables
$z_a,u_{\mathrm{Mel}},w_{\mathrm{Mel}}$ in the order of shifts
$0,3\nu_1/2,-3\nu_2/2$. The common gamma ratio in (26) leaves the
squared gamma ratio of Lemma~4.4 in the outer integral. Before multiplication
by $r_{\mathrm{Mel}}^{-v}$ the powers from (26) are
\[
 z_a^{s-v}u_{\mathrm{Mel}}^{s-v-3\nu_1/2}w_{\mathrm{Mel}}^{s-v+3\nu_2/2}.
\]
The other factors are the powers $-2s$ of the absolute values of
$1+\sigma_1\sqrt{u_{\mathrm{Mel}}}$, $1+\sigma_2\sqrt{w_{\mathrm{Mel}}}$
and $1+\sigma_3\sqrt{z_a}$, after relabeling the signs. The inner Mellin
inversion in $v$, whose
single-factor form is (27) in Lemma~4.3, imposes
$r_{\mathrm{Mel}}z_au_{\mathrm{Mel}}w_{\mathrm{Mel}}=1$. Thus
$z_a=y_1^2/(y_2^2u_{\mathrm{Mel}}w_{\mathrm{Mel}})$ before inverting
$w_{\mathrm{Mel}}$. The combined power
$(\pi^2y_1)^{-2s}(z_au_{\mathrm{Mel}}w_{\mathrm{Mel}})^s$ is then
$(\pi^2y_2)^{-2s}$. Define
\[
 z_4\coloneqq y_2(1+\sigma_1\sqrt{u_{\mathrm{Mel}}})
 (1+\sigma_2\sqrt{w_{\mathrm{Mel}}})(1+\sigma_3\sqrt{z_a}).
\]
The outer Mellin inversion by Lemma~4.4 gives $K_0$ and $Y_0$ at the
common argument $4\pi\sqrt{|z_4|}$.
The relation $\mu_2=\nu_2-\nu_1$ rewrites the remaining spectral powers as
\begin{equation}\label{eq:long-mellin-powers}
 (y_2/y_1)^{\mu_2}u_{\mathrm{Mel}}^{-3\nu_1/2}w_{\mathrm{Mel}}^{3\nu_2/2}
   =(y_2u_{\mathrm{Mel}}^{3/2}/y_1)^{-\nu_1}(y_1/(y_2w_{\mathrm{Mel}}^{3/2}))^{-\nu_2}.
\end{equation}
The parity factors are bounded and constant away from the zero lines of the
negative factors, since $\sgn(1-\sqrt z)=\sgn(1-z)$ for $z>0$. The Mellin
identities in Section~4.1 thus determine the dependence on the two positive
variables.

To justify the inner inversion, take $\Re s=b\in(0,1/8)$ and
$\Re v=b/2$. In logarithmic coordinates the three functions from (26)
have modulus $O(e^{-b|u|/2})$ at infinity and at worst $O(|u|^{-2b})$
at zero, so they belong to $L^1\cap L^{3/2}$. Young's inequality puts
the convolution of two of them in $L^3$. H\"older's inequality then
bounds the triple convolution, and continuity of translations in
$L^{3/2}$ makes it continuous. With $s,\mu$ fixed, Stirling's formula
bounds each pair of gamma ratios by $O((1+|\Im v|)^{2b-1})$ as
$|\Im v|\to\infty$: the exponents from the two ratios add to $2b-1$.
The product is integrable in $\Im v$, so Fourier inversion evaluates
the convolution at the imposed product constraint.

For the outer integral, one may first insert $e^{-(\Im s/H)^2}$ and then
let $H$ tend to infinity. Integration against the bounded primitive of the
truncated outer integral gives its Riemannian value in this limit. On
$\Re s=b$, the forward Mellin transform in the proof of Lemma~4.4 is
absolutely convergent. In the logarithm of the Mellin argument it is the
Fourier transform of
\[
 e^{bu}\left[\frac2\pi K_0(4e^{u/4})-(-1)^{d_3}Y_0(4e^{u/4})\right],
\]
a continuous function that is bounded and integrable because $0<b<1/8$. Gaussian Fourier inversion convolves this function with an approximate identity. Removing the factor $e^{bu}$ therefore bounds the regularized answer by $O(a^{-b})$ at Mellin argument $a=(\pi^2|z_4|)^2$. On the imposed logarithmic plane, this majorant is integrable by the same triple-convolution bound applied to the absolute values of the three factors. The majorant is independent of the imaginary spectral coordinates. This also justifies integration against the compactly supported spectral test. Throughout, the fixed coefficients of the representation enter only as bounded factors.

Set $z_1=u_{\mathrm{Mel}}$ and $z_2=w_{\mathrm{Mel}}^{-1}$, and write
$z_3=z_a$. The two multiplicative measures are unchanged, and
$z_3=z_2y_1^2/(z_1y_2^2)$. The Bessel argument is $4\pi Z$, with
\begin{equation}\label{eq:long-reciprocal-bessel}
 Z^2=\left|\frac{y_2}{\sqrt{z_2}}\prod_{j=1}^3(1+\sigma_j\sqrt{z_j})\right|,
 \qquad \sigma_j\in\{\pm1\}.
\end{equation}
Indeed, $1+\sigma_2/\sqrt{z_2}=(\sqrt{z_2}+\sigma_2)/\sqrt{z_2}$. For $\sigma_2=-1$ this entails a fixed change of sign away from the zero. Put
\[
 \sqrt{z_1}=R_{\mathrm{Bes}}e^{t_1},\qquad \sqrt{z_2}=R_{\mathrm{Bes}}^{-1}e^{t_2},\qquad
 \sqrt{z_3}=R_{\mathrm{Bes}}e^{t_2-t_1}.
\]
These substitutions respect the relation defining $z_3$. The resulting measure is $4\dd t_1\dd t_2$ and the spectral factor is $e^{-3\nu_1t_1-3\nu_2t_2}$. Thus each summand in the transform is an integral over the $t$-plane of the Fourier transform of the spectral amplitude, multiplied by a bounded piecewise constant factor and a Bessel function at $4\pi Z(t)$.

We localize this integral using the width of the packet. In the coordinates $\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$, the spectral amplitude consists of the restricted packet, the density, and fixed factors including the Jacobian. Its derivatives of order $j$ have $L^1$ norm $O_j(T^3\ell_{\mathrm{pkt}}^{2-j})$. In fact, each product of two Gaussians is a Gaussian of width $\asymp \ell_{\mathrm{pkt}}$ centered at the midpoint of a pair of centers, times a factor of modulus at most one. Its $j$th derivatives have $L^1$ norm $O_j(\ell_{\mathrm{pkt}}^{2-j})$. On the regular cutoff the derivatives of order $k$ of the polynomial and cutoff are $O_k(T^{-k})$, and those of the density are $O_k(T^{3-k})$. Positive-order derivatives of the hyperbolic tangents there are exponentially small. The product rule gives the claim. Integration by parts in a coordinate of maximal $|t_i|$, followed by division by $\Delta_{\omega,T}$, bounds the normalized Fourier transform by $O_j((1+\ell_{\mathrm{pkt}}|t|)^{-j})$.

Put $\rho_T=T^{-1+2\eta}$ and insert $\vartheta_{\mathrm{ker}}(t/\rho_T)$,
where the smooth cutoff $\vartheta_{\mathrm{ker}}$ from
\eqref{eq:main-signed-bessel} equals one on $[-1,1]^2$ and is supported in
$[-2,2]^2$. The absolute value of either Bessel function is bounded by a constant times
\begin{equation}\label{eq:small-entries-4}
\begin{gathered}
 1+\log T+|t|+\sum_{j:\sigma_j=-1}\log^+\frac1{|\ell_j(t)|},\\
 (\ell_1,\ell_2,\ell_3)=(\log R_{\mathrm{Bes}}+t_1,-\log R_{\mathrm{Bes}}+t_2,\log R_{\mathrm{Bes}}+t_2-t_1).
\end{gathered}
\end{equation}
For $Z\le1$ the Bessel bound is $O(1+|\log Z|)$, while for $Z\ge1$ both functions are bounded. To control the logarithm, use $|1-e^v|\asymp |v|$ for $|v|\le1$. Away from these possible zeros the absolute logarithms of the factors grow at most linearly in $|v|$, and $|\log y_i|+|\log R_{\mathrm{Bes}}|\ll_{A_{\mathrm{range}}}\log T$ by the range of $y_i$ and the definition of $R_{\mathrm{Bes}}$.

Each logarithmic singularity in \eqref{eq:small-entries-4} has integral $O(a^2(1+|\log a|))$ over a square of side $a\le1$, uniformly in the constant term of its linear form. To see this, slice in a coordinate with coefficient $1$ or $-1$ and bound the integral on each resulting interval by $2\int_0^a\log^+(1/s)\dd s$. For $a\ge1$ a unit-square cover gives the bound $O(a^2)$. On the dyadic annuli $|t|\asymp 2^k\rho_T$ outside the cutoff, the Fourier decay and these integral bounds give a total of
\[
 O_j\!\left((\ell_{\mathrm{pkt}}\rho_T)^{-j}\rho_T^2(1+\log T+|\log\rho_T|)\right),\qquad j>4.
\]
Since $\ell_{\mathrm{pkt}}\rho_T=T^\eta$, this error is $O_A(T^{-A})$ for arbitrarily prescribed $A$. The same logarithmic integral bound and the $L^1$ norm of the amplitude give $O(\rho_T^2(1+\log T))$ on the retained square, after normalization. This proves the first case of \eqref{eq:small-entries-3}, including exact alignment.

Now suppose $q_{\mathrm{dir}}>T^{-1+\delta}$. Then $\rho_T/q_{\mathrm{dir}}\ll T^{2\eta-\delta}$ and the logarithmic distance from the center to any possible zero line is $\gg |\log R_{\mathrm{Bes}}|\gg q_{\mathrm{dir}}$. Hence the parity factors are constant on the retained square and $Z(t)>0$ there. For coordinate derivatives of total order $j\ge1$ we have
\begin{equation}\label{eq:small-entries-5}
 \partial^j\log Z(t)=O_j(q_{\mathrm{dir}}^{-j}),\qquad
 \partial^jZ(t)=O_j(Z(0)q_{\mathrm{dir}}^{-j}).
\end{equation}
For the first estimate, the $j$th derivative of $\log|1+\sigma e^v|$ has denominator $(1+\sigma e^v)^j$ and numerator a polynomial in $e^v$ of degree at most $j$ with zero constant term. It is bounded for $|v|\gg1$ and is $O_j(|v|^{-j})$ near the only possible zero, at $v=0$ for $\sigma=-1$. Integrating the first derivative over a segment of length $O(\rho_T)$ gives $Z(t)\asymp Z(0)$, and the chain rule gives the second estimate. The upper bounds for the factors are polynomial in $T$ by the range of $y_i$. On the cutoff, each possibly vanishing factor has $|\ell_j(t)|\gg q_{\mathrm{dir}}>T^{-1+\delta}$ in \eqref{eq:small-entries-4}. The same logarithmic estimate therefore gives $|\log Z|\ll_{A_{\mathrm{range}}}\log T$.

The direction used for integration by parts depends on the signs. For $f(x)=x/(1+x)$, the identity $f(x^{-1})=1-f(x)$ gives
\[
 2\nabla\log Z(0)=\bigl(f(\sigma_1 R_{\mathrm{Bes}})-f(\sigma_3 R_{\mathrm{Bes}}),\,
                       f(\sigma_3 R_{\mathrm{Bes}})-f(\sigma_2 R_{\mathrm{Bes}})\bigr).
\]
If $\sigma_1=\sigma_3$, choose $\mathbf e=(1,0)$. If $\sigma_3=\sigma_2$, one may choose $\mathbf e=(0,1)$. If neither equality holds then $\sigma_1=\sigma_2$, and we choose $\mathbf e=(1,1)$. In each case $\partial_{\mathbf e}Z(0)=0$. The spectral frequency in the chosen direction, in contrast, is $\gg T$ in absolute value on the support. The corresponding root is $\nu_1$, $\nu_2$, or $\nu_1+\nu_2=-\nu_3$, respectively.

If $Z(0)\ge T^{2-\delta}q_{\mathrm{dir}}^2$, then $Z(0)>T^\delta$. The large-argument bound $O(Z^{-1/2})$ and $Z(t)\asymp Z(0)$ give a normalized bound $O(\rho_T^2T^{-1+\delta/2}/q_{\mathrm{dir}})$. Otherwise, rescale $t=\rho_T\mathbf r$. By \eqref{eq:small-entries-5}, every positive-order derivative in direction $\mathbf e$ of $Z(\rho_T\mathbf r)$ is
\[
 O_j\bigl(Z(0)(\rho_T/q_{\mathrm{dir}})^2\bigr)=O_j(T^{-\delta+4\eta}).
\]
For the first derivative this follows from its vanishing at the center and the Hessian estimate. For derivatives of order at least two it follows directly from $\rho_T/q_{\mathrm{dir}}<1$. For $Z\ge1$, all fixed ordinary derivatives of $K_0(4\pi Z)$ and $Y_0(4\pi Z)$ are bounded by their large-argument expansions and recurrences. For $Z\le1$, each function has the form $a(Z^2)+\log Z\,b(Z^2)$, with $a,b$ given by convergent power series whose derivatives are bounded on $[0,1]$ \cite[10.31.2 and 10.8.2]{DLMF}. All positive-order scaled directional derivatives of $\log Z$ are bounded by \eqref{eq:small-entries-5}. Therefore each fixed directional derivative of the product of the cutoff and the Bessel factor is $O_j(1+\log T)$ in the scaled coordinates.

In this last case, keep $\boldsymbol{\nu}_{\mathrm{im}}$ fixed and integrate by parts in $\mathbf r$ along $\mathbf e$ against the linear spectral phase. The compact cutoff removes the boundary terms and each integration gains $O((T\rho_T)^{-1})=O(T^{-2\eta})$. The integral of the absolute spectral amplitude is $O(\Delta_{\omega,T})$. With $j$ integrations the normalized bound is $O_j(\rho_T^2(1+\log T)T^{-2j\eta})$, which is $O(T^{-3})$ for a sufficiently large fixed $j$. Finally $4\eta<\delta/5$, $1+\log T\ll_\delta T^{\delta/4}$, and $q_{\mathrm{dir}}\le1$. These inequalities, together with the negligible error from outside the cutoff, give \eqref{eq:small-entries-3} in all three cases.
\end{proof}

\subsection{Comparison with smooth harmonic averages}
Integration over the packet centers recovers a fixed smooth weight on the regular spectrum. A positive majorant controls the replacement error even for signed statistics.

\begin{lemma}\label{lem:small-harmonic}
Let $h$ be nonzero, nonnegative, smooth, and Weyl invariant, with compact support in the regular imaginary plane. Extend $h$ by zero on nontempered parameters and put $h_F=h(\mu_F/T)$ and $M_h=\sum_F h_F/D_F$. Then
\begin{equation}\label{eq:small-entries-6}
\begin{gathered}
 T^{-5}M_h\ \longrightarrow\ c_3\int_{\R^2}h(iu)\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2>0,\\
 c_3=1/(256\pi^5).
\end{gathered}
\end{equation}
Let $V$ be a fixed regular compact neighborhood of the support of $h$, and choose a larger fixed regular compact set of centers containing $V$ in its interior. Suppose $|U_F|\le \mathfrak G_F$, $\mathfrak G_F\ge0$, and $\mathcal C_{iv,T}(\mathfrak G)\ll B_T$ uniformly on the larger center set, where $B_T>0$ and $\mathfrak G_F/B_T$ is uniformly bounded by a fixed power of $1+T+\|\mu_F\|$. Define $\E_h U=M_h^{-1}\sum_F h_F U_F/D_F$. Then
\begin{equation}\label{eq:small-entries-7}
 \E_h U=\int\mathcal C_{iv,T}(U)\dd \beta_{h,T}(v)+o(B_T),
\end{equation}
where $\beta_{h,T}$ is the probability measure obtained by normalizing
\[
 \frac{h(iv)\Delta_{iv,T}}{\mathcal P_{\infty}(v)}\dd v_1\dd v_2,
 \qquad \mathcal P_{\infty}(v)\coloneqq\lim_{T\to\infty}P_T(Tiv)^2 .
\]
The error is uniform in families with uniform majorant, packet, and polynomial bounds. Thus uniform packet upper estimates for nonnegative statistics of size $B_T$ transfer with their leading constants, and signed estimates of that size transfer under the stated majorant hypothesis. A full-trace upper bound for $\mathfrak G$ suffices if $\mathfrak G$ is also nonnegative on the continuous spectrum.
\end{lemma}

\begin{proof}
The limit $\mathcal P_{\infty}$ is a product of even powers of root differences with a positive normalization. The convergence is uniform on compact sets, and $\mathcal P_{\infty}$ is positive on regular sets. Consider the integrated packet
\[
 H_{h,T}(\mu)\coloneqq\frac{T^{2\eta}}{\sqrt3\pi}
    \int_{\R^2}\frac{h(iv)}{\mathcal P_{\infty}(v)}H_{iv,T}(\mu)\dd v_1\dd v_2,
\]
where $h/\mathcal P_{\infty}$ is extended by zero off its support. We first show that $H_{h,T}(Tiu)=h(iu)+o(1)$ uniformly for $iu\in V$. Distinct Weyl images of $u$ are a fixed positive distance apart there. The midpoint formula for the sum of two squared distances then bounds every product of Gaussians with different centers by $O(e^{-cT^{2\eta}})$. In each squared Gaussian, change variables to $z=T^\eta(v-wu)$, with Jacobian $T^{-2\eta}$. The integral of the resulting Gaussian is $\pi/(2\sqrt3)$, since the quadratic form $2(z_1^2+z_2^2+(z_1+z_2)^2)$ has determinant $12$. Uniform continuity of $h/\mathcal P_{\infty}$ and Gaussian domination give the uniform limit
\[
 \frac{\pi}{2\sqrt3}\frac{h(iwu)}{\mathcal P_{\infty}(wu)}
\]
for each rescaled integral. By Weyl invariance these limits agree. With six squared Gaussians, the prefactor $1/(\sqrt3\pi)$ and the limit of $P_T(Tiu)^2$ give the claimed approximation.

The Gaussian tails are negligible outside $V$. On the unitary spectrum the real parts of the parameters are bounded, so their contribution to the real part of the Gaussian exponent is only $O(\ell_{\mathrm{pkt}}^{-2})$. If a unitary parameter has a nonzero real part, the multiset relation $\mu\sim-\bar\mu$ forces two coordinates to have equal imaginary parts. Its imaginary part is therefore on a wall, at scaled distance bounded below from every center in the support. For imaginary parameters outside $V$, the fixed neighborhood of the support gives the same separation. The resulting Gaussian decay is faster than any power of $T$, and also faster than any power of $\|\Im\mu\|$ when that norm is sufficiently large compared to $T$. This absorbs the polynomial prefactor and persists under center integration.

There are $O((1+R_{\mathrm{sp}})^5)$ spherical level-one cusp forms with $\|\mu_F\|\le R_{\mathrm{sp}}$, by Miller's Weyl law for $\SL_3(\Z)$ \cite[Theorem~1.2]{Mil}. Also $1/D_F\ll(1+\|\mu_F\|)^C$ by Brumley's polynomial lower bound for the self Rankin--Selberg residue \cite[Theorem~3]{Br}: the analytic conductor of the unitary representation at fixed level is polynomially bounded in $1+\|\mu_F\|$. Splitting the cusp sum into a ball of radius $O(T)$ and dyadic shells beyond it, these bounds show that the discarded weight contributes $O_A(B_T T^{-A})$ against any statistic of absolute value at most $B_T(1+T+\|\mu_F\|)^C$.

The identity coefficients integrated with the same weight give
\[
 I_{h,T}\coloneqq\frac{T^{2\eta}}{\sqrt3\pi}
   \int_{\R^2}\frac{h(iv)}{\mathcal P_{\infty}(v)}\Delta_{iv,T}\dd v_1\dd v_2.
\]
By Lemma~\ref{lem:small-packet}, this equals $(256\pi^5)^{-1}$ times the integral of $H_{h,T}$ against $\dd\nu_{\mathrm{sp}}$. Upon rescaling the two imaginary coordinates by $T$, the area element contributes $T^2$, and the density divided by $T^3$ tends uniformly on regular compact sets to $\prod_{j<k}|u_j-u_k|$. Outside the regular enlargement, the same Gaussian separation shows that the integral against the polynomially bounded density is negligible. The uniform approximation on $V$ thus gives convergence of $T^{-5}I_{h,T}$ to the right side of \eqref{eq:small-entries-6}.

To replace the weight in the cuspidal sum, choose a smooth nonnegative Weyl-invariant function $g$ supported in the larger regular center set and equal to one on $V$. The approximation just proved gives $H_{g,T}(Tiu)\ge1/2$ for $iu\in V$ and all large $T$. The packet estimate for $\mathfrak G$, integrated with the weight for $g$, gives
\[
 \sum_{\mu_F/T\in V}\frac{\mathfrak G_F}{D_F}
   \le 2\sum_F\frac{H_{g,T}(\mu_F)\mathfrak G_F}{D_F}\ll T^5 B_T.
\]
Here we use positivity of the packet on the unitary spectrum and $\Delta_{iv,T}\asymp T^{5-2\eta}$. The uniform approximation on $V$ now gives a replacement error $o(T^5B_T)$ there, and the polynomial bound on $\mathfrak G_F/B_T$ gives the negligible tail outside $V$.

Taking $U=\mathfrak G=B_T=1$, the uniform cuspidal mass estimate of Subsection~\ref{sec:small-packet} shows that the integrated cuspidal mass is $(1+o(1))I_{h,T}$. The replacement bound then gives $M_h=(1+o(1))I_{h,T}$, proving \eqref{eq:small-entries-6}. For general $U$, the integrated cuspidal sum is exactly $I_{h,T}\int\mathcal C_{iv,T}(U)\dd \beta_{h,T}(v)$. The integral is $O(B_T)$ by the majorant hypothesis. Dividing the replacement estimate by $M_h$ gives \eqref{eq:small-entries-7}. The full-trace upper bound for an eligible majorant uses only the nonnegative comparison in Subsection~\ref{sec:small-packet}. The comparison uses harmonic weights, and its error is $o(B_T)$ even when the signed full-trace packet estimate itself has a sharper rate.
\end{proof}

\begin{corollary}\label{cor:small-prime-law}
At any fixed finite set of primes the joint limiting harmonic distribution of the Satake classes under $\E_h$ is the product of the conjugacy-class laws of Haar $\SU(3)$.
\end{corollary}

\begin{proof}
The Hecke and Casselman--Shalika identities identify the irreducible characters at a prime $p$ with $A_F(p^a,p^b)$ for $a,b\ge0$ \cite[Proposition~5.1]{Zhou}. The two nonnegative integers run through all highest-weight labels, and interchanging them only interchanges the dual fundamental weights. By multiplicativity, a product of characters at distinct primes is a single fixed coefficient $A_F(\mathbf{n})$. Taking the other index to be $(1,1)$ in \eqref{eq:small-entries-1} shows that its packet mean tends to $\mathbf1_{\mathbf{n}=(1,1)}$. The same estimate at equal indices bounds its second moment, so Cauchy--Schwarz bounds its absolute first moment uniformly in the centers. Its absolute value is an eligible majorant in \eqref{eq:small-entries-7}, since the fixed Hecke operators have bounded eigenvalues, as also follows from the local Satake bounds. The limits therefore agree with those for independent Haar classes by character orthogonality.

To pass from characters to continuous tests, fix a compact annulus containing all three Satake coordinates at each of the primes under consideration. Such an annulus follows from the local bound for unitary unramified cuspidal parameters \cite[Theorem~1]{BlBr}. Restrict to triples in the annulus with product one and with $\{\bar\alpha_j\}=\{\alpha_j^{-1}\}$. The resulting compact quotient by permutations contains both the spectral classes and the Haar classes. On the product of these quotients, the symmetric Laurent polynomial algebra contains the constants and is closed under conjugation by the unitary relation. It separates classes because the elementary symmetric functions recover the unordered roots. The Schur polynomial basis, together with the product-one relation, spans this algebra by products of irreducible characters. Stone--Weierstrass now gives the claimed convergence for every continuous test on the compact set.
\end{proof}

\subsection{Second moments of individual coefficients}\label{sec:small-single}
The general-index cuspidal estimate gives an asymptotic second moment for a single coefficient, without using the directional estimate for the long transform.

\begin{lemma}\label{lem:small-second-moment}
Fix $0\le\delta_{\mathrm{len}}<1/2$. Uniformly for positive integers $n\le T^{3+\delta_{\mathrm{len}}}$,
\[
 \E_h|\lambda_F(n)|^2=1+o(1),
 \qquad\text{and in particular}\qquad \E_h|\lambda_F(n)|^2\ll_{h,\delta_{\mathrm{len}}}1.
\]
\end{lemma}

\begin{proof}
Take $\mathbf{m}=\mathbf{n}=(n,1)$ in \eqref{eq:small-entries-1}. Then $\mathfrak I=n^2$, and for $T>1$ we have $T\mathfrak I=Tn^2\le T^{7+2\delta_{\mathrm{len}}}<T^8$. Hence
\[
 \mathcal C_{\omega,T}(|\lambda_F(n)|^2)
  =1+O\!\left(T^{2\eta+8\varepsilon}(T^{-1+\delta_{\mathrm{len}}}+T^{-1+\delta_{\mathrm{len}}/3})\right).
\]
Choose $\eta$ and $\varepsilon$ small enough that the error is $o(1)$. The statistic is its own nonnegative majorant of bounded packet mean. It is also polynomially bounded uniformly in the stated range: the unitary Satake bounds and the complete symmetric polynomial formula give $|\lambda_F(p^k)|\le\binom{k+2}{2}p^{Ck}$, and multiplicativity gives a fixed polynomial bound in $n$. We may therefore apply \eqref{eq:small-entries-7} with $B_T=1$.
\end{proof}

\subsection{The squarefull parts of the moduli}\label{sec:small-squarefull}
We separate primes that divide both moduli exactly once from the other common primes. At the former the exact local factor is smaller than the general bound.

\begin{lemma}\label{lem:small-squarefull}
For $D\ge1$, put $D^\square\coloneqq\prod_{\ell^a\parallel D,\ a\ge2}\ell^a$. Let $m=l_1p$ and $n=l_2q$, with $l_1,l_2$ fixed positive integers and $p,q$ integers that are units modulo $D_1D_2$. If $D_i\le T^{A_{\mathrm{range}}}$ for fixed $A_{\mathrm{range}}$, then for all signs
\begin{equation}\label{eq:small-entries-8}
 \frac{|\Kl_3(\pm1,\pm n,m,1;D_1,D_2)|}{\sqrt{D_1D_2}}
   \ll_{\varepsilon,A_{\mathrm{range}},l_1,l_2} T^\varepsilon (D_1^\square D_2^\square)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
Use the Kloosterman sum of \cite[(1.1)]{BB}, with $(a,c)$ paired at the first modulus and $(b,c_2)$ at the second. For nonzero integral arguments and positive moduli, the level-one form of Stevens' estimate, with the pairing in \cite[Lemma~5, (4.1)]{BBM}, is
\[
 \frac{|\Kl_3(a,b,c,c_2;E_1,E_2)|}{\sqrt{E_1E_2}}
 \ll_\varepsilon (E_1E_2)^\varepsilon
    \sqrt{(E_1,E_2)(ac,[E_1,E_2])(bc_2,[E_1,E_2])}.
\]
The multiplicativity formula of \cite[(6.3)]{Bl}, based on \cite[Property~4.7]{BFG}, splits the sum at a factorization $D_i=b_iF_i$ with $(b_1b_2,F_1F_2)=1$. The two resulting sums have unit twists in the first two arguments and retain the last two arguments. Divisibility of the paired products by powers of the local primes is therefore unchanged. For coprime moduli, the formula
\[
 \Kl_3(a,b,c,c_2;F_1,F_2)=\Kl_2(aF_2,c;F_1)\Kl_2(c_2F_1,b;F_2)
\]
in \cite[(1.2)]{BB} exhibits the pairing explicitly.

Split off precisely the primes $\ell$ that divide both moduli to exponent one and do not divide $l_1l_2$. All four arguments at such primes are units by hypothesis. At $(\ell,\ell)$ the sum is $\ell+1$ \cite[(1.3)]{BB}, so the product of the normalized factors is bounded by $\prod_{\ell\mid D_1D_2}(1+1/\ell)\ll_\varepsilon (D_1D_2)^\varepsilon$. Indeed, $1+1/\ell\le\ell^\varepsilon$ for all sufficiently large primes, and the finitely many smaller ones contribute a bounded factor.

Apply Stevens' estimate once to the remaining pair $(E_1,E_2)$. The two paired-argument gcd factors are at most $l_1$ and $l_2$, respectively, by the unit hypotheses and the unit twists. At a common prime of exponents $a,b$, the common-modulus factor is $\ell^{\min(a,b)/2}$. If $a,b\ge2$, then $2\min(a,b)\le a+b$, so it is bounded by $\ell^{(a+b)/4}$. If one exponent is $1$ and the other is $j\ge2$, then $1/2\le j/4$. In both cases the corresponding factor of $(D_1^\square D_2^\square)^{1/4}$ suffices. If $a=b=1$, the prime divides $l_1l_2$ by construction, so the product of those factors is bounded in terms of the fixed twists. Primes dividing just one modulus contribute nothing to $(E_1,E_2)$. The factorization is trivial at moduli $(1,1)$, where $S=1$. Since $D_i\le T^{A_{\mathrm{range}}}$, choosing the preliminary $\varepsilon$ small enough gives \eqref{eq:small-entries-8}.
\end{proof}

\subsection{Modulus bands and the full trace below the conductor}\label{sec:small-summation}
The directional bound is weakest when the two Bessel arguments nearly coincide. We count the weighted modulus pairs in each band about this ratio, including the pairs with exact equality.

\begin{lemma}\label{lem:small-modulus-bands}
For $a(D)\coloneqq (D^\square)^{1/4}/\sqrt D$ and $U\ge1$,
\[
 \sum_{D\le U}(D^\square)^{1/2}\ll_\varepsilon U^{1+\varepsilon}.
\]
Fix $k>0$ bounded above and away from zero. Write $r_{\mathrm{mod}}=kD_2/D_1$ and take $D_i\in[U_i,2U_i)$ with $U_i\le T^{A_{\mathrm{range}}}$. For $0\le\Xi\le1/2$, the sum of $a(D_1)a(D_2)$ over $|r_{\mathrm{mod}}-1|\le\Xi$ is zero unless $U_1\asymp U_2$. When $U_1\asymp U_2$, it is $O_\varepsilon(T^\varepsilon(1+\Xi U))$, with $U=\max(U_1,U_2)$. The sum with no restriction on $r_{\mathrm{mod}}$ is $O_\varepsilon(T^\varepsilon\sqrt{U_1U_2})$.
\end{lemma}

\begin{proof}
For each squarefull part $A\le U$, at most $U/A$ integers $D\le U$ have that part. Hence
\[
 \sum_{D\le U}(D^\square)^{1/2}
 \le U\sum_{\substack{A\le U\\ A\,\text{squarefull}}}A^{-1/2}
 \le U^{1+\varepsilon}\prod_\ell\left(1+\sum_{j\ge2}\ell^{-j(1/2+\varepsilon)}\right).
\]
The product converges because the inner sum is $O_\varepsilon(\ell^{-1-2\varepsilon})$. In particular, $\sum_{D\in[U_i,2U_i)}a(D)^2\ll_\varepsilon U_i^\varepsilon$. Applying Cauchy--Schwarz in each variable and using $U_i\le T^{A_{\mathrm{range}}}$ gives the unrestricted bound, after decreasing the preliminary $\varepsilon$.

A nonempty band requires comparable moduli, since $1/2\le r_{\mathrm{mod}}\le3/2$. For fixed $D_1$, the possible $D_2$ lie between $(1-\Xi)D_1/k$ and $(1+\Xi)D_1/k$. For fixed $D_2$, the endpoints for $D_1$ are $kD_2/(1+\Xi)$ and $kD_2/(1-\Xi)$. Both intervals have length $O(\Xi U)$, so each row and each column contains at most $O(1+\Xi U)$ integer pairs. Cauchy--Schwarz over the band bounds the sum by the square root of a product. In the first factor use the row count and $\sum a(D_1)^2$; in the second use the column count and $\sum a(D_2)^2$. This proves the band bound, retaining the contribution of exact alignment and of bands containing at most one entry in each row, without assuming a continuous density of moduli.
\end{proof}

\begin{lemma}\label{lem:small-full-entry}
Fix positive integers $l_1,l_2$ and positive constants $\delta_1,\upsilon$. For primes $p,q\in[X,2X]\cap[2,T^{3-\delta_1}]$, put $m=l_1p$ and $n=l_2q$. For sufficiently small fixed packet exponents, the full trace at equal as well as unequal indices satisfies
\begin{equation}\label{eq:small-entries-9}
 \mathcal K_{\omega,T}(A_F(m,1)\overline{A_F(n,1)})
  =\mathbf1_{m=n}+O_{l_1,l_2,\delta_1,\upsilon}(T^{-2+\upsilon})
\end{equation}
uniformly in the indices and the packet center.
\end{lemma}

\begin{proof}
We may replace $\delta_1$ by $\min(\delta_1,1)$. Subsection~\ref{sec:small-packet} restricts the moduli to $D_i\ll_{l_1,l_2}XT^{-2+C_s\eta}$. For $C_s\eta<1$ these moduli are smaller than $p,q$ for all sufficiently large $T$, so both primes are units modulo $D_1D_2$. If there are any primes in the stated range, then $X\le T^{3-\delta_1}$. Taking $C_s\eta<\delta_1/4$, we obtain dyadic scales $U_i=O_{l_1,l_2}(T^{1-\delta_1/2})$ for the retained moduli. We disregard empty rectangles. The ratio from \eqref{eq:small-entries-2} is
\[
 R_{\mathrm{Bes}}=(y_1/y_2)^{1/3}=(m/n)^{1/3}D_2/D_1.
\]
Both $(m/n)^{1/3}$ and its reciprocal are bounded in terms of the fixed twists.

Fix a dyadic pair of scales and one of the four signs. By \eqref{eq:small-entries-8}, the absolute arithmetic factor in \eqref{eq:small-entries-2} is $O(T^\varepsilon a(D_1)a(D_2))$. Factor out $T^{-2+\delta}$ from \eqref{eq:small-entries-3}. The remaining sum of the weights $a(D_1)a(D_2)$ in $|R_{\mathrm{Bes}}-1|\le\Xi_0=T^{-1+\delta}$ is $O_\varepsilon(T^\varepsilon(1+\Xi_0 U))=O_\varepsilon(T^\varepsilon)$ by the modulus-band estimate of Subsection~\ref{sec:small-summation}, provided $\delta<\delta_1/2$. In each successive band $\Xi/2<|R_{\mathrm{Bes}}-1|\le\Xi$ above $\Xi_0$, up to $1/2$, the directional gain is $O((T\Xi)^{-1})$. Truncating the last band at $1/2$ if necessary, the sum with this gain is
\[
 O_\varepsilon\bigl(T^\varepsilon((T\Xi)^{-1}+U/T)\bigr)=O_\varepsilon(T^\varepsilon),
\]
since $\Xi\ge\Xi_0$. For $|R_{\mathrm{Bes}}-1|>1/2$, we use $q_{\mathrm{dir}}\ge1/2$ and the unrestricted modulus-band bound. The resulting sum is $O_\varepsilon(T^\varepsilon\sqrt{U_1U_2}/T)=O_\varepsilon(T^\varepsilon)$, whether or not the two scales are comparable.

There are $O((1+\log T)^3)$ choices of scale pair and band. Choose $\delta<\min(\delta_1/4,\upsilon/4,1/4)$, then $\eta<\delta/20$ small enough for the restrictions involving $C_s\eta$. With the preliminary arithmetic and counting exponents sufficiently small in terms of $\upsilon$, summing over all bands, scales, and signs gives $O(T^{-2+\upsilon})$. This also absorbs the power errors from Subsection~\ref{sec:small-packet}. Finally, the spectral weights are real, so reversing the index order conjugates the full trace and leaves the diagonal unchanged. This gives the order of the indices in \eqref{eq:small-entries-9}.
\end{proof}

The two trace estimates have different scopes. Subsection~\ref{sec:small-single} treats the smooth cuspidal second moment up to $T^{3+\delta_{\mathrm{len}}}$, whereas Subsection~\ref{sec:small-summation} treats a signed packet entry, including both Eisenstein terms, below $T^{3-\delta_1}$. The arithmetic estimate \eqref{eq:small-entries-8} holds at all polynomially bounded moduli under its unit hypotheses. The long-transform estimate is a bound on values; it does not give a differentiated kernel estimate or an above-conductor signed block main term.
\section{The spherical discrepancy below the first extended range}\label{app:spherical-pairs}

We estimate the part of the spherical long-Weyl prime sum in which at least one prime measure is replaced by its discrepancy from the progression mean. The proof uses localization in the ratio of the moduli and a Fourier bound whose dependence on the moduli is retained until the final summation in Lemma~\ref{lem:spherical-pairs-5}.

\subsection{Packet trace and kernel coordinates}

We use the full spherical Kuznetsov trace with the analytic packet normalized by its identity contribution. Fix positive integers $l_1,l_2$, a parameter $0<\Delta<1/2$, a small fixed $\varepsilon_{\mathrm{tr}}>0$, and a length $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{3+\Delta}$. The variables $x,y$ range over a fixed compact box in $(0,\infty)^2$ containing the support of the smooth weight $\mathcal A(x,y)$. Write $P_\vartheta=1+|\vartheta|$ and assume that each fixed-order seminorm of $\mathcal A$ is bounded by a fixed power of $P_\vartheta$. The packet center ranges over a fixed regular compact set, and all estimates are uniform on these sets. Put
\[
\begin{split}
w&\coloneqq T\log(x/y),\\
B_\vartheta(w)&\coloneqq \int H(v)H\big(v+\vartheta/(3T\log T)\big)e^{-i\sigma vw}\dd v,\qquad \sigma=\pm1,
\end{split}
\]
where $H$ is fixed, smooth, and compactly supported. All fixed derivatives of $B_\vartheta$ have uniform Schwartz bounds in $w$. Indeed, differentiation in $w$ introduces powers of $v$, and integration by parts in $v$ then gives arbitrary decay. The first factor $H$ fixes the support in $v$, and translation does not change the derivative bounds for the second factor. The estimates here use the displayed weight directly and require no height separation.

The signed packet trace in Lemmas~\ref{lem:matched} and~\ref{lem:support-54} includes the cuspidal and both the maximal and minimal Eisenstein contributions. For the analytic packet of width $T^{1-\eta}$, divide the trace by its identity diagonal $\Delta_{\omega,T}\asymp T^{5-2\eta}$. At $m=l_1p$ and $n=l_2q$, the resulting trace of $A_F(n,1)\overline{A_F(m,1)}$ is the sum of $\mathbf1_{m=n}$, the two short terms, and the following expression summed over $\mathfrak s_1,\mathfrak s_2=\pm1$:
\begin{equation}\label{eq:spherical-pairs-1}
\sum_{D_1,D_2\ge1}\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2n,m,1;D_1,D_2)}{D_1D_2}
\frac{\Phi_{\omega,T}^{\mathrm{an}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2)}{\Delta_{\omega,T}},\qquad
 y_1=\frac{mD_2}{D_1^2},\quad y_2=\frac{nD_1}{D_2^2}.
\end{equation}
We use the exact trace and identity normalization of Buttcane \cite[Theorem~10(0), (5)--(7), (19), and (21)]{But}, arXiv:1708.09685v2. The packet is Weyl-invariant, holomorphic and Schwartz in the required tube, and vanishes at the required root shifts. With cusp weight $1/L(1,F,\mathrm{Ad})$, the identity density in real coordinates $\mu_j=iu_j$, $u_3=-u_1-u_2$, is
\[
\frac{1}{256\pi^5}\prod_{j<k}(u_j-u_k)\tanh\big(\pi(u_j-u_k)/2\big)\dd u_1\dd u_2.
\]
The factor $1/(256\pi^5)$ is the product of Buttcane's $1/(384\pi^4)$ and the cusp-weight conversion factor $3/(2\pi)$. Regularity gives a density of order $T^3$ on a packet of volume $\asymp T^{2-2\eta}$, as required for the stated order of $\Delta_{\omega,T}$. This diagonal, rather than the actual cuspidal mass, is the normalizing factor. The indexing in \eqref{eq:spherical-pairs-1} also follows from the signed long-Weyl term of Buttcane--Zhou \cite[arXiv:1611.01253v1, Section~4, equation~(13)]{BZ} by taking $(m_1,m_2)=(m,1)$ and $(n_1,n_2)=(n,1)$.

The trace can be truncated uniformly for comparable $m,n\asymp X$ at polynomial scale by Lemmas~\ref{lem:matched} and~\ref{lem:support-54}. The divisibility relations give absolute arguments $m/(nD_2^3)$ and $n/(ma^3)$, with $a\in\mathbb N$, in the two short terms. These arguments are $O(1)$ and so lie below the short-kernel threshold of Blomer--Buttcane \cite[Section~5.3]{BB}, arXiv:1512.01152. For the long term, we truncate the moduli on the analytic packet before restricting the spectrum smoothly to a slightly enlarged regular imaginary set. The support bound \cite[Section~5.2, (5.6)]{BB} allows us, up to rapid errors, to require
\[
\min(y_1^{1/3}y_2^{1/6},y_2^{1/3}y_1^{1/6})\gg T^{1-O(\eta)}.
\]
The squares of the two expressions in the minimum are $m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$, respectively. We therefore take a single rectangle $D_i\le U_*$, where $U_*\ll XT^{-2+O(\eta)}$, with a sufficiently large constant for the entire box. This truncation has no sharp moving boundary in $(x,y)$. It also ensures that both moduli are smaller than either prime. The ensuing discrepancy calculation starts with this truncated long term.

On this rectangle we replace the unrestricted normalized transform
$\Phi_{\omega,T}^{\mathrm{an}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2)/\Delta_{\omega,T}$
in \eqref{eq:spherical-pairs-1} by the restricted, identity-normalized
transform $\mathcal K_{\omega,T}^{\mathrm{reg}}(-\mathfrak s_1y_1,-\mathfrak s_2y_2)$ of
Subsubsection~\ref{sec:signed-three}. Gaussian decay off the fixed regular
enlargement makes the restriction error rapidly decreasing even after
multiplication by the polynomially bounded arithmetic coefficients and
summation over the rectangle. For the subsequent calculation, extend the
restricted transform to the whole box by taking $m=l_1Xx$ and $n=l_2Xy$,
and put
\[
 D_+\coloneqq\max(D_1,D_2),\qquad r_0\coloneqq(l_1/l_2)^{1/3}D_2/D_1,
 \qquad r\coloneqq r_0e^{w/(3T)}.
\]
In $\kappa=3\boldsymbol{\nu}_{\mathrm{im}}$, with $\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$, use the pushforward
density $a_{\omega,T}(\kappa)\dd\kappa$ of \eqref{eq:main-signed-bessel}.
This density is independent of $(t,x,y)$ and has $L^1$ norm $O(1)$.
Its support satisfies $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$
and $|\kappa|\ll T$.
The restricted transform $\mathcal K_{\omega,T}^{\mathrm{reg}}$ is a fixed
finite linear combination of integrals of the form
\begin{equation}\label{eq:spherical-pairs-2}
\int a_{\omega,T}(\kappa)\int \vartheta_{\mathrm{ker}}(t/\rho_T)\e^{-\ii\kappa\cdot t}
 c(t,r)\,\mathcal J_{\mathrm{Bes}}(4\pi Z)\dd t\dd\kappa.
\end{equation}
The only error in this representation of the restricted transform comes
from inserting $\vartheta_{\mathrm{ker}}(t/\rho_T)$. It is
$O_{A_{\mathrm{err}}}(T^{-A_{\mathrm{err}}})$ in value for every prescribed
$A_{\mathrm{err}}>0$. Here $t=(t_1,t_2)$, $\vartheta_{\mathrm{ker}}$ is the cutoff fixed in
\eqref{eq:main-signed-bessel}, and $\mathcal J_{\mathrm{Bes}}$ is either
$K_0$ or $Y_0$. For each sign choice $\varepsilon_j=\pm1$ the coordinates are
\begin{equation}\label{eq:spherical-pairs-3}
\begin{split}
 L_1&=\log r+t_1,\qquad L_2=-\log r+t_2,\qquad L_3=\log r+t_2-t_1,\\
 Z^2&=y_2r e^{-t_2}\prod_{j=1}^3|1+\varepsilon_j e^{L_j}|,\qquad y_2=l_2XyD_1/D_2^2.
\end{split}
\end{equation}
The bounded multiplier $c(t,r)$ is constant on each region where the signs of the $L_j$ with $\varepsilon_j=-1$ are fixed.

The real kernel is given by Buttcane and Zhou
\cite[arXiv:1611.01253v1, Lemma~4.2, equations~(19)--(20)]{BZ}.
The spectral powers are given by the Mellin derivation in
Subsection~\ref{subsec:long-direction}.
In \eqref{eq:long-mellin-powers}, take $z_1=u_{\mathrm{Mel}}$ and
$z_2=w_{\mathrm{Mel}}^{-1}$. The Mellin constraint then gives
$z_3=z_2y_1^2/(z_1y_2^2)$. The spectral powers become
$(y_2z_1^{3/2}/y_1)^{-\nu_1}(y_1z_2^{3/2}/y_2)^{-\nu_2}$.
Substituting $\sqrt{z_1}=re^{t_1}$ and $\sqrt{z_2}=r^{-1}e^{t_2}$ in
these powers gives $e^{-3\nu_1t_1-3\nu_2t_2}=e^{-i\kappa\cdot t}$.
The third root frequency is determined by $\nu_1+\nu_2=-\nu_3$.
The multiplicative measure becomes $4\dd t_1\dd t_2$, and the factor
$y_2/\sqrt{z_2}$ in the Bessel argument \eqref{eq:long-reciprocal-bessel}
becomes $y_2r e^{-t_2}$. This gives \eqref{eq:spherical-pairs-3}.

The parity coefficients are constant on each of the stated regions.
For external signs $\alpha=(-\mathfrak s_1,-\mathfrak s_2)$, they include
$(\varepsilon_1\varepsilon_3\alpha_1)^{d_1}(\varepsilon_2\alpha_2)^{d_2}$,
with $d_i=0,1$. The Bessels occur in the combination
$(2/\pi)K_0-(-1)^{d_1+d_2-2d_1d_2}Y_0$, multiplied by sign powers.
For $z_j>0$, the factors $1+\varepsilon_j z_j$ and
$1+\varepsilon_j\sqrt{z_j}$ have the same sign. Inverting the second
variable changes the sign of a negative factor by the fixed sign $-1$,
which contributes only to the fixed parity coefficient. Thus any
dependence of the multipliers on $t,r$ comes from the signs of the $L_j$
with $\varepsilon_j=-1$. The estimates use only the fixed coefficients
in the identity-normalized trace, not the value of the constant in the
signed kernel comparison.

The cutoff in \eqref{eq:spherical-pairs-2} follows from spectral Fourier decay. After division by $\Delta_{\omega,T}$, the regularly restricted spectral density times the packet has $L^1$ norm $O(1)$, and its derivatives of order $j$ have $L^1$ norm $O_j(T^{-j(1-\eta)})$. The rescaled Gaussians and the fixed polynomial factor satisfy these bounds, and derivatives of the regular restriction and density are $O_j(T^{-j})$ relative to the density scale. Integration by parts in the spectral variables therefore gives $O_N((1+T^{1-\eta}|t|)^{-N})$. For polynomially bounded $y_i,r$ and their reciprocals, the elementary Bessel bounds and \eqref{eq:spherical-pairs-3} give
\begin{equation}\label{eq:spherical-pairs-4}
 |\mathcal J_{\mathrm{Bes}}(4\pi Z)|\ll 1+\log T+|t|+\sum_{\varepsilon_j=-1}\log^+(1/|L_j|).
\end{equation}
For large $Z$ the Bessels are bounded, and for small $Z$ they are $O(1+|\log Z|)$. The only additional logarithms in that range come from the zeros of the negative factors. Integrating in a coordinate normal to the corresponding line bounds the integral of each logarithm uniformly on translated unit squares, and on a square of side $b\le1$ the bound is $O(b^2(1+|\log b|))$. We can thus sum the integrals over dyadic annuli outside the cutoff. Since $T^{1-\eta}\rho_T=T^\eta$, taking $N$ sufficiently large gives the
rapid value error for the restricted transform. This bound comes from
the integral itself and does not assert derivative bounds for the
omitted tail. We differentiate only after inserting the smooth cutoffs
in the retained integral, rather than differentiating the errors or
the pointwise estimate \eqref{eq:small-entries-3}.

\subsection{Arithmetic bounds and the prime discrepancy}

We need an arithmetic supremum bound for the long sum and an estimate for the prime discrepancy against multiplicative characters.

\begin{lemma}\label{lem:spherical-pairs-1}
For each of the four choices of signs in \eqref{eq:spherical-pairs-1}, define on the product of the unit groups
\[
 U(a,b)\coloneqq\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b,l_1a,1;D_1,D_2)}{\sqrt{D_1D_2}}.
\]
Write $D^\square$ for the product of the exact prime powers in $D$ whose exponents are at least two. For polynomially bounded $D_i$ and $V\ge1$, one has
\begin{equation}\label{eq:spherical-pairs-5}
 \|U\|_\infty\ll_{\varepsilon,l_1,l_2}T^\varepsilon(D_1^\square D_2^\square)^{1/4},
 \qquad \sum_{D\le V}(D^\square)^{1/2}\ll_\varepsilon V^{1+\varepsilon}.
\end{equation}
\end{lemma}

\begin{proof}
The phase arguments use $a$ only modulo $D_1$ and $b$ only modulo $D_2$. By the Chinese remainder theorem we may choose representatives coprime to $D_1D_2$, imposing residue $1$ at each prime dividing only the other modulus. Blomer's factorization \cite[(6.3)]{Bl} separates coprime modulus factors with complementary unit twists. In particular, we can split off every common prime $p\nmid l_1l_2$ that occurs to exponent one in both moduli. All four arguments are units at such a prime, and the local sum at $(p,p)$ is $p+1$ by Blomer--Buttcane \cite[(1.3)]{BB}. The product of the corresponding normalized factors $1+1/p$ is bounded by a divisor function.

On the remaining moduli $d_1,d_2$, apply the level-one Stevens estimate of Blomer--Buttcane--Maga \cite[(4.1)]{BBM}. In the convention of \eqref{eq:spherical-pairs-1}, for nonzero arguments $k_1,k_2,k_3,k_4$ it bounds the normalized sum by a constant depending on $\varepsilon'$ times
\[
 (d_1d_2)^{\varepsilon'}\big((d_1,d_2)(k_1k_3,[d_1,d_2])(k_2k_4,[d_1,d_2])\big)^{1/2}.
\]
The two argument gcds are bounded by $l_1$ and $l_2$, respectively, because the twists and the chosen representatives are units. At a common prime of exponents $e,f\ge2$, the gcd term to the power $1/2$ is absorbed by the squarefull factors because $2\min(e,f)\le e+f$. If one exponent is one and the other is at least two, then twice the minimum is bounded by the larger exponent alone. The remaining primes with $e=f=1$ divide the fixed product $l_1l_2$. Since the moduli are polynomially bounded, the divisor function and the auxiliary power $(d_1d_2)^{\varepsilon'}$ are absorbed by $T^\varepsilon$ upon taking the auxiliary losses sufficiently small. This proves the first estimate, also above the conductor.

For the second estimate, there are at most $V/a$ integers $D\le V$ with $D^\square=a$. The resulting bound is $V\sum_{a\le V,\,a\ \mathrm{squarefull}}a^{-1/2}$. After extracting $V^\varepsilon$, the sum is bounded by the convergent product $\prod_p(1+\sum_{e\ge2}p^{-e(1/2+\varepsilon)})$.
\end{proof}

\begin{lemma}\label{lem:spherical-pairs-2}
Let $X$ be as above, let $c$ be a positive integer with $c\le T^{C_0}$ for fixed $C_0$, and let $a$ be a unit modulo $c$. Define the signed measure on the fixed positive range of the prime variable by
\[
 \dd E_{c,a}(z)\coloneqq X^{-1/2}\left(\sum_{p\equiv a\ (c)}(\log p)\,\delta_{p/X}
 -\frac{X}{\varphi(c)}\dd z\right).
\]
For a fixed smooth compactly supported test $\phi_0$ on the positive axis, a Dirichlet character $\chi$ modulo $c$, and $\zeta\in\mathbb R$, one has
\begin{equation}\label{eq:spherical-pairs-6}
 \left|E_{c,\chi}(\phi_0(z)z^{i\zeta})\right|\ll_{\phi_0,C_0}\log^2(2T+|\zeta|),
 \qquad E_{c,\chi}\coloneqq\sum_a^*\chi(a)E_{c,a}.
\end{equation}
With uniform probability measure on the unit groups, the sum of the absolute values of the character coefficients of $U$ is at most $\sqrt{D_1D_2}\|U\|_\infty$. If one variable is averaged uniformly over its unit group, the corresponding bound is $\sqrt{D_i}\|U\|_\infty$ for the remaining modulus $D_i$.
\end{lemma}

\begin{proof}
We use the Dirichlet zero-location input of Subsection~\ref{sec:inputs}: all zeros of a primitive Dirichlet $L$-function in $0<\Re s<1$ lie on $\Re s=1/2$, at every ordinate and including conductor one. This applies to the primitive character inducing $\chi$, whose positive conductor divides $c$ and is one when $\chi$ is principal. No automorphic zero-location hypothesis is used.

We first replace the prime sum by the sum over prime powers. The number of possible bases of powers of exponent $j\ge2$ in the support is $O(X^{1/j})$, and there are $O(\log X)$ exponents. Thus the error is $O_{\phi_0}(\sqrt X\log^2(2X))$. Replacing $\chi$ by its primitive inducer changes only powers of primes dividing $c$, for a further error $O_{\phi_0}(\log(2c)\log(2X))$. These bounds are absolute since $|z^{i\zeta}|=1$.

For the primitive sum use the smooth explicit formula of Helfgott
\cite[Section~9.1, Lemma~9.1.1 and (9.4)]{Helfgott}, arXiv:1501.05438v2.
Write the Mellin transform as
\[
 \Mel\phi_0(s)=\int_0^\infty\phi_0(z)z^{s-1}\dd z.
\]
Shift the integral of $-(L'/L)(s)X^s\Mel\phi_0(s+i\zeta)$ from $\Re s=2$
to $\Re s=-1/2$. The pole at $1$ in the principal case gives
$X\Mel\phi_0(1+i\zeta)$, exactly the mean removed by character orthogonality. A possible trivial zero at $0$ contributes $O_{\phi_0}(1)$. On the new line the functional equation and the absolutely convergent logarithmic derivative on the reflected line give a contribution $O_{\phi_0}(X^{-1/2}\log(2c(2+|\zeta|)))$. Indeed, on the fixed strip, integration by parts in $\log z$ gives Mellin decay $O_{N,\phi_0}((1+|\Im s+\zeta|)^{-N})$. This decay also justifies removing the horizontal segments. The unit-interval zero count permits choosing their heights at distance $\gg1/\log(2c(2+|\Im s|))$ from the zeros, where partial fractions give a polynomial bound in the logarithm for the logarithmic derivative.

The unit-interval count at height $v$ for primitive conductor $q\ge1$ is $O(\log(2q(2+|v|)))$ \cite[Section~9.1, (9.25)--(9.26)]{Helfgott}. With $\Re\varrho=1/2$ for each nontrivial zero $\varrho$, the total contribution of the zero residues is bounded by
\[
 \sqrt X\sum_{\varrho}O_{\phi_0}\big((1+|\Im\varrho+\zeta|)^{-3}\big)
 \ll_{\phi_0}\sqrt X\log(2c(2+|\zeta|)).
\]
Here the summation over unit intervals about $-\zeta$ converges with the stated logarithmic bound. Dividing all errors by $\sqrt X$ and using the polynomial scale of $X$ and $c$ gives \eqref{eq:spherical-pairs-6}.

The character coefficient estimates follow from Parseval and Cauchy--Schwarz. The squared coefficient norm is the squared $L^2$ norm under uniform probability measure, bounded by $\|U\|_\infty^2$. There are $\varphi(D_1)\varphi(D_2)\le D_1D_2$ character pairs, and after averaging there are at most $D_i$ characters. The uniform average has supremum norm at most $\|U\|_\infty$, so the same reasoning applies to it.
\end{proof}

\subsection{Localization near the modulus ratio}

We first restrict the height variable and the modulus ratio in value, before taking any Fourier transforms. The three spectral frequencies bounded away from zero in \eqref{eq:spherical-pairs-2} allow a choice of direction adapted to each Bessel phase.

\begin{lemma}\label{lem:spherical-pairs-3}
Choose $0<\varepsilon<1/100$ and $0<\eta<\varepsilon/10$ with $\varepsilon/4+4\eta<(1-2\Delta)/4$. After multiplying \eqref{eq:spherical-pairs-2} by $\mathcal A(x,y)B_\vartheta(w)/\sqrt{xy}$, one may restrict to $|w|\le 2T^\varepsilon$ and to moduli with $|r_0-1|\le T^{-1+10\varepsilon}$. The uniform value error is $O_{A_{\mathrm{err}}}(P_\vartheta^C T^{-A_{\mathrm{err}}})$ for any fixed $A_{\mathrm{err}}$. This restriction also holds before the prime means are subtracted.
\end{lemma}

\begin{proof}
On the square $|t_i|\le2\rho_T$, integrating \eqref{eq:spherical-pairs-4} gives $O(\rho_T^2(1+\log T))$ uniformly, even when the square meets the singular lines. The Schwartz bounds for $B_\vartheta$ therefore permit a smooth cutoff in $w/T^\varepsilon$ that is one on $[-1,1]$ and supported in $[-2,2]$.

Suppose $|r_0-1|>T^{-1+10\varepsilon}$ on this height range. When $r$ is close to $1$, we have $|r-r_0|\ll T^{-1+\varepsilon}$ and hence
\[
 q_{\mathrm{arg}}\coloneqq|r-1|\asymp |r_0-1|\gg\rho_T.
\]
The square thus avoids the singular lines, as it also does when $r$ is bounded away from $1$. In either case $c(t,r)$ is constant on the square. It suffices to prove rapid decay for the inner integral at each fixed $\kappa$ in the spectral support, since the normalized amplitude has bounded $L^1$ norm.

Put $f(z)=z/(1+z)$. Differentiating \eqref{eq:spherical-pairs-3} where its factors are nonzero gives
\begin{equation}\label{eq:spherical-pairs-7}
 2\nabla_t\log Z(0)=\big(f(\varepsilon_1r)-f(\varepsilon_3r),\ f(\varepsilon_3r)-f(\varepsilon_2r)\big).
\end{equation}
In the second component we used $f(z^{-1})=1-f(z)$. Two signs agree, so at least one of the directions $\mathbf e=(1,0),(0,1),(1,1)$ annihilates the derivative at zero. In each such direction $|\kappa\cdot\mathbf e|\gg T$. If the signs are mixed and $q_{\mathrm{arg}}$ is small, at least one coordinate of \eqref{eq:spherical-pairs-7} has size $\asymp q_{\mathrm{arg}}^{-1}$, because $f(-r)=r/(r-1)$ and $f(r)$ stays bounded. Let $n_-$ denote the number of negative signs.

First consider $r$ bounded away from $1$, say $|r-1|\ge c$ with a small fixed $c>0$. Every positive-order derivative of $Z$ on the square is $O_j(\sqrt{X/D_+})$. To see this when $r>1+c$, extract the exponentials from factors $1$ and $3$ in \eqref{eq:spherical-pairs-3}. This writes $Z^2$ as $y_2r^3$ times a factor bounded away from zero, whose positive-order derivatives are $O_j(1/r)$. The resulting derivatives of $Z$ are $O_j(\sqrt{y_2r})=O_j(\sqrt{X/D_+})$, since $D_+\asymp D_2$. When $r<1-c$, extract $r^{-1}e^{t_2}$ from factor $2$. The prefactor is then $y_2$, and the remaining factor is bounded away from zero with derivatives $O_j(r)$. This time the bound follows from $\sqrt{y_2}r\ll\sqrt{X/D_+}$ and $D_+\asymp D_1$. The same bound holds when all signs are positive and $r$ is near $1$, by direct differentiation with the factors bounded away from zero.

In the scaled variable $t/\rho_T$, the first derivative of $Z$ along $\mathbf e$ is $O(\rho_T^2\sqrt X)$, by its vanishing at zero and the Hessian bound. The same bound holds for every higher directional derivative. It is $o(1)$ since $\rho_T^2\sqrt X\ll T^{-1/2+\Delta/2+4\eta}$. The factorizations above also bound the positive-order scaled derivatives of $\log Z$ and place $Z$ and its reciprocal at polynomial scales. For $Z\ge1$ the ordinary Bessel derivatives are bounded. For $Z\le1$ we differentiate the series in $Z^2$ and their logarithmic multiples using the bounds for derivatives of $\log Z$ \cite[Sections~10.8, 10.31, 10.17, and 10.40]{DLMF}. In both cases the scaled directional derivatives of the Bessel factor are $O_j(1+\log T)$. Integrating by parts in this direction against the linear spectral phase gives a factor $(T\rho_T)^{-1}=T^{-2\eta}$ each time. In particular, the all-positive contribution is rapidly small also when $r$ is near $1$ in the retained range.

It remains to treat $q_{\mathrm{arg}}<c$ and $n_->0$ outside the retained ratio range. The two moduli are comparable, and every negative affine distance is $\asymp q_{\mathrm{arg}}$ on the square. Thus
\[
 Z(t)\asymp Z_0\coloneqq Z(0)\asymp \sqrt{X/D_+}\,q_{\mathrm{arg}}^{n_-/2}.
\]
Positive-order derivatives of $\log Z$ are $O_j(q_{\mathrm{arg}}^{-j})$ and those of $Z$ are $O_j(Z_0q_{\mathrm{arg}}^{-j})$.

For $n_-=3$ we need a lower bound for $D_+q_{\mathrm{arg}}$. Write $\alpha=(l_1/l_2)^{1/3}$. If $\alpha$ is irrational, Roth's theorem \cite{Roth} gives $|\alpha-a/b|\gg_{\alpha,\varepsilon} b^{-2-\varepsilon}$ for reduced rationals $a/b$. The reduced denominator of $D_1/D_2$ is at most $D_2\asymp D_+$. If $\alpha=e_1/e_2$ is rational in lowest terms, the nonzero integer $e_1D_2-e_2D_1$ gives $|\alpha-D_1/D_2|\ge(e_2D_2)^{-1}$, since the excluded ratio range does not contain equality. In either case $q_{\mathrm{arg}}\asymp (D_2/D_1)|\alpha-D_1/D_2|$ gives $D_+q_{\mathrm{arg}}\gg D_+^{-1-\varepsilon}$. The ratio restriction also gives $D_+q_{\mathrm{arg}}\gg D_+/T$. Applying the former bound for $D_+\le T^{1/2}$ and the latter for $D_+\ge T^{1/2}$ yields $D_+q_{\mathrm{arg}}\gg T^{-1/2-\varepsilon/2}$.

Use the direction $\mathbf e$ in which the first derivative vanishes at zero. The Hessian bounds the first scaled derivative by $O(\rho_T^2 Z_0/q_{\mathrm{arg}}^2)$, and all higher scaled derivatives have this bound since $\rho_T/q_{\mathrm{arg}}\ll1$. For $n_-=3$ this is
\begin{equation}\label{eq:spherical-pairs-8}
 O\big(\rho_T^2 Z_0/q_{\mathrm{arg}}^2\big)
 =O\big(\rho_T^2\sqrt{X/(D_+q_{\mathrm{arg}})}\big)
 =O(T^{-1/4+\Delta/2+4\eta+\varepsilon/4})=o(1).
\end{equation}
Here the last exponent is negative by hypothesis. The scaled logarithmic derivatives are bounded and $Z\asymp Z_0$ lies at polynomial scales, so the same Bessel differentiation and spectral integration by parts apply. They also apply when $n_-=1,2$ and $Z_0/q_{\mathrm{arg}}\le T^{1+3\varepsilon}$, since then $\rho_T^2Z_0/q_{\mathrm{arg}}^2\ll T^{4\eta-7\varepsilon}$.

In the remaining mixed-sign case we take the coordinate in which \eqref{eq:spherical-pairs-7} has a large logarithmic derivative. Its modulus remains $\asymp 1/q_{\mathrm{arg}}$ on the square because the variation is $O(\rho_T/q_{\mathrm{arg}}^2)$. Here $Z_0\gg T^{13\varepsilon}$, so the $K_0$ term is rapidly small. For $Y_0(4\pi Z)$ we use the large-argument expansion into the phases $e^{\pm4\pi iZ}$ with symbols of order $-1/2$, and a remainder of arbitrarily high inverse power of $Z$ \cite[Sections~10.17(i)--(iii) and 10.40]{DLMF}. In the chosen scaled coordinate, the Bessel part of each phase dominates the linear spectral derivative, which is $O(\rho_T T)$. Thus the full phase has first derivative of modulus $\gg\rho_T Z_0/q_{\mathrm{arg}}\gg T^{3\varepsilon}$, and derivatives of order $j\ge2$ are $O_j((\rho_T Z_0/q_{\mathrm{arg}})(\rho_T/q_{\mathrm{arg}})^{j-1})$. The symbol derivatives are bounded because $|\partial^j Z|\ll_j Z_0(\rho_T/q_{\mathrm{arg}})^j$ in the scaled coordinate. The phase bounds show that each fixed derivative of the reciprocal first derivative is $O_j((\rho_T Z_0/q_{\mathrm{arg}})^{-1})$. Repeated integration by parts in that coordinate therefore gives arbitrary power decay. The asymptotic remainder does as well if sufficiently many terms are taken. This proves the ratio restriction as a bound in value.
\end{proof}

\subsection{Fourier norms on the retained range}

We bound the Fourier norm of the localized kernel and of its one-variable integrals. The small neighborhoods of the logarithmic singularities can be removed in value, after which rescaling each support interval gives bounds uniform even at the exact ratio.

\begin{lemma}\label{lem:spherical-pairs-4}
Under the hypotheses of Lemma~\ref{lem:spherical-pairs-3}, set $u=\log y$ and $\Lambda_{\mathrm{Bes}}=1+(T^\Delta/D_+)^{1/2}$. Let $F(x,y)$ be the kernel multiplied by $\mathcal A(x,y)B_\vartheta(w)/\sqrt{xy}$ and by the height cutoff. For the retained moduli there is a smooth replacement of $F$ with uniform value error $O_{A_{\mathrm{err}}}(P_\vartheta^C T^{-A_{\mathrm{err}}})$ for any prescribed $A_{\mathrm{err}}$. For this replacement and every fixed integer $h\ge0$, one has
\begin{equation}\label{eq:spherical-pairs-9}
\begin{split}
 \int |\widehat F_{u,w}(\xi)|\log^h(2T+T|\xi|)\dd\xi
 &\ll_h P_\vartheta^C T^{-2+O(\varepsilon)}\Lambda_{\mathrm{Bes}},\\
 \int \big|\widehat{\textstyle\int F(x,y)\dd x}_{\log y}(\xi)\big|
 \log^h(2T+|\xi|)\dd\xi
 &\ll_h P_\vartheta^C T^{-3+O(\varepsilon)}\Lambda_{\mathrm{Bes}}.
\end{split}
\end{equation}
The second bound also holds for the $\dd y$ integral with transform in $\log x$. The Fourier transforms and their inversion use angular frequencies.
\end{lemma}

\begin{proof}
The all-positive contribution is rapidly small by the directional estimate in Lemma~\ref{lem:spherical-pairs-3}. On the retained range, $D_1\asymp D_2$ and $|\log r|+\rho_T\ll T^{-1+10\varepsilon}$. When $n_-=3$, \eqref{eq:spherical-pairs-3} therefore gives
\[
 Z\ll \sqrt{X/D_+}\,T^{-3/2+15\varepsilon}\ll T^{15\varepsilon}\Lambda_{\mathrm{Bes}}.
\]
For $n_-=1,2$ we insert a smooth cutoff supported on $Z\le2T^{C_1\varepsilon}$ and equal to one for $Z\le T^{C_1\varepsilon}$, where $C_1$ is a sufficiently large fixed constant. We next bound the omitted part in value.

On $Z\ge T^{C_1\varepsilon}$, each negative distance satisfies $|L_j|\gg T^{-4}$ for large $T$. Indeed, \eqref{eq:spherical-pairs-3} gives $Z^2\ll(X/D_+)\prod_{\varepsilon_j=-1}|L_j|$, with $X/D_+\ll T^{3+\Delta}$ and all other distances at most one. Consequently we can partition the signed distances for the negative factors into $O((\log T)^2)$ smooth dyadic pieces, where the absolute distances are comparable to their scales $s_j$. Put $s=\min s_j$. The normals $(1,0),(0,1),(-1,1)$ to the affine forms have pairwise determinant of absolute value one. Choose a bounded vector $\mathbf v$ with $\partial_{\mathbf v}L_j=1$ for a form at scale $s$ and $\partial_{\mathbf v}L_k=0$ for the other negative form, if present. For the scaled derivative $\mathcal D=s\partial_{\mathbf v}$ we obtain
\[
 \mathcal D\log Z=\frac{s}{2L_j}+O(s),\qquad |\mathcal D^m\log Z|\ll_m1\quad(m\ge1).
\]
The first formula follows by subtracting $\log|L|$ from $\log|1-e^L|$ to leave a smooth function near zero. The positive factors and the prefactor have bounded derivatives before scaling, and the other negative form is fixed along $\mathbf v$. It follows that $|\mathcal DZ|\asymp Z$ and all further scaled derivatives are $O_m(Z)$.

The linear spectral phase has scaled derivative $O(Ts)\ll T^{10\varepsilon}$. The derivatives of $\vartheta_{\mathrm{ker}}(t/\rho_T)$ of order $m$ are $O_m((1+s/\rho_T)^m)\ll_m T^{10m\varepsilon}$. The signed dyadic cutoffs have bounded scaled derivatives, as does the cutoff in $Z$ by the logarithmic derivative bounds on its transition. If $C_1>10$ with fixed slack, the full first derivative for either of the two $Y_0$ phases has size $\asymp Z$ and all higher derivatives are $O_m(Z)$. Each fixed derivative of the reciprocal first derivative is therefore $O_m(Z^{-1})$. With the symbol expansions used in Lemma~\ref{lem:spherical-pairs-3}, $N$ integrations by parts give a gain of at least $T^{-(C_1-10)N\varepsilon}$. The $K_0$ term and the high-order asymptotic remainders are rapidly small in absolute value on this range. This justifies the cutoff inside the integral without imposing a pointwise condition on $Z$ for individual prime pairs after integration.

We now remove the strips $|L_j|\le T^{-A_0}$ for the negative factors, using smooth cutoffs transitioning up to a fixed multiple of this width, with $A_0$ fixed and large. At fixed $(x,y)$ their union in the square has area $O(\rho_T T^{-A_0})$, since each normal has a coordinate of magnitude one. The $L^2$ norm on the square of the bound in \eqref{eq:spherical-pairs-4} is $O(\rho_T\log T)$. In fact, integrate the squared logarithm of each affine distance first in a coordinate of unit slope. On any interval of length $4\rho_T$ its integral is $O(\rho_T(1+|\log\rho_T|)^2)$, uniformly in the translation, by monotonicity in the absolute distance. Cauchy--Schwarz now gives an error $O(\rho_T^{3/2}T^{-A_0/2}\log T)$ before multiplication by the smooth block weight. We may choose $A_0$ to obtain any prescribed power saving. The argument allows intersecting strips and applies without change when $r_0=1$.

At fixed $t$, we decompose the remaining integrand into smooth signed dyadic pieces for the negative $L_j$. The scales range from $\gg T^{-A_0}$ to $O(T^{-1+10\varepsilon})$, and the sign coefficient is constant on each piece. Since $\partial_w L_j=\pm(3T)^{-1}$, the form with shortest scale $s$ confines $w$ to an interval of length $O(Ts)$ on each choice of sign. Intersecting with the height cutoff gives length $O(\lambda_s)$, where $\lambda_s=\min(T^\varepsilon,Ts)$. Translate this interval and rescale by $\lambda_s$ to work in $(u,\widetilde w)$ on a rectangle of bounded side lengths and area. Both $\lambda_s$ and its reciprocal are polynomially bounded.

Since $\lambda_s/T\le s$, every fixed derivative in the rescaled variable of the logarithm of an absolute signed distance is bounded. The same scaling bounds the derivatives of the dyadic and small-strip cutoffs. The distances do not depend on $u$. Differentiation in $u$ acts only on the common factor $y=e^u$ in \eqref{eq:spherical-pairs-3} and on smooth weights, so mixed derivatives satisfy the same bounds. In the mixed-sign cases these bounds also control derivatives of the $Z$ cutoff on its transition. The retained distances and the polynomial scales in \eqref{eq:spherical-pairs-3} give
\[
 T^{-C(A_0)}\ll Z\ll T^{C_2\varepsilon}\Lambda_{\mathrm{Bes}}
\]
for a fixed $C_2$ independent of $A_0$. When $Z\le1$, the power series and logarithmic terms give a bound $O_j(1+\log T)$ for the rescaled Bessel derivatives of order up to $j$. When $Z\ge1$, ordinary Bessel derivatives are bounded and the rescaled derivatives of $Z$ are $O_j(Z)$. The multivariable chain rule then bounds rescaled Bessel derivatives of order $j$ by $O_j((1+Z)^j)$ in that range.

The height weight has derivatives bounded by $O_j(T^{j\varepsilon})$ after rescaling, and the smooth height cutoff has bounded rescaled derivatives. The weight $\mathcal A/\sqrt{xy}$ retains polynomial dependence on $P_\vartheta$ uniformly on the box, allowing the factor $T^{j\varepsilon}$ for the rescaling. Thus, with $\Lambda_{\mathrm F}=T^{C_3\varepsilon}\Lambda_{\mathrm{Bes}}$ and a fixed sufficiently large $C_3$, the rescaled integrand $G$, excluding the spectral and $t$-cutoff factors independent of $(u,w)$, satisfies
\begin{equation}\label{eq:spherical-pairs-10}
 \max_{|\beta|=j}\|\partial^\beta G\|_\infty
 \ll_j P_\vartheta^C(1+\log T)\Lambda_{\mathrm F}^j,\qquad 0\le j\le3.
\end{equation}
The exponent $C$ depends only on finitely many seminorm bounds for $\mathcal A$. The preceding bounds for errors in value use only its supremum norm.

On the disk $|\xi|\le \Lambda_{\mathrm F}$, Plancherel and Cauchy--Schwarz bound the Fourier integral by $O(P_\vartheta^C \Lambda_{\mathrm F}(1+\log T))$, by \eqref{eq:spherical-pairs-10} with $j=0$ and the bounded support area. On the annulus $2^k\Lambda_{\mathrm F}\le|\xi|\le2^{k+1}\Lambda_{\mathrm F}$, the three-derivative bound gives Fourier $L^2$ norm $O(2^{-3k}P_\vartheta^C(1+\log T))$. Multiplying by the square root $O(2^k\Lambda_{\mathrm F})$ of the annulus area gives an $L^1$ bound $O(2^{-2k}P_\vartheta^C \Lambda_{\mathrm F}(1+\log T))$. Translation and rescaling in the spatial variables leave the unweighted Fourier $L^1$ norm unchanged. Upon undoing the rescaling, the logarithmic weight is $O_h((1+k+\log T)^h)$ on each annulus, because $T$, $\Lambda_{\mathrm F}$, and $\lambda_s^{-1}$ are polynomially bounded. The same bound with $k=0$ applies on the disk. We sum over the annuli and the $O_{A_0}((\log T)^3)$ pieces and then integrate in $t$ and $\kappa$ by the triangle inequality. These integrals supply the area $O(\rho_T^2)$ and the amplitude norm $O(1)$. Since $4\eta=O(\varepsilon)$, the first estimate of \eqref{eq:spherical-pairs-9} follows after absorbing fixed powers of logarithms into $T^{O(\varepsilon)}$.

For the $\dd x$ integral, hold $u=\log y$ fixed and use $\dd x=(x/T)\dd w$. At fixed $w$, the support has bounded length in $u$ and its first three derivatives obey \eqref{eq:spherical-pairs-10}, also after including the bounded smooth factor $x$. The one-dimensional versions of the preceding disk and annulus bounds give factors $\Lambda_{\mathrm F}^{1/2}$ and $2^{-5k/2}\Lambda_{\mathrm F}^{1/2}$ in place of $\Lambda_{\mathrm F}$ and $2^{-2k}\Lambda_{\mathrm F}$. Using $\Lambda_{\mathrm F}^{1/2}\le \Lambda_{\mathrm F}$, integration over $|w|\le2T^\varepsilon$ and the Jacobian factor $1/T$ give the second bound in \eqref{eq:spherical-pairs-9}. For the $\dd y$ integral, the Fourier variable is dual to $\log x=u+w/T$, a translation at fixed $w$. The absolute Jacobian is $(y/T)|\dd w|$, so the same estimate applies.
\end{proof}

\subsection{Summation of the discrepancy terms}

We sum the localized estimates using the Bessel scale $\Lambda_{\mathrm{Bes}}$ in each modulus band. Its dependence on the moduli gives the same power saving for the single and double discrepancies.

\begin{lemma}\label{lem:spherical-pairs-5}
For the signed packet trace and kernel of Lemmas~\ref{lem:matched}, \ref{lem:support-54}, and~\ref{lem:support-22}, expand the two prime measures in the truncated long term of \eqref{eq:spherical-pairs-1} into their means and discrepancies. The sum of the three products containing at least one discrepancy is $O(P_\vartheta^C T^{-1+2\Delta+O(\varepsilon)})$. The bound holds for every sign pair and includes the terms with $p=q$. It is independent of the estimate for the product of the two means.
\end{lemma}

\begin{proof}
On the compact box the discrepancy measures satisfy $\sum_a^*\|E_{c,a}\|_{\rm TV}\ll \sqrt X\log(2X)$. Indeed, the total prime weight is $O(X\log(2X))$ and the total weight of the means is $O(X)$ before dividing by $\sqrt X$. Together with the polynomial bounds for the moduli, the number of modulus pairs, and the arithmetic coefficients in \eqref{eq:spherical-pairs-5}, this allows us to discard the errors in value from Lemmas~\ref{lem:spherical-pairs-3} and~\ref{lem:spherical-pairs-4} before Fourier inversion. In each of the three products, taking the value-error power sufficiently large makes the total error rapidly small. The short terms and the long tails have already been discarded in truncating the trace of the original prime block. Within the remaining rectangle every prime is a unit for both moduli, and the expansion discards no term with $p=q$.

We first estimate the sum over moduli with the factor $\Lambda_{\mathrm{Bes}}$. In a dyadic band $V\le D_+<2V$, the retained ratio implies $D_1\asymp D_2\asymp V$. For each fixed value of either modulus, Lemma~\ref{lem:spherical-pairs-3} confines the other to an interval of length $O(VT^{-1+10\varepsilon})$. By Cauchy--Schwarz and the squarefull sum in \eqref{eq:spherical-pairs-5},
\[
\begin{split}
 \sum_{\rm pairs}(D_1^\square D_2^\square)^{1/4}
 &\le \bigg(\sum_{\rm pairs}(D_1^\square)^{1/2}\bigg)^{1/2}
       \bigg(\sum_{\rm pairs}(D_2^\square)^{1/2}\bigg)^{1/2}\\
 &\ll (1+VT^{-1+10\varepsilon})V^{1+\varepsilon}.
\end{split}
\]
Multiplying by $T^\varepsilon\Lambda_{\mathrm{Bes}}/\sqrt{D_1D_2}$ bounds the contribution of the band to the desired sum by
\[
 T^{O(\varepsilon)}(1+V/T)(1+T^{\Delta/2}/\sqrt V)
\]
up to an absolute constant. Since $1\le V\ll T^{1+\Delta+O(\eta)}$, the four terms in the product are bounded, respectively, by $1$, $O(T^{\Delta+O(\eta)})$, $T^{\Delta/2}$, and $O(T^{\Delta-1/2+O(\eta)})$. Summing over the logarithmically many bands gives
\begin{equation}\label{eq:spherical-pairs-11}
 \sum_{\substack{D_i\le U_*\\ |r_0-1|\le T^{-1+10\varepsilon}}}
 \frac{\|U\|_\infty\Lambda_{\mathrm{Bes}}}{\sqrt{D_1D_2}}\ll T^{\Delta+O(\varepsilon)}.
\end{equation}

In the long prime block, the two prime measures carry an outside factor $1/X$ because $1/\sqrt{pq}=1/(X\sqrt{xy})$ and $1/\sqrt{xy}$ is already included in $F$. The factor $\sqrt X$ in each discrepancy cancels $1/X$ in the double discrepancy. Expand $U$ in multiplicative characters and use Fourier inversion in $(u,w)$. For the exponential $e^{i(\xi_1u+\xi_2w)}$ the angular frequencies in $\log x$ and $\log y$ are $T\xi_2$ and $\xi_1-T\xi_2$, respectively. We may insert fixed smooth cutoffs $\phi_0$ that are one on the respective projections of the support of $F$. By \eqref{eq:spherical-pairs-6} the product of the resulting character tests of the discrepancies is $O(\log^4(2T+T|\xi|))$, which is integrable against the absolute Fourier transform by \eqref{eq:spherical-pairs-9}. Lemma~\ref{lem:spherical-pairs-2} bounds the sum of the absolute character coefficients by $\sqrt{D_1D_2}\|U\|_\infty$. We keep the factor $1/\sqrt{D_1D_2}$ from the normalization in \eqref{eq:spherical-pairs-1} inside the modulus sum. Then \eqref{eq:spherical-pairs-9} and \eqref{eq:spherical-pairs-11}, with $\sqrt{D_1D_2}\le U_*$, bound the double discrepancy by
\begin{equation}\label{eq:spherical-pairs-12}
 \ll P_\vartheta^C T^{-2+O(\varepsilon)}U_*T^{\Delta+O(\varepsilon)}
 \ll P_\vartheta^C T^{-1+2\Delta+O(\varepsilon)}.
\end{equation}

In a single discrepancy the scale factor is $X\sqrt X/X=\sqrt X$. The factor $1/\varphi(D_j)$ in the mean gives the uniform average over the unit group of the mean variable. This average is independent of the real integral in the same variable. For the integral we use the second bound in \eqref{eq:spherical-pairs-9}; for the averaged arithmetic coefficient we use the one-variable bound in Lemma~\ref{lem:spherical-pairs-2}. Apart from $\|U\|_\infty$, the latter contributes at most $\sqrt{U_*}$. By \eqref{eq:spherical-pairs-11}, either single discrepancy is bounded by
\begin{equation}\label{eq:spherical-pairs-13}
 \ll P_\vartheta^C T^{-3+O(\varepsilon)}\sqrt{XU_*}\,T^{\Delta+O(\varepsilon)}
 \ll P_\vartheta^C T^{-1+2\Delta+O(\varepsilon)}.
\end{equation}
In both estimates the factor $\Lambda_{\mathrm{Bes}}$ appears only in the modulus sum \eqref{eq:spherical-pairs-11}. Conjugation of the trace and interchange of the two prime variables leave the bounds unchanged.
\end{proof}

For fixed $\Delta$, choose $\varepsilon$ so that the loss in \eqref{eq:spherical-pairs-12} and \eqref{eq:spherical-pairs-13} is strictly less than $1-2\Delta$. Then take $\eta$ sufficiently small for Lemmas~\ref{lem:spherical-pairs-3}, \ref{lem:matched}, \ref{lem:support-54}, and~\ref{lem:support-22}. The combined discrepancy is $O(P_\vartheta^C T^{-c_\Delta})$ for some $c_\Delta>0$, uniformly in the block and the regular compact set of packet centers. This bound is integrable against the Schwartz height-shift weight. The proof does not require the below-transition entry bound at this length.

The product of the two means has the same ratio restriction by Lemma~\ref{lem:spherical-pairs-3}, including at exact ratio. Appendix~\ref{app:spherical-means} evaluates this product and its signed leading constant with the trace normalization of Lemma~\ref{lem:matched}.
\section{The spherical product of the two means}\label{app:spherical-means}
We evaluate the term obtained by replacing both prime measures in the spherical trace by their residue-class means. The logarithm in this term comes from a double Mellin pole. Unequal twists can satisfy the same modulus relation as equal twists, but a local Euler factor then cancels the double pole.

Fix positive integers $l_1,l_2$, and let $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{3+\Delta}$ with $\Delta<1/2$. We use the Weyl-invariant Gaussian packet
\[
H_{\omega,T}(\mu)=
 \prod_{i<j}\prod_{r=0}^{n_0}
 \left(\frac{(\mu_i-\mu_j)^2-(1+2r)^2}{9T^2}\right)^2
 \left(\sum_{w\in S_3}\exp\left(\sum_{j=1}^3
 \frac{((w\mu)_j-T\omega_j)^2}{T^{2-2\eta}}\right)\right)^2,
\]
where $\eta>0$ is fixed and sufficiently small and $n_0$ is sufficiently large for the polynomial truncations. The centers $\omega$ lie in a fixed compact subset of the imaginary spectral plane away from the Weyl walls. We assume the uniform separation $|\pm Tv-\Im\mu_j|\gg T$ for every $j$ on the enlarged regular spectral and height supports. For a fixed smooth compactly supported height cutoff $H$, put
\[
H_\vartheta(v)\coloneqq H(v)H\bigl(v+\vartheta/(3T\log T)\bigr),
\qquad t=\sigma Tv,\qquad \sigma\in\{-1,1\}.
\]

\begin{proposition}\label{prop:spherical-product-means}
Let $\mathcal A$ be a smooth test supported on a fixed compact subset of $(0,\infty)^2$, with seminorms polynomial in $1+|\vartheta|$. Under the hypotheses above, the product-of-means contribution to the nonidentity part of the full trace, divided by the identity coefficient, is
\[
-\1_{l_1=l_2}\log^+(X/T^3)
   \left(\int H_\vartheta(v)\dd v\right)
   \left(\int_0^\infty \mathcal A(x,x)\frac{\dd x}{x}\right)
   +O\bigl((1+|\vartheta|)^C\bigr),
\]
where $\log^+(u)=\max(0,\log u)$. If $l_1/l_2$ is a nontrivial rational cube, there is an aligned modulus pair in reduced coordinates, but the continued aligned integrand is holomorphic at $s=1$: the residual Euler product vanishes to order at least two there.
\end{proposition}

\subsection{Local means}\label{subsec:spherical-local-means}
We compute the residue-class mean of the long-element Kloosterman sum. For $\mathfrak s_i\in\{-1,1\}$, let $\mathcal M(D_1,D_2)$ denote the average of
$\Kl_3(\mathfrak s_1,\mathfrak s_2l_2q,l_1p,1;D_1,D_2)$ over unit classes $p\bmod D_1$ and $q\bmod D_2$. For a prime $\ell$, write $R_0(z)=1$ and, for $j\ge1$, put
\[
R_j(z)\coloneqq
\begin{cases}
1 & \ell^j\mid z,\\
-1/(\ell-1) & v_\ell(z)=j-1,\\
0 & v_\ell(z)<j-1.
\end{cases}
\]

\begin{lemma}\label{lem:spherical-local-product-means}
The mean $\mathcal M$ is independent of the signs and multiplicative in the modulus pair. For $j\ne k$ the local mean vanishes unless $|j-k|=1$, in which case, with $h=\min(j,k)$,
\begin{equation}\label{eq:spherical-means-1}
\mathcal M(\ell^j,\ell^k)
=-\ell^h\varphi(\ell^h)R_j(l_1)R_k(l_2).
\end{equation}
For $j\ge1$, put $V(z)=R_j(l_1z)R_j(l_2z)$. Then
\begin{equation}\label{eq:spherical-means-2}
\frac{\mathcal M(\ell^j,\ell^j)}{\ell^j}
=(1-\ell^{-1})\sum_z V(z)+\ell^{-1}\sum_{\ell\mid z}V(z)
-\frac{1}{\ell(\ell-1)}\sum_{v_\ell(z)=1}V(z).
\end{equation}
The sums are modulo $\ell^j$, with $v_\ell(0)=\infty$, so the last sum is empty for $j=1$. Also $\mathcal M(1,1)=1$.
\end{lemma}

\begin{proof}
The defining congruence and the two dual residues are
\[
D_1C_2+B_1B_2+D_2C_1\equiv0\pmod{D_1D_2},\qquad
B'_1=\mathsf{Y}_1D_2-\mathsf{Z}_1B_2,\qquad B'_2=\mathsf{Y}_2D_1-\mathsf{Z}_2B_1,
\]
where $\mathsf{Y}_iB_i+\mathsf{Z}_iC_i\equiv1\pmod{D_i}$. The dual residues $B'_i\bmod D_i$ do not depend on the choice of B\'ezout pair. For example, the change in $(\mathsf{Y}_1,\mathsf{Z}_1)$ is a multiple of $(C_1,-B_1)$ modulo $D_1$, by primitivity. The corresponding change in $B'_1$ is a multiple of $D_2C_1+B_1B_2$, which vanishes modulo $D_1$. When $B_1$ is replaced by $B_1+kD_1$, replace $C_2$ by $C_2-kB_2$ and $\mathsf{Y}_2$ by $\mathsf{Y}_2+k\mathsf{Z}_2$. These changes preserve the congruence, primitivity, and the two dual residues. The changes for $B_2$ are symmetric.

The two unit averages induce independent unit averages in the remaining arguments. To see this, lift independent units $u_i\bmod D_i$ to units modulo $D_1D_2$. The map $B_i\mapsto u_iB_i$, $C_i\mapsto u_1u_2C_i$ permutes the primitive classes, using the representative changes just described. Taking the correspondingly scaled B\'ezout pairs gives $B'_i\mapsto u_i^{-1}B'_i\pmod{D_i}$. The factors introduced in the second and third arguments are absorbed by reindexing $q$ and $p$, respectively. Thus one may average the first and fourth arguments independently over units, proving sign independence. Blomer's factorization \cite[(6.3), arXiv:1205.1781]{Bl} applies to relatively prime modulus pairs and introduces unit twists in the first two arguments. The coprimality condition holds at each prime-power split, and the independent averages absorb the twists and factor by the Chinese remainder theorem. At $\ell^j$ the normalized sum of $\exp(2\pi\ii u z/\ell^j)$ over units $u$ is $R_j(z)$, as one sees by subtracting the sum over multiples of $\ell$ from the complete sum. The resulting local summand is
\begin{equation}\label{eq:spherical-means-3}
R_j(B_1)R_k(l_2B_2)R_j(l_1B'_1)R_k(B'_2).
\end{equation}

Suppose first that $j>k\ge1$. A nonzero summand requires $\ell^{j-1}\mid B_1$, so $C_1$ is a unit. The defining congruence then gives $v_\ell(B_1B_2)=k$, since $\ell^j C_2$ is divisible by $\ell^{k+1}$. Thus $j=k+1$, $v_\ell(B_1)=k$, and $B_2$ is a unit. In this case $\mathsf{Z}_1$ is a unit, so $B'_1$ is a unit, and choosing $\mathsf{Z}_2=0$ gives $B'_2=0\pmod{\ell^k}$. There are $(\ell-1)\varphi(\ell^k)\ell^k$ choices of $B_1,B_2,C_2$, each determining $C_1$ modulo $\ell^j$. Multiplying by $R_j(B_1)=-1/(\ell-1)$ and the two twist factors gives \eqref{eq:spherical-means-1}.

Suppose instead that $k>j\ge1$. If $B_2$ is a nonunit, then $C_2$ is a unit and the defining congruence gives $v_\ell(B_1B_2)=j$. As $\mathsf{Z}_2$ is a unit, the two terms of $B'_2=\mathsf{Y}_2\ell^j-\mathsf{Z}_2B_1$ have distinct valuations, so $v_\ell(B'_2)=v_\ell(B_1)<j$. This makes $R_k(B'_2)=0$. If $B_2$ is a unit, choose $\mathsf{Z}_2=0$ to obtain $v_\ell(B'_2)=j$. Hence a nonzero term requires $k=j+1$. The congruence gives $B_1=0\pmod{\ell^j}$ and determines $C_2$ for every unit $C_1$. Here $B'_1$ is a unit and $R_j(B_1)=1$. The count is $\varphi(\ell^{j+1})\varphi(\ell^j)$, and multiplication by $R_k(B'_2)=-1/(\ell-1)$ and the twist factors gives \eqref{eq:spherical-means-1}. For $k=0<j$, substitution of $B_2=C_2=0$ gives $C_1=0$ and $B_1$ a unit, so the mean is $\varphi(\ell^j)R_j(1)R_j(l_1)$. For $j=0<k$ the expression is $\varphi(\ell^k)R_k(1)R_k(l_2)$. These are the boundary cases of \eqref{eq:spherical-means-1}.

For equal exponents $j=k\ge1$, the terms with $B_1=0$ have $C_1=-C_2$ a unit, $B'_2=0$, and $B'_1$ a unit multiple of $B_2$. After division by $\ell^j$, the $\varphi(\ell^j)$ choices for $C_2$ give the first term of \eqref{eq:spherical-means-2}. The other possible $B_1$ have the form $\ell^{j-1}u$ with $u$ a unit modulo $\ell$. The congruence implies $\ell\mid B_2$. Both $C_i$ are units by primitivity when $j>1$, and also when $j=1$, because then $B_2=0$ and $C_1=-C_2$. For each $B_2,u$ the relation $C_1=-C_2-uB_2/\ell$ permits exactly
\[
\varphi(\ell^j)-\ell^{j-1}\1_{v_\ell(B_2)=1}
\]
choices of $C_2$. Indeed, among the units $C_2$ one must exclude a single nonzero residue class modulo $\ell$ precisely when $v_\ell(B_2)=1$. Both $B_1$ and $B'_2$ have valuation $j-1$, and $B'_1$ is a unit multiple of $B_2$. The $\ell-1$ choices of $u$ and the two Ramanujan factors of size $1/(\ell-1)$ therefore multiply the count by $(\ell-1)/ (\ell-1)^2$. Dividing by $\ell^j$ yields the last two terms of \eqref{eq:spherical-means-2}.
\end{proof}

\subsection{Arithmetic bound and aligned Euler product}\label{subsec:spherical-euler}
We separate the common part of the moduli from their coprime parts. Write $D_1=ac$, $D_2=bc$, with $(a,b)=1$. Call the pair aligned when $l_1b^3=l_2a^3$. Comparing prime valuations shows that alignment determines $a,b$ uniquely, when it is possible, and is equivalent to
\[
l_1=l_0a^3,\qquad l_2=l_0b^3
\]
for a positive integer $l_0$. Thus an aligned pair exists precisely when $l_1/l_2$ is a rational cube.

\begin{lemma}\label{lem:spherical-aligned-product-means}
For every $\varepsilon>0$,
\begin{equation}\label{eq:spherical-means-4}
|\mathcal M(ac,bc)|\ll_{l_1,l_2,\varepsilon}(abc)^\varepsilon\frac{c}{ab}.
\end{equation}
For an aligned pair,
\begin{equation}\label{eq:spherical-means-5}
\sum_{c\ge1}\frac{\mathcal M(ac,bc)}{ab c^2}c^s
=\zeta(1-s)\zeta(2-s)E_{a,b}(s)\qquad(\Re s<0),
\end{equation}
where $E_{a,b}$ is holomorphic and bounded on closed vertical strips in $\Re s<4/3$, and
\begin{equation}\label{eq:spherical-means-6}
E_{a,b}(1)=l_0ab\,\1_{l_1=l_2}.
\end{equation}
If $a\ne b$, then $E_{a,b}(s)=O_{l_1,l_2}((s-1)^2)$ as $s\to1$. If $ab$ is not squarefree, the aligned series is identically zero.
\end{lemma}

\begin{proof}
At a prime $\ell\nmid l_1l_2$ dividing $ab$, \eqref{eq:spherical-means-1} forces the exponent in $ab$ to be one and the exponent in $c$ to be zero for a nonzero contribution. The local mean is then $1/(\ell-1)$. If the prime divides $c$ but not $ab$, \eqref{eq:spherical-means-2} bounds its local mean by $\ell^{v_\ell(c)}(1+O(1/\ell))$. At the finitely many primes dividing $l_1l_2$, \eqref{eq:spherical-means-1} bounds both unequal exponents in any nonzero term. For equal exponents the support of the summand in \eqref{eq:spherical-means-2} contains at most $\ell^{1+\min(v_\ell(l_1),v_\ell(l_2))}$ residues, a bound valid for all three sums. Taking the product now gives \eqref{eq:spherical-means-4}, since the product of $1+O(1/\ell)$ over primes dividing $N$ is $O_\varepsilon(N^\varepsilon)$.

At a point with $\Re s<0$, choose $0<\varepsilon<-\Re s$ in \eqref{eq:spherical-means-4} to obtain absolute convergence. We may therefore factor the series using multiplicativity. Set $z=\ell^{s-1}$ in the factor at $\ell$. For $\ell\nmid ab l_1l_2$ the local series is $1+\sum_{j\ge1}A_jz^j$, with
\[
A_1=1+\ell^{-1},\qquad
A_2=\frac{\ell}{\ell-1}-\frac{1}{\ell(\ell-1)^2},\qquad
A_j=\frac{\ell}{\ell-1}\quad(j\ge3).
\]
These values follow from \eqref{eq:spherical-means-2}: the full sum of $R_j(z')^2$ over $z'\bmod\ell^j$ is $\ell/(\ell-1)$, while its restriction to $v_\ell(z')=1$ is $1/(\ell-1)$ for $j=2$ and zero for $j\ge3$. Multiplication by $1-z$ leaves a cubic with coefficients $1,\ell^{-1},O(\ell^{-2}),O(\ell^{-3})$ in ascending order. Multiplication by $1-z/\ell$ cancels the linear coefficient. The resulting factors differ from $1$ by
\[
O\bigl(\ell^{-2}|z|^2+\ell^{-3}|z|^3+\ell^{-4}|z|^4\bigr).
\]
This bound is summable over primes, uniformly on closed vertical strips in $\Re s<4/3$. At $z=1$ each such factor is $(1-1/\ell)\lim_j A_j=1$. If $\ell\nmid ab$ divides $l_0$, let $v=v_\ell(l_0)$. For $j\ge v+3$, the two Ramanujan factors in \eqref{eq:spherical-means-2} reduce to the common modulus $\ell^{j-v}$. Each residue there has $\ell^v$ lifts and the correction sum at valuation one vanishes. Thus $A_j=\ell^v\ell/(\ell-1)$ for $j\ge v+3$. The resulting factor after multiplication by $(1-z)(1-z/\ell)$ is again a polynomial, and its value at $z=1$ is $\ell^v$. This gives \eqref{eq:spherical-means-6} for $a=b=1$.

A prime dividing $ab$ gives the cancellation for unequal twists. Fix such a prime $\ell$ and put $e=v_\ell(ab)\ge1$, $v=v_\ell(l_0)$, and $h=v_\ell(c)$. The local modulus exponents are $h+e,h$ in one order or the other. The twist on the larger modulus has valuation $v+3e$, while the other twist has valuation $v$. If $e>1$, every local term is zero by \eqref{eq:spherical-means-1}. If $e=1$, the factor at the smaller modulus is $1$ for $h\le v$, is $-1/(\ell-1)$ for $h=v+1$, and vanishes for $h>v+1$. On this support the other factor is $1$, since $h+1\le v+2\le v+3$. Including the factor $\ell^{-1}$ from $1/(ab)$, the local series is therefore
\[
-\ell^{-1}\left(\sum_{h=0}^{v}\varphi(\ell^h)z^h-\ell^v z^{v+1}\right)
=-\ell^{-1}(1-z)\sum_{h=0}^{v}\ell^h z^h.
\]
Here the factor $\ell^h$ in \eqref{eq:spherical-means-1} combines with $\ell^{(s-2)h}$ to give $z^h$, and $\varphi(\ell^{v+1})/(\ell-1)=\ell^v$. The second equality uses $\varphi(1)=1$ and $\varphi(\ell^h)=\ell^h-\ell^{h-1}$ for $h\ge1$. Removing the two zeta factors leaves
\[
-\ell^{-1}(1-z)^2(1-z/\ell)\sum_{h=0}^{v}\ell^h z^h.
\]
This polynomial is bounded on every fixed vertical strip and has a double zero at $s=1$, since $z'(1)=\log\ell\ne0$. For instance, $(l_1,l_2)=(8,1)$ gives $-\tfrac12(1-z)^2(1-z/2)$ at $\ell=2$. When $a\ne b$ there is at least one prime dividing $ab$, so the product vanishes to order at least two, or is identically zero if $ab$ is not squarefree. Together with the factors at primes not dividing $ab$, this proves \eqref{eq:spherical-means-5} and \eqref{eq:spherical-means-6}.
\end{proof}

\subsection{The Mellin kernel summed over signs}\label{subsec:spherical-mean-kernel}
We identify the long-element Mellin kernel in the normalization of the full trace. The sign independence proved in Subsection~\ref{subsec:spherical-local-means} permits us to sum the four kernels with equal weights. For regular purely imaginary $\mu$ with $\sum_j\mu_j=0$, write $s=s_1+s_2$ and set
\[
\mathcal G(s_1,s_2;\mu)\coloneqq\prod_{j=1}^3
\frac{\Gamma((s_1-\mu_j)/2)\Gamma((s_2+\mu_j)/2)}
     {\Gamma((1-s_1+\mu_j)/2)\Gamma((1-s_2-\mu_j)/2)}.
\]

\begin{lemma}\label{lem:spherical-mean-kernel}
In the full trace divided by its identity coefficient, the unweighted sum of the four long-element kernels has Barnes multiplier
\begin{equation}\label{eq:spherical-means-7}
\pi^{5/2}\frac{\Gamma((1-s)/2)}{\Gamma(s/2)}\mathcal G(s_1,s_2;\mu)
\end{equation}
at inverse Mellin scale $(\pi^2y_1)^{-s_1}(\pi^2y_2)^{-s_2}$, with $y_i>0$. The formula holds pointwise in $\mu$ against the normalized spectral measure.
\end{lemma}

\begin{proof}
We fix the scalar using Buttcane's arithmetic trace formula \cite[Theorem~10(0) and (5), (19), (21), (26), arXiv:1708.09685v2]{But}, independently of the preprint scalar of Buttcane--Zhou \cite{BZ}. The packet is entire, Weyl-invariant and Schwartz in vertical strips. Its polynomial factors give the required zeros at $\mu_i-\mu_j=\pm1$. For index vectors $(m,m'),(n',n)$ the raw sum in Buttcane's convention is
\[
\Kl_3(-\varepsilon_2n,-\varepsilon_1n',m,m';D_1,D_2).
\]
In our application $m'=n=1$, $m=l_1p$, and $n'=l_2q$. The signs in the raw sum are therefore $(-\varepsilon_2,-\varepsilon_1)$, and the signed kernel arguments are $(\varepsilon_2y_1,\varepsilon_1y_2)$ with $y_1=mD_2/D_1^2$ and $y_2=n'D_1/D_2^2$. The identity kernel is $K_I=1$. The conversion factor $3/(2\pi)$ in (5) multiplies the identity and long terms alike, so the long kernel against the normalized spectral measure is $K^0_{w_l}/|y_1y_2|$. Equivalently, for cusp weights $1/L(1,F,\mathrm{Ad})$ the diagonal is
\[
\frac1{256\pi^5}\int_{\mathbb R^2}H_{\omega,T}(\ii u)
 \prod_{j<k}(u_j-u_k)\tanh\!\left(\frac{\pi(u_j-u_k)}2\right)\dd u_1\dd u_2,
 \qquad u_3=-u_1-u_2.
\]

We compare this kernel with the Barnes transform in (5.7)--(5.8) of Blomer--Buttcane \cite{BB}. Put
\[
D_{ij}=\frac{\pi(\mu_i-\mu_j)}2,\qquad
C_\mu=\prod_{i<j}\cos D_{ij},\qquad P_\mu=\prod_{i<j}\sin D_{ij}.
\]
Equation (26) of \cite{But} reads
\[
K^0_{w_l}=-\frac1{16\pi}\sum_{w\in S_3}
      \frac{J_{w_l}(y,\mu^w)}{P_{\mu^w}},
\]
with $J_{w_l}$ as in Buttcane \cite[Sections~4.5--4.6]{ButPS}. The positive-argument Barnes identity in \cite[Section~4.6]{ButPS} has coefficient $-\pi^3/32$ on the sum of the $J_{w_l}/P_{\mu^w}$ and coefficient $C_\mu/4$ on the Barnes integral. Dividing by $|y_1y_2|$ changes the latter coefficient to $4\pi^4C_\mu$ at inverse Mellin scale $4\pi^2|y_i|$. Replacing $-\pi^3/32$ by $-1/(16\pi)$ gives the coefficient $8C_\mu=192\pi^2 S^{++}$ by \cite[equation~(5.8)]{BB}.

For the other sign patterns, pair each even permutation with its image under $(23),(12),(13)$ for $+-,-+,--$, respectively. In Section~4.6 of the same work of Buttcane, the Barnes formula for each pair has prefactor $-\sin(2D_{ij})/\pi$ on the difference of the two $J$ functions, where $(ij)$ is the transposition. In the $+-$ case reflection of the three reciprocal gammas and of $\Gamma(1-s)$ gives
\[
\frac{\sin(\pi(s_1-\mu_1))\sin(\pi(s_2+\mu_2))\sin(\pi(s_2+\mu_3))}
     {\pi^2\sin(\pi s)}
   \frac{\prod_j\Gamma(s_1-\mu_j)\Gamma(s_2+\mu_j)}{\Gamma(s)}.
\]
In the $-+$ case the numerator uses the two first-variable sines with indices $1,2$ and the second-variable sine with index $3$. In the $--$ case reflection gives the same gamma quotient times the product of the two sines with index $2$, divided by $\pi^2$. Combining $-1/(16\pi P_\mu)$, the factor $(4\pi^2)^2$ from division by $|y_1y_2|$, the prefactor $-\sin(2D_{ij})/\pi$, and the $\pi^{-2}$ from reflection leaves $\sin(2D_{ij})/P_\mu$. For example, for $+-$ this is $2\cos D_{23}/(\sin D_{12}\sin D_{13})$. Thus each even permutation contributes $64\pi^2$ times its trigonometric factor $S^{\varepsilon}$ in (5.8) of \cite{BB}. Invariance under the indicated transposition gives $192\pi^2$ times the Weyl average after summing over the three even permutations. In particular, this identifies the corrected kernel for the support estimates as well as for the sign sum.

It remains to simplify the Weyl averages of the four trigonometric factors. Put $\theta_1=\pi s_1$, $\theta_2=\pi s_2$, $\alpha_j=\pi\mu_j$, and write
\[
L_j=\sin(\theta_1-\alpha_j),\qquad Q_j=\sin(\theta_2+\alpha_j),\qquad
 d_i=\prod_{j\ne i}\sin(\alpha_i-\alpha_j),\qquad S_0=\sin(\theta_1+\theta_2).
\]
After division by $C_\mu/(24\pi^2)$ the factors for $+-,-+,--$, respectively, before Weyl averaging are
\[
\frac{3L_1Q_2Q_3}{S_0d_1},\qquad \frac{3Q_3L_1L_2}{S_0d_3},\qquad -\frac{3L_2Q_2}{d_2}.
\]
The positive-sign factor is $1$. Under averaging each distinguished index is uniformly distributed over $\{1,2,3\}$, so the sum becomes
\begin{equation}\label{eq:spherical-means-8}
1+\frac{1}{S_0}\sum_i \frac{L_iQ_jQ_k+Q_iL_jL_k-S_0L_iQ_i}{d_i},
\qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
We claim that \eqref{eq:spherical-means-8} equals
\begin{equation}\label{eq:spherical-means-9}
\frac{4\prod_i\cos((\theta_1-\alpha_i)/2)\cos((\theta_2+\alpha_i)/2)}
     {C_\mu\cos((\theta_1+\theta_2)/2)}.
\end{equation}

For the claim, fix $\theta_1,\alpha_i$ and put $x_i=\exp(\ii(\theta_1-\alpha_i))$ and $W=\exp(\ii(\theta_1+\theta_2))$. After multiplication by $W^2S_0$, both sides are polynomials of degree at most four in $W$. On the left this follows by writing the sines as Laurent polynomials. On the right it follows from the expression
\[
\frac{\prod_i(1+x_i)(x_i+W)}
     {W(W+1)\prod_{i<j}(x_i+x_j)}
\]
for \eqref{eq:spherical-means-9}. The two polynomials vanish at $W=1$ and at $W=-x_i$ for each $i$. On the left, at $W=1$ one has $S_0=0$ and $Q_i=-L_i$, so the terms cancel in pairs. At $W=-x_i$ one has $Q_i=0$, $S_0=-L_i$ and $Q_j=\sin(\alpha_i-\alpha_j)$ for $j\ne i$. The $i$-term cancels $S_0$ because $Q_jQ_k=d_i$, and the other two terms cancel because $Q_j/d_j=-Q_k/d_k$. At $W=-1$ we have $Q_i=L_i$ and the equality reduces to $\sum_i 1/d_i=1/(2C_\mu)$. In exponential coordinates this last identity follows from
\[
\sum_i\frac{x_i}{\prod_{j\ne i}(x_i^2-x_j^2)}
       =-\frac1{\prod_{i<j}(x_i+x_j)}.
\]
Indeed, putting the left side over the Vandermonde denominator in the $x_i^2$ gives the negative of the Vandermonde in the $x_i$ as numerator. There are five distinct comparison points for generic $\theta_1,\mu$, so the two polynomials agree. The identity extends meromorphically.

Thus at the $4\pi^2$ scale the sum is the gamma quotient in (5.7) of \cite{BB} times
\[
32\,\frac{\prod_j\cos(\pi(s_1-\mu_j)/2)\cos(\pi(s_2+\mu_j)/2)}{\cos(\pi s/2)}.
\]
Applying the identities
\[
\frac{\Gamma(z/2)}{\Gamma((1-z)/2)}=2^{1-z}\pi^{-1/2}\Gamma(z)\cos(\pi z/2),
\qquad \Gamma(s)\Gamma(1-s)=\frac{\pi}{\sin(\pi s)}
\]
to \eqref{eq:spherical-means-7} gives this multiplier times $4^{-s}$, exactly the factor that converts the inverse Mellin scale from $\pi^2$ to $4\pi^2$. This proves the formula with its absolute scalar.
\end{proof}

\subsection{Truncation and height localization}\label{subsec:spherical-height-localization}
We first truncate the moduli and then use the height integral to isolate the aligned pair. The nonidentity product-of-means term reduces, with arbitrary power savings, to the long-element term on $D_i\le U_*$, where $U_*\asymp XT^{-2+O(\eta)}$ and $U_*\ge XT^{-2}$. After smooth spectral restriction the spectral probability measure has mass $1+O(T^{-A_{\mathrm{err}}})$ for any fixed $A_{\mathrm{err}}$.

For the truncation we use Blomer and Buttcane \cite[Sections~5.2--5.3 and~8]{BB} and their support estimates \cite[Lemmas~1, 8 and~9]{BBSub}. We truncate at polynomial length with the original entire Gaussian packet, sufficiently many polynomial zeros, and polynomially bounded indices. Only then do we insert a smooth cutoff to the regular spectral support. The square of the Weyl sum satisfies the derivative bounds and Gaussian tail estimates of \cite[Section~5.2]{BB}: each derivative contributes a factor $T^{-1+\eta}$ up to a bounded Gaussian times a polynomial in the scaled displacement. On the imaginary plane the density is positive, and on the regular packet support it has order $T^3$. The Gaussian has width $T^{1-\eta}$ in two dimensions, so the mass before normalization is $\asymp T^{5-2\eta}$. Removing the Gaussian tails after polynomial truncation thus changes the normalized mass by an arbitrary power saving.

The short elements have bounded arguments in absolute value. In fact $m=l_1Xx$ and $n=l_2Xy$ are comparable on the fixed compact support, and the two short arguments have absolute values $m/(nD_2^3)$ and $n/(ma^3)$ with $a\ge1$. The short-element estimates and the polynomial truncation are unchanged by the fixed kernel normalization factors. For the long element, the two quantities in (5.6) of \cite{BB} have squares $m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$. The support test gives the rectangle $D_i\le U_*$ uniformly on the whole compact support of $(x,y)$, so the truncation does not depend on either variable. The kernel bounds give arbitrary power savings outside this rectangle even after summing polynomially many terms and replacing the primes by their mean densities. In the retained rectangle $D_i<p,q$ for large $T$.

The product-of-means term is exact in the expansion that writes each residue-class prime measure as its mean plus its discrepancy. Upon writing $p=Xx$ and $q=Xy$, the means are $X\dd x/\varphi(D_1)$ and $X\dd y/\varphi(D_2)$ on each unit class. The weight $1/\sqrt{pq}$ leaves one factor of $X$ outside the integral. All prime pairs are included in this expansion, including $p=q$ in the nonidentity terms. Put
\begin{equation}\label{eq:spherical-means-10}
\begin{gathered}
Y_1=\frac{l_1XD_2}{D_1^2},\qquad Y_2=\frac{l_2XD_1}{D_2^2},\\
\widetilde{\mathcal A}(s_1,s_2;t)
=\iint\mathcal A(x,y)x^{-1/2-s_1-\ii t}y^{-1/2-s_2+\ii t}\dd x\dd y.
\end{gathered}
\end{equation}
After the two unit averages, the arithmetic prefactor is $X\mathcal M(D_1,D_2)/(D_1D_2)$. It multiplies the integral of \eqref{eq:spherical-means-7} against $\widetilde{\mathcal A}(s_1,s_2;t)(\pi^2Y_1)^{-s_1}(\pi^2Y_2)^{-s_2}$ with measure $\dd s_1\,\dd s_2/(2\pi\ii)^2$.

We make all contour shifts after pairing the Barnes integral with the test. On bounded real strips, integration by parts in $\log x,\log y$ bounds $\widetilde{\mathcal A}$ and any fixed number of its $s_i$-derivatives by
\begin{equation}\label{eq:spherical-means-11}
O_N\!\left((1+|\vartheta|)^{C_N}
 \langle\Im s_1+t\rangle^{-N}\langle\Im s_2-t\rangle^{-N}\right),
\end{equation}
where $\langle u\rangle=(1+|u|^2)^{1/2}$. Differentiation in $s_i$ only inserts powers of the logarithms of $x,y$, which are bounded on the fixed compact support. We start with $\Re s_i=1/8$ in the region containing the ordinates of the left gamma poles, with the Barnes tails bent to the left beyond all $|\Im\mu_j|+2|t|+10$. The tails can be straightened to $1/8$ without crossing a pole. The numerator and denominator in each gamma ratio have imaginary parts of equal absolute value, so Stirling's formula gives polynomial growth on these contours. The decay in \eqref{eq:spherical-means-11} makes the horizontal limits vanish.

We can then restrict to the translated rectangles $|\Im s_1+t|,|\Im s_2-t|\le T^\varepsilon$ with arbitrary power savings. Within these rectangles the uniform separation from $\Im\mu_j$ and $-\Im\mu_j$ allows us to move the real parts to the negative lines used below without crossing individual gamma poles. On each bounded strip in use, Stirling's formula gives
\begin{equation}\label{eq:spherical-means-12}
|\mathcal G(s_1,s_2;\mu)|\ll T^{3\Re s-3}.
\end{equation}
Indeed, the individual ratios contribute powers $T^{\Re s_i-1/2}$ because the corresponding gamma arguments have imaginary parts of size $\asymp T$. The remaining gamma ratio of \eqref{eq:spherical-means-7} has polynomial growth in $\Im s$ on the fixed lines used here. The edges of the rectangles contribute $O(T^{-A_{\mathrm{err}}}(1+|\vartheta|)^C)$ for any fixed $A_{\mathrm{err}}$, even after summing polynomially many moduli, by choosing $N$ large in \eqref{eq:spherical-means-11}. Only finite rectangles are shifted; full vertical lines need not be moved through any individual gamma pole.

The height integral gives rapid decay away from alignment. Shift both real parts to zero and write $s_1=\ii(\xi_1-t)$ and $s_2=\ii(\xi_2+t)$. At fixed $\xi_1,\xi_2$ the test transform in \eqref{eq:spherical-means-10} is independent of $v$, and the Mellin powers contribute the height phase $\exp(\ii t\log(Y_1/Y_2))$. Before multiplying by the rapidly decreasing test, the remaining amplitude and its $v$-derivatives of any fixed order are bounded by $T^{-3}$ times a fixed polynomial in $1+|\xi_1+\xi_2|$.

The derivative bound uses cancellation between the two gamma ratios at each $\mu_j$. Put $\mathfrak R(z)=\Gamma(z/2)/\Gamma((1-z)/2)$, so that each pair is $\mathfrak R(z)\mathfrak R(s-z)$ with $z=s_1-\mu_j$. The identity $\mathfrak R(1-z)=\mathfrak R(z)^{-1}$ writes its logarithm locally as $f(z)-f(z+1-s)$, where $f=\log\mathfrak R$. Here $s=\ii(\xi_1+\xi_2)$ is independent of $v$. For $r\ge1$, Stirling's formula gives $f^{(r+1)}=O_r(T^{-r})$ on the segment from $z$ to $z+1-s$ by separation. The difference of the two $r$th derivatives is bounded by its length $|1-s|$ times $O_r(T^{-r})$. Differentiating $r$ times in $v$ introduces a factor of size $T^r$, so each logarithmic derivative is $O_r(1+|s|)$. The product rule and \eqref{eq:spherical-means-12} yield the amplitude bounds.

The weight $H_\vartheta$ is smooth with uniformly bounded derivatives and compact support. Integration by parts in $v$ against the height phase, followed by frequency integration using \eqref{eq:spherical-means-11}, bounds the paired and height-integrated kernel by
\begin{equation}\label{eq:spherical-means-13}
O_N\!\left(T^{-3}(1+|\vartheta|)^C
 (1+T|\log(Y_1/Y_2)|)^{-N}\right).
\end{equation}
The bound uses the height integral rather than a pointwise directional estimate for the unpaired kernel.

The total contribution of nonaligned pairs is $O(T^{-\varepsilon_{\mathrm{gap}}}(1+|\vartheta|)^C)$ for some $\varepsilon_{\mathrm{gap}}>0$. Choose a small $\beta>0$ such that $\Delta-2/3+2\beta/3<0$. The polynomial number of terms with $|\log(Y_1/Y_2)|>T^{-1+\beta}$ is negligible by \eqref{eq:spherical-means-13} with $N$ sufficiently large. For the other terms, the identity
\[
Y_1/Y_2=l_1b^3/(l_2a^3)
\]
implies $a\asymp b$. If the pair is not aligned, the integer $l_1b^3-l_2a^3$ has absolute value at least one. The bound on the logarithm gives $|l_1b^3-l_2a^3|\ll a^3 T^{-1+\beta}$, so $a,b\gg T^{(1-\beta)/3}$. With the arithmetic prefactor, \eqref{eq:spherical-means-4} and \eqref{eq:spherical-means-13} bound the total by
\[
(1+|\vartheta|)^C XT^{-3+O(\varepsilon)}
  \sum_{c\le U_*}\frac1c
  \sum_{a,b\gg T^{(1-\beta)/3}}\frac1{a^2b^2}
\ll (1+|\vartheta|)^C T^{\Delta-2/3+2\beta/3+O(\varepsilon)}.
\]
Here the $c$-sum is logarithmic and each of the two other sums is $O(T^{-(1-\beta)/3})$. Taking $\varepsilon$ small gives the required power saving without Roth's theorem or estimates for either discrepancy term.

\subsection{The aligned contour and the transition}
We evaluate the remaining aligned term by a contour shift in the sum of the two Mellin variables.

\begin{proof}[Proof of Proposition~\ref{prop:spherical-product-means}]
For an aligned pair as in Subsection~\ref{subsec:spherical-euler}, both $Y_i$ in \eqref{eq:spherical-means-10} are $l_0abX/c$. Using the reduction of Subsection~\ref{subsec:spherical-height-localization}, we write its contribution, before integration in height and spectrum, as
\begin{equation}\label{eq:spherical-means-14}
\begin{aligned}
X\iint & (\pi^2l_0abX)^{-s}\,\pi^{5/2}
 \frac{\Gamma((1-s)/2)}{\Gamma(s/2)}
 \mathcal G(s_1,s_2;\mu)\,\widetilde{\mathcal A}(s_1,s_2;t)\\
&\qquad\times\sum_{c\le U_*/\max(a,b)}
    \frac{\mathcal M(ac,bc)c^s}{ab c^2}
 \,\frac{\dd s_1\,\dd s_2}{(2\pi\ii)^2}.
\end{aligned}
\end{equation}
On the translated rectangles we move both real parts in \eqref{eq:spherical-means-14} to $-1$. No gamma poles lie inside these shifts: the individual gamma poles are separated in ordinate and the sum stays to the left of $1$. We then extend the $c$-sum to infinity and apply \eqref{eq:spherical-means-5}. Since $a,b$ are fixed, \eqref{eq:spherical-means-4} bounds the tail on $\Re s=-2$ by $O(U_*^{-2+\varepsilon})$. Its contribution, using \eqref{eq:spherical-means-11} and \eqref{eq:spherical-means-12}, is
\[
O\!\left((1+|\vartheta|)^C(X/T^3)^3(X/T^2)^{-2+\varepsilon}\right)
=O\!\left((1+|\vartheta|)^C T^{-2+\Delta+O(\varepsilon)}\right).
\]
If $X<T^3$, the whole integral on this line is $O((1+|\vartheta|)^C(X/T^3)^3)$ by the same bounds and absolute convergence of the arithmetic series. This proves the asserted remainder in this range, where $\log^+(X/T^3)=0$.

Suppose now that $X\ge T^3$. Use coordinates $s_1,s=s_1+s_2$, retaining $\Re s_1=-1$. The Jacobian of the vertical measures is one. By \eqref{eq:spherical-means-11} we can use the cutoffs $|\Im s_1+t|\le T^\varepsilon$ and $|\Im s|\le T^\varepsilon$, with arbitrary power savings. Indeed, where the old and new cutoffs differ, at least one of the translated frequencies of \eqref{eq:spherical-means-11} has size at least $T^\varepsilon/2$. Shift the $s$ contour to $\Re s=9/8$. The same frequency bound holds on the horizontal edges of this shift, while separation keeps the individual gamma poles outside. At $s=0$ the pole of $\zeta(1-s)$ is canceled by the zero of $1/\Gamma(s/2)$. The factor $E_{a,b}$ is holomorphic throughout by \eqref{eq:spherical-means-5}. Thus the only possible residue is at $s=1$.

On the new contour, \eqref{eq:spherical-means-11} and \eqref{eq:spherical-means-12}, the bound for $E_{a,b}$, and polynomial growth of the other zeta and gamma factors on the fixed lines give an integral of size
\[
O\!\left((1+|\vartheta|)^C(X/T^3)^{-1/8}\right).
\]
The power comes from $X^{1-\Re s}T^{3\Re s-3}$. In this estimate and on the line $\Re s=-2$, the integrals of the frequency weights in \eqref{eq:spherical-means-11} against any fixed polynomial weights are bounded independently of $T$. A bound by the supremum of the integrand times the rectangle area would lose this uniformity.

For unequal aligned twists there is no residue at $s=1$. Both $\Gamma((1-s)/2)$ and $\zeta(2-s)$ have simple poles there. The factor $\zeta(1-s)$, the reciprocal gamma, and the rest of the integrand are holomorphic there in the separated rectangles. The zero of order at least two in $E_{a,b}$ cancels both poles by Lemma~\ref{lem:spherical-aligned-product-means}. The shifted bound, the extension error, and the contour errors therefore give the required remainder. If the unequal twists have ratio not a rational cube, there is no aligned pair, so the nonalignment estimate suffices.

For equal twists, $a=b=1$ and $E_{1,1}(1)=l_0$. The scalar part of the integrand after extension is
\[
X(\pi^2l_0abX)^{-s}\,\pi^{5/2}
 \frac{\Gamma((1-s)/2)}{\Gamma(s/2)}
 \zeta(1-s)\zeta(2-s)E_{a,b}(s).
\]
Its coefficient of $(s-1)^{-2}$ is $-E_{1,1}(1)/l_0=-1$: the gamma ratio has leading term $-2/(\sqrt\pi(s-1))$, while $\zeta(1-s)$ has value $-1/2$ and $\zeta(2-s)$ has leading term $-1/(s-1)$. To isolate the logarithmic part of the residue, factor out $(\pi^2l_0abX)^{1-s}$ so that the remaining scalar Laurent coefficients are independent of $T,X$. At $s=1$ the numerator and denominator factors in $\mathcal G(s_1,1-s_1;\mu)$ cancel, giving $1$. With $s_1$ held fixed, its $s$-derivative at that point is
\[
\frac12\sum_{j=1}^3
 \left(\psi((1-s_1+\mu_j)/2)+\psi((s_1-\mu_j)/2)\right)
 =3\log T+O(1),
\]
where $\psi=\Gamma'/\Gamma$. In each pair the imaginary parts have opposite signs and absolute values $\asymp T$, so Stirling's formula gives the stated sum. The derivative of the factored power contributes $-\log X+O_{l_1,l_2}(1)$. Multiplication by the double-pole coefficient $-1$ therefore gives the logarithmic part of the residue in the form
\[
\1_{l_1=l_2}\log(X/T^3)\,
     \widetilde{\mathcal A}(s_1,1-s_1;t).
\]
The other terms, including the derivative of the test, contribute $O((1+|\vartheta|)^C)$ after $s_1$ integration by \eqref{eq:spherical-means-11}. All vertical contours are oriented upward. Since the shift is to the right, the old integral equals the new integral minus the residue.

Fourier inversion in $\log(x/y)$ gives
\[
\int_{\Re s_1=-1}\widetilde{\mathcal A}(s_1,1-s_1;t)
            \frac{\dd s_1}{2\pi\ii}
=\int_0^\infty \mathcal A(x,x)\frac{\dd x}{x}.
\]
Indeed, the measure $\dd s_1/(2\pi\ii)$ gives the delta distribution at $\log(x/y)=0$. The powers in \eqref{eq:spherical-means-10} give $x^{-2}$ at $x=y$, and the change of variables in $y$ gives Jacobian $x$ there. Thus there is no additional $T$ or $2\pi$ factor. The translated frequency cutoff can be removed by \eqref{eq:spherical-means-11} even after multiplying by $\log(X/T^3)$. The resulting integral is independent of $t,\mu$. Integrating against $H_\vartheta(v)\dd v$ and the normalized spectral measure gives the asserted coefficient, with the minus sign from the rightward shift. All power errors use finitely many seminorms of $\mathcal A$, and the regularity and separation constants are uniform on the prescribed enlarged supports. The formula thus has its transition at $X=T^3$ in the full trace normalization.
\end{proof}
\section{The full-height spherical energy estimate}\label{app:extended-cap}

We bound the second trace of the spherical completed-zero operator at each
fixed bandwidth $b<4/3$ under a uniform separation condition. The scaled
height interval must stay a fixed positive distance from the imaginary parts
of the scaled spectral parameters and from their negatives throughout a
fixed neighborhood of the spectral support that stays away from the Weyl
walls. The diagonal contributes $|u|$, and the product of the two prime
means subtracts $(|u|-1)_+$, leaving the density $\min(|u|,1)$. We combine
this calculation with an all-height explicit formula, keeping the finitely
many primes in the tilt separate until we return to the cuspidal spectrum.

\subsection{The completed-zero energy bound}\label{subsec:extended-zero}

We assume that every nontrivial zero of every primitive Dirichlet $L$-function has real part $1/2$. This includes conductor one and is precisely the premise of Lemma~\ref{lem:support-9}. We make no Riemann hypothesis for spherical standard $L$-functions.

Use the level-one spherical $\mathrm{GL}(3)$ cuspidal Hecke basis with archimedean parameters $\mu_F$, unitary coefficients $\lambda_F(n)=A_F(1,n)$, and $D_F=L(1,F,\mathrm{Ad})$. Let $h$ be smooth, nonzero, nonnegative and Weyl invariant on the imaginary trace-zero plane, with fixed compact regular support, and extend it by zero at nontempered parameters. Choose two fixed regular compact neighborhoods in scaled coordinates. The interior of the first contains $\operatorname{supp}h$ and the interior of the second contains the first. Use the smaller neighborhood for the packet centers and the larger one for the smooth spectral restriction. Fix a closed interval $I\subset[-1,1]$ of positive length. On the larger neighborhood require
\[
 |\sigma v-\Im\omega_j|\ge c_0>0
 \qquad(v\in I,\ j=1,2,3,\ \sigma=\pm1).
\]
Let $P$ be a fixed real polynomial in the real and imaginary parts of the standard unitary eigenvalues at finitely many fixed primes. Assume that $P$ is nonnegative on the cuspidal spectrum and on both Eisenstein spectra and that its limiting harmonic mean $a(P)$ is positive. Write $\mathbb E_{h,P}$ for expectation with probability weights proportional to $h(\mu_F/T)P(F)/D_F$.

Set $S=T$, $L=3\log T$ and $M=TL/(2\pi)$. Choose $H\in C_c^\infty(I^\circ)$ with $0\le H\le1$ and $H=1$ on a fixed closed trimmed core $I_0\subset I^\circ$. Use the convention $\widehat H(r)=\int H(v)e^{-2\pi irv}\dd v$. Fix $0<\varepsilon_H<1$ and a smooth real even cutoff $\chi_{\mathrm{ht}}$ equal to one on $[-1,1]$ and supported in $[-2,2]$. Define $H^\sharp$ by inverting the compactly supported transform
\[
 \widehat{H^\sharp}(r)=\widehat H(r)\chi_{\mathrm{ht}}(r/T^{\varepsilon_H}).
\]
This inversion defines an entire function. For each completed zero $\rho$, counted with multiplicity, write $z=(\rho-1/2)/i$. At the points with $\Re z/T\in I$ use the weights of Lemma~\ref{lem:support-37}. These are $w_z=H^\sharp(z/T)$ at nonreal points, $w_z=1$ at real points with $z/T\in I_0$, and $H^\sharp(z/T)$ clipped to $[0,1]$ at the other real points.

\begin{theorem}\label{thm:full-height-spherical-energy}
Under these assumptions, let $f$ be any even bounded probability density on $[-1/2,1/2]$, extended by zero, and fix $0<b<4/3$. Define
\[
 f_b(u)=b^{-1}f(u/b),\qquad v_z(u)=\sqrt{f_b(u)}e^{iLuz},\qquad
 A=\sum_{\Re z/T\in I} w_z v_zv_{\bar z}^*
\]
on $L^2(\mathbb R)$. Then
\begin{equation}\label{eq:extended-cap-1}
\limsup_{T\to\infty}\mathbb E_{h,P}\frac{\operatorname{tr}A^2}{M}
\le \|H\|_2^2\left[b^{-1}\int f^2+\iint \min(b|v-w|,1)f(v)f(w)\dd v\dd w\right].
\end{equation}

\end{theorem}

\subsection{Comparison of the height transforms}\label{subsec:extended-transform}

We compare the sharp and uncut transforms on a common smooth length cutoff.

\begin{proof}[Proof of Theorem~\ref{thm:full-height-spherical-energy}]
\renewcommand{\qedsymbol}{}
Write $W=f_b*f_b$ and choose $b<b'<\lambda/3$ with $3.5<\lambda<4$. These choices are possible because $3b<4$. Fix an even nonnegative $V\in C_c^\infty(\mathbb R)$ with $V\ge W$ and support in $[-b',b']$. The construction of such majorants is given in Subsection~\ref{subsec:extended-majorant}. Set $N=T^\lambda$ in the common length cutoff $\zeta_0(n/N)$ of Subsection~\ref{sec:simple-improvement}.

Fix the lengths, the tests and the margin $0<\varepsilon_{\mathrm{tr}}<1/10$ for the low boxes before choosing the arithmetic losses $\varepsilon$. Then choose the packet width $T^{1-\eta}$ with $0<\eta<\min(\varepsilon/10,.001)$. The losses are small enough that $C_s\eta+O(\varepsilon)<(4-\lambda)/2$ for the constants in the estimates below and that every fixed saving in Subsection~\ref{subsec:extended-primes} remains positive. Take $\eta$ small enough also to allow the low-box entry loss $0<\upsilon<\varepsilon_{\mathrm{tr}}/4$. Fix the polynomial range and the desired accuracy of the rapid value approximations before choosing the number of fixed packet root zeros. We take this accuracy to dominate all polynomial counts and weights. Implied constants may depend on the fixed data, including $V$ and the strict length margin.

Let $\mathcal F_{\omega,T}$ denote the positive full packet functional of Lemmas~\ref{lem:support-25} and~\ref{lem:support-54}, divided by the identity coefficient $\Delta_{\omega,T}$. Its cuspidal part $\mathcal C_{\omega,T}$ satisfies $\mathcal C_{\omega,T}(1)=1+o(1)$ uniformly, by Lemma~\ref{lem:support-25} at the two identity indices. Define

\[
\Theta^\sharp_{\sigma,n}(u)=\frac{T}{2\pi}\widehat{H^\sharp}\left(\frac{T}{2\pi}(\sigma\log n-Lu)\right),\qquad
\Theta_{\sigma,n}(u)=\frac{T}{2\pi}\widehat H\left(\frac{T}{2\pi}(\sigma\log n-Lu)\right).
\]

The support of $\Theta^\sharp_{\sigma,n}$ lies in $|Lu-\sigma\log n|\le4\pi T^{-1+\varepsilon_H}$. For $u\in\operatorname{supp}V$ this restricts all sampled indices to
\[
 n\le T^{3b'}e^{4\pi T^{-1+\varepsilon_H}}<N/2
\]
for sufficiently large $T$. Thus the length cutoff is identically one at every sampled prime power on $\operatorname{supp}V$. We retain the cutoff even after replacing the sharp transform by the uncut transform.

Let $\mathcal P$ be the set of primes in the tilt. Write $Q^\sharp_\sigma$ and $Q_\sigma$ for the sums over $p\notin\mathcal P$ with factors $\zeta_0(p/N)(\log p)/\sqrt p$, height factors $\Theta^\sharp_{\sigma,p}$ and $\Theta_{\sigma,p}$, respectively, and coefficient $\lambda_F(p)$ for $\sigma=+$ or its conjugate for $\sigma=-$. Use the normalized square $\|g\|_V^2=M^{-1}\int V(u)|g(u)|^2\dd u$. Schwartz decay gives

\begin{equation}\label{eq:extended-cap-2}
\|\Theta^\sharp_{\sigma,n}-\Theta_{\sigma,n}\|_\infty\ll_J T^{1-J\varepsilon_H},\qquad
 \|\Theta^\sharp_{\sigma,n}\|_\infty+\|\Theta_{\sigma,n}\|_\infty\ll T.
\end{equation}

Indeed only $|r|>T^{\varepsilon_H}$ contributes to the difference. To incorporate the tilt, write
\[
 P(F)=\sum_{l_1,l_2}c_{l_1,l_2}\lambda_F(l_1)\overline{\lambda_F(l_2)},
\]
where $l_1,l_2$ are fixed and supported on $\mathcal P$. To see why the expansion exists, let $e_j$ be the elementary symmetric functions of the Satake triple at one of these primes. On the unramified unitary spectra, $e_2=\bar e_1$ and $e_3=1$. The generating function
\[
 \sum_{k\ge0}\lambda_F(p^k)t^k=(1-e_1t+e_2t^2-t^3)^{-1}
\]
shows that $\lambda_F(p^k)$ has leading term $e_1^k$ in total $(e_1,e_2)$-degree. Its conjugate has leading term $e_2^k$. The products of these polynomials span by induction on degree, and coprime multiplicativity gives the expansion over several primes. Fixed-index orthogonality and the fixed-prime Haar law of Lemmas~\ref{lem:support-25} and~\ref{lem:support-44} give $\sum_l c_{l,l}=a(P)$.

For $p,q\notin\mathcal P$, the plus-square entry has indices $(l_1p,1),(l_2q,1)$ in the convention of Lemma~\ref{lem:support-54}, in which the product is $\lambda_F(l_1p)\overline{\lambda_F(l_2q)}$. For the minus square, exchange $p$ and $q$ in the entire test to obtain the same ordered indices. Lemma~\ref{lem:support-88} bounds all the needed full entries and diagonal moments, even for distant ratios, since $p,q\le N<T^{4.54}$. Positivity and Cauchy--Schwarz with these diagonal moments also give absolute spectral integrability of each entry. With finite prime sums and bounded compactly supported $V$, the tilted expansion can therefore be integrated on all three spectra.

Replace the two height factors in each product in turn. By \eqref{eq:extended-cap-2} the error per product is $O_J(T^{2-J\varepsilon_H})$. The sum $\sum_{p\le N}(\log p)/\sqrt p$ is $O(\sqrt N\log(2N))$ by comparison with the sum over integers. Hence, uniformly in centers and for each sign,

\begin{equation}\label{eq:extended-cap-3}
\left|\mathcal F_{\omega,T}(P\|Q^\sharp_\sigma\|_V^2)-\mathcal F_{\omega,T}(P\|Q_\sigma\|_V^2)\right|
 \ll_{J,V,P} M^{-1}T^{2-J\varepsilon_H}N\log^2(2N).
\end{equation}

The right side is $O(T^{-A_0})$ for any fixed $A_0>0$ if $J\varepsilon_H>1+\lambda+A_0$. The comparison applies to each square separately on the full length cutoff. We use disjointness of the two signs only after restoring the sharp transforms. In the coordinate $Lu$, their intervals have centers $+\log p$ and $-\log q$ and radii $4\pi T^{-1+\varepsilon_H}$. The sharp gamma main term $M\widehat{H^\sharp}(-uM)$ has the same support radius about zero. Since every prime center has distance at least $\log 2$ from zero, the three groups have pairwise disjoint supports for large $T$. This argument gives no disjointness within one sign and does not apply to the uncut transforms or the exact gamma integral and its error.
\end{proof}

\subsection{The signed first-prime bound}\label{subsec:extended-primes}

We evaluate the two uncut first-prime squares on the full spectrum and then deduce the cuspidal bound \eqref{eq:extended-cap-7}. The calculation uses the fixed data of Subsections~\ref{subsec:extended-zero} and~\ref{subsec:extended-transform}. We first omit the finitely many tilt primes and show at the end that restoring them leaves the bound unchanged.

\begin{proof}[Proof of Theorem~\ref{thm:full-height-spherical-energy}, continued]
\renewcommand{\qedsymbol}{}
Use the shifted pairing \eqref{eq:extended-cap-4} and the common-box decomposition of Subsection~\ref{sec:simple-improvement}, with $N=T^\lambda$ in \eqref{eq:long-test-plus} and \eqref{eq:long-test-minus}. The same cutoffs apply to the continuous parts of the discrepancies as to their prime atoms. The decay for the omitted ratios and the full entry bound apply across this length range by Lemma~\ref{lem:support-88}.

If $X<T^{3-\varepsilon_{\mathrm{tr}}}$, both primes with fixed twists are below $T^{3-\varepsilon_{\mathrm{tr}}/2}$ for large $T$. Apply Appendix~\ref{app:small-entries} on the common box with the chosen entry error $O(T^{-2+\upsilon})$. Summing $(1+T|\log(p/q)|)^{-A_1}$ with $A_1>1$ over the integers $q\asymp X$ for one $p\asymp X$ gives $O(1+X/T)$, by $|\log(p/q)|\gg |p-q|/X$. With the prime weights this gives $O((\log(2T))^2 T^{-2+\upsilon}(1+X/T))$ before $L^{-2}$, a power saving up to logs. The Kronecker term is kept. Appendix~\ref{app:spherical-pairs} is not needed at the extended length.

The high boxes require the long-term trace. For $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll N$, truncate by Lemma~\ref{lem:support-54} in its analytic packet before its smooth restriction to the fixed regular enlargement. The shorts and the part outside the common long rectangle are rapid. Enlarge its cutoff if necessary to have $X/T^2\ll U_*\ll XT^{-2+C_s\eta}$ with both moduli $1\le D_i\le U_*$. Integrate the long transform against the identity probability density once. The separated spectral amplitudes have order-$j$ derivative $L^1$ bounds $O_j(T^{-j(1-\eta)})$ and frequencies $\kappa=3\boldsymbol{\nu}_{\mathrm{im}}$, where $\boldsymbol{\nu}_{\mathrm{im}}=(\Im\nu_1,\Im\nu_2)$, and $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$ on the regular enlargement (Lemma~\ref{lem:support-54}). Write $x=p/X,y=q/X$. In the ordered trace convention the kernel arguments are $(-\mathfrak s_1 l_1XxD_2/D_1^2,-\mathfrak s_2 l_2XyD_1/D_2^2)$ and the signed arithmetic factor is

\begin{equation}\label{eq:extended-cap-5}
F_{\boldsymbol{\mathfrak s}}(a,b_0)=\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b_0,l_1a,1;D_1,D_2)}{D_1D_2},\qquad \mathfrak s_i=\pm1,
\end{equation}

in the phase convention of Lemma~\ref{lem:support-13}. Since $U_*\ll XT^{-2+C_s\eta}$, each prime in the box exceeds both moduli. To apply Lemma~\ref{lem:support-24} on \emph{abstract} unit classes, lift $a\bmod D_1$ to a nonzero integer congruent to one modulo each prime dividing only $D_2$, and use the symmetric construction for $b_0\bmod D_2$ by the Chinese remainder theorem. This construction includes modulus one. It leaves \eqref{eq:extended-cap-5} unchanged because each lifted variable occurs with the phase denominator of its own modulus. The lifts are coprime to $D_1D_2$, and this application does not require the twists to be units. In particular Lemma~\ref{lem:support-24} gives the bound $T^{O(\varepsilon)}(D_1^\square D_2^\square)^{1/4}/\sqrt{D_1D_2}$, with $D^\square=\prod_{\ell^j\parallel D,\ j\ge2}\ell^j$.

Use the test $\mathcal A(x,y)(xy)^{-1/2}B_{\theta,\sigma}(T\log(x/y))$ or the actual transposition of \eqref{eq:extended-cap-4}, with $\mathcal A$ including both pads, both spatial cutoffs and the original shift phase. On each unit group split the logarithmic prime measure as $X\dd x/\varphi(D_i)+\sqrt X E_{D_i,a}$, with $E$ of Lemma~\ref{lem:support-9} (finite tilt primes omitted, eventually outside the high boxes). The factor $1/X$ from $1/\sqrt{pq}$ leaves a multiplier $\sqrt X$ and a complementary unit average in each single discrepancy, and multiplier one in the double. On each compact projection, the sum of class total variations of $E$ at one modulus is $O(\sqrt X\log(2X))$, by the integer-sum bound on logarithmic weights and the full projected mean. Consequently an error that is rapidly decreasing pointwise remains negligible after integration, including at the prime atoms. Lemma~\ref{lem:support-9} gives a character bound $O(\log^2(2T+|t|))$ on a fixed smooth cutoff times $x^{it}$. For each imprimitive character the zero premise applies to its primitive inducer. In particular the conductor-one case supplies the bound for the principal character. The required polynomial ranges for $X,D_i$ hold on this entire rectangle.

Each term with one discrepancy has a power saving. Lemma~\ref{lem:single-mean-fourier} applies on the actual $(1,2)^2$ tests and yields weighted Fourier mass $O((1+|\theta|)^C T^{-3+4\eta}\log^3(2T))$ after either mean. In the Fourier inversion insert a fixed smooth cutoff on the discrepancy projection and use Lemma~\ref{lem:support-9} on each character. Lemma~\ref{lem:single-mean-character} sums the complementary-mean character norm by $O(Y^\delta)$ on comparable moduli and $O(Y^{1+\delta})$ in general up to $Y$. Including $\sqrt X$, the comparable part has power at most $2.27-3=-.73$ before losses, and the noncomparable part with $D_+\le T^{.64}$ has power at most $2.27-3+.64=-.09$. These bounds use $X\ll T^{4.54}$. The remaining noncomparable pairs are rapidly negligible by the whole-box value bound in Lemma~\ref{lem:single-mean-fourier}. For the double, Lemma~\ref{lem:geometric-equal-prime} bounds the physical $p=q$ atom--atom correction absolutely, also on subsets of moduli. No mixed or continuous term is removed, and the trace Kronecker term is separate.

We estimate the product of the two discrepancies before inserting the factor $L^{-2}$ from \eqref{eq:extended-cap-4}. In the separated kernel write $r=r_0e^{w/(3T)}$, $w=T\log(x/y)$, $y_2=l_2XyD_1/D_2^2$, and

\[
(L_1,L_2,L_3)=(\log r+t_1,-\log r+t_2,\log r+t_2-t_1),\qquad
 Z^2=y_2r e^{-t_2}\prod_{i=1}^3|1+\varepsilon_i e^{L_i}|.
\]

Here $t=(t_1,t_2)$ is the variable paired with the regular spectral frequency, and $4\pi Z$ is the order-zero Bessel argument; the internal signs $\varepsilon_i$ are not the geometric signs $\mathfrak s_i$.
We group the modulus pairs by size and by proximity to the aligned ratio. Put $D_+=\max(D_1,D_2)$, $D_-=\min(D_1,D_2)$, $r_0=(l_1/l_2)^{1/3}D_2/D_1$, $q_{\mathrm{cen}}=|r_0-1|$ in the actual orientation. Use the pointwise inversion of Lemma~\ref{lem:double-log-fourier} and the common envelopes of Lemma~\ref{lem:thin-strip} at Mellin frequencies $(T\beta,\alpha-T\beta)$ from the Fourier variables $(\alpha,\beta)$ dual to $(\log y,T\log(x/y))$, with fixed smooth projection cutoffs. For sectors using a per-pair Fourier mass bound, apply Lemma~\ref{lem:support-9} twice and bound character norms by the normalized-counting Parseval/Cauchy--Schwarz consequence of Lemma~\ref{lem:support-24}, $T^{O(\varepsilon)}(D_1^\square D_2^\square)^{1/4}$, where $D^\square$ is the full higher-prime-power factor. Thus on bands $D_\pm\asymp Y_\pm$ the sum of norms is $T^{O(\varepsilon)}Y_+Y_-$ by Lemma~\ref{lem:support-14} and Cauchy--Schwarz. On a comparable band $D_+\asymp Y$ with at most $N_{\mathrm{par}}$ partners in either direction, the same Cauchy--Schwarz on pairs gives $T^{O(\varepsilon)}N_{\mathrm{par}}Y$. Indeed, each squared weight $(D_i^\square)^{1/2}$ is then counted at most $N_{\mathrm{par}}$ times, and its sum on the band is $T^{O(\varepsilon)}Y$ by Lemma~\ref{lem:support-14}. In the following power estimates we suppress a factor $(1+|\theta|)^C T^{O(\varepsilon)}$, with $C_s\eta=O(\varepsilon)$.

If $r_0=1$, there is at most one fixed rational ray. Lemmas~\ref{lem:aligned-character} and~\ref{lem:double-log-fourier} give $T^{-2}Y^{1/2+O(\varepsilon)}(1+X^{1/4}Y^{-1/4})$. At $Y\ll T^{2.54+C_s\eta}$, $X\ll T^{4.54}$ the exponents are at most $-.73,-.23$ up to small losses.

If $r_0\notin[1/4,4]$, Lemma~\ref{lem:single-mean-fourier} handles $D_+>T^{.64}$ rapidly. For lower bands Lemma~\ref{lem:double-log-fourier} gives $T^{-2}Y_+Y_-(1+T^{-1/2}X^{1/4}Y_+^{1/4}Y_-^{-1/2})$, with exponents $-.72,-.245$.

Consider the thin strip given by $r_0\in[1/4,4]$ and $0<q_{\mathrm{cen}}\le T^{-1+10\varepsilon}$, first with $D_+\le T^{29/20}$. In the all-positive branch we use the preceding lower-band estimate for $D_+\le T^{.64}$ by Lemma~\ref{lem:double-log-fourier}. For $D_+>T^{.64}$ the same branch is rapidly decreasing by Lemma~\ref{lem:thin-strip}. For the negative branches, Lemma~\ref{lem:thin-strip} gives Fourier mass $T^{-2+O(\varepsilon)}(1+(XT^{-3}/Y)^{1/4})$. The strip allows at most $O(1+YT^{-1+10\varepsilon})$ partners in either direction, by counting integers in the fixed-ratio interval. The contribution from the band is bounded by $T^{-2}Y(1+Y/T)(1+T^{.385}Y^{-1/4})$ up to small losses. At $Y\le T^{29/20}$ all four exponents are at most $-.55,-.10,-.5275,-.0775$, respectively.

On comparable bands with $q_{\mathrm{cen}}>T^{-1+10\varepsilon}$, the all-positive branch is treated by the same all-positive argument. Lemma~\ref{lem:off-strip-cut} removes the one- and two-negative branches rapidly and the three-negative branch except at $D_+q_{\mathrm{cen}}<XT^{-4+10\varepsilon}$. On $D_+\le T^{27/20}$ its Fourier norm is bounded by $T^{-2+O(\varepsilon)}(1+\sqrt{XT^{-3}/Y})$ by the anisotropic version of the Lemma~\ref{lem:double-log-fourier} interpolation of Fourier radii: for the three-negative branch $Z\asymp Z_0=\sqrt{X/Y}\,q_{\mathrm{cen}}^{3/2}$ as in Lemma~\ref{lem:off-strip-cut}. With $w=T^\varepsilon z$, logarithmic derivatives of the argument in $z$ of order $j$ are bounded by $O_j((T^{\varepsilon-1}/q_{\mathrm{cen}})^j)$ since each negative distance is $\asymp q_{\mathrm{cen}}$. Take radii $1+Z_0$ and $1+T^{\varepsilon-1}Z_0/q_{\mathrm{cen}}$ in $(\log y,z)$ in the derivative/Plancherel argument of Lemma~\ref{lem:double-log-fourier}. The amplitude at $Z_0\ge1$ contributes a factor $Z_0^{-1/2}$, cancelling the square root of the first radius, and at small $Z_0$ use the logarithmic bound. Since $q_{\mathrm{cen}}\ll XT^{-4+10\varepsilon}/Y$, one has $Z_0/(Tq_{\mathrm{cen}})=\sqrt{X/Y}\sqrt{q_{\mathrm{cen}}}/T\ll T^{5\varepsilon}XT^{-3}/Y$; the square root of the second radius is $O(T^{O(\varepsilon)}(1+\sqrt{XT^{-3}/Y}))$. This gives the stated Fourier mass bound. The restriction gives $O(1+XT^{-4+10\varepsilon})$ partners per row in either direction. Multiplying the per-pair estimate by the character bound summed over these partners gives
\[
 T^{-2+O(\varepsilon)}Y(1+XT^{-4})(1+\sqrt{XT^{-3}/Y}).
\]
Even at $X\le T^{4.54}$, the strongest exponents from the two terms in the final parenthesis are $-.11$ and $-.015$, respectively, so this is a power saving. At $D_+>T^{27/20}$ the remaining off-strip three-negative sector is empty at this strict pad: the two inequalities $q_{\mathrm{cen}}>T^{-1+10\varepsilon}$ and $D_+q_{\mathrm{cen}}<XT^{-4+10\varepsilon}$ imply $D_+<XT^{-3}\ll T^{\lambda-3}$, with $\lambda<4$.

In the thin strip with $D_+>T^{29/20}$, Lemma~\ref{lem:thin-strip} treats the entire range $D_+\le T^{1.97}$ and the high zero-, one-, and three-negative branches. Its full-band common pointwise bound for the high two-negative branch gives $T^{O(\varepsilon)}Y(1+T^{-1/2}Y^{1/4})\min(T^{-2},Y/X)$. Since $Y\ll T^{2-(4-\lambda)+C_s\eta}$, the parenthesis is bounded, and using $\min(T^{-2},Y/X)\le T^{-2}$ gives $O(T^{-(4-\lambda)+C_s\eta+O(\varepsilon)})$. Choose losses after the fixed length margin so that the saving is at least $(4-\lambda)/2$ in the exponent. Lemma~\ref{lem:geometric-equal-prime} accounts for the equal-prime correction in this sector as well.

All assumptions of those sector estimates are the common polynomial rectangle, the fixed regular packet enlargement and the stated smooth tests with polynomial shift seminorms; the two signed gaps hold on the enlargement. Sum the finite signs and twists and logarithmically many boxes and bands, then integrate the polynomial shift bounds against the Schwartz Fourier weight of $V$ and divide by $L^2$. The two singles and centered double are thus uniformly $o(1)$ after assembly, for the actual signed orientations.

For pointwise inversion choose fixed smooth projection cutoffs equal to one on the projections of the supports of the zero-extended tests and their smooth value replacements. Their insertion preserves the inverted function everywhere. In the all-negative higher sector Lemma~\ref{lem:thin-strip} uses the exact parity bracket. The high two-negative bound uses a common pointwise envelope at $(T\beta,\alpha-T\beta)$, not a supremum of separate Fourier $L^1$ norms. No ordering of $T^{-2}$ and $Y/X$ is needed. The terms that remain are the trace diagonal and the product of the two means. Together with the ensuing passage to the cuspidal spectrum and the all-height explicit formula, their evaluation proves \eqref{eq:extended-cap-1}, the bound used in Lemma~\ref{lem:extended-local}.

The trace diagonal forces an equality of both primes and twists. For equal trace indices, coprimality outside the tilt primes forces $p=q$ and $l_1=l_2$. Write $H_\theta(v)=H(v)H(v+\theta/(TL))$; $\int H_\theta=\|H\|_2^2+O_H(|\theta|/(TL))$. In \eqref{eq:extended-cap-4}, the diagonal phase and shift inversion give $V(\sigma\log p/L)$ after this replacement, with total error $o(1)$ since $L^{-2}\sum_{p\le N}(\log p)^2/p=O(1)$ by the prime number theorem and partial summation. The pad is one on this contribution and the diagonal cutoffs sum to one. The prime number theorem and partial summation identify the limiting measure of $L^{-2}(\log p)^2/p$ at $u=\log p/L$ with $u\dd u$ on $u\ge0$ (the continuous measure before changing scale is $(\log x)\dd x/x$); the finite omitted primes have vanishing mass. Thus the Kronecker contribution for sign $\sigma$ is $\mathbf1_{l_1=l_2}\|H\|_2^2\int_0^\infty uV(\sigma u)\dd u+o(1)$.

For the prime number theorem in this argument, use Lemma~\ref{lem:support-9} at modulus one and Mellin frequency zero, taking its size parameter $\max(2,X)$. The resulting smooth asymptotic for $X^{-1}\sum_p(\log p)\delta_{p/X}$ holds against every fixed smooth compact test on $(0,\infty)$. Approximating the indicator of $[1/2,1]$ from above and below by smooth tests gives $\sum_{X/2<p\le X}\log p=X/2+o(X)$ (single endpoints contribute $O(\log X)$), and dyadic summation gives $\vartheta(X)=\sum_{p\le X}\log p=X+o(X)$. More explicitly, above any fixed threshold the dyadic errors are bounded by an arbitrarily small constant times the geometric sum, while the remaining primes contribute a fixed finite sum. In partial summation with $g_{T,\sigma}(x)=(\log x)V(\sigma\log x/L)/x$, the derivative satisfies $|g'_{T,\sigma}(x)|\ll_V(1+\log x)x^{-2}$ for $2\le x\le N$. Thus integrating $\vartheta(x)-x=o(x)$ against $g'_{T,\sigma}(x)/L^2$ gives $o(1)$, by splitting at a fixed threshold and then increasing it. At $N$ the test vanishes since $\lambda/3>b'$. This also proves the mass bound $L^{-2}\sum_{p\le N}(\log p)^2/p=O(1)$ by partial summation with $\vartheta(x)\ll x$.

Only the product of the two means requires Lemma~\ref{lem:support-89}. On the high boxes, the common rectangle satisfies its lower size bound, and both signed gaps hold on the enlargement. The summation over all geometric signs is permitted here because both unit averages have been taken. Before $L^{-2}$ it gives

\[
-\mathbf1_{l_1=l_2}\log^+(X/T^3)\int H_\theta(v)\dd v\int \mathcal A(x,x)\frac{\dd x}{x}+O((1+|\theta|)^C).
\]

In this expression the diagonal phase is the original $e^{i\sigma\theta\log(Xx)/L}$ also in the transpose. Replacing $\log^+(X/T^3)$ by $\log^+(Xx/T^3)$ changes at most $O((1+|\theta|)^C)$ per box; the integrated and normalized errors over $O(\log T)$ boxes are $o(1)$. Replacing $\int H_\theta$ by $\|H\|_2^2$ is also $o(1)$, using the bound $O(L)$ for each box logarithm and the finite first absolute moment of $\check V$. After inversion gives $V(\sigma\log(Xx)/L)$, the pad is again one wherever the integrand contributes. The low boxes would have $\log^+(Xx/T^3)=0$ for large $T$. On the diagonal the partition sums to one. Changing variables to $u=\log(Xx)/L$ gives $\dd x/x=L\dd u$ and $\log^+(Xx/T^3)=L(u-1)_+$. The contribution of the two means is therefore $-\mathbf1_{l_1=l_2}\|H\|_2^2\int_0^\infty(u-1)_+V(\sigma u)\dd u+o(1)$. The singles and centered double just estimated contribute $o(1)$. Thus the sum of both uncut normalized packet squares with tilt is, uniformly on the comparison centers,

\begin{equation}\label{eq:extended-cap-6}
a(P)\|H\|_2^2\int\min(|u|,1)V(u)\dd u+o(1).
\end{equation}

We now restore the sharp factors using \eqref{eq:extended-cap-3}. By nonnegativity of the tilt on all three spectra we may discard both Eisenstein spectra from the assembled statistic $P(\|Q^\sharp_+\|_V^2+\|Q^\sharp_-\|_V^2)$. For Lemma~\ref{lem:support-28} the statistic is its own nonnegative majorant at scale one, bounded in cusp packet mean by \eqref{eq:extended-cap-6} and \eqref{eq:extended-cap-3} and polynomially bounded pointwise by the finite polynomial range, polynomial Hecke bounds and \eqref{eq:extended-cap-2}. The level-one unitary spherical basis has $\mu_F\sim-\bar\mu_F$, bounded real parts and positive $D_F$; its polynomial cusp counting and reciprocal-residue bounds for this comparison are those used in Lemma~\ref{lem:support-44} and Appendix~\ref{app:small-entries} for the comparison in Appendix~\ref{app:extended-cap}. The identity-normalized cuspidal packet mass is $1+o(1)$ by Subsection~\ref{subsec:extended-transform}. The hypotheses on nesting for Lemma~\ref{lem:support-28} hold on taking the Weyl unions of the given compacts if necessary, since both the packets and the signed gaps are Weyl invariant. Lemma~\ref{lem:support-28} transports the upper limit to the smooth harmonic average for $h$, with $P$ still inserted. Divide by $\mathbb E_hP=a(P)+o(1)>0$ by Lemma~\ref{lem:support-44}; the harmonic mass is positive by Lemma~\ref{lem:support-28}. Consequently

\begin{equation}\label{eq:extended-cap-7}
\limsup_T\mathbb E_{h,P}(\|Q^\sharp_+\|_V^2+\|Q^\sharp_-\|_V^2)
 \le \|H\|_2^2\int\min(|u|,1)V(u)\dd u.
\end{equation}

We estimate the omitted primes directly on the cuspidal spectrum. At each fixed $p\in\mathcal P$, the Satake bound \eqref{eq:sat} gives $|\lambda_F(p)|\le 3p^{5/14}$ uniformly in $F$, with the same bound for its conjugate. The transform dilation gives $\|\Theta^\sharp_{\sigma,p}\|_{L^2(\dd u)}\ll\sqrt{T/L}$. Since $V$ is bounded and $M=TL/(2\pi)$, each such term has normalized joint norm $O_{p,V,H}(L^{-1})$ under the probability $\mathbb E_{h,P}$. There are only finitely many terms, so adding them back leaves the upper limit in \eqref{eq:extended-cap-7} unchanged.
\end{proof}

\subsection{The all-height explicit formula}

We pass from the signed prime bound \eqref{eq:extended-cap-7} to the fixed-majorant estimate \eqref{eq:extended-cap-8}. The explicit formula requires uniform bounds for individual forms at all heights. The fixed trim and the signed gaps on the regular enlargement remain as in Subsection~\ref{subsec:extended-zero}.

\begin{proof}[Proof of Theorem~\ref{thm:full-height-spherical-energy}, continued]
\renewcommand{\qedsymbol}{}
Apply Lemma~\ref{lem:count} for the strip, zero counts and gamma bounds, in the spherical degree-three branch with $d=3$, $\tau=1$, $S=T$, and with the fixed regular imaginary compact enlargement as the compact set. These choices apply to every cuspidal form in the support of $h$. The unitary standard completion is entire, with every completed zero in $0\le\Re\rho\le1$ by absolute Euler convergence for $\Re s>1$ and the functional equation on the reflected half-plane. Lemma~\ref{lem:count} gives the count $O(\log(2+T+|t|))$ in $|\Im\rho-t|\le1$ for \emph{every real} $t$, and $(c-a)L/(2\pi)+O(T+\log^2(2T))$ for $a\le\Im\rho\le c$, $-T\le a\le c\le T$, uniformly. The unit-band estimate uses the positive centered Hadamard kernel at $2+it$ and the uniformly bounded finite logarithmic derivative there; it does not follow from the local height gaps. All counts are of completed zeros with multiplicity, including any on the strip boundary. In the $z$ coordinate this places the zeros in $|\Im z|\le1/2$ and gives the same counts with $\Re z$ in place of $\Im\rho$.

Reflection pairs the completed zeros within each form. The equation $\Lambda_F(s)=\varepsilon_F\overline{\Lambda_F(1-\bar s)}$ follows from the dual functional equation and unitarity $\Lambda_{\widetilde F}(s)=\overline{\Lambda_F(\bar s)}$. Thus $\rho\mapsto1-\bar\rho$ preserves multiplicity within the same form and induces $z\mapsto\bar z$ without reflecting the ordinate. The local multiset is finite by the count, and its elements give $v_z\in L^2$ by the strip bound and the compact support of $f_b$. The equality of the reflected weights makes $A$ a self-adjoint finite-rank operator. Because $\widehat{H^\sharp}(-r)=\overline{\widehat{H^\sharp}(r)}$, $H^\sharp(\bar z/T)=\overline{H^\sharp(z/T)}$; clipping and forcing on the core affect only real points. The Lemma~\ref{lem:support-37} weights are therefore constant at repetitions and satisfy $w_{\bar z}=\bar w_z$. The unit-band and interval estimates just verified also give the Lemma~\ref{lem:support-37} trace normalization $\operatorname{tr}A=M\int H+O(T+\log^2(2T))$ uniformly. For the second trace, Lemma~\ref{lem:support-16} gives the exact identity

\[
\operatorname{tr}A^2=\int W(u)\left|\sum_{\Re z/T\in I} w_z e^{iLuz}\right|^2\dd u.
\]

Since $V\ge W$, the second trace divided by $M$ is at most the squared $V$ norm of the zero sum. The strip and global count verify the hypotheses of Lemma~\ref{lem:support-18}. It replaces the clipped local sum by the sum over all completed zeros with the test $H^\sharp$, with rapidly decreasing pointwise error uniformly for $|u|\le b'$.

The gamma factor admits an integrated estimate even at a shift ordinate. For $G_F(s)=\prod_{j=1}^3\Gamma_{\mathbb R}(s-\mu_{j,F})$ with imaginary shifts, Lemma~\ref{lem:count} gives globally

\[
\mathcal D_F(t;1/2)=2\Re(G'_F/G_F)(1/2+it)=\sum_j\log(2+|t-\Im\mu_{j,F}|)+O(1).
\]

Thus $\mathcal D_F(t;1/2)=O(\log(2+T+|t|))$ for all real $t$. Set $t=Tv$ and $a_j=\Im\mu_{j,F}/T$ in a fixed bounded set. In $\mathcal D_F-L$, the summands become $\log(2/T+|v-a_j|)$ up to $O(1)$. Their positive parts are bounded on $[-1,1]$. A negative part can occur only where $|v-a_j|<1$, and its square is at most $\log^2|v-a_j|$ almost everywhere there. The integral of this majorant is uniformly bounded by translation and integrability of $\log^2|v|$ on $[-1,1]$. Hence $\int_{-T}^T|\mathcal D_F(t;1/2)-L|^2\dd t\ll T$, including when a shift ordinate belongs to $[-T,T]$. Neither global gamma hypothesis needs the local signed gaps.

We apply the explicit formula \eqref{eq:weil} with $\phi(t)=H^\sharp(t/T)e^{iLut}$. The sum over all zeros is the gamma integral minus the two prime-power sums, with heights $\Theta^\sharp_{\sigma,p^j}$, weights $(\log p)p^{-j/2}$ and coefficients $\psi_F(p^j)=\sum_{k=1}^3\alpha_{F,p,k}^j$ or their conjugates. At $j=1$ these give the coefficients of Subsection~\ref{subsec:extended-transform}.

The gamma integral differs from $M\widehat{H^\sharp}(-uM)$ by an unnormalized squared $\dd u$ error of size $O(T/L)$ by the integrated gamma bound \eqref{eq:gamma}. By Plancherel this error is
\[
 \frac{1}{2\pi L}\int_{\mathbb R}|H^\sharp(t/T)|^2
             |\mathcal D_F(t;1/2)-L|^2\dd t.
\]
Use the integrated bound inside $[-T,T]$ and the global logarithmic bound with the rapid height decay outside this interval. The normalized squared $V$ error is therefore $O(L^{-2})$. For the main term the substitution $r=-uM$ gives $\int V(-r/M)|\widehat H(r)\chi_{\mathrm{ht}}(r/T^{\varepsilon_H})|^2\dd r\to V(0)\|H\|_2^2$ by dominated convergence.

We show that the proper powers contribute $o(1)$ to the squared joint
norm after normalization by $M$. For a family of functions $U_F(u)$, the
normalized squared joint norm is
$M^{-1}\mathbb E_{h,P}\int V(u)|U_F(u)|^2\dd u$. The coefficient bound
comes from the single-index case of \eqref{tr}, with index product $n^2$,
and the packet comparison in Subsection~\ref{sec:bump}.
The single-index estimate is available on the
auxiliary range $n\le T^{4.54}$, where $T^{-2}n^{1/3}$ remains bounded
even with a sufficiently small power loss.
Taking the square root of the cuspidal second-moment bound therefore gives
$\|\lambda_F(n)\|_{L^2(\mathbb E_{h,P})}\ll 1+T^{-2+1/100}\sqrt n$,
where boundedness of the fixed tilt and positivity of its limiting mean
justify the same estimate for $\mathbb E_{h,P}$. The cutoffs and the tilt
are as specified above, with both signed gaps on the enlarged support.
On $\operatorname{supp}V$, Fourier support restricts the sampled powers to
$\log(p^j)\le 3b'\log T+4\pi T^{-1+\varepsilon_H}$, as in
Subsection~\ref{subsec:extended-transform}. Since $3b'<\lambda$, they lie
below $N/2$ for large $T$. Thus inserting the working length cutoff does
not change their contribution. Since $b'<4/3<1.512$, this support also
lies strictly inside the auxiliary trace range $T^{4.54}$.

The power-sum identity of Subsection~\ref{subsec:pair-prime-powers} and the
Satake bound give, for $j\ge3$ and $p^j\le N$,
\[
 p^{-j/2}\|\psi_F(p^j)\|_{L^2(\mathbb E_{h,P})}
 \ll p^{-j/2+5/14}+T^{-2+1/100}.
\]
After weighting by $\log p$, the first term is summable in $p,j$. The
second sums to
\[
 O(T^{-2+1/100}N^{1/3}\log^2 T)=o(1).
\]
Thus the sum of the coefficient norms, including the weights $\log p$,
is $O(1)$. Each height transform has $L^2(\dd u)$ norm
$O(\sqrt{T/L})$, and $V$ is bounded. The triangle inequality in the
joint $L^2$ space for the smooth cuspidal probability and $V(u)\dd u$
therefore gives an unnormalized squared norm $O(T/L)$ for $j\ge3$ at each
sign. Dividing by $M=TL/(2\pi)$ gives a normalized squared norm
$O(L^{-2})=o(1)$.

For squares the corresponding coefficient bound is
$a_p\coloneqq (\log p)(p^{-1}+T^{-2+1/100})$. After division by $M$, the
absolute overlap of the height transforms at $p^2$ and $q^2$ is
$O_A(L^{-2}(1+T|\log(p/q)|)^{-A})$ by rescaling and Schwartz decay.
For $A$ sufficiently large, the row sum of the decay factor over
$q\le N^{1/2}$ is $O(1+p/T)$ by counting all integers $q$ in the
comparable range and using rapid decay outside it. Cauchy--Schwarz in the
spectral average and $2a_pa_q\le a_p^2+a_q^2$ then bound the normalized
squared joint norm by
\[
 \ll L^{-2}\sum_{p\le N^{1/2}}a_p^2(1+p/T)
 \ll L^{-2}(1+T^{-1}\log^3 T)
       +T^{-4+2/100}(N^{1/2}+N/T)=o(1).
\]
At the working length $N=T^\lambda$ the two terms in the final
parenthesis, with their prefactor, have exponents $-3.98+\lambda/2$ and
$-4.98+\lambda$. Both are negative because $\lambda<4$. Substituting the
auxiliary exponent $4.54$ would give the weaker upper bounds $-1.71$ and
$-0.44$, respectively. These estimates apply to each sign in the averaged
norm.

The two sharp first-prime sums and the gamma main term are mutually orthogonal in the $V$ norm by Subsection~\ref{subsec:extended-transform}. Their squared joint norm is therefore the sum of their three squared norms, which is bounded. The omitted primes, proper powers, exact gamma error and clipped-to-entire change each have negligible normalized joint norm, the last by uniform rapid error on the compact support of $V$. If the main norm is bounded and the remainder has norm $o(1)$, the cross term is $o(1)$ by Cauchy--Schwarz and the square of the remainder is $o(1)$ as well. This proves the energy bound by the explicit-formula argument of
Appendix~\ref{app:analytic}, using the signed first-prime bound
\eqref{eq:extended-cap-7}. Thus for each fixed $V$,

\begin{equation}\label{eq:extended-cap-8}
\limsup_T\mathbb E_{h,P}\frac{\operatorname{tr}A^2}{M}
\le \|H\|_2^2\left[V(0)+\int\min(|u|,1)V(u)\dd u\right].
\end{equation}
\end{proof}

\subsection{Removing the smooth majorant}\label{subsec:extended-majorant}

We now pass from smooth majorants to the convolution $W$ itself.

\begin{proof}[Proof of Theorem~\ref{thm:full-height-spherical-energy}, continued]
The density $f_b$ is even and belongs to $L^2$. Its convolution $W=f_b*f_b$ is continuous by continuity of translations in $L^2$. It is even, nonnegative and supported on $[-b,b]$. Convolve $W$ with nonnegative even smooth approximate identities whose supports shrink to zero. For sufficiently small supports these convolutions are supported on $[-b',b']$. Add to each convolution its uniform error times a smooth nonnegative even bump supported on $[-b',b']$ and equal to one on $[-b,b]$. The resulting functions majorize $W$ on $[-b,b]$ by the definition of the uniform error, and off this interval by nonnegativity. They converge uniformly to $W$.

Apply \eqref{eq:extended-cap-8} with each majorant fixed in the $T$ upper limit. Uniform convergence on the common compact support then permits passage to $W$ on the right. Evenness and a change of scale give
\[
 W(0)=\int f_b^2=b^{-1}\int f^2.
\]
In the integral against $\min(|u|,1)$ write the convolution as the distribution of the sum of two variables of density $f_b$. By evenness the sum can be replaced by the difference, and rescaling both variables yields
\[
 \int \min(|u|,1)W(u)\dd u
 =\iint\min(b|v-w|,1)f(v)f(w)\dd v\dd w.
\]
Together these identities prove \eqref{eq:extended-cap-1}.
\end{proof}

The strict inequality $\lambda<4$ is used in the high-band estimate. Before the arithmetic and packet losses, its two powers are $\lambda-4$ and $5(\lambda-4)/4$. For $\lambda=3.51,3.94,3.99,3.999999$, respectively, these pairs are
\[
 (-.49,-.6125),\quad (-.06,-.075),\quad (-.01,-.0125),
 \quad (-10^{-6},-1.25\cdot10^{-6}).
\]
Both powers vanish at $\lambda=4$.

\section{Friable approximation and the mean residue}\label{app:friable}

We approximate the Rankin--Selberg coefficient measure restricted to friable integers by a deterministic density times a fixed-prime Euler product. The approximation is in probability, uniformly over compact families of tests, as $T$ tends to infinity and then the Euler product grows. We compute the harmonic mean of the residue separately, using the unrestricted coefficient measure on a range where Mellin inversion isolates the pole.

\subsection{Spectral averages and trace inputs}

We use identity-normalized packet averages to establish fixed-prime equidistribution and uniform coefficient estimates. Throughout this section, all sums over $F$ and all packet comparisons use the full level-one spherical cuspidal Hecke basis of degree three, without the sharp restriction $\mu_F/T\in\Omega$. Set
\[
D_F=\operatorname{Res}_{s=1}L(s,F\times\widetilde F)=L(1,F,\mathrm{Ad})>0.
\]
Fix a nonzero nonnegative smooth Weyl-invariant function $h$ on the imaginary trace-zero plane with compact support disjoint from the walls. Extend it by zero at nontempered parameters and put $h_F=h(\mu_F/T)$ and $M_h=\sum_F h_F/D_F$. The asymptotic \eqref{eq:friable-2} gives $M_h>0$ for all sufficiently large $T$. We write $\mathbb E_h$ and $\mathbb P_h$ for expectation and probability with weights $h_F/(D_FM_h)$ at such $T$.

Write $u_n=\log n/\log T$ and set $a=7/4$ and $c=13/4$. Let $P^+(n)$ be the largest prime factor of $n$, with $P^+(1)=1$. We call $n$ friable here if $P^+(n)\le T^a$. We extend all compactly supported tests on $[0,c)$ by zero to $[0,\infty)$, which preserves continuity.

Use Lemma~\ref{lem:support-25} with centers on a fixed regular compact neighborhood of the support of $h$, containing a smaller such neighborhood in its interior. Write $\mathcal C_{\omega,T}(U)$ for the cuspidal sum with weights $H_{\omega,T}(\mu_F)/D_F$, divided by the identity coefficient $\Delta_{\omega,T}$, not by the sum of the cusp weights. The packet width is $T^{1-\eta}$ with $\eta>0$ fixed sufficiently small. At positive indices $\mathbf{m}=(m_1,m_2),\mathbf{n}=(n_1,n_2)$ and $\mathfrak I\coloneqq m_1m_2n_1n_2$, Lemma~\ref{lem:support-25} gives

\begin{equation}\label{eq:friable-1}
\mathcal C_{\omega,T}\big(A_F(\mathbf{n})\overline{A_F(\mathbf{m})}\big)=\mathbf 1_{\mathbf{m}=\mathbf{n}}
 +O_\varepsilon\!\left(T^{2\eta}(T\mathfrak I)^\varepsilon(T^{-4}\mathfrak I^{1/2}+T^{-2}\mathfrak I^{1/6})\right).
\end{equation}

The normalization is $A_F(1,1)=1$, $A_F(1,n)=\lambda_F(n)$, and $A_F(n,1)=\overline{\lambda_F(n)}$. No sign variants or full-trace entries are needed. In particular $\mathcal C_{\omega,T}(1)=1+o(1)$ uniformly. For Lemma~\ref{lem:support-28}, the required polynomial counting bound is Miller's Weyl upper bound for spherical level-one forms \cite[Theorem~1.2]{Mil}, which gives $O((1+R_{\mathrm{sp}})^5)$ for $\|\mu_F\|\le R_{\mathrm{sp}}$. For the reciprocal bound, Brumley's estimate \cite[Theorem~3]{Br} gives a lower bound for the residue: the residue of the self Rankin--Selberg $L$-function of a unitary cuspidal representation of fixed degree is bounded below by a negative fixed power of its analytic conductor. In this family that conductor is bounded by a fixed power of $1+\|\mu_F\|$. The unitary multiset symmetry $\mu_F\sim-\bar\mu_F$ and bounded real parts hold for the spherical unitary parameters (the latter also by the local bound of Blomer--Brumley cited below). Thus Lemma~\ref{lem:support-28} gives

\begin{equation}\label{eq:friable-2}
T^{-5}M_h\longrightarrow C_h:=\frac1{256\pi^5}\int_{\mathbb R^2}h(iu)\prod_{j<k}|u_j-u_k|\dd u_1\dd u_2>0,\qquad u_3=-u_1-u_2.
\end{equation}

We also use Lemma~\ref{lem:support-28} to pass from packets to the $h$-average. In its conclusion at scale $B_T=1$, a statistic with a polynomially bounded majorant of uniformly bounded normalized packet mean has $h$-average equal to a probability-weighted average of its normalized cuspidal packet means, up to $o(1)$. We specify the majorant in each application and use only the resulting $o(1)$ error, rather than the original packet error rate. The single-coefficient bound in Appendix~\ref{app:small-entries} also gives $\mathbb E_h|\lambda_F(n)|^2\ll_{h,\delta_{\mathrm{len}}}1$ for $n\le T^{3+\delta_{\mathrm{len}}}$ for each fixed $0\le\delta_{\mathrm{len}}<1/2$; here only $\delta_{\mathrm{len}}=0$ and primes $p\le T^a$ are needed. We fix the center sets first and choose $\eta$ and the loss in \eqref{eq:friable-1} sufficiently small for the powers below (for example $2\eta+8\varepsilon<1/4$, with the packet also subject to Lemma~\ref{lem:support-25}).

\subsection{Local identities and the fixed-prime law}

The local Cauchy identity supplies nonnegative coefficients, while the trace of a fixed Hecke character identifies the limiting product law.

\begin{lemma}\label{lem:friable-local-law}

For a level-one spherical unitary cusp form $F$, the coefficients of $L(s,F\times\widetilde F)$ in $\Re s>1$ satisfy

\begin{equation}\label{eq:friable-3}
a_F(n)=\sum_{b^3j^2k=n}|A_F(j,k)|^2.
\end{equation}

For every fixed finite set of primes, the unordered Satake classes of $F$ converge jointly under $\mathbb P_h$ to the classes of independent Haar matrices in $\mathrm{SU}(3)$. If

\[
Q_{F,p}(s_{\mathrm{re}})=(1-p^{-s_{\mathrm{re}}})L_p(s_{\mathrm{re}},F\times\widetilde F),\qquad
 \Pi_y(F)=\prod_{p\le y}Q_{F,p}(1),
\]

then for fixed $y$,

\begin{equation}\label{eq:friable-4}
\lim_{T\to\infty}\mathbb E_h\Pi_y(F)=\prod_{p\le y}(1-p^{-2})^{-1}(1-p^{-3})^{-1}\le\zeta(2)\zeta(3).
\end{equation}

\end{lemma}

\begin{proof}
Write $\alpha=(\alpha_1,\alpha_2,\alpha_3)$ for the unramified parameters at $p$. Trivial central character gives $\prod_i\alpha_i=1$. Unitarity gives $\{\bar\alpha_i\}=\{\alpha_i^{-1}\}$ because the complex-conjugate representation is equivalent to the contragredient. By Blomer and Brumley \cite[Theorem~1]{BlBr}, a cuspidal representation of $\mathrm{GL}_3$ over a number field with unitary central character has local exponent at most $5/14$; at our unramified primes this yields $r_{F,p}:=\max_i|\alpha_i|\le p^{5/14}$. In particular $1\le r_{F,p}$ and $r_{F,p}^2/p\le 2^{-2/7}<1$.

The local Cauchy identity \cite[Lemma~1, equation~(12)]{Br} gives

\[
\prod_{i,l=1}^3(1-\alpha_i\bar\alpha_l X)^{-1}
 =\sum_{\ell(\lambda_{\mathrm{part}})\le3}|s_{\lambda_{\mathrm{part}}}(\alpha)|^2 X^{|\lambda_{\mathrm{part}}|}
\]

for the indicated Schur polynomials, as a formal identity and for $|X|r_{F,p}^2<1$. Every partition on the right has a unique form $(b'+j'+k',b'+j',b')$ with $b',j',k'\ge0$; its size is $3b'+2j'+k'$. Its Schur polynomial is $(\prod_i\alpha_i)^{b'}s_{(j'+k',j',0)}(\alpha)$. The Casselman--Shalika formula in the level-one Hecke--Maa\ss{} normalization \cite[Proposition~5.1]{Zhou} identifies $A_F(p^{j'},p^{k'})$ with the character of highest weight $k'\varpi_1+j'\varpi_2$, namely $s_{(j'+k',j',0)}$ in the convention $A_F(1,p)=\sum_i\alpha_i$. Multiplying the local generating functions gives \eqref{eq:friable-3}, since $b',j',k'$ are the prime exponents in $b,j,k$. In particular $a_F(n)\ge0$. Also $A_F(p,p)=|\lambda_F(p)|^2-1$, since the product of the standard and dual standard characters is the sum of the trivial character and the adjoint character of weight $\varpi_1+\varpi_2$.

For a fixed prime $p$, let $K_p$ be the compact set of unordered triples of determinant one, with $p^{-5/14}\le|\alpha_i|\le p^{5/14}$ and the unitary symmetry above. This contains the actual parameters and the Haar classes. A product of the indicated characters over fixed primes is a single coefficient $A_F(\mathbf{n})$ at a fixed double index $\mathbf{n}$, by multiplicativity. Its mean under $\mathcal C_{\omega,T}$ tends to $\mathbf1_{\mathbf{n}=(1,1)}$ by \eqref{eq:friable-1} with $\mathbf{m}=(1,1)$. The majorant $1+|A_F(\mathbf{n})|^2$ is bounded uniformly in $F$ by compactness of the fixed local ranges and has bounded packet mean by \eqref{eq:friable-1}. Lemma~\ref{lem:support-28} transfers the limit to $\mathbb E_h$. It agrees with the Haar product mean, since integration of a unitary irreducible representation over the group projects onto its invariants. The Schur characters span the symmetric Laurent polynomial algebra on $K_p$. Indeed one clears negative exponents by multiplying by a power of the determinant, which is one, and then uses the Schur basis of symmetric polynomials. This algebra is conjugation-stable by the unitary symmetry, contains constants, and separates classes by the elementary symmetric functions. The algebra generated by products of these characters at the specified primes has the same properties on the finite product of the $K_p$. The complex Stone--Weierstrass theorem gives uniform approximation of any continuous test there. Both the harmonic and Haar measures are probabilities, so the character limits extend to every such test.

By the local identity and the bound $r_{F,p}^2/p<1$, the factors $Q_{F,p}(1)$ are positive, bounded continuous functions on $K_p$, so all fixed-product moments pass to Haar. On $\mathrm{SU}(3)$ each squared irreducible character has mean one: integrate the character of $W\otimes\overline W$, whose invariant space is one-dimensional by Schur's lemma. The nonnegative series for the local factor can thus be integrated termwise. It gives $(1-p^{-1})\sum_{b',j',k'\ge0}p^{-3b'-2j'-k'}=(1-p^{-2})^{-1}(1-p^{-3})^{-1}$. Independence at the fixed limiting primes gives \eqref{eq:friable-4}.
\end{proof}

\begin{corollary}\label{cor:friable-haar-product}
On the limiting product probability space, the corresponding product $\Pi_y^{\rm Haar}$ converges almost surely and in $L^2$ to a strictly positive $\Pi$ with $\mathbb E\Pi=\zeta(2)\zeta(3)$. Also $\sup_y\limsup_T\mathbb E_h(\Pi_y(F)^2)<\infty$.
\end{corollary}

\begin{proof}
Write $Q_p(1)$ for the local factor on the Haar class of $U_p$. Uniformly on the compact group,

\begin{equation}\label{eq:friable-5}
Q_{p}(1)=1+\frac{|\operatorname{tr} U_p|^2-1}{p}+O(p^{-2}),\qquad
 \log Q_{p}(1)=\frac{|\operatorname{tr} U_p|^2-1}{p}+O(p^{-2}).
\end{equation}

Indeed, expanding the log from the local product, the summands of degree $m\ge2$ are bounded by $10/(mp^m)$ since $|\operatorname{tr}(U_p^m)|\le3$; exponentiation gives the first expansion. The centered linear term has mean zero by character orthogonality. Hence $\mathbb E(Q_p(1)^2)=1+O(p^{-2})$ and $\sup_y\limsup_T\mathbb E_h(\Pi_y(F)^2)<\infty$. For $z>y$ the Haar tail product $B_{y,z}=\prod_{y<p\le z}Q_p(1)$ has first and second moments tending to one uniformly in $z$ by \eqref{eq:friable-4}, \eqref{eq:friable-5} and $\sum_p p^{-2}<\infty$. Independence then gives $\mathbb E|\Pi_z^{\rm Haar}-\Pi_y^{\rm Haar}|^2=\mathbb E[(\Pi_y^{\rm Haar})^2]\mathbb E[(B_{y,z}-1)^2]=o_{y\to\infty}(1)$.

To see almost sure convergence of the logarithms, write $X_p=(|\operatorname{tr} U_p|^2-1)/p$. The $X_p$ are centered and independent. In a block $2^m<p\le 2^{m+1}$, their total variance is $O(2^{-m})$. The probability that some partial sum in that block exceeds $2^{-m/4}$ in absolute value is $O(2^{-m/2})$: split by the first crossing, and note that conditioned on the terms up to a crossing, the block's final sum has conditional second moment at least the square of the crossing sum, by independence and centering of the remaining terms. This bounds the crossing probability by the total variance divided by $2^{-m/2}$. The sum over sufficiently late blocks of these probabilities tends to zero. The union bound therefore gives, almost surely, the bound $2^{-m/4}$ for every partial sum in all sufficiently late blocks. Summing these bounds gives convergence of $\sum_p X_p$, and the remainders in \eqref{eq:friable-5} are absolutely summable. Exponentiating identifies the almost sure limit as strictly positive, and the $L^2$ Cauchy estimate identifies it with the $L^2$ limit. The expectation is $\zeta(2)\zeta(3)$ by \eqref{eq:friable-4} and $L^2$ convergence. Independence was used on the limiting Haar space only, not for growing sets of primes under $\mathbb P_h$.
\end{proof}

\subsection{The deterministic friable measure}\label{sec:friable-deterministic}

In the range $u_n<c<2a$, the friability condition excludes integers with one large prime factor. This gives an explicit limiting density.

\begin{lemma}\label{lem:friable-deterministic-law}

Let

\[
\mathsf M_0^\flat=(\log T)^{-1}\sum_{P^+(n)\le T^a}\frac1n\,\delta_{u_n},\qquad
 I(V)=\int_0^c V(t)\left(1-\log\frac{\max(a,t)}a\right)\dd t.
\]

Then $\sup_{T\ge2}\mathsf M_0^\flat([0,\infty))<\infty$, and $\mathsf M_0^\flat(V)\to I(V)$ uniformly on each sup-norm compact family of continuous tests with common compact support in $[0,c)$.

\end{lemma}

\begin{proof}
We first derive the reciprocal prime sum and the total mass bound. Put $\psi(x)=\sum_{n\le x}\Lambda(n)$, where $\Lambda(p^m)=\log p$ and $\Lambda(n)=0$ otherwise. For integer $m\ge1$, prime power valuations in $\binom{2m}{m}$ give $\psi(2m)-\psi(m)\le \log\binom{2m}{m}\le 2m\log2$: the contribution from each prime power in $(m,2m]$ is one and all other contributions are nonnegative. Taking $m$ a power of two and using monotonicity gives $\psi(x)=O(x)$. The identity $\sum_{n\le x}\log n=\sum_{n\le x}\Lambda(n)\lfloor x/n\rfloor=x\log x+O(x)$ (the last estimate by integral comparison) now gives $\sum_{n\le x}\Lambda(n)/n=\log x+O(1)$. The prime powers of degree at least two contribute $O(\sum_p(\log p)/(p(p-1)))=O(1)$. Partial summation, dividing the prime weights by $\log p$, gives

\[
\sum_{p\le x}p^{-1}=\log\log x+M_{\mathrm{prime}}+O(1/\log x),
\]

where $M_{\mathrm{prime}}$ is constant. Indeed, the error $O(1)$ in $\sum_{p\le x}\log p/p-\log x$ contributes a convergent integral against $\dd t/(t(\log t)^2)$, with tail $O(1/\log x)$ and endpoint contribution $O(1/\log x)$. In particular $\prod_{p\le x}(1-p^{-1})^{-1}\ll\log(2x)$ by expanding the logarithm and summing a bounded $O(\sum_p p^{-2})$ remainder. The total mass of $\mathsf M_0^\flat$ is $(\log T)^{-1}\prod_{p\le T^a}(1-p^{-1})^{-1}$, hence is bounded.

Let $\mathsf M_{\mathrm{har},T}=(\log T)^{-1}\sum_{n\ge1}n^{-1}\delta_{u_n}$, a locally finite measure. On $[0,C]$ for any fixed $C>0$, $\mathsf M_{\mathrm{har},T}([0,t])=t+O(1/\log T)$ uniformly for $0\le t\le C$, by the integral bounds for harmonic sums. The atom at $0$ is $1/\log T$. Step approximation on $[0,C]$ and the bounded mass there give $\mathsf M_{\mathrm{har},T}(V)\to\int V$ for continuous compactly supported tests. This convergence is uniform on sup-norm compact families with common bounded support, by a finite net and the mass bounds for both measures. The prime measures $\xi_T=\sum_{T^a<p\le T^c}p^{-1}\delta_{u_p}$ converge on $[a,c]$ against continuous tests to $\dd v/v$: the displayed prime sum gives convergence of the mass of $(s,t]$ to $\log(t/s)$ for $a\le s<t\le c$, there is no atom at $a$, and step approximation applies using bounded total masses.

For $u_n<c<2a$, if $n$ is not friable then it has exactly one prime factor $p>T^a$, occurring to the first power: a product of two such factors, including a square, would exceed $T^c$. The threshold $p=T^a$ is \emph{not} subtracted if it is a prime. Thus for $V$ of the asserted support,

\[
\mathsf M_0^\flat(V)= \mathsf M_{\mathrm{har},T}(V)-\int_{[a,c]}\mathsf M_{\mathrm{har},T}(V(\cdot+v))\dd\xi_T(v).
\]

For fixed $V$, the translates form a sup-norm compact family with common compact support: uniform continuity of the extended $V$ gives continuity in $v$, and the support is bounded by a number less than or equal to $c-a$. The inner limit $\int_v^c V(t)\dd t$ is therefore uniform in $v$, and this continuous function can be integrated against the weakly convergent prime measures. Changing the order of integration gives $I(V)$. The limit functional is bounded in the sup norm (the density is between $1-\log(c/a)>0$ and $1$ on $[0,c]$). The total mass bound makes the functionals $\mathsf M_0^\flat$ uniformly bounded in the sup norm. Pointwise convergence at the finitely many points of a finite net, followed by reduction of the net radius, gives uniform convergence on the test family.
\end{proof}

\subsection{Laplace comparison and tightness}

The Euler product gives an exact comparison of the two Laplace transforms. We control its large-prime part by the second moment of the linear terms and the first moment of the higher terms.

\begin{lemma}\label{lem:friable-laplace}

Define $\mathsf M_F^\flat=(\log T)^{-1}\sum_{P^+(n)\le T^a}a_F(n)n^{-1}\delta_{u_n}$. For each fixed $z\ge0$ and each $\delta>0$,

\begin{equation}\label{eq:friable-6}
\lim_{y\to\infty}\limsup_{T\to\infty}
 \mathbb P_h\left(\big|\mathsf M_F^\flat(e^{-z\cdot})-\Pi_y(F)\mathsf M_0^\flat(e^{-z\cdot})\big|>\delta\right)=0.
\end{equation}

Writing $X_F=\mathsf M_F^\flat([0,\infty))$, the variables $X_F$ are tight as $T\to\infty$, and $X_F+\Pi_y(F)\mathsf M_0^\flat([0,\infty))$ is tight in the order $T\to\infty$ first, then $y\to\infty$.

\end{lemma}

\begin{proof}
Put $s_{\mathrm{re}}=1+z/\log T$. The finite prime products converge at every such $s_{\mathrm{re}}$, including $s_{\mathrm{re}}=1$, since each factor's local power series has $p^{-s_{\mathrm{re}}}r_{F,p}^2<1$. Multiplicativity in \eqref{eq:friable-3} gives the exact ratio

\begin{equation}\label{eq:friable-7}
\frac{\mathsf M_F^\flat(e^{-z\cdot})}{\mathsf M_0^\flat(e^{-z\cdot})}
 =\prod_{p\le T^a}Q_{F,p}(s_{\mathrm{re}}),\qquad
 \log Q_{F,p}(s_{\mathrm{re}})=\sum_{\ell\ge1}\frac{|\sum_i\alpha_i^\ell|^2-1}{\ell p^{\ell s_{\mathrm{re}}}}.
\end{equation}

The denominator is positive (already the $n=1$ term is positive). The ratio in \eqref{eq:friable-7} follows by multiplying the local series for $\mathsf M_F^\flat$ and the reciprocal Euler factors from $\mathsf M_0^\flat$. The logarithm series is absolutely convergent and real, and its exponential is the positive factor $Q_{F,p}(s_{\mathrm{re}})$. It is therefore the real logarithm of that factor. Its linear term is $A_F(p,p)p^{-s_{\mathrm{re}}}$.

For $y$ fixed, write the sum of linear terms over $y<p\le T^a$ as $S_{T,y,z}$. In the normalized cuspidal packet mean of $|S_{T,y,z}|^2$, use \eqref{eq:friable-1} with $\mathbf{n}=(p,p)$ and $\mathbf{m}=(q,q)$, so $\mathfrak I=p^2q^2\le T^{4a}=T^7$. The diagonal sum is $\sum_{y<p\le T^a}p^{-2s_{\mathrm{re}}}$. The total error is

\[
O_\varepsilon\big(T^{2\eta+8\varepsilon}(T^{-1/2}+T^{-5/6})(1+a\log T)^2\big)=o(1),
\]

since $\sum_{p\le T^a}p^{-s_{\mathrm{re}}}\le 1+a\log T$. The square is its own nonnegative majorant and is polynomially bounded on the whole family: $|A_F(p,p)|\le1+9p^{5/7}$. Its normalized packet mean is $O(1)$. Apply Lemma~\ref{lem:support-28} with $B_T=1$ to obtain

\begin{equation}\label{eq:friable-8}
\limsup_{T\to\infty}\mathbb E_h|S_{T,y,z}|^2\le\sum_{p>y}p^{-2}.
\end{equation}

The sum of absolute values of the local terms of degree $\ell\ge2$ in \eqref{eq:friable-7} is at most $C r_{F,p}^4/p^2$, with absolute $C$, since $r_{F,p}\ge1$ and $r_{F,p}^2/p^{s_{\mathrm{re}}}\le 2^{-2/7}$. If $r_{F,p}>1$, the absolute values of the three parameters are $r_{F,p},r_{F,p}^{-1},1$ by reciprocal conjugation; the triangle inequality gives $r_{F,p}\le |\lambda_F(p)|+2$. The same inequality holds if $r_{F,p}=1$. Thus Appendix~\ref{app:small-entries} bounds $\mathbb E_h r_{F,p}^2\ll_h 1$ for all $p\le T^a$. Pointwise $r_{F,p}^4\le p^{5/7}r_{F,p}^2$, so the harmonic expectation of the absolute total remainder over $p>y$ in \eqref{eq:friable-7} is $O_h(\sum_{p>y}p^{-9/7})$. For each fixed tolerance, Chebyshev's inequality and \eqref{eq:friable-8} bound the upper probability of a large linear sum by a constant times $\sum_{p>y}p^{-2}$. Markov's inequality bounds that of a large remainder by a constant times $\sum_{p>y}p^{-9/7}$. Both bounds vanish as $y\to\infty$ after the $T$ upper limit. Thus the logarithm of the tail product tends to zero in iterated probability, and the product tends to one by continuity of the exponential.

For fixed $y$ we eventually have $T^a\ge y$. Compactness of the fixed local ranges and uniform continuity of the factors in $s_{\mathrm{re}}$ near $1$ give $\prod_{p\le y}Q_{F,p}(s_{\mathrm{re}})-\Pi_y(F)=o(1)$ uniformly in $F$ at fixed $y,z$. By \eqref{eq:friable-4} and Markov, for every $U_{\mathrm{cut}}>0$,

\begin{equation}\label{eq:friable-9}
\limsup_{T\to\infty}\mathbb P_h(\Pi_y(F)>U_{\mathrm{cut}})\le \zeta(2)\zeta(3)/U_{\mathrm{cut}}
\end{equation}

for each fixed $y$, with bound independent of $y$. On the event $\Pi_y(F)\le U_{\mathrm{cut}}$, for $T$ large at fixed $y$ the initial product is bounded by $U_{\mathrm{cut}}+1$. Also $\mathsf M_0^\flat(e^{-z\cdot})\le \mathsf M_0^\flat([0,\infty))\le C_0$ for a fixed $C_0$ by Subsection~\ref{sec:friable-deterministic}. Subtract $\Pi_y(F)\mathsf M_0^\flat(e^{-z\cdot})$ in \eqref{eq:friable-7}. On this event the absolute error is bounded by $C_0$ times the error in the initial product plus $C_0(U_{\mathrm{cut}}+1)$ times the absolute difference of the tail product from one. Taking first $\limsup_T$, then $\limsup_y$, and finally $U_{\mathrm{cut}}\to\infty$ proves \eqref{eq:friable-6}.

For tightness of $X_F$, given $\theta>0$ choose $y_*$ fixed so that the $\limsup_T$ in \eqref{eq:friable-6} for $z=0,\delta=1$ at $y=y_*$ is less than $\theta/2$. Then $\limsup_T\mathbb P_h(X_F>1+C_0 U_{\mathrm{cut}})<\theta$ for $U_{\mathrm{cut}}$ large by \eqref{eq:friable-9}. This yields $\lim_{U_{\mathrm{cut}}\to\infty}\limsup_T\mathbb P_h(X_F>U_{\mathrm{cut}})=0$. By \eqref{eq:friable-9} and a union bound it also yields

\begin{equation}\label{eq:friable-10}
\lim_{U_{\mathrm{cut}}\to\infty}\limsup_{y\to\infty}\limsup_{T\to\infty}
 \mathbb P_h\big(X_F+\Pi_y(F)\mathsf M_0^\flat([0,\infty))>U_{\mathrm{cut}}\big)=0.
\end{equation}

\end{proof}

\subsection{Uniform approximation on compact test families}\label{sec:friable-approximation}

Tightness allows the Laplace comparison to be extended to continuous tests, uniformly over compact families.

\begin{lemma}\label{lem:friable-uniform-approximation}

For every sup-norm compact family $\mathcal V$ of continuous tests with common compact support in $[0,c)$ and every $\varepsilon>0$,

\begin{equation}\label{eq:friable-11}
\lim_{y\to\infty}\limsup_{T\to\infty}\mathbb P_h\left(
   \sup_{V\in\mathcal V}\big|\mathsf M_F^\flat(V)-\Pi_y(F)I(V)\big|>\varepsilon\right)=0.
\end{equation}

\end{lemma}

\begin{proof}
The empty family is vacuous. For a nonempty family, let $Z_{F,T,y}=\mathsf M_F^\flat-\Pi_y(F)\mathsf M_0^\flat$ as a signed measure. Its total variation is at most the variable in \eqref{eq:friable-10}. Each test extends continuously to the one-point compactification $[0,\infty]$ by assigning zero at infinity. For a fixed $U_{\mathrm{cut}}>0$, approximate a finite $\varepsilon/(16U_{\mathrm{cut}})$-net of $\mathcal V$ by polynomials $P_i(e^{-t})$ in the sup norm, each with error at most $\varepsilon/(16U_{\mathrm{cut}})$. The change of variable $t\mapsto e^{-t}$ is a homeomorphism from $[0,\infty]$ to $[0,1]$, taking $\infty$ to $0$, so ordinary polynomial approximation applies. For complex tests approximate real and imaginary parts with half the tolerance. On the event in which the mass variable in \eqref{eq:friable-10} is at most $U_{\mathrm{cut}}$,

\[
\sup_{V\in\mathcal V}|Z_{F,T,y}(V)|\le \max_i|Z_{F,T,y}(P_i(e^{-\cdot}))|+\varepsilon/8.
\]

Only finitely many Laplace tests occur, including the constant if needed. Let $C_{\mathcal V,U_{\mathrm{cut}},\varepsilon}$ be the sum of the absolute coefficients of all the approximating polynomials. Expanding these polynomials bounds the maximum on the right by $C_{\mathcal V,U_{\mathrm{cut}},\varepsilon}$ times the largest associated Laplace error. Thus \eqref{eq:friable-6} and a finite union bound give zero iterated upper probability for that polynomial maximum to exceed $\varepsilon/4$. Taking $U_{\mathrm{cut}}\to\infty$ in \eqref{eq:friable-10} proves the iterated convergence for $\sup_{V\in\mathcal V}|Z_{F,T,y}(V)|$. These suprema are measurable: evaluation at fixed $F,T,y$ is continuous in the sup norm, so a countable dense subset of the compact family gives the same supremum.

Subsection~\ref{sec:friable-deterministic} gives $\sup_{V\in\mathcal V}|\mathsf M_0^\flat(V)-I(V)|=o(1)$. Multiplying by $\Pi_y(F)$ still gives $o(1)$ uniformly in $F$ for each fixed $y$, since the fixed local product is bounded. The triangle inequality proves the friable-measure approximation \eqref{eq:friable-11}, without an additional approximation hypothesis. All cutoff and net choices can be fixed before the $T$ limit at each $y$; no assertion for arbitrary $y(T)$ is made. In particular, for any fixed $V$ of the indicated support the tests $V(\cdot+v)$, $a\le v\le c$, form such a family. Their supports lie in $[0,c-a]$, with $c-a=3/2<a$, where the limiting density is one.
\end{proof}

\subsection{The harmonic first moment of the adjoint residue}

The unrestricted coefficient measure recovers the residue above the threshold $u_n=3$. Averaging the same measure by the trace formula then determines the harmonic first moment.

\begin{lemma}\label{lem:friable-residue-mean}

For every $h$ in the stated setting,

\begin{equation}\label{eq:friable-12}
\lim_{T\to\infty}\mathbb E_h D_F=\zeta(2)\zeta(3).
\end{equation}

\end{lemma}

\begin{proof}
Use the unrestricted measure $\mathsf M_F=(\log T)^{-1}\sum_{n\ge1}a_F(n)n^{-1}\delta_{u_n}$. The proof does not require the friable-measure approximation \eqref{eq:friable-11}. Fix $V\in C_c^\infty((3,c))$, nonnegative with integral one, and choose $d_*>3$ with $\operatorname{supp} V\subset[d_*,c)$. Write $L_F(w)=L(w,F\times\widetilde F)$. We first obtain the bound on the new integration line. The analytic continuation and functional equation for Rankin--Selberg convolutions of unitary cuspidal representations \cite[Section~2, equations~(6)--(7)]{Br} give a completed self convolution of order one with simple poles only at $0$ and $1$. At level one and spherical infinity its completion has finite conductor one and gamma factors $\Gamma_{\mathbb R}(w+\mu_{i,F}-\mu_{j,F})$ for all nine pairs (reversing all differences has no effect on this multiset). On the support of $h$, the shifts are imaginary, with three zero differences and six differences of size $\asymp T$. The three factors $\Gamma_{\mathbb R}(w)$ have a pole of total order three at $0$; division by the gamma product therefore removes the possible completed pole at $0$, and cannot introduce a pole since gamma has no zeros. Thus the finite $L_F$ has only its simple pole at $1$. The same Rankin--Selberg theorem gives absolute convergence of the Dirichlet series and Euler product in $\Re w>1$; \eqref{eq:friable-3} identifies the coefficients, and the finite function after pole removal has admissible growth for Phragm\'en--Lindel\"of (order one for the pole-removed completion, and inverse gamma factors of order one).

For any fixed $0<\delta<1/4$ and any $\tau>0$, we claim that
$L_F(1+\delta)\ll_{\delta,\tau,h} T^\tau$. We use Li's bound
\cite[Section~1.5 and Theorem~2]{LiEdge}. The hypotheses are an absolutely
convergent Euler product in $\Re w>1$, continuation except for a pole of
order $m$ at $1$, and strip growth below $\exp(\exp(\varepsilon|\Im w|))$
for every $\varepsilon>0$. The functional equation has parameter
$\mathfrak q_{\mathrm{FE}}$ and $d$ factors $\Gamma(w/2+\beta_i)$ with
$\Re\beta_i>-1/2$, and the dual satisfies the same analytic axioms.
When $m\le d$, the bound for $(s_{\mathrm{re}}-1)^m|L(s_{\mathrm{re}})|$ at real
$1<s_{\mathrm{re}}\le3$ is $O(\exp(O_d(\log C/\log\log C)))$, where
$C=(1+|\mathfrak q_{\mathrm{FE}}|)\prod_i(3+|\beta_i|)$.
Here $m=1$, $d=9$, and the dual is the same convolution. The $\beta_i$
are imaginary, with the powers of $\pi$ absorbed into $\mathfrak q_{\mathrm{FE}}$,
and $C\asymp_h T^6$. Taking $s_{\mathrm{re}}=1+\delta$ proves the claim. By
positivity in \eqref{eq:friable-3}, the bound also holds for
$|L_F(1+\delta+iv)|$ for all real $v$.

On $w=-\delta+iv$, apply the functional equation and Stirling to the nine gamma ratios. The shifts of the dual are conjugates, so each ratio in absolute value is $O_\delta((1+|v+\Im(\mu_i-\mu_j)|)^{1/2+\delta})$, also for bounded arguments by boundedness of the numerator and of the reciprocal denominator there. The product of the nine bases is $O_h(T^6(1+|v|)^9)$, using the three zero shifts and the six $O(T)$ shifts. Hence

\[
|L_F(-\delta+iv)|\ll_{\delta,\tau,h} T^{3+6\delta+\tau}(1+|v|)^{9(1/2+\delta)}.
\]

The function $(w-1)(w+2)^{-11}L_F(w)$ is analytic on $-\delta\le\Re w\le1+\delta$ and meets the strip growth condition. Its bounds on the two edges are $O(T^{3+6\delta+\tau})$ and $O(T^\tau)$ because the rational prefactor absorbs the polynomial factors. Phragm\'en--Lindel\"of at the midpoint gives $O(T^{3/2+3\delta+\tau})$ for it. Undoing the prefactor on $\Re w=1/2$ and choosing $\delta,\tau$ sufficiently small proves

\begin{equation}\label{eq:friable-13}
|L_F(1/2+iv)|\ll_{\varepsilon,h} T^{3/2+\varepsilon}(1+|v|)^{10}.
\end{equation}

The strip argument also gives polynomial vertical bounds away from $1$ for $1/2\le\Re w\le1+\delta$, and absolute convergence and positivity bound $|L_F(w)|$ by $L_F(1+\delta)$ from there through $\Re w=2$.

Mellin inversion for $V(\log x/\log T)$, substituting $x=T^t$ in its transform, gives

\[
\mathsf M_F(V)=\frac1{2\pi i}\int_{\Re s=1}L_F(1+s)\,\widehat V_T(s)\dd s,\qquad
 \widehat V_T(s)=\int V(t)T^{st}\dd t.
\]

Indeed the factor $\log T$ in the transform cancels the normalization, and the absolutely convergent series on $\Re(1+s)=2$ and the decay of the transform justify termwise inversion. Shift to $\Re s=-1/2$, crossing only $s=0$ with residue $D_F\widehat V_T(0)=D_F$. Repeated integration by parts against $\exp(s\log T\,t)$ bounds the transform on the new line by $O_{J,V}(T^{-d_*/2}(1+|\Im s|)^{-J})$; there $|s|\asymp1+|\Im s|$, and $\log T\ge\log 2$. On horizontal segments in the fixed strip it has analogous arbitrarily high decay in $|\Im s|$ (for each $T$), which, with the vertical polynomial bounds, justifies the shift. Take $J>12$ and $\varepsilon<(d_*-3)/2$ in \eqref{eq:friable-13}. The integral on the new line is $o(1)$ uniformly for $h_F\ne0$, and

\begin{equation}\label{eq:friable-14}
\mathsf M_F(V)=D_F+o(1).
\end{equation}

To compute the same statistic by the trace formula, expand \eqref{eq:friable-3}. A contributing triple $(b,j,k)$ satisfies $j^2k\le b^3j^2k\le T^c$. In the diagonal of \eqref{eq:friable-1} at $\mathbf{m}=\mathbf{n}=(j,k)$, $\mathfrak I=(jk)^2\le T^{2c}$; the two bare exponents are $-4+c=-3/4$ and $-2+c/3=-11/12$. The packet mean of $|A_F(j,k)|^2$ is $1+o(1)$ uniformly in this range. This statistic is its own majorant, and is polynomially bounded: for $p^e\Vert j$, $p^f\Vert k$ the Schur polynomial has weight $2e+f$, at most $3^{2e+f}$ tableau monomials counted with multiplicity, each at most $p^{(5/14)(2e+f)}$ in absolute value. The same bound applies with zero exponents at primes dividing just one index. Multiplying gives a fixed power of $j^2k$, hence of $T$. Lemma~\ref{lem:support-28} gives $\mathbb E_h|A_F(j,k)|^2=1+o(1)$ uniformly in the contributing range.

By \eqref{eq:friable-3}, nonnegativity of $V$ and the uniform diagonal estimate, the harmonic mean of $\mathsf M_F(V)$ is $(1+o(1))$ times

\[
\sum_{b,j\ge1}\frac1{b^3j^2}\frac1{\log T}\sum_{k\ge1}\frac{V(u_k+u_{b^3j^2})}{k}.
\]

The inner sum in this display, including its $1/\log T$, is bounded uniformly in $b,j$ since $k\le T^c$ for each nonzero term. For fixed $b,j$, $u_{b^3j^2}\to0$; uniform continuity and the bounded mass of $\mathsf M_{\mathrm{har},T}$ on $[0,c]$ show that the inner sum differs by $o(1)$ from $\mathsf M_{\mathrm{har},T}(V)$, which tends to $1$ by the unrestricted harmonic sum estimate in Subsection~\ref{sec:friable-deterministic}. The outer weights are summable, so the limit is $\sum_{b,j\ge1}b^{-3}j^{-2}=\zeta(3)\zeta(2)$. Taking the harmonic expectation in \eqref{eq:friable-14} proves \eqref{eq:friable-12} because its error is uniform on the support of $h$.
\end{proof}

\subsection{Natural smooth spectral mass}

The harmonic mean of the residue converts the harmonic spectral mass to the natural one.

\begin{corollary}\label{cor:friable-spectral-mass}
For every fixed $h$ as above, the sum over the full spherical cuspidal basis satisfies

\[
T^{-5}\sum_F h(\mu_F/T)\longrightarrow\zeta(2)\zeta(3)\,C_h.
\]

\end{corollary}

\begin{proof}
The definition of $\mathbb E_h$ gives the exact identity $\sum_F h_F=M_h\mathbb E_h D_F$, with natural weights on the left and harmonic weights on the right. Divide by $T^5$ and apply \eqref{eq:friable-2} and \eqref{eq:friable-12}.
\end{proof}

All conclusions in this section apply to fixed regular compact enlargements used for sharp bracketing. Only the \emph{differences} of distinct archimedean parameters are required to be separated; an individual archimedean coordinate can vanish on the support. These results use neither a height-separation condition nor a zero-location hypothesis. The approximation in \eqref{eq:friable-11} concerns the friable measure, and the two mass formulas concern first moments. They do not by themselves give the iterated $L^1$ approximation of $D_F$ by $\Pi_y(F)$ in \eqref{eq:UI}.

\section{The variation of the spherical residue}\label{app:residue}
We show that finite Euler products approximate the spherical adjoint residue in harmonic $L^1$. The first moment identifies the mean of the residue, but not its variation across the family. To identify that variation, we retain the contribution of the large primes as a random measure and use a second-moment bound to show that this measure has a deterministic limit through the scale $T^3$.

Throughout the section, $F$ runs over the level-one spherical $\mathrm{GL}(3)$ cusp forms, with $A_F(1,1)=1$, $A_F(1,n)=\lambda_F(n)$, and $A_F(n,1)=\overline{\lambda_F(n)}$. Fix a nonzero, nonnegative, Weyl-invariant smooth function $h$ compactly supported in the regular imaginary trace-zero plane. Set $h_F\coloneqq h(\mu_F/T)$ on tempered parameters and $h_F\coloneqq0$ otherwise. Write $L_F(s)\coloneqq L(s,F\times\widetilde F)$ for the finite Rankin--Selberg self-convolution. The residue and the harmonic expectation are
\[
 D_F\coloneqq L(1,F,\mathrm{Ad})=\Res_{s=1}L_F(s)>0,
 \qquad
 \mathbb E_h U\coloneqq\frac{\sum_F h_F U_F/D_F}{\sum_F h_F/D_F}.
\]
Put $u_n\coloneqq\log n/\log T$, $a\coloneqq7/4$, $b\coloneqq13/4$, and $I\coloneqq[a,b]$. At a prime $p$ let $\alpha_{F,p}=(\alpha_1,\alpha_2,\alpha_3)$ denote the unordered Satake tuple. Define
\[
 r_{F,p}\coloneqq\max_i|\alpha_i|,
 \qquad R_{F,p}(x)\coloneqq\prod_{i,j}(1-\alpha_i\bar\alpha_jx)^{-1},
 \qquad \Pi_y(F)\coloneqq\prod_{p\le y}(1-p^{-1})R_{F,p}(p^{-1}).
\]
All spectral probabilities refer to the harmonic expectation. For errors depending on $T$ and $y$, convergence to zero in the iterated probability limit means that for each $\varepsilon>0$ the probability of modulus exceeding $\varepsilon$ tends to zero as $y\to\infty$ after taking $\limsup_{T\to\infty}$. Tightness in this iterated limit means that the tail probability tends to zero as the cutoff for the mass or modulus tends to infinity after taking $\limsup_{y\to\infty}\limsup_{T\to\infty}$.

\subsection{The cuspidal trace and the finite-prime law}
We use the cuspidal trace both to identify the joint law at fixed primes and to control the tail of the local Euler product.

\begin{lemma}\label{lem:residue-1}
For $jk\le T^b$ one has $\mathbb E_h|A_F(j,k)|^2=1+o(1)$ uniformly. At every fixed finite set of primes the Satake classes converge jointly to independent Haar $\mathrm{SU}(3)$ conjugacy classes, tested against continuous functions on the compact local ranges that are symmetric at each prime. For fixed $z\ge0$ and $s_{\mathrm{re}}=1+z/\log T$ one also has
\begin{equation}\label{eq:residue-1}
\begin{aligned}
 \mathbb E_h\left|\sum_{y<p\le T^a}p^{-s_{\mathrm{re}}}A_F(p,p)\right|^2
 &\ll \sum_{p>y}p^{-2}+o(1),\\
 \mathbb E_h\sum_{y<p\le T^b}\frac{r_{F,p}^4}{p^2}
 &\ll \sum_{p>y}p^{-9/7}.
\end{aligned}
\end{equation}
The $o(1)$ in \eqref{eq:residue-1} is uniform in $y$.
\end{lemma}

\begin{proof}
The central character is trivial, so $\prod_i\alpha_i=1$. Unitarity gives $\{\bar\alpha_i\}=\{\alpha_i^{-1}\}$ and $\mu_F\sim-\bar\mu_F$, where $\sim$ denotes equality up to permutation. The local exponent bound of Blomer--Brumley \cite[Theorem~1]{BlBr} for unitary-central-character cuspidal $\mathrm{GL}(3)$ representations gives bounded real parts at infinity and $r_{F,p}\le p^{5/14}$ at each unramified finite place. A parameter ball of radius $R_{\mathrm{sp}}$ has Laplace eigenvalues $O((1+R_{\mathrm{sp}})^2)$, so Miller's Weyl law \cite{Mil} gives polynomial counting in $1+\|\mu_F\|$. Brumley's residue bound \cite[Theorem~3]{Br}, applied to one unitary cuspidal summand and its simple self-convolution pole, bounds $D_F$ below by a negative power of the analytic conductor. The conductor at level one is polynomially bounded in $1+\|\mu_F\|$, and hence so is $D_F^{-1}$.

Use the nonnegative squared Gaussian packets $H_{\omega,T}$ of Lemma~\ref{lem:support-25}, with width $T^{1-\eta}$, the fixed root zeros specified there, and centers in a fixed compact regular enlargement of the support of $h$. Denote by $\mathcal C_{\omega,T}$ the cuspidal sum with weights $H_{\omega,T}(\mu_F)/D_F$, divided by the identity coefficient $\Delta_{\omega,T}\asymp T^{5-2\eta}$. For positive integral indices $\mathbf{m}=(m_1,m_2)$ and $\mathbf{n}=(n_1,n_2)$ put $\mathfrak I\coloneqq m_1m_2n_1n_2$. Lemma~\ref{lem:support-25} gives
\begin{equation}\label{eq:residue-2}
 \mathcal C_{\omega,T}\bigl(A_F(\mathbf{n})\overline{A_F(\mathbf{m})}\bigr)
 =\mathbf1_{\mathbf{m}=\mathbf{n}}+O_\varepsilon\!\left(
 T^{2\eta}(T\mathfrak I)^\varepsilon
 \bigl(T^{-4}\mathfrak I^{1/2}+T^{-2}\mathfrak I^{1/6}\bigr)\right).
\end{equation}
At $\mathfrak I=1$ the packet mass is $1+o(1)$ uniformly in the center. The preceding growth and counting bounds therefore allow us to apply Lemma~\ref{lem:support-28}, which gives positive asymptotic harmonic mass of order $T^5$. At scale one it identifies the $h$-mean with a probability average of the packet means up to $o(1)$ whenever the statistic has a polynomially bounded majorant with bounded packet mean.

Choose $\eta<1/16$ and then $\varepsilon<1/100$, decreasing $\varepsilon$ further if required by Lemma~\ref{lem:support-25}. The exponents of the two terms inside the parentheses of \eqref{eq:residue-2} are $-1/2$ and $-5/6$ at $\mathfrak I=T^7$, and $-3/4$ and $-11/12$ at $\mathfrak I=T^{13/2}$. Both ranges thus allow a uniform power saving after the prefactor is included. In each application we sum the power-saving estimates within the cuspidal packets before applying Lemma~\ref{lem:support-28}; signed entries are estimated directly on the cuspidal spectrum.

In the unramified Schur normalization,
\[
 A_F(p^j,p^k)=s_{(j+k,j,0)}(\alpha),
\]
with highest-weight indices $(k,j)$. To see the normalization from \eqref{eq:hecke}, apply Pieri's rule to the product of the dual symmetric power of degree $j$ and the standard symmetric power of degree $k$. It is the sum of the characters of indices $(k-\ell,j-\ell)$ for $0\le\ell\le\min(j,k)$. When $j,k\ge1$, subtracting the product of degrees $(j-1,k-1)$ leaves precisely the leading character. When one degree is zero, the product already consists of that character alone. In particular, $A_F(p,p)=|\lambda_F(p)|^2-1$. In degree $2j+k$, the Schur tableau formula bounds the character by its dimension $(j+1)(k+1)(j+k+2)/2$ times $r_{F,p}^{2j+k}$. The dimension is at most a fixed exponential in $j+k$, which can be absorbed into a power of $p^{j+k}$. Multiplicativity therefore gives pointwise polynomial bounds in the indices. Taking $\mathbf{m}=\mathbf{n}=(j,k)$ in \eqref{eq:residue-2} gives the first assertion by Lemma~\ref{lem:support-28}, with $|A_F(j,k)|^2$ as the majorant, since $\mathfrak I=(jk)^2\le T^{13/2}$.

A product of irreducible characters at fixed primes is a single fixed coefficient $A_F(j,k)$. Test it against $(1,1)$ in \eqref{eq:residue-2} and apply Lemma~\ref{lem:support-28} with a constant majorant. The resulting mean tends to one for the all-trivial product and to zero otherwise, in agreement with product Haar measure. The elementary symmetric functions $\lambda_F(p)$, $\overline{\lambda_F(p)}$, and $1$ determine the cubic with roots $\alpha_i$. Thus the algebra generated by the first two functions at each prime is conjugation-stable and separates the tuples on the product of the compact local ranges. The Schur basis expresses each element as a finite combination of products of irreducible characters. Stone--Weierstrass gives the claimed joint convergence, as in the fixed-prime conclusion of Appendix~\ref{app:small-entries}. By the same Pieri identity the algebra is also spanned by $\overline{\lambda_F(r)}\lambda_F(s)$ with $r,s$ supported on the fixed primes.

For the square in \eqref{eq:residue-1}, expand it inside each packet using $\mathbf{m}=(p,p)$ and $\mathbf{n}=(q,q)$. The resulting entries have $\mathfrak I=p^2q^2\le T^7$. Their diagonal contribution is at most $\sum_{p>y}p^{-2}$, and the total error is $o(1)$ uniformly in $y$ because the absolute weights sum to $O((1+\log T)^2)$. The square is nonnegative, polynomially bounded, and has bounded packet mean, so Lemma~\ref{lem:support-28} transfers the bound to $\mathbb E_h$.

The moduli of the three Satake coordinates are invariant under inversion. If $r_{F,p}>1$, the other moduli are $1$ and $r_{F,p}^{-1}$. Isolating the coordinate of largest modulus in the sum $\lambda_F(p)$ gives $r_{F,p}\le|\lambda_F(p)|+2$, which also holds when $r_{F,p}=1$. The first assertion of the lemma implies $\mathbb E_h r_{F,p}^2\ll1$ uniformly up to $T^b$. The pointwise bound $r_{F,p}^4/p^2\le p^{-9/7}r_{F,p}^2$ then gives the second estimate in \eqref{eq:residue-1}.
\end{proof}

\subsection{The Haar Euler product and the mean residue}
The nonnegative coefficients of the self-convolution allow us to compute the Haar product mean locally and the spectral residue mean by Mellin inversion.

\begin{lemma}\label{lem:residue-2}
Write $L_F(s)=\sum_n a_F(n)n^{-s}$. Then
\begin{equation}\label{eq:residue-3}
 a_F(n)=\sum_{r_{\mathrm{RS}}^3j^2k=n}|A_F(j,k)|^2\ge0.
\end{equation}
Let $\Pi_y$ denote the Euler product $\Pi_y(F)$ evaluated on independent Haar classes. Then $\Pi_y\to\Pi>0$ almost surely and in $L^2$, and
\[
 \mathbb E\Pi=\zeta(2)\zeta(3),
 \qquad \sup_y\limsup_{T\to\infty}\mathbb E_h\Pi_y(F)^2<\infty.
\]
\end{lemma}

\begin{proof}
The Schur Cauchy identity gives the coefficient of $x^\ell$ in $R_{F,p}(x)$ as
\[
 \sum_{|\lambda_{\mathrm{Schur}}|=\ell,\,\ell(\lambda_{\mathrm{Schur}})\le3}
       |s_{\lambda_{\mathrm{Schur}}}(\alpha)|^2.
\]
Write $\lambda_{\mathrm{Schur}}=(r_{\mathrm{RS}}+j+k,r_{\mathrm{RS}}+j,r_{\mathrm{RS}})$ with $r_{\mathrm{RS}},j,k\ge0$. The determinant factor is one, so the normalization in Lemma~\ref{lem:residue-1} identifies this summand with $|A_F(p^j,p^k)|^2$. Multiplicativity gives \eqref{eq:residue-3}. On each fixed local range the series at $1/p$ converges uniformly and absolutely: the number of summands and their squared dimensions are polynomial in the degree, and $r_{F,p}^2/p\le2^{-2/7}$. In particular the local factors are positive, continuous, and bounded for fixed $p$.

Write $R_p$ for $R_{F,p}$ evaluated on the Haar class at $p$. Character orthogonality gives
\[
 \mathbb E\bigl[(1-1/p)R_p(1/p)\bigr]
 =(1-1/p)\sum_{r_{\mathrm{RS}},j,k\ge0}p^{-3r_{\mathrm{RS}}-2j-k}
 =(1-p^{-2})^{-1}(1-p^{-3})^{-1}.
\]
On the compact group, the same dimension bound with $r_{F,p}=1$ gives the uniform expansion $1+(|\lambda(p)|^2-1)/p+O(p^{-2})$ for this factor. The linear term has mean zero, so the second moment is $1+O(p^{-2})$. Independence bounds the second moments of partial products and shows that the first two moments of a tail product tend to one uniformly in its upper endpoint. For $z>y$, the identity
\[
 \mathbb E|\Pi_z-\Pi_y|^2
 =\mathbb E\Pi_y^2\,\mathbb E|\Pi_z/\Pi_y-1|^2
\]
therefore makes the products Cauchy in $L^2$. The logarithms have independent centered first-order terms with summable variances and uniformly summable remainders. The convergence theorem for independent centered variables with summable variances gives almost sure convergence of the logarithmic sum. Hence the $L^2$ limit is positive almost surely, and its mean is the product of the local means. For fixed $y$, Lemma~\ref{lem:residue-1} gives convergence of the first two spectral moments to the Haar moments, proving the stated bound in the iterated limit.
\end{proof}

\begin{lemma}\label{lem:residue-3}
For the measure $\mathsf M_F\coloneqq(\log T)^{-1}\sum_n a_F(n)n^{-1}\delta_{u_n}$ and every $V\in C_c^\infty((3,\infty))$,
\[
 \mathsf M_F(V)=D_F\int V+o(1)
\]
uniformly on $h_F>0$. In particular, $\lim_{T\to\infty}\mathbb E_hD_F=\zeta(2)\zeta(3)$.
\end{lemma}

\begin{proof}
Write $L_F(s)=L(s,F\times\widetilde F)$ for the finite Rankin--Selberg
self-convolution and $\Lambda_F^{\mathrm{RS}}(s)$ for its completion. For this
unitary cuspidal pair, the global Rankin--Selberg theorem
\cite[p.~368 and Section~(0.2)]{JPS} gives a meromorphic continuation and a
functional equation for $\Lambda_F^{\mathrm{RS}}(s)$. The completed function
$\Lambda_F^{\mathrm{RS}}(s)$ has simple poles at $0$ and $1$, and
$s(s-1)\Lambda_F^{\mathrm{RS}}(s)$ is entire of order one
\cite[Theorem~4.1(1)]{Boisseau}. The conductor is one and the pair is
self-dual, so the functional equation \cite[Theorem~4.1(2)]{Boisseau} is
\[
 \Lambda_F^{\mathrm{RS}}(s)=\varepsilon_F^{\mathrm{RS}}\Lambda_F^{\mathrm{RS}}(1-s),
 \qquad (\varepsilon_F^{\mathrm{RS}})^2=1.
\]
The spherical factors are $\prod_{i,j}\Gamma_{\mathbb R}(s-\mu_i+\mu_j)$,
where $\Gamma_{\mathbb R}(w)=\pi^{-w/2}\Gamma(w/2)$. The Dirichlet series,
Euler product and its logarithm converge absolutely for $\Re s>1$
\cite[proof of Theorem~5.3, especially equation~(5)]{JacSha}. At $p^\ell$
the logarithmic coefficient is $|\sum_i\alpha_i^\ell|^2/\ell$. The three
diagonal gamma factors already have poles at $0$, so the finite function
has only the pole at $1$, of residue $D_F$.

The Mellin shift requires a conductor bound on the critical line. We start from Li's real-axis estimate \cite[Section~1.5 and Theorem~2]{LiEdge}, which gives $(s_{\mathrm{re}}-1)^mL(s_{\mathrm{re}})\ll_\varepsilon\mathcal C^\varepsilon$ for real $1<s_{\mathrm{re}}\le3$. The hypotheses are fixed degree, absolute convergence of the Euler product on $\Re s>1$, finite-order continuation with at most a pole of order $m$ at $1$, and the standard conductor and gamma-factor functional equation. Here the degree is nine, $m=1$, and the gamma arguments $s/2+\beta$ have $\Re\beta=0$ on $h_F>0$. The pole-removed finite function has finite order by division of the pole-removed completion by the gamma factors, whose reciprocals are entire of order one. The six off-diagonal shifts are $O(T)$ and the three diagonal shifts vanish, giving analytic conductor $O_h(T^6)$ at height zero.

Fix $0<\delta<1/4$. By \eqref{eq:residue-3}, the bound at the real point $1+\delta$ gives $L_F(1+\delta+it)\ll_{\delta,\varepsilon'}T^{\varepsilon'}$ for every $\varepsilon'>0$. On $-\delta+it$ the functional equation and Stirling's formula bound the gamma ratio by
\[
 C_\delta\prod_{i,j}(1+|t+\Im(\mu_i-\mu_j)|)^{1/2+\delta}
 \ll T^{3+6\delta}(1+|t|)^{9(1/2+\delta)}.
\]
In the ratio the shifted gamma arguments pair with opposite imaginary parts. Near zero imaginary part the numerator is regular and the reciprocal denominator is bounded. Apply Phragm\'en--Lindel\"of to $(s-1)L_F(s)/(s+2)^{10}$ between the two lines, using finite order and the polynomial boundary bounds. The critical line is the midpoint, so choosing $3\delta+\varepsilon'<\varepsilon$ gives
\[
 L_F(1/2+it)\ll_{h,\varepsilon}T^{3/2+\varepsilon}(1+|t|)^C.
\]
The same interpolation gives polynomial vertical growth in the strip away from the pole, and absolute convergence gives the corresponding bounds farther to the right.

Mellin inversion for $V(\log x/\log T)$ and the substitution $x=T^u$ cancel the factor $\log T$ in the normalization of $\mathsf M_F$, giving
\[
 \mathsf M_F(V)=\frac{1}{2\pi i}\int_{\Re s=1}L_F(1+s)
             \left(\int V(u)T^{su}\dd u\right)\dd s.
\]
Shift to $\Re s=-1/2$, crossing only $s=0$. For nonzero $V$, put $c_0\coloneqq\inf\supp V>3$. Integrating by parts $J$ times in $u$ against the imaginary exponential bounds the inner integral on the new line by $O_{V,J}(T^{-c_0/2}(1+|\Im s|)^{-J})$. In fact the derivatives of $T^{-u/2}$ contribute a factor at most $(\log T)^J$, which is canceled by the frequency factor from integration by parts. The analogous estimates in the strip justify the shift. With $J>C+2$ and $\varepsilon<(c_0-3)/2$ the new integral is $o(1)$ uniformly. The crossed pole contributes $D_F\int V$.

To compute the mean, choose $V\ge0$ with integral one and support strictly inside $(3,b)$. The indices in \eqref{eq:residue-3} that contribute satisfy $jk\le j^2k\le T^b$. Lemma~\ref{lem:residue-1} gives
\[
 \mathbb E_h \mathsf M_F(V)=(1+o(1))\sum_{r_{\mathrm{RS}},j\ge1}\frac1{r_{\mathrm{RS}}^3j^2}
       \frac1{\log T}\sum_{k\ge1}\frac{V(u_{r_{\mathrm{RS}}^3j^2k})}{k}.
\]
The normalized inner sum is bounded uniformly by $\|V\|_\infty(\log T)^{-1}\sum_{k\le T^b}1/k$. The formula $\sum_{n\le x}1/n=\log x+O(1)$ gives weak convergence of the scaled harmonic measure on compact intervals to Lebesgue measure. For each fixed $r_{\mathrm{RS}},j$ the translation $u_{r_{\mathrm{RS}}^3j^2}$ tends to zero, so the inner sum tends to $\int V=1$. Dominated convergence in the summable outer weights and the uniform Mellin identity now give the mean $\zeta(2)\zeta(3)$, independently of any approximation to $D_F$.
\end{proof}

\subsection{The measure on friable integers}
We first approximate the self-convolution measure on integers with no prime factor above $T^a$. On this range the random part of the measure is captured by the finite Euler product.

\begin{lemma}\label{lem:residue-4}
Let $\mathsf M_F^\flat$ be $\mathsf M_F$ restricted to integers with all prime factors at most $T^a$, including $1$, and let $\mathsf M_0^\flat$ be the corresponding measure with all coefficients equal to $1$. Define
\[
 f_0(t)\coloneqq1-\int_a^{\max(a,t)}\frac{\dd v}{v},\qquad 0\le t\le b.
\]
For every sup-norm compact family $\mathcal V$ of continuous tests on $[0,\infty)$ with a common compact support in $[0,b)$, the discrepancy
\begin{equation}\label{eq:residue-4}
 \sup_{V\in\mathcal V}\left|\mathsf M_F^\flat(V)-\Pi_y(F)\int_0^b V(t)f_0(t)\dd t\right|
\end{equation}
tends to zero in the iterated probability limit.
\end{lemma}

\begin{proof}
Both measures have finite mass by their finite Euler products at $1$. For $V_z(t)\coloneqq e^{-zt}$ with fixed $z\ge0$, set $s_{\mathrm{re}}\coloneqq1+z/\log T$. The ratio of the two Laplace integrals is
\[
 \frac{\mathsf M_F^\flat(V_z)}{\mathsf M_0^\flat(V_z)}
 =\prod_{p\le T^a}(1-p^{-s_{\mathrm{re}}})R_{F,p}(p^{-s_{\mathrm{re}}}).
\]
Each factor is positive, with logarithm given by the absolutely convergent series $\sum_{\ell\ge1}(|\sum_i\alpha_i^\ell|^2-1)p^{-\ell s_{\mathrm{re}}}/\ell$. Its linear term is $A_F(p,p)p^{-s_{\mathrm{re}}}$. The remaining terms have total modulus $O(r_{F,p}^4/p^2)$, since $|\sum_i\alpha_i^\ell|\le3r_{F,p}^\ell$, $r_{F,p}\ge1$, and $r_{F,p}^2/p\le2^{-2/7}$. By \eqref{eq:residue-1}, Chebyshev's inequality controls the sum of the linear terms above $y$, and Markov's inequality controls the remainder. The sum of the logarithms above $y$ thus tends to zero in the iterated probability limit. For fixed $y$, the logarithm of the product at $p\le y$ differs from $\log\Pi_y(F)$ by $o(1)$ as $T\to\infty$, uniformly on the compact local ranges. This follows from uniform convergence of the local series and the lower bound $1-1/p$ for each factor. The ratio is therefore $\Pi_y(F)\exp(E_{T,y,z})$ with $E_{T,y,z}$ tending to zero in the iterated probability limit.

Mertens' product bound gives $\mathsf M_0^\flat(1)=(\log T)^{-1}\prod_{p\le T^a}(1-1/p)^{-1}\ll1$. Lemma~\ref{lem:residue-2} gives tightness of $\Pi_y(F)$ in the iterated limit. The difference between $\mathsf M_F^\flat(V_z)$ and $\Pi_y(F)\mathsf M_0^\flat(V_z)$ then tends to zero in the iterated probability limit. Indeed, the product of a variable tending to zero in this limit with a variable tight in the same limit also tends to zero, as is seen by restricting the tight variable to a fixed bounded range before taking the limits.

The comparison at $z=0$ gives tightness of both $\mathsf M_F^\flat(1)$ and $\Pi_y(F)\mathsf M_0^\flat(1)$ in the iterated limit. A continuous test $V$ of compact support on the half-line is a continuous function of $e^{-t}$ that extends by zero at $e^{-t}=0$. Weierstrass approximation on $[0,1]$ thus gives a uniform approximation to $V$ on the whole half-line by a polynomial in $e^{-t}$. On an event of arbitrarily high probability in the iterated limit, the two total masses are bounded by a fixed cutoff. On that event the integral errors are bounded by the uniform approximation error times the mass bound. The comparisons for finitely many integer $z\ge0$ now give the result for $V$, and a finite uniform net and the same mass bound give it uniformly on $\mathcal V$.

It remains to compute the deterministic limit of $\mathsf M_0^\flat(V)$. Since $b<2a$, an integer contributing to $V(u_n)$ has at most one prime factor above $T^a$, and that prime can occur only to the first power. Consequently
\[
 \mathsf M_0^\flat(V)=\frac1{\log T}\sum_n\frac{V(u_n)}n
 -\sum_{a<u_p\le b}\frac1p\frac1{\log T}\sum_n\frac{V(u_n+u_p)}n.
\]
The harmonic sum formula gives the limit $\int_0^b V(t)\dd t$ for the first term and approximates the inner normalized sum by $\int_{u_p}^b V(t)\dd t$ with error tending uniformly to zero in $p$. For the latter assertion, the translates form a compact family in the uniform norm and the scaled harmonic measures have bounded mass on $[0,b]$, so a finite net upgrades pointwise convergence to uniform convergence. Mertens' reciprocal-prime theorem gives weak convergence of $\sum_{a<u_p\le b}p^{-1}\delta_{u_p}$ to $\mathbf1_I(v)\dd v/v$: on intervals the differences of the two $\log\log$ terms give the asserted masses. Interchanging the two limiting integrals gives $\int_0^b V(t)f_0(t)\dd t$. The deterministic convergence is uniform on $\mathcal V$ by a finite net, boundedness of the measure masses, and boundedness of $f_0$. Multiplication by the tight factor $\Pi_y(F)$ proves \eqref{eq:residue-4}.
\end{proof}

\subsection{The prime measure and joint limits}
We now include integers divisible by a prime above $T^a$. Their contribution is governed by a measure on logarithmic prime scales, and the cuspidal trace determines its first moment against any fixed finite-prime test.

\begin{lemma}\label{lem:residue-5}
Set $\mathcal B_T\coloneqq\sum_{u_p\in I}|\lambda_F(p)|^2p^{-1}\delta_{u_p}$ and $m(\dd t)\coloneqq\mathbf1_I(t)\dd t/t$. The mass of $\mathcal B_T$ is bounded deterministically on $h_F>0$. From any sequence $T\to\infty$ one can extract a subsequence along which $(D_F,\mathcal B_T,(\alpha_{F,p})_p)$ converges jointly in distribution to $(D_\infty,\mathcal B,(\alpha_p)_p)$, with product Haar local class marginal. For every bounded continuous finite-prime test $\vartheta$,
\begin{equation}\label{eq:residue-5}
 \mathbb E[\vartheta\mathcal B]=(\mathbb E\vartheta)m
\end{equation}
as finite measures. In particular, almost surely $\mathcal B$ has no atom at any given prescribed point of $I$.
\end{lemma}

\begin{proof}
To bound the prime measure, write $w=s-1/2$ and let $H_F^{\mathrm{RS}}(w)$ be the order-one entire function $s(s-1)\Lambda_F^{\mathrm{RS}}(s)$ from Lemma~\ref{lem:residue-3}, expressed in this centered variable. For each zero $\rho$ in the original variable put $w_\rho=\rho-1/2$. The functional equation pairs the noncentral zeros at $\pm w_\rho$, with matching multiplicities. The exponentials in each pair of canonical factors cancel, and $\sum_{w_\rho\ne0}|w_\rho|^{-2}<\infty$. Thus the centered Hadamard product takes the form
\[
 H_F^{\mathrm{RS}}(w)=c_F^{\mathrm{RS}} w^k \exp(\beta_F^{\mathrm{RS}}w)
   \prod_{\{w_\rho,-w_\rho\}}\left(1-\frac{w^2}{w_\rho^2}\right),
\]
where $c_F^{\mathrm{RS}}\ne0$, $k$ is the order of the central zero (zero if there is none), and the product runs over the noncentral pairs with multiplicity. Reflection preserves the paired factors, so the ratio $H_F^{\mathrm{RS}}(-w)/H_F^{\mathrm{RS}}(w)$ equals $(-1)^k\exp(-2\beta_F^{\mathrm{RS}}w)$. The functional equation makes this ratio the constant $\varepsilon_F^{\mathrm{RS}}$, which forces $\beta_F^{\mathrm{RS}}=0$.

At real $s_{\mathrm{re}}>1$ the central zero contributes $k/(s_{\mathrm{re}}-1/2)$ to the logarithmic derivative. The paired derivative series converges, and each term $1/(s_{\mathrm{re}}-\rho)$ has nonnegative real part because the Euler product excludes zeros with $\Re\rho>1$. Taking real parts of the logarithmic derivative and subtracting the pole and gamma contributions therefore gives
\[
 -\frac{L_F'(s_{\mathrm{re}})}{L_F(s_{\mathrm{re}})}
 \le \frac{1}{s_{\mathrm{re}}}+\frac1{s_{\mathrm{re}}-1}
 +\sum_{i,j}\Re\frac{\Gamma_{\mathbb R}'}{\Gamma_{\mathbb R}}
       (s_{\mathrm{re}}-\mu_i+\mu_j).
\]
At $s_{\mathrm{re}}=1+1/\log T$ the three diagonal gamma terms are $O(1)$ and, by Stirling's formula, each off-diagonal term is at most $\tfrac12\log T+O_h(1)$. The upper bound is thus $4\log T+O_h(1)$. At $p^\ell$ the coefficient of the negative logarithmic derivative is $(\log p)|\sum_i\alpha_i^\ell|^2$, so we may keep only the prime terms with $u_p\in I$. Since $\log p=u_p\log T$ and $p^{-s_{\mathrm{re}}}=p^{-1}e^{-u_p}$, those terms contribute at least $ae^{-b}(\log T)\mathcal B_T(I)$. This proves the deterministic mass bound.

The residue mean in Lemma~\ref{lem:residue-3} gives tightness of $D_F$ by Markov's inequality. The positive measures of uniformly bounded mass on $I$ form a weakly compact space, and the countable product of the compact local ranges is metrizable and compact. Prokhorov's theorem gives the joint subsequence, and Lemma~\ref{lem:residue-1} identifies its local class marginal.

To prove \eqref{eq:residue-5}, first let $\vartheta_F=\overline{\lambda_F(r)}\lambda_F(s)$ for fixed $r,s$, and test the prime measure against $g\in C(I)$. For large $T$ all primes in $I$ are coprime to $rs$. Multiplication by $|\lambda_F(p)|^2$ then gives the signed entry with $\mathbf{m}=(1,rp)$ and $\mathbf{n}=(1,sp)$, for which $\mathfrak I=rsp^2\ll_{r,s}T^{13/2}$ and the diagonal is $\mathbf1_{r=s}$. Sum \eqref{eq:residue-2} within each packet with weights $g(u_p)/p$, which have bounded absolute sum by Mertens' theorem. The statistic has the majorant $C_{r,s}\|g\|_\infty\mathcal B_T(I)$, polynomially bounded on the whole cuspidal family. Its packet mean is bounded by summing the diagonal estimate from \eqref{eq:residue-2} at $\mathbf{m}=\mathbf{n}=(1,p)$ over the same reciprocal-prime weights. Lemma~\ref{lem:support-28} and the reciprocal-prime limit give
\[
 \lim_{T\to\infty}\mathbb E_h[\vartheta_F\mathcal B_T(g)]
 =\mathbf1_{r=s}m(g).
\]
Independence and symmetric-power character orthogonality give Haar mean $\mathbb E\vartheta=\mathbf1_{r=s}$. The polynomial span in Lemma~\ref{lem:residue-1} uniformly approximates any continuous finite-prime test, and the deterministic mass bound controls the resulting error. We can now pass to the joint distributional limit because these tests of the joint variables are bounded and continuous on the bounded-mass space. This proves \eqref{eq:residue-5}. With $\vartheta=1$, the expected mass at each prescribed point is zero, so positivity gives the absence of an atom there almost surely. The identity specifies the conditional first moment against local tests, rather than independence of $\mathcal B$ and the local classes.
\end{proof}

\begin{lemma}\label{lem:residue-6}
Along any subsequence of Lemma~\ref{lem:residue-5}, the integrals of $\mathsf M_F$ against any finite list of continuous functions compactly supported in $[0,b)$ converge in distribution jointly with the variables of that lemma to the corresponding integrals against the measure with density $\Pi\Upsilon(t)$, where
\begin{equation}\label{eq:residue-6}
 \Upsilon(t)\coloneqq1+(\mathcal B-m)([0,t]),
 \qquad D_\infty=\Pi\Upsilon(3)\quad\text{almost surely}.
\end{equation}
In particular, $\mathsf M_F([0,c])$ is tight on the full sequence for every $c<b$.
\end{lemma}

\begin{proof}
Extend $\mathcal B$ and $m$ by zero off $I$. A contributing integer that is not friable has exactly one prime above $T^a$ because $b<2a$. That prime is coprime to the complementary factor and has coefficient $a_F(p)=|\lambda_F(p)|^2$. Multiplicativity therefore gives, for each test $V$ as in the lemma,
\[
 \mathsf M_F(V)=\mathsf M_F^\flat(V)
       +\int_{(a,b]}\mathsf M_F^\flat\bigl(V(\cdot+v)\bigr)\dd\mathcal B_T(v).
\]
The translated tests form a compact family supported in $[0,b-a]$, where $f_0=1$. The possible atom at $a$ has mass at most $9T^{-1/2}$, since $|\lambda_F(p)|^2/p\le9p^{-2/7}$ and $p=T^a$ there. Lemma~\ref{lem:residue-4} and the deterministic mass bound allow us to replace the translated friable integrals uniformly, and tightness of $\Pi_y(F)$ allows us to include the possible atom at $a$ after replacement. We obtain
\[
 \mathsf M_F(V)=\Pi_y(F)\left[\int Vf_0
             +\int_I\left(\int_v^b V(t)\dd t\right)\dd\mathcal B_T(v)\right]+E_{T,y},
\]
where $E_{T,y}$ tends to zero in the iterated probability limit.

For fixed $y$ the bracket and the factor are continuous functions of the joint variables. Fubini identifies their product in the limit as $\Pi_y\int V\Upsilon$, since $f_0(t)=1-m([0,t])$. Lemma~\ref{lem:residue-2} then gives the limit $\Pi\int V\Upsilon$ as $y\to\infty$. To justify combining the two limits, if an error $E$ changes an argument of a bounded Lipschitz test $\psi$, the change in expectation is at most
\[
 \operatorname{Lip}(\psi)\varepsilon
 +2\|\psi\|_\infty\mathbb P_h(|E|>\varepsilon).
\]
Apply this estimate to the joint vector, using a union bound for the finitely many errors. Take $T\to\infty$ along the subsequence, then $y\to\infty$, and then $\varepsilon\downarrow0$. Bounded Lipschitz tests determine the joint law. A fixed nonnegative continuous majorant of $\mathbf1_{[0,c]}$ supported below $b$ now gives tightness of the compact mass on each extracted subsequence. If tightness failed on the full sequence, there would be a sequence $T_j\to\infty$ on which the probabilities of exceeding $j$ were bounded away from zero. This would contradict tightness on a further subsequence.

For smooth tests supported strictly inside $(3,b)$, Lemma~\ref{lem:residue-3} identifies the joint limit of $\mathsf M_F(V)$ and $D_F$ by $\mathsf M_F(V)-D_F\int V=o(1)$. A countable determining family of smooth tests on exhausting compact subintervals gives $\Pi\Upsilon(t)=D_\infty$ for almost every $t\in(3,b)$ on one full-probability event. The cumulative function of a finite signed measure on $[0,t]$ is right continuous. Approaching $3$ from above through points of equality proves the identity for $D_\infty$ in \eqref{eq:residue-6}.
\end{proof}

\subsection{The tensor quotient and weighted variance}
The statistic with coefficients $|\lambda_F(mn)|^2$ measures the square of the limiting density after a correction at the fixed primes. The correction has mean one and preserves the first moment of the prime measure, so the upper bound for the statistic forces its limiting variance to vanish.

\begin{lemma}\label{lem:residue-7}
Fix $0\le V\in C_c^\infty((0,3))$. Along the subsequence of Lemma~\ref{lem:residue-5}, the statistic
\[
 \mathcal X_F(V)\coloneqq\frac1{(\log T)^2}
 \sum_{m,n\ge1}\frac{|\lambda_F(mn)|^2}{mn}V(u_m)V(u_n)
\]
converges in law to $\mathfrak m(\int V\Upsilon)^2$, where $\mathfrak m>0$ almost surely, $\mathbb E\mathfrak m=1$, and $\mathbb E[\mathfrak m\mathcal B]=m$.
\end{lemma}

\begin{proof}
For each prime define
\[
\begin{aligned}
 H_p(x_1,x_2)&\coloneqq\sum_{j,k\ge0}|\lambda_F(p^{j+k})|^2x_1^jx_2^k,\\
 Q_p(x_1,x_2)&\coloneqq H_p(x_1,x_2)R_{F,p}(x_1)^{-1}R_{F,p}(x_2)^{-1}.
\end{aligned}
\]
The positive measure with mass $|\lambda_F(mn)|^2/(mn(\log T)^2)$ at $(u_m,u_n)$ is the convolution of $\mathsf M_F\otimes \mathsf M_F$ with the signed coefficient measure of $\prod_p Q_p$. In the latter measure the coefficient indexed by $(e_1,e_2)$ is weighted by $1/(e_1e_2)$ and placed at $(u_{e_1},u_{e_2})$. To verify the convolution, the unweighted coefficient at $(m,n)$ is the sum over divisors $e_1\mid m$ and $e_2\mid n$. By multiplicativity this factors into the local convolutions $Q_pR_{F,p}(x_1)R_{F,p}(x_2)=H_p$. Only finitely many coefficients contribute on any compact square.

Let $\|\cdot\|_p$ be the sum of the absolute coefficients weighted at $(1/p,1/p)$. The linear coefficients of $Q_p-1$ are both zero, because the matching coefficients of $H_p$ and $R_{F,p}(x_1)R_{F,p}(x_2)$ are $|\lambda_F(p)|^2$. The complete symmetric polynomial bound is
\[
 |\lambda_F(p^m)|\le\binom{m+2}{2}r_{F,p}^m.
\]
The inverse local polynomial has degree nine and coefficient of degree $j$ bounded in modulus by $\binom9j r_{F,p}^{2j}$. On multiplying the series, the sum of the weighted moduli in total degree $m$ is thus bounded by a polynomial in $m$ times $(r_{F,p}^2/p)^m$. Since $r_{F,p}^2/p\le2^{-2/7}$, summation from degree two gives $\|Q_p-1\|_p\ll r_{F,p}^4/p^2$. Equation \eqref{eq:residue-1} now gives $\mathbb E_h\sum_{p\le T^3}\|Q_p-1\|_p\ll1$, with the expected tail above $y$ bounded by $O(\sum_{p>y}p^{-9/7})$.

Choose $c<3$ with $\supp V\subset[0,c]$. A nonconstant shift from a prime $p>T^3$ is beyond $3$ in at least one coordinate, so such primes do not affect the convolution on $[0,c]^2$. For $T^3\ge y$, the absolute error from retaining only $p\le y$ is at most
\[
 \|V\|_\infty^2 \mathsf M_F([0,c])^2
 \exp\!\left(\sum_{p\le y}\|Q_p-1\|_p\right)
 \left[\exp\!\left(\sum_{y<p\le T^3}\|Q_p-1\|_p\right)-1\right].
\]
Submultiplicativity bounds the retained coefficient measure in norm, and expansion of the tail product minus one gives the bracket. Lemma~\ref{lem:residue-6} bounds the compact mass in probability, and Markov's inequality applied to the sum in the first exponential gives tightness of that exponential in the iterated limit. The expected tail bound applies to the sum in the second exponential. It implies that the bracket tends to zero in the iterated probability limit, which suffices for the product bound without an expectation estimate on the bracket itself.

For fixed $y$ the retained coefficient measure acts, up to $o(1)$ in probability, by multiplying $\mathsf M_F(V)^2$ by the scalar $q_y(F)\coloneqq\prod_{p\le y}Q_p(1/p,1/p)$. To see this, truncate the local exponents at the fixed primes using uniform absolute convergence. Every retained shift $u_e$ tends to zero. Translating $V$ by such a shift changes its $\mathsf M_F$ integral by at most the uniform test error times $\mathsf M_F([0,c])$, since the shifts are nonnegative. The discarded part is bounded by an arbitrarily small absolute coefficient norm times the tight quantity $\|V\|_\infty^2\mathsf M_F([0,c])^2$. The same uniform absolute convergence makes $q_y(F)$ continuous on the compact local ranges. Lemma~\ref{lem:residue-6} therefore gives the fixed-$y$ distributional limit $q_y\Pi^2(\int V\Upsilon)^2$, with $q_y$ and $\Pi$ evaluated on the same Haar classes.

On those classes, cancellation of the $R_p$ factors gives $\Pi_y^2q_y=\mathfrak m_y$, where
\[
 \mathfrak m_y\coloneqq\prod_{p\le y}(1-p^{-1})^2
                 \sum_{m\ge0}(m+1)|\lambda(p^m)|^2p^{-m}.
\]
The factor $m+1$ counts the pairs of total degree $m$ in $H_p$. Each local factor is positive with mean exactly one. Indeed, the squared irreducible symmetric-power character has mean one, and $\sum_{m\ge0}(m+1)p^{-m}=(1-p^{-1})^{-2}$. On the compact group the dimension bound gives the uniform expansion $1+2(|\lambda(p)|^2-1)/p+O(p^{-2})$. The independent product argument of Lemma~\ref{lem:residue-2} now gives $\mathfrak m_y\to\mathfrak m>0$ almost surely and in $L^2$, with mean one. As $\Pi_y\to\Pi>0$ almost surely, it follows that $q_y\Pi^2\to\mathfrak m$ almost surely. The tensor-tail bound and the bounded Lipschitz argument of Lemma~\ref{lem:residue-6} give the claimed distributional limit on taking $T\to\infty$ and then $y\to\infty$.

The bounded continuous finite-prime test $\mathfrak m_y$ in \eqref{eq:residue-5} gives $\mathbb E[\mathfrak m_y\mathcal B]=m$. The mass $\mathcal B(I)$ is bounded, so $L^1$ convergence of $\mathfrak m_y$ gives $\mathbb E[\mathfrak m\mathcal B]=m$.
\end{proof}

\begin{lemma}\label{lem:residue-8}
In every joint limit of Lemma~\ref{lem:residue-5}, almost surely
\[
 \Upsilon(t)=1\quad(0<t\le3),
 \qquad \mathcal B|_{[a,3]}=m|_{[a,3]},
 \qquad D_\infty=\Pi.
\]
\end{lemma}

\begin{proof}
The spherical level-one family, the regular cutoff $h$, and any fixed nonnegative smooth $V$ supported strictly inside $(0,3)$ satisfy the hypotheses of Proposition~\ref{double}. Its second-moment bound has coefficient one:
\[
 \limsup_{T\to\infty}\mathbb E_h\mathcal X_F(V)\le\left(\int V\right)^2.
\]
By Lemma~\ref{lem:residue-7}, we can pass to the distributional limit in the bounded continuous truncations $\min(\mathcal X_F(V),U_{\mathrm{cut}})$. Letting $U_{\mathrm{cut}}\to\infty$ by monotone convergence gives $\mathbb E[\mathfrak m(\int V\Upsilon)^2]\le(\int V)^2$. The first moment is $\mathbb E[\mathfrak m\int V\Upsilon]=\int V$ by Fubini, since $\mathbb E\mathfrak m=1$ and $\mathbb E[\mathfrak m(\mathcal B-m)]=0$. Boundedness of $\mathcal B(I)$ and integrability of $\mathfrak m$ justify the exchange. Expanding the square gives a nonnegative quantity bounded above by zero, so
\[
 \mathbb E\left[\mathfrak m\left(\int V\Upsilon-\int V\right)^2\right]=0.
\]
Because $\mathfrak m>0$ almost surely, the test identity holds almost surely for each $V$.

A countable determining family of nonnegative smooth tests in $(0,3)$, for instance smooth approximations to indicators of intervals with rational interior endpoints, gives equality of the densities on one full-probability event. Right continuity of $\Upsilon$ makes the equality pointwise on $(0,3)$. At $3$, equation \eqref{eq:residue-5} gives $\mathcal B(\{3\})=m(\{3\})=0$ almost surely. Thus the value there equals the left limit, so $\Upsilon(3)=1$. Equality of the cumulative functions gives equality of the restrictions to $[a,3]$, including the endpoints. Substituting $\Upsilon(3)=1$ into \eqref{eq:residue-6} yields $D_\infty=\Pi$. The endpoint is obtained from the absence of an atom, without using the signed full prime-pair trace at $T^3$.
\end{proof}

\subsection{Prime sums and approximation of the adjoint weight}
The joint limit gives both mean-square convergence of prime-interval masses and the harmonic $L^1$ approximation needed for bounded natural averages.

\begin{lemma}\label{lem:residue-9}
For each fixed $a\le u<v\le3$,
\[
 \lim_{T\to\infty}\mathbb E_h\left|
       \sum_{T^u<p\le T^v}\frac{|\lambda_F(p)|^2}{p}-\log(v/u)\right|^2=0.
\]
The residue satisfies
\[
 \lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_h|D_F-\Pi_y(F)|=0.
\]
\end{lemma}

\begin{proof}
Evaluation on $(u,v]$ is continuous for weak convergence at each limiting measure with no atoms at $u$ and $v$, an almost sure property by \eqref{eq:residue-5}. Lemma~\ref{lem:residue-8} identifies the limit as the constant $m((u,v])=\log(v/u)$. Convergence in law to a constant gives convergence in probability along each extracted subsequence, hence on the full sequence because every sequence admits such an extraction. The discrepancy is uniformly bounded by the mass bound of Lemma~\ref{lem:residue-5} and the fixed target constant. Its expected square is bounded by $\varepsilon^2$ plus a constant times the probability of modulus exceeding $\varepsilon$. Letting $T\to\infty$ and then $\varepsilon\downarrow0$ proves the mean-square limit, including $v=3$.

Along any extracted subsequence, Lemma~\ref{lem:residue-8} gives $D_F\Rightarrow\Pi$ and Lemmas~\ref{lem:residue-2} and~\ref{lem:residue-3} identify the limiting first moments. For fixed $U_{\mathrm{cut}}>0$, testing the weak convergence against $\min(x,U_{\mathrm{cut}})$ and subtracting from the first-moment limit gives
\[
 \lim_{T\to\infty}\mathbb E_h(D_F-U_{\mathrm{cut}})_+
 =\mathbb E\Pi-\mathbb E\min(\Pi,U_{\mathrm{cut}})=\mathbb E(\Pi-U_{\mathrm{cut}})_+.
\]
The right side tends to zero as $U_{\mathrm{cut}}\to\infty$. The inequality $x\mathbf1_{x>2U_{\mathrm{cut}}}\le2(x-U_{\mathrm{cut}})_+$ for $x\ge0$ then gives asymptotic uniform integrability along the subsequence. For fixed $y$, $\Pi_y(F)$ is bounded, and $(D_F,\Pi_y(F))$ converges jointly to $(\Pi,\Pi_y)$ with the same Haar variables. Truncate the first argument, use bounded continuous testing, and remove the truncation by uniform integrability. This gives $\mathbb E_h|D_F-\Pi_y(F)|\to\mathbb E|\Pi-\Pi_y|$ along the subsequence. Each sequence has a further subsequence giving this same limit, so it holds without extraction. Let $y\to\infty$ and apply Lemma~\ref{lem:residue-2} to obtain the iterated harmonic $L^1$ approximation.
\end{proof}

We now apply Lemma~\ref{lem:support-20} with $\mathbb E_T=\mathbb E_h$. The local hypotheses are determinant one, conjugate multiset equal to inverse, $r_{F,p}\le p^{5/14}$, and joint convergence on every fixed finite prime set, for continuous symmetric tests on the compact local ranges, to independent Haar $\mathrm{SU}(3)$ conjugacy classes. Lemma~\ref{lem:residue-1} provides these properties. The weight $D_F$ is positive as a self-convolution residue and integrable because the spectral set at each $T$ is finite. Lemma~\ref{lem:residue-9} gives the iterated harmonic $L^1$ approximation by $\Pi_y(F)$, and Lemma~\ref{lem:residue-3} gives $0<\lim_{T\to\infty}\mathbb E_hD_F=\zeta(2)\zeta(3)<\infty$. The prime-interval mean-square limit is not needed as an additional hypothesis of Lemma~\ref{lem:support-20}.

The lemma yields real polynomials $P^{(y)}$ in the real and imaginary parts of $\lambda_F(p)$ for $p\le y$. They are positive on the unitary determinant-one loci, including the continuous spectrum, and have positive finite limiting means and $\lim_{y\to\infty}\limsup_{T\to\infty}\mathbb E_h|D_F-P^{(y)}(F)|=0$. These are the assertions of \eqref{eq:UI} for the spherical family. For $0\le U_F\le1$, writing $P=P^{(y)}$, one obtains
\[
 \left|\frac{\mathbb E_h(D_F U)}{\mathbb E_h D_F}
        -\frac{\mathbb E_h(PU)}{\mathbb E_hP}\right|
 \le \frac{2\mathbb E_h|D_F-P|}{\mathbb E_hD_F}.
\]
Indeed, replacing the numerator with $\mathbb E_h(PU)$ at fixed denominator contributes at most $\mathbb E_h|D_F-P|/\mathbb E_hD_F$. Changing the denominator contributes at most the same amount by $0\le\mathbb E_h(PU)\le\mathbb E_hP$ and $|\mathbb E_hD_F-\mathbb E_hP|\le\mathbb E_h|D_F-P|$. This estimate transfers bounded averages; it does not transfer unbounded pair energy.
\section{Singles and doubly centered spherical sums}\label{app:narrow}
The terms with one prime discrepancy benefit from averaging over the unit group in the other variable. Separate estimates for two prime discrepancies suffice except at large moduli in a thin strip of unequal ratios. This section isolates that strip.

\subsection{Setup and reduction}

We use the level-one spherical $\mathrm{GL}(3)$ setting of Appendix~\ref{app:extended-cap}, with $L=3\log T$, $M=TL/(2\pi)$, $b=1.3054$, $b'=1.307$, and $N=T^{3.94}$. Let $W=f_{*,b}*f_{*,b}$ be as in Lemma~\ref{lem:support-71}. Fix an even nonnegative $V\in C_c^\infty(\mathbb R)$ supported in $[-b',b']$ with $V\ge W$. Fix the smooth nonnegative regular tempered Weyl cutoff $h$ and its regular comparison support. The finite-prime polynomial $P$ is fixed and admissible, nonnegative on the cuspidal and both Eisenstein spectra, and satisfies $a(P)>0$.

The closed interval $I\subset[-1,1]$ and the fixed trim $H\in C_c^\infty(I^\circ)$ are those of Appendix~\ref{app:extended-cap}. On the fixed enlarged regular comparison supports we require $|\sigma v-\Im\omega_j|\ge c>0$ for both signs $\sigma$, all $v\in I$, and every $j$. We use the analytic packets and normalize the full trace by the identity coefficient, not by the cuspidal mass. Choose a strict low-box margin $\varepsilon_{\mathrm{tr}}>0$ first, then a small loss $\varepsilon>0$, and finally $0<\eta<\varepsilon/10$ sufficiently small for Appendix~\ref{app:extended-cap} and Lemma~\ref{lem:support-54}. The constants implicit in $T^{O(\varepsilon)}$ below are fixed.

In a high box of scale $X$ and for a fixed twist $m=l_1p$, $n=l_2q$, put $D_+=\max(D_1,D_2)$ and $r_0=(l_1/l_2)^{1/3}D_2/D_1$. Among the doubly centered terms in the common rectangle $D_i\le U_*$, we retain precisely those with

\begin{equation}\label{eq:narrow-A}
D_+>T^{29/20},\qquad 0<|r_0-1|\le T^{-1+10\varepsilon}.
\end{equation}

Let $\mathcal R^{(2),\mathrm{large}}_{\omega,T}(P,V)$ denote the sum of these double-discrepancy terms with the coefficients, four geometric signs, two signed height pairings, and $L^{-2}\check V(\theta)\dd \theta$ integration of \eqref{eq:extended-cap-4}, and with the arithmetic factor of \eqref{eq:extended-cap-5}. We will show, uniformly on the stated packet centers, that

\begin{equation}\label{eq:narrow-B}
\mathcal R_{\omega,T}(P,V)=\mathcal R^{(2),\mathrm{large}}_{\omega,T}(P,V)+o(1).
\end{equation}

The reduction \eqref{eq:narrow-B} does not use a sign for the sum on \eqref{eq:narrow-A}.

\subsection{The character norm after one unit average}\label{sec:narrow-average}

One unit average forces vanishing at many prime-power pairs. The remaining local factors have a summable product after weighting the common part.

\begin{lemma}\label{lem:narrow-unit-average}
For fixed $l_1,l_2$ and $\mathfrak s_1,\mathfrak s_2\in\{\pm1\}$ let

\[
F_{D_1,D_2}(a,b)=\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2 b,l_1a,1;D_1,D_2)}{D_1D_2}
\]

on the product of unit groups in the convention of Lemma~\ref{lem:support-13}. In applying pointwise bounds, choose positive lifts of $a,b$ prime to $D_1D_2$: at primes of the other modulus absent from their own, impose residue one by CRT. Denote the normalized unit averages by $\mathbb E_a,\mathbb E_b$ and the sum of absolute multiplicative Fourier coefficients by $\|\cdot\|_{\mathrm{ch},1}$. For fixed $C\ge1$, any $\delta>0$, and any $Y\ge1$,

\begin{equation}\label{eq:narrow-1}
\sum_{D_i\le Y,\ C^{-1}\le D_1/D_2\le C}
  \left(\|\mathbb E_bF_{D_1,D_2}\|_{\mathrm{ch},1}+\|\mathbb E_aF_{D_1,D_2}\|_{\mathrm{ch},1}\right)
   \ll_{C,\delta,l_1,l_2} Y^{1/2+\delta}.
\end{equation}

\end{lemma}

\begin{proof}
The Chinese remainder factorization with complementary unit twists \cite[(6.3)]{Bl}, also used in Lemma~\ref{lem:support-13}, factors both the unit averages and their character norms. At a prime $\ell$, let $k$ be the exponent of the averaged modulus and $j$ that of the unaveraged modulus. It suffices to average in the second modulus, because interchanging $B_1,C_1$ with $B_2,C_2$ in the defining sum gives $\Kl_3(k_1,k_2,k_3,k_4;D_1,D_2)=\Kl_3(k_2,k_1,k_4,k_3;D_2,D_1)$. We therefore allow the variable in either coefficient of each local factor. The coefficient containing it is a fixed integer times a unit variable, and the other coefficient is a fixed unit. All Chinese remainder twists are units.

Suppose first that $k=0$ and $c=\ell^j$. The local factor is a classical Kloosterman sum divided by $c$. The coefficient of $\chi(a)$ in the undivided sum $\sum_{v\bmod c}^*e((Av+Cav^{-1})/c)$ is
\[
 \frac{\tau(\bar\chi;A)\tau(\bar\chi;C)}{\varphi(c)},
 \qquad \tau(\chi;A)=\sum_{v\bmod c}^*\chi(v)e(Av/c).
\]
If the variable occurs in the other coefficient, first invert $v$. Character Parseval gives $\sum_\chi|\tau(\chi;A)|^2=\varphi(c)^2$ for every $A$. Cauchy--Schwarz and division by $c$ give a norm at most $\varphi(c)/c\le1$, even at primes dividing the fixed twist.

If $j=0$, let $J_2$ be the fixed twist in the averaged modulus times a unit, and write $R_k$ for the normalized Ramanujan sum at $\ell^k$. Averaging and dividing by $\ell^k$ give $R_k(J_2)\mu_{\mathrm{Mob}}(\ell^k)/\ell^k$. This vanishes for $k\ge2$. For $k=1$ its magnitude is exactly $1/(\ell(\ell-1))$ away from the primes dividing the twist, and is $O(\ell^{-2})$ with a twist-dependent constant at the finitely many exceptional primes.

For $k>j\ge1$, the average vanishes when $k\ge2+v_\ell(J_2)$. Indeed, scale $B_2$ and both $C_i$ by an independent unit, with the representative adjustments of Lemma~\ref{lem:support-13}. This scales $B'_2$ inversely and leaves $B_1,B'_1$ unchanged. The coefficient that already ranges over units times the fixed twist absorbs the new unit there. The average therefore produces Ramanujan factors for $B_2$ and $B'_2$, with the fixed twist in at most one of them. A surviving summand must satisfy

\[
v_\ell(B_2),\ v_\ell(B'_2)\ge k-1-v_\ell(J_2),\qquad
 v_\ell(B_2)+v_\ell(B'_2)\ge2k-2-v_\ell(J_2)\ge k .
\]

Since $B_2$ is a nonunit, $C_2$ is a unit and $B'_2\equiv-\overline C_2 B_1\pmod{\ell^k}$. The valuation sum thus gives $B_1B_2\equiv0\pmod{\ell^k}$. Reducing $\ell^j C_2+B_1B_2+\ell^k C_1\equiv0\pmod{\ell^{j+k}}$ modulo $\ell^k$ would force $\ell^j C_2\equiv0\pmod{\ell^k}$, contrary to $j<k$. The argument applies to either position of the averaged coefficient, including at ramified twists.

For $j=k=1$ with both twists units, the undivided sum is the constant $\ell+1$ \cite[(1.3)]{BB}. The averaged normalized factor therefore has norm $(\ell+1)/\ell^2$. For the remaining common prime powers, use the level-one Stevens bound \cite[Lemma~5, (4.1)]{BBM}. For nonzero arguments the bound for the undivided sum is

\[
O_\gamma\big((D_1D_2)^{1/2+\gamma}((D_1,D_2)(k_1k_3,[D_1,D_2])(k_2k_4,[D_1,D_2]))^{1/2}\big).
\]

The argument gcds are bounded by the fixed twists in the respective moduli, since all other factors in $k_1k_3$ and $k_2k_4$ are units at the local prime. Character Cauchy--Schwarz bounds the norm of the local average by $\ell^{j/2}$ times the supremum of the normalized sum. After extracting the fixed-twist factors and the losses $O_\gamma(\ell^{\gamma(j+k)})$, the local norm is therefore bounded by $\ell^{(\min(j,k)-k)/2}$, in particular by one when $k\le j$. A fixed constant for each prime dividing $D_1D_2$ contributes $O_{\delta'}(Y^{\delta'})$ for every $\delta'>0$: absorb it into a small power at each large prime and bound the product over the finitely many smaller primes by a constant.

Write $D_i=c_i d_i$, where $c_i$ contains the exact powers at common primes and $d_i$ the exclusive part. For fixed $c_1,c_2,d_2$, comparability leaves at most $C c_2d_2/c_1$ choices of $d_1$. The exclusive averaged factors contribute $O_{\delta'}(Y^{\delta'}d_2^{-2})$, since only exponent one survives and the factors $\ell/(\ell-1)$ are absorbed by $Y^{\delta'}$. The unaveraged exclusive factors contribute at most one. Dropping coprimality in the count, the sum over $d_2\le Y$ is thus $O_{\delta'}(Y^{\delta'}(1+\log Y)c_2/c_1)$.

It remains to sum the common factors times $c_2/c_1$. Insert the weight $c_1^{-1/2-\delta'}$. At a good prime the resulting Euler factor is bounded by

\[
1+\frac{\ell+1}{\ell^2}\ell^{-1/2-\delta'}
   +\sum_{j\ge2}\ell^{-j(1/2+\delta')}
   +\sum_{j>k\ge1}\ell^{-(j-k)}\ell^{-j(1/2+\delta')} .
\]

The last two sums are $O_{\delta'}(\ell^{-1-2\delta'})$, since both start at $j=2$ and the sum over $j-k$ is geometric. At an exceptional prime only finitely many terms with $k>j$ can survive, and the remaining series converge by the same geometric bounds. The product converges. Removing the inserted weight multiplies the bound by at most $Y^{1/2+\delta'}$, so choosing $\gamma,\delta'$ sufficiently small in terms of $\delta$ proves \eqref{eq:narrow-1}.
\end{proof}

\subsection{Kernel localization and the terms with one discrepancy}\label{sec:narrow-singles}

The height weight localizes the logarithm of the prime ratio. After one continuous average, the decay of the Bessel amplitude cancels the factor from the oscillation in the Fourier bound for the remaining variable.

In a high box put $x=p/X$, $y=q/X$, $w=T\log(x/y)$, and $u=\log y$. The variables $(x,y)$ belong to the fixed compact positive arithmetic box of Appendix~\ref{app:extended-cap}. Set $r=r_0e^{w/(3T)}$ and $\rho_T=T^{-1+2\eta}$. For each geometric sign, Lemma~\ref{lem:support-54}, with the matching to Lemma~\ref{lem:support-22}, writes the kernel as a fixed finite sum of integrals. Each has spectral amplitude $a(\kappa)$, linear phase $e^{-i\kappa\cdot t}$, a bounded sign coefficient constant on each cell, and a factor $\mathcal J_{\mathrm{Bes}}(4\pi Z)$ with $\mathcal J_{\mathrm{Bes}}=K_0$ or $Y_0$. The argument is given by

\begin{equation}\label{eq:narrow-2}
\begin{split}
 L_1&=\log r+t_1,\quad L_2=-\log r+t_2,\quad L_3=\log r+t_2-t_1,\qquad
 y_2=l_2XyD_1/D_2^2,\\
 Z^2&=y_2r e^{-t_2}\prod_{i=1}^3|1+\varepsilon_i e^{L_i}|,\qquad \varepsilon_i\in\{\pm1\}.
\end{split}
\end{equation}

The amplitude has $L^1$ norm $O(1)$ and spectral derivatives of order $j$ of $L^1$ norm $O_j(T^{-j(1-\eta)})$. On the regular restriction, $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$. The positive indices have comparable polynomial lengths up to fixed multiples, and $1\le D_i\le U_*\ll XT^{-2+C_s\eta}$. We use Lemma~\ref{lem:support-54} with the holomorphic packet before truncation and impose the regular spectral restriction afterwards. We choose packet root zeros for the prescribed rapid error once the polynomial truncation range is fixed. For sufficiently large $T$ the primes in the high boxes are units and exceed the fixed tilt primes. We use no strict-support prime-pair estimate there.

For the sign $\sigma$ of the original square, take $G(x,y)=\mathcal T_{X,\sigma,\theta}(x,y;T^{3.94})$ from \eqref{eq:long-test-plus} and \eqref{eq:long-test-minus}. In the negative orientation the factor is $p^{-i\theta/L}B_{\theta,-}(-w)=p^{-i\theta/L}B_{\theta,+}(w)$, with the spatial cutoffs transposed. In both orientations the smooth compact spatial weights, including $1/\sqrt{xy}$ and the shift phase, have fixed-order seminorms polynomial in $1+|\theta|$. Integration by parts in $v$ in \eqref{eq:extended-cap-4} gives arbitrary Schwartz bounds in $w$, also after any fixed number of $w$ derivatives, uniformly in $\theta$. Denote the product of the kernel and $G$ by $C(x,y)$.

The argument in \eqref{eq:narrow-2} is positive real, so we may use the standard small-argument expansions and large-argument symbol estimates \cite[Sections~10.8, 10.17, 10.31, and 10.40]{DLMF}. For $Z\ll1$, $j$ applications of $Z\partial_Z$ give $O_j(1+|\log Z|)$. For $Z\ge1$, $K_0$ and its derivatives decay exponentially, while $Y_0(4\pi Z)$ is a sum of phases $e^{\pm4\pi iZ}$ times symbols of order $-1/2$. Equivalently, one may use finite symbol expansions with remainders of arbitrarily high inverse power.

Insert smooth cutoffs supported in $|t_i|\le2\rho_T$ and $|w|\le2T^\varepsilon$, equal to one for $|t_i|\le\rho_T$ and $|w|\le T^\varepsilon$. Both insertions give value errors $O_{A_{\mathrm{err}}}((1+|\theta|)^C T^{-A_{\mathrm{err}}})$ for every fixed $A_{\mathrm{err}}$. Indeed, in the polynomial ranges of $y_i,r_0$, an absolute Bessel majorant is

\[
\ll 1+\log T+|t|+\sum_{\varepsilon_i=-1}\log^+(1/|L_i|).
\]

Integrating first in a coordinate of unit slope gives an integral $O(s^2(1+|\log s|))$ for each logarithm on any square of side $s\le1$. The integrals over larger squares grow at most polynomially. Spectral integration by parts gives arbitrary inverse powers of $1+T^{1-\eta}|t|$, and $T^{1-\eta}\rho_T=T^\eta$. This proves the error for the $t$ cutoff. On the retained square the same Bessel majorant and rapid decay in $w$ prove the error for the height cutoff.

All subsequent rapid value errors can also be taken small enough to survive the arithmetic sums, since the moduli, their number, the complete sums, and the residue measures on the compact supports are polynomially bounded. In particular, on the compact projection we use
\[
 E_{D,a}=X^{-1/2}\left(\sum_{p\equiv a\bmod D}(\log p)\delta_{p/X}
                    -\frac{X\dd x}{\varphi(D)}\right),
 \qquad \sum_a^*\|E_{D,a}\|_{\mathrm{TV}}\ll \sqrt X\log(2X).
\]

We use two Fourier estimates. The first converts derivative norms into
an $L^1$ bound for the transform. Let $f$ be smooth and supported in a
fixed compact rectangle. Suppose
\[
 \|\partial_1^i\partial_2^j f\|_2\ll C_{\mathrm{der}}R_1^iR_2^j,
 \qquad i,j\in\{0,2\},\qquad R_1,R_2\ge1.
\]
In each frequency coordinate take a central interval of radius $R_i$,
followed by dyadic bands. On a rectangle of bands of indices $k_1,k_2$
(with index zero for a central interval), Plancherel bounds the Fourier
$L^2$ norm by $O(C_{\mathrm{der}}2^{-2k_1-2k_2})$. Indeed, a second
derivative in each high frequency coordinate supplies its factor
$2^{-2k_i}$. Cauchy--Schwarz contributes the square root of the area,
which is $O(\sqrt{R_1R_2}\,2^{(k_1+k_2)/2})$. Summing the resulting
geometric series gives $\|\widehat f\|_1\ll C_{\mathrm{der}}\sqrt{R_1R_2}$.
In one dimension the bound is $O(C_{\mathrm{der}}\sqrt R_1)$. Spatial
rescaling preserves the unweighted Fourier $L^1$ norm. If the radii and
the dilations of the Fourier arguments are polynomial in $T$, inserting
a fixed logarithmic frequency weight multiplies the bound by at most a
fixed power of $\log T$. The dyadic series still converges with the
additional weight.

Second, Lemma~\ref{lem:support-9} gives a character-paired discrepancy bound $O(\log^2(2T+|\xi|))$ for $E_{D,a}$ tested by $x^{i\xi}$ times a fixed smooth cutoff equal to one on the relevant projection. The Dirichlet zero-location theorem in Subsection~\ref{sec:inputs} supplies the lemma's open-strip hypothesis for every primitive modulus, including conductor one. Every inducing conductor is a positive integer, and there is no height restriction. The lengths and moduli here are polynomial and the projection cutoffs are fixed. Fourier inversion in $(u,w)$ at frequency $(\xi_u,\xi_w)$ uses frequencies $T\xi_w$ and $\xi_u-T\xi_w$ in $\log x,\log y$. The product of the two logarithmic bounds is therefore covered by $\log^4(2T+T|\xi|)$.

\begin{lemma}\label{lem:narrow-singles}
In each high box, either order of the one-discrepancy term contributes $O((1+|\theta|)^C XT^{-4+O(\varepsilon)})$ before the factor $L^{-2}$ and the $\theta$ integration.
\end{lemma}

\begin{proof}
We first discard moduli with $|r_0-1|$ bounded below by a small fixed constant. Put $f(z)=z/(1+z)$. Differentiation in \eqref{eq:narrow-2} at $t=0$ gives

\begin{equation}\label{eq:narrow-3}
2\nabla_t\log Z(0)=
 (f(\varepsilon_1r)-f(\varepsilon_3r),\ f(\varepsilon_3r)-f(\varepsilon_2r)).
\end{equation}

The identity uses $f(z^{-1})=1-f(z)$. At least two signs agree, so the derivative vanishes in some direction $\mathbf e\in\{(1,0),(0,1),(1,1)\}$. Each such direction has $|\kappa\cdot\mathbf e|\gg T$.

Away from a fixed neighborhood of $r=1$, all positive-order derivatives of $Z$ on the $t$-square are $O_j(\sqrt{X/D_+})$. When $r,r^{-1}$ are bounded this follows directly from \eqref{eq:narrow-2}, since the factors are separated from zero. For large $r$, extract the exponentials from factors 1 and 3 to factor out $y_2r^3$ from $Z^2$. The remaining square-root factor is bounded away from zero and has positive-order derivatives $O_j(r^{-1})$, giving $O_j(\sqrt{y_2r})=O_j(\sqrt{X/D_+})$. For small $r$, extract the exponential in factor 2. The prefactor in $Z^2$ is $y_2$, and the remaining derivatives give $O_j(\sqrt{y_2}r)\ll\sqrt{X/D_+}$.

The vanishing of the first derivative at zero gives $O_j(\rho_T^2\sqrt{X/D_+})$ for every positive-order derivative along $\mathbf e$ in the coordinates $t/\rho_T$. This is $o(1)$ since $\rho_T^2\sqrt X\ll T^{-.03+4\eta}$. In this region $Z$ has a polynomial lower bound and its scaled positive-order log derivatives are bounded. Differentiating $Z$ for large argument and $\log Z$ for small argument bounds the Bessel factor and its fixed-order scaled derivatives by $O_j(1+\log T)$. Integration by parts against the linear spectral phase gains $(T\rho_T)^{-1}$ at each step, making the omitted value rapidly small. The same argument applies even near $r=1$ if all internal signs are positive, since the factors then remain nonsingular. The moduli still under consideration lie in a fixed comparable band $D_1\asymp D_2$ that contains all pairs close to $r_0=1$.

For the $\dd x$ mean, fix $y=e^u$ and change variables to $x=e^{u+w/T}$.
The Jacobian is $\dd x=(x/T)\dd w$. At fixed $w,t$ the Bessel sign
coefficient is independent of $u$, and $Z=e^{u/2}Z_{\mathrm{fr},x}(t,w)$
with $Z_{\mathrm{fr},x}\ge0$. For the $\dd y$ mean use $u'=\log x$,
$y=e^{u'-w/T}$ and the absolute Jacobian $(y/T)|\dd w|$. Since $u'=u+w/T$,
we have $Z=e^{u'/2}Z_{\mathrm{fr},y}(t,w)$ with
$Z_{\mathrm{fr},y}=e^{-w/(2T)}Z_{\mathrm{fr},x}$. Write $Z_{\mathrm{fr}}$
for the frozen scale in the mean under consideration. In both cases,
after taking out $T^{-1}$, the compact test multiplying the Bessel
factor, including the bounded Jacobian factor $x$ or $y$, has derivatives
$\ll_j(1+|\theta|)^{C_j}(1+|w|)^{-2}$ in the remaining logarithmic variable.

If $Z_{\mathrm{fr}}\ge1$, the Bessel derivative of order $j$ in that
logarithmic variable is $O_j(Z_{\mathrm{fr}}^{j-1/2})$ on the fixed compact
interval. The one-dimensional Fourier bound with radius $1+Z_{\mathrm{fr}}$
cancels $Z_{\mathrm{fr}}^{-1/2}$. The polynomial upper bound for
$Z_{\mathrm{fr}}$ ensures that the logarithmic weights multiply the bound
by at most a fixed power of $\log T$. For $0<Z_{\mathrm{fr}}<1$, the
radius-one estimate gives a fixed power of $\log T$ times
$1+\log^+(1/Z_{\mathrm{fr}})$. The zero set of
$Z_{\mathrm{fr}}$ at fixed $w$ consists of lines of measure zero in $t$,
independently of the unaveraged variable. The logarithm is bounded by
$O(1+\log T+\sum_{\varepsilon_i=-1}\log^+(1/|L_i|))$, whose integral
over the $t$-square is $O(\rho_T^2(1+\log T))$ uniformly in $w$. Integrating
in $w,t,\kappa$ with the Jacobian bounds the logarithmically weighted
Fourier $L^1$ norm of the mean test by
$O((1+|\theta|)^C T^{-1}\rho_T^2(1+\log T)^C)$. Fourier inversion holds
pointwise for every frozen smooth test with $Z_{\mathrm{fr}}>0$. The
absolute Fourier majorant allows us to integrate these identities, so
inversion holds also at prime atoms.

The scalar measure factor is $\sqrt X$: the factor $X^{-1}$ in $(pq)^{-1/2}$ multiplies $X$ from the mean and $\sqrt X$ from the discrepancy. The unit mean acts on $F$ independently of the continuous integration defining the mean test. Lemma~\ref{lem:support-9} and \eqref{eq:narrow-1} then give the bound

\[
\ll (1+|\theta|)^C\sqrt X\,T^{-1}\rho_T^2(1+\log T)^C U_*^{1/2+\varepsilon}
 \ll (1+|\theta|)^C XT^{-4+O(\varepsilon)}.
\]

We preserve the sign of each term and take absolute values only after the unit average.
\end{proof}

\subsection{Double discrepancy outside the ratio strip}\label{sec:narrow-outside}

Outside the strip the negative factors are separated from their zeros. The resulting phase estimates leave only the branch with three negative signs at relatively small moduli.

\begin{lemma}\label{lem:narrow-outside}
For $|r_0-1|>T^{-1+10\varepsilon}$ the double discrepancy in each high box is $O((1+|\theta|)^C T^{-.12+O(\varepsilon)})$ before normalization.
\end{lemma}

\begin{proof}
By Subsection~\ref{sec:narrow-singles} we may omit pairs away from a fixed neighborhood of $r_0=1$ and the branch with all internal signs positive. In the remaining range outside the strip, put $q_{\mathrm{cen}}=|r_0-1|$ and let $n_-$ count the negative internal signs. For $|w|\le2T^\varepsilon$ and $|t_i|\le2\rho_T$, each negative affine distance is comparable to $q_{\mathrm{cen}}$. Formula \eqref{eq:narrow-2} then gives

\[
Z\asymp Z_0=\sqrt{X/D_+}\,q_{\mathrm{cen}}^{n_-/2},\qquad
 |\partial_t^j Z|\ll_j Z_0q_{\mathrm{cen}}^{-j},\quad |\partial_t^j\log Z|\ll_j q_{\mathrm{cen}}^{-j}\quad(j\ge1).
\]

In the direction specified by \eqref{eq:narrow-3}, every positive-order scaled derivative of $Z$ is $O_j(\rho_T^2 Z_0/q_{\mathrm{cen}}^2)$. For order one this follows from vanishing at the origin, and for higher orders from $\rho_T/q_{\mathrm{cen}}\ll1$. If $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}\le T^{1+3\varepsilon}$, the bound is $O_j(T^{4\eta-7\varepsilon})$ by the lower bound on $q_{\mathrm{cen}}$. We then integrate against the spectral phase as in Subsection~\ref{sec:narrow-singles}.

Suppose instead that $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}>T^{1+3\varepsilon}$. In \eqref{eq:narrow-3} some coordinate log derivative at the origin has magnitude $\asymp1/q_{\mathrm{cen}}$, since it is a difference between the contributions of opposite signs. Its variation on the square is $O(\rho_T/q_{\mathrm{cen}}^2)=o(1/q_{\mathrm{cen}})$. Here $Z_0\gg T^{13\varepsilon}$. In the corresponding scaled coordinate the total first derivative of each large-argument phase has magnitude $\asymp\rho_T Z_0/q_{\mathrm{cen}}$, since the Bessel phase dominates the spectral contribution $O(\rho_T T)$. Derivatives of order $j\ge2$ are $O_j((\rho_T Z_0/q_{\mathrm{cen}})(\rho_T/q_{\mathrm{cen}})^{j-1})$, and the Bessel symbol has bounded scaled derivatives. Repeated integration by parts using the reciprocal first derivative thus gains arbitrary inverse powers of $\rho_T Z_0/q_{\mathrm{cen}}\gg T^{3\varepsilon}$. The symbol remainders and the $K_0$ contribution are also rapidly small. This disposes of every mixed-sign term.

If $n_-=3$, the bound for the direction with zero derivative at the origin is $O_j(\rho_T^2\sqrt{X/(D_+q_{\mathrm{cen}})})$. It is $O_j(T^{4\eta-5\varepsilon})$ for $D_+q_{\mathrm{cen}}\ge XT^{-4+10\varepsilon}$, so the same spectral integration by parts gives rapid decay. The only remaining range is

\begin{equation}\label{eq:narrow-4}
D_+q_{\mathrm{cen}}<XT^{-4+10\varepsilon},\qquad D_+\le XT^{-3},
\end{equation}

The second bound follows from $q_{\mathrm{cen}}>T^{-1+10\varepsilon}$ alone.

For fixed $t$ in \eqref{eq:narrow-4}, use the anisotropic Fourier bound in $(u,z)=(\log y,w/T^\varepsilon)$. The negative affine distances are $\asymp q_{\mathrm{cen}}$ and do not cross zero. A $z$ derivative of a factor in \eqref{eq:narrow-2} contributes a relative factor $O(T^\varepsilon/(Tq_{\mathrm{cen}}))$ for each derivative. The $u$ derivatives of $Z$ contribute bounded relative factors since $e^{-u/2}Z$ is independent of $u$. Take the radii

\[
R_u=1+Z_0,\qquad R_z=1+T^\varepsilon Z_0/(Tq_{\mathrm{cen}}).
\]

Without the spectral phase, the compact integrand has derivative of order $(i,j)$ of $L^2$ norm at most
\[
 \ll (1+|\theta|)^C T^{O(\varepsilon)}(1+\log T)
           \frac{R_u^iR_z^j}{(1+Z_0)^{1/2}}
\]
for the fixed orders in the Fourier estimate. For $Z_0\ge1$ this follows from the differentiated Bessel symbol of size $Z_0^{-1/2}$, and for $Z_0<1$ it follows from the small-argument bounds and the polynomial lower bound for $Z$. The derivatives of the smooth weight in $z$ contribute at most $T^{j\varepsilon}$ at order $j$. The factor $R_u^{1/2}$ in the Fourier estimate cancels $(1+Z_0)^{-1/2}$. Integrating in $t,\kappa$, we obtain the logarithmically weighted Fourier $L^1$ bound

\begin{equation}\label{eq:narrow-5}
\ll (1+|\theta|)^C T^{O(\varepsilon)}\rho_T^2\big(1+\sqrt{XT^{-3}/D_+}\big),
\end{equation}

Indeed, \eqref{eq:narrow-4} gives $Z_0/(Tq_{\mathrm{cen}})=\sqrt{X/D_+}\,q_{\mathrm{cen}}^{1/2}/T\le (X/D_+)T^{-3+5\varepsilon}$, which bounds $R_z^{1/2}$ by the factor in parentheses up to $T^{O(\varepsilon)}$. In particular there is no factor $Z_0$ in \eqref{eq:narrow-5}. Each fixed-$t$ smooth compact test satisfies pointwise inversion, and the norm bound is integrable in $t,\kappa$.

The scalar measure factor for two discrepancies is $(\sqrt X)^2/X=1$. Write $S_{\max}$ for the supremum of the undivided sum over unit classes. Character Parseval and Cauchy--Schwarz bound the character $\ell^1$ norm of $F$ by $S_{\max}/\sqrt{D_1D_2}$. Let $D^\square$ be the product of the exact prime powers in $D$ of exponent at least two. In the polynomial ranges under consideration we have

\begin{equation}\label{eq:narrow-6}
S_{\max}/\sqrt{D_1D_2}\ll T^\varepsilon(D_1^\square D_2^\square)^{1/4},\qquad
 \sum_{D\le Y}(D^\square)^{1/2}\ll_\varepsilon Y^{1+\varepsilon}.
\end{equation}

For the first estimate, separate by the Chinese remainder theorem the good common primes of exponents $(1,1)$. They contribute $1+1/\ell$ to this normalization. The Stevens bound of Subsection~\ref{sec:narrow-average} gives $\sqrt{(D_1,D_2)}$ on the remaining part, up to $T^\varepsilon$ and the bounded fixed-twist factors. At each remaining good common prime, $2\min(j,k)\le j\mathbf1_{j\ge2}+k\mathbf1_{k\ge2}$, which gives the asserted weight. Any remaining $(1,1)$ factors occur only at the finitely many primes dividing the twists and contribute a bounded factor. For the second estimate, sum first over $a=D^\square$. There are at most $Y/a$ multiples of $a$ up to $Y$, and
\[
 Y\sum_{\substack{a\le Y\\a\ \mathrm{squarefull}}}a^{-1/2}
 \le Y^{1+\varepsilon}\sum_{a\ \mathrm{squarefull}}a^{-1/2-\varepsilon}.
\]
The last series converges by its Euler product.

On a dyadic band $D_+\asymp Y$ in \eqref{eq:narrow-4}, Cauchy--Schwarz and \eqref{eq:narrow-6} give $O(Y^{2+O(\varepsilon)})$ for the sum of the squarefull weights, even without the ratio condition. Applying Lemma~\ref{lem:support-9} to both discrepancies and using \eqref{eq:narrow-5} gives the band bound

\[
\ll (1+|\theta|)^C T^{-2+O(\varepsilon)}Y^{2+O(\varepsilon)}(1+\sqrt{XT^{-3}/Y}).
\]

Here $1\le Y\ll XT^{-3}$. Both terms in the band bound grow as a positive power of $Y$, so their dyadic sums are $O((1+|\theta|)^C T^{-2+O(\varepsilon)}(XT^{-3})^2)$. Since $X\ll T^{3.94}$, this gives $O((1+|\theta|)^C T^{-.12+O(\varepsilon)})$. If there is no such band the contribution is zero.
\end{proof}

\subsection{Small moduli and equal ratios in the strip}\label{sec:narrow-strip}

Within the strip the width limits the number of partners for either modulus. At exact alignment there is at most one partner, which permits summation over the full modulus range.

\begin{lemma}\label{lem:narrow-strip}
For $|r_0-1|\le T^{-1+10\varepsilon}$ the double discrepancy over the union of $D_+\le T^{29/20}$ and $r_0=1$ is $O((1+|\theta|)^C T^{-.06+O(\varepsilon)})$ per box.
\end{lemma}

\begin{proof}
By Subsection~\ref{sec:narrow-singles} the all-positive branch is rapidly small. For the remaining branches we first prove the following estimate uniformly in the strip:

\begin{equation}\label{eq:narrow-7}
\int |\widehat{\mathcal K^{\mathrm{long}}_{u,w}}(\xi)|\log^4(2T+T|\xi|)\dd\xi
 \ll (1+|\theta|)^C T^{-2+O(\varepsilon)}(1+T^{.47}/\sqrt{D_+}).
\end{equation}

We may replace $\mathcal K^{\mathrm{long}}$ by a smooth kernel with rapid value error before taking the transform. If $n_-=3$, then $Z\ll T^{15\varepsilon}T^{.47}/\sqrt{D_+}$, since each negative affine distance is $O(T^{-1+10\varepsilon})$. For $n_-=1,2$, insert a smooth cutoff equal to one for $Z\le T^{30\varepsilon}$ and supported in $Z\le2T^{30\varepsilon}$. To bound the discarded portion, split the negative affine distances into signed dyadic cells. Every distance on the large-$Z$ portion is $\gg T^{-4}$: indeed $Z^2\ll (X/D_+)\prod_{\varepsilon_i=-1}|L_i|$, the other negative distances are bounded, and $X\ll T^{3.94}$.

Let $s$ be the shortest scale and choose a vector $\mathbf v$ whose derivative on the corresponding form is one and on the other negative form, if present, is zero. Such vectors have bounded norm because any two of the distinct normals have determinant of magnitude one. For $\mathcal D=s\partial_{\mathbf v}$, we have $\mathcal D\log Z=s/(2L_i)+O(s)$ on the shortest form and $\mathcal D^m\log Z=O_m(1)$ for $m\ge1$. The spectral derivative is $O(Ts)=O(T^{10\varepsilon})$, whereas either Bessel phase has derivative of magnitude $\asymp Z$. Higher derivatives of the combined phase are $O_m(Z)$. At order $m$ the $t$ cutoff contributes at most $O_m(T^{10m\varepsilon})$ and the cell and $Z$ cutoffs contribute bounded factors. Each integration by parts therefore gains an inverse power of $T^{20\varepsilon}$. The symbol remainders and $K_0$ are rapidly small as well. This is a rapid error in the integrated kernel uniformly in $(x,y)$, not a small-argument approximation at individual prime pairs.

Next, smoothly remove $|L_i|\le T^{-A_0}$ at each negative factor, with $A_0$ a sufficiently large fixed constant. For fixed $x,y$ the union of the removed strips in the $t$-square has area $O(\rho_T T^{-A_0})$. The log majorant has $L^2$ norm $O(\rho_T(1+\log T))$ there, by integrating the squared logarithm in a coordinate of unit slope. Cauchy--Schwarz bounds the omitted value by $O(\rho_T^{3/2}T^{-A_0/2}(1+\log T))$, which can be made as rapid as needed. This estimate includes intersecting lines and the case of exact ratio.

For fixed $t$, partition the remaining test into signed dyadic cells for the negative forms, with at most $O_{A_0}((1+\log T)^3)$ cells. In a cell with shortest scale $s$, the $w$ support has length $O(\lambda)$, where $\lambda=\min(T^\varepsilon,Ts)$, because each form has $w$ derivative of magnitude $1/(3T)$. Translate and rescale this interval by $\lambda$. The resulting support in $(u,\widetilde w)$ has bounded dimensions, and fixed-order positive derivatives of the log affine distances and the cell cutoffs are bounded. The height weight contributes at most $T^{j\varepsilon}$ at order $j$.

On the cell, $Z$ lies between $T^{-C(A_0)}$ and $T^{O(\varepsilon)}(1+T^{.47}/\sqrt{D_+})$. The Bessel bounds following \eqref{eq:narrow-2} give $O_j((1+\log T)(1+Z)^j)$ at order $j$, and the $Z$ cutoff has bounded derivatives by its transition rule. We may therefore take both Fourier radii equal to $T^{O(\varepsilon)}(1+T^{.47}/\sqrt{D_+})$. The unweighted Fourier $L^1$ bound is linear in this common radius. Since $\lambda$ and $\lambda^{-1}$ are polynomial in $T$, the logarithmic weight contributes at most a fixed power of $\log T$ and leaves the dyadic series summable. Integrating in $t,\kappa$ supplies $O(\rho_T^2)$ and gives \eqref{eq:narrow-7}. The smooth compact replacements and absolute Fourier bound ensure pointwise inversion, including at the prime atoms.

On a band $D_+\asymp Y$, fixing either modulus leaves at most $O(1+YT^{-1+10\varepsilon})$ partners. By Cauchy--Schwarz over pairs and \eqref{eq:narrow-6}, the squarefull weights sum to $O((1+YT^{-1+10\varepsilon})Y^{1+\varepsilon})$. At exact alignment either modulus determines the other, so the sum is $O(Y^{1+\varepsilon})$. As in Subsection~\ref{sec:narrow-outside}, the character norm and two applications of Lemma~\ref{lem:support-9} contribute at most $T^{O(\varepsilon)}$ times these weights, and the scalar measure factor is one. For $Y\ll T^{29/20}$, \eqref{eq:narrow-7} therefore gives the bound

\[
(1+|\theta|)^C T^{-2+O(\varepsilon)}(Y+Y^2/T)(1+T^{.47}/\sqrt Y).
\]

The four terms have exponents at most $-.55,-.10,-.805,-.355$, respectively, before the small losses. At exact alignment, for all $Y\ll T^{1.94+C_s\eta}$, the improved count gives $(1+|\theta|)^C T^{-2+O(\varepsilon)}Y(1+T^{.47}/\sqrt Y)$, with largest exponent $-.06+O(\varepsilon)$. The number of dyadic bands contributes only a logarithm.
\end{proof}

\subsection{Reduction to the unequal-ratio sum}

The preceding bounds leave only the double discrepancy at large moduli and unequal ratios in the strip.

Appendix~\ref{app:extended-cap} expands the exact product of unit-class prime measures as
\[
 \left(\frac{X\dd x}{\varphi(D_1)}+\sqrt X E_{D_1,a}\right)
 \left(\frac{X\dd y}{\varphi(D_2)}+\sqrt X E_{D_2,b}\right).
\]
All estimates above apply to this product without removing $p=q$. We do not assume positivity of the finite tilt coefficients, the geometric signs, or the individual discrepancies. The bounds are uniform in the packet center, both signed heights, and all four geometric signs. With $\varepsilon$ fixed and sufficiently small, Subsections~\ref{sec:narrow-singles}--\ref{sec:narrow-strip} give $O((1+|\theta|)^C T^{-c_1})$ for some $c_1>0$ per high box outside \eqref{eq:narrow-A}. We sum over $O(\log T)$ boxes, the fixed finite tilt expansion, the four geometric signs, and both signed height pairings. The remaining integration against $L^{-2}\check V(\theta)\dd \theta$ preserves the saving, because $\check V(\theta)=\widehat V(\theta/(2\pi))/(2\pi)$ is Schwartz. This proves \eqref{eq:narrow-B} using the high-box remainder from Appendix~\ref{app:extended-cap}, where the two means, the prime-power reduction, and the zero-count transfer are treated separately.

For the low-box step of that identity, we may take a below-transition margin $\varepsilon_{\mathrm{tr}}/2$ after allowing for the fixed multiples. Choose $0<\upsilon<\varepsilon_{\mathrm{tr}}/4$ and then $\eta$ small enough for Appendix~\ref{app:small-entries}. Subdivide the first variable into intervals compactly inside local $[X,2X]$ boxes and choose the second-variable cutoff in the same box to be one near the first support. The discarded ratios are bounded away from one. This ensures the common-interval hypothesis of Appendix~\ref{app:small-entries} without imposing any further condition on \eqref{eq:narrow-A}.

At $Y\asymp T^{1.94}$ the separate absolute discrepancy bounds give $T^{.88+O(\varepsilon)}$ before normalization, from $T^{-2}(Y^2/T)$ in Subsection~\ref{sec:narrow-strip}. This bounds the outcome of the absolute-value estimate, not the signed sum from below. A prime modulus illustrates why restricting to coprime moduli does not suffice. For unit coefficients and prime $c$, the coefficient of $\chi(a)$ in $\Kl_2(A,Ca;c)/c$ is $\chi(AC)\tau(\bar\chi;1)^2/(c\varphi(c))$. For every nonprincipal $\chi$ this has magnitude $1/\varphi(c)$. Indeed, expanding the Gauss norm squared and substituting the ratio of the two units leaves an additive sum equal to $c-1$ at ratio one and $-1$ otherwise, giving the squared Gauss norm $c$. Consequently the character norm tends to one, though the unit mean is much smaller. Taking absolute values of all character coefficients after applying Lemma~\ref{lem:support-9} twice cannot capture the principal projection that gives \eqref{eq:narrow-1}.

The remaining upper bound concerns the real part of the sum over \eqref{eq:narrow-A}:

\begin{equation}\label{eq:narrow-upper}
\limsup_{T\to\infty}\ \sup_\omega
     \Re\mathcal R^{(2),\mathrm{large}}_{\omega,T}(P,V)\le0 .
\end{equation}

The supremum includes the fixed enlarged comparison centers, and the assertion is for each fixed admissible smooth majorant. By \eqref{eq:narrow-B}, this is the only remaining bound for the remainder. Subsection~\ref{sec:partner-assembly} proves \eqref{eq:narrow-upper} by complementary modulus orthogonality, completing the longer-support energy estimate used in Lemma~\ref{lem:simple-three}.

\section{Complementary modulus orthogonality}\label{app:partner}

In the remaining strip, each classical Kloosterman factor depends on the complementary modulus through a multiplicative character. Parseval in that modulus gives the saving that is lost when both discrepancies are estimated separately. A common Fourier envelope allows us to use this orthogonality before integrating the analytic weights.

\subsection{The ordered tests and discrepancy measures}

We retain the level-one spherical degree-three family with $L=3\log T$, $N=T^{3.94}$, $b=1.3054$, and $b'=1.307$. Fix the nonnegative Weyl-invariant regular tempered test and all centers in its fixed regular comparison set. The closed interval $I\subset[-1,1]$ has positive length, and the fixed trim $H\in C_c^\infty(I^\circ)$ is as in Appendix~\ref{app:extended-cap}. On the regular enlargement we require $|\sigma v-\Im\omega_j|\ge c>0$ for $v\in I$, both signs $\sigma$, and $j=1,2,3$. Let $P$ be any fixed admissible finite-prime polynomial tilt, nonnegative on the cuspidal and both Eisenstein spectra, with $a(P)>0$. Let $V$ be any fixed even nonnegative smooth function supported in $[-b',b']$ with $V\ge W=f_{*,b}*f_{*,b}$, where $f_{*,b}(u)=b^{-1}f_*(u/b)$ and $f_*$ is the function of Lemma~\ref{lem:support-71}. The exact collar $T^{3b'}\exp(4\pi T^{-1+\varepsilon_H})$, for fixed $0<\varepsilon_H<1$, is eventually below $N/2$ because $3b'=3.921<3.94$.

Choose the below-transition margin $\varepsilon_{\mathrm{tr}}>0$, then a sufficiently small fixed $\varepsilon>0$, and finally $0<\eta<\varepsilon/10$ sufficiently small for Lemma~\ref{lem:support-54} and Appendix~\ref{app:extended-cap}. In each high box $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll N$, normalize the full spherical packet by its identity coefficient. Once the polynomial range is fixed, choose the packet root zeros to give the required rapid error. Truncate the analytic packet before imposing the regular spectral restriction. In the common rectangle $D_i\le U_*\ll XT^{-2+C_s\eta}$ the moduli are smaller than the primes.

For a fixed twist $(l_1,l_2)$, geometric sign $\boldsymbol{\mathfrak s}=(\mathfrak s_1,\mathfrak s_2)$, and height sign $\sigma$, write
\[
 F_{\boldsymbol{\mathfrak s}}(a,b_0)=\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b_0,l_1a,1;D_1,D_2)}{D_1D_2},\qquad
 G_{D_1,D_2}^{(\sigma)}(x,y)=K_{\boldsymbol{\mathfrak s}}(x,y)\mathcal T_{X,\sigma,\theta}(x,y;N).
\]
Here $p=Xx$ and $q=Xy$ also on the continuous parts of the measures. In the ordered variables, the arguments of $K_{\boldsymbol{\mathfrak s}}$ are $(-\mathfrak s_1l_1pD_2/D_1^2,-\mathfrak s_2l_2qD_1/D_2^2)$. For the sign $\sigma$ of the original square, specialize \eqref{eq:long-test-plus} and \eqref{eq:long-test-minus} to $N=T^{3.94}$:
\begin{align}
\mathcal T_{X,+,\theta}(x,y;N)
 &=\frac{C_{X,N}(x,y)}{\sqrt{xy}}\,q^{i\theta/L}B_{\theta,+}(T\log(x/y)),\label{eq:partner-test-plus}\\
\mathcal T_{X,-,\theta}(x,y;N)
 &=\frac{C_{X,N}(y,x)}{\sqrt{xy}}\,p^{-i\theta/L}B_{\theta,-}(T\log(y/x)).\label{eq:partner-test-minus}
\end{align}
By \eqref{eq:extended-cap-4}, the negative height factor equals $B_{\theta,+}(T\log(x/y))$. The shift phase in that orientation remains $p^{-i\theta/L}$, not its conjugate. Both tests have support in a fixed compact positive box, and their spatial cutoffs and shift phases have smooth seminorms of fixed order polynomial in $1+|\theta|$.

For a unit class $a\bmod D$, take
\[
 \dd E_{D,a}(x)=X^{-1/2}\left(\sum_{p\equiv a\bmod D}(\log p)\delta_{p/X}
                              -\frac{X\dd x}{\varphi(D)}\right),
\]
with the same convention in $y$. For the double discrepancy, integrate
$F_{\boldsymbol{\mathfrak s}}(a,b_0)G_{D_1,D_2}^{(\sigma)}(x,y)$ against the product measure
\[
 \dd E_{D_1,a}(x)\dd E_{D_2,b_0}(y)
\]
and sum over both unit groups. There is no outside power of $X$. The actual modulus set is
\begin{equation}\label{eq:partner-A}
 D_+=\max(D_1,D_2)>T^{29/20},\qquad 0<|r_0-1|\le T^{-1+10\varepsilon},\qquad
 r_0=(l_1/l_2)^{1/3}D_2/D_1.
\end{equation}
We keep all equal-prime atoms and impose no reality or sign condition on individual remainders.

The Dirichlet zero-location theorem of Subsection~\ref{sec:inputs} supplies the open-strip premise of Lemma~\ref{lem:support-9} for every primitive inducer, including conductor one, at every ordinate. The boundary input is separate, and no automorphic zero-location hypothesis enters this estimate.

\subsection{Orthogonality in the complementary modulus}

For fixed common prime-power parts, the two exclusive parts play symmetric roles. Each exclusive part is the variable over which we apply Parseval for the other factor.

\begin{lemma}\label{lem:partner-orthogonality}
Let $Y\ge1$, $0<\Delta_0<1/2$, and let $\mathcal S$ be any subset of the pairs with $D_+\in[Y,2Y]$ and $|r_0-1|\le\Delta_0$. For fixed smooth compact positive-box cutoffs $\phi_1,\phi_2$ and real $v_1,v_2$, set
\[
 U_D(a)=E_{D,a}(\phi_1(x)x^{iv_1}),\qquad
 Z_D(a)=E_{D,a}(\phi_2(y)y^{iv_2}),\qquad B_i=\log^2(2T+|v_i|).
\]
Under the polynomial length and modulus hypotheses of Lemma~\ref{lem:support-9}, for every $\delta>0$,
\begin{equation}\label{eq:partner-1}
 \sum_{(D_1,D_2)\in\mathcal S}
 \left|\sum_{a,b_0}^{*}F_{\boldsymbol{\mathfrak s}}(a,b_0)U_{D_1}(a)Z_{D_2}(b_0)\right|
 \ll B_1 B_2 Y^{1+\delta}(1+\Delta_0^{1/2}Y^{1/4}).
\end{equation}
The constant may depend on $\delta$, the twists, and the fixed data of Lemma~\ref{lem:support-9}.
\end{lemma}

\begin{proof}
Write $D_i=h_i d_i$, where $h_i$ contains the exact powers in $D_i$ of the primes common to both moduli. Thus $\operatorname{rad}(h_1)=\operatorname{rad}(h_2)$, $(h_1h_2,d_1d_2)=1$, and $(d_1,d_2)=1$. Use the trivial unit group at modulus one. The Chinese remainder rule \cite[(6.3)--(6.4)]{Bl}, as in Lemma~\ref{lem:support-13}, gives a normalized common factor on $(h_1,h_2)$ with first and second arguments multiplied respectively by
\[
 \varkappa_1=d_2\bar d_1^{\,2},\qquad \varkappa_2=d_1\bar d_2^{\,2}.
\]
Define $F_{\boldsymbol{\mathfrak s}}^{h_1,h_2}$ by the formula for $F_{\boldsymbol{\mathfrak s}}$ with moduli $h_i$. The common factor is $F_{\boldsymbol{\mathfrak s}}^{h_1,h_2}(\varkappa_1a,\varkappa_2b_0)$. Indeed, the scaling in Lemma~\ref{lem:support-13} moves a unit multiplier from the first argument to the third: scale $B_1$ and both $C_i$ by a lift of the unit, with the representative adjustments of that lemma. This scales $B'_1$ inversely and leaves $B'_2$ unchanged. The second multiplier already acts on $b_0$.

The two other normalized factors are
\begin{equation}\label{eq:partner-2}
 \frac{\Kl_2(\mathfrak s_1 h_2\bar h_1^{\,2}d_2,l_1a;d_1)}{d_1},\qquad
 \frac{\Kl_2(h_1\bar h_2^{\,2}d_1,\mathfrak s_2l_2b_0;d_2)}{d_2}.
\end{equation}
For the second expression we use the classical symmetry under inversion of the summation variable. All coprimality requirements follow from the decomposition. In each factor of \eqref{eq:partner-2}, the complementary variable has exponent one and its unit multiplier is fixed once the common parts and that factor's modulus are fixed. Let $c_{h_1,h_2}(\alpha,\gamma)$ be the normalized multiplicative Fourier coefficients of the fixed common function, and put $\Gamma(h_1,h_2)=\sum_{\alpha,\gamma}|c_{h_1,h_2}(\alpha,\gamma)|$. At the actual pair the coefficients differ only by the unit phases $\alpha(\varkappa_1)\gamma(\varkappa_2)$.

The coefficient of $\chi(a)$ in $\Kl_2(A,Ca;q_{\mathrm{ex}})/q_{\mathrm{ex}}$ is
\[
 \frac{\tau(\bar\chi;A)\tau(\bar\chi;C)}{q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})},\qquad
 \tau(\chi;k)=\sum_{z\bmod q_{\mathrm{ex}}}^*\chi(z)e^{2\pi i kz/q_{\mathrm{ex}}}.
\]
This follows by expanding the coefficient and changing variables from $a$ to $a/z$. If $A=A_0n$ with $n$ a unit and $A_0$ fixed, the coefficient has the form $c_{q_{\mathrm{ex}}}(\chi)\chi(n)$. By additive Parseval, $\sum_{k\bmod q_{\mathrm{ex}}}|\tau(\chi;k)|^2=q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})$. For $g=(C,q_{\mathrm{ex}})$, there are $\varphi(q_{\mathrm{ex}}/g)$ frequencies in the unit orbit of $C$, all with the same Gauss sum magnitude. Hence
\[
 |\tau(\chi;C)|^2\le q_{\mathrm{ex}}\varphi(q_{\mathrm{ex}})/\varphi(q_{\mathrm{ex}}/g)\le q_{\mathrm{ex}}g,
\]
since the ratio $\varphi(q_{\mathrm{ex}})/\varphi(q_{\mathrm{ex}}/g)$ is the size of a reduction kernel of size at most $g$. Thus the unit $A_0$ and the fixed $C=l_1$ or $\mathfrak s_2l_2$ give $|c_{q_{\mathrm{ex}}}(\chi)|\ll_{l_1,l_2}1/\varphi(q_{\mathrm{ex}})$, including at $q_{\mathrm{ex}}=1$.

Fix the common moduli and characters $\alpha,\gamma$, and then fix $d_1$. The first classical factor, paired with its discrepancy, gives
\[
 Q_{d_1,\alpha}(d_2)=\sum_{\chi\bmod d_1}c_{d_1}(\chi)\chi(d_2)
 \sum_{a\bmod h_1d_1}^{*}(\alpha\otimes\chi)(a)U_{h_1d_1}(a).
\]
The character $\alpha\otimes\chi$ is modulo $D_1$. Its paired discrepancy, including the principal subtraction when the character is principal, does not depend on $d_2$. By Lemma~\ref{lem:support-9} the inner sum is $O(B_1)$. Extend by zero off the units. Parseval over a period of $d_2$, using the bound for $c_{d_1}(\chi)$, gives $\sum_{d_2\bmod d_1}|Q_{d_1,\alpha}(d_2)|^2\ll B_1^2$. The analogous factor $Q'_{d_2,\gamma}(d_1)$ has squared sum $O(B_2^2)$ over a period. For each pair of moduli, the inner sum in \eqref{eq:partner-1} is the sum of the products $QQ'$ against the common coefficients and their unit phases.

On the band in question, $D_i\asymp_{l_1,l_2}Y$. For fixed $d_1$, the partners $d_2$ lie in an interval of length $O(\Delta_0Y/h_2)$. Each residue modulo $d_1$ occurs at most $O(1+\Delta_0 h_1/h_2)$ times. For fixed $d_2$, the reciprocal ratio also ranges over an interval of length $O(\Delta_0)$, so the partners $d_1$ lie in an interval of length $O(\Delta_0Y/h_1)$ and the multiplicity is $O(1+\Delta_0 h_2/h_1)$. There are at most $2Y/h_1$ first rows and $2Y/h_2$ second rows. The square root of the product of the multiplicities is bounded by a constant times $1+\Delta_0+\sqrt{\Delta_0}(\sqrt{h_1/h_2}+\sqrt{h_2/h_1})$. The two Parseval bounds and Cauchy--Schwarz over the pairs now give
\begin{equation}\label{eq:partner-3}
 \sum |QQ'|\ll B_1 B_2 Y
 \left((h_1h_2)^{-1/2}+\Delta_0^{1/2}(h_1^{-1}+h_2^{-1})\right).
\end{equation}
Further restrictions on the pair set can only decrease the squared sums. We take the common coefficient norm after applying \eqref{eq:partner-3} for each common character pair.

The common norm factors into local norms since the complementary unit twists only dilate the variables. At a good prime $\ell\nmid l_1l_2$ of exponents $(j,k)=(1,1)$ the local norm is exactly $(\ell+1)/\ell^2$, by the constant unit value in \cite[(1.3)]{BB}, used in Lemma~\ref{lem:support-24}. For all $j,k\ge1$, the local norm is at most
\[
 C_\zeta\ell^{\zeta(j+k)}\ell^{\min(j,k)/2}
                  \ell^{(v_\ell(l_1)+v_\ell(l_2))/2}\qquad(\zeta>0).
\]
To see this, use the Stevens estimate \cite[Lemma~5, equation~(4.1)]{BBM} in the form stated in Lemma~\ref{lem:support-24}. For local arguments $(A_0,B_0,C_0,D_0)$ at moduli $(E_1,E_2)=(\ell^j,\ell^k)$ the two argument factors are $(A_0C_0,[E_1,E_2])$ and $(B_0D_0,[E_1,E_2])$, with the least common multiple in both. Use integer lifts of the varying unit representatives. The Chinese remainder dilations are units, so $A_0,D_0$ have valuation zero and $C_0,B_0$ have valuations bounded respectively by $v_\ell(l_1),v_\ell(l_2)$. The bounds on the argument factors therefore hold also for $j\ne k$. The remaining gcd is $(E_1,E_2)=\ell^{\min(j,k)}$. After division by $E_1E_2$, character Parseval and Cauchy--Schwarz bound the local norm by at most $\sqrt{\varphi(E_1)\varphi(E_2)}\le\sqrt{E_1E_2}$ times the supremum of the normalized sum. This proves the displayed bound.

By separating finitely many small primes, we absorb the fixed local constants into an arbitrarily small power of $Y$. Consequently $\Gamma$ is bounded by an arbitrarily small power of $Y$ times the multiplicative weight $W_0$ with local factors $(\ell+1)/\ell^2$ at good $(1,1)$ and $\ell^{\min(j,k)/2}$ otherwise. For the sum of $W_0/\sqrt{h_1h_2}$ insert $(h_1h_2)^{-\varepsilon_{\mathrm E}}$ with $\varepsilon_{\mathrm E}>0$. Outside $(1,1)$ the local exponent before insertion is $-\max(j,k)/2\le-1$. Summing by the maximum gives $O_{\varepsilon_{\mathrm E}}(\ell^{-1-2\varepsilon_{\mathrm E}})$ from these terms. The good $(1,1)$ term is already $O(\ell^{-2})$.

For the sum of $W_0/h_1$ insert $h_2^{-1/4-\varepsilon_{\mathrm E}}$. The exponent $\min(j,k)/2-j-k/4$ is at most $-1$ outside $(1,1)$: it equals $-j/2-k/4$ for $j\le k$ and $-j+k/4$ for $j>k$. After extracting $\ell^{-1-\varepsilon_{\mathrm E}}$ the remaining factors are bounded by $2^{-\varepsilon_{\mathrm E}(k-1)}$ for $j\le k$, and by $2^{-\varepsilon_{\mathrm E}(k-1)}2^{-(j-k-1)}$ for $j>k$. The first region has at most $k$ terms at each fixed $k$, and the second yields a geometric sum in $j-k$. Thus both are summable. The good $(1,1)$ term is $O(\ell^{-9/4})$, and the finitely many exceptional local series converge as well. The transposed sum has the same bound. Since $h_i\le2Y$, removing the convergence factors and taking the losses small in terms of $\delta$ gives
\[
 \sum\frac{\Gamma(h_1,h_2)}{\sqrt{h_1h_2}}\ll Y^\delta,\qquad
 \sum\Gamma(h_1,h_2)(h_1^{-1}+h_2^{-1})\ll Y^{1/4+\delta}.
\]
Together with \eqref{eq:partner-3} these bounds prove \eqref{eq:partner-1}.
\end{proof}

\subsection{A common pointwise Fourier envelope}

A uniform bound on the Fourier norm of each kernel would not by itself allow us to sum over moduli at a fixed frequency. We instead dominate the transforms pointwise by a single integrable function.

\begin{lemma}\label{lem:partner-envelope}
Put $u=\log y$, $w=T\log(x/y)$ and use Fourier inversion with exponent $i(\alpha u+\beta w)$. After smooth replacement with value error $O_A((1+|\theta|)^{C_A}T^{-A})$ for any prescribed fixed $A$, the transforms of $G_{D_1,D_2}^{(\sigma)}$ for both signs $\sigma$ and all pairs in \eqref{eq:partner-A} are bounded in absolute value by a common nonnegative function $\mathcal M_T(\alpha,\beta;\theta)$, independent of the modulus pair and packet center. It satisfies
\begin{equation}\label{eq:partner-4}
 \int_{\mathbb R^2}\mathcal M_T(\alpha,\beta;\theta)
       \log^4(2T+|\alpha|+T|\beta|)\dd \alpha\dd \beta
 \ll (1+|\theta|)^C T^{-2+O(\varepsilon)}.
\end{equation}
\end{lemma}

\begin{proof}
Apply the localization of Subsection~\ref{sec:narrow-singles} and the per-pair analysis of Subsection~\ref{sec:narrow-strip}, before any arithmetic summation (see also the proof of Lemma~\ref{lem:support-106}). The hypotheses are the fixed compact positive box, fixed twists, polynomial length $X\ll T^{3.94}$ in the common rectangle, regular restriction after packet truncation, smooth weights, and uniform signed gaps stated above. The per-pair analytic steps hold on the entire strip, whereas the final arithmetic estimate of Lemma~\ref{lem:support-106} uses small moduli or exact alignment.

The separated integrals of Lemmas~\ref{lem:support-54} and~\ref{lem:support-22} have Bessel factor $Y_0$ or $K_0$ at $4\pi Z$, where for each internal sign vector
\[
\begin{gathered}
 r=r_0e^{w/(3T)},\qquad L_1=\log r+t_1,\quad L_2=-\log r+t_2,\quad L_3=\log r+t_2-t_1,\\
 Z^2=(l_2Xe^uD_1/D_2^2)r e^{-t_2}\prod_i|1+\varepsilon_i e^{L_i}|.
\end{gathered}
\]
The spectral amplitude has bounded $L^1$ norm, with order-$j$ spectral derivatives of $L^1$ norm $O_j(T^{-j(1-\eta)})$. Its phase is $e^{-i\kappa\cdot t}$ and the three root frequencies have size $T$. Insert the smooth cutoffs $|t_i|\le2\rho_T$, with $\rho_T=T^{-1+2\eta}$, and $|w|\le2T^\varepsilon$. Spectral integration by parts against locally integrable logarithmic singularities gives rapid error for the first cutoff. The Schwartz estimates for the height overlap, obtained by integration by parts in $v$, give rapid error for the second. For the all-positive branch the $t$ gradient of $Z$ vanishes at zero, and positive-order derivatives of $Z$ in a scaled root direction are $O_j(\rho_T^2\sqrt{X/D_+})$. The root-direction integration by parts of Lemma~\ref{lem:support-106} gives rapid value for this branch.

For one or two negative signs, use a smooth cutoff supported in $Z\le2T^{30\varepsilon}$ and equal to one for $Z\le T^{30\varepsilon}$. On the discarded part the shortest negative affine distance $s$ is bounded below polynomially and is $O(T^{-1+10\varepsilon})$. In a direction varying only that form among the negative forms, scaled by $s$, the derivative of either Bessel phase has magnitude $\asymp Z$ and dominates the spectral derivative $O(Ts)$. At order $j$ the scaled cutoff derivatives are bounded by $T^{10j\varepsilon}$. Repeated integration by parts with the large-argument symbols gives rapid value, as does the exponential decay for $K_0$, by the argument of Lemma~\ref{lem:support-106}. For three negatives there is no need for this cutoff: by \eqref{eq:partner-A}, $Z\ll T^{15\varepsilon}T^{.47}/\sqrt{D_+}\ll T^{15\varepsilon}$.

For each negative sign, remove $|L_i|\le T^{-A_0}$ with a smooth transition. At fixed $x,y$ the union of the removed strips has $t$ area $O(\rho_T T^{-A_0})$, and slicing in $t$ gives $L^2$ norm $O(\rho_T(1+\log T))$ for the logarithmic majorant. Cauchy--Schwarz gives an error $O(\rho_T^{3/2}T^{-A_0/2}(1+\log T))$ times the polynomial shift bound. Take $A_0$ large enough for the prescribed error. All these replacements are made in the individual sign branches before testing against the measures.

For fixed $(t,\kappa)$, partition the remaining test into signed dyadic cells for the negative distances, as in Lemma~\ref{lem:support-106}. The scales belong to a fixed list between $cT^{-A_0}$ and $O(T^{-1+10\varepsilon})$, with $O_{A_0}(\log T)$ choices per form. If $s$ is the shortest scale, the $w$ support has diameter $O(\lambda_s)$, where $\lambda_s=\min(T^\varepsilon,Ts)$, since $|\partial_wL_i|=1/(3T)$. Translate and rescale the interval by $\lambda_s$. In the resulting coordinates $(u,\widetilde w)$ the support lies in a fixed bounded rectangle. The log affine distances and the cell cutoffs have bounded positive-order derivatives, and the Bessel sign coefficient is constant. The argument lies between $T^{-O(A_0)}$ and $T^{O(\varepsilon)}$. The Bessel bounds of Lemma~\ref{lem:support-106} give $(1+|\theta|)^C T^{O(\varepsilon)}$ for the scaled test and its derivatives through order four. These bounds include either shift phase, the two orders of the spatial cutoffs, the scaled height derivatives (powers of $T^\varepsilon$), and the $Z$ cutoff at its transition. The removals of the singular lines make the compact test smooth across the cell boundaries.

Integrate by parts twice in each coordinate with large frequency and use the trivial bound in a coordinate with small frequency. The frozen cell transform is bounded by
\[
 C(1+|\theta|)^C T^{O(\varepsilon)}\lambda_s
   (1+|\alpha|)^{-2}(1+\lambda_s|\beta|)^{-2}.
\]
Translation contributes only a unit phase. Integrating this bound against the absolute spectral amplitude over the truncated $t$ square contributes $O(\rho_T^2)$. Sum the resulting envelopes over the whole fixed list of dyadic scale tuples and the finite sign branches. Because each bound depends on the scale but not on the location of the cell, the resulting envelope is independent of the particular pair and center.

For each scale substitute $\beta'=\lambda_s\beta$, canceling the prefactor $\lambda_s$. Since $\lambda_s^{\pm1}$ are polynomial in $T$, the logarithmic weight is bounded by a constant times $(\log(2T)+\log(2+|\alpha|+|\beta'|))^4$. Its integral against the product-decay density is $O((\log T)^4)$. Absorbing the polylogarithmic cell count and using $\rho_T^2=T^{-2+4\eta}$ proves \eqref{eq:partner-4}. The smooth compact cell inversion and the integrable envelope justify pointwise inversion after the kernel integration, including at prime atoms.
\end{proof}

\subsection{The residual sum and the simple-zero threshold}\label{sec:partner-assembly}

The common envelope permits the arithmetic estimate at each frequency. The resulting power saving holds uniformly on the comparison set, as required to transfer the energy bound to the natural family.

\begin{proposition}\label{prop:partner-residual}
In the setting of Appendix~\ref{app:partner}, the residual of \eqref{eq:narrow-A} satisfies
\[
 \sup_\omega|\mathcal R^{(2),\mathrm{large}}_{\omega,T}(P,V)|=o(1)
\]
with the normalization and summation of \eqref{eq:extended-cap-4}. In the natural family,
\[
 \kappa_3\ge 2-C_{1.3054}(f_*)>0.81530203155.
\]
\end{proposition}

\begin{proof}
Choose fixed cutoffs $\phi_1,\phi_2$ equal to one on the projections of the compact box. Inversion uses
\[
 e^{i(\alpha u+\beta w)}=x^{iT\beta}y^{i(\alpha-T\beta)}.
\]
Thus for either ordered test, \eqref{eq:partner-test-plus} or \eqref{eq:partner-test-minus}, the smooth replacement for $G_{D_1,D_2}^{(\sigma)}$ pairs the measures exactly as in \eqref{eq:partner-1}, with $v_1=T\beta$ and $v_2=\alpha-T\beta$. The product $B_1B_2$ is bounded by the logarithmic weight of \eqref{eq:partner-4}. Take the common envelope outside the modulus sum, apply \eqref{eq:partner-1} at the fixed frequencies, and integrate using \eqref{eq:partner-4}. Compact localization, finite sets of moduli and unit classes, and the absolute envelopes justify these interchanges. Rapid value replacements remain negligible after summation: the total variation summed over unit classes of each modulus is $O(\sqrt X\log(2X))$ on the box, the defining arithmetic sum has polynomial size, and all moduli and counts are polynomial. This argument retains $p=q$.

On a dyadic band $D_+\asymp Y$, take $\Delta_0=T^{-1+10\varepsilon}$. Before normalization and shift integration the bound is
\[
 (1+|\theta|)^C T^{-2+O(\varepsilon)}
      \big(Y^{1+\delta}+T^{-1/2+5\varepsilon}Y^{5/4+\delta}\big).
\]
At $Y\ll XT^{-2+C_s\eta}\ll T^{1.94+C_s\eta}$ the exponents before the small losses are $-.06$ and $-.075$. Choose $\delta,\varepsilon$ and then $\eta$ sufficiently small to retain a strict power saving. Summing the bands, the $O(\log T)$ high boxes, the fixed finite tilt expansion, all four geometric signs, and both signed height pairings preserves that saving. The fixed smooth compact $V$ gives a Schwartz weight $\check V$, so the polynomial factors in $\theta$ are integrable against $L^{-2}\check V(\theta)\dd \theta$. The estimate is uniform on the whole comparison set and in particular proves the nonpositive real limsup in \eqref{eq:narrow-upper}.

By Appendix~\ref{app:extended-sum}, the full remainder differs from the residual on \eqref{eq:narrow-A} by uniform $o(1)$ with these lengths, signs, cutoffs, normalization, and equal-prime convention. For the low-box application of Appendix~\ref{app:small-entries} in Appendix~\ref{app:extended-cap}, use a fixed margin $\varepsilon_{\mathrm{tr}}/2$ after allowing for the fixed multiples, take $0<\upsilon<\varepsilon_{\mathrm{tr}}/4$, and then make the packet loss sufficiently small. Subdivide the first variable compactly inside local $[X,2X]$ intervals and take the second cutoff in the same interval, equal to one near the first support. Ratios outside that neighborhood have rapid height decay. This gives the common-prime-interval hypothesis without changing \eqref{eq:narrow-A}.

By Appendix~\ref{app:extended-cap}, the full first-prime square is
\[
 a(P)\|H\|_2^2\int\min(|u|,1)V(u)\dd u+o(1).
\]
It bounds the cuspidal square only after the full contributions have been summed, since it is the nonnegative tilted squares on the two Eisenstein spectra that may then be discarded. Apply Lemma~\ref{lem:support-28} to the nonnegative cuspidal statistic, using the statistic itself as the polynomially bounded majorant. The estimate is uniform on the supports of both the smooth spectral test and its comparison majorant, and the regular nested sets satisfy the signed gaps. Lemma~\ref{lem:support-44} supplies polynomial spectral counts and reciprocal weights, while Lemma~\ref{lem:support-25} gives packet cusp mass $1+o(1)$. The physical tilted mean divides by $a(P)+o(1)>0$. The cuspidal prime-power norm reduction and exact height Fourier cutoff of Appendix~\ref{app:extended-cap} give the fixed-trim energy bound for $V$ with constant
\[
 V(0)+\int\min(|u|,1)V(u)\dd u.
\]
The prime and gamma frequencies are disjoint, and $V(0)$ is the gamma contribution.

To pass from $V$ to $W$, note that $W$ is continuous by $L^1$ translation continuity and boundedness of $f_{*,b}$. Convolve with even nonnegative approximate identities and add the uniform approximation error times a fixed even nonnegative smooth bump equal to one on $[-b,b]$. With the supports sufficiently small in the convolutions and the bump supported in $[-b',b']$, this gives admissible majorants converging uniformly to $W$. By monotonicity of the energy integral in Lemma~\ref{lem:support-16}, we may take $T\to\infty$ for each fixed majorant and then pass to $W$. The autocorrelation formula identifies the resulting constant as $C_b(f_*)$ of Lemma~\ref{lem:support-71}.

Lemma~\ref{lem:count} supplies the formwise count on the fixed interval and its subintervals, with $M=TL/(2\pi)$, and Lemma~\ref{lem:support-37} supplies the first trace. Apply Lemmas~\ref{lem:zero-reward-finite} and~\ref{lem:zero-reward-trim} to the operator of Lemma~\ref{lem:support-16} with the fixed-trim bound just proved. The local tilted harmonic lower limit for the simple critical-line ratio is at least $2-C_b(f_*)$. Use the fixed admissible tilts of Lemma~\ref{lem:adj-three} to approximate the natural mean of this bounded ratio, taking the lower limit in $T$ for each tilt before passing to the approximation limit. The sharp transfer in Lemma~\ref{lem:transfer}, as in the proof of Lemma~\ref{lem:simple-three}, then gives the claimed bound for the natural family. In particular, the adjoint weights approximate the bounded ratio rather than the unbounded energy. Lemma~\ref{lem:support-71} yields $C_{1.3054}(f_*)<1.18469796845$, giving the stated strict numerical inequality.
\end{proof}
\section{Discrepancy estimates for the spherical energy}\label{app:distinct-discrepancy}

We estimate the discrepancy terms in the geometric expansion of
Appendix~\ref{app:extended-cap}. A rapid error in value means an error
$O_J((1+|\theta|)^{C_J}T^{-J})$ for every prescribed $J$, with the fixed
packet truncation and cutoffs chosen for that $J$. Fourier transforms in
spatial logarithms use radian frequencies. In two variables our convention is
\[
 \widehat f(\alpha,\beta)=\int f(u,w)e^{-i(\alpha u+\beta w)}\dd u\dd w,
\]
with inverse factor $(2\pi)^{-2}$. The Fourier frequencies in this section
are distinct from the spectral variables of the packet.

\subsection{The equal-prime contribution}

The double discrepancy includes pairs in which both prime measures have
an atom at the same prime. We bound this part of the geometric expansion
separately from the Kronecker term in the trace formula.

\begin{lemma}\label{lem:geometric-equal-prime}
Take the full identity-normalized level-one spherical $\GL(3)$ Gaussian
packets of Lemma~\ref{lem:support-54}, with compact regular centers, a fixed
regular enlargement, and sufficiently small fixed width loss $\eta>0$.
Fix positive integers $l_1,l_2$ and a smooth box test on a compact subset
of the positive quadrant for $(x,y)=(p/X,q/X)$, where
$T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{4.54}$ and $0<\varepsilon_{\mathrm{tr}}<1/10$. Test the entry
at $(l_1p,1),(l_2q,1)$ by
\[
 \frac{\log p\log q}{\sqrt{pq}}\mathcal A(x,y)
 \int H(v)H\bigl(v+\theta/(3T\log T)\bigr)(p/q)^{-i\sigma Tv}\dd v,
\]
where $H$ is fixed, real, smooth, and compactly supported, $\sigma=\pm1$,
and $\mathcal A$ is smooth and compactly supported with each fixed seminorm
bounded by a power of $1+|\theta|$. In the long rectangle of
Lemma~\ref{lem:support-54}, split the unit-class prime measures into means
and discrepancies. The restriction of the double discrepancy to $p=q$ is
$O((1+|\theta|)^C T^{-c})$ for some $c>0$, uniformly in the packet centers,
including when $l_1\ne l_2$. This restriction belongs to the geometric
contribution, not to the Kronecker term.
\end{lemma}

\begin{proof}
Any product with a Lebesgue density in at least one variable gives zero
mass to the diagonal, by Fubini on the compact box. On the diagonal of the
atomic product the prime weight is exactly $(\log p)^2/p$, times the
remaining bounded tests. The rectangle has $D_i\le U_*$ with
$U_*\ll XT^{-2+C_s\eta}$, so the primes on the box exceed both moduli for
large $T$. By Lemma~\ref{lem:support-24}, the arithmetic weight is
$O(T^\varepsilon w(D_1)w(D_2))$ for arbitrarily small fixed $\varepsilon>0$,
where $w(D)=(D^\square)^{1/4}/\sqrt D$ as in
Lemma~\ref{lem:support-14}.

On the atomic diagonal the ratio in Lemma~\ref{lem:support-22} is
$R_{\mathrm{Bes}}=(l_1/l_2)^{1/3}D_2/D_1$, independent of $p$. The spectral integral
representation, derivative bounds, and regular support required there
come from Lemma~\ref{lem:support-54}, and the arguments are bounded above
and below by powers of $T$. Choose small fixed $\delta>0$ and
$\eta<\delta/20$. Lemma~\ref{lem:support-22} bounds each signed kernel by
$O(T^{-2+\delta})$, with the additional factor
$(T\min(1,|R_{\mathrm{Bes}}-1|))^{-1}$ outside $|R_{\mathrm{Bes}}-1|\le T^{-1+\delta}$.

By Lemma~\ref{lem:support-14} and dyadic subdivision, the sum of the
arithmetic weights over $|R_{\mathrm{Bes}}-1|\le s\le1/2$ is
$O(T^{O(\varepsilon)}(1+sU_*))$. The innermost band thus contributes at most
$T^{-2+\delta+O(\varepsilon)}(1+T^{-1+\delta}U_*)$. Each intermediate dyadic
band with $|R_{\mathrm{Bes}}-1|\asymp s$ contributes at most
$T^{-2+\delta+O(\varepsilon)}(1+sU_*)/(Ts)$. For $|R_{\mathrm{Bes}}-1|>1/2$ the unrestricted
weight sum is $O(T^{O(\varepsilon)}U_*)$ by the same lemma, and the kernel
contributes a factor $O(T^{-3+\delta})$. Summing these bounds gives an
absolute signed-kernel sum of
\[
 O\bigl(T^{-2+2\delta+O(\varepsilon)}(1+U_*/T)\bigr).
\]
Since $U_*/T\ll T^{1.54+C_s\eta}$, this saves a fixed power for sufficiently
small losses. The sum of $(\log p)^2/p$ on the compact box is
$O(\log^2(2X))$ by comparison with the sum over all integers there. The
height and box tests contribute at most a fixed power of $1+|\theta|$.
\end{proof}

\subsection{Fourier bounds after averaging one variable}

Integration against one mean leaves a one-variable test for the other
prime measure. The change of variables to the logarithmic ratio lets us
estimate the Fourier transform of this test without a loss from the
large Bessel argument.

\begin{lemma}\label{lem:single-mean-fourier}
Take the identity-normalized regular level-one $\GL(3)$ packets of
Lemma~\ref{lem:support-54} and their separated signed long transforms
$\mathcal K^{\mathrm{long}}(x,y)$ at indices $(l_1Xx,1),(l_2Xy,1)$, with $l_1,l_2$ fixed positive
integers. Regard $\mathcal K^{\mathrm{long}}$ as a kernel in the positive real variables $x,y$, with
the long-transform arguments prescribed in that lemma. Assume
$x,y\in[1,2]$, $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{4.54}$ for fixed
$0<\varepsilon_{\mathrm{tr}}<1/10$, and $D_i\le U_*\ll XT^{-2+C_s\eta}$ for sufficiently
small fixed $0<\eta<0.001$.

Fix real $H\in C_c^\infty((-1,1))$ and $\sigma=\pm1$, and put
\[
 B_\theta(w)\coloneqq\int H(v)H\bigl(v+\theta/(3T\log T)\bigr)
 e^{-i\sigma wv}\dd v.
\]
Let $\mathcal A$ be smooth and supported in $(1,2)^2$, with fixed seminorms
bounded by powers of $1+|\theta|$. After a rapid uniform replacement of
$\mathcal K^{\mathrm{long}}$ in value, the test
\begin{equation}\label{eq:single-mean-fourier-1}
 F(z)=\int \mathcal A(e^z,y)(e^z y)^{-1/2}
 B_\theta(T\log(e^z/y))\mathcal K^{\mathrm{long}}(e^z,y)\dd y
\end{equation}
admits pointwise Fourier inversion and satisfies
\begin{equation}\label{eq:single-mean-mass}
 \int |\widehat F(\xi)|\log^2(2T+|\xi|)\dd\xi
 \ll (1+|\theta|)^C T^{-3+4\eta}\log^3(2T),
\end{equation}
where $\widehat F(\xi)=\int F(z)e^{-i\xi z}\dd z$. The same bound holds with
the mean and discrepancy variables exchanged.

If $r_0=(l_1/l_2)^{1/3}D_2/D_1\notin[1/4,4]$ and
$D_+=\max(D_1,D_2)>T^{0.64}$, then the signed kernel itself is
$O_J(T^{-J})$ in value on the whole box for each fixed $J$.
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:support-54} and~\ref{lem:support-22} express the kernel as a
fixed finite sum of spectral integrals with linear phase
$e^{-i\kappa\cdot t}$. The spectral amplitudes have bounded $L^1$ norms
and order-$j$ derivatives with $L^1$ norms $O_j(T^{-j(1-\eta)})$.
Also $|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\gg T$. Put
\[
 r\coloneqq r_0(x/y)^{1/3},\qquad y_2\coloneqq l_2XyD_1/D_2^2,
 \qquad (L_1,L_2,L_3)\coloneqq(\log r+t_1,-\log r+t_2,\log r+t_2-t_1).
\]
Each order-zero Bessel function $Y_0$ or $K_0$ has argument $4\pi Z$, where
$Z^2=y_2r e^{-t_2}\prod_{i=1}^3|1+\varepsilon_i e^{L_i}|$ for signs
$\varepsilon_i=\pm1$. Its coefficient is bounded and depends only on the
signs of the affine forms $L_i$.

Set $\rho_T\coloneqq T^{-1+2\eta}$. We insert a smooth cutoff to
$|t_i|\le2\rho_T$ that is one on $|t_i|\le\rho_T$. Differentiation in
$\kappa$ gives arbitrary decay in $1+T^{1-\eta}|t|$ after the spectral
integration. The small-argument logarithmic expansions and the bounded
large-argument values of $Y_0,K_0$ give the absolute majorant
\[
 O\Bigl(1+\log T+|t|+
       \sum_{\varepsilon_i=-1}\log^+(1/|L_i|)\Bigr).
\]
On a square of side $s\le1$ each singular logarithm has integral
$O(s^2(1+|\log s|))$, by slicing in a coordinate in which $L_i$ has slope
of magnitude one. Subdivision into unit squares gives polynomial growth
on larger squares. Since $T^{1-\eta}\rho_T=T^\eta$, the cutoff therefore
introduces only a rapid error in value.

In \eqref{eq:single-mean-fourier-1} change the mean variable from $y$ to
$w=T\log(x/y)$; the absolute Jacobian is $y/T$. For the exchanged pairing
it is $x/T$. At fixed $w,t$ the Bessel coefficient is constant in $z$ and
$Z=\zeta e^{z/2}$ with $\zeta$ independent of $z$. Apart from
$B_\theta(w)/T$, the remaining factor multiplying the Bessel function is
a compact smooth test in $z$, with fixed derivatives bounded up to
polynomial shift losses because $|w/T|\le\log 2$ on its support.

For $\zeta$ larger than a fixed constant the product of this test with the
Bessel function has $L^2$ norm $O((1+|\theta|)^C\zeta^{-1/2})$ and third
derivative of $L^2$ norm $O((1+|\theta|)^C\zeta^{5/2})$. These estimates
follow from the exponential decay of $K_0$ and the large-argument waves
of $Y_0$, whose amplitudes and fixed ordinary derivatives are
$O(u^{-1/2})$ at argument $u$. Plancherel and Cauchy--Schwarz on
$|\xi|\le\zeta$ give a weighted Fourier $L^1$ bound
$O((1+|\theta|)^C\log^2(2T+\zeta))$. On
$2^j\zeta<|\xi|\le2^{j+1}\zeta$, the third derivative gives the same
bound times $O(2^{-5j/2}(1+j)^2)$: the derivative supplies the cube of
the inverse frequency, and the square root of the frequency interval
contributes $(2^j\zeta)^{1/2}$.

For small $\zeta>0$, both $L^2$ norms are
$O((1+|\theta|)^C(1+\log^+(1/\zeta)))$ by the small-argument expansions.
Apply the Fourier estimate with radius one. The lines on which $\zeta=0$
have two-dimensional $t$ measure zero, and the preceding slicing bound
gives an integral $O(\rho_T^2\log(2T))$ for the small-argument logarithm over
the cutoff square. There, $\zeta$ is also bounded above by a power of $T$.
Two integrations by parts in $v$ show that $\int |B_\theta(w)|\dd w$ is
uniformly bounded. Integration with $T^{-1}|B_\theta(w)|$ and the bounded
spectral $L^1$ mass now gives \eqref{eq:single-mean-mass}, since
$T^{-1}\rho_T^2=T^{-3+4\eta}$. The resulting absolute Fourier majorant
justifies integrating the pointwise inversion identities for the frozen
tests, including at prime atoms.

For the final assertion, $r>2$ or $r<1/2$ throughout the box. For $r>2$,
extract the dominant exponentials from factors $1$ and $3$ of $Z^2$.
The resulting factor multiplying $y_2r^3$ is bounded away from zero and
its positive-order $t$ derivatives are $O_j(r^{-1})$. For $r<1/2$, extract
the dominant exponential from factor $2$. The resulting factor
multiplying $y_2$ is bounded above and below by positive constants and
its positive-order $t$ derivatives are $O_j(r)$. Thus $Z$ is bounded above
and below by powers of $T$. All positive-order $t$ derivatives are
$O_j(\sqrt{X/D_+})$, using $\sqrt{y_2r}$ for $r>2$ and $r\sqrt{y_2}$ for
$r<1/2$.

Let $f(a)=a/(1+a)$. Differentiating the product for $Z^2$ and using
$f(a^{-1})=1-f(a)$ gives
\[
 2\nabla_t\log Z\big|_{t=0}
 =\bigl(f(\varepsilon_1r)-f(\varepsilon_3r),
         f(\varepsilon_3r)-f(\varepsilon_2r)\bigr).
\]
Two signs agree, so the directional derivative vanishes at zero in one
of the directions $(1,0),(0,1),(1,1)$. In $t/\rho_T$ coordinates all
positive-order derivatives of $Z$ in that direction are
$O_j(\rho_T^2\sqrt{X/D_+})=O_j(T^{4\eta-0.05})$. For the first derivative
use its vanishing at zero and the Hessian, and for the higher derivatives
use the powers of $\rho_T$ from scaling. For small $Z$ the Bessel
logarithmic-derivative bounds apply because the scaled logarithmic
derivatives of the nonsingular factors are bounded. For large $Z$ the
ordinary Bessel derivatives are bounded. The sign coefficient is
constant on the cutoff square, so the amplitude with its cutoff has
fixed directional derivatives $O_j(1+\log T)$. Repeated integration by
parts in the chosen direction $e$ gains arbitrary powers of
$(\rho_T|\kappa\cdot e|)^{-1}\ll T^{-2\eta}$.
\end{proof}

\subsection{Character sums after one average and at exact alignment}

Averaging over a unit variable reduces the sum of the character
coefficients needed for the single discrepancy. Exact alignment of the
moduli gives a different reduction that retains both unit variables.

\begin{lemma}\label{lem:single-mean-character}
Fix positive integers $l_1,l_2$ and signs $\mathfrak s_1,\mathfrak s_2$. On the product of the
unit groups modulo $D_1,D_2$, put
\[
 F_{D_1,D_2}(a,b)\coloneqq
 \frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2b,l_1a,1;D_1,D_2)}{D_1D_2},
\]
where $\Kl_3$ is the long sum of Lemma~\ref{lem:support-13}. On either unit
group or their product use normalized counting measure, and let
$\|\cdot\|_{\rm ch,1}$ denote the sum of absolute multiplicative Fourier
coefficients. Write $\E_a$ and $\E_b$ for the unit averages in the
respective variables. For $Y\ge1$ and $\delta>0$, the sum of either
$\|\E_b F_{D_1,D_2}\|_{\rm ch,1}$ or
$\|\E_a F_{D_1,D_2}\|_{\rm ch,1}$ over $D_i\le Y$ is
$O_{l_1,l_2,\delta}(Y^{1+\delta})$. If the sum is further restricted to
$C^{-1}\le D_1/D_2\le C$ for $C\ge1$, it is
$O_{l_1,l_2,C,\delta}(Y^\delta)$.
\end{lemma}

\begin{proof}
The twisted Chinese remainder factorization of
Lemma~\ref{lem:support-13} reduces both estimates to local character
norms. At a prime $\ell$, write $j,k$ for the exponents on the unaveraged
and averaged sides, respectively, and call $\ell$ good if
$\ell\nmid l_1l_2$. The local calculations of Lemma~\ref{lem:support-100}
give a norm of at most one when only the unaveraged side has positive
exponent. When only the averaged side has positive exponent, the factor
vanishes for $k\ge2$; for $k=1$ it is at most $1/[\ell(\ell-1)]$ at good
primes and $1/\ell$ at the other primes. At a good prime with
$(j,k)=(1,1)$ the norm is $(\ell+1)/\ell^2$.
For common prime factors, the same lemma gives
$O_\gamma(\ell^{\gamma(j+k)})$ for $j\ge k$, with fixed twist factors.
When $k>j$ the norm vanishes at a good prime, and at a bad prime it
vanishes for $k\ge2+v_\ell(l)$, where $l$ is the averaged twist.
These facts hold in both orientations by interchanging the moduli and
argument pairs as in Lemma~\ref{lem:support-100}.

We refine the local bound at good primes with $j\ge k\ge2$. The average
and the independent unit scaling on the averaged side in
Lemma~\ref{lem:support-13} insert normalized Ramanujan factors
$R_k(B_2)R_k(B'_2)$. Unit twists leave these factors unchanged. After
transposition the surviving unit variable may occur in $B_1$ instead
of $B'_1$; the calculation treats both. Subtracting the complete sum
over nonunits from the complete sum shows that $R_k$ is $1$ at zero,
$-1/(\ell-1)$ at valuation $k-1$, and zero otherwise. Hence only
$B_2,B'_2$ divisible by $\ell^{k-1}$ contribute. In particular $C_2$ is a
unit and $B'_2=-B_1/C_2\pmod{\ell^k}$, so $\ell^{k-1}\mid B_1$. Then $C_1$
is a unit and $B'_1=-B_2/C_1\pmod{\ell^j}$. For given $B_1,B_2,C_2$,
dividing the defining congruence by $\ell^k$ determines at most one
$C_1\bmod\ell^j$.

For each unit $C_2$, the sum of the absolute first Ramanujan factor over
$B_2\bmod\ell^k$ is $2$. The sum of the absolute second factor over
$B_1\bmod\ell^j$ is $2\ell^{j-k}$, since reduction modulo $\ell^k$ has
fibers of size $\ell^{j-k}$. Counting at most $\ell^k$ choices of $C_2$
and dividing by $\ell^{j+k}$ gives the pointwise bound $4\ell^{-k}$.
Both $B_1$ and $B'_1$ are divisible by $\ell^{k-1}$, so the remaining
unit function descends to modulus $\ell^{j-k+1}$. Character Parseval and
Cauchy--Schwarz then give a norm at most $4\ell^{-k+(j-k+1)/2}$.

Number the unaveraged modulus first and write $D_i=c_i d_i$, with $c_i$
supported on shared primes and $d_i$ on the primes exclusive to $D_i$.
Let $n(c_1,c_2)$ be the product of the common local norms. For each
$d_2$ in the support the averaged exclusive weight is
$O_\gamma(Y^\gamma d_2^{-2})$, after absorbing the fixed bad primes and
factors $(1-1/\ell)^{-1}$. On the comparable range the number of
choices of $d_1$ is at most $Cc_2d_2/c_1$. Thus the sum over the exclusive
factors is $O_\gamma(Y^\gamma\log(2Y)c_2/c_1)$, with $C$ fixed.
Insert $c_1^{-\alpha}$, for fixed $\alpha>0$, in the remaining sum of
$n(c_1,c_2)c_2/c_1$. At a good prime the term for $(1,1)$ is
$O(\ell^{-1-\alpha})$. For $j\ge2,k=1$ the terms are
$O(\ell^{1-j-\alpha j+\gamma(j+1)})$ and sum to
$O(\ell^{-1-\alpha})$ for sufficiently small $\gamma$ relative to
$\alpha$. For $j\ge k\ge2$ the refined estimate gives exponent
$(1-j-k)/2-\alpha j$, so these terms sum to $O(\ell^{-3/2})$.
At the bad primes the local sums converge by the crude bound for
$2\gamma<\alpha$ and the finite set of possibilities with $k>j$.
Removing the inserted weight multiplies the bound by at most $Y^\alpha$.

Without comparability there are at most $Y/c_1$ choices of $d_1$, and
the exclusive weight $d_2^{-2}$ sums absolutely. In the sum of
$n(c_1,c_2)/c_1$, the term $(1,1)$ at a good prime is $O(\ell^{-2})$,
and the terms with $j\ge2$ sum to
$O(\sum_{j\ge2}j\ell^{-j+2\gamma j})=O(\ell^{-2+4\gamma})$ for small
$\gamma$. The bad local sums again converge. Choosing the losses small
compared with $\delta$ proves both estimates, including the case of an
empty common factor or a modulus-one group.
\end{proof}

\begin{lemma}\label{lem:aligned-character}
Fix coprime positive integers $a,a_2$, positive twists $l_1,l_2$, and signs
$\mathfrak s_1,\mathfrak s_2$. On the two unit groups let
\[
 F_{D_1,D_2}(u,v)=\frac{\Kl_3(\mathfrak s_1,\mathfrak s_2l_2v,l_1u,1;D_1,D_2)}{D_1D_2},
\]
with $\Kl_3$ as in Lemma~\ref{lem:support-13}. For $Y\ge1$ and every
$\delta>0$, the two-variable character norm satisfies
\[
 \sum_{h\le Y}\|F_{ah,a_2h}\|_{\rm ch,1}
 \ll_{a,a_2,l_1,l_2,\delta}Y^{1/2+\delta}.
\]
\end{lemma}

\begin{proof}
By the Chinese remainder factorization of Lemma~\ref{lem:support-13}, the
character norm factors into local norms. The accompanying unit dilations
preserve each norm. At a prime $\ell\nmid aa_2l_1l_2$ with $j=v_\ell(h)=1$,
the normalized sum is the constant $(\ell+1)/\ell^2$ by
Lemma~\ref{lem:support-100}.

For $j\ge2$ at such a prime, put $D_\ell=\ell^j$, the common modulus. In the
defining sum of Lemma~\ref{lem:support-13}, if $B_1$ is a unit then
$B_2=0$ and $C_1=-C_2\pmod D_\ell$, with $C_2$ a unit. Consequently $B'_1=0$
and $B'_2=-B_1/C_2$. For fixed $B_1$ the sum over $C_2$ is a Ramanujan sum
at a unit argument modulo $\ell^j$, hence zero for $j\ge2$. If $B_2$ is a
unit then $B_1=0$ and $C_2=-C_1$, with $C_1$ a unit. Now $B'_2=0$ and
$B'_1=-B_2/C_1$, so the sum again vanishes by the unit Ramanujan sum,
whose twist coefficient is a unit. In the remaining case both $B_i$
are divisible by $\ell$, both $C_i$ are units, and both $B'_i$ are
also divisible by $\ell$. The dependence of the phase on either unit
variable therefore descends to modulus $D_\ell/\ell$.

Parseval and Cauchy--Schwarz bound the local character norm by $D_\ell/\ell$
times the supremum of the normalized sum. The Stevens bound from the
proof of Lemma~\ref{lem:support-100} gives
$O_\gamma(\ell^{-j/2+2\gamma j})$ for this supremum, so the norm is
$O_\gamma(\ell^{j/2-1+2\gamma j})$. At a prime dividing $aa_2l_1l_2$, the
same bound of Stevens and Parseval on the full unit groups give a norm
$O_{a,a_2,l_1,l_2,\gamma}(\ell^{j/2+2\gamma j})$. Here $(a,a_2)=1$ makes the
smaller exponent $j$, while the excess exponents and the twist
valuations are fixed.

Insert the weight $h^{-1/2-\delta}$. At a good prime the $j=1$ term is
$O(\ell^{-3/2-\delta})$, and the terms $j\ge2$ sum to
$O_\gamma(\ell^{-1-2(\delta-2\gamma)})$ if $2\gamma<\delta$. The latter
inequality also ensures convergence of the local series at the finitely
many other primes. The weighted infinite sum converges by the Euler
product. On $h\le Y$, removing the weight multiplies the bound by at most $Y^{1/2+\delta}$.
\end{proof}

\subsection{Two-variable Fourier bounds and localization}

For the double discrepancy we retain both spatial logarithms. Rescaling
the logarithm of the ratio separates the Fourier scales of the two
variables and gives an improved bound when the Bessel factors are
nonsingular.

\begin{lemma}\label{lem:double-log-fourier}
Take the separated signed long kernels of Lemma~\ref{lem:support-54} at
indices $(l_1Xx,1),(l_2Xy,1)$ for fixed positive integers $l_1,l_2$, with
fixed compact regular packet centers and enlargement and sufficiently
many fixed root zeros. Take $0<\eta<\varepsilon/10$ with $\varepsilon$
sufficiently small, $0<\varepsilon_{\mathrm{tr}}<1/10$,
$T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{4.54}$, and $D_i\ll XT^{-2+C_s\eta}$ in the
rectangle of Lemma~\ref{lem:support-54}. Let $A(x,y)$ be supported on a
fixed compact positive box, with fixed smooth seminorms bounded by
powers of $1+|\theta|$. For real $H\in C_c^\infty((-1,1))$ and
$\sigma=\pm1$, multiply the kernel by
\[
 A(x,y)(xy)^{-1/2}\int H(v)H\bigl(v+\theta/(3T\log T)\bigr)
                    e^{-i\sigma Tv\log(x/y)}\dd v.
\]
Write $r_0=(l_1/l_2)^{1/3}D_2/D_1$, $D_+=\max(D_1,D_2)$, and
$D_-=\min(D_1,D_2)$. After a uniform replacement with arbitrarily rapid
error in value, the test admits pointwise Fourier inversion in
$u=\log y$, $w=T\log(x/y)$. Its Fourier $L^1$ norm with weight
$\log^4(2T+|\alpha|+T|\beta|)$ is
\[
 O\bigl((1+|\theta|)^C T^{-2+O(\varepsilon)}(1+Z_*^{1/2})\bigr),
\]
where $Z_*$ bounds the Bessel argument divided by $4\pi$ on the truncated
support. If $r_0\in[1/4,4]$, one may take $Z_*\ll\sqrt{X/D_+}$.
If $r_0\notin[1/4,4]$, or for the internal term with all three signs
positive at any ratio, one may replace $1+Z_*^{1/2}$ by
$1+(Z_*/T)^{1/2}$ and take $Z_*\ll\sqrt{X D_+}/D_-$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:support-54} and Lemma~\ref{lem:support-22}, the spectral
phase is $e^{-i\kappa\cdot t}$, and the spectral amplitude has bounded
$L^1$ norm and order-$j$ derivatives of $L^1$ norm
$O_j(T^{-j(1-\eta)})$. Put $r=r_0e^{w/(3T)}$, $y_2=l_2Xe^uD_1/D_2^2$,
and $\rho_T=T^{-1+2\eta}$. For internal signs $\varepsilon_i=\pm1$ the
Bessel argument is $4\pi Z$, where
\begin{equation}\label{eq:double-log-fourier-1}
 \begin{aligned}
 Z^2&=y_2r e^{-t_2}\prod_{i=1}^3|1+\varepsilon_i e^{L_i}|,\\
 (L_1,L_2,L_3)&=(\log r+t_1,-\log r+t_2,\log r+t_2-t_1).
 \end{aligned}
\end{equation}
The sign coefficient is bounded and constant on each sign cell. As
$Z\downarrow0$, the order-zero functions $Y_0(4\pi Z),K_0(4\pi Z)$ and
each fixed logarithmic derivative are $O(1+|\log Z|)$. At $Z\asymp Z_{\mathrm{bin}}\ge1$
the ordinary derivatives of any fixed order are $O_j(Z_{\mathrm{bin}}^{-1/2})$, with
exponential decay for $K_0$. On polynomial box scales the absolute
majorant is therefore
\[
 O\Bigl(1+\log T+|t|+
       \sum_{\varepsilon_i=-1}\log^+(1/|L_i|)\Bigr).
\]
Slicing in a $t$ coordinate in which $L_i$ has unit slope bounds the
integral of the squared majorant on a square of side $s\le1$ by
$O(s^2(1+\log T+|\log s|+\sup|t|)^2)$. Repeated differentiation of the
spectral amplitude in the spectral variables and integration by parts
in $v$ in the height factor now justify smooth cutoffs to $|t_i|\le2\rho_T$
and $|w|\le2T^\varepsilon$ with an error in value that decays arbitrarily rapidly. We also
smoothly remove $|L_i|\le T^{-A_0}$ for negative signs. The removed $t$
area is $O(\rho_T T^{-A_0})$, so Cauchy--Schwarz with the squared majorant
bounds the error by $O(\rho_T^{3/2}T^{-A_0/2}\log(2T))$ apart from a
polynomial shift factor. Choose $A_0$ for the prescribed accuracy.

Fix $t$ and the spectral parameter, and partition the magnitudes of
negative forms into signed dyadic cells. On a cell whose shortest
scale is $s$, the corresponding form has $w$ slope of magnitude
$1/(3T)$. Thus $w$ lies in an interval of length $O(\lambda)$ with
$\lambda=\min(T^\varepsilon,Ts)$. If there is no negative sign, take
$\lambda=T^\varepsilon$. Translate and rescale the interval to a bounded
$z$ interval. Equation~\eqref{eq:double-log-fourier-1} then gives bounded
positive-order derivatives of $\log Z$ in $(u,z)$. The height and other
smooth factors have fixed derivatives bounded by $T^{O(\varepsilon)}$
times a polynomial shift factor. On each further smooth dyadic piece
$Z\asymp Z_{\mathrm{bin}}\ge1$, the chain rule and the large-argument estimates bound
the four mixed $L^2$ derivative norms of orders $(i,j)$ with
$i,j\in\{0,2\}$ by that factor times $Z_{\mathrm{bin}}^{-1/2}(1+Z_{\mathrm{bin}})^{i+j}$. For the bin $Z\le2$ with $Z_{\mathrm{bin}}=1$
use unit radii and an extra factor $O(\log T)$, since the retained
argument is bounded below by an inverse power of $T$.

To pass from these derivative bounds to a Fourier estimate, suppose
the four norms are bounded by $J R_u^iR_z^j$. Subdivide each frequency
axis into the interval of its radius and successive dyadic tails.
Plancherel and the second derivatives in the high-frequency coordinates
give an $L^2$ bound $O(J2^{-2m-2n})$ on the block of dyadic indices
$m,n\ge0$, with zero denoting the inner interval. Cauchy--Schwarz on
that block gives
$O(J\sqrt{R_uR_z}\,2^{-3(m+n)/2})$ in $L^1$. The same tails absorb
logarithmic frequency weights because the dilation factors relating
$(u,z)$ to $(u,w)$ are polynomial in $T$.
Taking both radii equal to $1+Z_{\mathrm{bin}}$ gives the factor $1+Z_{\mathrm{bin}}^{1/2}$ on a
dyadic bin. Integration in $t$ contributes $O(\rho_T^2)$, the spectral
$L^1$ mass is bounded, and there are only polylogarithmically many
scales. These bounds also justify integration of the absolute
pointwise Fourier inversion identities for the frozen pieces.

For noncomparable ratios or for an all-positive term, all factors are
nonsingular on the truncated support. From
\eqref{eq:double-log-fourier-1} their order-$j$ logarithmic derivatives
in $w$ are $O_j(T^{-j})$. With $z=w/T^\varepsilon$, we may therefore take
$R_z=1+Z_{\mathrm{bin}}T^{-1+\varepsilon}$, still allowing $T^{O(\varepsilon)}$ for the
smooth weight. The factor $Z_{\mathrm{bin}}^{-1/2}$ cancels $\sqrt{1+Z_{\mathrm{bin}}}$ from the
$u$ radius up to a constant, giving the improved estimate.
On comparable ratios $y_2\asymp X/D_+$ and the rest of the expression
for $Z^2$ is bounded. For $r\gg1$ the product times $r e^{-t_2}$ is
$O(r^3)$, so $Z^2\ll XD_2/D_1^2$; for $r\ll1$ it is $O(1)$, so
$Z^2\ll XD_1/D_2^2$. These are the stated choices of $Z_*$.
\end{proof}

\begin{lemma}\label{lem:off-strip-cut}
Fix positive integers $l_1,l_2$, a compact positive box for $(x,y)$, and
compact regular $\GL(3)$ packet centers with a fixed regular enlargement
as in Lemma~\ref{lem:support-54}. Take $0<\eta<\varepsilon/10$ for
sufficiently small fixed $\varepsilon>0$, $T^{3-\varepsilon_{\mathrm{tr}}}\le X\ll T^{4.54}$
with fixed $0<\varepsilon_{\mathrm{tr}}<1/10$, and $D_i\ll XT^{-2+C_s\eta}$ with the
fixed $C_s$ of Lemma~\ref{lem:support-54}. Put
\[
 r_0=(l_1/l_2)^{1/3}D_2/D_1\in[1/4,4],\qquad
 D_+=\max(D_1,D_2),\qquad q_{\mathrm{cen}}=|r_0-1|>T^{-1+10\varepsilon}.
\]
Let $n_-$ count the negative internal Bessel signs in the separated
representation of the long transform of Lemma~\ref{lem:support-54} at
$(l_1Xx,1),(l_2Xy,1)$. Multiply the transform by the height overlap
\[
 \int H(v)H\bigl(v+\theta/(3T\log T)\bigr)
         e^{-i\sigma Tv\log(x/y)}\dd v,
\]
where $H\in C_c^\infty((-1,1))$ is fixed and real and $\sigma=\pm1$, and
by a compact smooth box weight with fixed seminorms bounded by powers of
$1+|\theta|$. The terms with $n_-=1,2$ are
$O_J((1+|\theta|)^{C_J}T^{-J})$ in value for every $J>0$. The same is
true of the term with $n_-=3$ when $D_+q_{\mathrm{cen}}\ge XT^{-4+10\varepsilon}$.
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:support-54} and~\ref{lem:support-22} give the linear
spectral phase $e^{-i\kappa\cdot t}$, with
$|\kappa_1|,|\kappa_2|,|\kappa_1+\kappa_2|\asymp T$ on the regular
spectral support. The amplitude has bounded $L^1$ norm and its
order-$j$ derivatives have $L^1$ norms $O_j(T^{-j(1-\eta)})$. Use
$w=T\log(x/y)$, $r=r_0e^{w/(3T)}$, $y_2=l_2XyD_1/D_2^2$, and
$\rho_T=T^{-1+2\eta}$. The order-zero argument $4\pi Z$ is given by
\eqref{eq:double-log-fourier-1}, with the sign coefficient constant on
each cell cut out by the negative affine forms. Insert smooth cutoffs
to $|t_i|\le2\rho_T$ and $|w|\le2T^\varepsilon$, equal to one on the
corresponding inner boxes. As in the proof of
Lemma~\ref{lem:double-log-fourier}, spectral and height integration by
parts give rapid remainders in value. Indeed, the logarithmic
singularity at zero and boundedness at infinity give the Bessel
majorant $O(1+\log T+|t|+\sum_{\varepsilon_i=-1}\log^+(1/|L_i|))$,
whose singular terms are uniformly integrable on unit $t$ squares by
unit-slope slicing.

On the cutoffs each negative form has $|L_i|\asymp q_{\mathrm{cen}}$, because its
change from $t=w=0$ is $O(\rho_T+T^{-1+\varepsilon})=o(q_{\mathrm{cen}})$. The product
formula gives
\[
 Z\asymp Z_0\coloneqq\sqrt{X/D_+}\,q_{\mathrm{cen}}^{n_-/2}.
\]
Its order-$j$ derivatives in $t$ are $O_j(Z_0 q_{\mathrm{cen}}^{-j})$ for $j>0$, and
those of $\log Z$ are $O_j(q_{\mathrm{cen}}^{-j})$. At $t=0$ the gradient is
\[
 2\nabla_t\log Z\big|_{t=0}
 =\bigl(f(\varepsilon_1r)-f(\varepsilon_3r),
         f(\varepsilon_3r)-f(\varepsilon_2r)\bigr),
 \qquad f(a)=a/(1+a),
\]
using $f(a^{-1})=1-f(a)$. Two of the signs agree, so the derivative
vanishes in one of the directions $(1,0),(0,1),(1,1)$. In $t/\rho_T$
coordinates all positive-order derivatives of $Z$ in that direction
are $O_j(\rho_T^2 Z_0/q_{\mathrm{cen}}^2)$. The mean-value theorem gives this bound for
the first derivative, and the higher derivative estimates give it for
all other orders because $\rho_T/q_{\mathrm{cen}}=o(1)$.

Suppose $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}\le T^{1+3\varepsilon}$. The scaled bound is
$O(T^{4\eta-7\varepsilon})$ by the lower bound on $q_{\mathrm{cen}}$. At small argument
the scaled Bessel derivatives are at most logarithmic in $T$, using
the logarithmic derivative bounds and the polynomial lower bound for
$Z$. At large argument use the two waves $e^{\pm 4\pi i Z}$ of
$Y_0(4\pi Z)$, with amplitudes of order $-1/2$ and remainders of
arbitrary inverse power, or use exponential decay for $K_0$. Repeated
integration by parts in the chosen direction against the linear
spectral phase gains arbitrarily many powers of $(\rho_T T)^{-1}$.

If $n_-=1,2$ and $Z_0/q_{\mathrm{cen}}>T^{1+3\varepsilon}$, one gradient coordinate
compares opposite signs and has magnitude $\asymp q_{\mathrm{cen}}^{-1}$. The
variation $O(\rho_T q_{\mathrm{cen}}^{-2})$ over the square preserves this bound.
Now $Z_0>T^{13\varepsilon}$. In the corresponding scaled coordinate the
first derivative of the combined Bessel and spectral phase has
magnitude $\asymp\rho_T Z_0/q_{\mathrm{cen}}\gg T^{3\varepsilon}$, since the spectral
part contributes only $O(\rho_T T)$. Its order-$j$ derivatives are
$O_j((\rho_T Z_0/q_{\mathrm{cen}})(\rho_T/q_{\mathrm{cen}})^{j-1})$. Integration by parts against the
combined phase therefore gives arbitrary savings, using the bounded
amplitude derivatives and rapid expansion remainders.

For $n_-=3$ the derivative bound in the direction of vanishing gradient
is $O_j(\rho_T^2\sqrt{X/(D_+q_{\mathrm{cen}})})$. This is
$O_j(T^{4\eta-5\varepsilon})$ when $D_+q_{\mathrm{cen}}\ge XT^{-4+10\varepsilon}$, so the
same integration by parts against the spectral phase applies. All
these bounds are uniform before testing against any arithmetic measure.
\end{proof}

\subsection{The thin strip about the aligned ratio}

Near the aligned ratio the Bessel factors may vanish within the
integration region. The number of vanishing factors determines the
estimate, and for three negative signs the relative Bessel coefficients
are needed.

\begin{lemma}\label{lem:thin-strip}
Take the fixed regular spherical packets and signed separated kernels
of Lemma~\ref{lem:support-54}, and the box weight and height test of
Lemma~\ref{lem:double-log-fourier}. Assume the primitive Dirichlet
premise of Lemma~\ref{lem:support-9}, and use its normalized unit-class
discrepancies in the two variables with the arithmetic factor
\eqref{eq:extended-cap-5}. Write $q_{\mathrm{cen}}=|r_0-1|$, take $D_+\in[Y,2Y)$,
and put $\xi_{\mathrm{osc}}=XT^{-3}/Y$. The following bounds hold uniformly over subsets
of the indicated band, with polynomial shift loss.

For comparable moduli the all-positive term is rapid when
$D_+>T^{.64}$. In the thin strip $0<q_{\mathrm{cen}}\le T^{-1+10\varepsilon}$, the
terms with at least one negative sign have, after rapid replacements
in value, per-pair weighted Fourier mass
$O((1+|\theta|)^C T^{-2+O(\varepsilon)}(1+\xi_{\mathrm{osc}}^{1/4}))$.

For $T^{29/20}<D_+\le T^{1.97}$, both the full centered pairing and the
pairing with its equal-prime atoms removed save a fixed power. For
$D_+>T^{1.97}$ the terms with zero, one, and three negative signs save
a fixed power, using the exact parity combination for the term with
three negative signs. In the same high strip the full centered pairing
for two negative signs is bounded by
\begin{equation}\label{eq:distinct-two-negative-bound}
 O\bigl((1+|\theta|)^C T^{O(\varepsilon)}Y
 (1+T^{-1/2}Y^{1/4})\min(T^{-2},Y/X)\bigr).
\end{equation}
In particular it saves a power on the subset
$(D_+^2/X)(1+T^{-1/2}D_+^{1/4})\le T^{-1/25}$ for sufficiently small
losses, also with the equal-prime atoms removed.
\end{lemma}

\begin{proof}
Use $u=\log y$, $w=T\log(x/y)$, $r=r_0e^{w/(3T)}$,
$y_2=l_2Xe^uD_1/D_2^2$, and the variables $t,Z$ of
Lemma~\ref{lem:double-log-fourier}. A pointwise Fourier majorant common
to all pairs in a band $|r_0-1|\le \Delta_0<1/2$, with mass $C_{\mathrm{env}}$ under
the weight $\log^4(2T+|\alpha|+T|\beta|)$, gives a pairing of size at most
\begin{equation}\label{eq:distinct-envelope-cost}
 O_\delta\bigl(Y^{1+\delta}(1+\Delta_0^{1/2}Y^{1/4})C_{\mathrm{env}}\bigr)
\end{equation}
by Lemma~\ref{lem:support-118}. To see the matching of the tests, at
fixed $(\alpha,\beta)$ the inverse exponential separates as Mellin
factors of frequencies $T\beta$ and $\alpha-T\beta$ in $x,y$.
Insert fixed smooth cutoffs equal to one on the respective projections
of the zero-extended tests. The two logarithmic weights from
Lemma~\ref{lem:support-9} have product bounded by the stated weight.
Taking absolute values before integration gives
\eqref{eq:distinct-envelope-cost}, including for any subset of pairs.
The sum of class variations on each projection is
$O(\sqrt X\log(2X))$. Since the counts and arithmetic factors are
polynomially bounded, a uniform error of arbitrarily rapid decay in
value remains rapid after pairing.

We first specify the cutoffs used in the Bessel estimates. Set
$\rho_T=T^{-1+2\eta}$ and cut smoothly to $|t_i|\le2\rho_T$ and
$|w|\le2T^\varepsilon$, leaving the cutoffs equal to one on the inner
halves. Boundedness at large argument and the logarithmic singularity
at zero give the pointwise majorant
\[
 O\Bigl(1+\log T+|t|+
        \sum_{\varepsilon_i=-1}\log^+(1/|L_i|)\Bigr).
\]
On a square of side $h\le1$, slicing in a coordinate of unit slope
bounds its integral by $O(h^2(1+\log T+\sup|t|+|\log h|))$, and the
integral of its square by the same bound with the parenthesis squared.
Integration by parts in the spectral variable $\boldsymbol{\nu}_{\mathrm{im}}$ gives decay
$(1+T^{1-\eta}|t|)^{-j}$ against this majorant. Integration by parts
in $v$ gives the rapid tail in $w$, uniformly in the height translate.
Thus both cutoffs introduce arbitrarily rapid uniform errors in value.
On the retained square one may also remove $|L_i|\le T^{-A_1}$ for each
negative form, with smooth transitions of comparable width. The slice
has area $O(\rho_T T^{-A_1})$, and Cauchy--Schwarz with the logarithmic
second moment bounds its contribution by
$O(\rho_T^{3/2}T^{-A_1/2}(1+\log T))$. Taking $A_1$ large gives the
prescribed rapid error.

For all positive signs the gradient of $\log Z$ in $t$ vanishes at
zero, by $f(r)+f(1/r)=1$ for $f(a)=a/(1+a)$. The higher ordinary $t$
derivatives of $Z$ are $O_j(\sqrt{X/Y})$ on a comparable band
$D_+\asymp Y$, since $r\asymp1$ and no factor vanishes. Taylor's formula
then bounds the positive-order derivatives in $t_1/\rho_T$ by
$O_j(\rho_T^2\sqrt{X/Y})=O_j(T^{-.05+4\eta})$ for $D_+>T^{.64}$ and
$X\ll T^{4.54}$. At small argument the bounded scaled logarithmic
derivatives and the logarithmic Bessel bound apply; at large argument
use the bounded ordinary derivatives. Since $|\rho_T\kappa_1|\gg\rho_T T$,
repeated integration by parts gives rapid decay.

On the thin strip the cutoffs give $|L_i|\ll T^{-1+10\varepsilon}$. With
one or two negative factors we may further cut smoothly to
$Z\le2T^{30\varepsilon}$ with a rapid error in value. To prove this,
partition the discarded region into signed dyadic cells for the
negative forms. Their magnitudes are bounded below by inverse powers
of $T$ there, by the large-$Z$ condition and the product formula.
Let $s$ be the smallest magnitude scale. Choose a direction $e$ in
which the corresponding form $L_i$ has derivative one and, if there
is a second negative form, its derivative is zero. Such a direction
exists because the two normals have determinant of magnitude one.
Then $s\partial_e\log Z=s/(2L_i)+O(s)$ is bounded away from zero,
all higher scaled derivatives of $Z$ are $O_j(Z)$, and the scaled
spectral derivative is $O(Ts)$. For large argument, $K_0$ and its fixed
derivatives are exponentially small, while $Y_0$ has two waves
$e^{\pm i4\pi Z}$ with smooth amplitudes of order $-1/2$, whose
order-$j$ derivatives in the argument are $O_j(Z^{-1/2-j})$. The
expansion can be taken to arbitrary order. Since
$Ts\ll T^{10\varepsilon}\ll Z$ here, repeated integration by parts against
each combined phase gains a power at each step, even allowing
$O_j(T^{10j\varepsilon})$ for derivatives of the scaled $t$ cutoff. The
other scaled cutoffs have bounded derivatives and the number of cells
is polylogarithmic. This proves the claimed rapid error.

For three negative factors the product gives
$Z\ll T^{15\varepsilon}\sqrt{\xi_{\mathrm{osc}}}$. For one or two the retained range has
$Z\le2T^{30\varepsilon}$. Lemma~\ref{lem:double-log-fourier} now gives the
per-pair mass bound: its $Z_*^{1/2}$ is at most
$T^{O(\varepsilon)}\xi_{\mathrm{osc}}^{1/4}$ for three negatives and is absorbed by
$T^{O(\varepsilon)}$ in the other cases.

For the moderate strip we need a majorant common to the whole band.
Use a bin $Z\le2$ with $Z_{\mathrm{bin}}=1$ and smooth dyadic bins $Z\asymp Z_{\mathrm{bin}}\ge1$ up
to the indicated upper bounds, with fixed lists of signed dyadic
form scales and argument scales covering the band. Fix $t,\boldsymbol{\nu}_{\mathrm{im}}$ and
one of these choices of scales. The magnitude scales of each negative
form range from the small cutoff to $O(T^{-1+10\varepsilon})$. If $s$ is
the smallest scale, its affine $w$ slope of magnitude $1/(3T)$
restricts $w$ to an interval of length $O(\lambda_s)$, where
$\lambda_s=\min(T^\varepsilon,Ts)$. Translate the interval and rescale by
$\lambda_s$ to a bounded coordinate $z$. The translation affects the
transform only by a phase of modulus one. Derivatives of the negative
forms in $z$ are $O(\lambda_s/T)=O(s)$, so the dyadic cutoffs and the
positive-order logarithmic derivatives of $Z$ are bounded in $(u,z)$.
Here the positive factors are smooth and separated from zero.

If the mixed derivatives of orders $0\le i,j\le2$ of the frozen test
are bounded by $J(1+Z_{\mathrm{bin}})^{i+j}$, two integrations by parts in each
variable give the common pointwise envelope
\[
 \ll J\lambda_s(1+|\alpha|/(1+Z_{\mathrm{bin}}))^{-2}
                  (1+\lambda_s|\beta|/(1+Z_{\mathrm{bin}}))^{-2}.
\]
The radii and $\lambda_s^{\pm1}$ are polynomial in $T$, so the
weighted mass differs from $J(1+Z_{\mathrm{bin}})^2$ by at most a logarithmic loss.
The integrable envelope also justifies pointwise inversion after
integration over the common $t$ square and the spectral support.

On a large-argument bin the fixed ordinary Bessel derivatives are
$O_j(Z_{\mathrm{bin}}^{-1/2})$. In the small bin the fixed logarithmic derivatives
are $O(1+\log T)$ by the small-argument series and the inverse-polynomial
lower bound after the cuts. The chain rule therefore gives
$J=O((1+|\theta|)^C T^{O(\varepsilon)}(1+Z_{\mathrm{bin}})^{-1/2})$, including the height
and spatial weights, since spatial dilation contributes a factor at most
$T^{O(\varepsilon)}$. The mass per scale is
$O((1+|\theta|)^C T^{O(\varepsilon)}(1+Z_{\mathrm{bin}})^{3/2})$. Summing the fixed lists
and integrating over the common $t$ square of area $O(T^{-2+4\eta})$
and the bounded spectral $L^1$ mass give the common weighted mass
$O((1+|\theta|)^C T^{-2+O(\varepsilon)}(1+\xi_{\mathrm{osc}}^{3/4}))$.
In \eqref{eq:distinct-envelope-cost}, take $\Delta_0=T^{-1+10\varepsilon}$.
For $Y\ll T^{1.97}$ the factor $1+\Delta_0^{1/2}Y^{1/4}$ is bounded up to
$T^{O(\varepsilon)}$. Before these losses, the exponents in
$T^{-2}Y(1+\xi_{\mathrm{osc}}^{3/4})$ are at most $-.03$ and
$-2+(4.54-3)3/4+1.97/4=-.3525$. Small fixed losses preserve both
savings when summed over the logarithmic number of bands.

On the high strip $D_+>T^{1.97}$, a single negative form can be held
fixed throughout integration by parts. For $i=1,2,3$, respectively,
use the tangents $e_i=(0,1),(1,0),(1,1)$ to the level sets of $L_i$.
The smooth positive factor $Z^2/|1-e^{L_i}|$ has vanishing first
logarithmic derivative in the corresponding direction at $t=0$:
the three expressions are $-1+f(1/r)+f(r)$, $f(r)-f(r)$, and
$-1+f(r)+f(1/r)$. The square root of that smooth factor has fixed
higher derivatives $O_j(\sqrt{X/Y})$. In the scaled coordinate,
Taylor's formula therefore gives $O_j(\rho_T^2\sqrt{X/Y})$ for every
positive-order directional derivative of $Z$, since the undifferentiated
negative square root is bounded. At small argument the logarithmic
Bessel estimates apply with only the smooth factor differentiated in
$\log Z$, and the remaining singular logarithm is integrable by
slicing. Repeated integration by parts gives rapid decay because
$|\rho_T\kappa\cdot e_i|\gg\rho_T T$. There is no boundary term on the
zero line: the integration by parts is tangential, and the transverse
coordinate is integrated afterward.

For three negative signs in the high strip the signed representation
contains the exact parity combination
\begin{equation}\label{eq:distinct-parity-bracket}
 \begin{gathered}
 \prod_i\sgn(1+\varepsilon_i e^{L_i})^{d_1+d_2}
 \bigl[(2/\pi)K_0(4\pi Z)-(-1)^pY_0(4\pi Z)\bigr],\\
 p=d_1+d_2-2d_1d_2,\qquad d_1,d_2\in\{0,1\}.
 \end{gathered}
\end{equation}
The relative Bessel coefficients and the sign on each cell are those
of Buttcane and Zhou
\cite[Lemma~4.2, equations~(19)--(20) of arXiv:1611.01253v1]{BZ}, in
the convention of Lemma~\ref{lem:support-54}. On the thin strip
$Z\ll T^{15\varepsilon}\sqrt{\xi_{\mathrm{osc}}}$, with $\xi_{\mathrm{osc}}=XT^{-3}/Y$. Since
$Y\gg T^{1.97}$ and $X\ll T^{4.54}$, we have $4\pi Z\le1$ for
sufficiently small fixed $\varepsilon$ and large $T$. The order-zero
series give the Bessel bracket in \eqref{eq:distinct-parity-bracket} as
\[
 -\tfrac2\pi(1+(-1)^p)(\log(2\pi Z)+\gamma)+R_p(Z),
 \qquad
 |(Z\partial_Z)^j R_p(Z)|\ll_j Z^2(1+|\log Z|)\quad(0\le j\le4),
\]
where $\gamma$ is Euler's constant. The analytic coefficients of the
logarithm in $K_0$ and $Y_0$ are $-I_0$ and $(2/\pi)J_0$,
respectively, with $I_0,J_0=1+O(Z^2)$ at argument $4\pi Z$. The
remaining power series after the common constant terms start at
order $Z^2$. Thus for odd parity the leading logarithm cancels, and
for even parity the sign on each cell is one.

To estimate the leading term for even parity, impose the $t,w$
cutoffs but not yet the cuts at the affine zero lines, and write
\[
 \log Z=\tfrac12\log(y_2r e^{-t_2})
        +\tfrac12\sum_i\log|1-e^{L_i}|.
\]
The smooth term and the constant give rapid decay by integration by
parts in $t_1/\rho_T$. Each singular logarithm is constant along its
tangent $e_i$, so in that direction the integrations by parts fall
only on the smooth cutoff. The frequency has magnitude $\gg T$ along
that tangent, and the transverse logarithmic integral is justified
by slicing. These terms therefore also decay rapidly.

For the remainder, impose the small cuts and use the partition for
the frozen tests. The bound on the logarithmic derivatives of $R_p$
and $Z\ll T^{15\varepsilon}\sqrt{\xi_{\mathrm{osc}}}$ bound the fixed mixed $(u,z)$
derivatives by $O((1+|\theta|)^C T^{O(\varepsilon)}\xi_{\mathrm{osc}})$. Here the retained
cuts allow us to absorb the logarithms, and the sign is constant on
each piece. The small-bin envelope ($Z_{\mathrm{bin}}=1$) then has weighted mass
$O((1+|\theta|)^C T^{-2+O(\varepsilon)}\xi_{\mathrm{osc}})$ after summing the fixed lists,
integrating the bounded spectral mass, and integrating over the common
$t$ square. Apply \eqref{eq:distinct-envelope-cost} with
$\Delta_0=T^{-1+10\varepsilon}$. Before the small losses, the bound is
$T^{-2}Y\xi_{\mathrm{osc}}(1+T^{-1/2}Y^{1/4})$.
Since $Y\xi_{\mathrm{osc}}=XT^{-3}\ll T^{1.54}$ and
$Y\ll T^{2.54+C_s\eta}$, its exponents before losses are at most
$-.46$ and $-.325$. Both retain a saving for sufficiently small losses.

For two negative signs in the high strip, use the values of the two
negative forms as coordinates. Write $\mathbf b=(L_i,L_j)$ in the
form $\mathbf b=\mathsf A t+b_0\log r$, where the rows of $\mathsf A$ are chosen from
$(1,0),(0,1),(-1,1)$ and $b_0$ consists of the corresponding entries
of $(1,-1,1)$. The determinant of $\mathsf A$ has magnitude one, and the
spectral phase becomes
\[
 e^{-i\kappa\cdot \mathsf A^{-1}\mathbf b+i\kappa\cdot \mathsf A^{-1}b_0\log r_0}
 e^{i\beta_0 w},\qquad
 \beta_0=(\kappa\cdot \mathsf A^{-1}b_0)/(3T)=O(1).
\]
Fix $\mathbf b,\boldsymbol{\nu}_{\mathrm{im}}$. The sign and the factors from the negative forms
are constant, and the third factor is smooth and nonsingular. In
coordinates $(u,z)$ with $z=w/T^\varepsilon$, the derivative of
$t=\mathsf A^{-1}(\mathbf b-b_0\log r)$ in $z$ is $O(T^{-1+\varepsilon})$ and all
higher derivatives vanish. The derivative in $u$ also vanishes.
Consequently fixed derivatives of the scaled $t$ cutoff are bounded by
$T^{O(\varepsilon)}$, and all fixed positive-order logarithmic derivatives
of $Z$ in $(u,z)$ are bounded. The cutoffs bound $Z$ below by an inverse
power of $T$ and above by $O(T^{30\varepsilon})$. The Bessel bounds thus
control the frozen mixed derivatives up to order two in each
coordinate by $O((1+|\theta|)^C T^{O(\varepsilon)})$ after the phase
$e^{i\beta_0w}$ has been separated. The Fourier transform of the compact
frozen test is bounded by this factor times
\[
 T^\varepsilon(1+|\alpha|)^{-2}
       (1+T^\varepsilon|\beta-\beta_0|)^{-2}.
\]
Since $\beta_0=O(1)$, the same envelope centered at zero dominates it
up to $O(T^{2\varepsilon})$. Its weighted mass is
$O((1+|\theta|)^C T^{O(\varepsilon)})$.

In the $\mathbf b$ coordinates the product formula gives
$Z^2\asymp (X/Y)|b_1b_2|$ on the retained support. Thus a common region
for integration is $|b_i|\le \mathsf A_0$ and $|b_1b_2|\le A_*$, with
$\mathsf A_0\ll T^{-1+10\varepsilon}$ and $A_*\ll T^{60\varepsilon}Y/X$. Its area is
$4\mathsf A_0^2$ if $A_*\ge \mathsf A_0^2$, and otherwise it is
$4A_*(1+\log(\mathsf A_0^2/A_*))$, by integrating
$\min(\mathsf A_0,A_*/|b_1|)$ over the square. With polynomial scales as common
bounds, the area is $O(T^{O(\varepsilon)}\min(T^{-2},Y/X))$. The envelope
is common to the whole band, so integrating over this region and
the spectral $L^1$ mass gives the area gain in the common weighted
Fourier mass, not merely in a separate bound for each pair. Applying
\eqref{eq:distinct-envelope-cost} with $\Delta_0=T^{-1+10\varepsilon}$ and
$\delta\le\varepsilon$ proves \eqref{eq:distinct-two-negative-bound}.
Using $Y/X$ for the minimum gives a power saving on the stated
subset, since $Y\asymp D_+$, and a logarithmic number of bands does
not affect the saving.

Finally, the equal-prime contribution is bounded term by term by
Lemma~\ref{lem:geometric-equal-prime}. The directional bound in
Lemma~\ref{lem:support-22} applies separately to the regular Bessel
integrals, hence also to their finite parity combination. The bound
is absolute on any subset of pairs. Removing the equal-prime atoms
leaves the mixed and continuous terms of the discrepancy product
unchanged.
\end{proof}

\section{Hecke identities and harmonic weights}\label{sec:reduce}

We record the local identities used to insert polynomials into spectral
averages and the estimates used to pass from harmonic to natural weights.

\subsection{Local Hecke coefficients and analytic bounds}

The local Euler factors determine the Satake parameters and their
relations with the Hecke coefficients. At each prime $p$, the parameters
$\alpha_{j,F}(p)$ are determined up to permutation by
\[
 L_p(s,F)=\prod_{j=1}^d (1-\alpha_{j,F}(p)p^{-s})^{-1}.
\]
Their product is one, and the multiset of their inverses equals the
multiset of their complex conjugates. The coefficients $\lambda_F(n)$
of $L(s,F)$ are multiplicative, and $\lambda_F(p^r)$ is the complete
symmetric polynomial of degree $r$ in these parameters. Put
$\lambda_F(p^r)=0$ for $r<0$. We use the bounds towards Ramanujan of
Kim and Sarnak \cite[Appendix~2]{Kim} in degree two and of Blomer and Brumley
\cite[Theorem~1]{BlBr} in degree three:
\begin{equation}\label{eq:sat}
 r_{F,p}\coloneqq\max_j|\alpha_{j,F}(p)|\le
 \begin{cases}p^{7/64}&(d=2),\\p^{5/14}&(d=3).\end{cases}
\end{equation}
Counting the monomials of the complete symmetric polynomial gives
$|\lambda_F(p^j)|\le \binom{j+d-1}{d-1}r_{F,p}^j$ for $j\ge0$.
In degree three the reciprocal symmetry forces at least one parameter
to have modulus one, with the other two of reciprocal moduli. Isolating
a parameter of largest modulus in $\lambda_F(p)=\sum_j\alpha_{j,F}(p)$
therefore gives $r_{F,p}\le|\lambda_F(p)|+2$. In either degree, the
multisets of $d$ complex numbers with product one, inverse-conjugate
symmetry, and largest modulus bounded by \eqref{eq:sat} form a compact
set, the local range at $p$. In fact the product condition also bounds
all the moduli away from zero, so the defining conditions are closed
in a compact product of annuli, modulo permutations.

In degree two the two geometric series in the local Euler factor give
\[
 \lambda_F(p^{j+1})=\lambda_F(p)\lambda_F(p^j)-\lambda_F(p^{j-1})
 \qquad (j\ge1).
\]
Induction on the smaller prime-power exponent gives the local product
formula, and multiplicativity yields
\[
 \lambda_F(m)\lambda_F(n)=\sum_{a\mid(m,n)}\lambda_F(mn/a^2).
\]
In degree three write $A_F(1,n)=\lambda_F(n)$ and
$A_F(n,1)=\ol{\lambda_F(n)}$. The Hecke identity is
\begin{equation}\label{eq:hecke}
 A_F(m,n)=\sum_{a\mid(m,n)}\mu_{\mathrm{Mob}}(a)\ol{\lambda_F(m/a)}\lambda_F(n/a),
\end{equation}
where $\mu_{\mathrm{Mob}}$ is the M\"obius function. To see the local identity, take the
product of the characters of the symmetric powers of the dual standard
and standard representations, with degrees $j$ and $k$. The Pieri rule
decomposes the product into the characters with highest-weight indices
$(j-i,k-i)$ for $0\le i\le\min(j,k)$. Subtracting the product with $j,k$
both decreased by one leaves just the character with indices $(j,k)$.
Multiplicativity gives \eqref{eq:hecke}. In particular,
$A_F(p,p)=|\lambda_F(p)|^2-1$.

At a fixed prime every symmetric Laurent polynomial in the three
parameters is a polynomial in $\lambda_F(p)$ and $\ol{\lambda_F(p)}$:
the first two elementary symmetric functions have these values and
the third is one. Irreducible characters span the symmetric Laurent
polynomials on the determinant-one torus. Expanding in those characters
and applying \eqref{eq:hecke} expresses each polynomial as a finite
linear combination of $\ol{\lambda_F(r)}\lambda_F(s)$ with $r,s$ powers
of $p$. Multiplication over the primes gives the same assertion for
finitely many primes. In degree two the corresponding span consists
of the $\lambda_F(r)$.

The analytic estimates we use are standard \cite{IK,Gold,Br,GJ}.
The completed standard $L$-function is entire of order one, and its
functional equation relates $F$ and $\widetilde F$ with root number of
modulus one \cite{IK,Gold}. The Rankin--Selberg function $\RS$ has a
simple pole at $s=1$ with positive residue. In degree three its
completion has only simple poles at $0$ and $1$, is symmetric about
$1/2$, and has order one after the poles are removed. The finite
$L$-functions have polynomial bounds in vertical strips away from the
poles. For $\RS$ and the degree-two symmetric square we use the
convexity bound on $\Re s=1/2$ with exponent $1/4+\varepsilon$ of the
analytic conductor, including the archimedean shifts \cite[Ch.~5]{IK}.
The symmetric square is entire by Gelbart and Jacquet \cite[Theorem~(9.3), part (1)]{GJ}.
The reciprocal $1/\Ld$ is polynomially bounded by Brumley
\cite[Theorem~3]{Br}, and the number of cusp forms in a spectral ball
is polynomially bounded by the Weyl law upper bound \cite{IK,Mil}.
These last two estimates suffice to discard the Gaussian tails.

\subsection{Local polynomials and the natural average}

We approximate the adjoint weight in harmonic mean by polynomials in
Hecke coefficients at finitely many primes. A local polynomial $P$ is
a fixed real polynomial in the real and imaginary parts of $\lambda_F(p)$
for $p$ in a finite set $\mathcal P$ of primes. We require $P$ to be
nonnegative on the cuspidal and continuous spectra of the relevant
trace formula, with $\lim_T\E_h P>0$. In degree two we further require
that $P$ be even in each $\lambda_F(p)$. For such a polynomial define
$\E_{h,P}U\coloneqq\E_h(PU)/\E_h P$. In
Sections~\ref{sec:two} and~\ref{sec:variance} we construct local
polynomials $P^{(l)}$ with these properties and with
\begin{equation}\label{eq:UI}
 \lim_{l\to\infty}\limsup_{T\to\infty}\E_h|\Ld-P^{(l)}|=0,
 \qquad 0<\lim_{T\to\infty}\E_h \Ld<\infty.
\end{equation}

For $0\le U_F\le1$ the errors in the numerator and denominator are
bounded separately:
\[
 \begin{aligned}
 |\E_h(\Ld U_F)-\E_h(P^{(l)}U_F)|&\le\E_h|\Ld-P^{(l)}|,\\
 |\E_h \Ld-\E_h P^{(l)}|&\le\E_h|\Ld-P^{(l)}|.
 \end{aligned}
\]
Subtract the normalized averages by first replacing the numerator
with $\E_h(P^{(l)}U_F)$ and then replacing the denominator with
$\E_h P^{(l)}$. The first replacement changes the quotient by at most
$\E_h|\Ld-P^{(l)}|/\E_h \Ld$. The second changes it by at most the same amount,
since $\E_h(P^{(l)}U_F)\le\E_h P^{(l)}$. Thus
\begin{equation}\label{eq:change}
 \Bigl|\frac{\E_h(\Ld U_F)}{\E_h \Ld}-\E_{h,P^{(l)}}U\Bigr|
 \le \frac{2\,\E_h|\Ld-P^{(l)}|}{\E_h \Ld}.
\end{equation}
\section{The family of degree two}\label{sec:two}
We derive the same-sign trace estimates for the Maa\ss{} family and construct the degree-two local polynomials in \eqref{eq:UI}. We retain the precise normalization of the Bessel transform relative to the Kronecker diagonal, since their ratio determines the main term above the conductor.

\subsection{The same-sign Maa\ss{} trace}
We approximate the spectral cutoff by an entire function admissible in the Kuznetsov formula. Extend the nonnegative cutoff $h$ evenly to $\R$, so that it vanishes near zero, and set
\[
 H_T(t)\coloneqq\frac{t^2+1/4}{T^2}\sqrt{\frac{T}{2\pi}}
 \int_{\R}\exp\!\left(-\frac{T}{2}\left(\frac{t}{T}-u\right)^2\right)
             \frac{h(u)}{u^2}\dd u .
\]
The function $H_T$ is even and entire, vanishes at $t=\pm\ii/2$, and is nonnegative on the real axis. We use positivity only on that axis. For $|\Im t|\le1$, the modulus of the complex Gaussian is the real Gaussian evaluated at $\Re t/T-u$, multiplied by $\exp((\Im t)^2/(2T))$. On the bounded exceptional spectrum, $\Re t/T$ is separated from the support of $h$, so the contribution in absolute value is exponentially small.

On the real axis the Gaussian in the scaled variable has mass one, first moment zero, and second moment $1/T$. Taylor expansion of the smooth extension of $h(u)/u^2$ therefore gives $H_T(t)=h(t/T)+O(T^{-1})$ uniformly on bounded scaled intervals. For $|t|$ outside $[T,2T]$, the scaled argument $t/T$ lies a fixed positive distance from the support of the even extension. The Gaussian then gives $O_A((T+|t|)^{-A})$ for every fixed $A$, also after multiplication by the polynomial prefactor. Differentiating the compactly supported factor under the convolution gives uniform bounds for $H_T(Tu)$ in every Schwartz seminorm. The same separation from the support shows that each fixed derivative at $u=0$ is $O_A(T^{-A})$ for every $A$.

We use the same-sign Kuznetsov formula in Hecke normalization \cite{Kuz}, \cite[Ch.~16]{IK}, with the diagonal and Bessel transform as in \cite[(4.1)]{HHL}. Write
\[
 \Delta_T\coloneqq\int_{\R}t\tanh(\pi t)H_T(t)\dd t
       \sim T^2\int_{\R}|u|h(u)\dd u .
\]
The asymptotic follows by rescaling and dominated convergence, using the uniform Schwartz bounds. After division by the coefficient of the Kronecker delta, the full spectral functional $\mathcal K$ has cuspidal weights proportional to $H_T(t_F)/(\Ld\,\Delta_T)$ and continuous measure proportional to $H_T(t)\dd t/(\Delta_T|\zeta(1+2\ii t)|^2)$. Both proportionality constants are absolute and positive and are independent of the indices and the test function. At the continuous parameter $t$, the inducing characters are $|\cdot|^{\ii t}$ and $|\cdot|^{-\ii t}$, and the eigenvalue at $n$ is $\sum_{ab=n}(a/b)^{\ii t}$.

For integers $m,n\ge1$, the normalized identity is
\begin{equation}\label{eq:ku2}
 \begin{aligned}
 \mathcal K(\lambda(m)\lambda(n))
  &=\1_{m=n}+\sum_{c\ge1}\frac{\Kl_2(m,n;c)}{c}
          \mathcal J_T\!\left(\frac{4\pi\sqrt{mn}}{c}\right),\\
 \mathcal J_T(x)&\coloneqq\frac{2\pi\ii}{\Delta_T}
          \int_{\R}J_{2\ii t}(x)\frac{tH_T(t)}{\cosh(\pi t)}\dd t .
 \end{aligned}
\end{equation}
Here $\Kl_2(a,b;c)\coloneqq\sum_{x\bmod c,\,(x,c)=1}e((ax+b\bar x)/c)$, where $x\bar x\equiv1\bmod c$, and $J_{\alpha_{\mathrm{Bes}}}$ is the Bessel function of the first kind. At fixed indices the continuous contribution is $O_{m,n}(T^{-1}\log^2 T)$. Indeed, the continuous eigenvalues are bounded by the divisor function, and the classical estimate $1/|\zeta(1+2\ii t)|\ll\log(2+|t|)$ and the decay of $H_T$ bound the unnormalized integral by $O_{m,n}(T\log^2 T)$.

\subsection{Bounds for the Bessel transform}
The useful representation of $\mathcal J_T$ is a Fourier integral in which small arguments are controlled by moments at the origin. Since $H_T(t)/\cosh(\pi t)$ is even, we may replace $J_{2\ii t}$ in the transform by $(J_{2\ii t}-J_{-2\ii t})/2$. Subtracting the two integral representations in \cite[10.9.8]{DLMF} gives
\[
 \frac{J_{2\ii t}(x)-J_{-2\ii t}(x)}{\cosh(\pi t)}
   =-\frac{2\ii}{\pi}\tanh(\pi t)
       \int_{\R}\cos(x\cosh z)e(tz/\pi)\dd z .
\]
We first truncate the improper integral in $z$ before integrating it against the test function. For $x>0$ and $Z_{\mathrm{cut}}\ge1$, integration by parts against the phases $\pm x\cosh z$ bounds the tail $|z|>Z_{\mathrm{cut}}$ by $O((1+|t|)/(x\sinh Z_{\mathrm{cut}}))$. The factor $1+|t|$ accounts for differentiation of $e(tz/\pi)$, and the denominator comes from the phase derivative $\pm x\sinh z$. The decay of $H_T$ thus justifies removing the truncation for each $x>0$. Rescaling by $t=Tu$ and $z=\pi v/T$ gives
\[
 \mathcal J_T(x)=\frac{2\pi T}{\Delta_T}
        \int_{\R}\wh a_T(v)\cos\bigl(x\cosh(\pi v/T)\bigr)\dd v,
 \qquad a_T(u)\coloneqq u\tanh(\pi Tu)H_T(Tu).
\]
In this identity we have used the evenness of $a_T$ to identify the integral with the usual Fourier transform $\wh a_T(v)=\int_{\R} a_T(u)e(-uv)\dd u$.

The functions $a_T$ are uniformly Schwartz. Near zero the Gaussian decay of $H_T(Tu)$ and its derivatives absorbs each fixed power of $T$ arising from differentiation of $\tanh(\pi Tu)$. Away from zero every positive-order derivative of $\tanh(\pi Tu)$ decays exponentially in $T|u|$ up to its polynomial prefactor. It follows that the $\wh a_T$ are uniformly Schwartz and that $a_T^{(j)}(0)=O_A(T^{-A})$ for every fixed $j$ and $A$. In particular, the Fourier integral and $\Delta_T\asymp T^2$ give $\mathcal J_T(x)\ll T^{-1}$ for all $x>0$.

The transform decays rapidly below the scale $T^2$. Fix $0<\delta<1$ and suppose $0<x\le T^{2-\delta}$. By Schwartz decay we may restrict the integral to $|v|\le T^{\delta/4}$ with error $O_A(T^{-A})$ for every $A$. On this range,
\[
 x\bigl(\cosh(\pi v/T)-1\bigr)\ll T^{-\delta/2}.
\]
In each exponential of the cosine, factor out $\exp(\pm\ii x)$ and use the Taylor polynomial of order $j-1$ for the remaining exponential. Its remainder is $O_j(T^{-j\delta/2})$. For each $r<j$, expand $(\cosh(\pi v/T)-1)^r$ in $v/T$ to a fixed degree chosen after $j$. This gives any prescribed power saving even after multiplication by $x^r\le T^{2j}$, because $|v/T|\le T^{-1+\delta/4}$. Extending the resulting polynomial integrals to $\R$ again introduces a rapidly decreasing error by the uniform Schwartz bounds. Fourier inversion identifies the full moments with $a_T^{(l)}(0)/(2\pi\ii)^l$, so the polynomial integrals are rapidly decreasing as well. Choosing $j$ arbitrarily large proves $\mathcal J_T(x)=O_{A,\delta}(T^{-A})$ in this range.

For summation over large moduli we also need decay as $x$ tends to zero. For $0<x<1$, shift the original $t$-integral to $\Im t=-1$. The zero of $\cosh(\pi t)$ at $-\ii/2$ is the only one crossed, and the zero of $H_T$ there cancels it. On the shifted line, factor $(x/2)^{2+2\ii\Re t}/\Gamma(3+2\ii\Re t)$ out of the Bessel series. The remaining series is bounded in modulus by $\sum_{j\ge0}4^{-j}/j!$, because each factor in the successive gamma ratios has modulus at least one. Stirling's formula cancels the exponential growth of the reciprocal gamma factor against the decay of $1/\cosh(\pi t)$, leaving at most polynomial growth in $|\Re t|$. The analogous bounds on the vertical edges, together with the Gaussian decay, justify the contour shift. The resulting bound is $\mathcal J_T(x)=O(T^Cx^2)$ for an absolute $C$. Combining it with rapid decay in $T$ by $\min(a,b)\le a^{1/4}b^{3/4}$, with $a$ the rapidly decreasing bound, gives $\mathcal J_T(x)=O_A(T^{-A}x^{3/2})$ for $0<x<1$.

These transform estimates suffice with the elementary bound $|\Kl_2(m,n;c)|\le c$. If $\sqrt{mn}\le T^{2-\delta_1}$ for fixed $\delta_1>0$, choose $0<\delta<\min(1,\delta_1)$. Only polynomially many moduli have argument at least one, and their arguments are at most $T^{2-\delta}$ for large $T$. The moduli with argument less than one contribute $O_A(T^{-A}(1+\sqrt{mn}))$, by summing $c^{-3/2}$ for $c>4\pi\sqrt{mn}$. If instead $\sqrt{mn}\le T^{12/5}$, use $O(T^{-1})$ for each $c\le4\pi T^{9/20}$, giving $O(T^{-11/20})$. For larger $c$ the transform argument is at most $T^{2-1/20}$, and the preceding rapid-decay and tail bounds apply. Thus the difference from the diagonal in \eqref{eq:ku2} is
\begin{equation}\label{eq:2bounds}
 \begin{cases}
 O_{A,\delta_1}(T^{-A}) &\text{if }\sqrt{mn}\le T^{2-\delta_1},\\
 O(T^{-1/2}) &\text{if }\sqrt{mn}\le T^{12/5}.
 \end{cases}
\end{equation}

\subsection{Cuspidal averages with a local polynomial}
Positivity allows us to bound the cuspidal square by the full trace with weight $H_T$. Consider $P|\sum_p a_p\lambda(p)|^2$, where $P$ is a local polynomial of the kind specified in Section~\ref{sec:reduce} and the primes in the sum lie outside its fixed set $\mathcal P$. The continuous part is nonnegative, so we may discard it for a cuspidal upper bound. The exceptional part is rapidly decreasing even after multiplication by any fixed power of $T$. Indeed, for the polynomially bounded indices in question, \eqref{eq:sat} bounds the eigenvalues by powers of $T$, and Cauchy--Schwarz bounds the square using $\sum_p|a_p|^2$ and the polynomial number of indices. These factors are absorbed by the exponential decay on the bounded exceptional spectrum.

The evenness of $P$ in the local eigenvalues identifies which terms can meet the diagonal. By the degree-two Hecke relation, write $P=\sum_l c_l\lambda(l)$. At each prime the Hecke recursion gives a monic degree-$j$ polynomial for $\lambda(p^j)$ in $\lambda(p)$, of parity $j$. Consequently $c_l$ can be nonzero only for $l=r^2$ with all prime factors in $\mathcal P$. For $p\notin\mathcal P$ the indices are coprime and $\lambda(r^2)\lambda(p)=\lambda(r^2p)$. The equality $r^2p=q$ with $q$ prime outside $\mathcal P$ holds exactly when $r=1$ and $p=q$. The diagonal of the full square is therefore $c_1\sum_p|a_p|^2$. Applying the trace to $\lambda(r^2)\lambda(1)$ and using \eqref{eq:2bounds} together with the fixed-index estimate for the continuous part shows that the normalized cuspidal mass of $P$ is $c_1+o(1)$.

The passage from $H_T(t_F)$ to $h_F$ uses a nonnegative comparison function. Choose it smooth, equal to one on $[1,2]$, and supported in $(1/2,3)$ on the positive axis. Its Gaussian approximation is at least $1/2$ on $[T,2T]$ for large $T$ by the uniform approximation estimate, and the same trace bounds apply. For a nonnegative statistic $U_F$ supported on $T\le t_F\le2T$, the error in the unnormalized weighted sum is at most
\[
 O(T^{-1})\sum_{T\le t_F\le2T}\frac{U_F}{\Ld}.
\]
The sum here is at most twice the sum weighted by the Gaussian approximation of the comparison function, whose diagonal normalization is $O(T^2)$. Thus whenever the comparison gives a bounded normalized mean, the weight replacement has error $O(T^{-1})$ on the normalized scale. If a bound is given on a different scale, apply the comparison to the statistic divided by that bound. The original Gaussian is rapidly decreasing outside the enlarged interval, even after summing it against the statistics of polynomial growth used here.

The comparison can also preserve a required separation from a set of heights. In that case choose nested compact neighborhoods of $\supp h$ on the positive axis that preserve the separation. Use the inner neighborhood in place of $[1,2]$ and take the comparison function equal to one there and supported in the outer neighborhood. The original Gaussian is rapidly decreasing outside the inner neighborhood, so the same argument preserves the leading constant. In particular, applying the comparison to the mass, and using the fixed-index trace at $m=n=1$, gives
\begin{equation}\label{eq:mass2}
 T^{-2}\sum_F h_F/\Ld\ \longrightarrow\ c\int_0^\infty u h(u)\dd u
\end{equation}
for a constant $c>0$ depending only on the family. The same comparison at fixed indices gives $\E_h\lambda_F(l)\to\1_{l=1}$ for the harmonic probability with weights proportional to $h_F/\Ld$; for the signed statistic $\lambda_F(l)$ one bounds the replacement error using its uniformly bounded absolute value at fixed $l$.

\subsection{Mean-square approximation of the adjoint value}
The symmetric-square Dirichlet series expresses $\Ld$ in terms of square-index Hecke coefficients. For $\Re s$ sufficiently large,
\[
 L(s,\sym^2 F)=\zeta(2s)\sum_{n\ge1}\frac{\lambda_F(n^2)}{n^s}.
\]
To verify the local identity, put $x=p^{-s}$. Taking the even terms of $(1-\alpha_{1,F}(p)z)^{-1}(1-\alpha_{2,F}(p)z)^{-1}$ and setting $z^2=x$ gives
\[
 \frac{1+x}{(1-\alpha_{1,F}(p)^2x)(1-\alpha_{2,F}(p)^2x)},
\]
where $\alpha_{1,F}(p)\alpha_{2,F}(p)=1$. The local factor $(1-x^2)^{-1}$ of $\zeta(2s)$ replaces the numerator $1+x$ by $(1-x)^{-1}$, giving the remaining symmetric-square factor.

We smooth this series by integrating $L(1+s,\sym^2 F)\Gamma(s)T^{11s/10}$ over $\Re s=2$ against $\dd s/(2\pi\ii)$. The symmetric square is entire \cite{GJ}, so the shift to $\Re s=-1/2$ crosses only the pole of $\Gamma(s)$ at $s=0$, with residue $\Ld=L(1,\sym^2 F)$. Two archimedean parameters have size $O(T)$ and the third is bounded at bounded height. The analytic conductor on the shifted line is therefore $\ll T^2(1+|\Im s|)^3$. Convexity and the exponential decay of $\Gamma(s)$ bound the shifted integral by $O_\varepsilon(T^{1/2+\varepsilon-11/20})=o(1)$ for sufficiently small $\varepsilon>0$. Mellin inversion now gives, uniformly in the family,
\[
 \Ld=\sum_{n\le T^{6/5}}\frac{\lambda_F(n^2)}{n}
       \sum_{a\ge1}\frac{\exp(-na^2/T^{11/10})}{a^2}+o(1).
\]
For the omitted terms $n>T^{6/5}$, we take out $\exp(-T^{1/10}/2)$ from the exponential. The remaining sum grows at most polynomially in $T$ by \eqref{eq:sat} and the remaining exponential decay, which justifies the truncation.

For a fixed integer $l\ge1$, the portion of this sum with $l<n\le T^{6/5}$ has coefficients bounded by $\zeta(2)/n$. Its harmonic mean square is
\[
 \ll\sum_{n>l}n^{-2}
     +T^{-1/2}\left(\sum_{n\le T^{6/5}}n^{-1}\right)^2
 \ll l^{-1}+T^{-1/2}(\log T)^2.
\]
Indeed, the comparison function majorizes the smooth cuspidal weight up to a constant. For the resulting Gaussian weight we apply \eqref{eq:2bounds} to the full square before discarding the nonnegative continuous part and bounding the negligible exceptional part. For pairs of square indices $m^2,n^2$, the geometric mean is $mn\le T^{12/5}$. The Kronecker term gives the first sum and the uniform off-diagonal estimate gives the second. The normalization for the original harmonic mean is of order $T^2$ by \eqref{eq:mass2}.

For fixed $n$ the inner $a$-sum tends to $\zeta(2)$ by dominated convergence. At each fixed $l$, the Hecke eigenvalues in the first $l$ terms are uniformly bounded, so replacing their coefficients by their limits yields
\[
 \limsup_{T\to\infty}\E_h\left|\Ld-\zeta(2)
                      \sum_{n\le l}\frac{\lambda_F(n^2)}{n}\right|^2
 \ll l^{-1}.
\]
The fixed-index trace shows that the expectation of the finite polynomial tends to $\zeta(2)$, since only $n=1$ contributes to the limiting mean. Cauchy--Schwarz bounds the difference of the two means by the square root of the displayed bound. Letting $l$ tend to infinity gives $\E_h\Ld\to\zeta(2)$.

It remains to arrange positivity on the full spectral range. Replacing the finite polynomial by its positive part does not increase its distance to the positive value $\Ld$. The positive part is continuous on the compact box given by $|\lambda(p)|\le2p^{7/64}$ for $p\le l$. It is even in every variable, because each local index is a square. Approximate it uniformly within $1/(2l)$ by a real polynomial, then average the polynomial over all sign changes of its variables. The uniform error stays at most $1/(2l)$ by evenness of the function being approximated. Adding $1/(2l)$ gives a polynomial $P^{(l)}$ nonnegative on the entire box, which contains both the cuspidal and continuous eigenvalues. Its harmonic mean has a limit by the fixed-index trace, and the limit is positive for sufficiently large $l$ because $\E_h\Ld\to\zeta(2)>0$. Indeed, the uniform approximation after adding the constant has error at most $1/l$, and Cauchy--Schwarz bounds the remaining limiting $L^1$ error by $O(l^{-1/2})$. This proves the approximation in the order of limits in \eqref{eq:UI}.
\section{The long Weyl element in degree three}\label{sec:three}
We establish a directional bound for the long Weyl element in the $\GL_3$
Kuznetsov formula and describe how to pass from its analytic test functions
to the smooth weights $h_F$. The degree is three throughout
Sections~\ref{sec:three}--\ref{sec:variance}. For the spectral parameter $\mu$
in the trace-zero plane, put
\[
 \nu_1\coloneqq (\mu_1-\mu_2)/3,\qquad
 \nu_2\coloneqq (\mu_2-\mu_3)/3,\qquad
 \nu_3\coloneqq (\mu_3-\mu_1)/3.
\]
A regular compact set is a compact subset of the imaginary parameter plane
that avoids the walls $\nu_j=0$. On its dilate by $T$, each $|\nu_j|$ is
comparable to $T$.

\subsection{The trace formulas}\label{subsec:spherical-trace-formulas}
We normalize the cuspidal and full traces by the same diagonal. The
cuspidal estimate uses the journal edition of Buttcane and Zhou
\cite[Theorem~3.3, journal edition]{BZ}. The test-function and kernel
citations below refer to arXiv:1611.01253v1 for Buttcane and Zhou \cite{BZ}
and arXiv:1512.01152v1 for Blomer and Buttcane \cite{BB}.
Let $\omega$ range over a
fixed regular compact set and fix a small $\eta>0$. In the coordinates $\mu$,
the test function of \cite[(3)]{BZ}, see also \cite[\S5.2]{BB}, is
\[
 H_{\omega,T}(\mu)\coloneqq
 \prod_{j=1}^3\prod_{l=0}^{n_0}
 \left(\frac{\nu_j^2-(1+2l)^2/9}{T^2}\right)^2
 \left(\sum_{w\in S_3}
  \exp\left(\sum_{j=1}^3\frac{((w\mu)_j-T\omega_j)^2}{T^{2-2\eta}}\right)
 \right)^2 .
\]
Here $S_3$ permutes the coordinates, and the integer $n_0$ is chosen large
enough for the polynomial truncations used in this section. The exponent
agrees with the one in root coordinates because
$\sum_j\mu_j^2=3\sum_j\nu_j^2$. On the unitary spectrum $-\ol\mu$ is a
permutation of $\mu$. Since $\omega$ is imaginary, conjugation permutes the
terms in the Gaussian sum by evenness of the quadratic form. The product
before squaring is also real, since the squared root differences are
permuted by conjugation. Thus $H_{\omega,T}$ is nonnegative on the unitary
spectrum.

Let $\Delta_{\omega,T}$ be the diagonal of the Kuznetsov formula at
$(1,1),(1,1)$ with cuspidal weights $1/\Ld$. We denote the normalized full
spectral functional by $\mathcal K_{\omega,T}$ and its cuspidal part by
$\mathcal C_{\omega,T}$, so that
\[
 \mathcal C_{\omega,T}(U)=
 \frac{1}{\Delta_{\omega,T}}\sum_F H_{\omega,T}(\mu_F)U_F/\Ld .
\]
In these conventions $\Delta_{\omega,T}$ is $1/(256\pi^5)$ times the integral
of $H_{\omega,T}(\ii u)$ against
\[
 \prod_{j<l}\left((u_j-u_l)\tanh\frac{\pi(u_j-u_l)}2\right)
 \dd u_1\dd u_2,\qquad u_3=-u_1-u_2 .
\]
Indeed, in \cite[Theorem~10]{But} the spherical cusp sum is multiplied by
$2\pi/3$ \cite[(5)]{But}, the identity kernel is one \cite[(21)]{But}, and
the spectral density has factor $1/(384\pi^4)$ \cite[(19)]{But}. After
rescaling the cusp sum, the constant is
$3/(2\pi)\cdot 1/(384\pi^4)=1/(256\pi^5)$. In the passage to the real
coordinates $u_1,u_2$, the two imaginary differentials cancel the sign of
the three tangent factors. All kernel integrals are taken in the coordinates
$\mu$. We use this normalization again in Section~\ref{sec:aligned}.

The Gaussian has width $T^{1-\eta}$ in two independent coordinates. Near each
center the density is comparable to $T^3$ and the polynomial factor is
bounded above and below by positive constants. Integrating over the
neighborhoods of the centers and bounding the Gaussian tails gives
$\Delta_{\omega,T}\asymp T^{5-2\eta}$ uniformly in $\omega$. The continuous
part is a positive measure on the unitary Eisenstein spectrum, with Hecke
eigenvalues normalized at $(1,1)$. In particular, the cuspidal trace of a
square times a nonnegative local polynomial is at most the full trace.

For integers $m_1,m_2,n_1,n_2\ge1$, we use the cuspidal estimate of
Buttcane and Zhou \cite[Theorem~3.3, journal edition]{BZ}. With the
diagonal normalization above, we relax the exponent $7/64$ to $1/6$
as in Lemma~\ref{lem:support-25} and obtain
\begin{align}\label{tr}
 \mathcal C_{\omega,T}&(A_F(n_1,n_2)\ol{A_F(m_1,m_2)})
 =\1_{(n_1,n_2)=(m_1,m_2)} \\
 &+O\Big(T^{2\eta}(Tm_1m_2n_1n_2)^\varepsilon
      \big(T^{-4}(m_1m_2n_1n_2)^{1/2}
          +T^{-2}(m_1m_2n_1n_2)^{1/6}\big)\Big).\notag
\end{align}
The factor $T^{2\eta}$ comes from division by
$\Delta_{\omega,T}\asymp T^{5-2\eta}$. When the powers of $T$ at
$\eta=\varepsilon=0$ satisfy the desired inequality strictly, we may take
$\eta$ and $\varepsilon$ equal and sufficiently small. In particular, setting
all four indices to one gives $\mathcal C_{\omega,T}(1)=1+o(1)$.

For $m,n\asymp Y$ we use the full trace at $(m,1),(n,1)$ in the form
\cite[(13)--(15)]{BZ} and \cite[\S\S5, 8]{BB}. The diagonal is $\1_{m=n}$,
and both short Weyl element terms are rapidly small. In one term the moduli
satisfy $D_1=nD_2^2$ and the kernel argument has absolute value
$m/(nD_2^3)$. In the other, $D_1=ma$ and $D_2=ma^2$ for an integer
$a\ge1$, and the argument has absolute value $n/(ma^3)$. Both arguments
are bounded, so they lie below the threshold of \cite[\S5.3]{BB}. The
remaining term is the sum over $\mathfrak s_1,\mathfrak s_2\in\{-1,1\}$ of
\begin{equation}\label{eq:long}
 \sum_{D_1,D_2\ge1}
 \frac{\Kl_3(\mathfrak s_1,\mathfrak s_2 n,m,1;D_1,D_2)}{D_1D_2}
 \frac{\Phi_{\omega,T}^{\mathrm{an}}(-\mathfrak s_1 y_1,-\mathfrak s_2 y_2)}{\Delta_{\omega,T}},
 \qquad y_1=\frac{mD_2}{D_1^2},\quad y_2=\frac{nD_1}{D_2^2},
\end{equation}
where $\Phi_{\omega,T}^{\mathrm{an}}$ is unrestricted, with the constants
of \cite[(14)--(15)]{BZ} in the matched convention of Lemma~\ref{lem:matched}.
Formula \eqref{eq:long} is the contribution to the
trace of $A_F(n,1)\ol{A_F(m,1)}$. The spectral weights are real, so conjugation
gives the same error bound for the reversed indices. All estimates are
uniform in the signs.

The long Weyl element Kloosterman sum is
\[
 \Kl_3(a,b,c,c_2;D_1,D_2)=\sum
 e\left(\frac{aB_1+c(Y_1D_2-Z_1B_2)}{D_1}
       +\frac{bB_2+c_2(Y_2D_1-Z_2B_1)}{D_2}\right).
\]
The sum runs over $B_j,C_j\bmod D_j$ with $(B_j,C_j,D_j)=1$ and
$D_1C_2+B_1B_2+D_2C_1\equiv0\bmod D_1D_2$. The representatives of the
$B_j$ are fixed, and $Y_j,Z_j$ are integers satisfying
$Y_jB_j+Z_jC_j\equiv1\bmod D_j$ \cite[(1.1)]{BB}, \cite[(6.1)]{Bl}. We use
Stevens' bound \cite[Theorem~5.1]{Ste} in the level-one form of
\cite[(4.1)]{BBM}, with the pairing of the arguments corrected to give
\begin{equation}\label{eq:gcd}
 \frac{|\Kl_3(a,b,c,c_2;D_1,D_2)|}{\sqrt{D_1D_2}}
 \ll_\varepsilon(D_1D_2)^\varepsilon
 \sqrt{(D_1,D_2)(ac,[D_1,D_2])(bc_2,[D_1,D_2])}.
\end{equation}

We restrict the moduli using the support of the transform. For $Y\ll T^6$,
the polynomial truncation and smooth spectral restriction of
\cite[\S5.2]{BB} and \cite[(14)--(15)]{BZ} apply. After truncating at a
sufficiently large fixed power of $T$, we may restrict the spectral integral
smoothly to a slightly larger regular set at scale $T$. Derivatives of order
$j$ of the restricted test function are $O_j(T^{-j(1-\eta)})$. The support
condition \cite[(5.6)]{BB} allows us, up to a rapidly small total error, to
require
\[
 \min(y_1^{1/3}y_2^{1/6},y_2^{1/3}y_1^{1/6})\gg T^{1-O(\eta)}.
\]
The squares of the two expressions in the minimum are
$m^{2/3}n^{1/3}/D_1$ and $n^{2/3}m^{1/3}/D_2$, respectively. Hence
\begin{equation}\label{eq:mod}
 D_i\ll YT^{-2+O(\eta)}\qquad(i=1,2).
\end{equation}
For a dyadic range of indices, we retain the full rectangle given by
\eqref{eq:mod} at the largest $Y$ in the range. The resulting kernel remains
smooth in the indices because the set of moduli no longer depends on the
individual indices.

\subsection{Passing from the analytic test functions to smooth weights}\label{sec:bump}
We approximate the prescribed Weyl-invariant weight by averaging the
analytic test functions over their centers. Write $\omega=\ii v$ with
$v_3=-v_1-v_2$, and let $P_\infty(v)$ be the limit of the squared polynomial
factor of $H_{\ii v,T}$ at $\mu=T\ii v$. This is a smooth, symmetric, strictly
positive function on regular compact sets. With $h/P_\infty$ extended by zero
off the support of $h$, put
\[
 \mathcal H_T(\mu)\coloneqq\frac{T^{2\eta}}{\sqrt3\,\pi}
 \int \frac{h(\ii v)}{P_\infty(v)} H_{\ii v,T}(\mu)\dd v_1\dd v_2 .
\]
At $\mu=T\ii u$, with $u$ in a fixed regular enlargement, the six centers
$wu$ are uniformly separated. Consequently each cross term in the square of
the Gaussian sum is $O(\exp(-cT^{2\eta}))$. In each of the six square terms,
the substitution $z=T^\eta(v-wu)$ has Jacobian $T^{-2\eta}$ and gives the
Gaussian integral
\[
 \int_{\R^2}\exp\bigl(-2(z_1^2+z_2^2+(z_1+z_2)^2)\bigr)\dd z_1\dd z_2
 =\frac{\pi}{2\sqrt3}.
\]
By uniform continuity and Gaussian decay, the integral for each such term,
after the Jacobian is canceled by $T^{2\eta}$, tends uniformly to
$\pi h(\ii u)/(2\sqrt3\,P_\infty(u))$. Here both $h$ and $P_\infty$ are
Weyl invariant. The common polynomial factor tends uniformly to
$P_\infty(u)$, and the prefactor $1/(\sqrt3\,\pi)$ accounts for the six
equal limits. We conclude that $\mathcal H_T(T\ii u)=h(\ii u)+o(1)$
uniformly on the enlargement.

The tails outside the enlargement are rapidly small, even in sums with
polynomially bounded indices. For tempered parameters this follows from
separation from the centers. For a nontempered unitary parameter the symmetry
$\mu\sim-\ol\mu$ pairs two coordinates with nonzero real parts and equal
imaginary parts. Its real parts are bounded by unitarity and its imaginary
part is at distance $\gg T$ from all centers. When the norm of the parameter
is much larger than $T$, the distance is at least a fixed multiple of that
norm. These Gaussian bounds, together with the polynomial bounds in
Section~\ref{sec:reduce}, justify the summation of the tails.

To compute the integrated diagonal, we rescale $u$ by $T$. The measure
contributes $T^2$, and the density divided by $T^3$ converges uniformly on
regular compact sets to $\prod_{j<l}|u_j-u_l|$. The uniform approximation on
the enlargement and the Gaussian tail bound therefore show that the
integrated diagonal divided by $T^5$ tends to
\begin{equation}\label{eq:mass3}
 c_3\int h(\ii u)\prod_{j<l}|u_j-u_l|\dd u_1\dd u_2,
\end{equation}
where $c_3>0$ is independent of $h$. To compare with the harmonic mass for
$h_F$, first replace $h$ by a nonnegative smooth comparison function equal
to one on the enlargement. Its integrated test function is at least $1/2$
there for large $T$. Applying \eqref{tr} at the trivial index and integrating
over the centers bounds the total harmonic mass on the enlargement by
$O(T^5)$. Thus replacing $\mathcal H_T$ by $h_F$ at the trivial index incurs
an error $o(T^5)$, and $T^{-5}\sum_F h_F/\Ld$ tends to \eqref{eq:mass3}.

The same comparison transfers estimates for statistics. If a nonnegative
statistic has normalized expectation $O(1)$ uniformly in the analytic test
functions, integration with the comparison function bounds its unnormalized
harmonic sum on the enlargement by $O(T^5)$. Multiplication by the uniform
approximation error then contributes $o(T^5)$. For a bound depending on $T$,
we apply the argument to the statistic divided by that bound. We use this
argument only when the resulting statistic has at most polynomial growth,
so that the tail estimates apply. After integration over the centers and
normalization by the mass, a uniform upper estimate with its leading
constant, or a uniform asymptotic, thus passes to $\E_h$. For a signed
statistic the same conclusion holds when its absolute value has a
nonnegative majorant satisfying the comparison bound.

In particular, at any fixed finite set of primes the joint distribution of
the Satake classes under $\E_h$ converges to that of independent
Haar-distributed conjugacy classes in $\SU(3)$ (compare \cite{Zhou}). The
Hecke identities of Section~\ref{sec:reduce} identify products of irreducible
characters with coefficients to which we may apply \eqref{tr} against the
trivial index. Every product with at least one nontrivial character has
limiting mean zero, as it does under the product Haar measure by character
orthogonality. Symmetric Laurent polynomials form a conjugation-stable
algebra on the compact local ranges, including the nontempered parameters.
They separate classes because the elementary symmetric functions determine
the polynomial with the Satake parameters as roots. The
Stone--Weierstrass theorem then gives convergence for all continuous
functions on the product of the local ranges.

\subsection{Cancellation in one direction of the kernel}\label{sec:direction}
The ratio of the kernel arguments determines the gain over the absolute
bound. Away from equality of the arguments, one of three directions has
nonzero spectral frequency but zero first derivative of the Bessel argument
at the center of integration.

\begin{lemma}\label{lem:three-directional}
Fix a sufficiently small $\delta>0$ and take $0<\eta<\delta/20$. For the
arguments in \eqref{eq:long} with $m,n\asymp Y\ll T^6$ and moduli in
\eqref{eq:mod}, set
\[
 r\coloneqq(y_1/y_2)^{1/3}=(m/n)^{1/3}D_2/D_1,\qquad
 q_{\mathrm{dir}}\coloneqq\min(1,|r-1|).
\]
Then, uniformly in the center $\omega$, the indices, the moduli, and the
signs,
\begin{equation}\label{eq:direction}
 \big|\mathcal K_{\omega,T}^{\mathrm{reg}}(\pm y_1,
 \pm y_2)\big|
 \ll T^{-2+O(\delta)}
 \begin{cases}
 1 & q_{\mathrm{dir}}\le T^{-1+\delta},\\
 (Tq_{\mathrm{dir}})^{-1}&q_{\mathrm{dir}}>T^{-1+\delta}.
 \end{cases}
\end{equation}
The constant in $O(\delta)$ is absolute.
\end{lemma}

\begin{proof}
We use the Weyl-symmetrized integral representation from
Subsection~\ref{subsec:long-direction}, derived from the kernel of Buttcane
and Zhou \cite[arXiv:1611.01253v1, Section~4.1]{BZ}. With $w$ denoting its
second integration variable, the second spectral power is
$(y_1/(y_2w^{3/2}))^{-\nu_2}$, the third variable is
$z_3=y_1^2/(y_2^2z_1w)$, and the Bessel argument divided by $4\pi$ is the
square root of the absolute value of
\[
 y_2(1+\sigma_1\sqrt{z_1})(1+\sigma_2\sqrt w)(1+\sigma_3\sqrt{z_3}).
\]
Put $w=1/z_2$. Reversing the endpoints preserves the multiplicative measure.
The identity $|1+\sigma_2/\sqrt{z_2}|=|1+\sigma_2\sqrt{z_2}|/\sqrt{z_2}$
extracts the factor $1/\sqrt{z_2}$, and for $\sigma_2=-1$ the sign factor
changes by a constant off the zero set, which has measure zero. The two
spectral powers now read
\[
 (y_2z_1^{3/2}/y_1)^{-\nu_1}(y_1z_2^{3/2}/y_2)^{-\nu_2}.
\]
We have $z_3=z_2y_1^2/(z_1y_2^2)$, and the Bessel functions are evaluated
at $4\pi Z$, where
\begin{equation}\label{eq:Z}
 Z=\left|\frac{y_2}{\sqrt{z_2}}\prod_{j=1}^3
                (1+\sigma_j\sqrt{z_j})\right|^{1/2},\qquad
 \sigma_j\in\{1,-1\}.
\end{equation}
The substitution
\[
 \sqrt{z_1}=r\e^{t_1},\qquad \sqrt{z_2}=r^{-1}\e^{t_2},\qquad
 \sqrt{z_3}=r\e^{t_2-t_1}
\]
respects the relation for $z_3$. It changes the measure
$\dd z_1\dd z_2/(z_1z_2)$ to $4\dd t_1\dd t_2$ and the product of the spectral
powers to $\exp(-3\nu_1t_1-3\nu_2t_2)$. Up to fixed constants, the restricted
and normalized transform is therefore a finite sum over the signs $\sigma_j$ of integrals with this
spectral phase against the spectral test function and density, multiplied by
sign factors and by $K_0(4\pi Z)$ or $Y_0(4\pi Z)$. Here $K_0$ and $Y_0$ are
the modified and ordinary Bessel functions of the second kind of order zero.
The sign factors have modulus at most one and are constant on each component
of the complement of the lines where a negative-sign factor in \eqref{eq:Z}
vanishes.

The spectral integral localizes $t=(t_1,t_2)$ near the origin. On the regular
enlargement, each derivative of the Gaussian contributes a factor
$O(T^{-(1-\eta)})$ to its $L^1$ bound. The remaining spectral factors obey
the same derivative bounds relative to their sizes. Integrating by parts
in the root coordinate for which $|t_i|$ is largest gives, for every $j$,
the bound
\[
 C_j T^{5-2\eta}(1+T^{1-\eta}|t|)^{-j}
\]
for the resulting function of $t$. We insert a smooth cutoff equal to one
on $|t_i|\le\rho_T$ for both $i$ and supported on $|t_i|\le2\rho_T$, where
$\rho_T\coloneqq T^{-1+2\eta}$.

To justify the cutoff, both Bessel functions are bounded for $Z\ge1$ and
are $O(1+|\log Z|)$ for $Z<1$. For $Z<1$, \eqref{eq:Z} gives the bound
\[
 1+|\log Z|\ll 1+\log T+|t|+
      \sum_i\log^+\frac1{|\mathfrak l_i(t)|},\qquad
 \log^+x\coloneqq\max(0,\log x),
\]
where the sum runs over the affine forms belonging to the negative-sign
factors, among
\[
 \mathfrak l_1(t)=\log r+t_1,\qquad
 \mathfrak l_2(t)=-\log r+t_2,\qquad
 \mathfrak l_3(t)=\log r+t_2-t_1.
\]
Indeed, $|1-\e^v|\asymp|v|$ for $|v|\le1$, and the other logarithms grow at
most linearly. The values of $|\log y_2|$ and $|\log r|$ are $O(\log T)$
because the indices and moduli are polynomially bounded. Integration normal
to each line shows that its logarithmic singularity has integral
$O(a^2(1+|\log a|))$ over a square of side $a\le1$, uniformly in the
position of the square. Summing the spectral decay bound over dyadic annuli
now bounds the discarded part by a rapidly small error, since
$T^{1-\eta}\rho_T=T^\eta$. On $|t_1|,|t_2|\le2\rho_T$, the same logarithmic
integral gives a normalized absolute bound $O(\rho_T^2\log T)$. This proves
the first case of \eqref{eq:direction}.

Now suppose $q_{\mathrm{dir}}>T^{-1+\delta}$. On the square of integration,
$\rho_T/q_{\mathrm{dir}}\ll T^{2\eta-\delta}$. Since $|\log r|\gg q_{\mathrm{dir}}$, no affine form
associated with a negative-sign factor vanishes there. The signs are thus
constant on the square. Differentiation of the logarithms in \eqref{eq:Z}
gives derivatives of order $j\ge1$ of $\log Z$ bounded by $O_j(q_{\mathrm{dir}}^{-j})$.
For a negative-sign factor this bound follows from the distance to its
zero line, while a positive-sign factor has bounded logarithmic derivatives.
The first derivative bound gives $Z\asymp Z(0)$ on the square, and the
derivatives of $Z$ of order $j$ are then $O_j(Z(0)q_{\mathrm{dir}}^{-j})$.

Write $\mathfrak f(v)\coloneqq v/(1+v)$. At the center, differentiation of
\eqref{eq:Z} yields
\[
 2\nabla\log Z(0)=
 \big(\mathfrak f(\sigma_1r)-\mathfrak f(\sigma_3r),\,
      \mathfrak f(\sigma_3r)-\mathfrak f(\sigma_2r)\big).
\]
In the second component the contribution from $1/\sqrt{z_2}$ is $-1$,
which combines with $\mathfrak f(\sigma_2/r)$ by the identity
$\mathfrak f(v^{-1})=1-\mathfrak f(v)$. Two of the three signs agree.
If $\sigma_1=\sigma_3$, the first component vanishes, and if
$\sigma_2=\sigma_3$, the second component vanishes. If $\sigma_1=\sigma_2$,
the sum of the components vanishes. Consequently
$\partial_{\mathbf e}Z(0)=0$ for one of the directions
$\mathbf e=(1,0),(0,1),(1,1)$. In each of these directions the spectral
frequency has modulus $\gg T$, since $\nu_1$, $\nu_2$, and
$\nu_1+\nu_2=-\nu_3$ all have size $T$ on the regular enlargement.

If $Z(0)\ge T^{2-\delta}q_{\mathrm{dir}}^2$, then $Z(0)>T^\delta$, and the large-argument
bound $O(Z^{-1/2})$ gives an additional factor $T^{-1+\delta/2}/q_{\mathrm{dir}}$ in
the absolute estimate on the square. Otherwise retain the spectral integral
inside the $t$ integral and integrate by parts along $\mathbf e$. In the
scaled coordinates $t/\rho_T$, the first derivative of $Z$ along $\mathbf e$
is $O(Z(0)\rho_T^2/q_{\mathrm{dir}}^2)$ by its vanishing at the center and the Hessian
bound. For each derivative of order $j\ge2$, the bound
$O_j(Z(0)(\rho_T/q_{\mathrm{dir}})^j)$ is at most $O_j(Z(0)\rho_T^2/q_{\mathrm{dir}}^2)$. Thus all
these positive-order derivatives are $O_j(T^{-\delta+4\eta})$ in this case.

The ordinary derivatives of both Bessel functions are bounded for $Z\ge1$.
For small $Z$, we use their convergent power series in $Z^2$ and the
logarithmic multiples of such series. The derivatives of $\log Z$ are
bounded in the scaled coordinates, and $|\log Z|\ll\log T$ because the
square stays away from the zero lines. Together with the cutoff bounds and
the constancy of the signs, these estimates give $O_j(1+\log T)$ for every
fixed directional derivative of the integrand without its spectral phase
on the scaled square. Each integration by parts against the linear
spectral phase gains $(T\rho_T)^{-1}=T^{-2\eta}$. Taking sufficiently many
integrations gives the second case of \eqref{eq:direction}.
\end{proof}

\section{Single indices and pairs of primes in degree three}\label{sec:primes}
We bound the second moments of individual coefficients and evaluate the
full trace for pairs of primes below the conductor. The arithmetic estimate
for the long Weyl element also holds above the conductor, provided the
variable parts of the indices are units modulo the two moduli.

\subsection{Second moments of individual coefficients}
The cuspidal trace gives a uniform second moment throughout the range
$n\le T^{3+\Delta}$ for each fixed $0\le\Delta<1/2$. Take both indices in
\eqref{tr} to be $(n,1)$. The product of the four index components is $n^2$,
so the error is
\[
 \ll T^{2\eta+8\varepsilon}
       \bigl(T^{-1+\Delta}+T^{-1+\Delta/3}\bigr).
\]
For sufficiently small $\eta$ and $\varepsilon$, the error tends to zero
uniformly. Since $|A_F(n,1)|=|\lambda_F(n)|$, the comparison in
Subsection~\ref{sec:bump} gives $\E_h|\lambda_F(n)|^2\ll1$.

\subsection{The squarefull parts of the moduli}
For unit variable indices, the arithmetic bound depends only on the
squarefull parts of the moduli. We use the factorization of long Weyl
element Kloosterman sums in \cite[(6.3)]{Bl}, \cite[Property~4.7]{BFG}.
When $D_i=b_iF_i$ with $(b_1b_2,F_1F_2)=1$, the sum factors into one with
moduli $(b_1,b_2)$ and one with moduli $(F_1,F_2)$. In each factor the first
two arguments are multiplied by units determined by the complementary
moduli, and the last two arguments are unchanged. Thus prime divisibility of
the arguments on each side is preserved. For $(F_1,F_2)=1$ we also have, by
\cite[(1.2)]{BB},
\begin{equation}\label{eq:coprime}
 \Kl_3(a,b,c,c_2;F_1,F_2)=\Kl_2(aF_2,c;F_1)\Kl_2(c_2F_1,b;F_2).
\end{equation}

\begin{lemma}\label{lem:three-squarefull}
Let $D^\square$ denote the squarefull part of $D$, namely the product of the
prime powers $\ell^a\parallel D$ with $a\ge2$. Fix positive integers
$l_1,l_2$ and set $m=l_1p$ and $n=l_2q$, where $p,q$ are integers that are
units modulo $D_1D_2$. For polynomially bounded moduli and every
$\varepsilon>0$,
\begin{equation}\label{eq:squarefull}
 \frac{|\Kl_3(\pm1,\pm n,m,1;D_1,D_2)|}{\sqrt{D_1D_2}}
 \ll_{\varepsilon,l_1,l_2} T^\varepsilon (D_1^\square D_2^\square)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
Split off every prime $\ell$ that occurs to exponent exactly one in both
moduli and does not divide $l_1l_2$. All four arguments are units at such a
prime, so the sum at $(\ell,\ell)$ equals $\ell+1$ by \cite[(1.3)]{BB}. The
normalized local factors are $1+1/\ell$, whose product is bounded by a divisor
function and hence is $O_\varepsilon(T^\varepsilon)$ for polynomially
bounded moduli.

Apply \eqref{eq:gcd} once to the remaining moduli. The greatest common
divisors involving the first and third, and the second and fourth,
arguments are at most $l_1$ and $l_2$, respectively, by the unit hypotheses
and the preservation of divisibility under factorization. A remaining common
prime with exponents $a,b\ge1$ contributes $\ell^{\min(a,b)/2}$ from the
greatest common divisor of the moduli. For $a,b\ge2$ this is at most
$\ell^{(a+b)/4}$ because $2\min(a,b)\le a+b$. If exactly one exponent is one,
the other is at least two, so its fourth root already bounds $\ell^{1/2}$.
If $a=b=1$, then $\ell\mid l_1l_2$, and the product of such factors is
bounded in terms of $l_1,l_2$. Combining the bounds, with a smaller
$\varepsilon$ in the preliminary estimates, gives \eqref{eq:squarefull}.
\end{proof}

\subsection{The trace at a pair of primes}
Below the conductor, the moduli are smaller than the primes. The squarefull
bound then applies to every term, and the directional bound controls the
sum over moduli away from the ratio $r=1$.

\begin{proposition}\label{prop:three-prime-pairs}
Fix positive integers $l_1,l_2$ and fix $\delta_1>0$. Let $m=l_1p$ and
$n=l_2q$ with $p,q$ primes in $[X,2X]\cap[2,T^{3-\delta_1}]$. For every
fixed $\upsilon>0$, upon taking the test-function parameter $\eta$
sufficiently small in terms of $\upsilon$ and $\delta_1$, we have
\begin{equation}\label{eq:entry}
 \mathcal K_{\omega,T}\big(A_F(m,1)\ol{A_F(n,1)}\big)
 =\1_{m=n}+O_{l_1,l_2,\upsilon}(T^{-2+\upsilon})
\end{equation}
uniformly in the center and the primes.
\end{proposition}

\begin{proof}
We may replace $\delta_1$ by $\min(\delta_1,1)$. By \eqref{eq:mod}, each
modulus is $O_{l_1,l_2}(XT^{-2+O(\eta)})$, hence is smaller than both primes
for large $T$. Choose $\delta$ small in terms of $\delta_1$ and then take
$\eta$ smaller still. All moduli are then $\ll T^{1-\delta_1/2}$.
Lemma~\ref{lem:three-squarefull} applies to all these moduli. Its proof uses
only polynomial boundedness and the unit condition on $p,q$; the stronger
size bound on the moduli is used in the summation.

For $U\ge1$, grouping $D\le U$ by $a=D^\square$ gives
\[
 \sum_{D\le U}(D^\square)^{1/2}
 \le U\sum_{\substack{a\le U\\\ell\mid a\Rightarrow\ell^2\mid a}}a^{-1/2}
 \ll_\varepsilon U^{1+\varepsilon}.
\]
Indeed, each squarefull $a$ divides at most $U/a$ integers in the sum, and
the remaining sum is bounded by
$U^\varepsilon\prod_\ell(1+\sum_{j\ge2}\ell^{-j(1/2+\varepsilon)})$.
The product converges because its first nonconstant terms are
$\ell^{-1-2\varepsilon}$.

Divide the moduli into ranges $D_i\asymp U_i$ with $U_i$ powers of two.
If $|r-1|\le1/2$, then $U_1\asymp U_2\asymp U$ with constants depending
only on $l_1,l_2$. For $|r-1|\le\Xi\le1/2$, the ratio
$r=(m/n)^{1/3}D_2/D_1$ confines $D_2$, for each $D_1$, to an interval of
length $O(\Xi U)$. The same bound holds for the interval of possible $D_1$
for each $D_2$, since both $(m/n)^{1/3}$ and its inverse are bounded. Each
modulus therefore occurs in at most $O(1+\Xi U)$ allowed pairs. Applying
Cauchy--Schwarz over these pairs, and using the one-variable estimate for
the squares of the weights $(D^\square)^{1/4}/\sqrt D$, gives
\[
 \sum_{|r-1|\le\Xi}
 \frac{(D_1^\square D_2^\square)^{1/4}}{\sqrt{D_1D_2}}
 \ll_\varepsilon T^\varepsilon(1+\Xi U).
\]
At $\Xi=T^{-1+\delta}$ this is $O(T^\varepsilon)$ because
$U\ll T^{1-\delta_1/2}$. On successive dyadic bands
$\Xi/2<|r-1|\le\Xi$ above the initial width, \eqref{eq:direction} supplies
the factor $(T\Xi)^{-1}$. The resulting bound per band is
$O(T^\varepsilon((T\Xi)^{-1}+U/T))=O(T^\varepsilon)$.

For $|r-1|\gg1$, the unrestricted sum of the same weights is
$O(T^\varepsilon\sqrt{U_1U_2})$ by Cauchy--Schwarz and the one-variable
estimate. Here the directional factor is $O(1/T)$, so this contribution is
also $O(T^\varepsilon)$ before the common kernel factor. We now include
$T^{-2+O(\delta)}$ from \eqref{eq:direction} and $T^\varepsilon$ from
\eqref{eq:squarefull}. The number of dyadic ranges and bands contributes
only powers of $\log T$, and there are four sign choices in \eqref{eq:long}.
The short terms are rapidly small, and conjugation gives the stated order
of the indices. Since the constant in the exponent $O(\delta)$ is absolute,
we can choose $\delta,\eta,\varepsilon$ sufficiently small in terms of
$\upsilon$ and $\delta_1$ to obtain \eqref{eq:entry}.
\end{proof}
\section{A two-variable diagonal in degree three}\label{sec:kernel}
We bound the harmonic second moment of $\lambda_F(mn)$, where the product
$mn$ ranges beyond the single indices considered in Section~\ref{sec:primes}.
Write $u_n\coloneqq\log n/\log T$, and let $C_c^\infty(I)$ denote the
smooth functions with compact support in an interval $I$.

\begin{proposition}\label{double}
For every nonnegative $V\in C_c^\infty((0,3))$, the statistic
\[
 \mathcal X_F(V)\coloneqq\frac1{(\log T)^2}\sum_{m,n\ge1}
 \frac{|\lambda_F(mn)|^2}{mn}V(u_m)V(u_n)
\]
satisfies
\[
 \limsup_{T\to\infty}\E_h\mathcal X_F(V)
 \le \bigg(\int_0^3 V(t)\dd t\bigg)^2.
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{double}]
\renewcommand{\qedsymbol}{}
The diagonal comes from applying the trace formula to the square at
$(N,1)$, where $N=mn$. For an upper bound we retain the whole nonnegative
square. Its diagonal, after summation over $m$ and $n$, is exactly
\[
 \bigg(\frac1{\log T}\sum_{m\ge1}\frac{V(u_m)}{m}\bigg)^2
 =\bigg(\int_0^3 V(t)\dd t+o(1)\bigg)^2.
\]
Indeed, for $f_T(x)=x^{-1}V(\log x/\log T)$, the error on replacing the
sum by the integral is at most $\int_1^\infty|f_T'(x)|\dd x=O_V(1)$ before
we divide by $\log T$. In the integral itself, the substitution
$t=\log x/\log T$ gives $\log T\int_0^3 V(t)\dd t$. The short Weyl elements
are negligible by Section~\ref{sec:three}.

For the long Weyl element, insert a smooth dyadic partition of unity in
$m$ and $n$. On a block $m\asymp U$, $n\asymp V_0$, set $Y\coloneqq UV_0$.
The support of $V$ lies a fixed distance below $3$, so there is a fixed
$0<\delta_1<1$ such that $Y\le T^{6-\delta_1}$ for large $T$. Extracting
$1/Y$ from the factor $1/(mn)$ leaves a weight whose derivatives of each
fixed order in $m/U$ and $n/V_0$ are uniformly bounded. We seek a power
saving on each block, uniform in $U$, $V_0$, and the spectral center
$\omega$. The uniformity in $\omega$ permits the comparison in
Subsection~\ref{sec:bump}, and the $O((\log T)^2)$ blocks preserve a power
saving.

In \eqref{eq:long} both indices are now $N$, so
\[
 y_1=\frac{ND_2}{D_1^2},\qquad
 y_2=\frac{ND_1}{D_2^2},\qquad r=\frac{D_2}{D_1}.
\]
For each pair of moduli and each sign choice, write
\[
 g\coloneqq(D_1,D_2),\qquad
 \mathcal S_N\coloneqq\frac{\Kl_3(\pm1,\pm N,N,1;D_1,D_2)}{\sqrt{D_1D_2}}.
\]
The moduli are polynomially bounded in $T$, so \eqref{eq:gcd} gives
$|\mathcal S_N|\ll_\varepsilon T^\varepsilon\sqrt g\,(N,[D_1,D_2])$
after adjusting $\varepsilon$. The greatest common divisor can be bounded
on average over the block:
\begin{align*}
 \frac1Y\sum_{\substack{m\asymp U\\ n\asymp V_0}}(mn,[D_1,D_2])
 &\le\frac1Y\sum_{a\mid[D_1,D_2]}a\sum_{a_1a_2=a}
   \#\{m\asymp U:a_1\mid m\}\,\#\{n\asymp V_0:a_2\mid n\}\\
 &\ll\sum_{a\mid[D_1,D_2]}\sum_{a_1a_2=a}1
 \ll_\varepsilon T^\varepsilon .
\end{align*}
For the first inequality, bound the greatest common divisor by the sum of
its divisors and, whenever $a\mid mn$, take $a_1=(a,m)$ and $a_2=a/a_1$.
Then $a_1\mid m$ and $a_2\mid n$. The two counts are $O(U/a_1)$ and
$O(V_0/a_2)$ respectively: a count vanishes if the divisor exceeds the
upper endpoint, and otherwise the ratio of the scale to the divisor is
bounded below by a positive constant. The last estimate is the divisor
bound in the polynomial range.

\subsection{The smaller moduli}
For the smaller moduli, the directional estimate for the spectral kernel
suffices after averaging the Kloosterman bound. Choose
$0<\delta_{\mathrm{split}}<\min(\delta_1/20,1/100)$. Next take $\delta>0$
small compared with $\delta_{\mathrm{split}}$ and then take
$\eta,\varepsilon>0$ small compared with $\delta$.
Split the moduli into dyadic ranges $D_i\asymp X_i$.

When $D_1,D_2\asymp X$ and $|D_1-D_2|\ll\Xi X$, count pairs with $g=a$ by
counting all pairs of multiples of $a$. There are $O(X/a)$ choices for the
first modulus and $O(1+\Xi X/a)$ choices for the second. It follows that
\[
 \sum\frac{\sqrt g}{\sqrt{D_1D_2}}
 \ll\frac1X\sum_{a\ll X}\sqrt a\,\frac Xa\bigg(1+\frac{\Xi X}{a}\bigg)
 \ll \sqrt X+\Xi X,
\]
where the sum on the left is over the specified pairs. Use this estimate
first with $\Xi=T^{-1+\delta}$, and then on the dyadic bands
$|r-1|\asymp\Xi$ above this threshold where $|r-1|$ is small. On these
bands \eqref{eq:direction} supplies the additional factor $(T\Xi)^{-1}$,
which gives $O(\sqrt X+X/T)$ after multiplication by the pair count.
When $|r-1|\gg1$, the unrestricted weighted count is
$\ll\sqrt{X_1X_2}\sum_{a\ge1}a^{-3/2}\ll\sqrt{X_1X_2}$, and
\eqref{eq:direction} supplies the additional factor $O(T^{-1})$.
Combining these bounds with the divisor average and the common normalized
kernel factor $T^{-2+O(\delta)}$ bounds the contribution by
\begin{equation}\label{eq:small}
 \ll T^{O(\delta)}\bigg(\frac{(X_1X_2)^{1/2}}{T^3}
                   +\frac{(X_1X_2)^{1/4}}{T^2}\bigg).
\end{equation}
This is a power saving for $X_1X_2<T^{6-2\delta_{\mathrm{split}}}$.

\subsection{Smoothness for the larger moduli}\label{sec:smoothkernel}
For $X_1X_2\ge T^{6-2\delta_{\mathrm{split}}}$, we localize the normalized kernel to
\begin{equation}\label{eq:strip}
 D_i\asymp X,\qquad |D_1-D_2|\ll XT^{-1+\delta}.
\end{equation}
In this range, up to a rapidly decreasing error in value, the kernel is
$T^{-2}$ times a smooth function of $N\asymp Y$ with
$(N\partial_N)^j$ derivative $O_j(T^{C(j+1)\delta})$ for an absolute
constant $C$. Only the retained function is differentiated in
Section~\ref{sec:poisson}; the errors in the localization need only be
estimated in value.

First consider ratios separated from one. For $r\ge1+c$ with a fixed
small $c>0$, \eqref{eq:Z} expresses $Z^2$ as $Nr^2/D_2$ times the
absolute value of
\[
 (1+\sigma_1r^{-1}\e^{-t_1})(1+\sigma_2r^{-1}\e^{t_2})
 (1+\sigma_3r^{-1}\e^{t_1-t_2}).
\]
The factors are bounded away from zero on the square of
Subsection~\ref{sec:direction}. Each derivative of positive order of their
product is $O_j(r^{-1})$, and taking the square root gives the bound
$O_j(\sqrt{Y/D_2})$ for the positive-order derivatives of $Z$.
For $r\le1-c$, the prefactor is $N/(rD_2)$, and the corresponding factors
are $1+\sigma_1r\e^{t_1}$, $1+\sigma_2r\e^{-t_2}$, and
$1+\sigma_3r\e^{t_2-t_1}$. Their derivatives of positive order are $O_j(r)$,
so the derivatives of $Z$ are $O_j(\sqrt{Y/D_1})$. In each case the larger
modulus is $\gg T^{3-\delta_{\mathrm{split}}}$, and $Y\le T^{6-\delta_1}$ makes the
derivative bounds $O_j(T^{3/2-\delta_1/3})$.

In the direction chosen in Subsection~\ref{sec:direction} the first derivative
of $Z$ vanishes at the center. After rescaling by $\rho_T$, the mean value
theorem bounds the first derivative by
$O(T^{3/2-\delta_1/3}\rho_T^2)$. Higher derivatives have the same bound
because each carries at least two powers of $\rho_T$. Integration by parts
against the linear spectral phase, as in Subsection~\ref{sec:direction},
therefore makes the contribution rapidly decreasing.

For $|r-1|<c$, both moduli have size $X$ and
$\sqrt{Y/X}\ll T^{3/2-\delta_1/3}$. Let $n_\sigma$ count the negative signs
in \eqref{eq:Z}. For $n_\sigma=0$, the factors are bounded away from zero
and the same argument applies with derivative bounds $O_j(\sqrt{Y/X})$,
even at $r=1$. Now suppose $q_{\mathrm{arg}}=|r-1|>T^{-1+\delta}$. At the center,
$Z(0)\asymp\sqrt{Y/X}\,q_{\mathrm{arg}}^{n_\sigma/2}$. If $n_\sigma=3$, then
\[
 \frac{Z(0)}{q_{\mathrm{arg}}^2}\ll T^{3/2-\delta_1/3}q_{\mathrm{arg}}^{-1/2}
              \ll T^{2-\delta_1/3-\delta/2}.
\]
Thus $Z(0)<T^{2-\delta}q_{\mathrm{arg}}^2$ for large $T$, and we again use the integration
by parts of Subsection~\ref{sec:direction}.

The remaining patterns have $n_\sigma\in\{1,2\}$. The gradient formula
for $\log Z$ in Subsection~\ref{sec:direction} has a component of size
$\gg q_{\mathrm{arg}}^{-1}$ because
$|\mathfrak f(r)-\mathfrak f(-r)|=2r/|1-r^2|$. When
$Z(0)/q_{\mathrm{arg}}\le T^{1+\delta/3}$, the lower bound on $q_{\mathrm{arg}}$ gives
$Z(0)/q_{\mathrm{arg}}^2\le T^{2-2\delta/3}$. Hence
$Z(0)\rho_T^2/q_{\mathrm{arg}}^2\le T^{-2\delta/3+4\eta}\to0$ because
$\eta<\delta/20$. The integration by parts in the direction with vanishing
first derivative applies unchanged. When $Z(0)/q_{\mathrm{arg}}>T^{1+\delta/3}$,
we have $Z(0)\gg T^{4\delta/3}$. In the coordinate of the large component,
the derivative of $Z$ has size $\asymp Z(0)/q_{\mathrm{arg}}$ throughout the square:
its variation is $O(Z(0)\rho_T/q_{\mathrm{arg}}^2)$ by the Hessian bound, and
$\rho_T/q_{\mathrm{arg}}=o(1)$. This derivative dominates the linear spectral frequency
$O(T)$.

For $Z\ge1$ we use the classical Bessel expansions
\cite[\S\S10.17, 10.40]{DLMF}. The $K_0$ term decays exponentially.
Write the $Y_0$ term as the sum of the phases $\exp(\pm4\pi\ii Z)$ times
smooth amplitudes whose $j$th derivatives in $Z$ are $O_j(Z^{-1/2-j})$.
It suffices to use a finite expansion of this form to any
prescribed order, with remainder $O_A(Z^{-A})$. On the scale $\rho_T$,
the derivative of the combined phase $\varphi$ in the chosen coordinate
has modulus $\asymp\rho_T Z(0)/q_{\mathrm{arg}}\gg T^{\delta/3}$. Its derivatives of
order $j$ are
$O_j((\rho_T Z(0)/q_{\mathrm{arg}})(\rho_T/q_{\mathrm{arg}})^{j-1})$, and the rescaled smooth
amplitudes and cutoffs have bounded derivatives. In particular, the
reciprocal of the phase derivative and each of its fixed-order derivatives
are $O(q_{\mathrm{arg}}/(\rho_T Z(0)))$. Each integration by parts using
$(\ii\varphi')^{-1}\partial$ therefore gains a factor
$O(q_{\mathrm{arg}}/(\rho_T Z(0)))$. This proves the localization to \eqref{eq:strip}.

Inside \eqref{eq:strip}, every factor with a negative sign has size
$O(T^{-1+\delta})$ on the square. For $n_\sigma=3$ we therefore have
\[
 Z\ll T^{3/2-\delta_1/3}T^{-3/2+3\delta/2}\ll1.
\]
For $n_\sigma\in\{1,2\}$, insert a smooth cutoff that is one for
$Z\le T^{4\delta}$ and zero for $Z>2T^{4\delta}$. To bound its complement,
partition the absolute values of the negative affine forms $\mathfrak l_i$
from Subsection~\ref{sec:direction} by smooth dyadic cutoffs. The forms are
$O(T^{-1+\delta})$, and the product of their absolute values is
$\asymp Z^2X/Y$. On the complement $Z\ge T^{4\delta}$, so each absolute
value is bounded below by a fixed negative power of $T$. There are thus
$O((\log T)^2)$ dyadic pieces.

On one such piece let $s$ be the smallest scale, attained by
$\mathfrak l_i$. Choose a bounded vector along which $\mathfrak l_i$
increases at unit speed and the other negative form, if any, stays fixed.
Such a vector exists because the gradients $(1,0)$, $(0,1)$, and $(-1,1)$
are pairwise independent. After rescaling distances along this direction by
$s$, the chosen factor contributes $s/(2\mathfrak l_i(t))+O(s)$ to the
logarithmic derivative of $Z$. The positive factors contribute $O(s)$,
and the other negative form contributes zero. Since
$|\mathfrak l_i(t)|\asymp s$, the logarithmic derivative has modulus
$\asymp1$. Higher rescaled derivatives of $\log Z$ are bounded, so the
rescaled derivatives of $Z$ of positive order are $O_j(Z)$.

On the same scale, the derivative of the linear spectral phase is
$O(Ts)=O(T^\delta)$. Derivatives of order $j$ of the square cutoff are
$O_j((1+s/\rho_T)^j)=O_j(T^{j\delta})$, whereas those of the dyadic cutoffs
are $O_j(1)$. The sign factors are constant away from the zero lines,
which these pieces avoid. The Bessel expansion now gives combined phases
with first derivative of modulus $\gg Z$ and higher derivatives $O_j(Z)$.
The reciprocal phase derivative and its rescaled derivatives are
$O_j(Z^{-1})$. The product rule therefore gives a factor
$O(T^\delta/Z)=O(T^{-3\delta})$ per integration by parts. Taking sufficiently
many integrations, including on the logarithmically many pieces, makes
the discarded contribution rapidly decreasing.

It remains to differentiate the retained integral in $N$. The sign
boundaries are independent of $N$, and $N\partial_NZ=Z/2$. The expansions
at zero and at infinity bound the $(N\partial_N)^j$ derivatives of each
Bessel factor, including the cutoff, by
\[
 O_j\big(T^{4j\delta}(1+\log^+(1/Z))\big).
\]
The logarithmic majorant of Subsection~\ref{sec:direction} is integrable over
the square, uniformly for $N\asymp Y$. It justifies differentiation under
the integral and gives the normalized bound
$O_j(\rho_T^2\log T\,T^{4j\delta})$. Since $\rho_T=T^{-1+2\eta}$, this is
$T^{-2}O_j(T^{C(j+1)\delta})$, as claimed.
\end{proof}

\section{Two-dimensional Poisson summation}\label{sec:poisson}
We use Poisson summation to treat the remaining moduli in the diagonal estimate.

\begin{proof}[Proof of Proposition~\ref{double}, continued]
We apply Poisson summation in both variables on the range \eqref{eq:strip}. Both moduli
have size $X\gg T^{3-\delta_{\mathrm{split}}}$ and satisfy
$|D_1-D_2|\ll XT^{-1+\delta}$. For each pair we must estimate
\begin{equation}\label{average}
 \mathcal U\coloneqq\frac1Y\sum_{m,n\ge1}\Psi(m/U,n/V_0)\mathcal S_{mn}.
\end{equation}
The weight $\Psi$ may depend on the moduli and has fixed compact support in
the open positive quadrant. Its derivatives of order $j$ are bounded by
$T^{O((j+1)\delta)}$. In fact, writing $N=Y(m/U)(n/V_0)$ in the retained
kernel of Subsection~\ref{sec:smoothkernel} expresses the ordinary derivatives
in the scaled variables as bounded combinations of logarithmic derivatives
in $N$, since both scaled variables stay away from zero. We restore the
factor $T^{-2+O(\delta)}/X$ from the normalized kernel and the moduli after
summing the bounds for $\mathcal U$. The divisor average in
Section~\ref{sec:kernel} gives the trivial bound
$|\mathcal U|\ll T^{O(\delta)}\sqrt g$.

\subsection{Factorization and Fourier expansion}
We separate the moduli into the prime powers that occur in both and those
that occur in just one. Write $D_i=b_iF_i$, where $b_i$ contains the full
prime powers in $D_i$ of the primes dividing $g$. Thus $b_1$ and $b_2$
have the same prime divisors. Set
\[
 \mathfrak b\coloneqq[b_1,b_2],\qquad
 b_1b_2=g\mathfrak b,\qquad D_{\times}\coloneqq F_1F_2\asymp\frac{X^2}{g\mathfrak b}.
\]
The integers $F_1$, $F_2$, and $\mathfrak b$ are pairwise coprime. The
factorization in \cite[(6.3)]{Bl} and \cite[(1.2)]{BB} gives
\begin{equation}\label{eq:double-poisson-factor}
 \mathcal S_N=\frac{G(N)}{\sqrt{D_{\times}}}
 \sum_{\substack{x\bmod D_{\times}\\(x,D_{\times})=1}}e\bigg(\frac{xN+c\ol x}{D_{\times}}\bigg),
 \qquad (c,D_{\times})=1.
\end{equation}
Indeed, by \eqref{eq:coprime}, up to inverting the variable, each classical
sum at $F_i$ has the form $\Kl_2(c_i,c_i'N;F_i)$ with units $c_i,c_i'$
independent of $N$. Substituting $c_i'\ol w_i$ for the summation variable
puts the phase in the form $(Nw_i+c_ic_i'\ol w_i)/F_i$. By the Chinese
remainder theorem, the pair $(w_1,w_2)$ corresponds to the residue $x$
with $x\equiv F_2w_1\pmod{F_1}$ and $x\equiv F_1w_2\pmod{F_2}$.
In the combined phase the coefficient of $N$ is $x/D_{\times}$ modulo one, and
the remaining part is $c\ol x/D_{\times}$ with
$c\equiv c_ic_i'F_{3-i}^2\pmod{F_i}$. Thus the only inverses in the
combined phase are of units independent of $N$.

The factor $G$ has period $\mathfrak b$ because only the residues of $N$
modulo $b_1$ and $b_2$ occur. Both greatest common divisors in
\eqref{eq:gcd} involving the arguments are $(N,\mathfrak b)$ for this
factor. The bound \cite[(4.1)]{BBM} therefore gives
$|G(N)|\ll T^\varepsilon\sqrt g\,(N,\mathfrak b)$. Expand
$G(N)=\sum_{v\bmod\mathfrak b}\wh G(v)e(vN/\mathfrak b)$. Bounding the
greatest common divisor by the sum of its divisors gives
\[
 |\wh G(v)|\le\frac1{\mathfrak b}\sum_{t\bmod\mathfrak b}|G(t)|
 \ll \frac{T^\varepsilon\sqrt g}{\mathfrak b}
       \sum_{a\mid\mathfrak b}a\frac{\mathfrak b}{a}
 \ll T^{2\varepsilon}\sqrt g.
\]
Writing $v/\mathfrak b$ in lowest terms groups the terms by their exact
denominator. The denominator $1$ occurs only for the trivial term.

\subsection{Poisson summation for a fixed Fourier term}
For each term $e(aN/s)$ with $s\mid\mathfrak b$ and $(a,s)=1$, Poisson
summation modulo $q\coloneqq sD_{\times}$ leaves a Ramanujan sum at modulus $D_{\times}$.
To see this, note that $sx+D_{\times}a$ is a unit modulo $q$. Summation over $r_2$
in the following expression vanishes unless
$r_1\equiv-\ol{(sx+D_{\times}a)}k_2\pmod q$, when it gives $q$ times the phase in
$r_1$. Hence
\[
 \sum_{r_1,r_2\bmod q}
 e\bigg(\frac{(sx+D_{\times}a)r_1r_2+k_1r_1+k_2r_2}{q}\bigg)
 =q\,e\bigg(\frac{-\ol{(sx+D_{\times}a)}k_1k_2}{q}\bigg).
\]
Extend $\Psi$ by zero to $\R^2$. This extension is smooth because the
support is compact in the open quadrant. With the Fourier transform
$\wh\Psi(\mathbf y)=\int_{\R^2}\Psi(\mathbf z)e(-\mathbf z\cdot\mathbf y)\dd\mathbf z$,
Poisson summation on the residue class $(r_1,r_2)$ gives
\[
 \frac Y{q^2}\sum_{k_1,k_2\in\Z}
 \wh\Psi(k_1U/q,k_2V_0/q)
 e\bigg(\frac{k_1r_1+k_2r_2}{q}\bigg).
\]
The factor $Y$ cancels the $1/Y$ in \eqref{average}. The contribution of
this Fourier term, before multiplication by its Fourier coefficient, is
therefore
\begin{equation}\label{eq:double-poisson-term}
 \frac1{q\sqrt{D_{\times}}}\sum_{k_1,k_2\in\Z}
 \wh\Psi(k_1U/q,k_2V_0/q)
 e\bigg(\frac{-\ol a\,\ol{D_{\times}}^{\,2}k_1k_2}{s}\bigg)
 c_{D_{\times}}(c-\ol s^{\,2}k_1k_2),
\end{equation}
where $c_{D_{\times}}(t)$ is the Ramanujan sum $\sum_{\substack{x\bmod D_{\times}\\(x,D_{\times})=1}}e(xt/D_{\times})$.
Indeed, $e(t/q)=e(\ol{D_{\times}}t/s)e(\ol st/D_{\times})$, and the inverse of $sx+D_{\times}a$
reduces to $\ol{D_{\times}}\,\ol a$ modulo $s$ and to $\ol s\,\ol x$ modulo $D_{\times}$.
Combining the resulting phase modulo $D_{\times}$ with $e(c\ol x/D_{\times})$ in
\eqref{eq:double-poisson-factor} and summing over $\ol x$ gives $c_{D_{\times}}$.
A factor of modulus one is interpreted as trivial.

Fix $C_0$ so that the derivatives of order $j$ of $\Psi$ are
$O_j(T^{C_0(j+1)\delta})$. Integration by parts in the coordinate of larger
frequency gives
\[
 |\wh\Psi(\mathbf y)|\ll_A T^{C_0\delta}
          (1+T^{-C_0\delta}|\mathbf y|)^{-A}
 \qquad (\mathbf y\in\R^2).
\]
If $|k_1|>T^{(C_0+1)\delta}q/U$ or
$|k_2|>T^{(C_0+1)\delta}q/V_0$, half of this decay gives
$O_A(T^{-A\delta/2})$. For $A\ge8$, the other half is summable by
comparison with integrals and contributes
$O((1+T^{C_0\delta}q/U)(1+T^{C_0\delta}q/V_0))$. These factors, the bound
$|c_{D_{\times}}|\le D_{\times}$, and the numbers and weights of the moduli and Fourier terms
are polynomial in $T$. Taking $A$ sufficiently large makes the tail
rapidly decreasing.

For the retained terms with $k_1k_2\ne0$, group the frequencies by
$k=k_1k_2$. In the polynomial ranges in question, for $V_1\ge0$ we have
\[
 \sum_{1\le|k|\le V_1}|c_{D_{\times}}(c-\ol s^{\,2}k)|
 \ll T^\varepsilon(V_1+D_{\times}).
\]
Indeed, insert $c_{D_{\times}}(t)=\sum_{j\mid(D_{\times},t)}j\mu_{\mathrm{Mob}}(D_{\times}/j)$. For each $j\mid D_{\times}$
the condition $j\mid c-\ol s^{\,2}k$ specifies one residue class, since
$s$ is coprime to $D_{\times}$. That class contains at most $2V_1/j+2$ integers
in the indicated range, and summing $j(2V_1/j+2)$ over $j\mid D_{\times}$ gives
the bound. Each nonzero $k$ with $|k|\le T^{O(\delta)}q^2/Y$ has at most
twice its number of positive divisors as ordered signed factorizations
$k_1k_2$, so the multiplicity is $O_\varepsilon(T^\varepsilon)$.

On the two axes the Ramanujan sum satisfies $|c_{D_{\times}}(c)|\le1$ because
$(c,D_{\times})=1$. Since $U,V_0\gg1$, the terms on the axes contribute
$O(T^{O(\delta)}q)$ before normalization. Using the bound for
$\wh\Psi$ and the estimates off the axes, the total before division is
$O(T^{O(\delta)}(q^2/Y+D_{\times}+q))$. After division by $q\sqrt{D_{\times}}$, the
inequality $D_{\times}\le q=sD_{\times}$ bounds \eqref{eq:double-poisson-term} by
\[
 T^{O(\delta)}\bigg(\frac{s\sqrt{D_{\times}}}{Y}+\frac1{\sqrt{D_{\times}}}\bigg).
\]
There are at most $s$ numerators for each denominator $s\mid\mathfrak b$.
Summing the bound with the Fourier coefficients, and using the divisor
bound to absorb the number of denominators, we obtain
\begin{align}
 |\mathcal U|
 &\ll T^{O(\delta)}\sqrt g\bigg(
        \frac{\mathfrak b^2\sqrt{D_{\times}}}{Y}+\frac{\mathfrak b}{\sqrt{D_{\times}}}\bigg)\notag\\
 &\ll T^{O(\delta)}\bigg(\frac{X\mathfrak b^{3/2}}{Y}
                 +\frac{g\mathfrak b^{3/2}}{X}\bigg).
 \label{eq:double-poisson-bound}
\end{align}
The second line follows from $D_{\times}\asymp X^2/(g\mathfrak b)$.

\subsection{Summation including common factors}
We interpolate the Poisson bound with the divisor estimate before summing
over the moduli. For $a,b,c\ge0$ and $0<t<1$, the inequalities
$\min(a,b+c)\le\min(a,b)+\min(a,c)$ and
$\min(a,b)\le a^{1-t}b^t$ allow us to interpolate the two terms of
\eqref{eq:double-poisson-bound} separately with $\sqrt g$. Taking exponent
$1/2$ on the first Poisson term and $1/4$ on the second gives
\begin{equation}\label{eq:double-poisson-interpolation}
 |\mathcal U|\ll T^{O(\delta)}\bigg(
 g^{1/4}\mathfrak b^{3/4}\sqrt{X/Y}
 +g^{5/8}\mathfrak b^{3/8}X^{-1/4}\bigg).
\end{equation}
For fixed $b_1,b_2$, choose first a multiple of $b_1$ of size $X$ and
then a multiple of $b_2$ within $O(XT^{-1+\delta})$ of it. This gives
$O((X/b_1)(T^{-1+\delta}X/b_2+1))$ pairs. Since the trivial and
interpolated bounds both hold for each pair, we may use a different one
for each summand of this count.

To use \eqref{eq:double-poisson-interpolation} with the first summand,
we bound the common-prime sum, for $0<t<1$, by
\begin{equation}\label{eq:double-poisson-common}
 \sum_{\substack{b_i\ll X\\p\mid b_1\Leftrightarrow p\mid b_2}}
 \frac{g^t\mathfrak b^{1-t}}{b_1b_2}\ll_{\varepsilon,t}T^\varepsilon.
\end{equation}
The condition in the sum holds for every prime $p$. At each prime the
exponents $a,b$ in $b_1,b_2$ are both positive or both zero. For positive
exponents the local summand is
$p^{-(1-t)\min(a,b)-t\max(a,b)}$. The pair $(1,1)$ contributes $1/p$.
For $a\le b$ the summand is $p^{-a-t(b-a)}$; summing geometrically and
then interchanging $a$ and $b$ for the other order bounds the remaining
positive pairs by $O_t(p^{-1-\min(t,1-t)})$. Extending the exponents to
infinity gives an upper bound by an Euler product over $p\ll X$.
Mertens' theorem bounds this product by $O_t(\log(2X))$, which proves
\eqref{eq:double-poisson-common}.

For the second summand of the pair count we use the trivial bound
$T^{O(\delta)}\sqrt g$ and the estimate
$\sum_{b_1,b_2}\sqrt g/b_1\ll T^\varepsilon\sqrt X$ under the same
restrictions. For fixed $b_1$, Rankin's trick bounds the number of
admissible $b_2$ by
\[
 (CX)^\varepsilon\prod_{p\mid b_1}(1-p^{-\varepsilon})^{-1}
 \ll_\varepsilon (CX)^\varepsilon b_1^\varepsilon
\]
for a fixed $C$ with $b_i\le CX$. The product bound holds because
$(1-p^{-\varepsilon})^{-1}\le p^\varepsilon$ for sufficiently large $p$,
and the smaller primes contribute a fixed factor. After adjusting
$\varepsilon$, the number of $b_2$ is $O_\varepsilon(T^\varepsilon)$.
Since $\sqrt g/b_1\le b_1^{-1/2}$ and the sum of $b_1^{-1/2}$ over
$b_1\ll X$ is $O(\sqrt X)$, the estimate follows.

Using \eqref{eq:double-poisson-common} with $t=1/4$ and $t=5/8$, the
first summand of the pair count contributes at most
$T^{O(\delta)}X^2T^{-1}(\sqrt{X/Y}+X^{-1/4})$. The second contributes
$O(T^{O(\delta)}X^{3/2})$. Restoring the factor $T^{-2+O(\delta)}/X$
bounds the total by
\[
 \ll T^{O(\delta)}\bigg[
 \frac X{T^3}\bigg(\sqrt{X/Y}+X^{-1/4}\bigg)+\frac{\sqrt X}{T^2}\bigg].
\]
By \eqref{eq:mod}, $X\ll YT^{-2+O(\eta)}$. Up to factors
$T^{O(\delta)}$, the three terms are therefore at most $Y/T^6$,
$Y^{3/4}/T^{9/2}$, and $Y^{1/2}/T^3$, respectively. Since
$Y\le T^{6-\delta_1}$, these bounds are at most $T^{-\delta_1}$,
$T^{-3\delta_1/4}$, and $T^{-\delta_1/2}$. The constants in the
exponents $O(\delta)$ are fixed: the frequency cutoff uses only a fixed
multiple of the derivative exponent, although the number of integrations
by parts may depend on $\delta$. Choose $\delta$ so that these exponents
are below $\delta_{\mathrm{split}}/2$ and $\delta_1/4$. These estimates and
\eqref{eq:small} give a power saving after summing over the
logarithmically many dyadic ranges. The comparison of
Subsection~\ref{sec:bump} now gives Proposition~\ref{double}.
\end{proof}
\section{The Rankin--Selberg measure and the length \texorpdfstring{$T^3$}{T cubed}}\label{sec:rs}\label{app:rankin}
We use the positive Rankin--Selberg coefficients to study the adjoint
residue in degree three. Above the scale $T^3$, Mellin inversion identifies
the residue with a smoothed coefficient sum. Below that scale, the second
moment from Proposition~\ref{double} will determine the contribution of the
large primes. The trace formula gives a range of overlap in which to compare
the two descriptions.

\begin{proposition}\label{prop:res}
In degree three, writing $L_p(s,F\times\widetilde F)$ for the Euler factor
of $\RS$ at $p$, we have
\begin{equation}\label{eq:res}
 \lim_{y\to\infty}\limsup_{T\to\infty}
 \E_h\Big|\Ld-\prod_{p\le y}(1-p^{-1})L_p(1,F\times\widetilde F)\Big|=0.
\end{equation}
For each fixed $7/4\le u<v\le3$, we also have
\begin{equation}\label{eq:prime}
 \lim_{T\to\infty}\E_h\Big|
  \sum_{T^u<p\le T^v}\frac{|\lambda_F(p)|^2}{p}-\log(v/u)\Big|^2=0.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:res}]
\renewcommand{\qedsymbol}{}
Write $\RS=\sum_{n\ge1}a_F(n)n^{-s}$ for $\Re s>1$. At a prime, the Cauchy
identity expresses the coefficient of $p^{-\ell s}$ as the sum of the
squared moduli of Schur polynomials indexed by partitions of $\ell$ with
at most three parts. The squared moduli occur because the Satake parameters
of $\widetilde F$ are the complex conjugates of those of $F$, up to
permutation.
Each such partition has the unique form
$(b'+j'+k',b'+j',b')$ with $b',j',k'\ge0$, so its size is $3b'+2j'+k'$.
The factor corresponding to $b'$ is a power of the determinant, which is
one, and the remaining character is $A_F(p^{j'},p^{k'})$. Multiplicativity
therefore gives
\begin{equation}\label{eq:rs}
 a_F(n)=\sum_{b^3 j^2 k=n}|A_F(j,k)|^2.
\end{equation}
In particular, $a_F(n)\ge0$ and $a_F(p)=|\lambda_F(p)|^2$. Let $\delta_x$
denote the unit mass at $x$. With $u_n=\log n/\log T$, put
\[
 \mathsf M_F\coloneqq\frac1{\log T}\sum_{n\ge1}\frac{a_F(n)}n\delta_{u_n},\qquad
 \Pi_y(F)\coloneqq\prod_{p\le y}(1-1/p)L_p(1,F\times\widetilde F).
\]
We write $\mathsf M(V)=\int V\dd\mathsf M$ for integration against a measure $\mathsf M$.

\subsection{The mean residue}
We compute the mean residue by comparing Mellin inversion with the trace
formula on $(3,13/4)$. For every smooth $V$ with compact support in
$(3,\infty)$, we have
\begin{equation}\label{mellin}
 \mathsf M_F(V)=\Ld\int V(t)\dd t+o(1)
\end{equation}
uniformly on the regular spectral region. Indeed, Mellin inversion of
$V(\log x/\log T)$ gives
\[
 \mathsf M_F(V)=\frac1{2\pi\ii}\int_{\Re s=1}L(1+s,F\times\widetilde F)
       \Big(\int V(t)T^{st}\dd t\Big)\dd s,
\]
where the factor $\log T$ in the Mellin transform cancels the normalization
of $\mathsf M_F$. Moving the contour to $\Re s=-1/2$ crosses only the pole at
$s=0$, whose residue gives the main term in \eqref{mellin}.

On the new line the six differences between distinct archimedean parameters
have size $\asymp T$, while the three diagonal differences vanish. The
analytic conductor is thus $\ll T^6(1+|\Im s|)^9$, and convexity gives
\[
 L(1+s,F\times\widetilde F)
 \ll_\varepsilon T^{3/2+\varepsilon}(1+|\Im s|)^C.
\]
With $t_0=\inf\supp V>3$, integrating by parts $j$ times bounds the inner
integral on this line by $O_{V,j}(T^{-t_0/2}(1+|\Im s|)^{-j})$. The
corresponding bounds in the strip justify the contour shift. Taking
$j>C+2$ and $\varepsilon<(t_0-3)/2$ makes the integral on the new line
$o(1)$.

To average \eqref{mellin}, take $V\ge0$ with integral one and compact
support in $(3,13/4)$. For $j^2k\le T^{13/4}$, the trace \eqref{tr} with
$(j,k)$ on both sides has $m_1m_2n_1n_2=(jk)^2\le T^{13/2}$. Its error is
\[
 O\big(T^{2\eta+O(\varepsilon)}(T^{-3/4}+T^{-11/12})\big)=o(1)
\]
for sufficiently small $\eta$ and $\varepsilon$. The comparison of
Subsection~\ref{sec:bump} therefore gives $\E_h|A_F(j,k)|^2=1+o(1)$ uniformly
in this range. Every term with $V(u_{b^3j^2k})\ne0$ lies in the range,
so \eqref{eq:rs} yields
\begin{equation}\label{means}
 \E_h \Ld
 =(1+o(1))\sum_{b,j\ge1}\frac{1}{b^3j^2}
          \frac1{\log T}\sum_{k\ge1}\frac{V(u_{b^3j^2k})}{k}+o(1)
 \ \longrightarrow\ \zeta(2)\zeta(3).
\end{equation}
The normalized inner sum is bounded uniformly in $b,j$ by
$O_V((\log T)^{-1}\sum_{k\le T^{13/4}}1/k)=O_V(1)$. For fixed $b,j$ the
shift $\log(b^3j^2)/\log T$ tends to zero, and the inner sum tends to one
by the sum-to-integral comparison used in Proposition~\ref{double}.
The outer weights $b^{-3}j^{-2}$ are summable, giving the stated limit.

\subsection{The finite local factors}
We next show that the Euler products have a positive limit on the Haar
probability space. Take independent Haar-distributed matrices in $\SU(3)$,
one for each prime, and let $\Pi_y$ denote the product evaluated at their
conjugacy classes. For each fixed $y$, the first two moments of $\Pi_y(F)$
converge to those of $\Pi_y$ by the fixed-prime distribution of
Subsection~\ref{sec:bump}. The factors are continuous and bounded on the
compact local ranges because $r_{F,p}^2/p<1$ there by \eqref{eq:sat}.

Every irreducible character in \eqref{eq:rs} has squared Haar norm one.
Using independence and summing the local series, we obtain
\[
 \E \Pi_y=\prod_{p\le y}\Big((1-1/p)\sum_{b,j,k\ge0}p^{-3b-2j-k}\Big)
       =\prod_{p\le y}(1-p^{-2})^{-1}(1-p^{-3})^{-1},
\]
where $\E$ is expectation on the Haar probability space. On the compact
group each character is bounded in modulus by the dimension of its
representation. The dimensions of the Schur modules grow polynomially,
so the terms of local degree at least two contribute $O(p^{-2})$ uniformly.
The normalized factor is thus $1+(|\lambda(p)|^2-1)/p+O(p^{-2})$. The
linear term is centered and uniformly $O(p^{-1})$, so the factor has second
moment $1+O(p^{-2})$ and the second moments of $\Pi_y$ are bounded. For
$z>y$, the tail product is independent of $\Pi_y$, and its first two
moments tend to one as $y\to\infty$, uniformly in $z$. Factoring the
mean square of $\Pi_z-\Pi_y$ gives $\E|\Pi_z-\Pi_y|^2=o_y(1)$.

The logarithms of the positive factors have independent centered linear
terms with summable variances and uniformly absolutely summable remainders.
By the convergence theorem for series of independent random variables their
sum converges almost surely to a finite value. Exponentiating gives a
positive limit, which agrees with the $L^2$ limit. Thus
\begin{equation}\label{Py}
 \Pi_y\longrightarrow \Pi>0\quad\text{almost surely and in } L^2,\qquad
 \E \Pi=\zeta(2)\zeta(3),\qquad
 \sup_y\limsup_{T\to\infty}\E_h \Pi_y(F)^2<\infty.
\end{equation}

\subsection{Integers without prime factors above \texorpdfstring{$T^{7/4}$}{T to the seven-fourths}}
We isolate the part of the coefficient measure supported on integers with
no prime factor above $T^{7/4}$. Let $P^+(n)$ denote the largest prime
factor of $n$, with $P^+(1)=1$, and put
\[
 \mathsf M^\flat_F\coloneqq\frac1{\log T}
  \sum_{P^+(n)\le T^{7/4}}\frac{a_F(n)}n\delta_{u_n},\qquad
 \mathsf M^\flat_0\coloneqq\frac1{\log T}
  \sum_{P^+(n)\le T^{7/4}}\frac1n\delta_{u_n}.
\]
Both measures have finite mass by convergence of the local series at $s=1$.
Mertens' theorem gives the uniform bound
\[
 \mathsf M^\flat_0([0,\infty))
 =\frac1{\log T}\prod_{p\le T^{7/4}}(1-1/p)^{-1}=O(1).
\]
In this section and the next, $\PP_h$ denotes probability under $\E_h$.
An error $E_{T,y}$ tends to zero in the iterated probability limit if
$\lim_{y\to\infty}\limsup_{T\to\infty}\PP_h(|E_{T,y}|>\varepsilon)=0$
for every $\varepsilon>0$.
\end{proof}

\begin{lemma}\label{smooth}
For every continuous $V$ with compact support in $[0,13/4)$, the difference
\[
 \mathsf M^\flat_F(V)-\Pi_y(F)\int_0^{13/4}
    V(t)\Big(1-\int_{7/4}^{\max(7/4,t)}\frac{\dd v}{v}\Big)\dd t
\]
tends to zero in the iterated probability limit. The convergence is uniform
over any family of such $V$ that is compact in the uniform norm and has a
common compact support.
\end{lemma}

\begin{proof}
We first compare $\mathsf M^\flat_F(V)$ with $\Pi_y(F)\mathsf M^\flat_0(V)$. For
$V(t)=\exp(-zt)$ with fixed $z\ge0$, let $s_{\mathrm{re}}=1+z/\log T$. The ratio
of the two transforms before multiplying by $\Pi_y(F)$ is exactly
\[
 \frac{\mathsf M^\flat_F(V)}{\mathsf M^\flat_0(V)}
 =\prod_{p\le T^{7/4}}(1-p^{-s_{\mathrm{re}}})L_p(s_{\mathrm{re}},F\times\widetilde F).
\]
Every factor is positive by \eqref{eq:rs}. In the logarithm of the product,
the terms of first degree at the primes $p>y$ sum to
$\sum_{y<p\le T^{7/4}} A_F(p,p)p^{-s_{\mathrm{re}}}$, since
$A_F(p,p)=|\lambda_F(p)|^2-1$ by \eqref{eq:hecke}. The harmonic mean square
of this sum is
\[
 \ll_h \sum_{p>y}p^{-2}
   +T^{2\eta+O(\varepsilon)}(T^{-1/2}+T^{-5/6})(1+\log T)^2.
\]
Indeed, we apply \eqref{tr} to the expanded square, with
$m_1m_2n_1n_2=p^2q^2\le T^7$, and bound the average with the comparison
function of Subsection~\ref{sec:bump}. The diagonal is bounded by the first
sum, while the sum of the absolute coefficients $p^{-s_{\mathrm{re}}}$ is at most
$1+\frac74\log T$. This gives the second term, which tends to zero for
sufficiently small $\eta$ and $\varepsilon$.

For each prime the absolute contribution of the higher powers to the
logarithm is bounded by
\[
 \sum_{j\ge2}\frac{1+|\sum_i\alpha_{i,F}(p)^j|^2}{j p^{js_{\mathrm{re}}}}
 \ll r_{F,p}^4/p^2.
\]
Here we sum a geometric majorant using $r_{F,p}^2/p\le2^{-2/7}$.
Section~\ref{sec:primes} gives $\E_h r_{F,p}^2\ll_h1$ for $p\le T^3$,
and \eqref{eq:sat} gives $\E_h r_{F,p}^4\le p^{5/7}\E_h r_{F,p}^2$.
Thus the expected total contribution of the higher powers at primes
$p>y$ is $O_h(\sum_{p>y}p^{-9/7})$, which tends to zero. Chebyshev's
inequality for the linear terms and Markov's inequality for the higher
powers show that the logarithmic tail tends to zero in the iterated
probability limit.

For fixed $y$, the product over $p\le y$ at $s_{\mathrm{re}}$ differs from
$\Pi_y(F)$ by $o(1)$ uniformly, by continuity on the compact local ranges.
Exponentiating the logarithmic tail gives a factor tending to one in the
iterated probability limit. The finite products are bounded in probability
in that limit by \eqref{Py}, and $\mathsf M^\flat_0(V)$ is uniformly bounded.
Consequently $\mathsf M^\flat_F(V)-\Pi_y(F)\mathsf M^\flat_0(V)$ tends to zero in the
iterated probability limit for each exponential test.

Taking $z=0$ shows that $\mathsf M^\flat_F([0,\infty))$ is bounded in probability
as $T\to\infty$. Given a probability tolerance, first choose $y$ so that
the error exceeds one with smaller limiting probability, then bound the
remaining term using \eqref{Py} and the bound for $\mathsf M^\flat_0([0,\infty))$.
Every continuous compactly supported function on $[0,\infty)$ extends
continuously by zero to $[0,\infty]$. Under the change of variable
$x=\e^{-t}$ it is continuous on $[0,1]$, so it is uniformly approximable by
polynomials in $\e^{-t}$. For uniform error $\varepsilon_0$, the change in
the difference of the two integrals is bounded by
\[
 \varepsilon_0\big(\mathsf M^\flat_F([0,\infty))
    +\Pi_y(F)\mathsf M^\flat_0([0,\infty))\big).
\]
The bounds in probability let us send $\varepsilon_0$ to zero after
applying the comparison to the polynomial. The same estimate applied to a
finite $\varepsilon_0$-net gives uniformity over compact test families.

It remains to evaluate $\mathsf M^\flat_0(V)$. An integer with $u_n<13/4$ has at
most one prime factor above $T^{7/4}$, counted with multiplicity, because
$13/4<7/2$. We may therefore subtract the multiples of each such prime
without counting any integer twice:
\[
 \mathsf M^\flat_0(V)=\frac1{\log T}\sum_{n\ge1}\frac{V(u_n)}n
 -\sum_{7/4<u_p\le13/4}\frac1p\,\frac1{\log T}
             \sum_{n\ge1}\frac{V(u_n+u_p)}n.
\]
The first sum tends to $\int_0^\infty V(t)\dd t$, and the normalized
inner sum tends uniformly in $p$ to $\int_{u_p}^\infty V(t)\dd t$.
For step functions this follows from $\sum_{n\le x}1/n=\log x+O(1)$,
and uniform approximation gives the continuous case. Mertens' theorem on
subintervals gives weak convergence of
$\sum_{7/4<u_p\le13/4}p^{-1}\delta_{u_p}$ to $\dd v/v$ on $[7/4,13/4]$.
Interchanging the two integrals in the limit of the subtracted term gives
the density in the lemma. This deterministic convergence is uniform on the
stated families by a finite net and the mass bound for $\mathsf M^\flat_0$.
Multiplication by $\Pi_y(F)$ preserves this convergence for fixed $y$,
since that finite product is bounded.
\end{proof}

\subsection{The remaining primes and the residue}
The weighted measure on the remaining primes determines the rest of the
limiting Rankin--Selberg measure.

\begin{proof}[Proof of Proposition~\ref{prop:res}, continued]
\renewcommand{\qedsymbol}{}
To apply Lemma~\ref{smooth}, let $I_0=[7/4,13/4]$ and put
\[
 \mathcal B_T\coloneqq\sum_{u_p\in I_0}\frac{|\lambda_F(p)|^2}{p}\delta_{u_p},
 \qquad m_{I_0}(\dd t)\coloneqq\1_{I_0}(t)\dd t/t.
\]
The total mass $\mathcal B_T(I_0)$ is bounded uniformly on the regular
spectral region. To see this, multiply the completed Rankin--Selberg
function by $s(s-1)$. The resulting entire function has order one and is
even in the variable $s-1/2$. In the Hadamard product, pair opposite roots
in that variable. The paired product converges because the inverse squared
moduli of the nonzero roots are summable. A root at the center contributes
a power of $s-1/2$ of even degree. The exponential factor is therefore
constant by evenness. Each root has real part at most one in the original
$s$-variable, so it contributes a nonnegative real part to the logarithmic
derivative at real $s_{\mathrm{re}}>1$. At $s_{\mathrm{re}}=1+1/\log T$ we obtain
\[
 -\frac{L'}{L}(s_{\mathrm{re}},F\times\widetilde F)
 \le\frac{1}{s_{\mathrm{re}}}+\frac1{s_{\mathrm{re}}-1}
   +\sum_{j,l=1}^3\Re\frac{\Gamma_{\R}'}{\Gamma_{\R}}
                    (s_{\mathrm{re}}-\mu_{j,F}+\mu_{l,F})
 \le 4\log T+O(1).
\]
The diagonal terms are bounded, and Stirling's formula bounds each of
the six terms with $j\ne l$ by $\frac12\log T+O(1)$. The Dirichlet
coefficient of $-(L'/L)(s,F\times\widetilde F)$ at $p^j$ is
$(\log p)|\sum_i\alpha_{i,F}(p)^j|^2\ge0$. For $u_p\in I_0$ we have
$\log p\ge\frac74\log T$ and $p^{-s_{\mathrm{re}}}\ge p^{-1}\e^{-13/4}$, so the
first powers of these primes alone contribute at least
$\frac74(\log T)\e^{-13/4}\mathcal B_T(I_0)$. Thus $\mathcal B_T(I_0)\ll1$.

From any sequence $T\to\infty$ we can extract a subsequence along which
$\Ld$, $\mathcal B_T$, and the fixed-prime classes converge jointly in
distribution under $\E_h$. The residue is bounded in probability by
\eqref{means} and Markov's inequality. The positive measures $\mathcal B_T$
have bounded mass on a compact interval and hence lie in a weakly compact
set. The countable product of the compact local ranges is a compact metric
space. The joint laws are therefore tight, and the extraction follows by
Prokhorov's theorem. Denote the first two limits by $D_\infty$ and
$\mathcal B$. The limiting classes have the Haar distribution of
Subsection~\ref{sec:bump}. Expectations of limiting variables refer to their
joint law, without any assumption of independence between $\mathcal B$
and the local classes.

For every bounded continuous function $\vartheta$ of finitely many local
classes, we have the equality of finite measures
\begin{equation}\label{mixed}
 \E[\vartheta\,\mathcal B]=(\E \vartheta)\,m_{I_0}.
\end{equation}
First take $\vartheta=\ol{\lambda(r)}\lambda(s)$ with fixed prime support,
as in Section~\ref{sec:reduce}. For large $T$, every prime with $u_p\in I_0$
is coprime to $rs$. Inserting $|\lambda_F(p)|^2$ thus replaces the indices
by $rp$ and $sp$. The trace \eqref{tr} has diagonal $\1_{r=s}$ and error
$o(1)$ uniformly, since $m_1m_2n_1n_2=rsp^2\ll_{r,s}T^{13/2}$. For a
continuous test on $I_0$, multiply by its value at $u_p$ divided by $p$
and sum over $p$. The errors still tend to zero because $\sum1/p$ over
$u_p\in I_0$ is bounded. The passage to $h_F$ uses the deterministic
bound for $\mathcal B_T(I_0)$ on the larger regular compact set and the
boundedness of the fixed local factors, as in Subsection~\ref{sec:bump}.

The diagonal $\1_{r=s}$ equals the Haar expectation of
$\ol{\lambda(r)}\lambda(s)$ by character orthogonality. Joint convergence
and the Mertens calculation give \eqref{mixed} for linear combinations of
these products. The symmetric Laurent polynomials separate the local
classes and are closed under conjugation on the local ranges, so uniform
approximation and the mass bound give \eqref{mixed} for $\vartheta$.
Taking $\vartheta=1$ gives $\E\mathcal B=m_{I_0}$. At any prescribed
point, such as $7/4$, $3$, or $13/4$, the mass of $\mathcal B$ is
nonnegative with expectation zero and hence vanishes almost surely.

Extend $\mathcal B$ and $m_{I_0}$ by zero off $I_0$. Along the extracted
subsequence $\mathsf M_F$ converges on $[0,13/4)$ to
\begin{equation}\label{Mlim}
 \Pi\,\Upsilon(t)\dd t,\qquad
 \Upsilon(t)\coloneqq1+(\mathcal B-m_{I_0})([0,t]),
\end{equation}
in the sense that its integrals against any finite list of continuous
compactly supported tests converge in distribution jointly with the
preceding variables. For any such test $V$, the identity
\[
 \mathsf M_F(V)=\mathsf M^\flat_F(V)
   +\sum_{7/4<u_p\le13/4}\frac{|\lambda_F(p)|^2}{p}
                       \mathsf M^\flat_F\big(V(\cdot+u_p)\big)
\]
is exact. Every contributing integer with a prime factor above $T^{7/4}$
has exactly one such factor $p$, with multiplicity one. Its complementary
factor is below $T^{7/4}$ and coprime to $p$, so multiplicativity gives
the summand. The possible prime with $u_p=7/4$ belongs to the unshifted
sum, and its mass in $\mathcal B_T$ is $O(T^{-1/2})$ by \eqref{eq:sat}.

The translates by $v\in I_0$ form a compact family in the uniform norm by
uniform continuity and have a common compact support in $[0,13/4)$.
Each translated test is supported below $13/4-7/4<7/4$, where the density
in Lemma~\ref{smooth} is one. We may therefore replace
$\mathsf M^\flat_F(V(\cdot+u_p))$ by $\Pi_y(F)\int_{u_p}^\infty V(t)\dd t$.
The total error tends to zero in the iterated probability limit because it
is bounded by the uniform error in the lemma times $\mathcal B_T(I_0)$.
For fixed $y$, the resulting expression is a continuous function of the
finite local data and $\mathcal B_T$, up to the negligible endpoint prime.
Its translated part converges to
\[
 \Pi_y\int_{I_0}\int_v^\infty V(t)\dd t\,\mathcal B(\dd v)
  =\Pi_y\int V(t)\,\mathcal B([0,t])\dd t.
\]
The unshifted part, by Lemma~\ref{smooth}, is approximated by the integral
of $V$ against $\Pi_y(1-m_{I_0}([0,t]))\dd t$ in the relevant range.

To pass to the iterated limit, test the joint vector against a bounded
Lipschitz function. Changing one coordinate by an error $E_{T,y}$ changes
the expectation by at most the Lipschitz constant times $\varepsilon_0$
plus twice the supremum norm times $\PP_h(|E_{T,y}|>\varepsilon_0)$.
Take the limit superior as $T\to\infty$, then let $y\to\infty$ using
\eqref{Py}, and finally let $\varepsilon_0\to0$. Applying the bound to
each coordinate proves \eqref{Mlim}. In particular, $\mathsf M_F([0,c])$ is
bounded in probability for each $0\le c<13/4$. A nonnegative continuous
majorant of $[0,c]$ with compact support in $[0,13/4)$ bounds the mass by a
tight integral. This conclusion holds for the original sequence because the
joint subsequence construction applies to every sequence $T\to\infty$.

For smooth $V$ supported in $(3,13/4)$, \eqref{mellin} shows that
$\mathsf M_F(V)-\Ld\int V(t)\dd t$ tends to zero uniformly. Joint convergence
then gives $\int V(t)(\Pi\Upsilon(t)-D_\infty)\dd t=0$ almost surely.
Take a countable family of smooth tests uniformly dense among the continuous
tests supported on the members of a compact exhaustion of $(3,13/4)$.
Outside a single null set the integral identity extends by density to
all continuous compactly supported tests, so
$\Pi\Upsilon(t)=D_\infty$ for almost every $t\in(3,13/4)$. The distribution
function of a finite signed measure is right continuous. Letting $t$
decrease to $3$ through points of equality gives
\begin{equation}\label{edge}
 D_\infty=\Pi\,\Upsilon(3)\qquad\text{almost surely}.
\end{equation}
\end{proof}
\section{The second moment and local polynomials in degree three}\label{sec:variance}
We use the second-moment bound of Proposition~\ref{double} to show that the
limiting density $\Upsilon$ in \eqref{Mlim} equals one on $(0,3]$. This
identifies the limiting residue as $D_\infty=\Pi$. We then complete the proof
of Proposition~\ref{prop:res} and construct the local polynomials used to
pass from harmonic to natural averages.

\subsection{The limiting second moment}

The limiting second moment is computed by a local Rankin--Selberg
convolution that separates the two one-variable factors from a correction.

\begin{proof}[Proof of Proposition~\ref{prop:res}, continued]
\renewcommand{\qedsymbol}{}
We express the measure underlying $\mathcal X_F(V)$ as a convolution of
$\mathsf M_F\otimes \mathsf M_F$ with a measure determined by local factors. For the
Rankin--Selberg series at $p$, write
\[
 R_p(x)\coloneqq\prod_{i,j=1}^3
 \bigl(1-\alpha_{i,F}(p)\ol{\alpha_{j,F}(p)}x\bigr)^{-1},
 \qquad x=p^{-s}.
\]
Define the formal series
\[
 H_p(x_1,x_2)\coloneqq\sum_{j,k\ge0}|\lambda_F(p^{j+k})|^2 x_1^j x_2^k,
 \qquad
 Q_p(x_1,x_2)\coloneqq\frac{H_p(x_1,x_2)}{R_p(x_1)R_p(x_2)}.
\]
Let $q_F(e_1,e_2)$ be the multiplicative coefficients specified by the
local series $Q_p$, so that $q_F(p^j,p^k)$ is the coefficient of $x_1^j x_2^k$.
On the quadrant set
\[
 \mathcal Q_F\coloneqq\sum_{e_1,e_2\ge1}
 \frac{q_F(e_1,e_2)}{e_1e_2}\delta_{(u_{e_1},u_{e_2})},
 \qquad
 \mathcal X_F\coloneqq\frac{1}{(\log T)^2}\sum_{m,n\ge1}
 \frac{|\lambda_F(mn)|^2}{mn}\delta_{(u_m,u_n)}.
\]
Thus $\mathcal X_F(V)=\int V(t_1)V(t_2)\dd\mathcal X_F(t_1,t_2)$. The exact
convolution identity is
\begin{equation}\label{tensor}
 \mathcal X_F=\mathcal Q_F*(\mathsf M_F\otimes \mathsf M_F),
\end{equation}
where convolution adds the two coordinates. Indeed, multiplication of the
coefficient at $(u_m,u_n)$ by $(\log T)^2mn$ reduces \eqref{tensor} to
\[
 |\lambda_F(mn)|^2
 =\sum_{\substack{e_1\mid m\\ e_2\mid n}}
 q_F(e_1,e_2)a_F(m/e_1)a_F(n/e_2).
\]
This holds at each prime by $Q_p(x_1,x_2)R_p(x_1)R_p(x_2)=H_p(x_1,x_2)$, and
multiplicativity gives the general identity. Only finitely many coefficients
contribute on a compact subset of the quadrant.

The constant term of $Q_p$ is one and its linear terms vanish: the
coefficients of $x_1$ and $x_2$ in both numerator and denominator are
$|\lambda_F(p)|^2$. Write $\|\cdot\|_p$ for the sum of the absolute
coefficients weighted at $(1/p,1/p)$. The bound
$|\lambda_F(p^j)|\le\binom{j+2}{2}r_{F,p}^j$ controls the coefficients of
$H_p$. The inverse of $R_p$ is a product of nine linear factors, each with
linear coefficient of modulus at most $r_{F,p}^2$. Hence the contribution
to $\|Q_p-1\|_p$ from total degree $\ell\ge2$ is bounded by a fixed polynomial
in $\ell$ times $(r_{F,p}^2/p)^\ell$. Since $r_{F,p}^2/p\le 2^{-2/7}$, summing
by degree gives $\|Q_p-1\|_p\ll r_{F,p}^4/p^2$. By \eqref{tr} and the
argument in Lemma~\ref{smooth}, we have $\E_h r_{F,p}^2\ll_h1$ for
$p\le T^3$. Using $r_{F,p}^4\le p^{5/7}r_{F,p}^2$ gives
\[
 \E_h\sum_{y<p\le T^3}\|Q_p-1\|_p\ll_h\sum_{p>y}p^{-9/7}.
\]

Only primes up to $T^3$ contribute on $[0,3)^2$. In the weighted absolute
coefficient norm the product for $p\le y$ is bounded by
$\exp(\sum_{p\le y}\|Q_p-1\|_p)$ by submultiplicativity. Expanding the product
for $y<p\le T^3$ in the factors $1+(Q_p-1)$ bounds its difference from one
by the exponential of the sum of their norms minus one. Let
$V\in C_c^\infty((0,3))$ be nonnegative and choose $c<3$ with
$\supp V\subset[0,c]$. For $T^3\ge y$, the error in $\mathcal X_F(V)$ from
retaining only the primes $p\le y$ in $\mathcal Q_F$ is at most
\[
 \|V\|_\infty^2 \mathsf M_F([0,c])^2
 \exp\Bigl(\sum_{p\le y}\|Q_p-1\|_p\Bigr)
 \Bigl[\exp\Bigl(\sum_{y<p\le T^3}\|Q_p-1\|_p\Bigr)-1\Bigr].
\]
Here all convolution shifts are nonnegative, so the shifted test functions
only use the mass of $\mathsf M_F$ on $[0,c]$. That mass is bounded in probability
by \eqref{Mlim}. The first exponential is bounded in probability, uniformly
in the iterated limit, by Markov's inequality applied to its exponent and
the summable estimate for the norms, with the finitely many small primes
bounded by the local estimate. The bracket tends to zero in probability
as $T\to\infty$ and then $y\to\infty$, by the same estimate for the tail.
Thus the entire error tends to zero in the iterated probability limit.

For fixed $y$ we may truncate each $Q_p$ at a fixed total degree. The
geometric bound on its coefficients makes the resulting error arbitrarily
small in probability as the degree bound increases, since only finitely
many primes are involved and $\mathsf M_F([0,c])$ is bounded in probability.
Every retained pair $(e_1,e_2)$ contributes the two integrals of
$V(\cdot+u_{e_1})$ and $V(\cdot+u_{e_2})$ against $\mathsf M_F$. For fixed $e_i$ the
shift $u_{e_i}$ tends to zero, so each shifted function differs uniformly
from $V$ by $o(1)$. The same mass bound makes the difference of the
integrals $o(1)$ in probability. The retained coefficients are continuous
functions of the fixed-prime classes. Joint convergence in \eqref{Mlim}
therefore gives the limiting product of the truncated factors evaluated
at $(1/p,1/p)$ on the Haar classes, times
$\Pi^2(\int V(t)\Upsilon(t)\dd t)^2$. We first remove the degree truncation at
fixed $y$, then let $y\to\infty$. These passages follow by testing against
bounded Lipschitz functions as in the proof of \eqref{Mlim}, using the
probability bounds just established. On the Haar classes the largest
parameter modulus is one, so the limiting Euler product converges by the
bound $\|Q_p-1\|_p\ll p^{-2}$ there. Along the extracted subsequence,
\eqref{Mlim} and \eqref{tensor} give
\begin{equation}\label{mom}
 \mathcal X_F(V)\ \longrightarrow\
 \mathfrak m\Bigl(\int V(t)\Upsilon(t)\dd t\Bigr)^2
 \quad\text{in distribution},\qquad
 \mathfrak m\coloneqq\Pi^2\prod_p Q_p(1/p,1/p),
\end{equation}
with the product on the right evaluated on the limiting Haar classes.

The multiplier $\mathfrak m$ is a product of normalized local factors.
At each prime $\Pi^2$ cancels the two Rankin--Selberg factors in the denominator. The terms of $H_p$ of total degree $j$ have $j+1$ equal coefficients,
so
\[
 \mathfrak m=\prod_p\Bigl[(1-1/p)^2
 \sum_{j\ge0}(j+1)|\lambda(p^j)|^2p^{-j}\Bigr],
 \qquad \mathfrak m>0\ \text{almost surely},\qquad \E\mathfrak m=1.
\]
To verify the last two assertions, note that each local factor is positive
and has mean one. Indeed, $\lambda(p^j)$ is the character of the irreducible
$j$th symmetric power of the defining representation of $\SU(3)$, so its
squared modulus has Haar mean one, and
$(1-1/p)^2\sum_{j\ge0}(j+1)p^{-j}=1$. Each factor differs from one by
$O(1/p)$ uniformly on the compact group. Independence gives almost sure
convergence of the sum of the centered deviations, since their variances
are summable. The logarithms differ from those deviations by summable
$O(p^{-2})$ terms at large primes, so the product has a positive limit.
The second moments of the local factors are $1+O(p^{-2})$. As for $\Pi$,
independence and the convergence of the tail second moments to one make
the partial products a Cauchy sequence in $L^2$. Their means are all one,
so $\E\mathfrak m=1$.

We extend \eqref{mixed} to the multiplier $\mathfrak m$. Its partial product
$\mathfrak m_y$ over $p\le y$ is a bounded continuous function of finitely
many classes, so $\E[\mathfrak m_y\mathcal B]=m_{I_0}$ by \eqref{mixed}.
The total variation of $\E[(\mathfrak m-\mathfrak m_y)\mathcal B]$ is at most
$C\E|\mathfrak m-\mathfrak m_y|$, where $C$ bounds $\mathcal B(I_0)$ on the
support of the limiting law. This tends to zero by $L^2$ convergence, and
hence $\E[\mathfrak m\mathcal B]=m_{I_0}$.
\end{proof}

\subsection{Identification of the limiting density and residue}
We compare the first and second moments under the weight $\mathfrak m$ to
identify $\Upsilon$ and remove the subsequence extraction.

\begin{proof}[Proof of Proposition~\ref{prop:res}, continued]
Fix a nonnegative $V\in C_c^\infty((0,3))$ and write
$\langle V,\Upsilon\rangle\coloneqq\int V(t)\Upsilon(t)\dd t$. For $U_{\mathrm{cut}}>0$ the
expectations of $\min(\mathcal X_F(V),U_{\mathrm{cut}})$ converge by \eqref{mom}, and
Proposition~\ref{double} bounds their limit by $(\int V)^2$. Letting
$U_{\mathrm{cut}}\to\infty$ and applying monotone convergence gives the second-moment
bound below. For the first moment, the definition of $\Upsilon$ in
\eqref{Mlim} and $\E[\mathfrak m(\mathcal B-m_{I_0})]=0$ give
$\E[\mathfrak m\Upsilon(t)]=1$. Fubini's theorem applies because
$\mathcal B(I_0)$ is bounded and $\E\mathfrak m=1$. We obtain
\begin{align*}
 \E[\mathfrak m\langle V,\Upsilon\rangle^2]&\le\Bigl(\int V\Bigr)^2,\\
 \E[\mathfrak m\langle V,\Upsilon\rangle]&=\int V,\\
 \E\Bigl[\mathfrak m\Bigl(\langle V,\Upsilon\rangle-\int V\Bigr)^2\Bigr]&=0.
\end{align*}
In the last line the first two relations give an upper bound of zero, and
the integrand is nonnegative. Since $\mathfrak m>0$ almost surely,
$\langle V,\Upsilon\rangle=\int V$ almost surely for each such $V$.

The equality holds for all test functions outside a single null set.
Choose a countable collection of nonnegative smooth test functions that
approximates nonnegative continuous functions supported in each compact
subinterval of $(0,3)$ with rational endpoints, in the uniform norm and
with support in a slightly larger compact subinterval. Intersect the
probability-one events for these tests. Boundedness of $\Upsilon$ then
extends the identity by uniform approximation and gives $\Upsilon=1$
almost everywhere on $(0,3)$ there. For each $0<t<3$, approach $t$ from
above through points where $\Upsilon=1$ and use right continuity. At $3$
we approach from below and use $\mathcal B(\{3\})=m_{I_0}(\{3\})=0$ almost
surely. Thus $\Upsilon=1$ on $(0,3]$. The cumulative masses of
$\mathcal B-m_{I_0}$ on $[0,t]$ vanish for $7/4\le t\le3$. Since the
measure is supported on $I_0$, its mass at $7/4$ and on every subinterval
$(u,v]\subset[7/4,3]$ is zero, so its restriction to $[7/4,3]$ vanishes.
Equation~\eqref{edge} now gives $D_\infty=\Pi$.

For fixed $7/4\le u<v\le3$, the limiting measure has no atom at either
endpoint. Evaluation on $(u,v]$ is therefore continuous at $\mathcal B$
for weak convergence of positive measures. It follows that
$\mathcal B_T((u,v])$ converges along the subsequence in distribution to
$\log(v/u)$, and hence in probability. Every sequence tending to infinity
has a subsequence with this limit, so convergence in probability holds
for the full family. The deterministic mass bound implies that the
mean square of the discrepancy is at most $\varepsilon^2$ plus a constant
times the probability that its modulus exceeds $\varepsilon$. Letting
$T\to\infty$ and then $\varepsilon\to0$ gives \eqref{eq:prime}.

To prove \eqref{eq:res}, we control the contribution of large residues in
the harmonic average. For $x_+\coloneqq\max(x,0)$ and any fixed $U_{\mathrm{cut}}>0$, the identity
$(x-U_{\mathrm{cut}})_+=x-\min(x,U_{\mathrm{cut}})$ for $x\ge0$, together with \eqref{means}, \eqref{Py}
and convergence in distribution to $\Pi$, gives along the subsequence
\[
 \lim_{T\to\infty}\E_h(\Ld-U_{\mathrm{cut}})_+
 =\E\Pi-\E\min(\Pi,U_{\mathrm{cut}})=\E(\Pi-U_{\mathrm{cut}})_+.
\]
For $x\ge0$ we have $x\1_{x>2U_{\mathrm{cut}}}\le2(x-U_{\mathrm{cut}})_+$. Consequently
\[
 \limsup_{T\to\infty}\E_h(\Ld\1_{\Ld>2U_{\mathrm{cut}}})
 \le 2\E(\Pi-U_{\mathrm{cut}})_+\longrightarrow 0\qquad(U_{\mathrm{cut}}\to\infty)
\]
along this subsequence. For fixed $y$, the factor $\Pi_y(F)$ is uniformly
bounded and $(\Ld,\Pi_y(F))$ converges jointly to $(\Pi,\Pi_y)$, evaluated
on the same Haar classes. We may first truncate the first argument of the
absolute difference and use joint convergence for the bounded continuous
function. Removing the truncation using the tail bound, and integrability
of $\Pi$ on the limiting side, gives
\[
 \lim_{T\to\infty}\E_h|\Ld-\Pi_y(F)|=\E|\Pi-\Pi_y|.
\]
The right side depends only on the Haar law. Every sequence has a
subsequence with this same limit, so the equality holds without
extraction. Finally, \eqref{Py} gives $\E|\Pi-\Pi_y|\to0$ as $y\to\infty$,
which proves \eqref{eq:res}.
\end{proof}

\subsection{Nonnegative local polynomials}\label{subsec:local-polynomials}
We approximate the finite products $\Pi_y(F)$ by polynomials that are
nonnegative on both the cuspidal and continuous unitary spectra. At a fixed
prime we truncate the local sum of squared Schur characters in
\eqref{eq:rs} by restricting their total degree. The elementary symmetric
functions of the Satake triple are $\lambda_F(p)$, $\ol{\lambda_F(p)}$,
and one, by the reciprocal symmetry and the determinant-one condition.
Each truncation is therefore a real polynomial in the real and imaginary
parts of $\lambda_F(p)$, and its sum-of-squares form gives nonnegativity.

The convergence of the truncated sum is uniform at each fixed prime.
For a Schur polynomial of degree $j$, the bound on its absolute value is
its dimension times $r_{F,p}^j$. Both the dimension and the number of
partitions of $j$ with at most three parts are bounded polynomially in $j$.
Thus the total contribution of degree $j$ is bounded by a polynomial in $j$
times $(r_{F,p}^2/p)^j$. The bound $r_{F,p}^2/p\le2^{-2/7}<1$ from
\eqref{eq:sat} holds on the cuspidal spectrum and also on the continuous
spectrum. In the unramified principal series of the minimal Eisenstein
spectrum the parameters have modulus one. In the maximal Eisenstein
spectrum the parameters come from a degree-two form and unitary imaginary
twists, so the degree-two bound in \eqref{eq:sat} suffices there.

For each integer $y\ge2$, multiply the finitely many truncated sums by
the corresponding factors $1-1/p$ and take their product over $p\le y$.
By uniform convergence the truncations can be chosen long enough that the
resulting polynomial $P_y$ satisfies $|P_y(F)-\Pi_y(F)|\le1/y$ uniformly.
The degree-zero summand at each prime is one, so $P_y$ is bounded below by
$\prod_{p\le y}(1-1/p)>0$. Its limiting harmonic mean exists by the
fixed-prime distribution of Subsection~\ref{sec:bump} and is therefore
positive. The approximation \eqref{eq:res} and the mean value \eqref{means}
now give \eqref{eq:UI} in degree three.
\section{The family pair correlation estimate}\label{sec:explicit}\label{app:analytic}
We reduce pair correlation in both families to the signed prime-pair
estimate in Lemma~\ref{block}. The explicit formula separates the
archimedean contribution from the prime terms. Of the
prime terms, only the first powers contribute at the scale of the pair
correlation estimate.

Put
\[
 M\coloneqq\frac{dT^\tau\log T}{2\pi},\qquad
 z_\rho\coloneqq\frac{\rho-1/2}{\ii}.
\]
Thus $\Re z_\rho=\Im\rho$, $|\Im z_\rho|\le 1/2$, and $M$ is the leading
zero density in the coordinate $\Im\rho/T^\tau$. The conjugated functional
equation preserves the multiset of zeros under $\rho\mapsto 1-\bar\rho$,
even when $F$ is not self-dual. In the $z$ coordinate this is conjugation.

\subsection{Uniform zero counting}\label{subsec:uniform-zero-count}
We first estimate the number of zeros in an arbitrary subinterval of the
height range. Let $G_F(s)$ be the product of the archimedean factors. In
degrees two and three, respectively, these products are
\[
 \Gamma_{\R}(s+\ii t_F)\Gamma_{\R}(s-\ii t_F)
 \qquad\text{and}\qquad
 \prod_{j=1}^3\Gamma_{\R}(s-\mu_{j,F}),
\]
with $s$ replaced by $s+1$ in the first product for odd reflection parity.
The completed function is $G_F(s)L(s,F)$ up to a constant, and the finite
conductor is one. For $t\in\R$ and $s_{\mathrm{re}}\ge 1/2$ write
$\mathcal D_F(t;s_{\mathrm{re}})\coloneqq 2\Re(G_F'/G_F)(s_{\mathrm{re}}+\ii t)$. Stirling's
formula gives, uniformly for $s_{\mathrm{re}}\in\{1/2,2\}$,
\[
 \mathcal D_F(t;s_{\mathrm{re}})=
 \begin{cases}
 \log(2+|t-t_F|)+\log(2+|t+t_F|)+O(1), & d=2,\\
 \displaystyle\sum_{j=1}^3\log(2+|t-\Im\mu_{j,F}|)+O(1), & d=3.
 \end{cases}
\]
Consequently,
\begin{equation}\label{eq:gamma}
 \int_{-T^\tau}^{T^\tau}|\mathcal D_F(t;s_{\mathrm{re}})-d\log T|^2\dd t
 \ll T^\tau.
\end{equation}
In degree two with $\tau<1$, the difference inside the absolute value is
bounded pointwise. In the other cases $\tau=1$, so we substitute $t=Tv$
and divide each shift by $T$. For any resulting shift $a$ in a bounded
interval, the integral of $|\log(2/T+|v-a|)|^2$ over $[-1,1]$ is bounded by
a fixed multiple of $1+\int_0^1|\log v|^2\dd v$. This follows by translating
to the shift and bounding the logarithm away from it. Summing the resulting
bounds over the finitely many shifts proves \eqref{eq:gamma}.

For $\rho=\beta+\ii\gamma$, the real part of the logarithmic derivative at
$2+\ii t$ yields
\[
 \sum_\rho\frac{2-\beta}{(2-\beta)^2+(t-\gamma)^2}
 =\tfrac12\mathcal D_F(t;2)+O(1).
\]
Indeed, take the Hadamard product in $s-1/2$ after removing the central zero,
if present, with its full multiplicity. By the conjugated functional
equation, the logarithmic derivative of the remaining function at the
center is purely imaginary. The real parts of the compensating terms in
the product cancel under $\rho\mapsto 1-\bar\rho$. This cancellation is
legitimate because the real parts are absolutely summable outside a bounded
set, by order one and the bounded real parts of the zeros. Reinserting the
central term gives the sum on the left. On the right, the logarithmic
derivative of the Euler product at real part two is $O(1)$ by
\eqref{eq:sat}. Each zero with $|\gamma-t|\le1$ contributes at least a
positive constant, so a unit interval at height $t$ contains
$O(\log(2+T+|t|))$ zeros.

Integrate the identity over $[t',t'']$, with
$-T^\tau\le t'\le t''\le T^\tau$. Each summand has integral $\pi$ over
$\R$. For $\gamma\in[t',t'']$, the arctangent formula bounds the mass
omitted by restricting the integral to $[t',t'']$ by
\[
 O\big((1+|\gamma-t'|)^{-1}+(1+|\gamma-t''|)^{-1}\big).
\]
For $\gamma\notin[t',t'']$ the same expression bounds the mass included,
and for $|\gamma|>4T^\tau$ this mass is $O(T^\tau/(1+|\gamma|)^2)$.
The unit-interval count and the harmonic sum give a total error
$O(\log^2(2T))$ up to height $4T^\tau$. Beyond that height the error is
\[
 O\left(T^\tau\sum_{l\ge 4T^\tau-1}
                \frac{\log(2+T+l)}{(1+l)^2}\right)=O(\log(2T)).
\]
Including or excluding the endpoints changes the count by at most
$O(\log(2T))$. On the right of the integrated identity, \eqref{eq:gamma}
and Cauchy--Schwarz bound the integral of the difference from
$\tfrac12 d\log T$ by $O(T^\tau)$. Dividing by $\pi$ gives
\begin{equation}\label{eq:count}
 \begin{gathered}
 \#\{\rho:t'\le\Im\rho\le t''\}
 =\frac{(t''-t')d\log T}{2\pi}+O(T^\tau+\log^2(2T)),\\
 N(T^\tau,F)=2M+O(T^\tau).
 \end{gathered}
\end{equation}
The constants are independent of $t',t''$. The second estimate absorbs
the logarithmic error for large $T$ because $\tau>0$ is fixed.

\subsection{Height tests and zero weights}\label{subsec:height-zero-weights}
We construct weights that select a prescribed height interval while
allowing the use of an entire test in the explicit formula. Fix an even
bounded probability density $f$ supported in $[-1/2,1/2]$ and take
$0<b<B$, with $B$ as in Section~\ref{sec:reduce}. Define
\[
 f_b(u)\coloneqq b^{-1}f(u/b),\qquad
 W(u)\coloneqq\int_{\R} f_b(v)f_b(v-u)\dd v.
\]
The function $W$ is nonnegative, even, and supported in $[-b,b]$.
Continuity of translation in $L^2$ gives continuity of $W$, and changing
variables gives $W(0)+\int\min(|u|,1)W(u)\dd u=C_b(f)$.

Fix an interval $I=[a_0,a_1]\subset[-1,1]$ of positive length $|I|$.
Write $N_I(F)$, $N_{0,I}(F)$, and $N_{{\rm d},I}(F)$ for the counts
$N(T^\tau,F)$, $N_0(T^\tau,F)$, and $N_{\rm d}(T^\tau,F)$ restricted to
$\Im\rho/T^\tau\in I$. By \eqref{eq:count},
$N_I(F)=|I|M+O(T^\tau)$ uniformly. The interval may contain zero or lie on
either side of it. For the fixed smooth local tests in the Maa\ss{}
pair-correlation argument through Section~\ref{sec:completion}, we require
a gap for both signs of the height. For every $t$ with $t/T^\tau\in I$, both
$t$ and $-t$ must be at distance $\gg T$ from the relevant shifts for all
forms in a fixed enlargement of the support of $h$. Those shifts are
$\pm t_F$ in degree two and $\Im\mu_{j,F}$ in degree three. The condition
is automatic in degree two when $\tau<1$. Lemma~\ref{lem:transfer}
transfers the local estimates to the whole sharp family without assuming
a simultaneous gap on that family.

Fix $0<\varepsilon_{\mathrm{trim}}<1/4$ and choose $H\in C_c^\infty((a_0,a_1))$ with $0\le H\le1$
and $H=1$ on $I_{\varepsilon_{\mathrm{trim}}}\coloneqq[a_0+\varepsilon_{\mathrm{trim}}|I|,a_1-\varepsilon_{\mathrm{trim}}|I|]$. For a small
$\varepsilon>0$, subject to the conditions below, choose a real even
smooth cutoff $\chi_{\mathrm{ht}}$ equal to one near zero and supported
in $[-2,2]$.
The function
\[
 H^\sharp(z)\coloneqq\int_{\R}\wh H(v)\chi_{\mathrm{ht}}(v/T^{\tau\varepsilon})e(vz)\dd v
\]
is entire. On real frequencies its Fourier transform is
$\wh{H^\sharp}=\wh H\chi_{\mathrm{ht}}(\cdot/T^{\tau\varepsilon})$, and reality of $H$
and symmetry of the cutoff give $H^\sharp(\bar z)=\ol{H^\sharp(z)}$. For
$z=x+\ii y$ with $|y|\le1/2$ and integers $j_0,A_0\ge1$,
\begin{equation}\label{eq:taylor}
 H^\sharp(z/T^\tau)
 =\sum_{j<j_0}\frac{(\ii y/T^\tau)^j}{j!}H^{(j)}(x/T^\tau)
  +O_{j_0,A_0,H}\big(T^{-\tau j_0}(1+|x|/T^\tau)^{-A_0}\big).
\end{equation}
To prove this, expand $\exp(-2\pi vy/T^\tau)$ in the Fourier integral.
On $|v|\le2T^{\tau\varepsilon}$ the remainder is $(vy/T^\tau)^{j_0}$ times
a smooth function with bounded derivatives. The product rule and Schwartz
decay of $\wh H$ thus give $L^1$ norms $O(T^{-\tau j_0})$ for the
remainder multiplied by $\wh H$ and the cutoff, and for its first $A_0$
derivatives in $v$. Removing the cutoff in the Taylor polynomial gives an error
$O_A(T^{-\tau A})$ for every fixed $A$ in the same norms. Fourier inversion
identifies the polynomial terms, and $A_0$ integrations by parts for
$|x|\ge T^\tau$ give the stated decay of the error.

Sums over $z$ run over the points $z_\rho$ with $\Re z_\rho/T^\tau\in I$,
with multiplicity unless stated otherwise. Unrestricted sums over $\rho$
run over all nontrivial zeros with multiplicity. At a nonreal point set
$w_z=H^\sharp(z/T^\tau)$. At a real point with $z/T^\tau\in I_{\varepsilon_{\mathrm{trim}}}$ set
$w_z=1$, and at the other real points take $w_z$ to be the closest point
of $[0,1]$ to $H^\sharp(z/T^\tau)$. The weights satisfy
$w_{\bar z}=\ol{w_z}$. By \eqref{eq:taylor} each weight differs from
$H(\Re z/T^\tau)$ by $O_H(T^{-\tau})$. The sum of these differences is
$O_H(\log T)$ by the interval count, and partial summation using
\eqref{eq:count} gives a further error $O_H(T^\tau)$. Thus, uniformly,
\begin{equation}\label{eq:trace}
 \sum_z w_z=M\int H(t)\dd t+o(M).
\end{equation}
The same weights satisfy, uniformly for $|u|\le b$,
\begin{equation}\label{eq:extension}
 \begin{aligned}
 \sum_z w_z\exp(\ii(d\log T)uz)
 &=\sum_\rho H^\sharp(z_\rho/T^\tau)\exp(\ii(d\log T)u z_\rho)\\
 &\quad+O_A(T^{-A}).
 \end{aligned}
\end{equation}
On the real axis the weight changes are bounded by
$|H^\sharp(z/T^\tau)-H(z/T^\tau)|$, since $H$ already satisfies the
constraints imposed on $w_z$. This difference is rapidly small by
\eqref{eq:taylor} with $y=0$. If $\Re z_\rho/T^\tau\notin I$, all Taylor
coefficients vanish, whether or not $z_\rho$ is real. The unit-interval
count gives a sum of $O(T^\tau\log T)$ for the decay weights
$(1+|\Re z_\rho|/T^\tau)^{-A_0}$ when $A_0>2$. Multiplying by
$T^{-\tau j_0}$ and by the bound $T^{db/2}$ for the exponential proves
\eqref{eq:extension}, since $j_0$ can be taken arbitrarily large.

\subsection{The explicit formula}
We estimate the weighted Fourier energy of the zeros. The two signs in
the prime sum must be kept separate because their coefficients need not
agree.

\begin{proposition}\label{prop:pair}
For every local polynomial $P$ as in Section~\ref{sec:reduce},
\begin{equation}\label{eq:pair}
 \limsup_T\frac1M\E_{h,P}\int_{\R} W(u)
 \left|\sum_z w_z\exp(\ii(d\log T)uz)\right|^2\dd u
 \le \|H\|_2^2 C_b(f).
\end{equation}
\end{proposition}

The argument uses the prime-pair estimate in Lemma~\ref{block}.
We establish that estimate separately using the prime discrepancy bounds of
Appendix~\ref{sec:primeinput}. The summation over the blocks is carried out
in Appendix~\ref{sec:completion}.

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
\renewcommand{\qedsymbol}{}
It suffices to work with smooth even
majorants of
$W$ supported in $(-B,B)$. To construct them, convolve $W$ with a
nonnegative even smooth approximate identity. Add the uniform approximation
error times a nonnegative even smooth function equal to one on $[-b,b]$
and supported in $(-B,B)$. The result majorizes $W$ on $[-b,b]$, and
nonnegativity gives the same inequality outside that interval. These
majorants converge uniformly with common compact support, so positivity on
the left of \eqref{eq:pair} and continuity of
$W(0)+\int\min(|u|,1)W(u)\dd u$ under this convergence justify the reduction.
We use $W$ for the smooth majorant in the calculation. The estimate
\eqref{eq:extension} holds on its support by taking the Taylor order large
enough for the corresponding bound on the exponential.

Let $b'<B$ bound $|u|$ on the support of this $W$. Choose $0<\Delta<\tau$
in degree two or $0<\Delta<1/2$ in degree three so that $db'<d+\Delta$.
We write $T^{O(\varepsilon)}$ for a factor $T^{C\varepsilon}$ with $C$
independent of $\varepsilon$. Choose $\varepsilon$ sufficiently small in
terms of $B-b'$, $\tau$, and the distance from $\Delta$ to its upper bound.
In degree three choose $\eta$ smaller still. The small exponents in the
trace estimates are subject to these choices.

Apply the explicit formula \cite{Wei}, \cite[Ch.~5]{IK} to
$\phi(t)=H^\sharp(t/T^\tau)\exp(\ii(d\log T)ut)$. In our normalization it is
\begin{align}
 \sum_\rho\phi(z_\rho)
 &=\frac1{2\pi}\int_{\R}\phi(t)\mathcal D_F(t;1/2)\dd t\notag\\
 &\quad-\frac1{2\pi}\sum_p\sum_{j\ge1}\frac{\log p}{p^{j/2}}
   \bigg(\psi_F(p^j)\wh\phi\Big(\frac{j\log p}{2\pi}\Big)
       +\ol{\psi_F(p^j)}\wh\phi\Big(-\frac{j\log p}{2\pi}\Big)\bigg).
 \label{eq:weil}
\end{align}
Here $\psi_F(p^j)\coloneqq\sum_{l=1}^d\alpha_{l,F}(p)^j$ is the $j$th power
sum of the Satake parameters. The Fourier transform of $\phi$ is smooth
and compactly supported, so $\phi$ is entire and rapidly decreasing in
every fixed horizontal strip.

To check the signs, integrate the logarithmic derivative of
$G_F(s)L(s,F)$ against $\phi((s-1/2)/\ii)$ on a line to the right of the
strip. Applying the functional equation to the left-hand line gives a
second right-hand integral, with $\widetilde F$ in place of $F$ and
$\phi(-(s-1/2)/\ii)$ in place of $\phi((s-1/2)/\ii)$. The gamma factors
have no poles between the right-hand line and $\Re s=1/2$, so the two
gamma integrals move to that line and combine to give
$\mathcal D_F(t;1/2)$. The Dirichlet series of $-L'/L$ contributes
$\psi_F(p^j)\log p$ for $F$ and its conjugate for $\widetilde F$. Moving
each Fourier integral to the real axis gives the factor $p^{-j/2}$.

The archimedean term can be replaced in $L^2$ by
$M\wh{H^\sharp}(-uM)$. Indeed, this is the term obtained by replacing
$\mathcal D_F(t;1/2)$ with $d\log T$, and Plancherel gives the squared
$L^2(\dd u)$ error as
\[
 \frac1{2\pi d\log T}\int_{\R}|H^\sharp(t/T^\tau)|^2
       |\mathcal D_F(t;1/2)-d\log T|^2\dd t
 \ll_H \frac{T^\tau}{\log T}.
\]
Use \eqref{eq:gamma} on $[-T^\tau,T^\tau]$. Outside this interval,
$H(t/T^\tau)=0$ and the real Schwartz seminorms of $H^\sharp-H$ decay
rapidly, which suffices against the logarithmic growth from Stirling's
formula. For the main term, substituting $v=-uM$ and using dominated
convergence gives
\[
 \frac1M\int W(u)|M\wh{H^\sharp}(-uM)|^2\dd u
 \longrightarrow W(0)\|H\|_2^2.
\]
The domination follows from Schwartz decay of $\wh H$ and boundedness of
the Fourier cutoff.

For $\sigma=\pm1$ the prime transform in \eqref{eq:weil}, including the
factor $1/(2\pi)$, is
\[
 \Theta_{\sigma,p^j}(u)\coloneqq\frac{T^\tau}{2\pi}
   \wh{H^\sharp}\Big(\frac{T^\tau}{2\pi}(\sigma j\log p-ud\log T)\Big).
\]
Changing variables in $u$ and applying Plancherel gives
\[
 \int_{\R}|\Theta_{\sigma,p^j}(u)|^2\dd u
 =\frac{T^\tau}{2\pi d\log T}\|H^\sharp\|_2^2.
\]
The support condition is
$|\sigma j\log p-ud\log T|\le 4\pi T^{-\tau(1-\varepsilon)}$. Hence on
the support of $W$,
$p^j\le T^{db'}\exp(4\pi T^{-\tau(1-\varepsilon)})$. We may insert a
smooth cutoff in $p^j/T^{d+\Delta}$ that is one up to $1/2$ and zero above
one. For large $T$, the prime transforms of opposite signs and the
archimedean main term have pairwise disjoint supports: in the variable
$ud\log T$ they are supported near the signed values $\sigma j\log p$
and zero, respectively, and $j\log p\ge\log 2$.

\subsection{Prime powers}\label{subsec:pair-prime-powers}
We show that the higher powers of primes and the finitely many primes of
the local test have negligible squared norm. In this part the norm of a
function of $F$ and $u$ has square $\E_{h,P}\int W(u)|\cdot|^2\dd u$.
Uniformly for $n\le T^{d+\Delta}$, we have $\E_h|\lambda_F(n)|^2\ll1$.
In degree three this is the single-index estimate of
Section~\ref{sec:primes}. In degree two, use \eqref{eq:ku2}: the moduli
$c\ll T^{\Delta+\varepsilon}$ contribute $O(T^{\Delta+\varepsilon-1})$
by the transform bound $O(T^{-1})$, while the other moduli are rapidly
small. The same second-moment bound holds for $\E_{h,P}$ because $P$ is
bounded on the compact local range and $\lim_T\E_hP>0$.

In degree two, the two extreme monomials of the complete symmetric
polynomial of degree $j$ give the power sum. The remaining monomials sum
to $\lambda_F(p^{j-2})$ because $\alpha_{1,F}(p)\alpha_{2,F}(p)=1$. Thus
$\psi_F(p^j)=\lambda_F(p^j)-\lambda_F(p^{j-2})$ for $j\ge2$. In degree
three, the reciprocal of $\sum_{j\ge0}\lambda_F(p^j)x^j$ is
$1-\lambda_F(p)x+\ol{\lambda_F(p)}x^2-x^3$. Logarithmic differentiation
gives
\[
 \begin{aligned}
 \sum_{j\ge1}\psi_F(p^j)x^j
 &=\big(\lambda_F(p)x-2\ol{\lambda_F(p)}x^2+3x^3\big)
                   \sum_{j\ge0}\lambda_F(p^j)x^j\\
 &=\big(1-\ol{\lambda_F(p)}x^2+2x^3\big)
                   \sum_{j\ge0}\lambda_F(p^j)x^j-1.
 \end{aligned}
\]
Comparing coefficients gives
$\psi_F(p^j)=\lambda_F(p^j)-\ol{\lambda_F(p)}\lambda_F(p^{j-2})+
2\lambda_F(p^{j-3})$, where $\lambda_F(p^r)=0$ for $r<0$.

For $j=2$ these identities give $\E_{h,P}|\psi_F(p^2)|^2\ll1$. In
particular, the middle term in degree three is just
$-\ol{\lambda_F(p)}$. At fixed $u$, the spectral $L^2$ norm of the terms
with $j=2$ and one sign is therefore at most a constant times
\[
 \sum_{p^2\le T^{d+\Delta}}\frac{\log p}{p}|\Theta_{\sigma,p^2}(u)|.
\]
This function has $L^1(\dd u)$ norm $O(1)$: a change of variables gives
$\int|\Theta_{\sigma,p^2}(u)|\dd u\ll1/\log T$, and
$\sum_{p\le T^{(d+\Delta)/2}}\log p/p\ll\log T$. Its supremum is
$O(T^\tau)$. Indeed, the contributing values of $2\log p$ lie in an
interval of length at most one for large $T$. The corresponding primes
lie in an interval with bounded ratio of endpoints, so Chebyshev's bound
$\sum_{p\le x}\log p\ll x$ gives $\sum (\log p)/p\ll1$ there. The
pointwise bound $|\Theta_{\sigma,p^2}(u)|\ll T^\tau$ gives the claimed
supremum. Taking the product of the $L^1$ and supremum bounds shows that
the squared $L^2(\dd u)$ norm is $O(T^\tau)=o(M)$.

For $j\ge3$, the spectral $L^2$ norm of $\psi_F(p^j)$ is
$O(p^{5/14})$. Indeed, $|\lambda_F(p)|\le3p^{5/14}$ by \eqref{eq:sat},
and all the other coefficients in the power-sum identities have bounded
second moments in the required range. Applying the triangle inequality
over $p$ and $j$ and using the norm of $\Theta_{\sigma,p^j}$ gives
\[
 \ll\sqrt{T^\tau/\log T}
       \sum_p\sum_{j\ge3}(\log p)p^{-j/2+5/14}
 \ll\sqrt{T^\tau/\log T},
\]
since $3/2-5/14=8/7>1$. The first powers of the finitely many primes in
$\mathcal P$ have norm $O_{\mathcal P}(\sqrt{T^\tau/\log T})$ by the
same single-term estimate.

\subsection{The first powers}\label{subsec:pair-first-powers}
We express the contribution of the remaining primes as a signed sum of
trace entries. For $p\notin\mathcal P$, replace $\wh{H^\sharp}$ by
$\wh H$ in the first-power transforms. The difference lies on the
rapidly decreasing tail of $\wh H$. The prime cutoff leaves polynomially
many terms of at most polynomial size, so the total error is rapidly
small.

Write $W(u)=\int\check W(\vartheta)\exp(\ii\vartheta u)\dd\vartheta$,
where $\check W(\vartheta)=\wh W(\vartheta/(2\pi))/(2\pi)$ is a Schwartz
function. In the squared norm of the terms of sign $\sigma$, divided by
$M$, the factor multiplying $(\log p)(\log q)/\sqrt{pq}$ and the
spectral expectation is
\begin{equation}\label{w}
 \begin{aligned}
 \frac{1}{(d\log T)^2}\int \check W(\vartheta)
   q^{\ii\sigma\vartheta/(d\log T)}
   \int H(v)H\Big(v+\frac{\vartheta}{T^\tau d\log T}\Big)
     \Big(\frac pq\Big)^{-\ii\sigma T^\tau v}\dd v\dd\vartheta .
 \end{aligned}
\end{equation}
To see this, write both transforms as $T^\tau/(2\pi)$ times Fourier
integrals of $H$. In their product change variables from $u$ to
$\frac{T^\tau}{2\pi}(\sigma\log q-ud\log T)$. Plancherel then gives the
factor $T^\tau/(2\pi d\log T)$ before division by $M$. The factor
$\exp(\ii\vartheta u)$ gives $q^{\ii\sigma\vartheta/(d\log T)}$ and
translates the second height by $\vartheta/(T^\tau d\log T)$. We may
restrict to $|\vartheta|\le T^\varepsilon$ with rapidly small error by
Schwartz decay of $\check W$. In this range the inner integral in
\eqref{w} decays faster than any power of $1+T^\tau|\log(p/q)|$, uniformly,
by integration by parts in $v$.

We partition the $p$ sum into dyadic scales $X$ with a smooth partition
of unity. To construct it, take the dilates by powers of $\sqrt2$ of a
nonnegative smooth bump supported in $(1,2)$ and positive on $[1.1,1.7]$,
and divide each dilate by their sum. Write $x=p/X$ and $y=q/X$ in the
block corresponding to one of these functions. Insert a fixed smooth
cutoff in $y$, supported in $(1,2)$ and equal to one on a neighborhood
of the support of the cutoff in $x$. The omitted pairs have
$|\log(p/q)|$ bounded away from zero, so their contribution is negligible
by the decay of the inner integral. Let $\mathcal A(x,y)$ be the product
of these two cutoffs, the smooth cutoffs in $p/T^{d+\Delta}$ and
$q/T^{d+\Delta}$, and $q^{\ii\sigma\vartheta/(d\log T)}$. These weights
are supported in a fixed compact subset of $(0,\infty)^2$. Their
derivatives of any fixed order are bounded by a polynomial in
$1+|\vartheta|$, and all such factors in the estimates below are
integrable against $|\check W|$. Put
\[
 H_\vartheta(v)\coloneqq H(v)H\Big(v+\frac{\vartheta}{T^\tau d\log T}\Big).
\]
For each block we suppress the factor $(d\log T)^{-2}$ and the
$\vartheta$-integration until Section~\ref{sec:completion}.

We use the full trace formula, normalized by its diagonal. We apply
positivity to the full spectral square with $P$ before expanding any
sum. The individual blocks need not be positive. In degree two, expand
$P$ as $\sum_r a_r\lambda(r^2)$ by Section~\ref{sec:two}. In degree three,
expand it as $\sum_{l_1,l_2}a_{l_1,l_2}\ol{\lambda(l_1)}\lambda(l_2)$ by
\eqref{eq:hecke}. Since $p,q\notin\mathcal P$, Hecke multiplicativity
absorbs the fixed indices into the prime indices. Up to interchange
and conjugation, this gives trace entries at $(r^2p,q)$ and
$(l_1p,l_2q)$, respectively, after renaming the fixed indices if needed.
In degree three, \eqref{eq:long} gives the trace of
$\lambda(m)\ol{\lambda(n)}$. To use it for the opposite order, interchange
$p$ and $q$. This transposes $\mathcal A(x,y)$ and reverses the sign of
the phase in the height integral, but leaves $\mathcal A(x,x)$ unchanged.

Let $\iota=1$ if $r=1$ in degree two or $l_1=l_2$ in degree three,
and let $\iota=0$ otherwise. The Kronecker delta occurs exactly when
$p=q$ and $\iota=1$, by coprimality of the fixed indices with $p,q$.
The trace at fixed indices shows that its coefficients, summed over the
local polynomial, tend to $\lim_T\E_hP$.
\end{proof}

\begin{lemma}\label{block}
For each pair of fixed indices, the terms of the full trace formula other
than the Kronecker delta, summed over the primes $p,q$ of a block with
weight
\[
 \frac{\log p\log q}{\sqrt{pq}}\,\mathcal A(x,y)
       \int H_\vartheta(v)(x/y)^{-\ii\sigma T^\tau v}\dd v,
\]
have total
\begin{equation}\label{blockans}
 -\iota\log^+\frac{X}{T^d}
     \int H_\vartheta(v)\dd v\int\mathcal A(x,x)\frac{\dd x}{x}+O(1).
\end{equation}
The sum includes $p=q$. The error is uniform in $X$, with at most
polynomial dependence on $1+|\vartheta|$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{block}]
\renewcommand{\qedsymbol}{}
The blocks below the conductor range can be treated directly. Fix a
small $\varepsilon_{\mathrm{tr}}>0$. If $X<T^{d-\varepsilon_{\mathrm{tr}}}$, all indices in the
block are at most $T^{d-\varepsilon_{\mathrm{tr}}/2}$ for large $T$, since the twists
are fixed. In degree two, \eqref{eq:2bounds} then makes the sum rapidly
small. In degree three, use \eqref{eq:entry} with
$\upsilon<\varepsilon_{\mathrm{tr}}/4$. The decay in $T^\tau|\log(p/q)|$ allows us to
restrict to $|\log(p/q)|\le T^{-1+\varepsilon_{\mathrm{tr}}/4}$, up to a rapidly
small error, because here $\tau=1$. Since $p,q\asymp X$, there are
$O(1+XT^{-1+\varepsilon_{\mathrm{tr}}/4})$ such integers $q$ for each $p$. Multiplying
the entry bound by the number of pairs and by the pointwise prime weight
$O((\log T)^2/X)$ gives
\[
 O\big((\log T)^2 T^{-2+\varepsilon_{\mathrm{tr}}/4}
              (1+XT^{-1+\varepsilon_{\mathrm{tr}}/4})\big)=o(1).
\]
In both degrees the logarithm in \eqref{blockans} vanishes on these
blocks, so the estimate holds. It remains to consider
$T^{d-\varepsilon_{\mathrm{tr}}}\le X\ll T^{d+\Delta}$.
\end{proof}

\section{Primes in residue classes}\label{sec:primeinput}
We record the prime discrepancy estimates used in the remaining blocks
of Lemma~\ref{block}. Theorem~\ref{thm:dirichlet}, from \cite{Ser}, and
its primitive boundary argument give the zero-location input: every
nontrivial zero of every primitive Dirichlet $L$-function has real part
$1/2$. This includes conductor one, for which the function is $\zeta$.
The open-strip assertion \eqref{eq:dirichlet-strip} gives the zero
location for $0<\Re s<1$. The half-plane assertion
\eqref{eq:dirichlet-half-plane} gives nonvanishing on $\Re s=1$ away
from the principal pole. On $\Re s=0$, the primitive functional equation
reduces the boundary analysis to that line, leaving only the trivial
zeros forced by the gamma factors and the separate conductor-one poles
of the completion. Lemma~\ref{lem:support-9} uses this zero-location
statement to bound the discrepancy in the prime sums.

Let $c$ be a positive integer smaller than the primes in the block, and
let $a$ be a unit modulo $c$. Subtract the uniform mean to define the
signed measure $E_{c,a}$ on $(0,\infty)$ by
\[
 \sum_{p\equiv a\bmod c}(\log p)\,\delta_{p/X}
 =\frac X{\varphi(c)}\dd x+\sqrt X\,E_{c,a},
\]
where $\varphi$ is Euler's totient. We use these measures only on a fixed
compact subset of $(0,\infty)$. Write $E(g)=\int g\dd E$ and, for a
character $\chi\bmod c$, put $E_{c,\chi}\coloneqq\sum_a\chi(a)E_{c,a}$,
with the sum over unit classes. For a fixed smooth function $\phi_0$
supported in this compact set, $c\le T^C$, and $t\in\R$, we have
\begin{equation}\label{prime}
 \big|E_{c,\chi}(\phi_0(x)x^{\ii t})\big|
 \ll_{\phi_0,C}\log^2(2T+|t|).
\end{equation}

To prove \eqref{prime}, first extend the prime sum to prime powers with
von Mangoldt weights. The added mass is $O(\sqrt X\log^2 X)$: for each
$j\ge2$ there are $O(X^{1/j})$ possible bases and each weight is
$O(\log X)$. Replacing $\chi$ by its primitive inducer changes only the
terms at powers of primes dividing $c$. Each such prime contributes at
most $O(\log X)$, so the total change is $O(\log(2c)\log X)$.

For the primitive character, shift the Mellin integral of $-L'/L$ against
$X^s\int\phi_0(x)x^{s+\ii t-1}\dd x$ from $\Re s=2$ to
$\Re s=-1/2$, as in the explicit formula \cite[Ch.~5]{IK}. The pole at
$s=1$ for the conductor-one character gives the mean that is subtracted
for the principal character modulo $c$. A zero at $s=0$, if present,
contributes $O_{\phi_0}(1)$. On the new line the functional equation
and absolute convergence on the reflected line bound the logarithmic
derivative by $O(\log(2c(2+|\Im s|)))$. The count of zeros in unit
intervals lets us place the horizontal segments at distance
$\gg1/\log(2c(2+|\Im s|))$ from the zero ordinates. Partial fractions
then give a bound of $O(\log^2(2c(2+|\Im s|)))$ for the logarithmic
derivative there, as in Lemma~\ref{lem:support-9}. The Mellin factor decays rapidly in $|\Im s+t|$, so the
horizontal integrals tend to zero and the new vertical integral is
$O_{\phi_0}(X^{-1/2}\log(2c(2+|t|)))$.

The Dirichlet zero-location statement bounds the nontrivial residues by
\[
 \sqrt X\sum_\rho O_{\phi_0}\big((1+|\Im\rho+t|)^{-3}\big)
 \ll \sqrt X\log(2c(2+|t|)).
\]
For the last bound, sum over unit intervals centered at successive
integer distances from $-t$ and use the local zero count in each
interval. Combining the residue and contour bounds with the two
changes to the prime sum, then dividing by $\sqrt X$, gives
\eqref{prime} because $c$ and $X$ are at most fixed powers of $T$.

Character orthogonality now gives
$\sum_{a\bmod c}^* |E_{c,a}(\phi_0(x)x^{\ii t})|^2
\ll\log^4(2T+|t|)$, where the star restricts the sum to units.
Indeed, this sum equals $1/\varphi(c)$ times the sum of the squares in
\eqref{prime} over characters. Extend the function of $a$ by zero off
the units and apply additive Parseval to obtain
\begin{equation}\label{add}
 \sum_{k\bmod c}\Big|\sum_{a\bmod c}^*e(ka/c)
                E_{c,a}(\phi_0(x)x^{\ii t})\Big|^2
 \ll c\log^4(2T+|t|).
\end{equation}

We also use a bilinear consequence. If $U(a_1,a_2)$ is a function on
the product of the unit groups modulo $D_1$ and $D_2$, expand it in
characters using normalized counting measure. Parseval bounds the
squared $\ell^2$ norm of its coefficients by $(\max|U|)^2$. There are
$\varphi(D_1)\varphi(D_2)$ coefficients, so Cauchy--Schwarz bounds their
absolute sum by $\sqrt{D_1D_2}\,\max|U|$. If the variable modulo the
other modulus is averaged uniformly, only its principal character
remains and the bound is $\sqrt{D_i}\max|U|$ for the remaining modulus
$D_i$. With the cutoffs inserted, Fourier inversion in $\log x$ and
$\log y$ decomposes a smooth weight in the bilinear integral into
products of one-variable twists. Applying \eqref{prime} to the
character sums at these frequencies and using the absolute coefficient
bounds gives the corresponding estimates for the bilinear integrals.
\section{The sum over pairs of primes in degree two}\label{sec:deg2pairs}
We evaluate the degree-two sum in Lemma~\ref{block} by separating the mean
of the prime measure in each residue class from its error term. Only the
product of the two means contributes to the logarithm in \eqref{blockans}.

\begin{proof}[Proof of Lemma~\ref{block} in degree two]
Put $R_{\mathrm{tr}}\coloneqq X/T^2$. The small-argument bounds of Section~\ref{sec:two}
show that the moduli $c>CR_{\mathrm{tr}}T^\varepsilon$ contribute $O_A(T^{-A})$ for every
fixed $A$ if $C$ is large enough. The retained sum is zero if there are no
moduli in this range. For each retained modulus put $D\coloneqq X/c$;
then $D\gg T^{2-\varepsilon}$.

\subsection{The Kuznetsov transform}
The normalized Kuznetsov transform at $(r^2p,q)$ has a quadratic oscillatory
integral representation on the relevant range. With
$z=4\pi rD\sqrt{xy}$ it takes the form
\begin{equation}\label{bess}
\begin{aligned}
 &2\sqrt{2\pi/z}\,\Re\left[
    \exp\bigl(\ii(z+\pi/4)\bigr)
    \left(\int \rho_{\mathrm{Maass},T}(u)\exp\bigl(\ii T^2\mathfrak a_{\mathrm{Maass}}(u)/z\bigr)\dd u
          +O(T^{-2+O(\varepsilon)})\right)\right]
    +O_A(T^{-A}).
\end{aligned}
\end{equation}
Here $\mathfrak a_{\mathrm{Maass}}(u)=-2u^2$. To define $\rho_{\mathrm{Maass},T}$,
multiply $a_T(u)=u\tanh(\pi Tu)H_T(Tu)$ by a fixed nonnegative even smooth
cutoff that is one on a fixed neighborhood of the support of the even
extension of $h$ and is compactly supported away from zero. Normalize the
product to mass one. The discarded part is separated from the support of
the even extension by a fixed positive distance. The Gaussian tail bound
of Subsection~\ref{subsec:maass-bessel}, applied to the convolution in
Section~\ref{sec:two}, gives an $O_A(T^{-A})$ bound for the discarded mass
for every fixed $A$, even with any fixed polynomial weight in $u$.
Since $\int a_T(u)\dd u$ tends to a positive limit, renormalization changes
the amplitude by $O_A(T^{-A})$ as well. The resulting density vanishes near
zero and has uniformly bounded derivatives of each fixed order. The error inside
the parentheses in \eqref{bess} is smooth in $z$ and satisfies the stated
bound after any fixed number of logarithmic derivatives, with the constant
in $O(\varepsilon)$ allowed to depend on that number.

The integral against the cosine in Section~\ref{sec:two} has prefactor
$2\pi/(T\int a_T)$. In that integral insert a smooth cutoff supported on
$|v|\le T/4$ and equal to one on $|v|\le T/8$. The uniform Schwartz bounds
for $\wh a_T$ make the omitted integral $O_A(T^{-A})$ for every fixed $A$.
We discard it before subtracting the means: the number and weights of the
primes and moduli grow at most polynomially, and no derivative of the
omitted integral is needed.

On the support of the cutoff the substitution
$\upsilon_{\mathrm G}=(2T/\pi)\sinh(\pi v/(2T))$ gives the phase
$z+\pi^2z\upsilon_{\mathrm G}^2/(2T^2)$. The inverse satisfies
$v=\upsilon_{\mathrm G}+O(\upsilon_{\mathrm G}^3/T^2)$. The corresponding bounds for its derivatives,
together with the rapid decay on the transition of the cutoff, show that
the transformed amplitude differs from $\wh a_T(\upsilon_{\mathrm G})$ by $O(T^{-2})$
in each fixed Schwartz seminorm. Gaussian regularization gives the identity
\[
 \int \wh g(\upsilon_{\mathrm G})\exp(\ii A\upsilon_{\mathrm G}^2)\dd\upsilon_{\mathrm G}
 =\sqrt{\pi/|A|}\exp(\ii\sgn(A)\pi/4)
    \int g(u)\exp(-\ii\pi^2u^2/A)\dd u .
\]
Take $A=\pi^2z/(2T^2)$ and apply the identity to $g=a_T$ and to the inverse
Fourier transform of the amplitude error. Since $1/|A|\ll T^\varepsilon$,
each logarithmic derivative in $z$ introduces at most a factor
$T^{O(\varepsilon)}$ after integration against the Schwartz amplitude.
Multiplying $\sqrt{\pi/A}$ by the prefactor of the cosine gives the
normalization in \eqref{bess}.

\subsection{Subtraction of the means}
The terms with at least one prime-distribution error have total $o(1)$.
For the positive phase in \eqref{bess}, the identity
\[
 2r\sqrt{pq}=r(p+q)-r(\sqrt p-\sqrt q)^2
\]
separates the additive shifts from the oscillation in the difference of
the square roots. A unit $z_0$ in the Kloosterman sum modulo $c$ thus gives
the frequencies $k_1=r^2z_0+r$ and $k_2=\bar z_0+r$, and the residual phase
is $\exp(-2\pi\ii rD(\sqrt x-\sqrt y)^2)$. For the negative phase the
residual sign is reversed and both additive shifts are $-r$. In either
case the multiplicities in the lists of first and second frequencies are
at most $r^2$ and one, respectively.

In each class write the prime measure as $X\dd x/\varphi(c)+\sqrt X E_{c,a}$.
Consider first the term with two error measures. Their two factors
$\sqrt X$ cancel the $X$ in $\sqrt{pq}$, so after extracting the smooth
scaled factors the prefactor is $O(D^{-1/2}/c)$. In the logarithmic variables
$a'=\log x$ and $b'=\log y$, the remaining kernel is a smooth compactly
supported factor times
\[
 \exp\bigl(\mp 2\pi\ii rD(\exp(a'/2)-\exp(b'/2))^2\bigr)
 \int H_\vartheta(v)\exp\bigl(-\ii\sigma T^\tau v(a'-b')\bigr)\dd v .
\]
Its $L^2$ operator norm, with Lebesgue measure in each logarithmic variable,
is $O(T^{O(\varepsilon)}D^{-1/2})$. To prove the bound, fix $v$ and change
variables to $\sqrt x,\sqrt y$, absorbing the bounded Jacobians on the
support. The height factor and the pure squares of the quadratic phase
are unitary modulations in the two variables. The mixed term is a Fourier
kernel with frequency scaled by $4\pi rD$, so Plancherel gives the factor
$D^{-1/2}$. Fourier inversion of the smooth factor expresses its effect
as an average of further modulations with norm bounded by the $L^1$ norm
of its Fourier transform. This norm is $O(T^{O(\varepsilon)})$ by the
derivative bounds in \eqref{bess}. Integration against $H_\vartheta(v)$
gives the asserted operator norm.

The Fourier variables $\varsigma_1,\varsigma_2$ dual to $a',b'$ can be
restricted to $|\varsigma_i|\le\varsigma_*$, where
\[
 \varsigma_*\coloneqq T^{C_1\varepsilon}(D/T^\tau+T^\tau)
\]
for an absolute constant $C_1$. First insert a smooth cutoff to
$|a'-b'|\le T^\varepsilon/T^\tau$. Integration by parts in $v$ gives
arbitrary power savings off this strip, so the discarded kernel is
negligible both in Hilbert--Schmidt norm and when paired with the measures,
whose total variations grow at most polynomially. The restricted kernel
therefore retains the same operator norm bound. On the strip the first
derivatives of the quadratic phase are $O(DT^\varepsilon/T^\tau)$ and its
derivatives of order at least two are $O_j(D)$. Since
$D\le(D/T^\tau+T^\tau)^2$, the product rule bounds derivatives of order $j$
of the restricted kernel by
$O_j(T^{C_2(j+1)\varepsilon}(D/T^\tau+T^\tau)^j)$ with an absolute $C_2$.
This uses the derivative bounds from the Gaussian integral for the smooth
factor and the scale $T^\tau$ for the derivatives of the height factor.

Integrating by parts $j$ times in the variable corresponding to the larger
frequency bounds the $L^1$ tail in two dimensions, up to logarithms, by a
constant times
\[
 \varsigma_*^2 T^{C_2\varepsilon}T^{-(C_1-C_2)j\varepsilon}.
\]
Choose $C_1>C_2+2$ and then $j$ large enough for the desired saving. The
tail is then arbitrarily small even with the logarithmic weights of
\eqref{add}. Fourier transformation in both variables preserves the
operator norm up to a reflection, and the two frequency restrictions act
as orthogonal projections. Thus the same bound holds for the restricted
Fourier kernel.

In the pairing with the measures, insert smooth cutoffs equal to one on
the coordinate projections of the kernel support. By \eqref{add} and the
frequency multiplicity bounds, the squared Fourier norms on
$[-\varsigma_*,\varsigma_*]$, summed over $z_0$, are
$O(T^{O(\varepsilon)}c\varsigma_*)$ in each variable. Cauchy--Schwarz in
$z_0$ and the operator bound now give the following estimate for a single
modulus:
\[
 \ll T^{O(\varepsilon)}\frac{D^{-1/2}}{c}D^{-1/2}\,c\varsigma_*
 \ll T^{O(\varepsilon)}(1/T^\tau+T^\tau/D).
\]
The sum over $c$ is $O(T^{O(\varepsilon)}R_{\mathrm{tr}}/T^\tau)=o(1)$, since
$T^{2\tau}\le T^2$ and $R_{\mathrm{tr}}\ll T^\Delta$ with $\Delta<\tau$.

For a term with one mean, its additive coefficient is the normalized
Ramanujan sum
\[
 \mathcal R_c(k)\coloneqq\frac{1}{\varphi(c)}\sum_{a\bmod c}^*e(ak/c).
\]
For $i=1,2$ we have
$\sum_{z_0\bmod c}^*|\mathcal R_c(k_i)|\ll_{r,\varepsilon}T^\varepsilon$.
Indeed, $|\mathcal R_c(k)|\le(c,k)/\varphi(c)$ and
$\sum_{k\bmod c}(c,k)\le c\sum_{e\mid c}1$, so the bound follows from the
bounded frequency multiplicities.

The integral in the variable carrying the mean gains a factor $D^{-1/2}$,
with smooth dependence on the other variable. To see this for the
$x$-integral, fix $v$ and put $w=\sqrt{x/y}-1$. The phase for the positive
sign in \eqref{bess} is
\begin{equation}\label{phase}
 -2\pi rDyw^2-2t\log(1+w),\qquad t=\sigma T^\tau v.
\end{equation}
For the negative Bessel phase or the $y$-integral, only signs change. Since
$|v|\le1$, we use $|t|\le T^\tau$. The stationary point of \eqref{phase} is
$w_0=-t/(2\pi rDy)+O((t/D)^2)$, with second derivative
$-4\pi rDy+O(T^\tau)$. The stationary value and each of its fixed-order
derivatives in $y$ are $O(T^{2\tau}/D)\ll T^\varepsilon$. On a fixed
neighborhood of zero, use the signed square root of the difference between
the stationary value and the phase, divided inside the root by $2\pi rDy$.
Taylor's formula and the second derivative bound give bounded derivatives
for this change of variables and its inverse. The phase is then quadratic,
and the Gaussian formula gives the factor $D^{-1/2}$ with the same bound
up to $T^{O(\varepsilon)}$ after any fixed number of derivatives in the
remaining variable. Outside the neighborhood, integration by parts gives
arbitrary powers of $D^{-1}$. The argument also applies when the amplitude
is supported away from the stationary point.

Mellin inversion in the remaining variable and \eqref{add} give a bound
$T^{O(\varepsilon)}\sqrt c$ for each remaining additive sum after removal
of the factor $D^{-1/2}$ from the integral. Together with the bound on
the sum of the absolute Ramanujan coefficients, this gives
\[
 T^{O(\varepsilon)}\frac{\sqrt X}{c\sqrt D}\frac{\sqrt c}{\sqrt D}
   =T^{O(\varepsilon)}\sqrt{c/X}
\]
for the contribution of modulus $c$. Summing over
$c\ll R_{\mathrm{tr}}T^\varepsilon$ gives $O(T^{O(\varepsilon)}R_{\mathrm{tr}}/T)=o(1)$.

\subsection{The product of the means}
The logarithmic term comes from the Dirichlet series of the arithmetic
coefficient of the two means. For the positive phase this coefficient is
\[
 m_r(c)\coloneqq\sum_{z_0\bmod c}^*
   \mathcal R_c(r^2z_0+r)\mathcal R_c(\bar z_0+r).
\]
The substitution $z_0\mapsto-z_0$ and the evenness of $\mathcal R_c$ show
that the coefficient for the negative phase is the same. The Chinese
remainder theorem gives multiplicativity in $c$.

At a prime power $\ell^j$, subtracting the sum over multiples of $\ell$
from the sum over all residues gives $\mathcal R_{\ell^j}(k)=1$ if
$\ell^j\mid k$, $-1/(\ell-1)$ if $\ell^{j-1}\mid k$ but $\ell^j\nmid k$,
and zero otherwise.
For a prime $\ell\nmid r$, the two arguments of the Ramanujan sums have
the same greatest common divisor with $\ell^j$: the first is $r(1+rz_0)$
and the second is $\bar z_0(1+rz_0)$. There is one unit with
$1+rz_0\equiv0\pmod{\ell^j}$, giving a product of one. For $j=1$ the
remaining $\ell-2$ units give a product of $1/(\ell-1)^2$. For $j\ge2$,
exactly $\ell-1$ other units satisfy $1+rz_0\equiv0\pmod{\ell^{j-1}}$ and
give the same product, while all other products vanish. If $\ell\mid r$,
the second argument is a unit and the first is divisible by $\ell$. The
sum is then $-1$ for $j=1$ and zero for $j\ge2$. Hence
\begin{equation}\label{mr}
 m_r(\ell^j)=
 \begin{cases}
  1+(\ell-2)/(\ell-1)^2 & \ell\nmid r,\ j=1,\\
  \ell/(\ell-1) & \ell\nmid r,\ j\ge2,\\
  -\1_{j=1} & \ell\mid r,\ j\ge1 .
 \end{cases}
\end{equation}

We evaluate the integral in $w$ by stationary phase before integrating in
$v$. Substitution of $w_0$ into \eqref{phase} gives the stationary value
$t^2/(2\pi rDy)+O(T^{3\tau}/D^2)$. Replacing $w_0$ by zero in the smooth
factor incurs an error $O(T^{O(\varepsilon)}T^\tau/D)$ relative to the
leading scale of the amplitude. The same bound holds for replacing the
second derivative by $-4\pi rDy$: its ratio to that leading term is
$1-t/(2\pi rDy(1+w_0)^2)$, whose inverse square root is
$1+O(T^\tau/D)$. These estimates hold for either sign of $t$.

For the positive phase, the leading Gaussian coefficient, including the
Jacobian $\dd x=2y(1+w)\dd w$, is
$\sqrt{2y/(rD)}\exp(-\ii\pi/4)$. To bound the remainder, expand the
exponential in the Fourier integral of the Gaussian formula to order
zero. The difference is bounded by a constant times the squared Fourier
variable divided by $D$, giving an error $O(T^{O(\varepsilon)}/D)$ after
factoring out $D^{-1/2}$. The negative phase reverses the signs of
$\pi/4$ and of the stationary value. At $x=y$, the product of the real
factors from the two means, the modulus, the original weight,
\eqref{bess}, and the Gaussian coefficient is
\[
 \frac{X}{cy}\,2\sqrt{\frac{2\pi}{4\pi rDy}}\,
     \sqrt{\frac{2y}{rD}}=\frac{2}{ry}.
\]
The two exponentials in the real part therefore give the following sum
for the block:
\begin{equation}\label{cos}
 \frac{2}{r}\sum_{c\ge1}m_r(c)
   \iiint \rho_{\mathrm{Maass},T}(u)H_\vartheta(v)\mathcal A(y,y)
     \cos\left(\frac cR\,
       \frac{\mathfrak a_{\mathrm{Maass}}(u)+2(t/T)^2}{4\pi ry}\right)
     \frac{\dd y}{y}\dd v\dd u+o(1).
\end{equation}
After extraction of the leading scale, each error is
$O(T^{-1+O(\varepsilon)})$ because $T^\tau\le T$ and
$D\gg T^{2-\varepsilon}$. The local factors in \eqref{mr} have absolute
value at most two, so the divisor bound gives $|m_r(c)|\ll_\varepsilon c^\varepsilon$.
In particular $|m_r(c)|\ll T^\varepsilon$ on the retained range of
$O(R_{\mathrm{tr}}T^\varepsilon)$ moduli, after adjusting the exponent in the divisor bound.
Their total error is
thus $o(1)$. Integration by parts in $u$ extends the sum to all $c$ with
negligible error, because $\mathfrak a_{\mathrm{Maass}}'(u)$ is bounded away from zero on
the support of $\rho_{\mathrm{Maass},T}$.

Let $\mathcal I_r(z)$ be the triple integral in \eqref{cos} with $c/R_{\mathrm{tr}}$
replaced by $z$. The separation of the heights in $I$ from the spectral
parameters gives $|\mathfrak a_{\mathrm{Maass}}(u)+2(t/T)^2|\gg1$ on the support. For fixed
$v,y$, change variables from $u$ to
$(\mathfrak a_{\mathrm{Maass}}(u)+2(t/T)^2)/(4\pi ry)$ on each of the two signs of $u$.
It follows that $\mathcal I_r$ is the cosine transform of a smooth,
compactly supported density vanishing near zero. Thus $\mathcal I_r$ is
even and Schwartz, with $\int_\R\mathcal I_r=0$ by Fourier inversion.

For $\Re s>1$, the values in \eqref{mr} give
\[
 \sum_{c\ge1}m_r(c)c^{-s}=\zeta(s)\zeta(1+s)\mathcal E_r(s).
\]
The Euler factor of $\mathcal E_r$ at $\ell\nmid r$ is
\[
 (1-\ell^{-1-s})\left(1+
   \frac{(\ell-2)\ell^{-s}}{(\ell-1)^2}+
   \frac{\ell^{-2s}}{(\ell-1)^2}\right),
\]
and at $\ell\mid r$ it is $(1-\ell^{-1-s})(1-\ell^{-s})^2$.
The coefficient of $\ell^{-s}$ in the first factor after multiplication
is $O(\ell^{-2})$, as is the coefficient of $\ell^{-2s}$, while the
coefficient of $\ell^{-3s}$ is $O(\ell^{-3})$. The product therefore
converges absolutely for $\Re s>-1/2$. At $s=0$ every factor with
$\ell\nmid r$ is one, while any factor with $\ell\mid r$ vanishes. Hence
$\mathcal E_r(0)=\1_{r=1}$.

For $R_{\mathrm{tr}}\ge1$, apply Mellin inversion on $\Re s=2$ and shift to
$\Re s=-1/4$. The Mellin transform of $\mathcal I_r$ on the positive axis
vanishes at $s=1$ by evenness and the zero integral. At $s=0$ it has at
most a simple pole, with residue $\mathcal I_r(0)$, since subtracting
$\mathcal I_r(0)$ times a smooth cutoff equal to one near zero leaves a
function that is $O(z^2)$ there. Integration by parts gives rapid vertical
decay for the Mellin transform of this difference. It also gives rapid
decay for the meromorphic transform of the cutoff, by first expressing
that transform in terms of the derivative of the cutoff and a factor
$-1/s$. These bounds justify the shift and bound the new integral by
$O(R_{\mathrm{tr}}^{-1/4})$. The pole of $\zeta(s)$ at $s=1$ cancels. At $s=0$, the
possible double pole comes from the Mellin transform and $\zeta(1+s)$.
Since $\zeta(0)=-1/2$ and $R_{\mathrm{tr}}^s=1+s\log R_{\mathrm{tr}}+O(s^2)$ near zero, the residue is
$-\1_{r=1}\mathcal I_r(0)\log R_{\mathrm{tr}}/2+O(1)$.

For $R_{\mathrm{tr}}<1$ the series in \eqref{cos} is bounded by Schwartz decay.
Finally, the mass-one normalization of $\rho_{\mathrm{Maass},T}$ gives
\[
 \mathcal I_r(0)=\left(\int H_\vartheta(v)\dd v\right)
                   \int\mathcal A(y,y)\frac{\dd y}{y}.
\]
Combining both ranges of $R_{\mathrm{tr}}$ gives the factor $\log^+R_{\mathrm{tr}}$. Multiplication
by $2/r$ in \eqref{cos} then gives \eqref{blockans}, since
$\1_{r=1}/r=\1_{r=1}=\iota$ and $R_{\mathrm{tr}}=X/T^2$. The derivative bounds used here
allow the polynomial dependence on $1+|\vartheta|$ stated in the lemma.
\end{proof}
\section{The kernel and the subtraction of the means in degree three}\label{sec:deg3bounds}
We prove that every term containing a prime discrepancy in the degree-three
case of Lemma~\ref{block} is $o(1)$. Here $\tau=1$ and $0<\Delta<1/2$.
The product of the two means is treated in the next two sections. We choose
all small exponents after $\Delta$ and the finitely many pairs of fixed indices.

\begin{proof}[Proof of Lemma~\ref{block} in degree three]
\renewcommand{\qedsymbol}{}
We apply \eqref{eq:long}, \eqref{eq:mod} and \eqref{eq:direction} with
$m=l_1p$ and $n=l_2q$. Write
\[
 U_*\coloneqq XT^{-2+O(\eta)},\qquad
 r_0\coloneqq (l_1/l_2)^{1/3}D_2/D_1,\qquad r\coloneqq r_0(x/y)^{1/3},
\]
where $\eta$, the width exponent of the spectral test function, is small in
terms of $\varepsilon$. As in \eqref{eq:mod}, we take the implied constant and
the constant in the exponent defining $U_*$ large enough to truncate at
$D_i\le U_*$. The short Weyl terms and the discarded tails are rapidly small.
Every retained modulus is smaller than the primes in the block.

We divide the long Kloosterman sum by $\sqrt{D_1D_2}$, leaving a second factor
$1/\sqrt{D_1D_2}$ outside. The sum depends only on $p$ modulo $D_1$ and $q$
modulo $D_2$. To apply \eqref{eq:squarefull} to any pair of unit classes, we
lift the first class to an integer congruent to one at every prime dividing
$D_2$ but not $D_1$, and the second class in the same way with the moduli
interchanged. The lifts are units modulo $D_1D_2$ and leave the phases
unchanged. Thus the normalized sum is bounded on all pairs of unit classes by
$O_{l_1,l_2,\varepsilon}(T^\varepsilon(D_1^\square D_2^\square)^{1/4})$.

\subsection{The kernel as a function of the prime variables}
We need Fourier bounds for the weighted kernel, not just a pointwise
estimate. We use the coordinates $u=\log y$ and $\tilde v=T\log(x/y)$. The
height integral decays rapidly in $\tilde v$, so we may insert a smooth cutoff
supported on $|\tilde v|\le 2T^\varepsilon$ and equal to one on
$|\tilde v|\le T^\varepsilon$. Put
\[
 D_+\coloneqq\max(D_1,D_2),\qquad \Lambda_{\mathrm{Bes}}\coloneqq1+(T^\Delta/D_+)^{1/2}.
\]
Keeping the factor $D_+$ in $\Lambda_{\mathrm{Bes}}$ accounts for the smaller Bessel
arguments at the larger moduli. The following assertions hold up to an error
in value of $O_A(T^{-A})$ for any prescribed $A$, upon choosing the auxiliary
cutoffs accordingly.
\begin{enumerate}[label=(\alph*),ref=(\alph*)]
\item\label{it:a} Only moduli with $|r_0-1|\ll T^{-1+C\varepsilon}$ contribute,
where $C$ is absolute.
\item\label{it:b} On this range, the normalized kernel multiplied by the
smooth weights, including the height integral, has Fourier transform in
$(u,\tilde v)$ of $L^1$ norm $O(T^{-2+O(\varepsilon)}\Lambda_{\mathrm{Bes}})$. The same bound
holds with any fixed logarithmic weight in the Fourier variables
$(\varsigma_1,\varsigma_2)$, for example
$\log^4(2T+T|\varsigma_1|+T|\varsigma_2|)$.
\item\label{it:c} After integrating against $\dd x$ or $\dd y$, the Fourier
transform in the logarithm of the remaining variable has weighted $L^1$
norm $O(T^{-3+O(\varepsilon)}\Lambda_{\mathrm{Bes}})$, with the same convention for
logarithmic weights.
\end{enumerate}

For the modulus restriction, we use the logarithmic integration variables
$t_1,t_2$ of Subsection~\ref{sec:direction}. After spectral integration, the
normalized spectral factor is $O(1)$ and we may restrict to
$|t_i|\le 2\rho_T$, where $\rho_T=T^{-1+2\eta}$. Before spectral integration the
linear phase is $-3\nu_1t_1-3\nu_2t_2$. With $y_2=l_2XyD_1/D_2^2$, the Bessel
argument in the representation by $K_0$ and $Y_0$ of
\cite[Lemma~4.2]{BZ} is $4\pi Z$, where
\[
 Z=\left| y_2 r\e^{-t_2}
 (1+\sigma_1r\e^{t_1})(1+\sigma_2 r^{-1}\e^{t_2})
 (1+\sigma_3r\e^{t_2-t_1})\right|^{1/2},
 \qquad \sigma_i=\pm1 .
\]
The sign factors in that representation are constant off the zero lines on
each connected component. By Subsection~\ref{sec:direction}, if the center lies
off those lines, there is a direction $\mathbf e$ among $(1,0),(0,1),(1,1)$ in
which $\partial_{\mathbf e}Z(0)=0$ and the spectral frequency is $\gg T$ in
absolute value. We use this only when the entire square $|t_i|\le 2\rho_T$ avoids
the lines. Set $q_{\mathrm{arg}}\coloneqq |r-1|$.

Consider first $q_{\mathrm{arg}}\ge c_0$ for a small fixed $c_0>0$. As in
Subsection~\ref{sec:smoothkernel}, we extract the dominant exponential from each
factor. If $r>1+c_0$, the resulting leading factor in $Z^2$ is $y_2r^3$ and
the remaining factors have derivatives of positive order $O_j(1/r)$. Here
$D_+\asymp D_2$. If $r<1-c_0$, the leading factor is $y_2$ and the corresponding
derivatives are $O_j(r)$, with $D_+\asymp D_1$. In either case the derivatives of
positive order of $Z$ are $O_j(\sqrt{X/D_+})$. For the first derivative along
$\mathbf e$ on the scale $\rho_T$, the vanishing at the center gives an extra
factor $\rho_T$ by the Hessian bound. All positive-order derivatives in that
rescaled direction are therefore $O_j(\rho_T^2\sqrt X)=o(1)$. Repeated
integration by parts against the linear phase gains arbitrary powers of
$(T\rho_T)^{-1}$.

Suppose next that $q_{\mathrm{arg}}<c_0$ and $|r_0-1|>T^{-1+10\varepsilon}$. The height
cutoff gives $|r-r_0|\ll T^{-1+\varepsilon}$, so $q_{\mathrm{arg}}\asymp |r_0-1|$ and the
square avoids the zero lines. Let $n_\sigma$ be the number of negative factors,
as in Subsection~\ref{sec:smoothkernel}. Then
$Z(0)\asymp\sqrt{X/D_+}\,q_{\mathrm{arg}}^{n_\sigma/2}$ and the derivatives of order $j$ on
the square are $O_j(Z(0)q_{\mathrm{arg}}^{-j})$. When $n_\sigma=0$, we may omit
$q_{\mathrm{arg}}^{-j}$ and use the same integration by parts as for $q_{\mathrm{arg}}\ge c_0$.

For $n_\sigma=3$, the relevant lower bound on $q_{\mathrm{arg}}$ comes from rational
approximation to the fixed algebraic number $\sqrt[3]{l_1/l_2}$. The present
range excludes equality with $D_1/D_2$. If the cube root is irrational, Roth's
theorem \cite{Roth} gives
\[
 \Big|\sqrt[3]{l_1/l_2}-\frac{D_1}{D_2}\Big|
 \gg_{l_1,l_2,\varepsilon} D_2^{-2-\varepsilon}.
\]
Indeed, only finitely many reduced fractions violate the bound with exponent
$2+\varepsilon$ and leading constant one. We absorb those exceptions into
the implied constant and use that reduction can only decrease the denominator.
For a rational cube root $e_1/e_2$ with positive integers $e_1,e_2$, the
nonzero integer $e_1D_2-e_2D_1$ gives the lower bound $1/(e_2D_2)$. No
uniformity or effectivity in the fixed indices is required, since $P$ is fixed.
Here $D_1\asymp D_2$ and
\[
 q_{\mathrm{arg}}\asymp |r_0-1|
 =\frac{D_2}{D_1}\Big|\sqrt[3]{l_1/l_2}-\frac{D_1}{D_2}\Big|.
\]
Thus $D_+q_{\mathrm{arg}}\gg D_+^{-1-\varepsilon}$. We also have $D_+q_{\mathrm{arg}}\gg D_+/T$
by the restriction on $|r_0-1|$. The first bound for $D_+\le T^{1/2}$ and the
second for $D_+>T^{1/2}$ give $D_+q_{\mathrm{arg}}\gg T^{-1/2-\varepsilon/2}$. Consequently
\[
 \frac{Z(0)}{q_{\mathrm{arg}}^2}\ll \sqrt{\frac{X}{D_+q_{\mathrm{arg}}}}
 \ll T^{7/4+\Delta/2+\varepsilon/4}.
\]
We choose $\varepsilon$ and then $\eta$ so that
$\varepsilon/4+4\eta<(1/2-\Delta)/2$. The first derivative in the direction
$\mathbf e$ on the scale $\rho_T$ is then
$O(\rho_T^2 Z(0)/q_{\mathrm{arg}}^2)=o(1)$, by the vanishing at the center and the Hessian
bound. The higher derivatives obey the same bound since $\rho_T/q_{\mathrm{arg}}<1$.

For $n_\sigma\in\{1,2\}$ we use this argument when
$Z(0)/q_{\mathrm{arg}}\le T^{1+3\varepsilon}$, because then
$\rho_T^2 Z(0)/q_{\mathrm{arg}}^2\ll T^{4\eta-7\varepsilon}$. Otherwise one coordinate
of the logarithmic gradient has size $\asymp 1/q_{\mathrm{arg}}$ at the center, by the
difference between $r/(1+r)$ and $-r/(1-r)$. Its variation on the square is
$O(\rho_T/q_{\mathrm{arg}}^2)$, so the derivative of the oscillating Bessel phase in that
coordinate dominates the spectral frequency. On the scale $\rho_T$, the
first derivative of the combined phase has absolute value
$\gg \rho_T Z(0)/q_{\mathrm{arg}}$, and its derivatives of order $j\ge2$ are
$O_j((\rho_T Z(0)/q_{\mathrm{arg}})(\rho_T/q_{\mathrm{arg}})^{j-1})$. We expand $Y_0$ into its two
oscillating exponentials to arbitrary order. Each integration by parts gains
$T^{-3\varepsilon}$, while the $K_0$ term is negligible by exponential
decay. In the small-derivative cases, the power series at zero and the
bounds for ordinary derivatives at large argument justify the
Bessel differentiations as in Subsection~\ref{sec:direction}. This proves \ref{it:a}.

We next bound the Bessel arguments on the retained range. The terms with
$n_\sigma=0$ are still rapidly small by the same directional argument.
Throughout the range retained by \ref{it:a}, we have
$|\log r|+\rho_T\ll T^{-1+O(\varepsilon)}$. For $n_\sigma=3$ this gives
\[
 Z\ll (X/D_+)^{1/2} (|\log r|+\rho_T)^{3/2}
       \ll T^{O(\varepsilon)} (T^\Delta/D_+)^{1/2}
       \le T^{O(\varepsilon)}\Lambda_{\mathrm{Bes}} .
\]
For $n_\sigma\in\{1,2\}$ we may instead insert a smooth cutoff to
$Z\ll T^{O(\varepsilon)}$. To justify it, partition the distances from the
negative-factor lines dyadically. Let $s$ be the shortest distance scale.
Choose a direction in which the corresponding affine form varies at unit
speed and the other negative form, if present, is constant. Such a direction
has bounded length because the gradients $(1,0),(0,1),(-1,1)$ are pairwise
linearly independent. On the scale $s$ the first derivative of $\log Z$ in
this direction has absolute value $\asymp 1$ and all higher derivatives are
bounded. Derivatives of the spectral phase and of the cutoffs on this scale
are controlled by $1+Ts+s/\rho_T\ll T^{O(\varepsilon)}$, with at most one
such factor per cutoff differentiation.

For $Z>T^{C_3\varepsilon}$ with $C_3$ a large absolute constant, the derivative
of either oscillating phase then has absolute value $\asymp Z$, even after
adding the linear spectral phase. All positive-order derivatives of the
combined phase are $O_j(Z)$. Derivatives of a smooth cutoff in
$Z/T^{C_3\varepsilon}$ are bounded using the derivatives of $\log Z$, because
the differentiated cutoff is supported where $Z/T^{C_3\varepsilon}\asymp 1$.
The smooth factors in the $Y_0$ expansion have bounded derivatives on the
rescaled interval by the symbol estimates in \cite[\S\S10.17, 10.40]{DLMF}.
Integration by parts with the reciprocal phase derivative gains
$O(T^{C_5\varepsilon}/Z)$ at each step. The constant $C_5$ is independent of
the number of steps, since each differentiation of a cutoff introduces at
most one factor $1+Ts+s/\rho_T$. Taking $C_3>C_5+1$, we obtain rapid decay by
using sufficiently many terms of the expansion and integrations by parts.
The corresponding $K_0$ contribution decays exponentially. On the discarded
range the product of the distances is bounded below by a fixed negative power
of $T$, since the other factors in $Z^2$ are polynomially bounded. There are
therefore only logarithmically many dyadic scales for each distance in this
argument.

For the Fourier estimate we may also insert smooth cutoffs removing
distances smaller than $T^{-A_0}$, with $A_0$ fixed and sufficiently large.
At fixed $x,y$, the omitted strips have area $O(\rho_TT^{-A_0})$. Integrating
the logarithmic singularities normal to their lines, or using Cauchy--Schwarz
and square integrability of the logarithm, makes their contribution
$O_A(T^{-A})$ upon increasing $A_0$.

Fix $t_1,t_2$ and partition each negative affine form among
\[
 \log r+t_1,\qquad -\log r+t_2,\qquad \log r+t_2-t_1
\]
by sign and dyadic magnitude. Each form is affine in $\tilde v$, with slope
$\pm 1/(3T)$. For a piece whose shortest scale is $s$, the support in
$\tilde v$ has length $O(\lambda_s)$, where
$\lambda_s=\min(T^\varepsilon,Ts)$. The scale in $u$ is one. After rescaling
$\tilde v$ by $\lambda_s$, the dyadic cutoffs and the derivatives of positive
order of $\log Z$ are bounded. In fact the rescaled derivative changes a
distance at rate at most $\lambda_s/(3T)$, so logarithmic derivatives of
order $j$ of the affine distances are $O_j((\lambda_s/(Ts))^j)$. Derivatives
in $u$ leave the distances unchanged and act only on the common scale and
the smooth weights. These bounds also control mixed derivatives.

On the rescaled rectangle the Bessel factors are $O(\log T)$ in absolute
value. Their derivatives of order $j\ge1$ are
$O_j((1+\log T)(T^{O(\varepsilon)}\Lambda_{\mathrm{Bes}})^j)$, by the expansions at zero and
at infinity. Differentiating the height transform and the other smooth
factors introduces at most an additional factor $T^{O(j\varepsilon)}$.
Take $\varrho=T^{C_4\varepsilon}\Lambda_{\mathrm{Bes}}$, with $C_4$ large enough to absorb
these factors for derivatives up to order three. By Plancherel and
Cauchy--Schwarz, the $L^1$ norm of the Fourier transform on the disk of
radius $\varrho$ is $O(\varrho\log T)$. On the annulus with radii
$2^j\varrho$ and $2^{j+1}\varrho$, three derivatives give the $L^2$ bound
$O((2^j\varrho)^{-3}\varrho^3\log T)$. The square root of the area is
$O(2^j\varrho)$, hence the $L^1$ bound there is
$O(2^{-2j}\varrho\log T)$. Rescaling preserves the Fourier $L^1$ norm.
Since the scale and its reciprocal are bounded by fixed powers of $T$,
a logarithmic weight of order $m$ in the original variables is
$O_m((1+j+\log T)^m)$ on this annulus. The annular bounds are therefore
summable with the weight. Integration in $t_1,t_2$ contributes
$O(\rho_T^2)$, and summing the dyadic pieces contributes only logarithms.
This proves \ref{it:b}.

For a single mean, at fixed $y$ we have $\dd x=x\,\dd\tilde v/T$. At fixed
$\tilde v$ we may use the same derivative bounds in $u$, including for the
smooth bounded factor $x$. In one Fourier dimension the disk and annuli give
$O(\varrho^{1/2}\log T)$ and $O(2^{-5j/2}\varrho^{1/2}\log T)$,
respectively, before inserting logarithmic weights. We use
$\varrho^{1/2}\le\varrho$ and integrate over $|\tilde v|\le2T^\varepsilon$
with the factor $1/T$. For integration against $\dd y$ at fixed $x$, we
first replace $u$ by $u+\tilde v/T=\log x$, a translation at fixed
$\tilde v$. This proves \ref{it:c}.

\subsection{Subtraction of the means}
The narrow modulus ratio controls the sum of the arithmetic weights. Over
the retained moduli we have
\begin{equation}\label{modcount}
 \sum \frac{T^\varepsilon(D_1^\square D_2^\square)^{1/4}\Lambda_{\mathrm{Bes}}}
 {\sqrt{D_1D_2}}\ll T^{\Delta+O(\varepsilon)} .
\end{equation}
In a dyadic range $V\le D_+<2V$, the condition
$|r_0-1|\ll T^{-1+O(\varepsilon)}$ gives $D_1,D_2\asymp V$. Fixing either
modulus restricts the other to an interval of length
$O(VT^{-1+O(\varepsilon)})$. Cauchy--Schwarz over the pairs gives
\[
 \begin{aligned}
 \sum_{\mathrm{pairs}}(D_1^\square D_2^\square)^{1/4}
 &\le \Big(\sum_{\mathrm{pairs}}(D_1^\square)^{1/2}\Big)^{1/2}
       \Big(\sum_{\mathrm{pairs}}(D_2^\square)^{1/2}\Big)^{1/2}\\
 &\ll (1+V T^{-1+O(\varepsilon)})\sum_{n\le 2V}(n^\square)^{1/2} .
 \end{aligned}
\]
The last sum is $O_\varepsilon(V^{1+\varepsilon})$ by
Section~\ref{sec:primes}. After division by $\sqrt{D_1D_2}$ and inclusion of
$\Lambda_{\mathrm{Bes}}$ and $T^\varepsilon$, the bound on the dyadic range is
\[
 \begin{aligned}
 &T^{O(\varepsilon)}(1+V/T)(1+T^{\Delta/2}V^{-1/2})\\
 &\qquad=T^{O(\varepsilon)}
 (1+V/T+T^{\Delta/2}V^{-1/2}+T^{\Delta/2-1}V^{1/2}).
 \end{aligned}
\]
Since $1\le V\le U_*\ll T^{1+\Delta+O(\eta)}$, the last three terms in
parentheses are $O(T^{\Delta+O(\eta)})$, $O(T^{\Delta/2})$ and
$O(T^{\Delta-1/2+O(\eta)})$, respectively. Summing over the logarithmically
many dyadic ranges proves \eqref{modcount}.

For the term with $E_{c,a}$ in both variables, as defined in
Section~\ref{sec:primeinput}, the two factors $\sqrt X$ cancel the denominator
$X$. Under Fourier inversion in $(u,\tilde v)$, the frequencies in $\log x$
and $\log y$ are $T\varsigma_2$ and $\varsigma_1-T\varsigma_2$. These are
covered by the logarithmic weights in \ref{it:b}. The character expansion
following \eqref{add} contributes at most $\sqrt{D_1D_2}\le U_*$ times the
supremum of the normalized Kloosterman sum. By \ref{it:b} and
\eqref{modcount}, the total is
\[
 \ll T^{\Delta+O(\varepsilon)} U_* T^{-2+O(\varepsilon)}
 \ll T^{-1+2\Delta+O(\varepsilon)} .
\]
With one mean, the factor from the prime measures after division by $X$ is
$\sqrt X$. Averaging in one class leaves a character bound with just the
square root of the other modulus, at most $\sqrt{U_*}$. By \ref{it:c}, we
obtain
\[
 \ll T^{\Delta+O(\varepsilon)}\sqrt{XU_*}\,T^{-3+O(\varepsilon)}
 \ll T^{-1+2\Delta+O(\varepsilon)} .
\]
In both estimates the modulus sum \eqref{modcount} includes $\Lambda_{\mathrm{Bes}}$. Both
bounds are $o(1)$ because $1-2\Delta>0$ and $\varepsilon,\eta$ are chosen after
$\Delta$. The prime measures and their discrepancies have polynomial total
variation on the fixed support, so the rapid errors in value are harmless
whether we truncate before or after subtracting the means.
\end{proof}

\section{The arithmetic of the product of the means in degree three}\label{sec:deg3arith}
The product of the two prime means involves the complete average of the long
Kloosterman sum over unit classes.

\begin{proof}[Proof of Lemma~\ref{block} in degree three, continued]
\renewcommand{\qedsymbol}{}
Write $\mathcal M(D_1,D_2)$ for the average
of the unnormalized sum $\Kl_3(\pm1,\pm l_2q,l_1p,1;D_1,D_2)$ over independent unit
classes $p\bmod D_1$ and $q\bmod D_2$. In the definition following
\eqref{eq:long}, set $B'_1=Y_1D_2-Z_1B_2$ and $B'_2=Y_2D_1-Z_2B_1$.

We may average the first and last arguments independently over units as
well. To see this, take units $u_1,u_2$ with lifts prime to both moduli.
Multiply $B_1,B_2$ by $u_1,u_2$, respectively, and both $C_i$ by $u_1u_2$.
The defining congruence is multiplied by $u_1u_2$ and primitivity is
preserved. In the two inverse congruences we may then use $Y_i/u_i$ and
$Z_i/(u_1u_2)$. This multiplies $B'_1,B'_2$ by $u_1^{-1},u_2^{-1}$,
respectively. Changing the representative by $B_1\mapsto B_1+D_1$, with
$C_2\mapsto C_2-B_2$ and $Y_2\mapsto Y_2+Z_2$, preserves the phases; the
corresponding change holds for $B_2$. The permutation is therefore
independent of the chosen representatives. The averages in $p$ and $q$
absorb the factors multiplying $B'_1$ and $B_2$, leaving independent unit
multipliers for $B_1$ and $B'_2$. It follows that $\mathcal M(D_1,D_2)$ is
independent of the signs. The factorization \cite[(6.3)]{Bl} now gives
multiplicativity over the primes dividing the pair of moduli, since the
unit twists in each local factor are absorbed by these averages.

Fix a prime $\ell$. For $j\ge1$ let $\mathcal R_j(z)=\mathcal R_{\ell^j}(z)$
be the normalized Ramanujan sum of Section~\ref{sec:deg2pairs}. Its value is
$1$, $-1/(\ell-1)$ or $0$ according as $\ell^j\mid z$,
$\ell^{j-1}\parallel z$, or neither. Put $\mathcal R_0=1$. At moduli
$\ell^a,\ell^b$, the unit averages give the summand
\begin{equation}\label{local}
 \mathcal R_a(B_1)\mathcal R_b(l_2B_2)
 \mathcal R_a(l_1B'_1)\mathcal R_b(B'_2),
\end{equation}
to be summed over the primitive classes with
$\ell^aC_2+B_1B_2+\ell^bC_1\equiv0\pmod{\ell^{a+b}}$.

\subsection{Unequal exponents}
A nonzero local mean at unequal exponents requires that they differ by one.
First let $a>b\ge1$. A nonzero summand forces $\ell^{a-1}\mid B_1$, so
primitivity forces $C_1$ to be a unit. The defining congruence then gives
$\ell^b\parallel B_1B_2$. Thus $a=b+1$, $B_2$ is a unit, and
$\ell^b\parallel B_1$. The first inverse congruence makes $Z_1$ a unit,
so $B'_1$ is a unit. The expression for $B'_2$ is zero modulo $\ell^b$.
For each choice of $B_1,B_2,C_2$ there is one admissible $C_1$: after division
by $\ell^b$, the defining congruence determines it modulo $\ell^a$.
The number of choices is $(\ell-1)\varphi(\ell^b)\ell^b$, and
$\mathcal R_a(B_1)=-1/(\ell-1)$.

Now let $b>a\ge1$. If $B_2$ is not a unit, then $C_2$ is a unit and the
congruence gives $\ell^a\parallel B_1B_2$. The second inverse congruence
makes $Z_2$ a unit. The valuation of $B'_2$ then equals that of $B_1$,
which is less than $a$, and hence less than $b-1$. The summand vanishes.
If $B_2$ is a unit, we may take $Z_2=0$, so $B'_2$ has valuation $a$ and
$b=a+1$ is necessary. The defining congruence reduced modulo $\ell^a$
gives $B_1=0$. Then $C_1$ must be a unit and the congruence determines $C_2$
modulo $\ell^b$. Also $Z_1$ is a unit, so $B'_1$ is a unit. There are
$\varphi(\ell^{a+1})\varphi(\ell^a)$ choices in this case, with
$\mathcal R_b(B'_2)=-1/(\ell-1)$.

These counts give $\mathcal M(\ell^a,\ell^b)=0$ for $|a-b|>1$ and, for
$a,b\ge1$ with $|a-b|=1$,
\begin{equation}\label{unequal}
 \mathcal M(\ell^a,\ell^b)
 =-\ell^j\varphi(\ell^j)\mathcal R_a(l_1)\mathcal R_b(l_2),
 \qquad j=\min(a,b).
\end{equation}
If one modulus is one, \eqref{eq:coprime} gives the local mean
$\mathcal R_a(1)\varphi(\ell^a)\mathcal R_a(l_1)$ or its counterpart.
This agrees with the vanishing for $|a-b|>1$ and with \eqref{unequal} for
$|a-b|=1$.

\subsection{Equal exponents}
At equal exponents the local mean is a weighted sum of products of two
Ramanujan sums. Let $a=b=j\ge1$ and
$\mathcal V(z)=\mathcal R_j(l_1z)\mathcal R_j(l_2z)$. Then
\begin{equation}\label{equal}
 \frac{\mathcal M(\ell^j,\ell^j)}{\ell^j}=
 \Big(1-\frac1\ell\Big)\sum_z\mathcal V(z)
 +\frac1\ell\sum_{\ell\mid z}\mathcal V(z)
 -\frac{1}{\ell(\ell-1)}\sum_{\ell\parallel z}\mathcal V(z),
\end{equation}
where $z$ ranges over classes modulo $\ell^j$. The class $z=0$ has infinite
valuation, so the last sum is empty for $j=1$.

When $B_1=0$, the defining congruence gives $C_1=-C_2$, which must be a
unit by primitivity. Then $B'_2=0$ and $B'_1$ is a unit multiple of $B_2$.
Thus each $B_2$ gives $\varphi(\ell^j)$ copies of $\mathcal V(B_2)$, yielding
the first term in \eqref{equal}. In the remaining case a nonzero summand
requires $B_1=\ell^{j-1}u$ with $u$ a unit modulo $\ell$. The congruence
forces $\ell\mid B_2$, so $C_2$ must be a unit. It also determines
$C_1=-C_2-uB_2/\ell$. For $j\ge2$, primitivity at $B_1$ makes $C_1$ a
unit. For $j=1$, we have $B_2=0$ and $C_1=-C_2$ is again a unit. For each
$B_2$ there are $\ell-1$ choices of $u$ and
$\varphi(\ell^j)-\ell^{j-1}\1_{\ell\parallel B_2}$ choices of $C_2$.
Indeed, the forbidden residue class for $C_2$ modulo $\ell$ is nonzero
precisely when $\ell\parallel B_2$. Both $B_1$ and $B'_2$ have valuation
$j-1$, since $Z_2$ is a unit. Also $B'_1$ is a unit multiple of $B_2$,
using $Z_1$ a unit when $j\ge2$ and $B_2=0$ when $j=1$. The two factors
at valuation $j-1$ give $1/(\ell-1)^2$. Multiplication by the count and
division by $\ell^j$ give the last two terms in \eqref{equal}.

For $\ell\nmid l_1l_2$, one has $\mathcal V(z)=\mathcal R_j(z)^2$ and
$\sum_z\mathcal R_j(z)^2=\ell/(\ell-1)$. In the second sum of \eqref{equal},
only $z=0$ occurs when $j=1$, and for $j\ge2$ the sum is unrestricted on the
support of $\mathcal R_j$. The last sum is $1/(\ell-1)$ when $j=2$ and
vanishes otherwise. It follows that
\[
 \frac{\mathcal M(\ell^j,\ell^j)}{\ell^j}
 =\begin{cases}
 1+1/\ell & j=1,\\
 \ell/(\ell-1)-1/(\ell(\ell-1)^2) & j=2,\\
 \ell/(\ell-1) & j\ge3 .
 \end{cases}
\]
If instead $\ell^v$ exactly divides both $l_1$ and $l_2$, then for
$j\ge v+3$ the two Ramanujan sums reduce to $\mathcal R_{j-v}$, with
$\ell^v$ lifts of each class. Their product is supported on classes
divisible by $\ell^2$, so the first two sums of \eqref{equal} combine and
the last vanishes. The value is $\ell^{v+1}/(\ell-1)$. If the valuations of
$l_1$ and $l_2$ differ, all terms are bounded by a constant depending on the
fixed indices at that prime. In fact, the support of $\mathcal V$ requires
$\ell^{j-1-\min(v_\ell(l_1),v_\ell(l_2))}\mid z$ whenever the exponent is
positive, which bounds the number of classes independently of $j$.

We now use the local formulas to discard the moduli whose ratio is not
exactly aligned. Write $D_1=ac$ and $D_2=bc$ with $(a,b)=1$. For a prime
outside $l_1l_2$ dividing $ab$, a nonzero mean requires the prime to occur
to exponent one in $ab$ and not to divide $c$, by \eqref{unequal} and the
one-modulus formula. Its local mean is $1/(\ell-1)$. At each of the finitely
many primes dividing $l_1l_2$, the unequal exponents that give a nonzero
contribution are bounded by the supports of $\mathcal R_a(l_1)$ and
$\mathcal R_b(l_2)$ in \eqref{unequal}, with $a,b$ there denoting the local
exponents. The equal-exponent factors contribute at most $c$ times a product
of bounded local factors. For primes not dividing $l_1l_2$, these local
factors and the correction from $1/(\ell-1)$ to $1/\ell$ are bounded by
products of $\ell/(\ell-1)$, which are $O_\varepsilon(T^\varepsilon)$ on the
polynomially bounded moduli. Thus
\[
 |\mathcal M(ac,bc)|\ll_{l_1,l_2,\varepsilon}T^\varepsilon c/(ab).
\]
If $l_1b^3\ne l_2a^3$, the integral difference satisfies
\[
 1\le |l_1b^3-l_2a^3|=l_2a^3|r_0^3-1|
     \ll a^3 T^{-1+O(\varepsilon)}
\]
on the retained range. It follows that $a,b\gg T^{1/3-O(\varepsilon)}$,
since $a\asymp b$. In the product of the means, the height integral restricts
the ratio to width $O(T^{-1+\varepsilon})$, the kernel is
$O(T^{-2+O(\varepsilon)})$ by \eqref{eq:direction}, and the prime means
leave a factor $X$. The modulus weight is
$\mathcal M(ac,bc)/(ab c^2)$. Since $X\ll T^{3+\Delta}$, the contribution
of the unequal ratios is at most
\[
 T^{\Delta+O(\varepsilon)}\sum_{c\le U_*}\frac1c
       \sum_{a,b\gg T^{1/3-O(\varepsilon)}}\frac1{a^2b^2}
       \ll T^{\Delta-2/3+O(\varepsilon)}=o(1).
\]
Here the sum over $c$ is logarithmic and each of the two inverse-square
tails is $O(T^{-1/3+O(\varepsilon)})$.

\subsection{The Dirichlet series of the remaining moduli}
The remaining moduli satisfy $l_1b^3=l_2a^3$, so $l_1=l_0a^3$ and
$l_2=l_0b^3$ for a positive integer $l_0$, with $(a,b)=1$ now fixed.
The two positive kernel arguments are $l_0abXx/c$ and $l_0abXy/c$. Define
$\mathcal E_{a,b}$ initially for $\Re s<0$ by
\begin{equation}\label{series}
 \sum_{c\ge1}\frac{\mathcal M(ac,bc)}{ab c^2}\,c^s
       =\zeta(1-s)\zeta(2-s)\mathcal E_{a,b}(s).
\end{equation}
Then $\mathcal E_{a,b}$ is analytic and bounded on every closed vertical
strip in $\Re s<4/3$, and
\begin{equation}\label{Hone}
 \mathcal E_{a,b}(1)=l_0ab\,\1_{l_1=l_2}.
\end{equation}

To prove these assertions, put $z=\ell^{s-1}$ at a prime $\ell$. For
$\ell\nmid ab l_1l_2$, the local factor on the left of \eqref{series} is
$1+\sum_{j\ge1}(\mathcal M(\ell^j,\ell^j)/\ell^j)z^j$. Removing the local
factor of $\zeta(1-s)$ multiplies this series by $1-z$. The equal-exponent
values give the polynomial
\[
 1+\frac z\ell+
 \Big(\frac\ell{\ell-1}-\frac{1}{\ell(\ell-1)^2}-1-\frac1\ell\Big)z^2
 +\frac{z^3}{\ell(\ell-1)^2} .
\]
The quadratic and cubic coefficients are $O(\ell^{-2})$ and
$O(\ell^{-3})$. After multiplication by $1-z/\ell$ to remove the local
factor of $\zeta(2-s)$, the linear term cancels and the error from one is
$O(\ell^{-2}|z|^2+\ell^{-3}|z|^3+\ell^{-4}|z|^4)$. This is summable over
primes, uniformly on closed vertical strips in $\Re s<4/3$. At $z=1$ the
coefficients after the first removal telescope to the eventual value
$\ell/(\ell-1)$, so the factor after both removals is one.

If $\ell\nmid ab$ divides either fixed index, it divides both to the same
valuation $v$. The eventual constant in \eqref{equal} shows that the
factor after the first removal is a polynomial, with value
$\ell^{v+1}/(\ell-1)$ at $z=1$ by telescoping. Its value after the second
removal is therefore $\ell^v$. For $\ell\mid ab$, the local series before
either removal is already a polynomial, possibly zero, by \eqref{unequal}
and the one-modulus formula. The first removal multiplies it by $1-z$,
so it vanishes at $z=1$. The finite set of exceptional polynomials thus
preserves analyticity and boundedness on the stated strips.

If $l_1=l_2$, coprimality gives $a=b=1$, and the factors at $s=1$
multiply to $l_0=l_0ab$. Otherwise some prime divides $ab$ and the product
vanishes. This proves \eqref{Hone}. In particular, there is no additional
logarithmic term when $l_1/l_2$ is a nontrivial rational cube. All subsequent
contour shifts stay strictly inside $\Re s<4/3$.
\end{proof}

\section{The main term in degree three}\label{sec:aligned}
We evaluate the product of the two prime means for the moduli with
$l_1b^3=l_2a^3$. When $\iota=1$, a double pole in the Mellin integral gives
the main term. Its residue compares the block scale $X$ with the conductor scale
$T^3$. Throughout the calculation, the bounds may carry the polynomial
dependence on $1+|\vartheta|$ allowed in Lemma~\ref{block}.

\subsection{The normalized Mellin kernel}
We first restore the complete long Weyl kernel on the remaining moduli.

\begin{proof}[Proof of Lemma~\ref{block} in degree three, continued]
After the polynomial truncation of Section~\ref{sec:three}, we restrict the
spectral integral to a compact enlargement satisfying the separation of
Section~\ref{sec:explicit}. We take the restriction to be smooth and invariant
under permutations, as are the spectral test function and density. The discarded
terms are $O_A(T^{-A})$ for any prescribed $A$, with the auxiliary choices made
accordingly. The decay of the height integral allows us to remove the cutoff on
$\tilde v$ after restoring the kernel. There are only polynomially many moduli,
so the accumulated error retains the same rapid decay.

The spectral parameters $\mu_j$ on this support are purely imaginary. In the
coordinates $\mu$, the spectral mass is $256\pi^5$ times the diagonal by
Section~\ref{sec:three}. We normalize the restricted spectral integral by its
mass, whose ratio to the unrestricted mass differs from one by $O_A(T^{-A})$.
The arithmetic mean $\mathcal M$ is independent of the two kernel signs. We can
therefore sum the four kernels before taking the spectral average. In
\cite[(16)]{BZ}, the sum over each sign annihilates its parity factor whenever
the corresponding $d_i$ is nonzero. Only $d_1=d_2=0$ survives. With
$s\coloneqq s_1+s_2$, the normalized Mellin multiplier is
\begin{equation}\label{mult}
 \pi^{5/2}\frac{\Gamma((1-s)/2)}{\Gamma(s/2)}
 \mathcal G(s_1,s_2;\mu),\qquad
 \mathcal G(s_1,s_2;\mu)\coloneqq\prod_{j=1}^3
 \frac{\Gamma((s_1-\mu_j)/2)\Gamma((s_2+\mu_j)/2)}
 {\Gamma((1-s_1+\mu_j)/2)\Gamma((1-s_2-\mu_j)/2)} .
\end{equation}
The scalar is $256\pi^5\cdot4/(1024\pi^{5/2})=\pi^{5/2}$.

We check the normalization against the trigonometric form of the kernel.
The duplication and reflection formulas give
\[
 \frac{\Gamma(u/2)}{\Gamma((1-u)/2)}
 =2^{1-u}\pi^{-1/2}\Gamma(u)\cos(\pi u/2).
\]
Apply this identity to the six ratios in $\mathcal G$ and use $u=1-s$ in the
leading ratio. The powers of two combine to $2^{6-2s}$. Using
$\Gamma(s)\Gamma(1-s)=\pi/\sin(\pi s)$ and the double-angle formula, we find that
\eqref{mult}, divided by $256\pi^5$ and then by
$4^{-s}\prod_j\Gamma(s_1-\mu_j)\Gamma(s_2+\mu_j)/\Gamma(s)$, has the remaining
factor
\[
 \frac{\prod_j\cos(\pi(s_1-\mu_j)/2)\cos(\pi(s_2+\mu_j)/2)}
      {8\pi^5\cos(\pi s/2)} .
\]
Here $4^{-s}$ converts the scale $\pi^2$ in \cite[(18)]{BZ} to the scale
$4\pi^2$ in \cite[(11)]{BZ}. Two features of \eqref{mult} will be used in
shifting the contours. The reciprocal gamma factor $1/\Gamma(s/2)$ vanishes at
$s=0$, and the factors in $\mathcal G$ cancel in pairs on $s=1$, giving
$\mathcal G(s_1,1-s_1;\mu)=1$.

\subsection{The paired Mellin integral}
The compact support and smoothness of $\mathcal A$ allow us to straighten the
Barnes contours after pairing with the prime variables. Put
$t\coloneqq\sigma Tv$ and define
\[
 \widetilde{\mathcal A}(s_1,s_2;t)\coloneqq\iint \mathcal A(x,y)
          x^{-1/2-s_1-\ii t}y^{-1/2-s_2+\ii t}\dd x\dd y .
\]
The two prime means supply $X^2$, while $1/\sqrt{pq}$ supplies
$X^{-1}/\sqrt{xy}$. Thus before integrating in height and against the normalized
spectral measure, the product of the means is
\begin{equation}\label{int}
 \begin{aligned}
 X\iint & (\pi^2 l_0abX)^{-s}\pi^{5/2}
 \frac{\Gamma((1-s)/2)}{\Gamma(s/2)}
 \mathcal G(s_1,s_2;\mu)\,\widetilde{\mathcal A}(s_1,s_2;t) \\
 &\quad\times
 \sum_{c\le U_*/\max(a,b)}\frac{\mathcal M(ac,bc)c^s}{abc^2}
 \frac{\dd s_1\dd s_2}{(2\pi\ii)^2} .
 \end{aligned}
\end{equation}

We take both initial lines at real part $1/8$. To justify this choice, start
with the Barnes contours of \cite[(18)]{BZ}. At finite height the contours keep
the poles $s_1=\mu_j-2n$ and $s_2=-\mu_j-2n$ to the left and the poles
$s=1+2n$ to the right, for $n\ge0$. Start the bends beyond all
$|\mu_j|+2|t|+10$ and take both tails to have real part $-1$. A variable with
index $i$ on a tail then satisfies $2\Re s_i-\Re s_{i'}\le-1$, where $i'$ is the
other index, including when both variables are on tails. Pairing with
$\mathcal A$ gives rapid decay in the translated frequencies
$\Im s_1+t$ and $\Im s_2-t$. We can now move the tails back to $1/8$ without
crossing an individual gamma pole. Throughout this deformation $\Re s<1$,
and Stirling's formula and the decay of $\widetilde{\mathcal A}$ make the
horizontal limits vanish.

Integration by parts in $\log x$ and $\log y$ now restricts the integral to
$|\Im s_1+t|\le T^\varepsilon$ and $|\Im s_2-t|\le T^\varepsilon$, with an error
$O_A(T^{-A})$ for any prescribed $A$. The spectral separation gives
$|\Im(s_1-\mu_j)|,|\Im(s_2+\mu_j)|\asymp T$ there for both signs of $t$. This
also holds at $t=0$ on each retained rectangle containing it. We may therefore
move both real parts to $-1$ without crossing any individual gamma pole. The
horizontal integrals are rapidly small by the decay of the Mellin transform.
On the bounded vertical strips used in these shifts, Stirling's formula gives
\begin{equation}\label{sizeG}
 |\mathcal G(s_1,s_2;\mu)|\ll T^{3\Re s-3}
\end{equation}
inside the retained rectangles. Indeed, the exponential factors cancel within
each ratio, and each of the three ratios involving $s_i$ contributes a power
$T^{\Re s_i-1/2}$.

On $\Re s=-2$ we extend the sum over $c$ to infinity. With $a,b$ fixed, the local
bounds give a tail $\ll U_*^{-2+\varepsilon}$. After absorbing the gamma ratio
in $s$ by the decay of the test function and using \eqref{sizeG}, its contribution
to \eqref{int} is
\[
 \ll T^{O(\varepsilon)}(X/T^3)^3 (X/T^2)^{-2}
      \ll T^{-2+\Delta+O(\varepsilon)} .
\]
Here we used $U_*=XT^{-2+O(\eta)}$ and $X\ll T^{3+\Delta}$. The completed series
is given by \eqref{series}.

\subsection{The residue at the conductor scale}
The residue at $s=1$ is needed only when the block scale is at least $T^3$. To see this,
use $s_1$ and $s$ as coordinates, with measure $\dd s_1\dd s/(2\pi\ii)^2$. We keep
$\Re s_1=-1$ and write $s_2=s-s_1$. We replace the truncated region by
$|\Im s_1+t|\le T^\varepsilon$ and $|\Im s|\le T^\varepsilon$. On the symmetric
difference, at least one translated frequency has modulus at least
$T^\varepsilon/2$, so rapid decay bounds the error. The new rectangle has
$|\Im s_2-t|\le 2T^\varepsilon$, so the separation persists, and on the edges
$|\Im s|=T^\varepsilon$ at least one translated frequency again has modulus at
least $T^\varepsilon/2$. The decay absorbs all polynomial factors, including
the lengths of the edges.

If $X<T^3$, the integral on $\Re s=-2$ is $O(1)$ by \eqref{sizeG}. For $X\ge T^3$
we move the $s$-line to $\Re s=1+1/8$. The preceding edge bounds justify the
shift. No gamma pole of $\mathcal G$ lies in the region, and the zero of
$1/\Gamma(s/2)$ cancels the pole of $\zeta(1-s)$ at $s=0$. On the new line the
integral is $O((X/T^3)^{-1/8})$ by \eqref{sizeG}, the polynomial growth of the
two zeta factors, and the absolute convergence of the remaining Euler product.
In both estimates the decay of $\widetilde{\mathcal A}$ makes the polynomial
bounds in the imaginary directions integrable.

At $s=1$ we have
\[
 \frac{\Gamma((1-s)/2)}{\Gamma(s/2)}
       \sim-\frac{2}{\sqrt\pi(s-1)},\qquad
 \zeta(1-s)\longrightarrow-\tfrac12,\qquad
 \zeta(2-s)\sim-\frac1{s-1} .
\]
Including $X(\pi^2 l_0abX)^{-s}\pi^{5/2}$ and $\mathcal E_{a,b}$, the coefficient
of $(s-1)^{-2}$ before the test function is
$-\mathcal E_{a,b}(1)/(l_0ab)=-\iota$ by \eqref{Hone}. Since
$\mathcal G(s_1,1-s_1;\mu)=1$, the derivative of $\mathcal G$ there equals its
logarithmic derivative:
\[
 \left.\frac{\dd}{\dd s}\mathcal G(s_1,s-s_1;\mu)\right|_{s=1}
 =\frac12\sum_{j=1}^3\left(
       \frac{\Gamma'}{\Gamma}\Big(\frac{1-s_1+\mu_j}{2}\Big)
       +\frac{\Gamma'}{\Gamma}\Big(\frac{s_1-\mu_j}{2}\Big)\right)
 =3\log T+O(1) .
\]
The two arguments in each pair have imaginary parts of opposite sign and
modulus $\asymp T$. By Stirling's formula for the logarithmic derivatives, each
pair, including its factor $1/2$, contributes $\log T+O(1)$. The factor
$(\pi^2 l_0abX)^{-s}$ has logarithmic derivative $-\log X+O_{l_1,l_2}(1)$.
Multiplication by the double-pole coefficient thus gives the logarithmic part
of the residue,
\[
 \iota\log(X/T^3)\,\widetilde{\mathcal A}(s_1,1-s_1;t) .
\]
The original integral is the new integral minus the residue, because the shift
is to the right with both vertical lines oriented upward. All remaining terms
in the residue, including the derivative of the test function, have bounded
integrals in $s_1$ by the same rapid decay. If $\iota=0$, the pole is at most
simple and its contribution is bounded.

To integrate the logarithmic term, write $x=y\exp(w)$ and set $s_2=1-s_1$.
The measure and powers in $\widetilde{\mathcal A}$ become
$\exp((1/2-s_1-\ii t)w)\dd w\dd y/y$. Fourier inversion in $w$ consequently
sets $w=0$ and gives
\[
 \int_{\Re s_1=-1}\widetilde{\mathcal A}(s_1,1-s_1;t)
                  \frac{\dd s_1}{2\pi\ii}
     =\int \mathcal A(x,x)\frac{\dd x}{x} .
\]
We extend the truncated $s_1$-integral to the whole line by rapid decay. The
right-hand side is independent of $t$ and $\mu$, so the height integration
supplies $\int H_\vartheta(v)\dd v$ and the normalized spectral integration
supplies one. The two ranges of $X$ give exactly the logarithm
$\log^+(X/T^3)$ in \eqref{blockans}. This completes the proof of Lemma~\ref{block}
in degree three.
\end{proof}

\section{Completion of the pair correlation estimate}\label{sec:completion}
We sum the block estimates and combine them with the Kronecker diagonal. The
subtraction from the blocks replaces the density $u$ on the positive half-line
by $\min(u,1)$.

\begin{proof}[Proof of Proposition~\ref{prop:pair}, continued]
There are $O(\log T)$ blocks. The bounded errors in \eqref{blockans} contribute
$O(1/\log T)$ after we restore the factor $(d\log T)^{-2}$ of \eqref{w} and
integrate against $\check W$. In the main term of each block, replacing
$\log^+(X/T^d)$ by $\log^+(Xx/T^d)$ gives an $O(1)$ error since $x$ is in a fixed
compact subset of $(0,\infty)$. Replacing $H_\vartheta$ by $H^2$ gives an error
$O_H(|\vartheta|/(T^\tau\log T))$ before multiplication by the logarithm, by the
mean-value theorem. Both replacements give $o(1)$ after normalization and
summation since $\check W$ is Schwartz.

On the diagonal of the continuous integral, put $z=Xx=Xy$. Fourier inversion
in $\vartheta$ sends $z^{\ii\sigma\vartheta/(d\log T)}$ to
$W(\sigma\log z/(d\log T))$. The cutoffs in $p/T^{d+\Delta}$ equal one on the
support of this test after the $\vartheta$-integration. The block cutoffs then
sum to one by the partition of unity. Thus, for one sign $\sigma$, the normalized
non-Kronecker terms of the trace formula are, up to $o(1)$,
\[
 \begin{aligned}
 &-\iota\,\frac{\|H\|_2^2}{(d\log T)^2}
   \int_1^\infty W\Big(\frac{\sigma\log z}{d\log T}\Big)
                   \log^+\frac{z}{T^d}\,\frac{\dd z}{z} \\
 &\qquad =-\iota\|H\|_2^2\int_0^\infty (u-1)_+ W(\sigma u)\dd u .
 \end{aligned}
\]
The last equality uses $u=\log z/(d\log T)$.

The Kronecker diagonal, supported on $p=q$, contributes
$\iota\|H\|_2^2\int_0^\infty uW(\sigma u)\dd u+o(1)$. Indeed, partial summation
and the prime number theorem give
$\sum_{p\le z}(\log p)^2/p=\tfrac12(\log z)^2+o((\log z)^2)$. The measures
with masses $(\log p)^2/(p(d\log T)^2)$ at $\log p/(d\log T)$ therefore converge
to $u\dd u$ on the positive half-line against continuous compactly supported
tests. The finitely many primes in $\mathcal P$ change the normalized sum by
$o(1)$, and the cutoffs in $p/T^{d+\Delta}$ equal one on the support of the limiting
test. Combining the Kronecker term with the block contribution gives
\[
 \iota\|H\|_2^2\int_0^\infty \min(u,1)W(\sigma u)\dd u+o(1) .
\]
For a form that is not self-dual, the two signs have conjugate coefficients.
Interchanging the two fixed indices leaves $\iota$ unchanged, so the formula
applies to both signs.

The sum over the fixed coefficients of $P$ leaves the positive factor
$\lim_T\E_h P$. The estimates for the full spectral square are uniform in the
spectral centers. The continuous contribution to that square is nonnegative,
so we may now drop it to obtain a cuspidal upper bound. In degree two the
Gaussian tail makes the possible exceptional parameters negligible.

We pass to the weights $h_F$ using the approximation and comparison functions
of Section~\ref{sec:two} and Subsection~\ref{sec:bump}, on an enlargement
that preserves
the separation of Section~\ref{sec:explicit}. On the enlargement, a uniform
$o(1)$ change of weights is bounded by $o(1)$ times the comparison function,
which is one there. The integrated square divided by $M$ is nonnegative and
has bounded normalized mean under that function, so this change contributes
$o(1)$. Outside the enlargement the rapid tails suffice because the normalized
square grows at most polynomially. Dividing by the mass of the weights with
$P$ cancels $\lim_T\E_h P$.

By Section~\ref{sec:explicit}, the archimedean main term contributes
$W(0)\|H\|_2^2$. This term and the two prime signs have pairwise disjoint
supports in $u$ before we replace $\wh{H^\sharp}$ by $\wh H$. The error in
replacing the archimedean term and the terms with prime powers have norm
$o(\sqrt M)$. Since the retained terms have norm $O(\sqrt M)$, Cauchy--Schwarz
makes all cross terms involving these errors $o(M)$. Adding the two signs and
the archimedean term gives the upper bound
\[
 \|H\|_2^2\left(W(0)+\int_{\R}\min(|u|,1)W(u)\dd u\right)
\]
for the normalized limit superior. The zero-sum approximation \eqref{eq:extension}
and the explicit formula \eqref{eq:weil} now give \eqref{eq:pair}, with the
smooth majorants tending to the original $W$.
\end{proof}

\section{Finite inequalities for the zeros}\label{sec:finite}
This section converts the pair correlation estimate \eqref{eq:pair} into
lower bounds for the simple critical-line count and the distinct-location
count. We use the finite-rank formulation of~\cite{Claude,AF}; for
Lamzouri's Hilbert space approach to the two counts, see
\cite[Proposition~2.1]{Lam}. The pair correlation integral is the squared
Hilbert--Schmidt norm of a self-adjoint operator
formed from the weighted zeros. The real zeros selected for either count
give a positive summand of this operator. We estimate its contribution to
the norm by combining a trace inequality with the finite inequalities of
\cite{Kna}.

\subsection{A self-adjoint operator}
We first express the weighted zero sum as an integral kernel. Use the points
$z$, weights $w_z$, and functions $f_b(u)=b^{-1}f(u/b)$ and
$W(u)=\int_{\R}f_b(v)f_b(v-u)\dd v$ of Section~\ref{sec:explicit}. In
$L^2(\R,\dd u)$ put
\[
 v_z(u)\coloneqq \sqrt{f_b(u)}\exp(\ii(d\log T)uz),
 \qquad A\coloneqq\sum_z w_z v_z v_{\bar z}^*,
\]
where the sum is over the points with multiplicity, as in \eqref{eq:trace}.
Here $A^*$ denotes the adjoint, and for two vectors $g_1,g_2$ the operator
$g_1g_2^*$ acts by
\[
 (g_1g_2^*)\varphi
   =g_1\int_{\R}\ol{g_2(u)}\varphi(u)\dd u.
\]
All operators below, except identities, vanish on the orthogonal complement
of a finite-dimensional subspace. Taking adjoints sends the summand indexed
by $z$ to the one indexed by $\bar z$, since $w_{\bar z}=\ol{w_z}$. Thus $A$
is self-adjoint. The identity $v_z(u)\ol{v_{\bar z}(u)}=f_b(u)$ shows that
the trace of each summand is $w_z\int f_b=w_z$. The kernel of $A$ at $(u,v)$
is
\[
 \sqrt{f_b(u)f_b(v)}\sum_z w_z\exp(\ii(d\log T)(u-v)z).
\]
By self-adjointness, $\tr A^2$ is the integral of the squared modulus of this
kernel. Integrating first at fixed difference $u-v$ gives the factor $W$ at
that difference. Consequently,
\begin{equation}\label{eq:operator}
 \tr A=\sum_z w_z,\qquad
 \tr A^2=\int_{\R} W(u)
     \Big|\sum_z w_z\exp(\ii(d\log T)uz)\Big|^2\dd u.
\end{equation}

The real points in the trimmed interval give a positive operator. Select
distinct real points $z_i$ with $z_i/T^\tau\in I_{\varepsilon_{\mathrm{trim}}}$, where $w_{z_i}=1$, and
let $m_i$ be their full multiplicities. Define
\[
 A_1\coloneqq\sum_i m_i v_{z_i}v_{z_i}^*,\qquad A_2\coloneqq A-A_1.
\]
Let $n_+$ be the number of positive eigenvalues of $A_2$, counted with
multiplicity. For $c>0$ define the convex function
$\phi_c(t)\coloneqq t^2-(t-c)_+^2$ for $t\ge0$, where $(s)_+=\max(s,0)$.
In particular, $\phi_c(t)=t^2$ up to $c$ and is linear with slope $2c$
thereafter. The Gram matrix of the vectors $\sqrt{m_i}v_{z_i}$ is
\[
 G_{ij}=\sqrt{m_i m_j}\,\wh f(y_i-y_j),\qquad
 y_i\coloneqq\frac{b(d\log T)z_i}{2\pi},
\]
as follows by substituting $u=bv$ in the inner products. The map $V$ that
sends the $i$th coordinate vector to $\sqrt{m_i}v_{z_i}$ satisfies
$G=V^*V$ and $A_1=VV^*$. Hence $G$ and $A_1$ have the same nonzero
eigenvalues with multiplicity. The inclusion $I_{\varepsilon_{\mathrm{trim}}}\subset I$ and the
definition $M=dT^\tau\log T/(2\pi)$ give
$\max_i y_i-\min_i y_i\le b|I|M$ for a nonempty selection.

The trace estimate separates the contribution of the selected points from
the positive index of the remainder:
\begin{equation}\label{eq:inertia}
 \tr A^2\ge 2c\tr A-c^2n_+-2c\tr A_1+\tr\phi_c(G).
\end{equation}
To prove it, write $A_2=Q_+-Q_-$ for its positive and negative parts. These
are nonnegative operators with $Q_+Q_-=0$. Expanding the trace of the square
of $A=A_1-Q_-+Q_+$, we obtain
\[
 \tr A^2=\tr(A_1-Q_-)^2+\tr Q_+^2+2\tr(A_1Q_+).
\]
The last term is nonnegative because $A_1$ and $Q_+$ are nonnegative.
Summing $(t-c)^2\ge0$ over the positive eigenvalues $t$ of $Q_+$ gives
$\tr Q_+^2\ge2c\tr Q_+-c^2n_+$. Since
$\tr Q_+=\tr A-\tr A_1+\tr Q_-$, it remains to bound
$\tr(A_1-Q_-)^2+2c\tr Q_-$ from below.

Write $p_i$ and $n_i$ for the eigenvalues of $A_1$ and $Q_-$ respectively,
each in decreasing order and padded with zeros on a common
finite-dimensional subspace. The squared overlaps of the two orthonormal
eigenbases form a doubly stochastic matrix. The rearrangement inequality
therefore gives $\tr(A_1Q_-)\le\sum_i p_i n_i$. The remaining trace expression
is thus at least
\[
 \sum_i\big((p_i-n_i)^2+2cn_i\big).
\]
For each $p_i$, the minimum over $n_i\ge0$ occurs at $n_i=(p_i-c)_+$ and
equals $\phi_c(p_i)$. Summing these minima gives $\tr\phi_c(G)$, because
$\phi_c(0)=0$ and the nonzero spectra of $A_1$ and $G$ agree. This proves
\eqref{eq:inertia}.

The positive index of $A_2$ can be bounded by counting the distinct real
points and nonreal conjugate pairs left in it. Each distinct real point
contributes a summand of rank at most one, hence of positive index at most
one. A nonreal conjugate pair $z,\bar z$, both of multiplicity $j$, contributes
the congruence image of
$\left(\begin{smallmatrix}0&jw_z\\j\ol{w_z}&0\end{smallmatrix}\right)$
under the map from $\mathbb C^2$ with columns $v_z,v_{\bar z}$. The
two-by-two matrix has positive index at most one. Its congruence image has
positive index at most one as well, since the inverse image, under the
adjoint of the column map, of a nonpositive subspace of codimension at most
one is again nonpositive and has codimension at most one. To see
subadditivity of the positive index, intersect a nonpositive subspace for
each summand of codimension equal to its positive index. The intersection is
nonpositive for the sum and has codimension at most the sum of the indices.
These bounds also apply when a weight vanishes.

\subsection{The two densities and the inequalities for separated lists}\label{sec:windows}
We use two even probability densities from \cite[\S\S3, 5]{Kna}, one for
distinct zeros and one for simple zeros on the critical line. In each case
the density is
\[
 f(u)\coloneqq\left(1+\sum_j \alpha_{\mathrm{cos},j}\cos(2\pi j u)\right)\1_{|u|\le1/2}.
\]
Write $\alpha_{\mathrm{cos},j}=10^{-6}\mathsf c_j$. The integer lists for
distinct locations (row $\mathrm D$) and simple critical-line zeros (row $\mathrm{sc}$) are
\begin{align*}
 (\mathsf c_j)_{j=1}^6
   &=(193305,-23105,29166,13952,-21009,41052) &&(\mathrm D),\\
 (\mathsf c_j)_{j=1}^{10}
   &=(122290,-45012,16241,1887,2711,3731,\\
   &\qquad{}-5307,2982,-5153,5358) &&(\mathrm{sc}).
\end{align*}
Write $f_{\mathrm D}$ and $f_{\mathrm{sc}}$ for the respective densities. Both have integral one
by orthogonality and are positive on $[-1/2,1/2]$ because $\sum_j|\alpha_{\mathrm{cos},j}|<1$.
Set $\theta\coloneqq17/20$. The allowed multiplicities and the constants
for the two rows are given below. The last three columns are in units of
$10^{-6}$.
\[
 \begin{array}{c|cccc|rrr}
  &c&\text{allowed multiplicities }m_i&k_0&\gamma_0&\alpha&x_1&x_2\\ \hline
  \mathrm D&67/20&1,2&6&607/1000&6219&54350&69433\\
  \mathrm{sc}&2&1&7&13/20&627&8722&\text{--}
 \end{array}
\]

The inequalities for separated lists compare the squared Fourier kernel on
pairs of points with an assigned contribution for each multiplicity. By
\cite[Propositions~3.3 and~5.3, Appendix~A]{Kna}, for either row there are
nonnegative weights $W_{ij}^{mm'}$ for $0\le i<j\le k_0$, nonnegative
numbers $x_{i,m}$ for $0\le i\le k_0$, and bounded real functions
$B_r^{mm'}$ for $0\le r<k_0$. For each allowed choice of $m,m'$ they satisfy
\[
 \sum_{i=0}^{k_0-s} W_{i,i+s}^{mm'}\le 2mm'\quad(1\le s\le k_0),\qquad
 \sum_{i=0}^{k_0}x_{i,m}=x_m,\qquad
 \sum_{r=0}^{k_0-1}B_r^{mm'}(t)=0.
\]
For every ordered list $y_0<\cdots<y_{k_0}$ with gaps at least $\theta$ and
allowed multiplicities $m_0,\dots,m_{k_0}$, one has
\begin{equation}\label{eq:cert}
 \begin{aligned}
  &\alpha(y_{k_0}-y_0)
   +\sum_{0\le i<j\le k_0}W_{ij}^{m_im_j}\wh f(y_j-y_i)^2\\
  &\qquad{}+\sum_{r=0}^{k_0-1}B_r^{m_rm_{r+1}}(y_{r+1}-y_r)
   \ \ge\ \sum_{i=0}^{k_0}x_{i,m_i}.
 \end{aligned}
\end{equation}
The rational data are given in \cite[Tables~7--9]{Kna} for row $\mathrm D$ and in
\cite[Tables~10--11]{Kna} for row $\mathrm{sc}$. We use \eqref{eq:cert} with the finite
computation in its proof in \cite[\S4]{Kna}.

\subsection{Auxiliary bounds for the two densities}
We establish a majorant for each density and a lower bound for its Fourier
transform at small arguments. Let $\sinc(t)\coloneqq\sin(\pi t)/(\pi t)$,
with $\sinc(0)=1$, and put
\[
 G_f(u)\coloneqq\gamma_0
   \big(\sinc(\theta(u-1/2))+\sinc(\theta(u+1/2))\big)^2.
\]
We will show that $G_f\ge f$. Before checking the pointwise comparison, we
record the Fourier transform of $G_f$. The two translates in its defining
sum give the factors $\exp(\pm\pi\ii v)$ on transforming, so $\wh G_f$ is
$\gamma_0$ times the self-convolution of
$(2/\theta)\cos(\pi v)\1_{|v|\le\theta/2}$. This convolution is continuous
and vanishes for $|v|\ge\theta$, since even at $|v|=\theta$ the overlapping
supports have measure zero. Evaluating at zero gives
\[
 \wh G_f(0)=\frac{2\gamma_0}{\theta}(1+\sinc(\theta))
 <\begin{cases}1.672& (\mathrm D),\\1.790& (\mathrm{sc}).\end{cases}
\]

The function $\wh f$ is real and even. For $0\le t\le\theta$, its derivative
is $-4\pi\int_0^{1/2}u f(u)\sin(2\pi tu)\dd u\le0$, because
$0\le 2\pi tu\le\pi\theta<\pi$ throughout the integral. The transform of
$\cos(2\pi j u)\1_{|u|\le1/2}$ is
$(\sinc(t-j)+\sinc(t+j))/2$. Evaluating the resulting sum at $t=\theta$ gives
\[
 \wh f(\theta)=\sinc(\theta)
  \left(1+\sum_j\frac{(-1)^j \alpha_{\mathrm{cos},j}\theta^2}{\theta^2-j^2}\right)
 >\begin{cases}0.256& (\mathrm D),\\0.226& (\mathrm{sc}).\end{cases}
\]
By monotonicity and evenness, $\wh f(t)^2\ge0.06$ in row $\mathrm D$ and
$\wh f(t)^2\ge0.05$ in row $\mathrm{sc}$ whenever $|t|\le\theta$.

The endpoint bounds and the majorizations can be checked with the same
rational approximations. Let $\pi_0\coloneqq3141592653589793/10^{15}$, so
that $\pi_0<\pi<\pi_0+10^{-15}$. For $|t|\le1$ put
\[
 \widetilde\cos(t)\coloneqq\sum_{j=0}^{22}
       \frac{(-1)^j(\pi_0t)^{2j}}{(2j)!},\qquad
 \widetilde\sinc(t)\coloneqq\sum_{j=0}^{22}
       \frac{(-1)^j(\pi_0t)^{2j}}{(2j+1)!}.
\]
The Taylor errors at $\pi_0t$ are bounded by $4^{46}/46!<10^{-29}$.
Replacing $\pi_0$ by $\pi$ changes either cosine or sinc by at most
$10^{-15}$, using $\sinc(t)=\int_0^1\cos(\pi vt)\dd v$ for the latter.
Substituting $\widetilde\sinc(\theta)$ in the endpoint formulas and
allowing for this error gives
\[
 \begin{array}{c|cc}
       &\wh G_f(0)&\wh f(\theta)\\ \hline
  \mathrm D&(1.6710,1.6711)&(0.2565,0.2566)\\
  \mathrm{sc}&(1.7894,1.7895)&(0.2260,0.2261).
 \end{array}
\]

For the pointwise majorization it suffices to work on $[0,1/2]$.
At each mesh point $u=i/1000$, $0\le i\le500$, evaluate the rational
expression
\[
 \gamma_0\big(\widetilde\sinc(\theta(u-1/2))
           +\widetilde\sinc(\theta(u+1/2))\big)^2
   -1-\sum_j \alpha_{\mathrm{cos},j}\widetilde\cos_j(u),
\]
where $\widetilde\cos_0=1$, $\widetilde\cos_1(u)=\widetilde\cos(2u)$, and
$\widetilde\cos_j=2\widetilde\cos_1\widetilde\cos_{j-1}-\widetilde\cos_{j-2}$
for $j\ge2$. Exact rational arithmetic gives a value greater than $5/10000$
in row $\mathrm D$ and $51/1000$ in row $\mathrm{sc}$ at all $501$ points. The recurrence
approximates $\cos(2\pi j u)$ by
$\cos((j+1)t)=2\cos(t)\cos(jt)-\cos((j-1)t)$.
Indeed, with $E_j$ the absolute error at index $j$, subtraction of the
recurrences and $|\cos(2\pi j u)|\le1$ give
\[
 E_0=0,\qquad E_1\le2\cdot10^{-15},\qquad
 E_j\le(2+10^{-13})E_{j-1}+E_{j-2}+4\cdot10^{-15}.
\]
Iteration gives $E_j<10^{-9}$ for $j\le10$. Since $\sum_j|\alpha_{\mathrm{cos},j}|<1$, replacing
the cosines changes the expression by less than $10^{-9}$. The two sinc
errors change it by less than $10^{-12}$, using $|\sinc(t)|\le1$.

To pass from the mesh to the full interval, use the smooth formula for $f$
on $[0,1/2]$, including its value at $1/2$ from inside. The integral
representation gives $|\sinc^{(j)}(t)|\le\pi^j$. The product and chain rules
then give $|G_f''|\le16\gamma_0\pi^2\theta^2$. For the density itself,
$|f''|\le4\pi^2\sum_j j^2|\alpha_{\mathrm{cos},j}|$, with
$\sum_j j^2|\alpha_{\mathrm{cos},j}|\le10\sum_j j|\alpha_{\mathrm{cos},j}|<7.4$. As $\gamma_0\le0.65$, the second
derivative of $G_f-f$ has absolute value below $500$. On each mesh interval
linear interpolation has error at most $500/(8\cdot10^6)$, less than the
margin in either row after the approximation errors. Thus $G_f\ge f$ on
$[0,1/2]$, on $[-1/2,1/2]$ by evenness, and outside that interval because
$G_f$ is nonnegative and $f$ vanishes there.

We also evaluate the pair correlation constant $C_b(f)$ at $b=1$.
Orthogonality gives $\int f^2=1+\frac12\sum_j \alpha_{\mathrm{cos},j}^2$. On $[-1/2,1/2]$ the
function $v\mapsto\int |v-w|f(w)\dd w$ is even and has second derivative
$2f(v)$ in the interior. Its value at $v=1/2$ is $1/2$, by normalization and
evenness of $f$. Integrating the second derivative with these conditions
gives
\[
 \int |v-w|f(w)\dd w
 =v^2+\frac14+\sum_j\frac{(-1)^j \alpha_{\mathrm{cos},j}}{2\pi^2 j^2}
             -\sum_j\frac{\alpha_{\mathrm{cos},j}\cos(2\pi jv)}{2\pi^2 j^2}.
\]
Two integrations by parts give
\[
 \int_{-1/2}^{1/2}v^2\cos(2\pi jv)\dd v=\frac{(-1)^j}{2\pi^2 j^2}.
\]
At $b=1$, the factor $\min(b|v-w|,1)$ in $C_b(f)$ equals $|v-w|$ on the
support. Integrating the expression for $\int |v-w|f(w)\dd w$ against $f(v)$
and adding $\int f^2$ therefore yields
\begin{equation}\label{eq:C1}
 C_1(f)=\frac43+\frac12\sum_j \alpha_{\mathrm{cos},j}^2
         +\frac1{\pi^2}\sum_j\frac{(-1)^j \alpha_{\mathrm{cos},j}-\alpha_{\mathrm{cos},j}^2/4}{j^2}.
\end{equation}
The sums of squares are $0.041072622695$ in row $\mathrm D$ and $0.017361843122$ in
row $\mathrm{sc}$. Rational substitution places the last sum, before division by
$\pi^2$, in $(-0.208887083,-0.208887082)$ in row $\mathrm D$ and in
$(-0.138835548,-0.138835547)$ in row $\mathrm{sc}$. For an upper bound in \eqref{eq:C1},
we use the upper endpoint for $\pi$ in the negative term.

\subsection{From separated lists to all Gram matrices}
We now sum the inequalities for separated lists and use two-point estimates
to handle gaps smaller than $\theta$.

\begin{lemma}
Let $Y$ be a finite set of real points $y_i$, with multiplicities $m_i$
allowed for the chosen row, and set
$G_{ij}\coloneqq\sqrt{m_i m_j}\,\wh f(y_i-y_j)$. Then
\begin{equation}\label{eq:gram}
 \tr\phi_c(G)\ge\sum_i m_i^2+\sum_i x_{m_i}
                     -k_0\alpha\,\operatorname{diam}(Y)-O(1),
\end{equation}
where the constant is independent of $Y$. Here
$\operatorname{diam}(Y)=\max Y-\min Y$ for nonempty $Y$ and is zero for
the empty set.
\end{lemma}

\begin{proof}
First suppose that $Y$ is $\theta$-separated. For complex scalars $a_i'$,
\[
 \sum_{i,j}a_i'\ol{a_j'}\wh f(y_i-y_j)
 =\int_{\R} f(u)\Big|\sum_i a_i'\exp(-2\pi\ii uy_i)\Big|^2\dd u
 \le \wh G_f(0)\sum_i|a_i'|^2.
\]
In fact, replacing $f$ by $G_f$ bounds the integral from above. Expanding
the new integral, all terms with $i\ne j$ vanish because
$\wh G_f(y_i-y_j)=0$ for $|y_i-y_j|\ge\theta$. Replacing $a_i'$ by
$\sqrt{m_i}a_i'$ bounds the largest eigenvalue of $G$ by
$2\cdot1.672<67/20$ in row $\mathrm D$ and by $1.790<2$ in row $\mathrm{sc}$. The function
$\phi_c$ agrees with the square on the entire spectrum of this Gram matrix,
so
\[
 \tr\phi_c(G)=\tr G^2
   =\sum_i m_i^2+2\sum_{i<j}m_i m_j\wh f(y_i-y_j)^2.
\]

Order the points and sum \eqref{eq:cert} over all lists of $k_0+1$
consecutive points. If $Y$ has at most $k_0$ points, there is no need to use
these lists: the bounded sum of the $x_{m_i}$ is absorbed in $O(1)$. Otherwise
a pair at index distance $s\le k_0$ occurs in at most one list for each
position $(i,i+s)$. Its total coefficient is therefore at most twice the
product of its multiplicities, by the bound on the sum of the corresponding
$W_{i,i+s}^{mm'}$. Pairs at larger index distances do not occur. Each gap
is counted at most $k_0$ times in the span terms, so their sum is at most
$k_0\alpha\,\operatorname{diam}(Y)$. At each of the $k_0+1$ positions all
but $k_0$ points occur. Completing the contributions at the missing
positions gives $\sum_i\sum_{r=0}^{k_0}x_{r,m_i}=\sum_i x_{m_i}$, so the
sum of the right sides is at least $\sum_i x_{m_i}-O(1)$.

The correction terms cancel at any gap that appears in every position.
Indeed, its length and the multiplicities on either side are fixed, and
the sum of the $B_r^{mm'}$ at that gap is zero. Only the first and last
$k_0$ gaps can lack a position, and their total contribution is $O(1)$
because the functions $B_r^{mm'}$ are bounded. The resulting lower bound
for the sum over pairs proves \eqref{eq:gram} for separated sets.

For a general $Y$, choose disjoint pairs successively at distances less than
$\theta$ until no further pair can be chosen. The remaining points form a
$\theta$-separated set. The sum of $\tr\phi_c$ over the principal blocks of
$G$ for these pairs and the remaining set is at most $\tr\phi_c(G)$. To see
this, take the union of orthonormal eigenbases of the blocks as a basis of
the full space. The diagonal entries of $G$ in this basis are the block
eigenvalues. Each diagonal entry is a convex combination of the eigenvalues
of $G$, with squared overlaps of basis vectors as coefficients. Jensen's
inequality for $\phi_c$ bounds its value at each diagonal entry by the same
combination of its values at the eigenvalues. Summing gives the assertion,
since the squared overlaps sum to one also in the other index.

A pair with multiplicities $m,m'$ has diagonal entries $m,m'$ and an
off-diagonal entry of absolute value $t\sqrt{mm'}$, where
$t=|\wh f(y_i-y_j)|$. Its eigenvalues are
\[
 \lambda_\pm(t)=\frac{m+m'\pm\sqrt{(m-m')^2+4mm't^2}}{2}.
\]
Their sum is fixed and their difference is nondecreasing in $t$. The sum
$\phi_c(\lambda_+(t))+\phi_c(\lambda_-(t))$ is therefore nondecreasing in $t$
by convexity. For example, the eigenvalues at a smaller difference are
convex combinations of those at a larger difference, with the two
coefficients interchanged. We may thus replace $t^2$ by its lower bound
$0.06$ in row $\mathrm D$ and $0.05$ in row $\mathrm{sc}$. At these values the larger eigenvalue
is at most $2+2\sqrt{0.06}<67/20$ and $1+\sqrt{0.05}<2$, respectively,
using $\lambda_+(t)\le\max(m,m')+t\sqrt{mm'}$. Both eigenvalues at the lower
bound are thus in the range where $\phi_c$ is the square. Taking the sum
of their squares shows that the pair contributes at least
$m^2+(m')^2+0.12\,mm'$ in row $\mathrm D$ and $m^2+(m')^2+0.10\,mm'$ in row $\mathrm{sc}$.
In row $\mathrm D$ the three extra contributions $0.12$, $0.24$, and $0.48$ exceed
$2x_1$, $x_1+x_2$, and $2x_2$, respectively. In row $\mathrm{sc}$ the extra contribution
$0.10$ exceeds $2x_1$.

Adding the bounds for the pairs to the separated-set bound for the remaining
points gives \eqref{eq:gram}. Indeed, each point contributes its $m_i^2$ and
$x_{m_i}$ in exactly one block, and the diameter of the remaining set is
at most that of $Y$.
\end{proof}

\end{document}